\newif\ifProofUnits
\ProofUnitsfalse
\ifdefined\WithProofUnits\ProofUnitstrue\fi
\newif\ifAlternatives
\Alternativesfalse
\ifdefined\WithDetails\Alternativestrue\fi
\ifProofUnits\Alternativestrue\fi
\documentclass[11pt,letterpaper,notitlepage,oneside]{report}
\usepackage[titles]{tocloft}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage[letterpaper,left=.91in,right=.91in,top=.95in,bottom=.94in,headheight=16pt]{geometry}
\usepackage{microtype,booktabs,array,xcolor,fancyhdr,titlesec,graphicx,enumitem,needspace}
\definecolor{ink}{RGB}{21,26,33}
\definecolor{teal}{RGB}{21,56,94}
\definecolor{muted}{RGB}{66,75,86}
\definecolor{rulecolor}{RGB}{182,202,202}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Sharp Lower Bounds on the Localization Length of Two-Dimensional Random Band Matrices},
  pdfauthor={Jiaqi Fan, Xujie Lai, Fan Yang, and Jun Yin},
  pdfsubject={A common proof framework for the real and complex ensembles}]{hyperref}
\usepackage{cite}
\usepackage{cleveref}
\usepackage{bookmark}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{leftmargin=1.65em,itemsep=2pt,topsep=4pt,parsep=1pt}
\cftsetindents{section}{2.2em}{3.3em}

\titleformat{\chapter}[hang]{\normalfont\LARGE\bfseries}{\thechapter}{.7em}{}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\normalfont\normalsize\itshape}{\thesubsubsection}{.65em}{}
\titlespacing*{\subsubsection}{0pt}{1.65ex plus .35ex}{.5ex}
\titlespacing*{\chapter}{0pt}{0pt}{1.3em}
\titlespacing*{\section}{0pt}{2.1ex plus .4ex minus .1ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .4ex}{.7ex}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\OO}{\mathrm O}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\dd}{\mathrm d}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newsavebox{\mathexpr}
\newlength{\fitleft}
\NewDocumentCommand{\dsp}{s m +m}{%
\begingroup
\sbox{\mathexpr}{$\displaystyle #3$}%
\setlength{\fitleft}{\linewidth}%
\IfBooleanF{#1}{\addtolength{\fitleft}{-4.5em}}%
\hypertarget{calc:#2}{}%
\IfBooleanTF{#1}{\begin{equation*}}{\begin{equation}\label{formula:#2}}%
\ifdim\wd\mathexpr>\fitleft
  \resizebox{\fitleft}{!}{\usebox{\mathexpr}}%
\else\usebox{\mathexpr}\fi
\IfBooleanTF{#1}{\end{equation*}}{\end{equation}}%
\endgroup}

\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\lean}[1]{\ifProofUnits\par\nobreak{\normalfont\color{teal}\footnotesize\ttfamily\detokenize{#1}\par}\nobreak\fi\ignorespaces}
\newcommand{\uses}[1]{\ignorespaces}
\allowdisplaybreaks[2]
\numberwithin{equation}{chapter}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cP}{\mathcal P}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf1}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\Z_L^2}
\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\jj}{\mathfrak j}
\newcommand{\KK}{\mathbb K}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\UU}{\mathbb U}
\newcommand{\bbX}{\mathbb X}

\begin{document}
\pdfbookmark[0]{Title and abstract}{title-page}
\begin{center}
{\LARGE\bfseries Sharp Lower Bounds on the Localization Length\\[.14em]
of Two-Dimensional Random Band Matrices\par}
\vspace{1.05em}
{\large Jiaqi Fan$^\star$\qquad Xujie Lai$^\dagger$\qquad
Fan Yang$^\ddagger$\qquad Jun Yin$^{\S}$\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\thanks}{\footnotetext[0]}
\thanks{$^\star$\,Qiuzhen College, Tsinghua University, Beijing, China, \href{mailto:fanjq24@mails.tsinghua.edu.cn}{fanjq24@mails.tsinghua.edu.cn}}
\thanks{$^\dagger$\,Qiuzhen College, Tsinghua University, Beijing, China, \href{mailto:laixj21@mails.tsinghua.edu.cn}{laixj21@mails.tsinghua.edu.cn}}
\thanks{$^\ddagger$\,Yau Mathematical Sciences Center, Tsinghua University, and Beijing Institute of Mathematical Sciences and Applications, Beijing, China, \href{mailto:fyangmath@mail.tsinghua.edu.cn}{fyangmath@mail.tsinghua.edu.cn}}
\thanks{$^{\S}$\,Department of Mathematics, University of California, Los Angeles, \href{mailto:jyin@math.ucla.edu}{jyin@math.ucla.edu}}
\endgroup

\begin{abstract}
We study $N\times N$ real and complex Gaussian block random band matrices $H$ on the two-dimensional discrete torus $(\mathbb{Z}/L\mathbb{Z})^2$ with $W^2$ orbitals per site and $N=W^2L^2$. The blocks are independent up to symmetry. After rescaling, the diagonal blocks are GOE or GUE matrices, and the nonzero off-diagonal blocks are real or complex Ginibre matrices, respectively.
% In the real case we also allow the diagonal entries to have the same variance as the off-diagonal entries of their block.
The block variance profile is stochastic, has fixed range $C>1$, and is uniformly positive on the diagonal and between nearest neighbors.

In the real symmetric case, if \(\log L\le cW^2\) for a sufficiently small constant \(c>0\), then with high probability every bulk eigenvector is completely delocalized and requires at least a fixed fraction of the sites to carry half of its mass.
In the complex Hermitian case, fix \(0<\alpha<1/3\) and take \(c=c(\alpha)>0\) sufficiently small. 
If \(W^2=o(\log L)\) and \(\log L\le cW^4\), then the number of bulk eigenvectors carrying at least half of their mass in a ball of radius \(L^\alpha\) is \(o(N)\) with high probability.
The resulting lower bounds on the localization length, $\exp(\epsilon W^2)$ and $\exp(\epsilon W^4)$ for some constant $\epsilon>0$, match the exponents predicted by scaling theory~\cite{evers2008anderson}. They also improve on the superpolynomial bound $W^A$ for every fixed $A>0$~\cite{DYYY25} and the nearly exponential bound $\exp(W^{1-\delta})$ for every fixed $\delta>0$~\cite{2D_Band}.

\end{abstract}

% Let the contents follow the abstract and the introduction follow the last entry.
\let\paperbreak\clearpage
\let\clearpage\relax
\begingroup
\hypertarget{contents}{}\pdfbookmark[0]{Contents}{paper-toc}
\titlespacing*{\chapter}{0pt}{1.15em}{.8em}
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\par\Needspace{8\baselineskip}
\addvspace{1.5em}
\chapter{Introduction}\label{ch:intro}
\let\clearpage\paperbreak
\section{Localization in random band matrices}
Random band matrices (RBMs) are among the most widely studied and the most important models in the study of non-mean-field random models in random matrix theory. Early studies in the physics literature introduced RBMs to investigate transport in disordered systems and quantum chaos \cite{PhysRevLett.64.1851,PhysRevLett.64.5,PhysRevLett.66.986}. Much of the interest in RBMs centers on the localization--delocalization transition, a fundamental problem in mathematical physics since Anderson's seminal work on electron transport in disordered materials~\cite{Anderson}. In its simplest form, the Anderson model is described by the random Schr\"odinger operator \(H_\lambda=-\Delta+\lambda V\) on \(\mathbb Z^d\), where \(\Delta\) is the graph Laplacian, \(V\) is a diagonal potential with i.i.d.\ random entries, and \(\lambda>0\) measures the strength of the disorder. Anderson showed that even though an electron can hop between neighboring sites, a sufficiently strong random potential can suppress transport. This phenomenon is known as the celebrated \emph{Anderson localization}.

In the Anderson model, one varies the disorder strength \(\lambda\) while keeping the nearest-neighbor hopping fixed. In an RBM, the hopping amplitudes are random, and one varies their range \(W\). More precisely, consider a \(d\)-dimensional discrete torus of side length \(WL\) with \(N=(WL)^d\) sites. An RBM of bandwidth \(W\) on this torus is a Hermitian matrix \(H=(H_{xy})\) whose entries are centered and independent up to Hermitian symmetry. Its variance profile \(S_{xy}=\mathbb E|H_{xy}|^2\) is concentrated on pairs of sites at distance \(\OO(W)\) and decays rapidly to zero at larger distances. Thus, as \(W\) increases from order one to order \(N^{1/d}\), RBMs interpolate between the short-range interactions of random Schr\"odinger operators and the mean-field interactions of Wigner matrices~\cite{Wigner}. This interpolation allows one to apply random matrix methods to systems with spatial structure.

Increasing \(W\) makes more sites accessible in a single hop and is therefore expected to favor delocalization, much as decreasing \(\lambda\) does in the Anderson model. For real symmetric RBMs, this analogy motivates the heuristic correspondence \(W\sim\lambda^{-1}\)~\cite{PB_review,Spencer2,Spencer3,Spencer1}. This correspondence translates conjectures about the localization length in the Anderson model into predictions for bulk eigenvectors of RBMs. In one dimension, the localization length scales as \(\ell\asymp W^2\) and reaches the system size \(N\) at \(W\asymp\sqrt N\). Consistent with this prediction, numerical studies by Casati, Molinari, and Izrailev suggested that the transition is governed by the ratio \(W^2/N\)~\cite{PhysRevLett.64.1851}. Fyodorov and Mirlin subsequently derived this scaling using a supersymmetric nonlinear \(\sigma\)-model~\cite{PhysRevLett.67.2405}. In two dimensions, the prediction for real symmetric RBMs is \(\log\ell\asymp W^2\), which gives a critical bandwidth of order \(\sqrt{\log N}\). In dimensions $d\ge3$, the transition is expected to occur at a critical bandwidth of order one.

The same transition is also visible in the local bulk eigenvalue statistics. In the localized regime, one expects Poisson statistics, as in the Berry--Tabor conjecture for generic integrable systems~\cite{doi:10.1098/rspa.1977.0140}. In the delocalized regime, one expects GOE or GUE statistics, depending on the symmetry class, in analogy with the Bohigas--Giannoni--Schmit conjecture for chaotic systems~\cite{PhysRevLett.52.1}.

\subsection{Previous results}
Some of the first rigorous evidence for this picture came from efforts to make the supersymmetric approach of Fyodorov and Mirlin~\cite{PhysRevLett.67.2405} rigorous. To carry out the supersymmetric calculations, these early works required Gaussian band matrices with special variance profiles. Disertori, Pinson, and Spencer used this approach to obtain estimates for the density of states~\cite{DisPinSpe2002}. In one dimension, T.~Shcherbina studied mixed moments of characteristic polynomials on the delocalized side of the predicted transition~\cite{Sch1,Sch2}. M.~Shcherbina and T.~Shcherbina then treated the localized side~\cite{SchMT} and used transfer matrices to analyze the density of states~\cite{ShcherbinaShcherbina2016DOS}. Later, building on \cite{Sch2014,Sch3}, they proved that, for one-dimensional (1D) Gaussian Hermitian block band matrices with $W\gg\sqrt N$, the bulk two-point eigenvalue correlation function converges to its GUE limit~\cite{Shcherbina:2021wz}. For real symmetric block band matrices, T.~Shcherbina used transfer matrices to establish a crossover in characteristic polynomial correlations at $W\asymp\sqrt N$~\cite{Shcherbina2022RealTransfer}.

For 1D RBMs, rigorous results now cover both sides of the localization--delocalization transition and, for a complex Gaussian block band model, the crossover in the critical window \(W\asymp\sqrt N\). On the delocalized side, early work established eigenvector delocalization, local laws, quantum diffusion, and bulk universality under bandwidth conditions of the form \(W\ge N^a\) for various exponents \(a>1/2\)~\cite{EK_band1,ErdKno2011,erdHos2013local,BaoErd2015,HeMa2018,bourgade2017universality,bourgade2019random,bourgade2020random,yang2021random}. Dubova and Yang~\cite{DY} used a resolvent flow to prove quantum diffusion and bulk delocalization for Gaussian band matrices with \(W\gg N^{8/11}\). By tracking a hierarchy of resolvent loops along the flow, Yau and Yin~\cite{YY_25} reached the predicted exponent \(1/2\) for a complex Hermitian Gaussian block band model. They proved bulk eigenvector delocalization and GUE eigenvalue statistics for \(W\ge N^{1/2+\varepsilon}\). Erd\H{o}s and Riabov~\cite{erdHos2025zigzag} then used a zigzag strategy alternating Brownian flow with Green's function comparison to establish bulk delocalization and universality at the same bandwidth scale for real symmetric and complex Hermitian RBMs with general variance profiles and entry distributions satisfying moment bounds.

On the localized side, Schenker~\cite{Sch2009} proved that the localization length of one-dimensional Gaussian band matrices satisfies \(\ell\lesssim W^8\), establishing eigenvector localization for \(W\ll N^{1/8}\). Subsequent work developed Schenker's approach and extended the localization regime to \(W\ll N^{1/4}\)~\cite{PelSchShaSod,Cipolloni2024,Chen2022}. For a Gaussian block band model, Goldstein~\cite{Goldstein2022Band} announced the upper bound \(\ell\lesssim W^2(\log W)^3\), and Drogin~\cite{Localization1_2} subsequently proved that eigenvectors of real symmetric block band matrices decay exponentially on the predicted scale \(W^2\) when \(W^2\ll N\). Using this estimate and results from \cite{YY_25,erdHos2025zigzag}, Fan and Zou~\cite{Poisson_Anderson} proved that the rescaled bulk eigenvalues of real Gaussian block band matrices converge to a Poisson point process when \(W^2\ll N/\log N\). For the complex Gaussian block band model, Ghosal and Remy~\cite{GhosalRemy2026} proved quantum unique ergodicity (QUE) when \(W^2/N\to\infty\). In the critical regime \(N/W^2\to\tau\in(0,\infty)\), they identified the joint limiting law of the rescaled bulk eigenvalues and the masses of the corresponding eigenvectors on individual blocks.

For higher-dimensional RBMs, most rigorous results concern the delocalized regime, and much less is known about localization. In dimensions \(d\ge7\), a diagrammatic expansion method established bulk delocalization for \(W\ge N^\varepsilon\) for every fixed \(\varepsilon>0\)~\cite{yang2021delocalization,yang2022delocalization,Xu:2024aa}. Since \(\varepsilon\) can be arbitrarily small, this yields the lower bound \(\ell\ge W^C\) on the localization length for every fixed \(C>0\). Subsequent work extended the flow method of Yau and Yin~\cite{YY_25} to dimension two~\cite{DYYY25,Block_reduction} and to all dimensions \(d\ge3\)~\cite{DYYY25_d3}. At the same bandwidth scale, these works established bulk delocalization, quantum diffusion, QUE, and universality of the local bulk eigenvalue statistics, giving the same superpolynomial lower bound on \(\ell\) in every dimension \(d\ge2\). For two-dimensional complex Gaussian band matrices, Lai and Yang recently proved bulk delocalization down to \(W\ge(\log N)^{1+\varepsilon}\)~\cite{2D_Band}. This gives the first almost-exponential lower bound on the localization length in this setting, \(\ell\gtrsim\exp(W^{1-\varepsilon})\) for every fixed \(0<\varepsilon<1\).
We recently also studied 1D power-law random band matrices~\cite{PRBM}, in which the entry variances decay as a power of the distance between sites. Mirlin et al.~\cite{Power-RBM} introduced this model and predicted that varying the decay exponent would reproduce the localization behavior of short-range RBMs in effective dimensions \(d\ge1\), including noninteger dimensions. We verified this prediction on the delocalized side by proving lower bounds on the bulk localization length that depend on the decay exponent and, for sufficiently slow decay, exceed the \(W^2\) scale of 1D band matrices.

As in the Anderson model, the mobility edge picture for RBMs predicts that the bandwidth required for eigenvector delocalization depends on the energy. For a 1D band ensemble with entries of fixed modulus, Sodin~\cite{Sod2010} identified \(W\asymp N^{5/6}\) as the transition scale for eigenvalue statistics at the spectral edge. Liu and Zou~\cite{LiuZouEdge} extended Sodin's moment method to study edge statistics in higher dimensions. For Gaussian band matrices in dimensions one and two, Yang and Yin~\cite{Bandedge} showed how the energy range in which eigenvectors are delocalized extends from the bulk to the spectral edges as \(W\) increases.

Among non-mean-field random matrix models, the \emph{block Anderson model} provides a closer analogue of the Anderson model and interpolates between it and RBMs. At each lattice site, a random Hermitian matrix replaces the scalar potential and acts on the orbitals at that site. Neighboring sites are coupled by a deterministic hopping matrix, usually a scalar multiple of the identity. This formulation is motivated by Wegner's orbital model~\cite{Wegner1}, in which the number of orbitals per site and the hopping strength $g$ are independent parameters. In Wegner's model, the hopping matrices are themselves random, so the Hamiltonian is a block band matrix.
For sufficiently weak hopping, Peled, Schenker, Shamis, and Sodin~\cite{PelSchShaSod} proved localization by the fractional moment method. For sufficiently strong hopping relative to the block size, Yang and Yin~\cite{RBSO} proved bulk delocalization in dimensions \(d\ge7\).
For both the block Anderson and Wegner orbital models, Truong, Yang, and Yin~\cite{RBSO1D} subsequently obtained lower bounds on the localization length in one and two dimensions. In every dimension \(d\ge 3\), Dubova, Yang, Yau, and Yin~\cite{DYYY25_d3} established bulk delocalization, quantum diffusion, QUE, and universality of the local bulk eigenvalue statistics for both models. With \(W^d\) orbitals per site, their results hold for \(W\ge N^c\) and \(W^{-d/2+\varepsilon}\le g\le\varepsilon^{-1}\), where \(c,\varepsilon>0\) are fixed. The lower bound on \(g\) is sharp up to a factor of \(W^\varepsilon\).
For the one-dimensional block Anderson model with independent \(W\times W\) GUE potentials, Yin~\cite{Yin2026BlockAnderson} determined the optimal bulk localization length up to factors of \(W^\varepsilon\). Its scale is \(\min\{N,\max\{W,W^2g^2\}\}\), where \(N\) is the total matrix dimension and \(g\) is the ratio of hopping strength to disorder strength. 
For a ring of independent Hermitian Wigner blocks with arbitrary deterministic coupling between neighboring blocks, the limiting level statistics change from a superposition of independent GUE spectra to those of a single GUE as the coupling strength increases. Stone, Yang, and Yin~\cite{stone2024randommatrixmodelquantum} proved this transition in the bulk, and Fan, Stone, Yang, and Yin~\cite{FanStoneYangYin2025Edge} extended it to the spectral edges.
In dimensions \(d\ge2\), Fu~\cite{Fu2026BlockAnderson} derived a diffusive scaling limit for squared resolvent entries of the block Anderson model with GOE potentials at weak disorder and quantified how the diffusion coefficient depends on the block size.

\section{Ensembles and main results}\label{both:model}

In this paper, we study two-dimensional random band matrices with Gaussian entries. More precisely, we consider $N\times N$ real symmetric and complex Hermitian Gaussian block random band matrices $H$ on the two-dimensional discrete torus $(\mathbb{Z}/L\mathbb{Z})^2$ with $W^2$ orbitals per site. Our goal is to close the gap between the existing almost-exponential lower bounds in \cite{2D_Band} on the localization length and the conjectured sharp scaling. Indeed, the scaling theory of localization \cite{evers2008anderson,LernerImry1995} predicts a striking difference between the two symmetry classes. The bulk localization length $\ell$ of two-dimensional random band matrices is predicted to satisfy
\[
\log \ell \asymp
\begin{cases}
W^2, & \text{in the real symmetric case},\\
W^4, & \text{in the complex Hermitian case}.
\end{cases}
\]
Our finite-volume lower bounds match both predicted exponents. More precisely, let $R_{1/2}(\psi)$ denote the smallest radius of a lattice ball containing at least half the mass of a normalized eigenvector $\psi$.
In the real symmetric case, suppose $\log L\sim aW^2$ for sufficiently small $a>0$.
By Theorem~\ref{thm:real}, with high probability every bulk eigenvector
satisfies $R_{1/2}(\psi)\ge c_1 L\ge\exp(c_2W^2)$ for some $c_1,c_2>0$.
In the complex Hermitian case, fix $0<\epsilon<1/3$ and choose $a>0$
sufficiently small depending on $\epsilon$. If $\log L\sim aW^4$,
Theorem~\ref{thm:complex} gives an expected count of $o(N)$ bulk
eigenvectors $\psi$ with $R_{1/2}(\psi)\le L^{1/3-\epsilon}$.

\subsection{Variance profile and eigenvector mass}
\begin{definition}[The two Gaussian ensembles]\label{def:ensemble}
\lean{Band2D.Model.ensemble}
Take the square lattice torus $\mathcal X=(\mathbb Z/L\mathbb Z)^2$ with
$V=L^2$ sites. There are $M=W^2$ orbitals at each site, $N=MV$ scalar
coordinates in total. In the asymptotics $M$ is a positive integer
tending to infinity. Write $x(i)$ for the site of coordinate $i$ and
$\Pi_A$ for the projection onto all orbitals at sites in $A$. We use
periodic lattice distance in site units, for example nearest-neighbor
graph distance. The arguments apply to equivalent lattice norms, with
changes to fixed constants.

The site matrix $S$ is deterministic, symmetric, stochastic, entrywise
nonnegative and of range at most $R_{\rm band}$. Require $S_{xy}\ge
\sigma_0>0$ on holding and coordinate nearest-neighbor bonds. The lower
bound and the range are uniform in size. No translation symmetry or
positivity of the spectrum of $S$ is assumed.

For $\iota=0$ use a complex Hermitian matrix and for $\iota=1$ use a real
symmetric matrix. The scalar entries on and above the diagonal are independent
centered Gaussians. For $i<j$,
$\mathbf E |H_{ij}|^2=S_{x(i)x(j)}/M$. Complex off-diagonals are circular,
with independent real and imaginary parts of equal variance. Diagonals
are real, of variance $\chi S_{xx}/M$, where $\chi=1$ for $\iota=0$ and
$\chi\in\{1,2\}$ for $\iota=1$. Write $\mu$ for the specified
finite-dimensional probability law.
\end{definition}

Let $I\subset\operatorname{int} I'\Subset(-2,2)$ be compact intervals.
For a complete orthonormal eigenbasis define
\[
 n_r(I)=\#\{j:\lambda_j\in I,\ 
       \max_{x\in\mathcal X}\|\Pi_{B(x,r)}\psi_j\|^2\ge1/2\}.
\]
All vectors are in the complex Hilbert space, also for real $H$.
We set the count to zero on the null set of repeated eigenvalues.

\begin{lemma}[Measurability]\label{both:borel}
\lean{Band2D.Common.borel}\uses{def:ensemble}
The count is a Borel function of the native matrix. For the simultaneous
statements below one may quantify over every unit vector in an eigenspace.
\end{lemma}
\begin{proof}
After conditioning on the off-diagonal entries, the independent real
diagonals have densities. The discriminant is a polynomial in them and
is nonzero somewhere by taking diagonal spacings greater than twice
the norm of the off-diagonal matrix. Its zero set is null by successive
one-variable integration. Ordered eigenvalues are continuous by min--max.
At simple spectrum use the projection
$\prod_{m\ne j}(H-\lambda_m I)/(\lambda_j-\lambda_m)$ and compute the
mass as its trace against $\Pi_B$. For a simultaneous assertion, the
event that there is a unit eigenvector in $I$ with mass or squared
coordinate at least a prescribed number is closed, by compactness of
the sphere and $I$. Strict exceedance is a countable union of such
events.
\end{proof}

\subsection{The two delocalization theorems}
\begin{theorem}[Real symmetric ensemble]\label{thm:real}
\lean{Band2D.Result.real}\uses{both:borel,direct:continuation,prop:ordinary-upper}
Fix $D>0$. There exist $b_D,C_D>0$ such that for $\iota=1$,
$L\ge4$ and $M\ge b_D\log N$, with probability at least $1-N^{-D}$
every unit eigenvector with eigenvalue in $I$ satisfies
\begin{equation}\label{real:strong}
 \|\psi\|_\infty^2\le\frac{C_D\log N}{N}
       \exp\!\left(\frac{C_D\log N}{\sqrt M}\right),\qquad
 \sum_{x\in\mathcal X}\|\Pi_{\{x\}}\psi\|^4\le\frac{C_D}{V}.
\end{equation}
In particular $R_{1/2}(\psi)\ge c_D L$ for large $L$.
The second estimate extends to approximate eigenvectors by
\eqref{direct:ipr}. For a Hermitian block potential $U=\bigoplus_a U_a$,
even one chosen after observing $H$, the same event gives
\begin{equation}\label{real:perturb}
 \sum_a\|P_a v\|^4\le C_D\left(V^{-1}+\|(H+U-E)v\|
                                    +\sum_a\|U_a\|^2\right)
 \quad(\|v\|=1,\ E\in I),
\end{equation}
where $P_a=\Pi_{\{a\}}$ and the block norms are operator norms.

For each $0<\epsilon<1$ the first bound is at most $N^{-1+\epsilon}$
eventually. In particular, along every sequence with
\[
 \log M=o(\log V),\qquad \log V\le cM,
\]
for $c>0$ sufficiently small, this holds with probability at least
$1-V^{-D}$. For every fixed $0<\gamma<1$, the mass in every ball
of radius $L^{1-\gamma}$ is at most $V^{-\gamma/2}$ with the same
probability guarantee.
\end{theorem}

\begin{theorem}[Complex Hermitian ensemble]\label{thm:complex}
\lean{Band2D.Result.complex}\uses{both:borel,complex:budget}
For $\iota=0$ fix $D>0$ and $0<\epsilon<1/3$. There is a constant
$c>0$ such that along every sequence with
\[
 M=o(\log V),\qquad \log V\le cM^2,
\]
the following holds eventually with probability at least $1-V^{-D}$.
For every bulk eigenvector there is $e_j\ge0$ such that for
\emph{every} set $S$ of scalar coordinates, with projection $P_S$,
\begin{equation}\label{complex:strong}
 \|P_S\psi_j\|^2\le |S|V^{-1/3+\epsilon}+e_j,\qquad
 \frac1N\sum_{\lambda_j\in I} e_j\le V^{-1/3+\epsilon}.
\end{equation}
More generally, on the same event, for every $1\le R\le V^{1/6}$
there are nonnegative errors $e_j(R)$ independent of $S$ such that
\begin{equation}\label{complex:tradeoff}
 \|P_S\psi_j\|^2\le R^2 |S| V^{-1/3+\epsilon}+e_j(R),\qquad
 \frac1N\sum_{\lambda_j\in I}e_j(R)\le R^{-1} V^{-1/3+\epsilon}.
\end{equation}
For $0<\alpha<1/3$ and $0<\epsilon<1/3-\alpha$ this gives
\begin{equation}\label{complex:count}
 \frac{n_{L^\alpha}(I)}N\le 4V^{-(1-\alpha)/2+\epsilon},\qquad
 \frac{\mathbf E_\mu n_{L^\alpha}(I)}N
 \le 4V^{-(1-\alpha)/2+\epsilon}+V^{-D}.
\end{equation}
The first inequality holds on the event above. Both bounds also
hold for the count obtained by allowing each vector to choose
any set of at most $C V^\alpha$ sites carrying half its mass, for
fixed $C$. In particular the fraction is at most $4V^{-1/3+\epsilon}$
on this event and
\[
 \frac{\mathbf E_\mu n_{L^\alpha}(I)}N
 \le 4V^{-1/3+\epsilon}+V^{-D}\longrightarrow0 .
\]
At $\alpha=1/10$ the exponent in \eqref{complex:count} is
$9/20-\epsilon$. The fraction also tends to zero in probability.
\end{theorem}

The constants may depend on the fixed range, ellipticity, bulk
intervals and requested exponents. Both statements concern finite
tori and give lower bounds on localization length. They do not
determine the spectral type of an infinite operator.

\section{Proof strategy and organization}\label{intro:strategy}
\hypertarget{prior-work}{}
\subsection{The proof strategy}
Both proofs follow a resolvent as Gaussian randomness is added to
the diagonal blocks. The main difficulty is to control the spatial
distribution of a resolvent column throughout this evolution. A
single large entry can spoil a uniform local law even when most of
the mass of the column is spread over many sites. We explain how
the choice of observables and the choice of spectral parameter
address these two aspects of the problem.

\paragraph{From resolvent loops to block norms.}
In one dimension, Dubova and Yang~\cite[\S3]{DY} studied the
evolution of spatial averages of squared resolvent entries under
matrix Brownian motion. Yau and Yin~\cite[\S2.4]{YY_25} organized
block averages and higher products into a hierarchy of resolvent
loops. To see why higher products arise, let $P_a$ project onto
site $a$, put $E_a=P_a/M$, and consider the two-loop observable
\[
 \Tr(E_aG E_bG^*)=\frac{1}{M^2}\|P_aGP_b\|_{\HS}^2 .
\]
In the Brownian flow of~\cite{YY_25}, the deterministic characteristic
$z_t=E+(1-t)m_{\rm sc}(E+\ii0)$ cancels the leading scalar drift.
The remaining drift of a loop of length $p$ involves loops of
length $p+1$, and its quadratic variation involves still longer
loops. Yau and Yin retain the quadratic splitting terms to define
a deterministic family of \emph{primitive loops}. The equation at
each order then involves only that order and lower ones. Ward
identities give the cancellations needed to estimate these
approximations and compare them with the random loops
\cite[Lemma~3.6]{YY_25}.

Dubova, Yang, Yau and Yin~\cite[\S2.4 and Lemma~7.4]{DYYY25}
extended this approach to two dimensions. A key issue is the cost
of summing a local fluctuation over a region much larger than the
current diffusion length. For example, at time $s$ the diffusion length is $\ell_s$, but
the propagator to a later time $t$ can average over a square of
side $\ell_t\gg\ell_s$. Summing absolute values over this square
costs a factor of order $\ell_t^2$. Their estimate for
weighted sums of centered local polynomials in the resolvent entries
reduces this factor to $\ell_t\ell_s$, up to small losses. This gain
reflects the decay of correlations beyond distance $\ell_s$.

At smaller bandwidths even small powers of $N$ lost in these
estimates become prohibitive. We follow Lai and
Yang~\cite[\S\S2.1 and~2.4]{2D_Band} in estimating products of
resolvent blocks by their Schatten norms. For a block $X$ and
$2\le p<\infty$,
\[
 \Tr |X|^p\le \|X\|^{p-2}\|X\|_{\HS}^2 .
\]
Together with H\"older's inequality for traces, this allowed them to
close the evolution using the one-loop and alternating two-loop
observables. We retain the distinction between a bound on the
whole block and a bound on its action in one orbital direction.
For instance, in Section~\ref{column:pairs} we average
$n^{-1}\Tr (U_{ba}^*U_{ba})^2$ over pairs of squares, whereas the
column estimates test $U_{ba}e$ for each unit vector $e$.
The former controls the drift of the spatial form. The latter
detects concentration in a direction that a normalized trace may
miss. Here $U$ denotes the normalized block kernel and $n$ the
nominal group size of Definition~\ref{both:frame}.

\paragraph{The adaptive spectral shift.}
Theorem~1.5 of~\cite{2D_Band} gives a concrete obstruction to
continuing an entrywise approximation by the semicircle transform.
For the complex five-point profile, in the range
$(10+\log N)^{1/2}\le W\le(10+\log N)^{1-\varepsilon}$,
$0<\varepsilon<1/2$, the maximum of $\Im G_{ii}$ diverges in
probability at fixed bulk energy and height
$\exp(-W^{1-\varepsilon})$. This motivates allowing the imaginary
part of the spectral shift to vary from site to site.

A random scalar characteristic driven by the normalized trace
appears in von Soosten and Warzel~\cite[(1.5)]{10.1214/19-ECP278}.
For the local choice we adapt the construction of OpenAI for the
weak-disorder Anderson model in dimensions at least
three~\cite[\S\S1.3 and~4]{OpenAI2026AbsolutelyContinuous}.
There, revealing successive digits of the site potentials reduces
the remaining damping. The diagonal field is held fixed during a
stage and is updated by a self-consistency equation at its end.
We impose the equation continuously during the Brownian evolution.
For example, let $H_{\rm r}$ be the reference matrix at the current
time and $h$ the remaining variance parameter. In the complex case
with one group per site and identity frames the equation reads
\[
 G^{-1}=H_{\rm r}-E-h[\nu],\qquad
 \nu_a=M^{-1}\Tr G_{aa},\qquad [\nu]=\sum_a\nu_aP_a .
\]
As $h$ decreases, the centered Gaussian increment $\dd H_{\rm cen}$
satisfies $\dd H_{\rm cen}\,G\,\dd H_{\rm cen}=-[\nu]\,\dd h$.
Thus the explicit change of $h$ cancels the full covariance
contraction at the current state. The variation of $\nu$ itself
must still be estimated. Writing $y=\Im\nu$, we normalize the
resolvent by setting $C=[\sqrt{hy}]G[\sqrt{hy}]$. Then
$-\Im C^{-1}=I$ and hence $\Im C=C^*C=CC^*$. The general
construction in Section~\ref{both:flow} allows the remaining
variance to depend on the orbital direction.
In the real case the transpose term in
\eqref{eq:contraction} requires the additional matrix field
$\mathcal T_a=M^{-1}(G_s)_{aa}$ in \eqref{eq:adaptive}.

\paragraph{Fourth moments and spatial cancellation.}
Black, Drogin and Hern\'andez~\cite[\S\S1.1--1.2]{BDH2025}
use fourth powers of resolvent entries to control fluctuations
for the Anderson model with Gaussian disorder. Indeed, a derivative
of a resolvent entry in a site potential gives a product of two
entries. The Gaussian Poincar\'e inequality and Cauchy--Schwarz
then bound its variance in terms of the fourth powers of the two
rows. They use this concentration in a self-consistent equation
for the mean resolvent and derive an elliptic equation for averaged
squared entries. In our stochastic equations, the same product
occurs in the quadratic variation. In the real proof we propagate
the stronger block $\ell^{4/3}$ to $\ell^4$ estimate
\eqref{direct:columns}. Its exponents are useful because a block
diagonal perturbation with square-summable block norms maps
$\ell^4$ back to $\ell^{4/3}$. This allows us to remove the random
shift at the terminal height.

We also use the separation in~\cite[\S2]{OpenAI2026AbsolutelyContinuous}
between the product that governs the diagonal equation and the
one that governs spatial transport. In the complex case, write
$\tau=\Tr/n$ and use the measure $d$ of Definition~\ref{both:frame}.
The two kernels are
\[
 \mathcal Q(a,b)=\tau(U_{ab}U_{ba}),\qquad
 D_{ab}=\tau(U_{ab}U_{ab}^*).
\]
The first controls the linearized equation for the shift. For the
second, the two Ward identities in Lemma~\ref{both:ward} give
$\sum_b d_bD_{ab}=\sum_b d_bD_{ba}=1$. Consequently
$\mathcal L_{ab}=d_a\delta_{ab}-d_ad_bD_{ab}$ annihilates constants
on both sides, even though $D_{ab}$ and $D_{ba}$ may differ.

Here the averaging problem of~\cite{DYYY25} reappears when we
test a local change of $\mathcal L$ against functions varying on
a much larger scale. We use the vanishing row and column sums
to gain a spatial difference in each test. This is related to
the spatial regularization of
Erd\H{o}s and Riabov~\cite[\S\S4.2.2 and~5]{erdHos2025zigzag}.
Their zigzag strategy alternates a short characteristic flow with
a Green function comparison that removes the added Gaussian
component. In the flow step they subtract a locally anchored term
from a chain observable. The propagator then acts on a difference
of spatial profiles, gaining the ratio of the short and long
length scales. Here we can reserve the Gaussian variance at the
outset. The corresponding subtraction takes place in the spatial
form itself. For a localized variation $K$ with both marginals
zero and any anchor $x$,
\[
 f^\top K g
   =\sum_{a,b} K_{ab}(f_a-f_x)(g_b-g_x).
\]
Choosing $x$ near the support of $K$ makes both differences small
for slowly varying tests. Since the kernel can be asymmetric, we
transport the two tests separately as in Section~\ref{spa:main}.
The tests may depend on the future of the flow. To handle this
dependence, we first integrate the martingale against a family of
adapted spatial cutoffs and then use integration by parts on the
coefficients of the tests (Section~\ref{part-C-P-6}). This gives
the estimate \eqref{formula:C-P-140} simultaneously for all
admissible pairs of paths. In the real case the spatial form
\eqref{eq:flux} is self-adjoint and includes the matrix field.
The corresponding estimate is \eqref{eq:action}.

\paragraph{Local exceptions and the eigenvector count.}
The construction in~\cite[\S\S5--6]{OpenAI2026AbsolutelyContinuous}
allows a local trial to fail, uses auxiliary randomness on the
affected sites and later restores the true potentials by controlling
the subspace through which those sites affect the exterior.
In the complex proof we likewise separate the matrix used for
estimates from the matrix with the prescribed law. A change of
measure introduces a drift in the reference matrix. We bound the
resulting displacement in terms of the time integral of the squared
drift in \eqref{formula:C-D-286}. The projection in
\eqref{formula:C-D-289} splits this displacement into a part small
enough for the resolvent estimates and a signed correction whose
rank is bounded by the same integral up to a scale factor.
Chapter~\ref{ch:returns} adds these corrections back in groups.
The cancellation above holds for the full change of the spatial
form at each such step, as shown in \eqref{formula:C-R-551}.

The last step combines two ideas. In~\cite[\S9]{OpenAI2026AbsolutelyContinuous}
a narrow spectral projection isolates an error whose contribution
is bounded by its rank. For the one-dimensional block Anderson
model, Yin~\cite[Theorem~2.2 and Lemma~4.2]{Yin2026BlockAnderson}
uses Poisson smoothing to bound the total mass of large spectral
atoms by integrating resolvent moments over deterministic energies. Each
eigenvector with half its mass on a short interval contributes a
definite amount to this sum, which bounds the expected number of
such eigenvectors.

Here the exceptional subspace comes from the remaining signed
difference $D_*$. At energy $E$ put
$A_E=\eta((H-E)^2+\eta^2)^{-1/2}$ and let $P_*$ project onto
$\operatorname{ran}(A_ED_*)$. Then $(I-P_*)A_ED_*=0$ and
$\rank P_*\le\rank D_*$. Using the final Gaussian increment, we
bound the largest diagonal entry of $A_E(I-P_*)A_E$. Minimizing
this quantity over projections of rank at most $r_*$ gives the
number $k_E$ in \eqref{complex:minimum}. Since $k_E$ depends only
on $H$, we can take a union bound over energies even though the
reference matrix is constructed separately at each energy.

Let $P$ be a minimizer and assign each bulk eigenvalue to a grid
point $E$ within distance $\eta$. For the indices $j$ assigned to
$E$ and any set $S$ of scalar coordinates, \eqref{complex:projection}
and orthonormality give
\[
 \|P_S\psi_j\|^2\le 4|S|k_E+4\|P\psi_j\|^2,\qquad
 \sum_{j\ {\rm assigned\ to}\ E}\|P\psi_j\|^2\le\rank P .
\]
Thus the rank contributes only once per window, even when each
eigenvector chooses its own set $S$. Since the diagonal estimate
holds with high probability, so does the resulting bound on the
number of exceptional eigenvectors. Widening the
window by a factor $R$ reduces the number of windows by that
factor at the cost of $R^2$ in the diagonal bound
\eqref{complex:widen}. This gives the tradeoff in
\eqref{complex:tradeoff}.

For the stochastic calculus used below, see
\cite[Chapters~3--5]{TehranchiStochasticCalculus}. We work in finite
dimensions and localize the stochastic differential equations at
exit times.

\subsection{What determines the two scales}
In the real case the GOE covariance acts on a scalar and a matrix
at each site. Retaining both gives an exact cancellation in the
resolvent equation. The flow ends with the prescribed matrix at the
chosen positive spectral height. Its effective dimension at that
time is comparable to $\min(M,N\eta)$. The simultaneous column
tests cost a logarithm of $N$, which explains the two thresholds
$M,N\eta\gtrsim\log N$. Chapter~\ref{sec:noise} proves the real
theorem. Lemma~\ref{direct:continuation} isolates the only estimates
needed between the initial and terminal resolvents.
Chapter~\ref{ch:continuation} proves this lemma.

For the complex problem, a union of column failures of size
$e^{-bM}$ is too expensive when $\log V$ has order $M^2$.
The transpose identity used to obtain a self-adjoint spatial operator
in the real proof also fails. We use two transports and a second,
reference matrix. The matrix with the prescribed marginal receives
centered innovations. Additional controls act on the reference.
Their difference is repeatedly reduced to low rank, transported for a
bounded number of cohort intervals and returned with its sign.
The spatial drift has size $O_*(1/n^2)$ with $n=M/k$ and $k$ fixed.
This permits time of order $M^2$. The remaining rank controls the
sum of the errors $e_j$ in \eqref{complex:strong}.

\subsection{Organization of the paper}\label{intro:organization}
The real proof occupies Chapters~\ref{sec:noise} and~\ref{ch:continuation}.
The first derives Theorem~\ref{thm:real} from the continuation estimate
in Lemma~\ref{direct:continuation}. The second proves that lemma by
controlling the columns and spatial energy up to the first possible
failure of the bounds.

Chapter~\ref{ch:framework} introduces the moving frames, constructs the
initial data and establishes the deterministic transport estimates.
Chapter~\ref{p:C-J} assembles the proof for the complex ensemble.
It specifies when each estimate is needed and gives the order in which
the stopping conditions are removed. The proofs of those estimates
follow in Chapters~\ref{p:C-L}--\ref{ch:returns}. We first construct the
coupling and control the change of measure. We then estimate the spatial
form and individual columns, bound the ranks of the corrections and
show how to return the signed discrepancies to the reference matrix.

Chapter~\ref{shr:main} compares spectral windows before and after the
last Gaussian increment, proves Theorem~\ref{thm:complex} and interprets
both results as lower bounds on localization lengths.
\ifAlternatives
Chapters~\ref{ch:real-frames} and~\ref{ch:real-directions} give
an alternative real proof. They use the moving frames to control
directions at fixed energy and a finite induction to pass to narrower
spectral windows.
\fi

\chapter{The real ensemble at positive spectral height}\label{sec:noise}
We prove Theorem~\ref{thm:real} using one block per site at
positive spectral height. Its main estimate is a bound
from block $\ell^{4/3}$ to block $\ell^4$. It permits the removal of
the random shift by one inverse and controls the mass of an entire
spectral subspace.

The entrance in Section~\ref{sec:start} allows either diagonal
variance. The scalar row sum $1+(\chi-1)S_{aa}/M$ may vary with $a$.
Its correction appears only in the trial equation at time zero.
Afterwards the stochastic equations use the same GOE increments for
both conventions. We isolate the estimates needed at the terminal
height in Lemma~\ref{direct:continuation} and prove them in
Chapter~\ref{ch:continuation}.

Write $\T=\mathcal X$, $[a]$ for the coordinates at $a$, $P_a$ for
their projection and $E_a=P_a/M$. Use the periodic $\ell^1$ distance
and write $a\sim b$ for nearest neighbors. The symbols $\|\cdot\|$,
$\|\cdot\|_{\HS}$ and $\|\cdot\|_{\max}$ on matrices denote the operator,
Hilbert--Schmidt and largest entry norms. Let $G(z)=(H-z)^{-1}$ and
let $m=m_{\rm sc}(z)$ be the root of $m+m^{-1}=-z$ in $\C_+$.
At fixed $z$, high probability means failure at most $N^{-D'}$ for
a prescribed $D'>0$, increasing the lower bounds on $M/\log N$ and
$N\eta/\log N$ as necessary. All estimates are uniform on $I'$.

\section{The adaptive resolvent and its initial data}\label{real:initial}
\subsection{The covariance and two resolvent products}\label{sec:form}
Fix $z=E+\ii\eta$, $E\in I'$, $0<\eta\le1$. Then
\begin{equation}\label{eq:flow-match}
 h_\eta:=\frac{\eta}{\Im m}=|m|^{-2}-1,\qquad
 z-h_\eta m\in\R,\qquad \Im m\asymp1 .
\end{equation}
Fix $\vartheta=\sigma_0/4$. Take independent GOE Brownian motions
in the diagonal blocks, with
\[
 \E(\mathcal W_t)_{ij}(\mathcal W_t)_{kl}
 =\frac{t}{M}(\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}),
 \qquad i,j,k,l\in[a].
\]
Subtract their time-$\vartheta$ variances from those of $H$ to obtain
the independent Gaussian entrance $H_0$. The remaining diagonal
variance $(\chi S_{aa}-2\vartheta)/M$ is positive for both choices of
$\chi$. Set
\[
 h_{\rm in}=h_\eta+\vartheta,\qquad h=h_{\rm in}e^{-s},\qquad
 H_s=H_0+\mathcal W_{h_{\rm in}-h},\qquad
 0\le s\le s_\eta=\log\frac{h_{\rm in}}{h_\eta}.
\]
Thus $-\dd h=h\,\dd s$ and $H_{s_\eta}$ has precisely the native
law. We write $H=H_{s_\eta}$ on this space.

Write $A_{ab}=P_aAP_b$, $[f]=\sum_a f_aP_a$, and identify a field
of matrices $T=(T_a)$ with its block diagonal matrix.
On the real Hilbert space
\[
 \bbX=\bigoplus_{a\in\T}\big(\R\oplus\operatorname{Herm}(W^2)\big),
 \qquad \|(f,T)\|_2^2=\sum_a(|f_a|^2+\|T_a\|_{\HS}^2)
\]
and its complexification define
\[
 \jj(f,T)=[f]+T,\qquad
 (\jj^*A)_a=\big(\Tr P_aA,A_{aa}\big).
\]
For a block field, $[f]$ multiplies both components by $f$.
The two terms of the GOE covariance have the factorization
\begin{equation}\label{eq:contraction}
 \dd H_s A\,\dd H_s
 =\frac{h}{W^2}\jj\jj^*(A^\top)\,\dd s
 =\frac h{W^2}\bigoplus_a\big((\Tr P_aA)\mathrm I+A_{aa}^\top\big)\,\dd s .
\end{equation}
On the branch with $G_s^\top=G_s$ and $\Im G_s>0$, solve
\begin{equation}\label{eq:adaptive}
 G_s=\big(H_s-z+h_\eta m-h\jj(\nu,\mathcal T)\big)^{-1},
 \qquad (\nu,\mathcal T)=W^{-2}\jj^*G_s .
\end{equation}
Then $\nu_a=\Tr G_sE_a$, $\mathcal T_a=(G_s)_{aa}/W^2$ and
\[
 \dd H_s G_s\,\dd H_s+\jj(\nu,\mathcal T)\,\dd h=0,\qquad
 G(z)^{-1}-G_{s_\eta}^{-1}=h_\eta\jj(\nu(s_\eta)-m\one,\mathcal T(s_\eta)).
\]
Put $y_a=\Im\nu_a$ and $Y_a=\Im\mathcal T_a$. The matrices $Y_a$
are real symmetric and positive definite with $\Tr Y_a=y_a$.

Consider the two operators
\begin{equation}\label{eq:full-kernels}
 \QQ u=\frac h{W^2}\jj^*(G_s\jj(u)G_s),\qquad
 \KK u=\frac h{W^2}\jj^*\big((G_s\jj(u)G_s^*)^\top\big).
\end{equation}
We take $\QQ$ on pairs with complex symmetric matrix components.
It is the derivative of the map $(\nu,\mathcal T)\mapsto W^{-2}\jj^*G_s$ in \eqref{eq:adaptive}.
The solution is locally smooth in $(H_s,h)$ wherever $\mathrm I-\QQ$
is invertible. The scalar parts of $\QQ$ and $\KK$ on $(f,0)$ have matrices
\[
 Q_{ab}=\frac h{W^2}\Tr(P_aG_sP_bG_s),\qquad
 \cP_{ab}=\frac h{W^2}\|P_aG_sP_b\|_{\HS}^2 .
\]
Both are symmetric.

\begin{lemma}\label{lem:full-contraction}
On $\bbX$ the operator $\KK$ is self-adjoint, $\|\KK\|=1$ and
$\KK(y,Y)=(y,Y)$.
\end{lemma}
\begin{proof}
Since $G_s^\top=G_s$, for Hermitian matrices $A,D$ we have
\[
 \Tr A(G_sDG_s^*)^\top=\Tr D(G_sAG_s^*)^\top,\qquad
 \Im G_s=hG_s\jj(y,Y)G_s^*=(\Im G_s)^\top .
\]
These identities give self-adjointness and the fixed vector.
Order pairs by componentwise positivity. The operator $\KK$ preserves
this order, and $e=(y,Y)$ is strictly positive. For an eigenvector
$u\in\bbX$ choose the least $t$ with $-te\le u\le te$.
Then $-te\le\KK u\le te$, so the eigenvalue has modulus at most one.
\end{proof}

\subsection{Normalization and energy}

Set
\[
 \ell=e^{s/2}\wedge L,\qquad
 \mathsf R_s=[\sqrt{hy}],\qquad C=\mathsf R_s G_s\mathsf R_s,\qquad
 D_a^0=Y_a/y_a,\qquad B=\mathrm I+\bigoplus_aD_a^0.
\]
Since $\Tr D_a^0=1$ and $-\Im C^{-1}=B$, we have
\begin{align}
 \mathrm I\le B\le2\mathrm I,\qquad
 \Im C&=C^*BC=CBC^*,\qquad \|C\|^2\le\|\Im C\|\le\|C\|,\label{eq:ward}\\
 \Tr P_a\Im C&=W^2 h y_a^2=M_s c_a,\qquad
 c_a=\frac{y_a^2}{\ell^2},\qquad
 M_s=W^2 h\ell^2=\min\{W^2 h_{\rm in},Nh\}.\label{eq:scales}
\end{align}
In particular
\[
 r_a:=\|D_a^0\|=\frac{\|P_a(\Im C)P_a\|}{M_s c_a}\le1,\qquad
 \|P_a C\|^2=\|C P_a\|^2\le M_s c_a r_a .
\]
Use $\langle f,g\rangle_c=\sum_a c_a\bar f_a g_a$,
$\|f\|_c^2=\langle f,f\rangle_c$ and
$\|f\|_{p,c}^p=\sum_a c_a|f_a|^p$ for scalar fields. By \eqref{eq:ward},
\begin{equation}\label{eq:pair}
 P=[y]^{-1}\cP[y],\quad P_{ab}=\frac{\|C_{ab}\|_{\HS}^2}{M_s c_a},
 \qquad c_aP_{ab}=c_bP_{ba},\qquad \sum_bP_{ab}\le1.
\end{equation}
Thus $P=P^*$ on $L^2(c)$ and $\|P\|_{L^2(c)\to L^2(c)}=\|\cP\|\le1$.

Write $\UU(f,Z)=(yf,Yf+Z)$, where $(Yf)_a=Y_af_a$, and set
\begin{align}
 \Gamma&=e^{-s}\UU^*\UU,\qquad
 \Gamma^\circ=e^{-s}[y^2]=\frac{M_s}{M_0}[c],\qquad
 \mathsf D_s=e^{-s/2}\diag([y],\mathrm I),\label{eq:metric}\\
 \cJ&=e^{-s}\UU^*(\mathrm I-\KK)\UU,\qquad
 0\le\cJ\le2\Gamma,\qquad \cJ(\one,0)=0 .\label{eq:flux}
\end{align}
The last two assertions follow from Lemma~\ref{lem:full-contraction}.
For a positive operator $T$ write $\|w\|_T^2=\langle w,Tw\rangle$.
Since $\|Y_a\|_{\HS}\le y_a$,
\[
 \|f\|_{\Gamma^\circ}^2\le\|(f,Z)\|_\Gamma^2
 =\|f\|_{\Gamma^\circ}^2+e^{-s}\|Yf+Z\|_2^2
 \asymp\|\mathsf D_s(f,Z)\|_2^2 .
\]
We compare $\cJ$ with the lattice energy
\[
 \cE(f)=\sum_{a\sim b}|f_a-f_b|^2,\qquad
 \cE_+(f,Z)=\cE(f)+\|Z\|_2^2 ,
\]
where each edge is counted once.

\subsection{The initial resolvent}\label{sec:start}

Assume from now on that $M_{s_\eta}\ge b_{D'}\log N$ with $b_{D'}$
sufficiently large. By \eqref{eq:scales}, $M=W^2\gtrsim b_{D'}\log N$.

\begin{proposition}\label{prop:initial}
With high probability \eqref{eq:adaptive} has a unique initial
solution near $(m\one,0)$ in the scalar maximum norm and the matrix
operator norm. At this solution $\|\mathcal T(0)\|\lesssim W^{-2}$ and
\begin{gather}
 \max_a|\nu_a-m|\lesssim_{D'}\frac{\sqrt{\log N}}W,\qquad
 \|G_0^{-1}\|\lesssim1,\qquad
 \|P_aG_0P_b\|\lesssim e^{-c|a-b|},\label{eq:init}\\
 \max_{i,j}|(G_0)_{ij}-m\delta_{ij}|\lesssim_{D'}\frac{\sqrt{\log N}}W,
 \label{eq:initial-entry}\\
 \|\QQ(0)\|\le q_0<1,\qquad
 \langle(f,Z),\cJ_0(f,Z)\rangle\asymp\cE_+(f,Z)
 \label{eq:sector}
\end{gather}
for all $a,b\in\T$ and $(f,Z)\in\bbX$. The constants in
\eqref{eq:sector}, including $q_0$ and the lower bound $b_0>0$
in the form comparison, are independent of $D'$.
\end{proposition}

\begin{proof}
Set $h=h_{\rm in}\asymp1$ and $\epsilon=C_{D'}\sqrt{\log N}/W$.
For $i\in[a]$, $j\in[b]$, the reduced scalar variances are
\[
 S^{(0)}_{ij}=\E |(H_0)_{ij}|^2
 =\frac{S_{ab}-\vartheta\delta_{ab}}M
  +\delta_{ij}\frac{(\chi-1)S_{aa}-\vartheta}M .
\]
In particular for either diagonal convention, uniformly in $i$,
\[
 \sum_j S^{(0)}_{ij}
 =1-\vartheta+\frac{(\chi-1)S_{aa}-\vartheta}{M}
 \le 1-\vartheta/2
\]
for large $M$. The $O(M^{-1})$ correction will enter only the
approximate scalar equation.

\emph{Gaussian column estimates.}
For real unit vectors $u,v$ the squared coefficients of the independent
entries in $u^\top H_0 v$ sum to at most two, so its variance is
$O(M^{-1})$. A $1/4$-net in each real block sphere has at most $9^M$
points by volume comparison, and approximating the two vectors costs
at most half the block norm. Hence
\[
 \PP(\|P_a H_0 P_b\|>2t)\le 2\cdot9^{2M}e^{-cMt^2}.
\]
Taking $t$ large, summing over bonds and using the finite range, we
obtain $\|H_0\|\le\max_a\sum_b\|P_a H_0 P_b\|\lesssim1$ with high probability.

Condition on the minor deleting $i$ and put $x=((H_0)_{ji})_{j\ne i}$.
For any $A,v$ fixed under this conditioning and of bounded norm,
except with conditional probability $O(e^{-cM\epsilon^2})$,
\begin{equation}\label{eq:initial-column}
 |(H_0)_{ii}|+|x^\top v|+
 \Big|x^\top A x-\sum_{j\ne i}S^{(0)}_{ij}A_{jj}\Big|\lesssim\epsilon .
\end{equation}
Indeed the first two bounds follow from the Gaussian tails. For the
last take real and imaginary parts separately and symmetrize $A$.
Write $\Sigma=\diag(S^{(0)}_{ij})_{j\ne i}$. The eigenvalues $\lambda_j$
of $\Sigma^{1/2}A\Sigma^{1/2}$ satisfy
$\max_j|\lambda_j|\lesssim M^{-1}$ and
$\sum_j\lambda_j^2\le\|\Sigma\|\|A\|^2\Tr\Sigma\lesssim M^{-1}$.
With $\E_i$ denoting conditional expectation, for $|t|\le cM$ we get
\[
 \log\E_i e^{t(x^\top A x-\Tr\Sigma A)}
 =\tfrac12\sum_j\big(-2t\lambda_j-\log(1-2t\lambda_j)\big)
 \le Ct^2/M .
\]
Use $t=\pm cM\epsilon$. There are $O(N^2)$ tests below. Choose
$C_{D'}$ large and then $b_{D'}$ large so all hold with high probability
and $\epsilon$ is sufficiently small.

\emph{The trial inverse.}
For $u=(w,T)$ with $T^\top=T$ let
\[
 A(u)=(H_0-z+h_\eta m-h\jj(u))^{-1},\qquad
 F(u)=M^{-1}\jj^*A(u),\qquad u_*=(m\one,0).
\]
Write $\mathcal G=A(u_*)=(H_0-z-\vartheta m)^{-1}$, $g_i=\mathcal G_{ii}$
and $R$ for the resolvent of the minor at the same parameter.
Both norms are at most $(h\Im m)^{-1}\lesssim1$, and
$\Im\mathcal G=h(\Im m)\mathcal G^*\mathcal G\gtrsim\mathrm I$
since $\|\mathcal G^{-1}\|\lesssim1$.
Use \eqref{eq:initial-column} with $A=R,RP_a$ and $v=Re_j$, restricting
$P_a$ to the minor. In the weighted sums replacing $R_{jj}$ by $g_j$
and restoring $j=i$ costs $O(M^{-1})$ since
$R_{jj}=g_j-\mathcal G_{ij}^2/g_i$ and
$\sum_j|\mathcal G_{ij}|^2\lesssim1$.
Schur complementation gives
\begin{equation}\label{eq:schur}
 g_i^{-1}=-z-\vartheta m-(S^{(0)}g)_i+O(\epsilon),\qquad
 \mathcal G_{ij}=-g_i x^\top Re_j=O(\epsilon)\quad(j\ne i).
\end{equation}
Subtracting $m^{-1}=-z-m$ leaves an error
$O(\epsilon+M^{-1})=O(\epsilon)$ in the inverse equation for the
difference. By Cauchy--Schwarz, $|m|\le1$ and
$\Im g_i=|g_i|^2(h\Im m+(S^{(0)}\Im g)_i+O(\epsilon))$,
\[
 d:=\max_i\frac{|g_i-m|}{\sqrt{\Im g_i}}
 \le C\epsilon+\max_i
 \frac{|g_i|\sqrt{(1-\vartheta/2)(S^{(0)}\Im g)_i}}{\sqrt{\Im g_i}}\,d
 \le C\epsilon+\sqrt{1-\vartheta/2}\,d .
\]
Here the positive term $h\Im m$ absorbs the error in the imaginary
part. Thus $g_i=m+O(\epsilon)$.

\emph{Strict contraction from one diagonal block.}
For $i\in[a]$ the same row formula yields
\[
 (\mathcal G P_a H_0)_{ii}=g_i((H_0)_{ii}-x^\top RP_a x)
 =-m^2\sum_{j\in[a]}S^{(0)}_{ij}+O(\epsilon).
\]
Put $s_{aa}=M^{-1}\sum_{i,j\in[a]}S^{(0)}_{ij}
=S_{aa}-\vartheta+O(M^{-1})\gtrsim1$ and
$Z_a=P_a(H_0+s_{aa}m\mathrm I)P_a$. Then
\[
 M^{-1}\Tr\mathcal G Z_a=O(\epsilon),\qquad
 M^{-1}\Tr\mathcal G^* Z_a=s_{aa}\bar m(m-\bar m)+O(\epsilon).
\]
Let $Q(u)$ be the scalar block of $F'(u)$. By the Ward identity,
\[
 \frac{\Tr E_a\Im\mathcal G}{\Im m}-\sum_b|Q(u_*)_{ab}|
 =\frac{h}{2M}\sum_b\min_{|\lambda|=1}
 \|P_a(\mathcal G-\lambda\mathcal G^*)P_b\|_{\HS}^2 .
\]
Indeed the two block norms in the square agree by symmetry and the
cross term after optimization is $2|\Tr P_a\mathcal G P_b\mathcal G|$.
The first term on the left is $1+O(\epsilon)$. For $b=a$ the trace
estimates and $\|Z_a\|_{\HS}\lesssim W$ yield, uniformly in $|\lambda|=1$,
\[
 \|P_a(\mathcal G-\lambda\mathcal G^*)P_a\|_{\HS}
 \ge\frac{|\Tr\big((\mathcal G-\lambda\mathcal G^*)Z_a\big)|}{\|Z_a\|_{\HS}}
 \gtrsim W .
\]
Thus $\max_a\sum_b|Q(u_*)_{ab}|\le1-c$.

\emph{The fixed point.}
For $\|w-m\one\|_\infty+\|T\|\le\delta$ with $\delta$ small,
$\|A(u)\|+\|A(u)^{-1}\|\lesssim1$ and $\|A(u)-\mathcal G\|\lesssim\delta$.
Conjugating by $D_b=[e^{\alpha|\cdot-b|}]$ gives
\[
 \|D_b A(u)^{-1}D_b^{-1}-A(u)^{-1}\|
 \le\max_a\sum_d(e^{\alpha|a-d|}-1)\|P_a H_0 P_d\|\lesssim\alpha.
\]
Thus $\|A(u)_{ab}\|\lesssim e^{-\alpha|a-b|}$ by a Neumann series for
fixed small $\alpha>0$.

Use the Hilbert norm on each pair and put
$\|u\|_{\infty,2}=\max_a(|w_a|^2+\|T_a\|_{\HS}^2)^{1/2}$.
In $F'(u)=\frac hM\jj^*(A(u)\jj(\cdot)A(u))$, the scalar
inclusion and trace have norm $W$ relative to the Hilbert--Schmidt
norm, and the matrix inclusion and compression have norm one. Thus
\[
 \|F'(u)_{ab}\|\le |Q(u)_{ab}|+\frac CW\|A(u)_{ab}\|^2
 \le |Q(u_*)_{ab}|+C(\delta+W^{-1})e^{-\alpha|a-b|}.
\]
Here $A(u)^\top=A(u)$, and in the scalar difference one factor costs
$O(\delta)$ while the other gives exponential decay.
The right side is symmetric with row sums at most $q_0<1$ for small
$\delta$. By Schur's test $\|F'(u)\|\le q_0$ on the Hilbert sum.
In the maximum of the pair norms,
\[
 \|F(u)-u_*\|_{\infty,2}\le q_0\|u-u_*\|_{\infty,2}
 +\|F(u_*)-u_*\|_{\infty,2}
 \le q_0\|u-u_*\|_{\infty,2}+C(\epsilon+W^{-1}).
\]
For small $\epsilon$ the map $F$ is a contraction of the closed ball of
radius $\delta/2$ about $u_*$. Its fixed point differs from $u_*$
by $O(\epsilon)$ and satisfies $\|\mathcal T\|\lesssim M^{-1}$.
The same contraction bound for differences proves uniqueness
throughout the original neighborhood.
At the solution $F'(u)=\QQ(0)$ and $\|G_0-\mathcal G\|\lesssim\epsilon$.
This proves \eqref{eq:init}, \eqref{eq:initial-entry} and the first
bound in \eqref{eq:sector}.

\emph{The initial form.}
Write $\mathcal Y=[y]+\bigoplus_a Y_a\asymp\mathrm I$, $D=[f]$ and
$[D,A]=DA-AD$. Since $\cJ_0(\one,0)=0$ and $\mathcal Y^\top=\mathcal Y$,
\begin{align*}
 \langle(f,0),\cJ_0(f,0)\rangle
 &=\frac{h}{2M}\|\mathcal Y^{1/2}[D,G_0]\mathcal Y^{1/2}\|_{\HS}^2\\
 &\asymp\frac1M\|[D,H_0]\|_{\HS}^2\\
 &=\frac1M\sum_{a,b}|f_a-f_b|^2\|P_a H_0 P_b\|_{\HS}^2
 \asymp\cE(f).
\end{align*}
Indeed $[D,G_0]=-G_0[D,H_0]G_0$ and both $G_0$ and $G_0^{-1}$ are
bounded. For $a\sim b$, \eqref{eq:initial-column} with $A=P_b$ gives
$\sum_{j\in[b]} (H_0)_{ij}^2=S_{ab}+O(\epsilon)\ge \sigma_0-O(\epsilon)$
for $i\in[a]$.
For the upper bound use $\|P_a H_0 P_b\|_{\HS}\lesssim W$, finite range
and $\sum_a|f_{a+d}-f_a|^2\le |d|^2\cE(f)$ by Cauchy--Schwarz along
translates of a shortest path.

The matrix block of $\cJ_0$ differs from the identity by at most
$h\|G_0\|^2/M$ in operator norm. By $\KK(y,Y)=(y,Y)$ the mixed term is
\[
 \langle(0,Z),\cJ_0(f,0)\rangle
 =\frac hM\Tr Z\big([D,G_0]\mathcal Y G_0^*\big)^\top .
\]
Its modulus is at most $CW^{-1}\|Z\|_2\sqrt{\cE(f)}$.
Absorbing this term proves \eqref{eq:sector}.
\end{proof}

\section{Resolvent comparison and eigenvector bounds}\label{real:terminal}
\subsection{The continuation estimate}\label{direct:input}

For a vector $v$, a scalar field $d$ and a cell $B$ of sites, use
\[
 \|v\|_{p,c}^p=\sum_a c_a\left(\frac{\|P_a v\|}{\sqrt{c_a}}\right)^p,
 \qquad \|d\|_c^2=\sum_a c_a|d_a|^2,\qquad P_B=\sum_{a\in B}P_a .
\]
For each integer $0\le j<s_\eta$ put $J_j=[j,(j+1)\wedge s_\eta]$.
Partition each coordinate on $J_j$ into intervals of lengths comparable
to $\ell(j)$ and at most $\ell(j)$. The resulting rectangular cells
have side lengths comparable to $\ell(s)$ throughout $J_j$.
For any rectangle $B$, including a singleton, put
$\rho_{ab}=|a-b|/\ell$ and $\rho(a,B)=\min_{b\in B}\rho_{ab}$.
Fix $k>2$, then choose $\theta>0$ sufficiently small. For $J\ge1$ define
\begin{equation}\label{eq:weight}
 w(t)=(1+u)^ke^u,\qquad u=(\theta t-J)_+,\qquad
 \mathsf w_a=w(\rho(a,B)).
\end{equation}
For $B=\{o\}$ write $w_o(a)=w(\rho_{ao})$. For large $J$ this
weight is one throughout the cell containing $o$.
Write $R_i=\Im(G_s)_{ii}$ and $\epsilon_s^2=(\log N)/M_s$.

\begin{lemma}[Continuation from the Gaussian entrance]\label{direct:continuation}
Suppose $M_{s_\eta}\ge b_{D'}\log N$. Outside an event of probability
at most
\begin{equation}\label{direct:fail}
 C N^{-D'}+CN(1+\log N)\exp(-M_{s_\eta}/A^2),
\end{equation}
the branch from Proposition~\ref{prop:initial} continues through $s_\eta$.
Here $A$ is fixed independently of $N$. At all times on this
event of success, with the partition from the left at a switching time,
\begin{align}
 \|Cx\|_{4,c}&\lesssim_*\Big(\sum_B\|P_Bx\|_{4/3,c}^4\Big)^{1/4},
 &\|[w_o]\mathsf R_s G_se_i\|_{4,c}&\lesssim_*\sqrt{R_i}
       \quad(i\in[o]),\label{direct:columns}\\
 \sum_a\frac{c_a}{w_o(a)^2}\,
 \frac{|\nu_a-m|^2+\|\mathcal T_a\|_{\HS}^2}{y_a^2}
 &\lesssim_{*,D'}\epsilon_s^2
 &&(o\in\T).\label{direct:fields}
\end{align}
For $\mathfrak z=R_i$ or $\mathfrak z=R_i+R_j+\ii X$ with
$X=\Re(G_s)_{ij}$ or $\Im(G_s)_{ij}$, use the principal logarithm.
For $0\le v\le s\le s_\eta$,
\begin{equation}\label{direct:time}
 |\log\mathfrak z_s-\log\mathfrak z_v|
 \lesssim_{*,D'}\epsilon_0\sqrt{\log(\ell(s)/\ell(v))}+\epsilon_s .
\end{equation}
\end{lemma}

\begin{proof}
Start the independent GOE increments at the entrance of
Proposition~\ref{prop:initial}. Equations \eqref{eq:ito} and
\eqref{eq:linear-field} show that both noise and drift depend on
the current inverse and the covariance \eqref{eq:contraction}.
The height derivative cancels the bare quadratic term by
\eqref{eq:adaptive}, so the row correction from the entrance never
enters the drift. In \eqref{eq:block-probe} we use
$\|P_b/W\|_{\HS}^2=M/W^2=1$. No integrality of $W$ is needed.

The stopping argument of Chapter~\ref{ch:continuation}
closes in \eqref{eq:continued} by the spatial bound
\eqref{eq:action} and the column tail \eqref{eq:tails}.
On this event take $T=C$, $\mu=1$ in \eqref{eq:cell}.
For $\Xi=e_i$, \eqref{eq:direction-def} gives
$x_+=\mathsf R_sG_se_i/\sqrt{R_i}$. Equations
\eqref{eq:probe}--\eqref{eq:stops} bound its weighted fourth
moment by $J/4$. This proves \eqref{direct:columns}.
Square \eqref{eq:local-mass} and drop $r_a^2$ to obtain
\eqref{direct:fields}. Finally \eqref{eq:time} gives
\eqref{direct:time}. The starred constants depend on the fixed
stopping thresholds.
\end{proof}

\subsection{From the adaptive resolvent to real eigenvectors}\label{sec:ordinary}

\begin{proposition}[Entrywise and block estimates]\label{prop:ordinary-upper}
In the real ensemble, for each $D>0$ there are constants $b_D,C_D$
such that if $M\ge b_D\log N$, then with probability at least $1-N^{-D}$,
simultaneously for $E\in I$ and $b_D(\log N)/N\le\eta\le1$,
\begin{equation}\label{eq:ordinary}
 \begin{aligned}
 &\log\big(1+\|G(z)-m\mathrm I\|_{\max}\big)
  +\max_i\left|\log\frac{\Im G_{ii}(z)}{\Im m}\right|\\
 &\hspace{2em}\le C_D\left(
   \sqrt{\frac{\log N\,(1+\log(1/\eta))}{M}}
     +\sqrt{\frac{\log N}{N\eta}}\right).
 \end{aligned}
\end{equation}
On the same event, for all such $z$ and all $f\in\C^N$,
\begin{equation}\label{direct:uniform}
 \sum_a\|P_a G(z)f\|^4
 \le C_D\,\frac{\eta+V^{-1}}{\eta^4}\,\|f\|^4 .
\end{equation}
In fact, put $|f|_p=(\sum_a\|P_a f\|^p)^{1/p}$ and
$\ell_\eta=(\eta+V^{-1})^{-1/2}$. For any partition into rectangular
cells $B$ of side lengths comparable to $\ell_\eta$ with fixed
comparison constants, one has
\begin{equation}\label{direct:cell-input}
 \eta\ell_\eta |G(z)f|_4
 \le C_D\Big(\sum_B |P_B f|_{4/3}^4\Big)^{1/4}
 \le C_D |f|_{4/3}.
\end{equation}
Both block estimates also hold with $G(z)$ replaced by $(H+U-z)^{-1}$
for every Hermitian $U=\bigoplus_a U_a$ satisfying
\begin{equation}\label{direct:small-potential}
 u_{\rm loc}(U):=\max_{B}\Big(\sum_{a\in B}\|U_a\|^2\Big)^{1/2}
             \le c_D\eta\ell_\eta .
\end{equation}
The maximum uses the chosen partition. The constants in the
partition estimates may also depend on the fixed side-length bounds.
The estimates are simultaneous in $U$ on the same event.
\end{proposition}

\begin{proof}
\emph{Size of the fluctuations.}
Fix $z$ in the indicated domain.
By \eqref{eq:flow-match}, $h_\eta\asymp\eta$, $h_{\rm in}\asymp1$ and
$s_\eta\asymp 1+\log(1/\eta)$. Set $s_\ast=s_\eta\wedge(2\log L)$.
By \eqref{eq:scales},
\[
 \epsilon_s^2=\max\left\{\frac{\log N}{M h_{\rm in}},
                         \frac{\log N}{Nh(s)}\right\}
              =\epsilon_0^2 e^{(s-2\log L)_+}.
\]
Consequently
\begin{equation}\label{eq:size}
 \begin{aligned}
 \epsilon_{s_\eta}^2&\asymp\frac{\log N}{M}+\frac{\log N}{N\eta},\\
 u_\eta^2:=\epsilon_0^2+\int_0^{s_\eta}\epsilon_s^2\,\dd s
 &=\epsilon_{s_\eta}^2+s_\ast\epsilon_0^2
 \asymp\frac{\log N\,(1+\log(1/\eta))}{M}+\frac{\log N}{N\eta}.
 \end{aligned}
\end{equation}
For the last comparison the maximum is comparable to the sum, and
$\int_0^{s_\eta}h(s)^{-1}\,\dd s=h_\eta^{-1}-h_{\rm in}^{-1}\asymp\eta^{-1}$.
Write $\Omega$ for the success event in Lemma~\ref{direct:continuation}
with failure exponent $D'=D+5$.
Enlarge the lower threshold $b_D$ in the proposition so that
$M_{s_\eta}=\min\{M h_{\rm in},Nh_\eta\}$ meets the requirement of
\eqref{direct:fail}, $\PP(\Omega^c)\lesssim N^{-D-4}$ and
$\epsilon_{s_\eta}$ is as small as needed below.

On $\Omega$, taking $v=0$ in \eqref{direct:time} gives
$|\mathfrak z_s-\mathfrak z_0|\le |\mathfrak z_0|(e^{C_Du_\eta}-1)$
for each of the indicated processes. Their initial values are
bounded by \eqref{eq:initial-entry}, and $R_i(0)=\Im m+O_D(\epsilon_0)$
with $\Im m\gtrsim1$. Taking the imaginary parts of
$R_i+R_j+\ii X_s$ controls both components of each entry. Hence for
$0\le s\le s_\eta$,
\begin{equation}\label{eq:incr}
 \max_i\left|\log\frac{R_i(s)}{\Im m}\right|
 +\log\big(1+\|G_s-m\mathrm I\|_{\max}\big)
 \lesssim_D u_\eta .
\end{equation}

\emph{Removing the feedback.}
Evaluate the flow variables at $s_\eta$. Define a block diagonal matrix
$\mathfrak d$ and a scalar field $d$ by
\[
 \mathfrak d_a=\frac{(\nu_a-m)\mathrm I+\mathcal T_a}{y_a},
 \qquad d_a=\|\mathfrak d_a\|,\qquad
 G(z)^{-1}=G_{s_\eta}^{-1}+\mathsf R_{s_\eta}\mathfrak d\mathsf R_{s_\eta}.
\]
For $i\in[o]$ write $\mathsf w_a=w_o(a)$.
By \eqref{direct:fields}, $\|d/\mathsf w\|_c\lesssim_D\epsilon_{s_\eta}$
uniformly in $o$. Taking $o$ in any cell $B$ gives
$\|\one_B d\|_c\lesssim_D\epsilon_{s_\eta}$ since $\mathsf w=1$ there.
Use \eqref{direct:columns} with weight one and H\"older on each cell to get
\[
 \|C\mathfrak d x\|_{4,c}
 \lesssim_*\Big(\sum_B\|\one_Bd\|_c^4\|P_Bx\|_{4,c}^4\Big)^{1/4}
 \lesssim_D\epsilon_{s_\eta}\|x\|_{4,c}.
\]
Take the last coefficient below $1/2$. For
$\xi_i=\mathsf R_{s_\eta}G_{s_\eta}e_i$ and
$\xi_{*,i}=\mathsf R_{s_\eta}G(z)e_i$, the resolvent identity and
\eqref{direct:columns} imply
\[
 \xi_{*,i}=(\mathrm I+C\mathfrak d)^{-1}\xi_i,\qquad
 \|\xi_{*,i}\|_{4,c}\le2\|\xi_i\|_{4,c}
 \le2\|[\mathsf w]\xi_i\|_{4,c}\lesssim_*\sqrt{R_i}.
\]
Since $G_{s_\eta}^\top=G_{s_\eta}$,
\begin{equation}\label{eq:sharp-compare}
 \begin{aligned}
 |(G(z)-G_{s_\eta})_{ij}|
 &=|\xi_i^\top\mathfrak d\xi_{*,j}|\\
 &\le\|[\mathsf w]\xi_i\|_{4,c}\|d/\mathsf w\|_c\|\xi_{*,j}\|_{4,c}
 \lesssim_D \epsilon_{s_\eta}\sqrt{R_iR_j}.
 \end{aligned}
\end{equation}
Thus $|\Im G_{ii}(z)/R_i-1|\le C_D\epsilon_{s_\eta}\le1/2$, and
\eqref{eq:incr} yields
\[
 1+\|G(z)-m\mathrm I\|_{\max}
 \le e^{C_Du_\eta}\big(1+C_D\epsilon_{s_\eta}\big)
 \le e^{C'_Du_\eta}.
\]
This proves \eqref{eq:ordinary} at fixed $z$.

\emph{The same inverse on arbitrary inputs.}
Take $v=G(z)f$ and $Y_{\rm sc}=[\sqrt y]$ at $s_\eta$.
The terminal identity used in \eqref{eq:sharp-compare} reads
\[
 h_\eta Y_{\rm sc}v=(\mathrm I+C\mathfrak d)^{-1}C Y_{\rm sc}^{-1}f .
\]
The two exponents in \eqref{direct:columns} give the exact identities
\[
 \|Y_{\rm sc}v\|_{4,c}^4=\ell^2\sum_a\|P_a v\|^4,\qquad
 \|P_BY_{\rm sc}^{-1}f\|_{4/3,c}^{4/3}
    =\ell^{-2/3}\sum_{a\in B}\|P_af\|^{4/3}
    \le C\|P_Bf\|^{4/3}.
\]
Thus $c_a=y_a^2/\ell^2$ cancels the random weights.
Using \eqref{direct:columns} and $|B|\le C\ell^2$ once gives
\begin{equation}\label{direct:residual}
 \begin{aligned}
 h_\eta^4\ell^2 |v|_4^4
 &\le16\|C Y_{\rm sc}^{-1}f\|_{4,c}^4
 \le C_D\ell^{-2}\sum_B |P_B f|_{4/3}^4\\
 &\le C_D\sum_B\|P_Bf\|^4\le C_D\|f\|^4 .
 \end{aligned}
\end{equation}
Also $\sum_B |P_B f|_{4/3}^4\le |f|_{4/3}^4$ by superadditivity
of the cube.
By \eqref{eq:scales}, $\ell^{-2}=\max(h_\eta/h_{\rm in},V^{-1})$.
Thus $\ell\asymp\ell_\eta$ and $h_\eta\asymp\eta$ give
\eqref{direct:cell-input} and \eqref{direct:uniform} at fixed $z$.
Two such partitions have bounded overlap with each other. Indeed,
each cell meets at most a constant number of cells of the other
partition by comparison of their areas in a ball of radius $C\ell_\eta$.
Splitting each input over these intersections and using
$(\sum_{i=1}^m x_i)^4\le m^3\sum_{i=1}^m x_i^4$ proves the claim for
every indicated partition. The estimates involve only $H$ and
deterministic data and are measurable by testing a countable dense
set of inputs.

\emph{Simultaneous estimates.}
By the spectral theorem, Cauchy--Schwarz for the two resolvent
columns and $m+m^{-1}=-z$,
\[
 |G'_{ij}(z)|\le\frac{\sqrt{\Im G_{ii}(z)\Im G_{jj}(z)}}{\eta},
 \qquad
 |m'(z)|=\frac{|m|^2}{|1-m^2|}
 \le\frac{|m|^2}{1-|m|^2}=\frac{\Im m}{\eta}.
\]
Since $\Im m\le1$ and
$\max_i\Im G_{ii}\le 1+\|G-m\mathrm I\|_{\max}$, almost
everywhere along a line segment,
\[
 \left|\dd\log\big(1+\|G(z)-m\mathrm I\|_{\max}\big)\right|
 \vee\max_i\left|\dd\log\frac{\Im G_{ii}(z)}{\Im m}\right|
 \le\frac{2|\dd z|}{\eta}.
\]
Take the integers and both endpoints in the range of $\sqrt{N\eta}$.
At each such height use horizontal spacing $\sqrt{\eta/N}$ on $I$,
including both endpoints. The grid has
$O(\sum_{1\le j\le\sqrt N}N/j)=O(N\log N)$ points.
Moving vertically to the nearest grid height and then horizontally
to the nearest grid point changes each logarithm by
$O((N\eta)^{-1/2})=o(u_\eta)$, and the right side of
\eqref{eq:ordinary} changes by a factor $1+o(1)$.

\emph{One perturbation estimate for both the grid and the potential.}
For the chosen grid point $z'$ set $v=(H+U-z)^{-1}f$.
Then $v=G(z')(f+((z-z')\mathrm I-U)v)$.
For a block diagonal $D$, H\"older gives
$|P_B Dv|_{4/3}\le(\sum_{a\in B}\|D_a\|^2)^{1/2}|P_Bv|_4$.
Since $\ell_{\Im z'}\asymp\ell_\eta$ and $|B|^{1/2}\lesssim\ell_\eta$,
the grid bound \eqref{direct:cell-input} implies
\[
 \eta\ell_\eta |v|_4
 \le C_D\Big(\sum_B |P_B f|_{4/3}^4\Big)^{1/4}
  +C_D\big(\ell_\eta|z-z'|+u_{\rm loc}(U)\big)|v|_4 .
\]
Absorb the last term using $|z-z'|/\eta=O((N\eta)^{-1/2})=o(1)$
and \eqref{direct:small-potential} with $c_D$ sufficiently small.
This proves \eqref{direct:cell-input} and hence \eqref{direct:uniform}
by the last line of \eqref{direct:residual}, including $U=0$.
One union bound for all estimates costs
$O(N^{-D-3}\log N)$ in probability.
Only events for the ordinary resolvent enter this union, so the auxiliary
flows for different spectral parameters need no joint construction.
\end{proof}

\subsection{Individual coordinates and spectral projections}

Write
$D_t(H)=\max_i t\Im G_{ii}(E+\ii t)$. For any fixed $0<\delta<1$,
on the event of Proposition~\ref{prop:ordinary-upper},
\begin{equation}\label{direct:all-windows}
 D_t(H)\le t\exp\big(C_D\sqrt{1+\log(1/t)}\big)
          \le t^{1-\delta}
 \quad\big(b_D(\log N)/N\le t\le t_*(D,\delta)\big)
\end{equation}
simultaneously for $E\in I$. Indeed $M,Nt\ge b_D\log N$ and
$\Im m\le1$. Choose $t_*>0$ small enough that the exponent is
at most $\delta\log(1/t)$. The same assertion on $I'$ follows by
first enclosing $I'$ in a slightly larger compact bulk interval.

Apply Proposition~\ref{prop:ordinary-upper} at
$\eta_0=b_D(\log N)/N$. For every $E\in I$ the spectral theorem gives
\begin{equation}\label{eq:real-projection}
 \begin{aligned}
 \big\|\one_{[E-\eta_0,E+\eta_0]}(H)e_i\big\|^2
 &\le 2\eta_0\Im G_{ii}(E+\ii\eta_0)\\
 &=2\sum_j\frac{\eta_0^2|\psi_j(i)|^2}{(\lambda_j-E)^2+\eta_0^2}
 \le \frac{C_D\log N}{N}\exp\!\left(\frac{C_D\log N}{\sqrt M}\right).
 \end{aligned}
\end{equation}
Indeed, each weight in the window is at least $1/2$ before the factor
two. For a unit vector in this spectral subspace Cauchy--Schwarz gives
the same bound on each squared coordinate. In particular, taking
$E=\lambda\in I$ for any eigenvector $\psi$ gives
\begin{equation}\label{eq:real-sup}
 \|\psi\|_\infty^2\le\frac{C_D\log N}{N}
     \exp\!\left(\frac{C_D\log N}{\sqrt M}\right)
 \le N^{-1+\epsilon}
\end{equation}
for every fixed $\epsilon>0$ and all sufficiently large $N$, since
$M\ge b_D\log N$. This holds simultaneously with failure probability
at most $N^{-D}\le V^{-D}$.

If $\log M=o(\log V)$, summing \eqref{eq:real-sup}
over the at most $C M V^{1-\gamma}$ coordinates of a ball gives
$V^{-\gamma+o(1)}$ from its quantitative bound. In particular
\begin{equation}\label{direct:balls}
 \|\Pi_{B(x,L^{1-\gamma})}\psi\|^2
 \le C M^\epsilon V^{-\gamma+\epsilon}\le V^{-\gamma/2}
 \qquad (0<\epsilon<\gamma/3).
\end{equation}

\subsection{Spatial mass of approximate eigenvectors}\label{direct:space}

On the same event, for every unit vector $v$ and $E\in I$,
\begin{equation}\label{direct:ipr}
 \sum_a\|P_a v\|^4\le C_D\big(V^{-1}+\|(H-E)v\|\big).
\end{equation}
In particular this controls arbitrary superpositions of eigenvectors
in a window of width $O(1/V)$.

Let $d=\|(H+U-E)v\|$ and take $\max\{d,V^{-1}\}\le\eta\le1$.
Then $N\eta\ge M\ge b_D\log N$ and $\eta\ell_\eta\ge\sqrt{\eta/2}$.
Whenever $2u_{\rm loc}(U)^2\le c_D^2\eta$, the perturbed estimate
\eqref{direct:uniform} and self-adjointness give
\[
 \| (H+U-E-\ii\eta)v\|^2=d^2+\eta^2\le2\eta^2,\qquad
 |v|_4^4\le C_D(\eta+V^{-1})\le 2C_D\eta .
\]
This local criterion implies \eqref{real:perturb} by taking
$\eta=\max\{d,V^{-1},2c_D^{-2}\sum_a\|U_a\|^2\}$, with the
trivial bound $|v|_4^4\le1$ if $\eta>1$. Setting $U=0$ gives
\eqref{direct:ipr}.

\begin{proof}[Proof of Theorem~\ref{thm:real}]
Use the event of Proposition~\ref{prop:ordinary-upper}. For $E\in I$,
$t\ge0$, any set $A$ of sites and any
unit vector in the spectral subspace of $[E-t,E+t]$,
\begin{equation}\label{direct:sets}
 \|\Pi_A v\|^2\le |A|^{1/2}
       \Big(\sum_a\|P_a v\|^4\Big)^{1/2}
 \le C_D\sqrt{|A|(V^{-1}+t)} .
\end{equation}
For an eigenvector take $t=0$. A ball containing half its mass
then has at least $c_D V$ sites and hence radius at least $c'_D L$
for large $L$. The same set bound holds for $H+U$ with $t$ replaced by
$t+\sum_a\|U_a\|^2$ by \eqref{real:perturb}. The coordinate
estimate for $H$ is \eqref{eq:real-sup}.
If $\log V\le cM$, choose $c<1/(2b_D)$ and use $\log M=o(M)$
to get $M\ge b_D\log N$ eventually. The remaining assertion is
\eqref{direct:balls}.
\end{proof}

\chapter{Continuation of the real resolvent flow}\label{ch:continuation}
We prove Lemma~\ref{direct:continuation} in the normalization
of Chapter~\ref{sec:noise}. Throughout this chapter $W^2$ and $L^2$
denote the block size and the site volume, so $M,V$ can denote local
coefficients. We propagate the analytic gap and cell masses, compare the
spatial energy along paths and use that comparison to control fourth
moments. All probabilities are for the unmodified real Gaussian law.

\section{Column bounds and stopping conditions}\label{sec:columns}
\subsection{Real columns and the stopping time}\label{sec:stops}

Write $G_+=G_s$, $G_-=G_s^*$, with the same convention for $C,U,V$.
For matrices with $N$ rows put $S_a=P_a S$, $|S_a|=\|S_a\|_{\HS}$ and
\[
 \|S\|_{p,c}^p=\sum_a c_a\left(\frac{|S_a|}{\sqrt{c_a}}\right)^p,
 \qquad [S,T]_a=\frac{\Tr S_a^*T_a}{\sqrt{c_a}} .
\]
The duality is the Hilbert--Schmidt pairing and $\|S\|_{2,c}=\|S\|_2=\|S\|_{\HS}$.
For scalar fields we use the ordinary $L^p(c)$ norm.

Take a real matrix $\Xi$ with $N$ rows.
With $\varrho=0$ for a nonzero deterministic $\Xi$ and $\varrho=1$
for the random columns below, set
\begin{equation}\label{eq:direction-def}
 \xi_\alpha=\mathsf R_s G_\alpha\Xi,\qquad
 R=\varrho+\Tr\Xi^*(\Im G_s)\Xi
   =\varrho+\|B^{1/2}\xi_\alpha\|_2^2,\qquad
 x_\alpha=\frac{\xi_\alpha}{\sqrt R}.
\end{equation}
Here $B$ is the matrix in \eqref{eq:ward}. Since $G_s^\top=G_s$,
$x_-=\bar x_+$. We use the two products
\begin{equation}\label{eq:gram-normal}
 \mathcal Z_{\alpha+}=[x_\alpha,x_+],\qquad
 \zeta=2\mathcal Z_{++},\qquad
 f_a=\frac{\zeta_a}{\sqrt{c_a}}=\frac{2|(x_+)_a|^2}{c_a}.
\end{equation}
As $\mathrm I\le B\le2\mathrm I$, $1-\varrho/R\le\|f\|_{1,c}
=2\|x_+\|_2^2\le2$. Write $K_{++}=\cP$ and $K_{-+}=Q$.
For $\Xi=P_b/W$ we have $R=y_b$ and
\begin{equation}\label{eq:block-probe}
 \mathcal Z_{\alpha+}(a)=\frac{K_{\alpha+}(a,b)}{\sqrt{c_b}},
 \qquad
 f_a=2D_{ab},\quad
 D_{ab}=\frac{P_{ab}}{c_b}=\frac{\cP_{ab}}{\sqrt{c_a c_b}}=D_{ba}.
\end{equation}

Use the intervals $J_j$, rectangular cells and weights
\eqref{eq:weight} of Section~\ref{direct:input}. Write
$c(B)=\sum_{a\in B}c_a$. We have $\mathsf w=1$ on $B$ and on
the whole torus when $\ell=L$.
By \eqref{eq:gram-normal},
\begin{equation}\label{eq:probe}
 \cX(\Xi;\mathsf w)=\|\mathsf w^2\zeta\|_2^2
 =4\|[\mathsf w]x_+\|_{4,c}^4 .
\end{equation}

Fix $1<r<4/3$ and $q_0<q<1$ with $q_0$ from \eqref{eq:sector}.
Choose $J$ large, then $A>1$ large depending on $J$, and $b_{D'}$ last.
Constants may depend on $r,k,\theta$ throughout. The subscripts $0$
and $*$ allow additional dependence on $q,J$ and $q,J,A$, respectively.
Let $\tau$ be the first failure of
\begin{align}
 \|\QQ\|&<q,\qquad
 \max_{b\in\T}\max_{i\in[b]}\cX(e_i;w(\rho_{\cdot b}))<J,
 \label{eq:stops}\\
 \|\one_B y\|_2&<2\sqrt{|B|}\Im m,\label{eq:cell-mass}\\
 \|[\mathsf w]Cx\|_{4,c}&<J .\label{eq:local}
\end{align}
The norm of $\QQ$ is taken on pairs with complex symmetric matrix component.
In the last two inequalities test each cell $B$ on its closed interval
$J_j$. In \eqref{eq:local} take all real vectors $x=P_Bx$ with
\begin{equation}\label{eq:cost}
 J\mathcal N_A(x)\le1,\qquad \mathcal N_A(x)=\|x\|_{4/3,c}+A\|x\|_{r,c}.
\end{equation}
The maximum is continuous within each interval by homogeneity and
compactness. At a change of partition test both partitions. For
$0<s\le\tau$ use the partition $\mathcal Q_s$ from the left in estimates,
so the weak inequalities hold by continuity. At zero use the singleton partition.

Initially $c_a\asymp1$ and $R\gtrsim\|\Xi\|_2^2$ by \eqref{eq:init}
and the Ward identity. Choose $\theta$ with $(1+k)\theta<c/2$ for
the decay constant in \eqref{eq:init}. If $\Xi=P_B\Xi$, then
\begin{align*}
 \mathsf w_a\big(|(\xi_+)_a|+|(C\Xi)_a|\big)
 &\lesssim\sum_{b\in B}e^{-c|a-b|/2}|\Xi_b|,\\
 \|[\mathsf w]\xi_+\|_{4,c}+\|[\mathsf w]C\Xi\|_{4,c}
 &\lesssim\|\Xi\|_2\lesssim\|\Xi\|_{4/3,c}
\end{align*}
by Schur's test. Hence $\cX(0)\lesssim1$ independently of $J,A$.
Together with \eqref{eq:init} and \eqref{eq:sector} this proves the
strict initial bounds.

Up to $\tau$, $\|(\mathrm I-\QQ)^{-1}\|\le(1-q)^{-1}$, so local
uniqueness gives an adapted solution up to the end of its lifetime
or the first failure. Section~\ref{sec:averages} proves continuation
up to that failure. Take $\tau=s_\eta$ if there is none, and $\tau=0$
off the initial event. Stop all differentials at $\tau$, taking zero
increments for processes whose starting times have not been reached.

\subsection{Consequences of the stopping bounds}

Put $R_i=\Im(G_s)_{ii}$. At $\varrho=0$, $R\zeta$ is linear in $\Xi\Xi^\top$, so
\[
 \zeta(P_b/W)=\sum_{i\in[b]}\frac{R_i}{W^2y_b}\zeta(e_i),
 \qquad \sum_{i\in[b]}R_i=W^2y_b .
\]
Convexity and \eqref{eq:block-probe} therefore imply
\begin{equation}\label{eq:rows}
 4\sum_a c_a w(\rho_{ab})^4D_{ab}^2
 =\cX(P_b/W;w(\rho_{\cdot b}))\le J .
\end{equation}
Since a ball of radius $u\ell$ meets $O((1+u)^2)$ cells of bounded
$c$-mass by \eqref{eq:cell-mass}, Cauchy--Schwarz gives for each fixed $l\ge0$
\begin{equation}\label{eq:moment}
 \sum_b c_b(1+\rho_{ab})^l(D_{ab}+D_{ab}^2)
 \le\sqrt J\left(\sum_b c_b\frac{(1+\rho_{ab})^{2l}}{w(\rho_{ab})^4}\right)^{1/2}
     +J\sup_{t\ge0}\frac{(1+t)^l}{w(t)^4}\lesssim_{0,l}1 .
\end{equation}

For $F=(f,T)$ put $|F_b|^2=|f_b|^2+\|T_b\|_{\HS}^2$.
For both signs, $\|P_a C_\alpha\|^2\le M_s c_a r_a$ and
$\|\jj(F)_b\|\le\sqrt2|F_b|$.
Let $\Pi(f,T)=(f,0)$. For $\mathbb A=\QQ,\QQ^*,\KK$ take
$(\alpha,\beta)=(+,+),(-,-),(+,-)$, respectively. Since transposition
preserves the Hilbert--Schmidt norm, \eqref{eq:full-kernels} and $M_sc_a=W^2hy_a^2$ give
\begin{align*}
 \ell^{-2}\|(\mathrm I-\Pi)\mathbb A[y]F\|_2^2
 &=\sum_a c_a\left\|\frac{(C_\alpha\jj(F)C_\beta)_{aa}}{M_sc_a}\right\|_{\HS}^2\\
 &\le 2\sum_a c_ar_a(P|F|^2)_a
 =2\sum_b c_b(Pr)_b|F_b|^2
 \le 2\beta_s\ell^{-2}\|[y]F\|_2^2 .
\end{align*}
Here $\beta_s=\|Pr\|_\infty$. Since $\KK^*=\KK$ and $[y]$ is invertible,
\begin{align*}
 \|\mathbb A-\Pi\mathbb A\Pi\|
 &=\|(\mathrm I-\Pi)\mathbb A+\Pi\mathbb A(\mathrm I-\Pi)\|\\
 &\le\|(\mathrm I-\Pi)\mathbb A\|+\|(\mathrm I-\Pi)\mathbb A^*\|
 \le 2\sqrt{2\beta_s}.
\end{align*}
By \eqref{eq:rows} and $0\le r_a\le1$,
\begin{equation}\label{eq:lift-small}
 \begin{aligned}
 &\beta_s=\|Pr\|_\infty\le\min\left\{1,\sqrt J\sup_o\left\|\frac{r}{w(\rho_{o\cdot})^2}\right\|_c\right\},\\
 &\|\QQ-\diag(Q,0)\|+\|\KK-\diag(\cP,0)\|\lesssim\sqrt{\beta_s}.
 \end{aligned}
\end{equation}
Here $Pr$ denotes the action of $P$ on the field $(r_a)$ in \eqref{eq:ward}--\eqref{eq:pair}.

\subsection{Weighted estimates}

For a positive weight $\mu$ put
\[
 \mu_i=\min_{b\in i}\mu_b,\qquad
 H(\mu)=\sup_a\sum_{i\in\mathcal Q_s}
              \frac{\mu_a}{\mu_i w(\rho(a,i))}.
\]
We use $H(\mu)\lesssim_0 1$ for $\mu_b=(1+\rho_{ob})^p$ with fixed
$p\in\R$ and for $\mu=\mathsf w$ relative to any rectangle $B$.
In the first case $\mu_a/\mu_i\lesssim_p(1+\rho(a,i))^{|p|}$, so
the bound follows by counting cells. For the second put
$\omega_a=\rho(a,B)$, $t=\rho_{ab}$, $u=\omega_b$ and
$\Delta=t+u-\omega_a\ge0$. Then
\[
 F_{ab}=\frac{\mathsf w_a}{w(t)\mathsf w_b}
 \lesssim_0\frac{e^{-\theta\Delta}}{(1+\min(t,u))^k}
 \lesssim_0\frac1{(1+\min(t,u+\Delta))^k}.
\]
For fixed $a$ the set $\min(t,u+\Delta)\le v$ meets $O((1+v)^2)$ cells.
Indeed, $t\le v$ defines a ball. If $u+\Delta\le v$, take the two
coordinate distances separately. As $B$ is a rectangle, $\Delta$ is
the sum of the nonnegative coordinate defects $\Delta_j$, so
$|t_j-\omega_{a,j}|=|\Delta_j-u_j|\le v$ for $j=1,2$.
This leaves at most four boxes of side $2v\ell$. Taking $b$ minimizing
$\mathsf w_b$ in each cell $i$, we have $t\le\rho(a,i)+2$.
Summing over dyadic $v\ge1$ proves $H(\mathsf w)\lesssim_0 1$ since $k>2$.

In particular $\sup_a\sum_b c_b F_{ab}^4\lesssim H(\mathsf w)^4$.
Applying Cauchy--Schwarz to
\[
 \mathsf w_a^2(Pf)_a=\sum_b c_b F_{ab}^2 w(\rho_{ab})^2 D_{ab}\mathsf w_b^2 f_b
\]
and using \eqref{eq:rows}, we obtain
\begin{equation}\label{eq:weighted-action}
 \|\mathsf w^2 Pf\|_c^2\lesssim_0
 \sum_b c_b\mathsf w_b^4 |f_b|^2
 \sum_a c_a w(\rho_{ab})^4D_{ab}^2
 \lesssim_0\|\mathsf w^2 f\|_c^2.
\end{equation}

Let $T=C$ or $C^*=\bar C$. Splitting a complex vector into real
and imaginary parts in \eqref{eq:local}, we obtain
$\|[w(\rho(\cdot,i))]TP_i x\|_{4,c}\le 2J^2\mathcal N_A(P_i x)$.
Taking the maximum over $i$ in each block after factoring out
$\frac{\mu_a}{\mu_iw(\rho(a,i))}$, we get for $H(\mu)\lesssim_0 1$
\begin{equation}\label{eq:vector}
 \begin{aligned}
 \|[\mu]Tx\|_{4,c}
 &\le H(\mu)\Big(\sum_i\mu_i^4\|[w(\rho(\cdot,i))]TP_ix\|_{4,c}^4\Big)^{1/4}\\
 &\lesssim_0\Big(\sum_i\mathcal N_A(P_i[\mu]x)^4\Big)^{1/4}
 \lesssim_0\mathcal N_A([\mu]x).
 \end{aligned}
\end{equation}
Since $c(i)\lesssim1$, on each cell $\mathcal N_A(P_i x)\lesssim
A\|P_i x\|_{4/3,c}$. This last bound for the action of $T$ extends
to matrices by Minkowski's inequalities for the columns $z_j$ of $z$,
\[
 \|z\|_{4,c}^2\le\sum_j\|z_j\|_{4,c}^2,\qquad
 \sum_j\|z_j\|_{4/3,c}^2\le\|z\|_{4/3,c}^2 .
\]
Summing over cells as in \eqref{eq:vector}, for $4/3\le u\le4$ we have
\begin{equation}\label{eq:cell}
 \|[\mu]Tx\|_{4,c}\lesssim_0
 A\Big(\sum_i\|P_i[\mu]x\|_{4/3,c}^4\Big)^{1/4}
 \lesssim_0 A\|[\mu]x\|_{u,c}.
\end{equation}
Writing $\|\cdot\|_{u\to v}$ for the corresponding operator norms
and $\Omega_a=[(1+\rho_{ab})_b]$, we have in particular
$\|\Omega_a^p T\Omega_a^{-p}\|_{2\to4}\lesssim_{*,p}1$ for fixed $p$.

The Ward identity improves the unweighted estimate.
For $\|x\|_{4/3,c}=1$ put $u=Cx$ and $z_a=|u_a|^2u_a/c_a$.
By \eqref{eq:ward},
\[
 \|u\|_2^2\le\Im(x^*Cx)\le\|u\|_{4,c},\qquad
 \|z\|_{4/3,c}=\|u\|_{4,c}^3,\qquad
 \|z\|_{1,c}\le\|u\|_2\|u\|_{4,c}^2\le\|u\|_{4,c}^{5/2}.
\]
Write $1/r=\beta+(1-\beta)3/4$. Apply \eqref{eq:vector} with $\mu=1$
and interpolate to obtain
\[
 \|u\|_{4,c}^4=z^*Cx\le\|C^* z\|_{4,c}
 \lesssim_0\|u\|_{4,c}^3+A\|u\|_{4,c}^{3-\beta/2}.
\]
Consequently $(1+\|C\|_{4/3\to4})^{1+\beta/2}\lesssim_0 A$.
Truncate the weight where the unweighted estimate costs as much
as \eqref{eq:cell}. By duality, for $A$ sufficiently large,
\begin{equation}\label{eq:extreme}
 \Lambda=\frac{A}{1+\|C\|_{4/3\to4}},\qquad
 \Lambda\|T\|_{4/3\to4}\le A,\qquad \log\Lambda\asymp_0\log A.
\end{equation}

For fixed $B$ we have almost everywhere
\begin{equation}\label{eq:rate}
 d_a=-\partial_s\log(h^2\ell^2\mathsf w_a^4)
 =-2\partial_s\log(h\ell)
   +2\theta\omega_a\one_{\{\theta\omega_a>J\}}
       \left(1+\frac{k}{1+(\theta\omega_a-J)_+}\right).
\end{equation}
Indeed $\partial_s\omega_a=-\omega_a/2$ until $\ell=L$ and
$\mathsf w=1$ thereafter. Hence $d\ge1$, $d\ge1+2J$ on
$\{\mathsf w>1\}$ and $1+\log\mathsf w\lesssim d$. Since
$\frac{t}{\sqrt{1+\log t}}$ increases on $[1,\infty)$,
\begin{equation}\label{eq:truncated}
 \mathsf m=\min\{\mathsf w,\Lambda\},\qquad
 \frac{\mathsf w}{\sqrt d}
 \lesssim\frac{\Lambda+\mathsf w\one_{\{\mathsf w>\Lambda\}}}{\sqrt{\log A}}.
\end{equation}
Combining \eqref{eq:extreme} and \eqref{eq:cell} gives
\begin{equation}\label{eq:rate-op}
 \Big\|\Big[\frac{\mathsf w}{\sqrt d}\Big]T[\mathsf w]^{-1}\Big\|_{4/3\to4}
 \lesssim\frac{\Lambda\|T\|_{4/3\to4}
        +\|[\mathsf w]T[\mathsf w]^{-1}\|_{4/3\to4}}{\sqrt{\log A}}
 \lesssim_0\frac A{\sqrt{\log A}} .
\end{equation}

\subsection{Conditional martingale bounds}\label{sec:conditional-tails}
The following conditional bounds will be used with the starting
data of an interval held fixed. For the continuous symmetric matrix
bound see also \cite[Proposition~A.1]{BGM18}.

\begin{lemma}\label{lem:martingale-ineq}
Let $Z$ be a continuous $n_1\times n_2$ local martingale starting at
zero on a finite interval. For $x,v>0$ and
$V_s=\|\int_0^s\dd Z\,\dd Z^*\|\vee\|\int_0^s\dd Z^*\,\dd Z\|$,
\begin{equation}\label{eq:matrix-tail}
 \PP\big(\sup_s\|Z_s\|\ge x,\ V_{\rm end}\le v\big)
 \le(n_1+n_2)\exp\Big(-\frac{x^2}{2v}\Big).
\end{equation}
If $Z$ takes values in a separable real Hilbert space, write $A_s$
for its predictable covariance, so that $\langle h,A_s h\rangle$
is the bracket of $\langle h,Z\rangle$.
For $V,v,x>0$,
\begin{equation}\label{eq:hilbert-tail}
 \PP\big(\|Z_s\|>\sqrt V+\sqrt{2vx},\
          \Tr A_s\le V,\ \|A_s\|\le v\ \text{for some }s\big)\le e^{-x}.
\end{equation}
With only a trace bound one has
\begin{equation}\label{eq:cosh-tail}
 \PP\big(\|Z_s\|\ge x,\ \Tr A_s\le v\ \text{for some }s\big)
 \le 2\exp(-x^2/(2v)).
\end{equation}
All three bounds hold conditionally at the starting time.
\end{lemma}

\begin{proof}
For Hermitian $A,B$, diagonalize $A$ with eigenvalues $a_i$.
In this basis convexity gives
\[
 D^2(\Tr\exp)_A[B,B]
 =\sum_{i,j}|B_{ij}|^2\int_0^1 e^{u a_i+(1-u)a_j}\,\dd u
 \le\sum_{i,j}|B_{ij}|^2\frac{e^{a_i}+e^{a_j}}2=\Tr(e^A B^2).
\]
The integral equals $(e^{a_i}-e^{a_j})/(a_i-a_j)$, with
the continuous value on the diagonal. Thus for $Y=\bigl(\begin{smallmatrix}0&Z\\ Z^*&0\end{smallmatrix}\bigr)$
and $A_s=\lambda Y_s-\tfrac12\lambda^2\int_0^s(\dd Y)^2$,
It\^o's formula yields
$\dd\Tr e^{A_s}\le\lambda\Tr(e^{A_s}\dd Y_s)$.
At the first hitting time of $\|Z_s\|=x$ on $\{V_{\rm end}\le v\}$,
$\Tr e^{A_s}\ge e^{\lambda x-\lambda^2v/2}$. Stop this nonnegative
supermartingale and take $\lambda=x/v$ to obtain \eqref{eq:matrix-tail}.

For \eqref{eq:hilbert-tail} first work in finite dimension. Averaging
$\exp(h^\top Z_s-h^\top A_sh/2)$ over a centered Gaussian $h$ of
covariance $u^{-1}\mathrm I$ gives the nonnegative supermartingale
\[
 \frac{\exp\big(\tfrac12 Z_s^\top(u\mathrm I+A_s)^{-1}Z_s\big)}
      {\sqrt{\det(\mathrm I+A_s/u)}} .
\]
Its initial value is one. Under the two covariance constraints
its logarithm is at least $\frac{\|Z_s\|^2}{2(u+v)}-\frac{V}{2u}$.
For $u=\sqrt{\frac{vV}{2x}}$ we have
$(u+v)(2x+V/u)=(\sqrt V+\sqrt{2vx})^2$.
Apply the maximal inequality, then pass to increasing finite-dimensional
projections. The projected norms increase to $\|Z_s\|$ and the
covariances have no larger trace or norm.

For \eqref{eq:cosh-tail} the radial function
$\cosh(\lambda\|Z\|)$ has Hessian at most
$\lambda^2\cosh(\lambda\|Z\|)\mathrm I$, since
$\sinh t\le t\cosh t$ for $t\ge0$. Multiplying by
$\exp(-\lambda^2\Tr A_s/2)$ gives a nonnegative supermartingale.
Stop at the first crossing and take $\lambda=x/v$. Projection
again gives the Hilbert space version. In one real dimension using
$\exp(\lambda Z)$ instead gives the one-sided bound without the
factor two.
\end{proof}

\section{Stochastic equations and local averages}\label{sec:stochastic}
\subsection{The resolvent and its diagonal blocks}

Up to $\tau$, write $\dd X=\dd\mathcal M^X+b(X)\,\dd s$ with
$b(X)=\mathcal D_s^X$. We represent the martingale part by
$\dd\mathcal M^X=M\sqrt{\dd s}$, with $M$ real linear in the same
independent Gaussian coordinates for all $X$. Write $\E_s$ for expectation
in these coordinates, so that $\dd X\,\dd X'=\E_s(MM')\,\dd s$ and
$\langle X\rangle'=\E_s M^2$ for a real scalar process.

Freeze $\mathsf R_s$ at its current value. Since $-\dd h=h\,\dd s$
and $M_s c_a=W^2 h y_a^2$, we have
\[
 \mathsf R_s^{-1}\dd H_s\,\mathsf R_s^{-1}=Z\sqrt{\dd s},\qquad
 Z=\bigoplus_a Z_a,\qquad
 \E_s Z A Z=\bigoplus_a\frac{\Tr(A_{aa})\mathrm I+A_{aa}^\top}{M_s c_a}.
\]
Thus $\sqrt{c_a}Z_a$ has covariance $2\mathrm I/M_s$ in a real
orthonormal basis of symmetric matrices. Put
\[
 \frac{\dd(\nu_a,\mathcal T_a)}{y_a}=u_a\sqrt{\dd s}+v_a\,\dd s,\qquad
 U=\jj u,\quad L_0=U/2-Z,\quad H_\nu=([\nu]+\mathcal T)[1/y].
\]
The scalar and matrix components of $u_a$ are denoted by $u_a^0,u_a^1$,
and likewise for $v_a$. By \eqref{eq:adaptive},
\[
 -\mathsf R_s^{-1}\dd(G_s^{-1})\mathsf R_s^{-1}
 =(U-Z)\sqrt{\dd s}+(\jj v-H_\nu)\,\dd s .
\]
For functions of the perturbation $H$ in $A=(C^{-1}-H)^{-1}$,
let $D_L$ be the real derivative at zero in the fixed direction $L$.
The martingale coefficient is $D_{U-Z}$ and the drift operator is
\begin{equation}\label{eq:energy-derivatives}
 \mathcal L+\mathcal D,\qquad
 \mathcal L=\tfrac12\E_s D_Z^2-D_{H_\nu},\qquad
 \mathcal D=D_{\jj v}+\E_s D_{L_0}D_U .
\end{equation}
Since $C^\top=C$ and $\frac{C_{aa}}{M_s c_a}=\mathcal T_a/y_a$,
$\mathcal L A=C(\E_s Z C Z-H_\nu)C=0$. Hence
\begin{equation}\label{eq:ito}
 \mathsf R_s\,\dd G_s\,\mathsf R_s
   =C\big((U-Z)\sqrt{\dd s}+V\,\dd s\big)C,
 \qquad V=\jj v+\mathcal B,
\end{equation}
where $\mathcal B=\mathcal B_1+\mathcal B_2$,
$\mathcal B_1=\E_s U C L_0$ and $\mathcal B_2=\mathcal B_1^\top$.

Let $\iota_1 Z=(0,Z)$ on the space of pairs with symmetric matrix
component and set $\QQ_c=[1/\sqrt c]\QQ[\sqrt c]$.
With $\|F\|_c^2=\sum_a c_a|F_a|^2$, we have
$\|\QQ_c\|_{L^2(c)\to L^2(c)}=\|\QQ\|\le q$.
Take the diagonal blocks and traces in \eqref{eq:ito}. Before
dividing by $y$, the martingale part
$\dd\mathcal M=[y]u\sqrt{\dd s}$ of $(\nu,\mathcal T)$ satisfies
\[
 (\mathrm I-\QQ)\,\dd\mathcal M
   =-W^{-2}\jj^*(G_s\,\dd H_s\,G_s).
\]
Since $[y]=\ell[\sqrt c]$, the two orders in normalized coordinates give
\begin{equation}\label{eq:linear-field}
 \begin{aligned}
 (\mathrm I-\QQ_c)u&=\mathfrak u=-\QQ_c\iota_1 Z,\qquad
 &(\QQ_c F)_a&=\frac{(\jj^*(C\jj(F)C))_a}{M_s c_a},\\
 (\mathrm I-\QQ_c)v&=g,
 &g_a&=\frac{(\jj^*(C\mathcal B C))_a}{M_s c_a}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:field-covariance}
For any pair $F$,
\begin{equation}\label{eq:cov}
 M_s\E_s|\langle F,u\rangle_c|^2
 \lesssim_q\min\left\{\beta_s,\frac1{M_s\min_a c_a}\right\}\|F\|_c^2 .
\end{equation}
With tensor products in Hilbert--Schmidt norm, put
\[
 t_{ab}=\|\E_s u_a\otimes u_b\|_{\HS}
       +\|\E_s u_a\otimes\bar u_b\|_{\HS}
       +\|\E_s u_a\otimes Z_b\|_{\HS}.
\]
Then
\begin{equation}\label{eq:feedback}
 \sup_a M_s\E_s|u_a|^2\lesssim_0 1,\qquad
 \sup_a\sum_b c_b(t_{ab}^2+t_{ba}^2)\lesssim_0M_s^{-2}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:linear-field},
\[
 [\sqrt c]u=-S[\sqrt c]Z,\qquad
 S=(\mathrm I-\QQ)^{-1}\QQ\iota_1,\qquad
 M_s\E_s|\langle F,u\rangle_c|^2=2\|S^*[\sqrt c]F\|_2^2 .
\]
In a real orthonormal basis of symmetric matrices
$\QQ^\top=\QQ$ by cyclicity of the trace. Thus
$\|\QQ\iota_1\|=\|\iota_1^*\QQ\|\lesssim\sqrt{\beta_s}$
by \eqref{eq:lift-small}.
Also, with $F^\natural=\jj(F)[1/\sqrt c]$, \eqref{eq:ward} gives
\[
 \|\iota_1^*\QQ F\|_2^2
 =\sum_a\frac{\|P_a C F^\natural C P_a\|_2^2}{M_s^2 c_a}
 \le \frac{\|F^\natural C\|_2^2}{M_s^2\min_a c_a}
 \le \frac{2\|F\|_2^2}{M_s\min_a c_a}.
\]
Since $\|S\|\le(1-q)^{-1}\|\QQ\iota_1\|$, this proves \eqref{eq:cov}.

For the block from $b$ to $a$,
\[
 \|(\QQ_c)_{ab}\|_{\HS}
 \le \frac{2\|C_{ab}\|_2^2}{M_s c_a}=2c_b D_{ab}.
\]
Indeed each of the four maps from the scalar or matrix component
to either component has Hilbert--Schmidt norm at most
$\frac{\|C_{ab}\|_2^2}{M_s c_a}$. For the matrix-to-matrix map sum
$\|C_{ab}X C_{ba}\|_2^2$ over matrix units. For the other maps use
$|\Tr C_{ab}C_{ba}|\vee\|C_{ab}C_{ba}\|_2\le\|C_{ab}\|_2^2$.
In particular the squared Hilbert--Schmidt norm of row $a$ of
$\QQ_c$ on $L^2(c)$ is at most $4\sum_b c_bD_{ab}^2\lesssim J$.
Thus row $a$ and column $a$ of $\QQ$ have Hilbert--Schmidt norm
$O(\sqrt{Jc_a})$. The same bound, up to $(1-q)^{-1}$, holds for $S$,
since $\QQ$ commutes with its resolvent. Consequently
\[
 M_s c_a\E_s|u_a|^2=2\sum_b\|S_{ab}\|_{\HS}^2\lesssim_0 c_a .
\]
The three tensors in $M_s\sqrt{c_ac_b}\,t_{ab}$ have norms equal to
those of the $ab$ blocks of $2SS^\top,2SS^*,2S$, respectively.
Each product has the same row and column bounds up to a factor
$\|S\|\lesssim_q1$, proving \eqref{eq:feedback}.
\end{proof}

\subsection{Estimates for the noise and drift}

For $L=Z,U,L_0,U-Z$ or their adjoints, \eqref{eq:cov} and the
GOE covariance imply
\begin{equation}\label{eq:pair-test}
 \E_s|\Tr B^*LA|^2\lesssim_q M_s^{-1}
 \sum_a\frac{|A_a|^2|B_a|^2}{c_a}
 \le M_s^{-1}\|A\|_{4,c}^2\|B\|_{4,c}^2 .
\end{equation}
Indeed $\beta_s\le1$ and the squared norm of
$(\jj^*(BA^*))_a$ is at most $2|A_a|^2|B_a|^2$.
Write $D_a^{1/2}=[(\sqrt{D_{ab}})_b]$. Applying the first bound
to the trace and summing its entrywise version, we obtain
\begin{equation}\label{eq:noise-row}
 \E_s|(\jj^*(C_\alpha L X))_a|^2
 \lesssim_q c_a\|D_a^{1/2}X\|_2^2
\end{equation}
for square $X$, since $\|(C_\alpha)_{ab}\|_2^2=M_s c_ac_bD_{ab}$.
For a block inner product, put $f_S(j)=|S_j|^2/c_j$ and
$A_j=\frac{\|P_j C_\alpha^*P_a T\|_2^2}{M_s c_a}$. Then
\begin{equation}\label{eq:gram-trace}
 \E_s|[C_\alpha LS,T]_a|^2\lesssim_q\sum_j f_S(j) A_j
 \le |T_a|^2\min\left\{(P f_S)_a,\sqrt{r_a(P f_S^2)_a}\right\}.
\end{equation}
Here $A_j\le|T_a|^2P_{aj}$ and
$\sum_j A_j\le r_a|T_a|^2$ by \eqref{eq:ward}. Apply Cauchy--Schwarz
with weights $A_j$ for the second bound.

For $i,k\in[a]$ and $j,l\in[b]$, Cauchy--Schwarz gives
\begin{align*}
 \|\E_s u_a^1 C_{ab}Z_b\|_{\HS}^2
 &=\sum_{i,j}\left|\sum_{k,l}(C_{ab})_{kl}
            \E_s[(u_a^1)_{ik}(Z_b)_{lj}]\right|^2\\
 &\le\|C_{ab}\|_{\HS}^2\|\E_s u_a^1\otimes Z_b\|_{\HS}^2
 \le t_{ab}^2\|C_{ab}\|_{\HS}^2 .
\end{align*}
A scalar factor fixes the corresponding inner index. Thus $\|(\mathcal B_1)_{ab}\|_{\HS}\lesssim t_{ab}\|C_{ab}\|_{\HS}$. For
$T=\mathcal B_1,\mathcal B_2,\mathcal B$ or their adjoints, \eqref{eq:feedback} yields
\begin{equation}\label{eq:divided-row}
 \begin{aligned}
 \|P_aTX\|_{\HS}^2
 &\le\left(\sum_{b:D_{ab}>0}\frac{\|T_{ab}\|_{\HS}^2}{D_{ab}}\right)
               \|D_a^{1/2}X\|^2\\
 &\lesssim M_sc_a\sum_b c_b(t_{ab}^2+t_{ba}^2)\,\|D_a^{1/2}X\|^2
 \lesssim_0 \frac{c_a}{M_s}\|D_a^{1/2}X\|^2 .
 \end{aligned}
\end{equation}
By $c_aP_{ab}=c_bP_{ba}$,
\begin{equation}\label{eq:drift-row}
 \begin{aligned}
 \frac{|(TX)_a|^2}{c_a}
 &\lesssim_0\frac{\|D_a^{1/2}X\|_{\HS}^2}{M_s}
 =\frac1{M_s}\sum_bD_{ab}|X_b|^2=\frac{(Pf_X)_a}{M_s},\\
 \|TX\|_{\HS}^2&\lesssim_0\frac1{M_s}\sum_b c_b f_X(b)\sum_a P_{ba}
 \le \frac{\|X\|_{\HS}^2}{M_s}.
 \end{aligned}
\end{equation}

For $\ell_v=e^{v/2}\wedge L$ and $k$ from \eqref{eq:weight}, put
\begin{equation}\label{eq:kernel}
 \omega_v(a,b)=(1+|a-b|/\ell_v)^k,\qquad
 \|T\|_{o,v}^2=\sum_{a,b}\frac{\omega_v(a,b)^3}{\omega_v(o,a)}
                              \|T_{ab}\|_{\HS}^2 .
\end{equation}
Write $\omega=\omega_s$. Since $k>2$, summing over cells gives
$\sum_b c_b/\omega(a,b)\lesssim1$.

\begin{lemma}\label{lem:local-drift}
For any current cell $i$ and $T=VC,(\jj v+2\mathcal B_1)C$,
\begin{align}
 \|\mathcal B\|+\|v\|_\infty+\|V\|&\lesssim_*M_s^{-1/2},&
 \|\one_i v\|_c+M_s^{-1/2}\|VCP_i\|_2&\lesssim_*M_s^{-1},\label{eq:drift}\\
 \sup_o\|T\|_{o,s}^2&\lesssim_*M_s^{-1},&
 \sup_o\|C\|_{o,s}^2&\lesssim_*M_s .\label{eq:weighted-drift}
\end{align}
\end{lemma}

\begin{proof}
Write $\Omega_a=[(1+\rho_{ab})_b]$ and $n=k/2$.
By H\"older's inequality, \eqref{eq:moment} and \eqref{eq:cell},
\begin{equation}\label{eq:weighted-row}
 \|D_a^{1/2} C_\alpha \Omega_a^{3n}\|
 \le \Big(\sum_b c_bD_{ab}^2\omega(a,b)^6\Big)^{1/4}
  \|\Omega_a^{-3n}C_\alpha \Omega_a^{3n}\|_{2\to4}\lesssim_*1 .
\end{equation}
Hence \eqref{eq:divided-row} and \eqref{eq:moment} give
\[
 \|P_a\mathcal B_j C_\alpha \Omega_a^{3n}\|_2^2\lesssim_* c_a/M_s,\qquad
 \|P_a C_\alpha \Omega_a^{3n}\|_2^2\lesssim_*M_s c_a .
\]
The first bound holds also for $\mathcal B_j^*$. Divide by
$\omega(o,a)$ and sum in $a$ to obtain \eqref{eq:weighted-drift}
for these products.

Let $\chi_a=\omega(o,a)^{-1/2}$ and
$\psi_a=(1+\sigma\rho_{oa})^{-n}\asymp_\sigma\chi_a$ for $0<\sigma<1$.
Since $|\psi_a/\psi_b-1|\lesssim\sigma(1+\rho_{ab})^n$ and
$\|(\QQ_c)_{ab}\|\le 2c_b D_{ab}$, Schur's test in $L^2(c)$ and
\eqref{eq:moment} imply
$\|[\psi]\QQ_c[\psi]^{-1}\|\le q+C_0\sigma$. Fix $\sigma$ so that
this is less than $(1+q)/2$. By \eqref{eq:linear-field} and
$\chi_b^2\le\chi_a^2\omega(a,b)$,
\[
 \|\chi v\|_c^2\lesssim_0\|\chi g\|_c^2
 \le\frac2{M_s}\|\mathcal B C[\chi]\|_2^2
 \le\frac2{M_s}\|\mathcal B C\|_{o,s}^2\lesssim_*M_s^{-2}.
\]
Indeed $|(\jj^*(C\mathcal B C))_a|^2\le 2M_s c_a\|\mathcal B C P_a\|_2^2$.
The row estimate on $C$ now gives
$\|(\jj v)C\|_{o,s}^2\lesssim_*M_s\|\chi v\|_c^2$.
For $o\in i$, $\chi\asymp1$ on $i$, so
$\|VCP_i\|_2\lesssim\|VC\|_{o,s}$. Finally
\[
 |v_o|\le |g_o|+|(\QQ_cv)_o|\lesssim \|\mathcal B\|+
 \Big(\sum_b c_b\omega(o,b)D_{ob}^2\Big)^{1/2}\|\chi v\|_c
 \lesssim_*M_s^{-1/2}
\]
by \eqref{eq:ward}, \eqref{eq:drift-row} and \eqref{eq:moment}.
This proves \eqref{eq:drift} since $\|\jj v\|\le\sqrt2\|v\|_\infty$.
\end{proof}

\subsection{Resolvent products}

Let $\Theta$ transpose the matrix component of a pair. For a fixed
matrix $D$, Hermitian if $\alpha=+$ and symmetric if $\alpha=-$, set
\[
 \mathcal F_\alpha(D)=h\Theta\jj^*(G_s D G_\alpha^*),\qquad
 \mathsf Z_\alpha=W^{-2}\mathcal F_\alpha\jj .
\]
Thus $\mathsf Z_+=\KK$ and $\mathsf Z_-=\QQ$ on the respective spaces
of pairs. In the second case transposition acts trivially.
For the direct Brownian contraction,
\[
 \dd H_s G_s D G_\alpha^*\dd H_s
       =W^{-2}\jj(\mathcal F_\alpha(D))\,\dd s .
\]
In particular, the contribution of this contraction to the drift of
$\mathcal F_\alpha(D)$ is $\mathsf Z_\alpha\mathcal F_\alpha(D)$.

Put $B_\alpha^0=-C_\alpha Z$, $B_\alpha^1=C_\alpha U_\alpha$,
$B_\alpha=B_\alpha^0+B_\alpha^1$ and $A_\alpha=C_\alpha V_\alpha$.
At each time define
\[
 \mathcal F_\alpha^{T,S}(D)=h\Theta\jj^*\big(
 \mathsf R_s^{-1}T\mathsf R_s G_s D
              (\mathsf R_s^{-1}S\mathsf R_s G_\alpha)^*\big).
\]
Using \eqref{eq:ito} on the two factors and $\dd h=-h\,\dd s$ gives
\begin{equation}\label{eq:product-pair}
 \begin{aligned}
 \dd\mathcal F_\alpha(D)
 &=\big((\mathsf Z_\alpha-\mathrm I)\mathcal F_\alpha(D)
              +\mathcal E_\alpha(D)\big)\dd s+\mathcal M_\alpha(D)\sqrt{\dd s},\\
 \mathcal M_\alpha&=\mathcal F_\alpha^{B_+,\mathrm I}
                    +\mathcal F_\alpha^{\mathrm I,B_\alpha},\\
 \mathcal E_\alpha&=\mathcal F_\alpha^{A_+,\mathrm I}
       +\mathcal F_\alpha^{\mathrm I,A_\alpha}
       +\sum_{\substack{i,j=0,1\\i+j>0}}
              \E_s\mathcal F_\alpha^{B_+^i,B_\alpha^j}.
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:riccati}
For $\mathsf Z=\mathsf Z_\alpha$,
\begin{equation}\label{eq:riccati}
 \begin{gathered}
 \dd\mathsf Z=(\mathsf Z^2-\mathsf Z+E_{\mathsf Z})\,\dd s
                  +M_{\mathsf Z}\sqrt{\dd s},\qquad
 \|E_{\mathsf Z}\|\lesssim_*M_s^{-1/2},\\
 \|\E_s M_{\mathsf Z}^*M_{\mathsf Z}\|+
 \|\E_s M_{\mathsf Z}M_{\mathsf Z}^*\|\lesssim_*M_s^{-1}.
 \end{gathered}
\end{equation}
For every pair field $F$ in the respective space,
\begin{equation}\label{eq:pointwise-bracket}
 \E_s|(M_{\mathsf Z}F)_a|^2
 \lesssim_* \frac{c_a}{M_s}\sum_bD_{ab}|F_b|^2 .
\end{equation}
The scalar corners $\cP,Q$ satisfy the same estimates with
$\|E_{\mathsf Z}\|\lesssim_*M_s^{-1/2}+O(\beta_s)$.
\end{proposition}

\begin{proof}
Apply \eqref{eq:product-pair} to $D=\jj(F)/W^2$. In the notation
$F^\natural=\jj(F)[1/\sqrt c]$ we have
\[
 \mathcal F_\alpha^{T,S}(D)_a
 =\frac{(\Theta\jj^*(T C F^\natural (S C_\alpha)^*))_a}{M_s\sqrt{c_a}} .
\]
For $\beta=\pm$, \eqref{eq:ward}, \eqref{eq:feedback} and
\eqref{eq:drift} imply
\[
 \E_s\|P_a T C_\beta\|_2^2
 \lesssim_*
 \begin{cases}
  M_s c_a,& T=\mathrm I,B_\beta^0,\\
  c_a,& T=B_\beta^1,A_\beta .
 \end{cases}
\]
Indeed $\E_s Z C_\beta C_\beta^* Z\le\E_s Z(\Im C)Z=B$,
whereas $\E_s U_\beta U_\beta^*+V_\beta V_\beta^*
\lesssim_*M_s^{-1}\mathrm I$. Each summand of the drift error in
\eqref{eq:product-pair} has at least one factor from the second line.
Using $\|(\jj F)_b\|\le\sqrt2\,|F_b|$, we obtain
\[
 \sum_b\sqrt{c_b}\,\|(E_{\mathsf Z})_{ab}\|
 \lesssim\sum_{T,S}
 \frac{(\E_s\|P_a TC\|_2^2\,\E_s\|P_a SC_\alpha\|_2^2)^{1/2}}
      {M_s\sqrt{c_a}}\lesssim_*\sqrt{c_a/M_s}.
\]
Both error coefficients inherit the self-adjointness of $\KK$
or the transpose symmetry of $\QQ$. Schur's test with weight
$\sqrt c$ proves the drift estimate.

For the first martingale term use \eqref{eq:noise-row} and
\eqref{eq:weighted-row} to obtain
\[
 \E_s|\mathcal F_\alpha^{B_+,\mathrm I}(D)_a|^2
 \lesssim_q\frac{\|D_a^{1/2}C F^\natural C_\alpha^*P_a\|_2^2}{M_s^2}
 \lesssim_*\frac{\|F^\natural C_\alpha^*P_a\|_2^2}{M_s^2}
 \le\frac{2c_a}{M_s}\sum_bD_{ab}|F_b|^2 .
\]
Taking adjoints inside $\jj^*$ proves the same bound for the second
term. Sum in $a$ and use $\sum_a c_aD_{ab}\le1$ and the two symmetries
to deduce \eqref{eq:riccati}. For the scalar corner the additional
drift $(\mathsf Z^2)_{00}-\mathsf Z_{00}^2
=\mathsf Z_{01}\mathsf Z_{10}$ has norm $O(\beta_s)$ by
\eqref{eq:lift-small}.
\end{proof}

Next take a real $\Xi$ fixed at its starting time and put
$D=\Xi\Xi^\top$. By \eqref{eq:direction-def} and \eqref{eq:ito},
\begin{equation}\label{eq:compressed}
 \frac{\dd R}{R}=\mu\,\dd s+\sigma\sqrt{\dd s},\qquad
 \mu=\Im\Tr x_-^*Vx_+,\qquad
 \sigma=\Im\Tr x_-^*(U-Z)x_+ .
\end{equation}
When $\cX\le J$, \eqref{eq:drift}, \eqref{eq:pair-test} and
$\|x_\pm\|_2\le1$ imply
\begin{equation}\label{eq:logR}
 |\mu|+|b(\log R)|\lesssim_*M_s^{-1/2},\qquad
 \langle\log R\rangle'=\E_s\sigma^2
 \lesssim_q\frac{\|f\|_c^2}{M_s}\le\frac{\cX}{M_s}.
\end{equation}
For $X=x_\alpha$, $Y=x_+$ and $z=\mathcal Z_{\alpha+}$,
\[
 \frac{\ell}{R}\mathcal F_\alpha(D)_a
  =\left(z_a,\frac{(P_a Y X^* P_a)^\top}{\sqrt{c_a}}\right),\qquad
 \frac{\ell}{R}(\mathcal F_\alpha^{T,S}(D))^0=[S X,T Y].
\]
Write $\Pi=\Pi_{\alpha+}(X,Y)$ for the scalar component of
$\mathsf Z_\alpha$ applied to the matrix component of this pair.
For $\alpha=+$, $0\le (P_bYY^*P_b)^\top\le |P_bY|^2\mathrm I$.
Using \eqref{eq:lift-small} for the scalar output of a matrix field,
we obtain
\begin{equation}\label{eq:crossed}
 0\le \Pi_{++}(Y,Y)\le \sqrt c\,P f_Y,\qquad
 \|\Pi_{\alpha+}(X,Y)\|_2
 \le \sqrt{\beta_s}\,\|\sqrt{f_X f_Y}\|_c .
\end{equation}
Indeed the scalar-to-matrix block of $\mathsf Z_\alpha$
has squared norm at most $\beta_s$ by
$\|P_b C_\alpha\|^2\le M_s c_b r_b$ and reversibility, and the
opposite block has the same norm by symmetry.

The two scalar errors in \eqref{eq:product-pair}, multiplied by
$\ell/R$, are
\begin{equation}\label{eq:pair-differential}
 \begin{aligned}
 M(X,Y)&=[B_\alpha X,Y]+[X,B_+ Y],\\
 E(X,Y)&=[A_\alpha X,Y]+[X,A_+ Y]+
 \sum_{\substack{i,j=0,1\\i+j>0}}\E_s[B_\alpha^i X,B_+^j Y].
 \end{aligned}
\end{equation}
Taking the scalar component of \eqref{eq:product-pair} and using
$\dd(Rz)=R\,\dd z+z\,\dd R+\dd R\,\dd z$ gives
\begin{equation}\label{eq:norm-evol}
 \begin{aligned}
 \dd z&=\big((K_{\alpha+}-\gamma\mathrm I)z+\Pi+\widehat E\big)\,\dd s
                             +\widehat M\sqrt{\dd s},\\
 \widehat M&=M-\sigma z,\qquad
 \widehat E=E-\mu z-\E_s(\sigma\widehat M).
 \end{aligned}
\end{equation}
Here $K_{++}=\cP$, $K_{-+}=Q$ and $\gamma=-\partial_s\log(h\ell)$ equals $1/2$ before $\ell$
reaches $L$ and one afterwards. Complex conjugation gives the other
two entries since $\Xi$ is real.

\subsection{Continuation and local averages}\label{sec:averages}

Write $R_i=\Im(G_s)_{ii}$ and
$x_{\pm,i}=\mathsf R_s G_\pm e_i/\sqrt{R_i}$. By \eqref{eq:ito},
\[
 \frac{\dd(G_s)_{ij}}{\sqrt{R_iR_j}}
 =x_{-,i}^*\big(V\,\dd s+(U-Z)\sqrt{\dd s}\big)x_{+,j}.
\]
The squared drift and bracket densities are bounded by $C_*/M_s$
by \eqref{eq:stops}, \eqref{eq:pair-test} and \eqref{eq:drift}.
Consider
\begin{equation}\label{eq:halfplane}
 \mathfrak z_s=R_i\quad\text{or}\quad \mathfrak z_s=R_i+R_j+\ii X_s,\qquad
 X_s=\Re(G_s)_{ij}\ \text{or}\ \Im(G_s)_{ij}.
\end{equation}
Since $2\sqrt{R_iR_j}\le R_i+R_j$, the principal logarithm satisfies
\[
 |b(\log\mathfrak z)|^2+
 \langle\Re\log\mathfrak z\rangle'+\langle\Im\log\mathfrak z\rangle'
 \lesssim_*M_s^{-1}.
\]
Extend the integrands by zero at the first exit or the lifetime of
the solution. The drift is integrable by Cauchy--Schwarz and the martingale
has finite bracket. Thus all these logarithms have finite limits. Thus $G_s$ has a finite limit with $R_i>0$
and $y_a>0$. The limiting $Y_a$ are positive semidefinite, so the
imaginary part of the limiting inverse in \eqref{eq:adaptive} is
strictly negative. Since $\|\QQ\|\le q<1$, the implicit function
theorem continues the branch whenever the tests remain strict.

Set $\epsilon_s^2=(\log N)/M_s$, so that $\epsilon_0\asymp\sqrt{\log N}/W$. With high probability, for all
$\mathfrak z$ in \eqref{eq:halfplane} and $0\le v\le s\le\tau$,
\begin{equation}\label{eq:time}
 |\log\mathfrak z_s-\log\mathfrak z_v|\vee
 \max_a\left|\log\frac{y_a(s)}{y_a(v)}\right|
 \lesssim_{*,D'}\epsilon_0\sqrt{\log\frac{\ell(s)}{\ell(v)}}+\epsilon_s .
\end{equation}
Indeed, on the union $H$ of the intervals $J_j$ meeting $[v,s]$,
\[
 \int_H\frac{\dd t}{M_t}\lesssim
 \frac1{W^2}\log\frac{\ell(s)}{\ell(v)}+\frac1{M_s} ,
\]
since $M_s^{-1}$ is constant until $\ell=L$ and then grows
exponentially. On each of the $O(1+\log^2 N)$ such unions apply
\eqref{eq:matrix-tail} to the two real martingales from the left
endpoint, and Cauchy--Schwarz to the drift using $|H|\lesssim\log N$.
The same ratio bounds pass from the $R_i$ to their block averages.

For $s\le\tau$ and each integer $0\le j<s$ put $t_j=(j+1)\wedge s$ and
\[
 \mathcal H_j(t)=\QQ(t)-\QQ(j)-\int_j^t(\QQ(u)^2-\QQ(u))\,\dd u .
\]
By \eqref{eq:riccati} and \eqref{eq:matrix-tail}, with high probability
\[
 \sup_{j\le t\le t_j}\|\mathcal H_j(t)\|\lesssim_{*,D'}\epsilon_s .
\]
Since $\mathcal H_j(j)=0$, integration by parts gives
\[
 \QQ(s)-e^{-s}\QQ(0)-\int_0^s e^{t-s}\QQ(t)^2\,\dd t
 =\sum_{0\le j<s}\left(e^{t_j-s}\mathcal H_j(t_j)-\int_j^{t_j}e^{t-s}\mathcal H_j(t)\,\dd t\right).
\]
Since $\sum_{0\le j<s}e^{t_j-s}\le 1+(1-e^{-1})^{-1}$,
\begin{equation}\label{eq:gap-flow}
 \begin{aligned}
 \|Q(s)\|\le\|\QQ(s)\|
 &\le e^{-s}q_0+(1-e^{-s})q^2+C_{*,D'}\epsilon_s\sum_{0\le j<s}e^{t_j-s}\\
 &\le e^{-s}q_0+(1-e^{-s})q^2+C'_{*,D'}\epsilon_s<q .
 \end{aligned}
\end{equation}
Here $\max\{q_0,q^2\}<q$ and $b_{D'}$ is sufficiently large.

Fix a cell $B$ of $J_j$, write $R=\ell(j)$ and $u_*=\max J_j$.
Follow the pairs $(\nu_d,\mathcal T_d)_{d\in B}$ for
$0\le s\le u_*\wedge\tau$, with the ordinary direct sum norm.
At most $O(R^2/\ell^2)$ current cells meet $B$, hence
$\sum_{d\in B}c_d\lesssim R^2/\ell^2$.
For the drift $A$ and the real covariance density $K$,
\eqref{eq:drift}, \eqref{eq:feedback} and \eqref{eq:cov} imply
\begin{align*}
 \|A\|_2^2&=\ell^2\|\one_B v\|_c^2\lesssim_*\frac{R^2}{M_s^2},\\
 \Tr K&=\ell^2\sum_{d\in B}c_d\E_s|u_d|^2
                   \lesssim_0\frac{R^2}{M_s},\\
 \|K\|&\le\ell^2\sup_{\|F\|_c=1}\E_s|\langle F,u\rangle_c|^2
                   \lesssim_q\frac{\ell^2}{M_s}.
\end{align*}
Since $u_*\lesssim\log N$, the integrated drift and trace are bounded
by $C_*R\epsilon_{u_*}^2$ and $C_*R^2\epsilon_{u_*}^2$, respectively,
while
\[
 \int_0^{u_*\wedge\tau}\|K\|\,\dd s
 \lesssim_q\int_0^{u_*}\frac{\dd s}{W^2h}
 \le\frac{\ell(u_*)^2}{M_{u_*}}\lesssim\frac{R^2}{M_{u_*}}.
\]
Use \eqref{eq:hilbert-tail} with $x=C_{D'}\log N$ and sum over
the cells. By \eqref{eq:init} and
$\|\mathcal T_d(0)\|_{\HS}\lesssim W^{-1}$, with high probability
\begin{equation}\label{eq:mass-field}
 \sum_{d\in B}(|\nu_d(s)-m|^2+\|\mathcal T_d(s)\|_{\HS}^2)
 \lesssim_{*,D'}R^2\epsilon_{u_*}^2,\qquad 0\le s\le u_*\wedge\tau .
\end{equation}
For large $b_{D'}$, $\|\one_B y\|_2$ is between $\tfrac12$ and
$\tfrac32$ times $\sqrt{|B|}\Im m$ by the triangle inequality.
This improves \eqref{eq:cell-mass} also for the incoming cells at a
switch.

For $1\le r\le\ell(s)$ take $v=2\log r$.
By \eqref{eq:time}, increasing $b_{D'}$ so the coefficient of
$\sqrt{\log(\ell(s)/r)}$ is small,
$y_d(s)^2\lesssim(\ell(s)/r)y_d(v)^2$.
The ball $B(a,r)$ meets $O(1)$ cells at $v$, whence
\begin{equation}\label{eq:volume}
 c_s(B)\asymp1\quad(s\in J_j\cap[0,\tau]),\qquad
 c_s(B(a,r))\lesssim \frac{r}{\ell(s)}\,c_v(B(a,r))
 \lesssim\frac{r}{\ell(s)} .
\end{equation}
Finally $r_a\le\|\mathcal T_a\|_{\HS}/y_a$ and $c_a/y_a^2=\ell^{-2}$.
Sum \eqref{eq:mass-field} over current cells with weights
$w(\rho(o,B))^{-2}$. Since $\epsilon_{u_*}\asymp\epsilon_s$ on
$J_j$ and $\sum_B w(\rho(o,B))^{-2}\lesssim_0 1$, we obtain
\begin{equation}\label{eq:local-mass}
 \sup_o\left(\sum_a\frac{c_a}{w(\rho_{oa})^2}
   \left(\frac{|\nu_a-m|^2+\|\mathcal T_a\|_{\HS}^2}{y_a^2}
                +r_a^2\right)\right)^{1/2}\lesssim_{*,D'}\epsilon_s .
\end{equation}
In particular $\beta_s\lesssim_{*,D'}\epsilon_s$ by \eqref{eq:rows}.

\section{The boundary form of the lattice energy}\label{sec:energy}
\subsection{Comparison of the path and lattice energies}

Recall from \eqref{eq:metric} that $\Gamma^\circ(s)=(M_s/M_0)[c]$.
By \eqref{eq:time}, with high probability, for $0\le v\le s\le\tau$,
\begin{equation}\label{eq:time-energy}
 \left|\log\frac{\Gamma^\circ_{aa}(s)}{\Gamma^\circ_{aa}(v)}+s-v\right|
 \le\delta(1+s-v),\qquad \delta=C_{*,D'}\epsilon_{s_\eta}\le\tfrac12 .
\end{equation}
The same bound holds for every diagonal entry of $\mathsf D^2$.
Separate the quadratic drift in \eqref{eq:flux} by writing
\begin{equation}\label{eq:energy-flow}
 \dd\mathcal U=\dd\cJ+\cJ\Gamma^{-1}\cJ\,\dd s
             =\dd\mathcal N+\mathcal R\,\dd s ,
\end{equation}
where $\mathcal N$ is the martingale part starting at zero.
For absolutely continuous paths use integration by parts to define
the integral against $\mathcal N$, and set
\[
 \mathfrak a_t(w)=\cE_+(w_0)+\int_0^t\|\dot w_s\|_{\Gamma(s)}^2\,\dd s .
\]

\begin{proposition}\label{prop:path-comparison}
With high probability, for all $t\le\tau$ and all paths $w,z$ of finite
energy in $\bbX$,
\begin{equation}\label{eq:action}
 \left|\int_0^t\langle w_s,\dd\mathcal U_s\,z_s\rangle\right|
 \le\delta\sqrt{\mathfrak a_t(w)\mathfrak a_t(z)} .
\end{equation}
\end{proposition}

We take the constant in $\delta$ large enough for both \eqref{eq:time-energy}
and \eqref{eq:action}. By self-adjointness it suffices to take $w=z$ and polarize after
rescaling the two paths. Constant scalar fields with zero matrix
component are annihilated by both terms in \eqref{eq:energy-flow}.

\subsection{The differential of the quadratic form}

Fix $x=(f,Z_1)\in\bbX$, $F=[f]$ and $R=[1/y]Z_1$.
In \eqref{eq:energy-derivatives} take $H$ block diagonal and complex symmetric.
Write
$A=(C^{-1}-H)^{-1}$, $B'=B+\Im H$ and let $e$ be the ratio
of the new $h$ to its present value. We differentiate in $H,e$ independently.
On the solution branch denote the new fields by $y',Y'$.
The trace expression below extends the form off this branch as a
function of $(H,e)$. We differentiate that expression, so the two
parameters need not give independent solutions of the implicit equation.
Since $B'_a=e(y'_a\mathrm I+Y'_a)/y_a$ and
$(\Im A)_{aa}=W^2 h y_a Y'_a$, substitution in \eqref{eq:flux} gives
\begin{align*}
 M_0\langle x,\cJ x\rangle
 &=\Im\Tr(F^2 B'+2eFR)A+eW^2 h\|Z_1\|_2^2
    -\Tr (FB'+eR)^\top A(FB'+eR)A^*\\
 &=J_{00}+2eJ_{01}+eW^2 h\|Z_1\|_2^2-e^2J_{11},
\end{align*}
where $J_{00}$ is the value at $R=0$ with the matrix norm term omitted,
$J_{01}=\Im\Tr FRA-\Tr FB'A R A^*$ and
$J_{11}=\Tr R^\top A R A^*$. The two cross terms in the last trace
coincide by $A^\top=A$.

At $H=0,e=1$ the drift operator is
$\mathcal L-\partial_e+\mathcal D$. We have
$\mathcal L A=0$, $\mathcal L B'=-B$, $D_Z B'=0$.
Thus $\mathcal L-\partial_e$ differentiates the first two terms
in the first line to minus their sum and each factor $FB'+eR$
to $-L$, where $L=FB+R=[1/y]\jj(\UU x)$. The cross term is
\[
 \E_s\Tr L^\top C Z C L C^*Z C^*
 =\Tr L^\top C[1/y]\jj(\KK\UU x)C^*
 =M_0 e^{-s}\langle\UU x,\KK^2\UU x\rangle
\]
by the GOE contraction in \eqref{eq:riccati}. Hence this part of the
drift is $-M_0 e^{-s}\|(\mathrm I-\KK)\UU x\|^2
=-M_0\langle x,\cJ\Gamma^{-1}\cJ x\rangle$. Only $\mathcal D$
contributes to $\mathcal R$.

Use $[F,A]=FA-AF$ and put
\[
 X_H=[F,A],\quad D_H=\mathrm I-2\ii A^* B',\quad
 S_H=B'D_H=((B')^{-1}+2\ii A)^{-1}.
\]
Write $X,D_{\rm s},S$ for their values at zero. For every symmetric
block diagonal direction $L$,
\begin{equation}\label{eq:center-derivative}
 D_L J_{00}=\Im\Tr L X_H^\top S_H X_H,\qquad
 D_L J_{01}=\Im\Tr L A R D_H X_H .
\end{equation}
Indeed, for $L=P_aLP_a$ subtract $f_a$ from $f$, using
$\Im A=A^*B'A=AB'A^*$. Then $F\Im L=0$. Differentiating
$A$ to $ALA$ and pairing the two conjugate terms in each product
gives
\[
 \Im\Tr L X_H^\top B' X_H-
 2\Re\Tr L X_H^\top B'A^*B'X_H
\]
for $J_{00}$ and the same expression with $X_H^\top B'$ replaced
by $AR$ for $J_{01}$. Sum over $a$.

\paragraph{Quadratic variation.}
Write $\iota f=(f,0)$ and $O_a(f)=\sum_bP_{ab}|f_b-f_a|^2$.
Since $\|XP_a\|_2^2=M_s c_a O_a(f)$ and $\|S\|\lesssim1$,
polarization of \eqref{eq:center-derivative} and \eqref{eq:pair-test}
give
\begin{equation}\label{eq:twice-centered-bracket}
 \frac{\E_s|\langle\iota f,\dd\mathcal N\,\iota g\rangle|^2}{\dd s}
 \lesssim_q\frac{M_s}{M_0^2}\sum_a c_a O_a(f)O_a(g).
\end{equation}
For a single row write $e^{-s/2}\UU=\mathbb A\mathsf D$ and set
\[
 \mathbb A_a(p,T)=(p,D_a^0p+T),\qquad
 \mathbb T_a(p,T)=p\,\Im u_a .
\]
By \eqref{eq:ito} and \eqref{eq:riccati},
\[
 \frac{\mathsf D^{-1}\dd\mathcal N\mathsf D^{-1}}{\sqrt{\dd s}}
 =\mathbb T^*(\mathrm I-\KK)\mathbb A+
  \mathbb A^*(\mathrm I-\KK)\mathbb T-\mathbb A^* M_{\KK}\mathbb A .
\]
In row $a$ subtract $\iota(f_a\one)$ from $x$. We have
$\|\mathbb A_a\|\lesssim1$, $\E_s\|\mathbb T_a\|^2\lesssim_*M_s^{-1}$
by \eqref{eq:feedback}, and
$\|\KK_{ab}\|\lesssim\sqrt{c_ac_b}D_{ab}$ by \eqref{eq:full-kernels}.
As $\sqrt{c_ac_b}D_{ab}\sqrt{c_b/c_a}=P_{ab}$, Jensen's inequality
for the first two terms and \eqref{eq:pointwise-bracket} for the last yield
\begin{equation}\label{eq:weighted-bracket}
 \frac{\E_s|(\mathsf D^{-1}\dd\mathcal N x)_a|^2}{\dd s}
 \lesssim_* \frac{c_a}{M_0}\sum_b(\mathrm I+P)_{ab}
 \big(|f_b-f_a|^2+\|R_b\|_{\HS}^2\big).
\end{equation}

\paragraph{Drift.}
Put $T=(\jj v+2\mathcal B_1)C$ and
$\mathcal V(R)=V C R+\E_s U C R C^* L_0^*$.
Differentiating \eqref{eq:center-derivative} in the directions
of \eqref{eq:energy-derivatives}, we obtain
\begin{align*}
 \mathcal D J_{00}&=\Im\Tr\big([T,F]S X+
             \E_s U X^\top (D_{L_0}S_H) X\big),\\
 \mathcal D J_{01}&=\Im\Tr \mathcal V(R)D_{\rm s} X,\qquad
 \mathcal D J_{11}=2\Re\Tr C^* R^\top C\,\mathcal V(R).
\end{align*}
Indeed $S_H^\top=S_H$ and $U^\top=U$, so differentiating the
two commutators gives twice
$\Tr \E_s(U D_{L_0}X_H^\top)S X=\Tr[\mathcal B_1 C,F]S X$.
For the mixed term use
\[
 D_{L_0}X_H=C L_0 X+X L_0 C,\qquad
 D_{L_0}D_H+D_{\rm s}C L_0=C^* L_0^*D_{\rm s}.
\]
The derivatives of $A$ and the term $X L_0 C$ give respectively
$\mathcal B_1 C R$ and $\mathcal B_2 C R$ in $\mathcal V(R)$.
For $J_{11}$ differentiate the two conjugate factors in the trace,
using $\mathcal D A=CVC$.

We use one estimate for both contractions. For a fixed matrix $H$ and
$L=L_0,L_0^*$ set $K=\E_s U H C^*L$. As in \eqref{eq:divided-row},
$\|K_{ab}\|_2\lesssim t_{ab}\|(H C^*)_{ab}\|_2$. Hence by \eqref{eq:feedback}
and \eqref{eq:ward},
\[
 \|P_a K\|_2^2\lesssim \|P_aH\|_2^2
       \sum_b t_{ab}^2M_s c_b\lesssim_*M_s^{-1}\|P_aH\|_2^2 .
\]
For any matrix $D$, H\"older's inequality with exponents $2,4,4$
and \eqref{eq:cell} give
\begin{align*}
 |\Tr P_a K C^*D P_a|
 &\lesssim\sum_b t_{ab}\|(H C^*)_{ab}\|_2\|(C^*D)_{ba}\|_2\\
 &\lesssim_*M_s^{-1}\|CH^*P_a\|_{4,c}\|C^*D P_a\|_{4,c}
 \lesssim_*M_s^{-1}\|P_aH\|_2\|D P_a\|_2 .
\end{align*}
The row bound with $H=CR$ and \eqref{eq:drift} imply
$\|\mathcal V(R)\|_2\lesssim_*M_s^{-1/2}\|CR\|_2\le C_*\|R\|_c$.
Since
\[
 D_{L_0}S_H=(\mathrm I-2\ii B C^*)(\Im L_0)D_{\rm s}
                    -2\ii B C^*L_0 C^* B ,
\]
the first term costs $O_*(M_s^{-1}\|X\|_2^2)$ in $\mathcal D J_{00}$
by Cauchy--Schwarz, \eqref{eq:feedback} and $\Im L_0=\Im U/2$.
The second has the same bound by the trace estimate above with
$H=X^\top B$, $D=BX$, summed in $a$.
Using $\|C^*R^\top C\|_2\le\sqrt{M_s}\|R\|_c$, we have proved
\begin{equation}\label{eq:drift-commutators}
 M_0|\langle x,\mathcal R x\rangle|
 \lesssim_* \|X\|_2\big(\|[T,F]\|_2+M_s^{-1}\|X\|_2+\|R\|_c\big)
                  +\sqrt{M_s}\|R\|_c^2 .
\end{equation}

\subsection{Extension from the block lattice}\label{sec:conv}

Set $S=2\log L$. Let $A_v$ be convolution with the periodization of
the probability on $\Z^2$ proportional to
$\prod_{i=1}^2(1-|x_i|/\ell_v)_+$, and put $\Phi_v=A_v^2$.
Then $\Phi_0=\mathrm I$, $\dot\Phi_v=2A_v\dot A_v$ and
$\Phi_S f=L^{-2}\sum_x f(x)$, since the $L\Z$ translates of the
one-dimensional tent of radius $L$ sum to one. The kernels are
absolutely continuous in $v$ and their first spatial differences
are $O(\ell_v^{-3})$. The derivative of the probability
is even, has sum zero and bounded $\ell^1$ norm, as the normalizing
sum is comparable to $\ell_v^2$ with derivative $O(\ell_v^2)$.
Thus $|\widehat{\dot A_v}(\xi)|\lesssim\min\{1,\ell_v^2|\xi|^2\}$
on $[-\pi,\pi]^2$. By Plancherel,
\begin{equation}\label{eq:hat-square}
 \int_0^S\frac{\|\dot A_v f\|_2^2}{\ell_v^2}\,\dd v\lesssim\cE(f),
 \qquad
 \int_1^L\min\{1,r^4|\xi|^4\}\frac{\dd r}{r^3}\lesssim|\xi|^2 .
\end{equation}

For $H=A_v,\Phi_v$, write $\omega=\omega_v$ as in \eqref{eq:kernel}.
The support of the kernel lies in $B(0,C\ell_v)$ and its size is
$O(\ell_v^{-2})$. For $\nabla$ the two forward differences we have
\[
 |Hf(x)-Hf(y)|^2\lesssim\omega(x,y)^2
                  \sum_p\frac{|\nabla f(p)|^2}{\omega(x,p)}.
\]
Indeed apply Jensen's inequality to $H\nabla f$ along a shortest
path, using $\omega(x,p)\le\omega(x,y)\omega(a,p)$ on the path
and $|x-y|^2\le\ell_v^2\omega(x,y)$.
Summing against $\|T_{xy}\|_{\HS}^2$ and taking row differences for
a matrix $Z$ with $Z\one=0$ gives
\begin{equation}\label{eq:joint-tests}
 \begin{aligned}
 \|[[Hf],T]\|_2^2&\lesssim\sum_p|\nabla f(p)|^2\|T\|_{p,v}^2,\\
 \|ZHf\|_2^2&\lesssim\ell_v^2\sum_p|\nabla f(p)|^2\|Z\|_{p,v}^2 .
 \end{aligned}
\end{equation}
In the second estimate apply Cauchy--Schwarz to
$\sum_y Z_{xy}(Hf(y)-Hf(x))$ with $\sum_y\omega(x,y)^{-1}\lesssim\ell_v^2$.
This also holds for a vector at each output site.

Fix $s\le\tau$ and use $c=c_s$, $\ell=\ell_s$. For $v\le s$,
\eqref{eq:volume} gives $c(B(x,C\ell_v))\lesssim\ell_v/\ell$.
Since $|\dot\Phi_v f(x)|^2\lesssim\ell_v^{-2}
\sum_{|x-p|\le C\ell_v}|\dot A_v f(p)|^2$, summation in $x$
and interpolation with the supremum bound yield
\[
 \|\dot\Phi_v f\|_{p,c}
 \lesssim\left(\frac{\ell_v}{\ell}\right)^{1/p}
       \frac{\|\dot A_v f\|_2}{\ell_v},\qquad 2\le p\le\infty .
\]
Integrating for $p=2,4$ by \eqref{eq:hat-square} and
$\int_0^{s\wedge S}(\ell_v/\ell)^{2/p}\,\dd v\le p$
gives $\|f-\Phi_sf\|_{p,c}\lesssim\sqrt{\cE(f)}$.
Since $c(Q)\asymp1$ on each cell, the difference estimate above yields
\[
 \ell^{-2}\|\Phi_sf\|_2^2+\|\Phi_sf\|_{4,c}^2
 \lesssim\sum_Q\sup_Q|\Phi_sf|^2
 \lesssim\|\Phi_sf\|_c^2+\sum_Q\operatorname{osc}_Q(\Phi_sf)^2
 \lesssim\|f\|_c^2+\cE(f).
\]
Here $\sum_Q\sup_{x\in Q}\omega_s(x,p)^{-1}\lesssim1$.
Averaging translations of length $O(\ell)$ also gives
$\|f-\Phi_sf\|_2\lesssim\ell\|\nabla f\|_2$. Thus
\begin{equation}\label{eq:embed}
 \ell^{-2}\|f\|_2^2+\|f\|_{4,c}^2\lesssim\|f\|_c^2+\cE(f).
\end{equation}

For a path $w$ put $f=w_0^0$, $\phi_v=\iota\Phi_v f$, $p_v=w_v-\phi_v$.
The bound on $\dot\Phi_v$ at $s=v$ and \eqref{eq:hat-square} give
$\int_0^t\|\mathsf D_v\dot\phi_v\|_2^2\,\dd v\lesssim\cE(f)$.
Since $p_0=(0,w_0^1)$, by \eqref{eq:time-energy}
\[
 \|\mathsf D_v p_v\|_2\lesssim e^{-v/4}\|w_0^1\|_2+
 \int_0^v e^{-(v-u)/4}\|\mathsf D_u\dot p_u\|_2\,\dd u .
\]
Young's inequality and $\mathsf D^2\asymp\Gamma$ now give
\begin{equation}\label{eq:path-remainder}
 \int_0^t\big(\|\mathsf D_v p_v\|_2^2+\|\mathsf D_v\dot p_v\|_2^2+
       \|\mathsf D_v\dot\phi_v\|_2^2\big)\,\dd v\lesssim\mathfrak a_t(w).
\end{equation}

\subsection{The error in the boundary form}\label{sec:mart}
\paragraph{The drift.}
With $F=[w_s^0]$, for $D=C,T,M_s^{-1}C$ use \eqref{eq:joint-tests}
and \eqref{eq:weighted-drift} to obtain
\begin{align*}
 \frac{\|[F,D]\|_2^2}{M_0}
 &\lesssim\frac{\cE(f)}{M_0}\sup_o\|D\|_{o,s}^2+
 \sum_a\frac{|(p_s^0)_a|^2}{M_0}
             \big(\|P_aD\|_2^2+\|DP_a\|_2^2\big)\\
 &\lesssim_*
 \begin{cases}
 \cE(f)+\|\mathsf D_s p_s\|_2^2,&D=C,\\
 M_s^{-2}\cE(f)+M_s^{-1}\|\mathsf D_s p_s\|_2^2,&D=T,M_s^{-1}C .
 \end{cases}
\end{align*}
Indeed the sum of the two squared block norms is $O(M_s c_a)$
for $C$ by \eqref{eq:ward}, and $O_*(c_a)$ otherwise by
\eqref{eq:drift} and \eqref{eq:drift-row}. For $R=[1/y]w_s^1$
we have $M_s\|R\|_c^2/M_0=e^{-s}\|w_s^1\|_2^2\le\|\mathsf D_s p_s\|_2^2$.
As $t\lesssim\log N\lesssim M_{s_\eta}\le M_s$, \eqref{eq:path-remainder}
and \eqref{eq:drift-commutators} imply by Cauchy--Schwarz
\[
 \int_0^t|\langle w_s,\mathcal R_s w_s\rangle|\,\dd s
 \lesssim_*
 \left(\sqrt{\log N}\sqrt{\frac1{M_{s_\eta}}+
          \frac{\log N}{M_{s_\eta}^2}}+\frac1{\sqrt{M_{s_\eta}}}\right)
             \mathfrak a_t(w)\lesssim_*\epsilon_{s_\eta}\,\mathfrak a_t(w).
\]

\paragraph{The martingale.}
Stop $\mathcal N$ and $\mathsf D$ at $\tau$, setting them to zero
and $\mathrm I$, respectively, off the initial event. Extend both
constantly beyond $s_\eta$.
Use the bracket estimates on the events of \eqref{eq:init},
\eqref{eq:volume} and \eqref{eq:time-energy}, and the martingale
inequalities under the original law. Subtract each martingale value
from its average over the next unit interval. More precisely, put
\begin{align*}
 B_v(t)&=\int_0^1\mathcal N_{(v+r)\wedge t}\,\dd r-\mathcal N_{v\wedge t},
 \qquad
 B'_v(t)=\mathcal N_{(v+1)\wedge t}-\mathcal N_{v\wedge t},\\
 \dd_v B_v(t)&=B'_v(t)\,\dd v-\dd_v\mathcal N_{v\wedge t}.
\end{align*}
For fixed $v$ both differences are martingales in $t$, with
increments supported on $(v,v+1]$. Since $\mathsf D_v$ is known at $v$,
the last two components below are local martingales starting at $v$.
Put
\[
 F_v(t)=\begin{pmatrix}
    \ell_v A_v\iota^*\mathcal N_{v\wedge t}\iota\\
    \mathsf D_v^{-1}B_v(t)\iota\\
    \mathsf D_v^{-1}B'_v(t)\iota
 \end{pmatrix} A_v .
\]
Set $\dd\mu(v)=\dd v+\delta_0(\dd v)$ on $[0,S]$, with a unit atom
at zero. We claim that with high probability
\begin{equation}\label{eq:joint-sum}
 \sup_{0\le v\le v+r\le s_\eta,\ r\le1}
 \|\mathsf D_v^{-1}(\mathcal N_{v+r}-\mathcal N_v)\mathsf D_v^{-1}\|^2+
 \sup_{o,t}\int_{[0,S]}\ell_v^2\|F_v(t)\|_{o,v}^2\,\dd\mu(v)
 \lesssim_{*,D'}\epsilon_{s_\eta}^2 .
\end{equation}

By symmetry, with $p=w-\phi$, we have
\[
 \langle w,\dd\mathcal N\,w\rangle
 =\langle\phi,\dd\mathcal N\,\phi\rangle+
    \langle p,\dd\mathcal N\,(w+\phi)\rangle .
\]
Use the pathwise integration by parts of Section~\ref{sec:energy}.
For the first term integrate up to $S$ against
$\mathcal N_{v\wedge t}$. The endpoint vanishes since $\phi_S$
is constant. For the second use $\dd\mathcal N_{v\wedge t}
=B'_v(t)\,\dd v-\dd_v B_v(t)$ up to $t$, where $B_t(t)=0$.
Writing $B_v=B_v(t)$ and $B'_v=B'_v(t)$, and using
$\dot\Phi_v=2A_v\dot A_v$, we obtain
\begin{align*}
 \int_0^t\langle w_s,\dd\mathcal N_s w_s\rangle
 &=\int_0^S\left\langle
   \begin{pmatrix}-4\dot A_v f/\ell_v\\ 2\mathsf D_v\dot p_v\\ 2\mathsf D_vp_v\end{pmatrix},
                         F_v(t)A_v f\right\rangle\,\dd v
    +2\langle p_0,B_0\phi_0\rangle\\
 &\quad+\langle p_0,B_0p_0\rangle
       +\int_0^t\big(2\langle p_v,B_v\dot w_v\rangle+\langle p_v,B'_v p_v\rangle\big)\,\dd v .
\end{align*}
Indeed the two derivative terms containing $p$ combine to
$2\langle\dot p,B\phi\rangle+2\langle p,B\dot w\rangle$.
Set the last two components of the column to zero for $v>t$.
For $v\ge S$ both $B_v$ and $B'_v$ annihilate $\phi_v$.

Since $F_v(t)\one=0$, \eqref{eq:joint-tests} and
\eqref{eq:joint-sum} give
\[
 \int_{[0,S]}\|F_v(t)A_v f\|_2^2\,\dd\mu(v)
 \lesssim_{*,D'}\epsilon_{s_\eta}^2\cE(f).
\]
The atom at zero controls the mixed boundary term. Since
$A_0=I$ and $\mathsf D_0p_0=(0,w_0^1)$,
\[
 |\langle p_0,B_0\phi_0\rangle|
 =|\langle\mathsf D_0p_0,\mathsf D_0^{-1}B_0\iota f\rangle|
 \le\|w_0^1\|_2\|F_0(t)f\|_2 .
\]
Thus Cauchy--Schwarz, \eqref{eq:hat-square}
and \eqref{eq:path-remainder} bound the first line by
$C_{*,D'}\epsilon_{s_\eta}\sqrt{\mathfrak a_t(w)\cE(f)}$.
For the second line the first supremum in \eqref{eq:joint-sum}
bounds $B_v,B'_v$ between two factors $\mathsf D_v^{-1}$.
This gives
\[
 C_{*,D'}\epsilon_{s_\eta}\left(\|w_0^1\|_2^2+
 \int_0^t(\|\mathsf D_vp_v\|_2^2+\|\mathsf D_v\dot w_v\|_2^2)\,\dd v\right)
 \lesssim_{*,D'}\epsilon_{s_\eta}\mathfrak a_t(w).
\]
Together the two bounds give \eqref{eq:action}.

\paragraph{Proof of \eqref{eq:joint-sum}.}
For the first bound take integer $v=j$. Summing
\eqref{eq:weighted-bracket} against the two marginals of $c_aP_{ab}$
gives
\[
 \E_s\|\mathsf D_s^{-1}\dd\mathcal N_s x\|_2^2
 \lesssim_*M_s^{-1}\|\mathsf D_s x\|_2^2\,\dd s .
\]
Thus for $j<s\le(j+2)\wedge\tau$ and a unit vector $u$,
\[
 \frac{\E_s\|\mathsf D_j^{-1}\dd\mathcal N_s\mathsf D_j^{-1}u\|_2^2}{\dd s}
 \lesssim_*\frac{\|\mathsf D_s\mathsf D_j^{-1}\|^4}{M_s}
 \lesssim \frac1{M_{s_\eta}}
\]
by \eqref{eq:time-energy}. Apply \eqref{eq:matrix-tail} to the
self-adjoint martingale $\mathsf D_j^{-1}(\mathcal N_s-\mathcal N_j)\mathsf D_j^{-1}$
on this interval in dimension $L^2(1+W^4)\le2N^2$ and sum over
$O(1+\log N)$ integers. If $j\le v<j+1$ then $[v,v+1]\subset[j,j+2]$
and $\mathsf D_v\asymp\mathsf D_j$.

For the integral bound fix $v\in[0,S]$, put
$\psi_x=\ell_v^2 A_v\one_{\{x\}}$ and $\omega=\omega_v$. We claim
\[
 \ell_v^4\omega(x,y)^4\frac{\E_s|(\dd F_v)_{xy}|^2}{\dd s}
 \lesssim_* W^{-2}e^{-|s-v|/2}
 \begin{cases}
   \ell_v^{-2},&s\le v,\\
   c_x(s),&s>v .
 \end{cases}
\]
For $s\le v$ the nonzero component is
$\ell_v^{-3}\langle\iota\psi_x,\dd\mathcal N_s\,\iota\psi_y\rangle$.
We have $\omega(x,b)^5 O_b(\psi_x)\lesssim_* e^{s-v}$ by
\eqref{eq:moment}, since
$|\psi_x(b)-\psi_x(d)|\lesssim e^{(s-v)/2}\rho_{bd}$
and a nonzero difference requires $\omega(x,b)\lesssim(1+\rho_{bd})^k$.
Use $\omega(x,y)\le\omega(x,b)\omega(b,y)$ in
\eqref{eq:twice-centered-bracket}. The left side above is at most
\[
 \frac{C_*e^{2(s-v)}}{W^2\ell_v^2}
             \sum_b\frac{c_b(s)}{\omega(x,b)}
 \lesssim_* \frac{e^{s-v}}{W^2\ell_v^2}
\]
by counting current cells. For $s>v$ only $s\le v+1$ contributes.
The two coefficients multiplying $\dd\mathcal N_s$ in $B_v,B'_v$
are $1+v-s$ and $1$. Since $\ell_s\asymp\ell_v$ and
$\mathsf D_s\asymp\mathsf D_v$, \eqref{eq:weighted-bracket} bounds the
same left side by
$C_*c_x(s)\omega(x,y)^4 O_x(\psi_y)/M_0\lesssim_* c_x(s)/W^2$
by \eqref{eq:moment} and the support of $\psi_y$.

Both spatial factors sum to $O(1)$ in $x$ against
$1/\omega(o,x)$ by \eqref{eq:volume}. Summation in $y$ with
$1/\omega(x,y)$ costs $O(\ell_v^2)$. Consequently
\[
 \ell_v^2 \E_s\|\dd F_v\|_{o,v}^2/\dd s
 \lesssim_* W^{-2} e^{-|s-v|/2}.
\]
At fixed $o$ view $(\ell_v F_v(t))_{0\le v\le S}$ as a local martingale
in the Hilbert space with squared norm
$\int_{[0,S]}\|\cdot\|_{o,v}^2\,\dd\mu(v)$.
Its bracket trace is $O_*((1+S)/W^2)$. For a unit functional
with component norms $b(v)$ the bracket is at most
\[
 \frac{C_*}{W^2}\int_{\R}
    \Big(\int_{[0,S]}e^{-|s-v|/4} b(v)\,\dd\mu(v)\Big)^2\,\dd s
 \lesssim_*\frac1{W^2}
 \Big(b(0)^2+\int_0^S b(v)^2\,\dd v\Big)=\frac1{W^2}
\]
by conditional Cauchy--Schwarz and Young's inequality.
After localization of the coefficients and $\mathsf D^{-1}$ these
computations follow from the It\^o isometry at fixed $N$.
Apply \eqref{eq:hilbert-tail} with $x=C_{D'}\log N$ and sum over
$o$. Here the trace and norm bounds are imposed at the time
of the test in \eqref{eq:hilbert-tail}, without conditioning on
the events used to bound the covariance. Since $S\lesssim\log N$, this proves \eqref{eq:joint-sum}
and completes the proof of Proposition~\ref{prop:path-comparison}.

\subsection{The scalar kernel}\label{sec:capacity}

\begin{lemma}\label{lem:form-weight}
Assume \eqref{eq:init}, \eqref{eq:sector}, \eqref{eq:volume},
\eqref{eq:time-energy} and \eqref{eq:action}, with $\delta$
sufficiently small. Fix $t\le\tau$, take $c,\ell,P$ at time $t$ and put
$M=[\mathsf m^2]$ as in \eqref{eq:truncated}. For every real $g$,
\begin{equation}\label{eq:compact}
 \langle Mg,MPg\rangle_c
 \lesssim \|g\|_{4/3,c}^2+\|(M-\mathrm I)g\|_c^2+
                 \delta\Lambda^4\|g\|_c^2 .
\end{equation}
\end{lemma}

\begin{proof}
Use this same $M$ on both components along the entire path,
with $\Lambda$ fixed at its value at time $t$.
Write $\beta=M_t/M_0$ and solve the linear terminal value problem
\[
 \Gamma(s)\dot z_s=\cJ_s z_s,\qquad z_t=(g,-Y(t)g).
\]
Then $\UU_t z_t=(y(t)g,0)$ and $\Gamma^\circ(t)=\beta[c]$, so
\[
 \|z_t\|_{\Gamma(t)}^2=\beta\|g\|_c^2,\qquad
 \langle M^2z_t,\cJ_t z_t\rangle
       =\beta\big(\|Mg\|_c^2-\langle Mg,MPg\rangle_c\big).
\]
Since $\dd(\cJ z)=\dd\mathcal U\,z$, for every path $w$
\begin{equation}\label{eq:variational}
 \langle w_t,\cJ_t z_t\rangle
 =\langle w_0,\cJ_0 z_0\rangle+
 \int_0^t\langle\dot w_s,\Gamma(s)\dot z_s\rangle\,\dd s+
 \int_0^t\langle w_s,\dd\mathcal U_s z_s\rangle .
\end{equation}
Taking $w=z$ and using \eqref{eq:sector}, \eqref{eq:action} and
$\cJ_t\le 2\Gamma(t)$ gives
$\mathfrak a_t(z)\lesssim\langle z_t,\cJ_t z_t\rangle
\le 2\beta\|g\|_c^2$. By Cauchy--Schwarz and \eqref{eq:time-energy},
\begin{equation}\label{eq:kinetic}
 \beta\|w_t^0-w_0^0\|_c^2
 \le\sup_a\int_0^t\frac{\Gamma^\circ_{aa}(t)}{\Gamma^\circ_{aa}(s)}
                  \,\dd s\int_0^t\|\dot w_s\|_{\Gamma(s)}^2\,\dd s
 \le \frac{e^\delta}{1-\delta}
                 \int_0^t\|\dot w_s\|_{\Gamma(s)}^2\,\dd s .
\end{equation}
In particular $\|z_0^0\|_c\lesssim\|g\|_c$.

We estimate the first term in \eqref{eq:variational} for $w=M^2z$.
Write $u=Mz_0$ and $M=[e^\varphi]$. By \eqref{eq:weight},
$|\varphi_a-\varphi_b|\le 2(k+1)\theta|a-b|/\ell$.
By \eqref{eq:init} and \eqref{eq:flux},
$\|(\cJ_0)_{ab}\|\lesssim e^{-c'|a-b|}$ since the block norms of
$\jj,\jj^*$ are at most $\sqrt{W^2+1}$. Self-adjointness and
Schur's test therefore give
\begin{align*}
 |\langle u,(M\cJ_0 M^{-1}-\cJ_0)u\rangle|
 &=\Big|\sum_{a,b}(\cosh(\varphi_a-\varphi_b)-1)
                 \langle u_a,(\cJ_0)_{ab}u_b\rangle\Big|\\
 &\lesssim\theta^2\ell^{-2}\|u\|_2^2
 \lesssim\theta^2\big(\cE_+(u)+\|u^0\|_c^2\big)
\end{align*}
by \eqref{eq:embed}. When $\beta<1$ we have $M=\mathrm I$.
Thus for small $\theta$, by \eqref{eq:sector} and the difference
product rule,
\begin{align*}
 \langle M^2z_0,\cJ_0 z_0\rangle
 &\ge c_1\cE_+(u)-\tfrac12\beta\|u^0\|_c^2,\\
 \mathfrak a_t(M^2z)
 &\lesssim\Lambda^8\big(\mathfrak a_t(z)+
   \one_{\{\beta=1\}}\ell^{-2}\|z_0^0\|_2^2\big)
 \lesssim\Lambda^8\beta\|g\|_c^2 .
\end{align*}
Here $M$ commutes with $\Gamma$ and $\|M\|\le\Lambda^2$.
Since $\|Mg-u^0\|_c^2\lesssim\Lambda^4\|g\|_c^2$ and
$1-(1-\delta)e^{-\delta}\le2\delta$, \eqref{eq:kinetic} and \eqref{eq:action} give
\begin{align*}
 \frac1\beta\int_0^t\|M\dot z_s\|_{\Gamma(s)}^2\,\dd s
 &\ge (1-\delta)e^{-\delta}\|Mg-u^0\|_c^2
 \ge \|Mg-u^0\|_c^2-C\delta\Lambda^4\|g\|_c^2,\\
 \frac1\beta\left|\int_0^t\langle M^2z_s,\dd\mathcal U_s z_s\rangle\right|
 &\le\frac{\delta}{\beta}\sqrt{\mathfrak a_t(M^2z)\mathfrak a_t(z)}
 \lesssim\delta\Lambda^4\|g\|_c^2 .
\end{align*}
By \eqref{eq:embed} and Young's inequality,
\begin{align*}
 2|\langle Mg,u^0\rangle_c|
 &\le 2\|g\|_{4/3,c}\|u^0\|_{4,c}
             +2\|(M-\mathrm I)g\|_c\|u^0\|_c\\
 &\le \tfrac12\|u^0\|_c^2+c_1\cE_+(u)
       +C\big(\|g\|_{4/3,c}^2+\|(M-\mathrm I)g\|_c^2\big).
\end{align*}
Since $0<\beta\le1$, \eqref{eq:variational} now gives
\begin{align*}
 \langle Mg,MPg\rangle_c
 &\le\|Mg\|_c^2-\|Mg-u^0\|_c^2+\tfrac12\|u^0\|_c^2
       -c_1\cE_+(u)+C\delta\Lambda^4\|g\|_c^2\\
 &=2\langle Mg,u^0\rangle_c-\tfrac12\|u^0\|_c^2
       -c_1\cE_+(u)+C\delta\Lambda^4\|g\|_c^2\\
 &\lesssim \|g\|_{4/3,c}^2+\|(M-\mathrm I)g\|_c^2+\delta\Lambda^4\|g\|_c^2 .
\end{align*}
\end{proof}

\section{Fourth moments and the first crossing}\label{sec:probe}
\subsection{The fourth moment of a column}\label{sec:fourth}
Let $\Omega_P$ be the initial event intersected with the events
\eqref{eq:time}, \eqref{eq:gap-flow}, \eqref{eq:mass-field},
\eqref{eq:volume}, \eqref{eq:local-mass}, \eqref{eq:time-energy} and
\eqref{eq:action} up to $\tau$. Thus $\PP(\Omega_P^c)\le C N^{-D'}$.
Fix a cell $B$ of any partition and take $\mathsf w$ relative to $B$
at every time. On a deterministic interval $[s_r,s_f]$, fix a real
$\Xi=P_B\Xi$ measurable at $s_r$, possibly with independent randomness
adjoined at that time. In \eqref{eq:direction-def} take $\varrho=1$
or, for $\Xi\ne0$, $\varrho=0$. Write
\[
 x=x_+,\qquad x_-=\bar x,\qquad
 a=\mathcal Z_{++}=\tfrac12\sqrt c\,f,\qquad
 p=\mathcal Z_{-+}=[\bar x,x].
\]
In particular $|p|\le a$ entrywise and $\cX=4\|\mathsf w^2a\|_2^2$.
We work on $\Omega_P$ up to $s_f\wedge\tau$ while $\cX\le J$.

\paragraph{The two Gram entries.}\label{sec:drift}
Put $D_f=\langle\mathsf w^4 f,Pf\rangle_c$ and let $d$ be as in
\eqref{eq:rate}. For either $z=a,p$ the coefficients in
\eqref{eq:norm-evol} satisfy
\begin{align}
 \|\mathsf w^2\widehat E\|_2&\lesssim_*M_s^{-1/2},&
 \E_s\|\mathsf w^2\widehat M\|_2^2
   &\le C_qD_f+C_*/M_s,\label{eq:gram-error}\\
 \E_s\|\widehat M\|_2^2&\lesssim_0\sqrt{\beta_s}+M_s^{-1},&
 \E_s|g^*[\mathsf w^2/\sqrt d]\widehat M|^2
   &\lesssim_0\frac{A^2\|g\|_2^2}{M_s\log A}.\label{eq:gram-op}
\end{align}
To prove the variance bounds, take $S,T\in\{x,\bar x\}$ and
$L=[C_\alpha(U_\alpha-Z)S,T]$. Since $f_S=f_T=f/2$, the two
bounds in \eqref{eq:gram-trace} give
\[
 \E_s\|\mathsf w^2 L\|_2^2\lesssim_q D_f,\qquad
 \E_s\|L\|_2^2
 \lesssim_q\|f\|_c\langle Pr,f^2\rangle_c^{1/2}
 \le\sqrt{\beta_s}\,\|f\|_c^2 .
\]
Here we used reversibility in the second estimate.
For $g\in\C^{\T}$, moving the scalar weight through $U_\alpha-Z$ gives
\[
 \overline{g^*[\mathsf w^2/\sqrt d]L}
   =\Tr Y_g^*(U_\alpha-Z)[\mathsf w]S,\qquad
 Y_g=[\mathsf w]^{-1}C_\alpha^*[\mathsf w/\sqrt d]
                      [\mathsf w\bar g/\sqrt c]T .
\]
By \eqref{eq:pair-test}, duality, \eqref{eq:rate-op} and H\"older,
\[
 \E_s|g^*[\mathsf w^2/\sqrt d]L|^2
 \lesssim_q \frac{\|Y_g\|_{4,c}^2\|[\mathsf w]S\|_{4,c}^2}{M_s}
 \lesssim_0 \frac{A^2\|g\|_2^2}{M_s\log A}\,
               \|[\mathsf w]x\|_{4,c}^4 .
\]
The last fourth power is $\cX/4$. The same estimates apply to the
conjugate of $L$. In $\widehat M=M-\sigma z$ the remaining term
satisfies $\E_s\|\mathsf w^2\sigma z\|_2^2\lesssim_0M_s^{-1}$
by \eqref{eq:logR}.

Put $m(S)=\E_s[S,S]$. Write $S=\sum_j\eta_j S^{(j)}$ with
$\E_s\bar\eta_i\eta_j=\delta_{ij}$ and form the matrix $\mathbf S=(S^{(1)}\ \cdots\ S^{(m)})$.
By \eqref{eq:cell},
\begin{align*}
 m(S)_a
 &=\frac{\E_s\|P_aS\|_{\HS}^2}{\sqrt{c_a}}
 =\frac{\sum_j\|P_a S^{(j)}\|_{\HS}^2}{\sqrt{c_a}}
 =\frac{\|P_a\mathbf S\|_{\HS}^2}{\sqrt{c_a}},\\
 \|\mathsf w^2m(C_\alpha S)\|_2
 &=\|[\mathsf w]C_\alpha\mathbf S\|_{4,c}^2
 \lesssim_*\|[\mathsf w]\mathbf S\|_{4,c}^2
 =\|\mathsf w^2m(S)\|_2,\\
 \|\mathsf w^2\E_s[S,T]\|_2^2
 &\le\sum_a\mathsf w_a^4m(S)_am(T)_a
 \le\|\mathsf w^2m(S)\|_2\|\mathsf w^2m(T)\|_2 .
\end{align*}
By \eqref{eq:crossed}, \eqref{eq:feedback}, \eqref{eq:drift-row} and \eqref{eq:drift},
\[
 m(x_\alpha)=a,\qquad m(B_\alpha^0 x_\alpha)\le\sqrt c\,Pf,\qquad
 m(U_\alpha x_\alpha)+m(V_\alpha x_\alpha)
 \lesssim_*\frac{\sqrt c}{M_s}(f+Pf).
\]
Since $\|\mathsf w^2 f\|_c^2=\cX\le J$, \eqref{eq:weighted-action} gives
\begin{align*}
 \|\mathsf w^2m(B_\alpha^0 x_\alpha)\|_2
 &\le\|\mathsf w^2Pf\|_c\lesssim_*1,\\
 \|\mathsf w^2m(B_\alpha^1 x_\alpha)\|_2+
 \|\mathsf w^2m(A_\alpha x_\alpha)\|_2
 &\lesssim_* M_s^{-1}\|\mathsf w^2(f+Pf)\|_c\lesssim_*M_s^{-1}.
\end{align*}
Thus $D_f\lesssim_0 1$, and \eqref{eq:pair-differential}, \eqref{eq:logR} and \eqref{eq:norm-evol} yield
\begin{align*}
 \|\mathsf w^2 E\|_2
 &\lesssim_* M_s^{-1/2}+\sum_{\substack{i,j=0,1\\i+j>0}}M_s^{-(i+j)/2}
 \lesssim_* M_s^{-1/2},\\
 \|\mathsf w^2\widehat E\|_2
 &\le\|\mathsf w^2 E\|_2+|\mu|\|\mathsf w^2z\|_2
     +(\E_s\sigma^2)^{1/2}(\E_s\|\mathsf w^2\widehat M\|_2^2)^{1/2}
 \lesssim_* M_s^{-1/2}.
\end{align*}

\paragraph{An exponential estimate.}
Put $Y=4\|\sqrt d\,\mathsf w^2a\|_2^2\ge\cX$.
In the following two formulas $\widehat M,\widehat E$ refer to $a$.
Since $d=2\gamma-4\partial_s\log\mathsf w$ and
$0\le\Pi_{++}(x,x)\le\sqrt c\,Pf/2$, It\^o's formula yields
\begin{align*}
 b(\cX)+Y
 &=8\langle\mathsf w^4a,\tfrac12\sqrt c\,Pf+\Pi_{++}(x,x)+\widehat E\rangle
                  +4\E_s\|\mathsf w^2\widehat M\|_2^2\\
 &\le C_q D_f+O_*(M_s^{-1/2}).
\end{align*}
Testing \eqref{eq:gram-op} with $g=\sqrt d\,\mathsf w^2a$ gives
\begin{equation}\label{eq:directional}
 \langle\cX\rangle'_s=64\E_s|\langle\mathsf w^4a,\widehat M\rangle|^2
            \lesssim_0\frac{A^2 Y}{M_s\log A} .
\end{equation}

To estimate $D_f$ take $M=[\mathsf m^2]$ from \eqref{eq:compact}.
Since $d\ge1+2J$ on $\{\mathsf w>1\}$,
\[
 \|(M-\mathrm I)f\|_c^2\le\min\Big\{\cX,\frac{Y}{2J}\Big\}\le\sqrt Y,\qquad
 \|f\|_{4/3,c}^2\le\|f\|_{1,c}\|f\|_c\le2\sqrt Y .
\]
On $\{\mathsf w>\Lambda\}$ we have $d\gtrsim_0\log A$ by
\eqref{eq:rate} and \eqref{eq:extreme}. Hence \eqref{eq:compact}
and \eqref{eq:weighted-action} imply
\[
 \begin{aligned}
 D_f&\le \langle Mf,MPf\rangle_c+
 \|\one_{\{\mathsf w>\Lambda\}}\mathsf w^2 f\|_c\|\mathsf w^2Pf\|_c\\
 &\le C\sqrt Y+C\delta\Lambda^4\cX+
             C_0\sqrt{\frac{Y}{\log A}}\\
 &\le \Big(C+C_{*,D'}\epsilon_{s_\eta}+\frac{C_0}{\sqrt{\log A}}\Big)\sqrt Y .
 \end{aligned}
\]
Here $\cX\le\sqrt{JY}$, $\Lambda\le A$ and
$\delta\lesssim_{*,D'}\epsilon_{s_\eta}$. Choose $A$ sufficiently
large after $J$, then increase $b_{D'}$. For
$p_f=M_{s_f}/A^2\ge1$ we have $p_f\le M_s/A^2$ and
\begin{equation}\label{eq:fourth-drift}
 b(\cX)+\tfrac12 p_f\langle\cX\rangle'_s
 \le C_q\sqrt Y+1-\Big(1-\frac{C_0}{\log A}\Big)Y
 \le C-\cX/2
\end{equation}
with $C$ independent of $J,A$.

With $\cX(u)=\cX(\Xi;\mathsf w(u))$ relative to $B$,
let $\mathcal A$ be the event
\begin{equation}\label{eq:crossing}
 s_r\le\tau,\qquad \cX(s_r)\le r_0,\qquad
 \sup_{s_r\le u\le s_f\wedge\tau}\cX(u)\ge J ,
\end{equation}
where $r_0$ is a sufficiently large constant independent of $J,A$.
We claim that
\begin{equation}\label{eq:tails}
 \PP(\Omega_P\cap\mathcal A)\le(1+s_f-s_r)e^{-p_f(J-C')}.
\end{equation}
Indeed take $F_s=e^{p_f\cX(s)}+(s_f-s)e^{2Cp_f}$.
Since $u e^{-u}\le1/e$ for $u\ge0$, on $\Omega_P$ up to
the first crossing of $J$ we have
\[
 b(F)\le p_f(C-\cX/2)e^{p_f\cX}-e^{2Cp_f}\le0 .
\]
On $\{s_r<s_f\wedge\tau,\ \cX(s_r)\le r_0\}$ stop at this crossing
or $s_f\wedge\tau$, whichever comes first. The process
$F_s\exp(-\int_{s_r}^s b(F)_v/F_v\,\dd v)$, stopped there and
set to zero off the starting event, is a nonnegative local martingale
under the original law. It reaches at least $e^{p_f J}$ on
$\Omega_P\cap\mathcal A$. The maximal inequality proves \eqref{eq:tails}
with $C'=\max\{r_0,2C\}$.

\subsection{Sampling at a first crossing}\label{sec:detect}

Fix a cell $B$ of $J_j=[s_b,s_f]$. Put $s_r=(s_b-\Delta)_+$
for a sufficiently large constant $\Delta$ depending on $J$, and
denote values at $s_r$ by primes. Given the past at $s_r$, draw
$n=\lceil p_f\rceil$ independent pairs $(a_i,g_i)$, with
$p_f$ as in \eqref{eq:fourth-drift}. Each block $a_i$ has law $\pi$ on $B$,
and given $a_i$, $g_i$ is standard real Gaussian in $[a_i]$.
With $\iota_a$ the canonical inclusion of that block, set
\begin{equation}\label{eq:sample}
 \pi_a=\frac{(y'_a)^2}{\sum_{b\in B}(y'_b)^2},\qquad
 \mathsf I_a=\frac{\iota_a}{JW\sqrt{y'_a}},\qquad
 \Xi=\frac1{\sqrt n}\sum_{i=1}^n \mathsf I_{a_i}g_i,\qquad \varrho=1 .
\end{equation}
The draws are independent of future increments. Set $\Xi=0$ if
$\tau<s_r$.

\begin{lemma}\label{lem:col-crossing}
Fix a path whose first failure includes \eqref{eq:local} on $B$ at
$s\in J_j$. Assume $c_s(B)\asymp1$ and
$\max_a|\log\frac{y_a(s)}{y'_a}|\le1$. Under the law $\PP_0$ of
\eqref{eq:sample} with this path fixed,
\begin{equation}\label{eq:compare}
 \PP_0(\mathcal A)\ge e^{-Cp_f}
\end{equation}
with $C$ independent of $J,A$.
\end{lemma}

\begin{proof}
Rescale a violating real vector $x=P_Bx$ down to equality, also
when the new partition enters at $s$. By \eqref{eq:cost} and \eqref{eq:ward},
\begin{equation}\label{eq:witness}
 \|[\mathsf w]Cx\|_{4,c}=J,\qquad
 \|Cx\|_2^2\le\Im(x^*Cx)\le\|x\|_{4/3,c}\|Cx\|_{4,c}\le1 .
\end{equation}
Evaluate the unprimed quantities at $s$. We approximate
$\xi=\mathsf R_s x$ by $\Xi$. Write
\[
 \xi=\sqrt n\sum_a\pi_a \mathsf I_a v_a,\qquad
 v_a=\frac{JW\sqrt{hy_a y'_a}}{\sqrt n\,\pi_a}x_a .
\]
Since $\pi_a\asymp c_a$ on $B$ and $M_s\le eM_{s_f}$,
\[
 |v_a|\lesssim JA\frac{|x_a|}{\sqrt{c_a}},\qquad
 \|v\|_{L^r(\pi)}\lesssim JA\|x\|_{r,c}\le1 .
\]
Under a new product law $\PP_1$ take the block probabilities and conditional
Gaussian means
\[
 \widetilde\pi_a=\pi_a\frac{1+|v_a|}{1+\E_\pi|v|},\qquad
 \mu_a=\frac{\pi_a}{\widetilde\pi_a}v_a ,
\]
leaving the covariance equal to the identity. Thus $\E_1\Xi=\xi$,
$\sup_a|\mu_a|\lesssim1$, and the density $D$ of one draw satisfies
\[
 \E_0 D^r
 =\sum_a\pi_a\left(\frac{\widetilde\pi_a}{\pi_a}\right)^r
       \exp\Big(\frac{r(r-1)}2|\mu_a|^2\Big)\lesssim1 .
\]

Let $L_j$ be a finite family of linear maps.
Fix $j$. Put $Y_i=L_j(\mathsf I_{a_i}g_i-\E_1\mathsf I_a g)$ and let $Y'$ be
an independent copy of $Y_1$. By independence and centering,
\begin{align*}
 \E_1|L_j(\Xi-\xi)|^4
 &=n^{-2}\E_1\left|\sum_{i=1}^n Y_i\right|^4\\
 &=\frac1n\E_1|Y_1|^4+\frac{n-1}{n}
  \left((\E_1|Y_1|^2)^2+2\E_1(\Re\langle Y_1,Y'\rangle)^2\right)\\
 &\le 3\E_1|Y_1|^4\lesssim\E_1|L_j\mathsf I_a g|^4 .
\end{align*}
Conditionally on $a$, the Gaussian mean $\mu_a$ is uniformly bounded. Hence
\begin{equation}\label{eq:errors}
 \E_1\sum_j |L_j(\Xi-\xi)|^4
 \lesssim\sum_a\widetilde\pi_a\sum_j\|L_j\mathsf I_a\|_{\HS}^4
 \le\max_a\sum_j\|L_j\mathsf I_a\|_{\HS}^4 .
\end{equation}
At $t=s_r,s$ take the maps $S_t=\mathsf R_t G_t$ and
$\mathsf w_d(t)c_d(t)^{-1/4}P_dS_t$ for all $d$.
Evaluating the coefficients at $t$ and using $\mathsf w_d\le w(\rho_{da})$
for $a\in B$, we get by \eqref{eq:ward} and \eqref{eq:rows}
\[
 \begin{aligned}
 S_t\mathsf I_a&=\frac1J\sqrt{\frac{y_a}{y'_a}}\frac{C\iota_a}{\sqrt{M_t c_a}},\\
 \|S_t\mathsf I_a\|_{\HS}^4+\sum_d\frac{\mathsf w_d^4}{c_d}\|P_dS_t\mathsf I_a\|_{\HS}^4
 &\lesssim J^{-4}\Big(1+\sum_d c_dw(\rho_{da})^4 D_{da}^2\Big)\lesssim J^{-3}.
 \end{aligned}
\]
Hence by Markov's inequality the event $E$ on which
\[
 \|S_t(\Xi-\xi)\|_2+\|[\mathsf w(t)]S_t(\Xi-\xi)\|_{4,c(t)}\le1
 \qquad(t=s_r,s)
\]
satisfies $\tfrac12\le\PP_1(E)\le\|D\|_{L^r(\PP_0)}^n\PP_0(E)^{1-1/r}$.
Since $n\le 2p_f$, we obtain $\PP_0(E)\ge e^{-Cp_f}$.

On $E$, if $s_r>0$, put $x'=\mathsf R_{s_r}^{-1}\xi$.
For $u=r,4/3$ we have
\begin{equation}\label{eq:scale-change}
 \frac{\|x'\|_{u,c'}}{\|x\|_{u,c}}
 \le\sqrt{\frac h{h'}}\left(\frac\ell{\ell'}\right)^{2/u-1}
       \max_a\left(\frac{y'_a}{y_a}\right)^{2/u-3/2}
 \le e^{1/2-(1-1/u)\Delta}
\end{equation}
since $\ell/\ell'\le e^{(s-s_r)/2}$ and $s-s_r\ge\Delta$.
By \eqref{eq:vector}, using $\mathsf w'=1$ on $B$,
\[
 \|[\mathsf w']S_{s_r}\xi\|_{4,c'}
 =\|[\mathsf w']C'x'\|_{4,c'}
 \le C_0\mathcal N'_A(x')
 \le C_0e^{1/2-(1-1/r)\Delta}/J\le1 .
\]
Thus $\cX(s_r)\lesssim1$ by $R(s_r)\ge1$, uniformly in $J,A$. When $s_r=0$ use
the initial bound in Section~\ref{sec:stops} directly for $\Xi$.
Finally $S_s\xi=Cx$, so by \eqref{eq:witness}
\[
 R(s)\le1+2(\|Cx\|_2+1)^2\lesssim1,\qquad
 \cX(s)\ge\frac{4(J-1)^4}{R(s)^2}\gtrsim J^4 .
\]
Taking $r_0$ large and then $J$ large gives $E\subset\mathcal A$
and proves \eqref{eq:compare}.
\end{proof}
\subsection{Exclusion of the first crossing}\label{sec:continuation}
Let $\Omega$ be the event that $\Omega_P$ holds and all tests remain
strict through $s_\eta$. On $\Omega_P$ the gap and cell mass bounds
follow from \eqref{eq:gap-flow} and \eqref{eq:mass-field}.
For each $e_i$ use its singleton block, $s_r=0$ and $s_f=s_\eta$.
The initial estimate in Section~\ref{sec:stops} gives $\cX(0)\le r_0$,
so \eqref{eq:tails} applies.
For a cell $B$ on $J_j$ draw \eqref{eq:sample} at $s_r$.
Since $s_f-s_r\le1+\Delta$, \eqref{eq:time} and \eqref{eq:volume}
give the hypotheses of \eqref{eq:compare} for large $b_{D'}$.
If $E_B$ denotes a first failure of \eqref{eq:local} there, then
\[
 \PP(\Omega_P\cap E_B)
 \le e^{Cp_f}\E[\one_{\Omega_P}\PP_0(\mathcal A)]
 \le(1+s_f-s_r)e^{-p_f(J-C'-C)} .
\]
Here we applied \eqref{eq:tails} on the joint probability space.
Choose $J$ so that $J-C'-C\ge1$, then $A$ and $b_{D'}$ as above.
Since $p_f\ge M_{s_\eta}/A^2$, summing over all coordinates and the
$O(L^2+\log N)$ cells over all intervals yields
\begin{equation}\label{eq:continued}
 \PP(\Omega^c)\le C N^{-D'}+CN(1+\log N)e^{-M_{s_\eta}/A^2}.
\end{equation}
Thus by Section~\ref{sec:averages} the flow continues to $s_\eta$
with high probability.

\chapter{Moving frames and spatial transport}\label{ch:framework}
The remaining Gaussian variance determines the metric used to
normalize the resolvent. We first derive the identities in that metric.
We then construct the initial resolvent and prove the deterministic
comparison for the two spatial transports.

\section{Frames, covariance and Gaussian completion}\label{both:flow}
\subsection{Frames and covariance}
\begin{definition}[Counting and density coordinates]\label{both:frame}
\lean{Band2D.Common.frame}\uses{def:ensemble}
For large fixed $k$ split every site into $k$ groups of sizes
$n_a\in\{\lfloor n\rfloor,\lceil n\rceil\}$ with $n=M/k$. Use
$\tau X=\Tr X/n$ even at unequal sizes. Square brackets on group
fields assemble a block diagonal matrix. Write
\[
 h=h_0 e^{-s},\qquad 0<h_0<\sigma_0/2,\qquad
 \ell=\sqrt{k/h},\qquad B_a=J_a^*J_a .
\]
The invertible frames $J_a$ start at the identity. They are real for
$\iota=1$. The unspent Gaussian on group $a$ has the form
$\sqrt h J_a^* X_a J_a$ with off-diagonal second moment $1/M$ for
$X_a$ and diagonal variance $(1+\iota)/M$. Different groups have
independent standard inputs. Its covariance contraction on diagonal
blocks is
\begin{equation}\label{both:cov}
 \mathcal K_s(Z)_a=\frac hM\left(B_a\Tr(B_aZ_{aa})
                    +\iota B_a Z_{aa}^{\top} B_a\right).
\end{equation}
Initially subtract the corresponding variances from the native
independent array. The diagonal variance remaining there is
$(\chi S_{xx}-(1+\iota)h_0)/M>0$. For the complex case $X_a$ is GUE.
The real completion is GOE for both values of $\chi$.

Let $H^-$ denote the actual array so far, $H_{\rm r}$ the reference array.
Both arrays and all their increments are self-adjoint. In the real
construction they are real symmetric and the two arrays coincide.
At one prescribed energy $E$
work on a branch of
\[
 \begin{gathered}
 G=(H_{\rm r}-E-[\mathcal K_s(G)])^{-1},\quad
 \nu_a=\Tr(B_aG_{aa})/M,\qquad y_a=\Im\nu_a>0,\\
 R=[\sqrt{hy}\,J],\quad C=RGR^*,\quad d_a=khy_a^2,\quad
 U_{ab}=C_{ab}/\sqrt{d_ad_b},\quad A_a=\Im U_{aa}.
 \end{gathered}
\]
The matrix $C$ acts in counting coordinates. Its kernel $U$ acts in
$L^2(d)$ with $\int_b=\sum_b d_b$. Multiplication by $\sqrt d$ is the
isometry from the latter space to the counting space. In particular
the density diagonal of a counting matrix $Z$ is $Z_{aa}/d_a$.
For angular integrals in entrance units use measure $d/k$ and
rescaled columns $\sqrt k U$. The full kernel representing $C$ with
measure $d/k$ would instead be $kU$.
\end{definition}

\begin{lemma}[Common absorption identity]\label{both:ward}
\lean{Band2D.Common.ward}\uses{both:frame}
Write $\Im X=(X-X^*)/(2i)$ and $L_A=I+\iota[A]/n$. On the branch with
positive imaginary part, complex symmetric $G$ for the real ensemble,
\[
 \tau A_a=1,\quad \Im C^{-1}=-L_A,\quad
 \Im C=C^*L_A C=C L_A C^*,\quad \|C\|\le1 .
\]
In particular the Gram of $e\mapsto(U_{ba}e)_b$ lies between
$A_a-\iota\|[A]\|^2 I/n$ and $A_a$, and the same bounds hold for
the adjoint orientation.
\end{lemma}
\begin{proof}
Substitute $U_{ab}=J_aG_{ab}J_b^*/(k\sqrt{y_a y_b})$. The normalized
trace on the diagonal is $\nu_a/y_a$. In the inverse the scalar
insertion becomes $[\nu/y]$ and the other insertion becomes
$\iota[U_{aa}^\top]/n$. In the real case $A_a$ is real symmetric.
The imaginary part of the remaining congruence of $H_{\rm r}-E$ is
zero. Multiply the resulting identity for $\Im C^{-1}$ on the two
sides by $C^*,C$, in either order. This bounds $\|C\|^2$ by
$\|\Im C\|\le\|C\|$. Taking diagonal blocks in density units gives,
for the first orientation, the deficit
$\iota\int_b U_{ba}^*A_bU_{ba}/n$. Bound $A_b$ by its uniform norm
and use the same Gram inequality. Reversing the multiplication
proves the other orientation.
\end{proof}

\subsection{Gaussian increments and completion}
\begin{lemma}[Spending the reserve]\label{both:spend}
\lean{Band2D.Common.spend}\uses{both:frame}
Let $\dot J_a=-F_aJ_a/2$ on ordinary intervals with $F_a=F_a^*$
of the corresponding symmetry, $\|F_a\|\le\theta<1/2$, and
$\tau(A_a F_a)=0$. On the real Hilbert space of self-adjoint matrices
of the specified symmetry set
$\mathcal T_F(X)=X+FX+XF$. Take standard Brownian motions
$\mathsf B_a$ in the Hilbert--Schmidt geometry, independent across
groups. For the actual matrix use the increment
\[
 \mathrm dH^-_{aa}=\sqrt{(1+\iota)h/M}\,
        J_a^*\mathcal T_{F_a}^{1/2}(\mathrm d\mathsf B_a)J_a
\]
with no other ordinary increments. Its bracket consumes the reserve
exactly, and its contraction against a fixed matrix $Z$ is
$-[\partial_s\mathcal K_s(Z)]\,\mathrm ds$.
\end{lemma}
\begin{proof}
For a self-adjoint test $T$ in the given real vector space, put
$D_a=J_a T_{aa}J_a^*$. The variance yet to be spent is
$v_s(T)=(1+\iota)h\sum_a\Tr(D_a^2)/M$ by the scalar Gaussian variances.
In the real case a test of the underlying real symmetric matrix
uses only real symmetric coordinates. In the complex case all Hermitian
tests are included. As $\dot D_a=-(F_aD_a+D_aF_a)/2$,
\begin{equation}\label{both:rate}
 \begin{aligned}
 -\dot v_s(T)&=\frac{(1+\iota)h}{M}
                 \sum_a\Tr(D_a\mathcal T_{F_a}(D_a))\\
 &=\frac{(1+\iota)h}{M}
       \sum_a\big(\Tr D_a^2+2\Tr(F_aD_a^2)\big).
 \end{aligned}
\end{equation}
The spectrum of $\mathcal T_F$ is contained in
$[1-2\theta,1+2\theta]$ by diagonalizing $F$, proving the bracket
assertion. At the identity frame, without conjugation,
\begin{equation}\label{both:entries}
 \mathbf E(X_l)_{ij}(X_l)_{uv}
   =M^{-1}(\delta_{iv}\delta_{ju}+\iota\delta_{iu}\delta_{jv}).
\end{equation}
Contract and apply the congruence to obtain \eqref{both:cov}. Polarize
the variance formula to recover each independent-coordinate covariance
and differentiate at fixed $Z$. This proves the matrix assertion.
\end{proof}

\begin{lemma}[Completion at a stopping time]\label{both:complete}
Under the law used for the construction, suppose the actual increments
after the entrance are centered Brownian stochastic integrals as in
Lemma~\ref{both:spend}. One may also spend a positive semidefinite
drop in the reserve covariance on a separate unit Brownian interval
with coefficients fixed at its start. Reference operations alone
leave the actual matrix and its reserve unchanged. At any stop,
including an entrance failure or a partial interval, add a fresh
Gaussian with the remaining covariance. The sum of all post-entrance
increments then has the initial reserve law independently of the
entrance history. In particular the completed matrix has law $\mu$.
\end{lemma}
\begin{proof}
For a deterministic self-adjoint test $T$ of the given symmetry,
write $Y$ for its accumulated scalar increment before completion.
Let $\mathcal F_0$ include the entire entrance. At the identity frame
the test variance is
\[
 v_0=\frac{(1+\iota)h_0}{M}\sum_l\Tr(T_{ll}^2).
\]
By \eqref{both:rate} the increase of $[Y]$ equals the decrease of
the remaining variance $v$ on ordinary intervals. On an extra
interval with initial and final variances $v_-,v_+$,
\begin{equation}\label{both:pulse}
 [Y]_u-[Y]_0=u(v_--v_+),\qquad v(u)=(1-u)v_-+uv_+
 \qquad(0\le u\le1),
\end{equation}
where time is local to the interval. Hence $[Y]_{\rm stop}+v_{\rm stop}=v_0$
on every branch. Apply the positive square root of the residual
covariance to independent standard Gaussian coordinates. Averaging
this draw first gives the conditional characteristic function
\begin{equation}\label{both:cf}
 \mathbf E\big(e^{iY_{\rm stop}-(v_0-[Y]_{\rm stop})/2}
                 \mid\mathcal F_0\big)=e^{-v_0/2}.
\end{equation}
Indeed $\exp(iY+[Y]/2)$ is a local martingale bounded in modulus by
$e^{v_0/2}$ at fixed size. All tests together identify the missing
product Gaussian. Adding it restores the variances subtracted in
Definition~\ref{both:frame}, including $2h_0/M$ on real scalar
diagonals for either $\chi$. The standard coordinates of the last
draw are independent of the past. Their transforming frames may be
random. Conditioning on success would in general change the marginal.
\end{proof}

\subsection{The implicit inverse and its differentials}
\begin{lemma}[Implicit inverse in the instantaneous frame]\label{both:jacobian}
\lean{Band2D.Common.jacobian}\uses{both:spend,both:ward}
Assume a fixed gap in counting coordinates,
\[
 Q_{ab}=\sqrt{d_ad_b}\,\tau(U_{ab}U_{ba}),\qquad
 \|Q\|_{2\to2}\le q_0<1 .
\]
In the complex case the root continues uniquely in a neighborhood
of its current value.
\ifAlternatives The same holds in the real case if $\|[A]\|\le2$
and $n$ is sufficiently large depending on $q_0$.\fi
For ordinary centered noise $Z=R^{-*}\mathrm dH^-R^{-1}$, denote
contraction per unit time by $\mathbf E_0$. Introduce the fixed-leg
differentials $N_1,N_2$ with $R\,\mathrm dG\,R^*=N_1+N_2\,\mathrm ds$
when the reference also takes this noise alone. Write
$Y_j=\diag_{\rm den}N_j$ and
$\mathscr S(X)=\tau(X)I+\iota X^\top/n$ on each group. Then
\[
 \begin{aligned}
 N_1&=-C(Z-[W])C,\qquad W=\mathscr S Y_1,\\
 N_2&=C\left(\mathbf E_0\{[W]C[W]-ZC[W]-[W]CZ\}
                           +[\mathscr S Y_2]\right)C .
 \end{aligned}
\]
These are matrix products in counting coordinates. They may equivalently
be written with $U$ as an integral kernel. A predictable finite variation
perturbation $\mathrm dH_{\rm r}-\mathrm dH^-=D\,\mathrm ds$ adds
$-R^{-*}DR^{-1}$ inside the parentheses in the second equation.
\end{lemma}
\begin{proof}
For a variation $X$ of $G$, transform $[\mathcal K_s(X)]$ by
$R^{-*},R^{-1}$. The result is the multiplier
$[\mathscr S(\diag_{\rm den} RXR^*)]$, since $d_a=Mhy_a^2/n$.
For the trace part of $\mathscr S$, the derivative of the scalar
fixed point map is $f\mapsto(\int_b\tau(U_{ab}U_{ba})f_b)_a$.
Conjugation by $[\sqrt d]$ gives $Q$, so the scalar inverse on
$L^2(d)$ has norm at most $(1-q_0)^{-1}$. For $\iota=0$ the
implicit function theorem now gives the local scalar solution
and the defining inverse recovers $G$.

\ifAlternatives
For $\iota=1$ write $\mathscr D Z=\diag_{\rm den}(C[Z]C)$.
Cauchy--Schwarz with the two Gram bounds first at $a$ and then
summed over $a$ gives
\[
 \|\mathscr D Z\|_{2,\HS}^2
 \le 2\int_a\int_b\|Z_bU_{ba}\|_{\HS}^2\le4\int_b\|Z_b\|_{\HS}^2.
\]
To solve $Z-\mathscr D((\tau Z_a I)_a)=Y$ first solve the scalar equation
above with input $\tau Y$, then substitute back. The trace costs
at most $\max_a\sqrt{n_a}/n$ and the scalar embedding at most
$\max_a\sqrt{n_a}$. Hence the matrix inverse for the trace part
has norm $O((1-q_0)^{-1})$. The transpose term changes the operator
by at most $2/n$. The Neumann series gives the bounded inverse of
$I-\mathscr D\mathscr S$, so the same implicit function argument
applies.
\fi

For the differentials, set $D_0=G^{-1}$. Use
$\mathrm dG=-G\,\mathrm dD_0\,G+G\,\mathrm dD_0\,G\,\mathrm dD_0\,G$,
with quadratic products interpreted as contractions. The pure noise
square cancels the derivative of $\mathcal K_s$ at fixed $G$ by
Lemma~\ref{both:spend}. Expanding the remaining square gives exactly
the displayed terms. In particular the implicit response on each
diagonal is solved by the same inverse at both orders. Moving $R$ or
$d$ is a separate product rule. In $\mathrm dy_a/y_a$ the explicit
frame motion gives $-\tau(F_aA_a)\,\mathrm ds=0$.
\end{proof}

\ifAlternatives
The real choice is $F_a=\kappa(A_a-\tau(A_a^2)I)$. The complex
argument adds a centered clock responding to active source columns.
Both mechanisms obey the preceding centering. The estimates below
depend on which symmetry controls the error after the cancellation,
and on how often the process must handle an exceptional input.
\fi

\section{Local tests at the initial height}\label{ini:main}
\ifAlternatives
The two Gaussian ensembles have the same free comparison at the
initial height.  We prove the comparison in group coordinates,
including the spatial rate uniform in the number of groups.  The
probability estimates will be local in the complex case.  This is
important because a union over the torus is available at the real
volume scale and can fail at the complex volume scale.
\else
Here we construct the initial data for the complex flow.
Each test is local because a union bound over the whole torus
would exceed the available probability estimate. The deterministic
comparison must be uniform in the number of groups.
\fi

\subsection{Reduced arrays and local observations}

\begin{definition}[Entrance variables]\label{ini:data}
\lean{Band2D.Entry.data}\uses{def:ensemble,both:frame}
Use Definitions~\ref{def:ensemble} and~\ref{both:frame} at $J=I$.
Fix a deterministic
$E\in I'\Subset(-2,2)$, $0<h_0<\sigma_0/2$.  Set
\[
 b=\frac{-E+i\sqrt{4-E^2}}2,\quad Y=\Im b,\qquad
 \eta=h_0/k,\quad q=1-\eta,\qquad \ell_0=\eta^{-1/2}.
\]
Use a large fixed integer $k$, $n=M/k$ and $\tau=\Tr/n$.
Order the groups on each site so the first $M\bmod k$ have size
$\lfloor n\rfloor+1$ and the rest size $\lfloor n\rfloor$.
Let $n_a$ be the size at label $a=(x_a,j_a)$, and write
\[
 r_{au}=\dist(x_a,x_u),\qquad \rho_{au}=r_{au}/\ell_0,\qquad
 \Pi_{ij}=1/k,\qquad S^0=S\otimes\Pi-\eta I .
\]
The matrix $S^0$ is nonnegative with row sums $q$.
\ifAlternatives
Let $\iota=0$ for the complex ensemble and $\iota=1$ for the real
ensemble.  In the reduced product array $H^{\rm in}$ the off-diagonal
scalar variances in block $a,u$ are $S^0_{au}/n$ in both cases.
The complex entries off the scalar diagonal are circular.  On the
scalar diagonal at $x$ the variances are
\[
 \frac{S_{xx}-h_0}{M}\quad(\iota=0),\qquad
 \frac{\chi S_{xx}-2h_0}{M}\quad(\iota=1,\ \chi=1,2).
\]
Thus the initial group reserve has off-diagonal variance $h_0/M$
and diagonal variance $(1+\iota)h_0/M$.
\else
Use $\iota=0$ in Definition~\ref{both:frame}. On the reduced
product array $H^{\rm in}$ every scalar entry in block $a,u$ has
variance $S^0_{au}/n$. The off-diagonal entries are circular,
and each real scalar diagonal has variance $(S_{xx}-h_0)/M$.
\fi
For a self-adjoint reference $H_{\rm r}$ of the same range, the trial
inverse and the desired entrance equations are
\begin{align*}
 G_*&=(H_{\rm r}-E-\eta b)^{-1},\qquad
 \nu_a=M^{-1}\Tr G_{aa},\qquad y_a=\Im\nu_a,\\
 G^{-1}&=H_{\rm r}-E-h_0[\,\nu_a I+\iota G_{aa}^{\top}/M\,],\\
 R&=[\sqrt{h_0y_a}\,I],\qquad C=RGR^*,\qquad
 c_a=h_0y_a^2,\qquad d_a=kc_a,\\
 U_{au}&=C_{au}/\sqrt{d_a d_u}=G_{au}/(k\sqrt{y_a y_u}),\qquad
 A_a=\Im U_{aa},\qquad X_a=\tau A_a^2.
\end{align*}
Brackets denote block multiplication.  We use counting coordinates for
$C$, write $\int_u$ for summation with weight $d_u$, and use
$\Im B=(B-B^*)/(2i)$.  Lift each site field as a constant on
the groups of a site.
\end{definition}

Throughout this subsection constants are uniform in the prescribed
energy and admissible profiles.  A subscript $*$ on an unspecified
constant allows dependence on $k$ and all fixed accuracies and
radii, independently of $M,L$.  The estimates uniform in large
$k$ assume $L^2\ge k$, as holds eventually.

\begin{lemma}[Spheres and potentials]\label{ini:sphere}
\lean{Band2D.Entry.sphere}
For $m\ge1$ and $0<\delta<1$ the unit sphere in $\mathbb C^m$
has a Euclidean $\delta$-net of size at most $(1+2/\delta)^{2m}$.
Every cap of this radius has invariant probability at least
$(1+2/\delta)^{-2m}$.  Hence for a real $L_f$-Lipschitz $f$ on the
sphere and $\Lambda>0$,
\[
 0\le\max f-\frac1{\Lambda m}\log\int e^{\Lambda m f}\,d\sigma
 \le L_f\delta+\frac2\Lambda\log(1+2/\delta).
\]
For $\delta<1/2$ a rectangular operator has norm at most
$(1-2\delta)^{-1}$ times the maximum of its absolute bilinear
pairings on two such nets.
\end{lemma}
\begin{proof}
A maximal separated set covers the sphere.  The disjoint open
balls of radius $\delta/2$ lie in the ball of radius $1+\delta/2$,
which gives the count by real volume.  Invariance and the cover
give the cap probability.  Integrate over the cap at a maximizer
for the potential bound.  For an operator approximate a maximizing
pair one vector at a time, at total cost at most $2\delta$ times
its norm.

For later applications to nonnegative convex powers, suppose the
unit ball bound is one and the bound on the ball of radius two is
$B$.  Extending a segment of the unit ball by length one at each end
and using the two secant slopes gives $L_f\le B$.  This applies with
$B=16$ to normalized positive sums of
$\phi_t(\|Te\|^2)$, where $\phi_t(x)=x^2/(x+t)$ for $x\ge0$, $t>0$,
since $\phi_t$ is increasing and convex and
$\phi_t(4x)\le16\phi_t(x)$.  For squared norms $B=4$ suffices.
\end{proof}

\begin{lemma}[Caps, concentration and locality]\label{ini:patch}
\lean{Band2D.Entry.patch}\uses{ini:data,ini:sphere}
Independently expose the Gaussian variables of each unordered
physical site bond, including the on-site blocks.  There is a
fixed $K$ such that for a given bond the probability that its
operator norm exceeds $K$ is at most $e^{-cM}$.  Clip each block
at $K$ and reflect on the reverse bond.  For any fixed polynomial
of the clipped array, supported for the observation in question
on a fixed number of sites, fixed positive deviations from the
mean have probabilities bounded by
\[
 C_*e^{-b_*M}\quad\text{for a group block norm},\qquad
 C_*e^{-b_*M^2}\quad\text{for a normalized group trace}.
\]
This holds for products with block projections, for integrals of
such scalar observations over $[0,1]$ with uniformly bounded
\ifAlternatives
coefficients and degree, and for the equal-size padded array
defined below.
\else
coefficients and degree.
\fi
\end{lemma}
\begin{proof}
In the Hilbert--Schmidt metric the map $D_e$ from the standard
real normals of a bond to its entries, including the reflected
copy, has norm $\le C/\sqrt M$.  Each independent scalar coordinate
is repeated at most twice, and all scalar variances are $O(1/M)$.
\ifAlternatives
In the padded model the site dimension is $k\lceil n\rceil\le2M$
and the same variance bound holds.  Each real or imaginary component
of a pairing on fixed unit vectors has variance at most $C/M$.
\else
Each real or imaginary component of a pairing on fixed unit
vectors has variance at most $C/M$.
\fi
Use Lemma~\ref{ini:sphere} at $1/4$ on both spheres and take $K$
large enough to dominate the exponential net size.

Clipping the singular values is the metric projection in the
Hilbert--Schmidt metric onto the operator ball.  In singular bases,
off-diagonal entries of any competitor only add to the squared
distance, and each diagonal entry has modulus at most $K$.  For a
self-adjoint block clip eigenvalues to $[-K,K]$.  Adding the
two variational inequalities for a pair of projections proves
nonexpansiveness.  The clipped array norm is bounded by fixed site
degree.  Telescope each polynomial product in Hilbert--Schmidt norm.
For the norm observation the resulting Lipschitz constant in the
Gaussian coordinates is $C_*/\sqrt M$.  For a normalized trace,
$|\Tr B|\le\sqrt{n_a}\|B\|_{\HS}$ and division by $n$ give $C_*/M$.
The same argument applies to the integrals.

For a real $A$-Lipschitz function $f$ of standard normals, its
conditional expectation along a Brownian path to time one is
the heat extension evaluated at the current point.  Its gradient
has norm at most $A$ by translation.  The backward heat equation
and convergence to $f$ at time one give a martingale with bracket
at most $A^2$.  The two exponential martingale inequalities give
the probability bound $2\exp(-v^2/(2A^2))$ at deviation $v>0$
when $A>0$.  Apply this to each component of a complex trace.
\end{proof}

For later use, any array of the given range with site block cap
$K+1$ has, at fixed $k$, a uniform inverse bound and exponential
block decay for
\[
 (tH_{\rm r}-E-h_0[wI+Z])^{-1},\qquad 0\le t\le1,
\]
whenever $\|w-(b/k)\mathbf1\|_\infty+\sup_a\|Z_a\|$
is sufficiently small.  Indeed the absorption is then bounded
below by $\eta Y/2$.  Conjugation by
$\exp(s\dist(\cdot,x))$ changes the array by $O_K(s)$ in operator
norm by the row and column Schur bound.  The Neumann series
remains bounded at some $s=s_k>0$.  Taking $x$ at an endpoint
gives the stated decay.  This argument applies to products and
derivatives with bounded finite-range insertions.  The resolvent
identity gives uniform continuity in the conjugated norms for
small changes of the fields or the physical bonds.

\subsection{Identification of the limit}

\begin{lemma}[Polynomial comparison on a fixed patch]\label{ini:strong}
\lean{Band2D.Entry.strong}\uses{ini:patch}
\ifAlternatives
In the complex class use the reduced product array of
Definition~\ref{ini:data}.  In the real class first pad every
group to $m=\lceil n\rceil$, use independent GOE diagonal blocks
with off-diagonal variance $S^0_{aa}/m$ and twice that variance
on the scalar diagonal, and independent real Gaussian blocks of
entry variance $S^0_{au}/m$ for distinct unordered labels.
Use transpose on reversal.  Write $\widehat H$ for this padded
array.  On either array, polynomial observations on a fixed patch
converge in probability in group norm and normalized group trace
to the corresponding free norm and trace.  Here group norm
means the operator norm of one output block, and the trace uses
divisor $n$ in the complex case and $m$ on the padded array.
\else
For the reduced product array of Definition~\ref{ini:data},
polynomial observations on a fixed patch converge in probability
in group norm and normalized group trace to the corresponding free
norm and trace. The norm is that of an output block and the trace
divisor is $n$.
\fi
The limit consists of a free semicircular on each diagonal group
and a circular variable on each distinct unordered pair with
adjoint on reversal, multiplied by $\sqrt{S^0_{au}}$.
All the variables for distinct unordered pairs, including loops,
are free.  The comparison is uniform over compact families of
coefficients with fixed degree and support.  Clipped expectations
satisfy the same comparison.
\end{lemma}
\begin{proof}
The external inputs concern fixed finite families of random matrices.
For independent normalized GUEs use
Haagerup and Thorbj{\o}rnsen \cite[Theorem~7.1]{HaagerupThorbjornsen2005} for convergence of polynomial norms.  With an
additional independent tuple converging in normalized traces
and norms of all star polynomials to a tuple with faithful trace,
Male \cite[Theorem~1.6]{Male2012}
gives the joint convergence of traces and norms to the free
combination.  This also gives the trace conclusion for GUEs alone.
\ifAlternatives
For real matrices use
Schultz \cite[Theorems~A and~6.2 and equation~(1.1)]{Schultz2005}.  Independent normalized GOEs and
$\mathrm{GOE}^*$ matrices in a single finite family have polynomial
norm and normalized trace limits given by free semicirculars with
faithful state.  These theorems give almost sure convergence for
fixed polynomials.  We use the consequent convergence in probability.

For groups of a common size $m$, take on each loop an independent
normalized GUE or GOE, as appropriate, before multiplication by
the indicated scale.  For distinct labels in the complex class use
\else
We use convergence in probability. For groups of a common size
$m$, take independent normalized GUEs on the loops and apply the
indicated scale. For distinct labels use
\fi
$(X+iY')/\sqrt2$ with two independent normalized GUEs.  With entry
variance $1/m$ in the GUEs the covariance of this combination with
conjugation is $\delta_{iu}\delta_{jv}/m$ on entries $(i,j),(u,v)$,
and without conjugation it vanishes.  Thus the entries are
\ifAlternatives
independent circular Gaussians.  In the real class take a normalized
GOE $X$ and an independent normalized $\mathrm{GOE}^*$ matrix $Z$.
The latter is imaginary Hermitian, skew under transpose, with zero
diagonal and off-diagonal second absolute moment $1/m$.  The GOE
off-diagonal variance is $1/m$ and its diagonal variance is $2/m$.
Then $(X+iZ)/\sqrt2$ has independent real entries of variance $1/m$,
including the diagonal, since the two entries across a diagonal have
zero covariance.  In either case use disjoint inputs per unordered
pair.  Expanding paths in the fixed patch makes each output block
\else
independent circular Gaussians. Use disjoint inputs per unordered
pair. Expanding paths in the fixed patch makes each output block
\fi
a scalar-coefficient polynomial in this fixed family.

For unequal complex groups use independent full $M$-dimensional
GUEs of variance $1/M$ and the deterministic coordinate projections
$p_1,\ldots,p_k$ of the ordered partition.  A rectangular block
uses $p_i(X+iY')p_j/\sqrt2$, even if $i=j$ at distinct sites,
and a loop uses $p_i X p_i$.  Multiply by
$\sqrt{S_{xy}-h_0\mathbf1_{\{a=u\}}}$.  In these full matrices
a diagonal corner identity is $p_i$, the zero extension preserves
operator norm, and $\tau$ is $k$ times normalized full trace.
A polynomial of the projections alone is $\sum_i z_i p_i$.
Its norm is $\max_i|z_i|$ for every sufficiently large $M$ and its
normalized trace tends to $k^{-1}\sum_i z_i$.  Thus the limit
algebra $\mathbb C^k$ has faithful uniform trace, and the deterministic
tuple satisfies the hypotheses of Male's theorem.  The limiting free
combination may be represented in the reduced tracial free product,
with faithful trace by the commuting right action and cyclic vacuum.
Its values agree with those on the divisible subsequence, where the
\ifAlternatives
equal-size representation identifies them.  The real argument with
unequal groups is given separately in Lemma~\ref{ini:padding}.
\else
equal-size representation identifies them.
\fi

For uniformity pass along any purported counterexample to convergent
local coefficients.  Missing bonds can be inserted with zero scale.
The finitely many normalized inputs have tight norms by the same
theorems.  Telescoping shows that replacing the coefficients by
their limits costs $o(1)$ in probability, and the corresponding
free change tends to zero by boundedness.  The square-root scale
is continuous at zero.  Clipping is inactive with probability
tending to one on the fixed patch by Lemma~\ref{ini:patch}.
The clipped observations are bounded, which gives the assertion
about expectations.
\end{proof}

\begin{lemma}[The three scalar comparisons]\label{ini:free}
\lean{Band2D.Entry.free}\uses{ini:strong}
In the above free array the trial inverse $G_{\rm f}$ has, in the
order $G_{{\rm f},aa}$, $G_{{\rm f},au}G_{{\rm f},ua}$ and
$G_{{\rm f},au}G_{{\rm f},au}^*$, the respective free traces
\begin{equation}\label{ini:targets}
 b,\qquad b^2(I-b^2S^0)^{-1}_{au},\qquad (I-S^0)^{-1}_{au}.
\end{equation}
\end{lemma}
\begin{proof}
We use Voiculescu's Fock space construction \cite{Voiculescu1990}, with the
variance-one normalization in \cite[pp.~769--770]{HaagerupThorbjornsen2005}.
On full Fock space take an orthogonal unit direction for each
ordered nonzero pair, including loops, with left creations $l_{au}$.
In the label matrix algebra put
\[
 l=\sum_{a,u}\sqrt{S^0_{au}}\,E_{au}\otimes l_{au},\qquad
 l^*[f]l=[S^0 f],\qquad l^*l=qI .
\]
Then $l+l^*$ realizes the desired array.  Indeed on two creation
directions $e,e'$ the semicircular directions
$(e+e')/\sqrt2,(e-e')/(i\sqrt2)$ give the circular block
$l(e)+l(e')^*$ by taking the preceding complex linear combination.
The vacuum Wick rule follows by matching annihilations with the
most recent remaining creations.  It is the noncrossing pairing
rule for an orthonormal semicircular family, hence is tracial and
gives freeness.  The right semicirculars in the same real generating
directions commute with the left ones and have cyclic vacuum,
by induction on word length.  This gives separation and hence
faithfulness of the vacuum trace on the left algebra.  It follows
that the norms in this representation are the free norms in
Lemma~\ref{ini:strong}.

For $|z|=1$ write $R_z=(I+zl)^{-1}$ and $D=I-ll^*/q$.  Since
$\|l\|=\sqrt q<1$ and $b+b^{-1}=-E$, multiplication by the inverse
factors gives
\begin{align}
 G_{\rm f}&=b R_bR_{\bar b}^*,\nonumber\\
 (1-qb^2)R_bR_{\bar b}^*
   &=R_b+R_{\bar b}^*-I-qb^2R_bD R_{\bar b}^* .\label{ini:factor}
\end{align}
On vacuum input at label $a$ the inverse acts as
$b\sum_{j\ge0}(-bl)^j$, and the adjoint acts with conjugate
coefficients.  Distinct lengths are orthogonal.  The squared
weight at output $u$ at length $j$ is $((S^0)^j)_{au}$ by
iteration of the multiplier identity.  Pairing these expansions
gives \eqref{ini:targets} by geometric summation.
\end{proof}

\subsection{The free norm at the diffusion length}

\begin{lemma}[Walk bound]\label{ini:heat}
\lean{Band2D.Entry.heat}\uses{ini:data}
There are fixed $C,c>0$ such that for $j\ge1$
\begin{equation}\label{ini:walk}
 ((S^0)^j)_{au}
 \le \frac Ck q^j(j^{-1}+L^{-2})e^{-c r_{au}^2/j}.
\end{equation}
\end{lemma}
\begin{proof}
On group constants the normalized walk is $P_0=(S-\eta I)/q$.
It has uniform holding and nearest-neighbor lower bounds.  The
form of $I-P_0^2$ therefore dominates nearest-neighbor energy.
Fourier splitting for the latter at frequency $r\le1$ gives
\[
 \|v\|_2^2\le C(r^2+L^{-2})\|v\|_1^2+
             C r^{-2}\langle v,(I-P_0^2)v\rangle .
\]
Indeed the low frequencies number at most $C(1+L^2 r^2)$ and
each unitary Fourier coefficient is bounded by $\|v\|_1/L$.
Above the cutoff the nearest-neighbor symbol is at least $c r^2$.
For a probability row take $r^2$ a small multiple of its squared
norm.  As long as $a_j=\|P_0^j e_x\|_2^2>C'L^{-2}$ this gives
$a_j-a_{j+1}\ge c a_j^2$.  Taking reciprocals and using monotonicity
then gives $\|P_0^j e_x\|_2\le C(j^{-1/2}+L^{-1})$ for $j\ge1$.

For sets at distance $s$ the norm of the intervening block of
$P_0^j$ is at most $C e^{-cs^2/j}$.  In fact, writing $t=\cos z$,
$t^j$ is the expectation of $\cos(Z_j z)$ for the one-dimensional
symmetric simple walk $Z_j$.  The Chebyshev polynomial of degree
$|Z_j|$ has norm at most one on the spectrum and gives zero on
this block when $R_{\rm band}|Z_j|<s$.  The scalar Gaussian tail
bound for the walk follows from $(\cosh u)^j\le e^{ju^2/2}$.

Let $B(j,s)$ be the maximal $\ell^2$ row tail beyond distance $s$.
For $j\ge2$, split at time $i=\lfloor j/2\rfloor$ and intermediate
distance $4s/5$.  The set estimate on the near part and contraction
on the far part give
\[
 B(j,s)\le C(j^{-1/2}+L^{-1}) e^{-cs^2/j}+B(i,4s/5).
\]
For $s\ge\sqrt j$ iteration sums this bound with a smaller fixed
exponential rate, since $s^2/j$ grows by a factor at least $32/25$
per split whereas the prefactor grows at most geometrically.
The last single step has fixed range.  For $s<\sqrt j$ use the
row norm directly.  Pairing the two half-time rows, one at distance
at least $r_{au}/2$ from its center, yields the site bound, treating
$j=1$ directly.  The lift to group constants has factor $1/k$.
The orthogonal term $(-\eta)^j I\otimes(I-\Pi)$ is supported at
distance zero and obeys \eqref{ini:walk}, since $j(\eta/q)^j\le C/k$.
\end{proof}

\begin{proposition}[Free block estimate]\label{ini:block}
\lean{Band2D.Entry.block}\uses{ini:free,ini:heat}
For some $c_0>0$ independent of large fixed $k$, set
\[
 f_k(t)=e^{-c_0t/\sqrt k}
                \big(1+\log_+(\sqrt k/(1+t))\big)^{1/2}.
\]
Then
\begin{equation}\label{ini:decay}
 \|(G_{\rm f}-bI)_{au}\|_{\op}
       \le C k^{-1/2} f_k(r_{au}).
\end{equation}
\end{proposition}
\begin{proof}
Write $P_a$ for a label projection, $T_z=R_z-I$ and $r=r_{au}$.
For $j\ge1$ and a nonempty label set $B$, the multiplier identity gives
\[
 \|P_a l^j 1_B\|^2=\max_{u\in B}((S^0)^j)_{ua},\qquad
 ((S^0)^j)_{ua}\le \frac C{kj}e^{-cj/k-cr^2/j}.
\]
For the bound use \eqref{ini:walk}, $L^2\ge k$ and
$(1+j/L^2)q^j\le(1+j/k)e^{-h_0j/k}\le C e^{-cj/k}$. In particular
$\sum_{m\ge1}\|P_u l^m P_u\|\le C\sum_{m\ge1}(km)^{-1/2}e^{-cm/k}\le C$.

To sum the series for a block, pair two powers before taking norms.
For $j\ge i\ge1$,
\[
 (P_a l^iP_u)^*P_a l^jP_u
 =P_u(l^*)^iP_a l^i l^{j-i}P_u
 =((S^0)^i)_{ua}\,P_u l^{j-i}P_u .
\]
The sum over $j-i$ is bounded by the return estimate above. Hence
\[
 \|P_aT_zP_u\|^2
 \le \Big(1+2\sum_{m\ge1}\|P_u l^mP_u\|\Big)
                      \sum_{i\ge1}((S^0)^i)_{ua}
 \le C k^{-1} f_k(r)^2 .
\]
Indeed half the exponential gives $e^{-2c_0 r/\sqrt k}$ for small
$c_0$. The harmonic sum over $1+r^2\le i\le k$ costs at most
$C(1+\log_+(\sqrt k/(1+r)))$, and the two tails sum geometrically
on dyadic intervals. Taking the square root only after pairing
gives the square root of the logarithm in $f_k$.

For the terms containing $D$, let $F_s$ project onto labels at
distance at least $s$ from $a$. Summing the first display in norm
gives $\|P_aT_zF_s\|\le C e^{-cs/\sqrt k}$. The same bound holds
with $T_zD$ since $D$ has propagation at most $2R_{\rm band}$.
As $I-D=ll^*/q$ has this propagation and
$\|l^*P_u\|^2=\max_j S^0_{uj}\le C/k$ by orthogonality of the
creations in row $u$, we get
\[
 \|P_aT_z(I-D)P_u\|\le C k^{-1/2}e^{-cr/\sqrt k}.
\]
For the full row, on $m\le j<2m$ factor $l^m$ on the left.
The ranges of $l^iD$, $0\le i<m$, are orthogonal since $l/\sqrt q$
is an isometry and $l^*D=0$. This costs at most
$\sqrt m\,\|P_a l^m\|\le Ck^{-1/2}e^{-cm/k}$ per dyadic interval.
Thus $\|P_aT_zD\|\le Ck^{-1/2}\log(2+k)$. Interpolating with the
tail bound gives
\[
 \|P_aT_zDF_s\|\le Ck^{-1/4}\log^{1/2}(2+k)e^{-cs/\sqrt k}.
\]
In $(T_bD)(T_{\bar b}D)^*$ split the middle labels according to
which endpoint is farther away. Use this tail at $s=r/2$ on that
side and the full row bound on the other. The cost is
$Ck^{-3/4}\log^{3/2}(2+k)e^{-cr/\sqrt k}$.
Expand $R_z=I+T_z$ in \eqref{ini:factor}. After subtracting $bI$,
the term without $T_z$ is a bounded multiple of $I-D$, whose blocks
are $O(k^{-1})$ and have fixed range. Since $|1-qb^2|$ is bounded
below in the bulk, the preceding bounds give \eqref{ini:decay}
after decreasing $c_0$.
\end{proof}

\subsection{From the product law to the trial tests}

\begin{definition}[Additional complex observations]\label{ini:current}
\lean{Band2D.Entry.current}\uses{ini:data}
For a self-adjoint array $H'$ and scalar field $w$ near $(b/k)\mathbf1$
put $R_w=[\sqrt{h_0\Im w_a}\,I]$ and
\[
 S_t=I+2iR_w(tH'-E-h_0[w])^{-1}R_w,\qquad
 K_t=(\partial_t S_t)S_t^*,\qquad 0\le t\le1 .
\]
For the complex ensemble include the coefficients
\begin{equation}\label{ini:triples}
 B_{auj}(H',w)=
 \frac1M\int_0^1\Tr(K_{t,au} S_{t,uj} S_{t,aj}^*)\,dt .
\end{equation}
The centers $\bar B_{auj}$ are their exact expectations with
$H'$ the clipped reduced product sample and $w=(b/k)\mathbf1$.
\end{definition}

\begin{proposition}[Finite families of local tests]\label{ini:tests}
\lean{Band2D.Entry.tests}\uses{ini:free,ini:current,ini:block,ini:patch,ini:strong}
Fix $k$ and a physical radius and positive absolute accuracy.
\ifAlternatives
On the complex product array and the padded real product array
there are forbidden events, each depending on at most $d_0$
\else
On the complex product array there are forbidden events, each
depending on at most $d_0$
\fi
physical bonds, with at most $d_0$ events meeting each bond.
Here $d_0$ is a fixed constant independent of $L,M$.  They include
the physical cap violations.  Avoiding all events entails, throughout
the specified radius, \eqref{ini:decay} for the trial blocks with
an additive error of the specified accuracy, and
\eqref{ini:targets} for their normalized traces to that accuracy.
In the complex case it also entails the same accuracy for
\eqref{ini:triples} about $\bar B$ at the trial field on triples
of the specified diameter.  The individual product probabilities
are at most $C_*e^{-b_*M}$ for cap and block norm events and
$C_*e^{-b_*M^2}$ for scalar events.
\end{proposition}
\begin{proof}
On the clipped array use a bounded real spectral interval containing
also the free spectrum, since $\|l+l^*\|\le2\sqrt q$.
For a spectral variable $v$ put $z=tv-E-\eta b$, $0\le t\le1$.
With $A>\sup |z|^2$ the polynomial
\[
 \frac{\bar z}{A}\sum_{j=0}^m(1-|z|^2/A)^j
\]
approximates $z^{-1}$ uniformly since $|z|\ge\eta\inf_{I'}Y>0$.
The derivative of the inverse in $t$ uses two inverse factors
and an insertion of the array.  Approximate these products as
well, integrating the resulting coefficients over $t$ in
\eqref{ini:triples}.  Fixed degree suffices at fixed accuracy.
Each polynomial block uses only paths of bounded length.  Fixed
range gives the asserted bounds on support and incidence for all
the translated observations, even for profiles varying with the
site.  The same polynomial paths in the full free torus use only
this patch, so the free inverse approximation is uniform.

Choose the approximation errors below an eighth of the accuracy
on both arrays.  By Lemma~\ref{ini:strong} the clipped means of
the polynomial observations differ from the free polynomial
values by less than another eighth for sufficiently large $M$.
For the coefficients in \eqref{ini:triples} compare instead to
their own clipped polynomial means, within an eighth of the exact
clipped centers by the uniform approximation.  Forbid deviations
about these polynomial means larger than a quarter of the
accuracy.  Lemma~\ref{ini:patch} gives the probabilities and the
cap events remove the clipping.  The construction places no rate
requirement on the external limit theorems.
\end{proof}

\ifAlternatives
\input{Gaussian-RBM-ver2-supplement/real-padding.tex}
\fi

\section{The initial root and spatial estimates}\label{ini:estimates}
\subsection{Root and analytic comparison}

\ifAlternatives
For the rest of the section take a reference of the original range
with cap $K+1$. All references and perturbations are self-adjoint,
and real symmetric in the real class.
In the real class the reference is the reduced product sample
on the event of Lemma~\ref{ini:padding}.  In the complex class let
\else
Take a Hermitian reference of the original range with cap $K+1$.
Let
\fi
$H'$ be any array avoiding all local forbidden events and assume
that the reference differs from $H'$ on each site bond by at most
a fixed small $\tau_0$ in operator norm.  Section~\ref{p:C-E} constructs
$H'$ by sequential acceptance and adds the small part of each
bond discrepancy to it.  The remaining signed sources are handled
there separately.  The deterministic conclusions below are uniform
over every such choice.  In particular $\tau_0$ can be chosen
after the required local errors are specified.  The perturbed
array has operator difference at most $C\tau_0$ by bounded degree,
also at all fixed spatial conjugations used here.

\begin{lemma}[Positive root and trial matrices]\label{ini:root}
\lean{Band2D.Entry.root}\uses{ini:tests,ini:padding,both:jacobian}
For large fixed $k$, take the local tests sufficiently accurate
on sufficiently large fixed neighborhoods, $\tau_0$ sufficiently
small in the complex case and $M$ sufficiently large.  The entrance
equations have a measurable local root with $\Im G\succ0$, a
locally invertible Jacobian and $\sup_a|ky_a-Y|<1/k$.  Put
\begin{align*}
 Q_{au}&=\sqrt{d_a d_u}\,\tau(U_{au}U_{ua}),&
 T_{au}&=M^{-1}\|C_{au}\|_{\HS}^2,\\
 Q_*&=\eta b^2(I-b^2 S^0)^{-1},&
 P_*&=\eta(I-S^0)^{-1},\qquad c_*=\eta Y^2/k .
\end{align*}
Then $\|Q\|_{\ell^2\to\ell^2}\le1/8$.  The absolute row and column
sums of $Q-Q_*$ and $T-c_*P_*$ can be made arbitrarily small at
fixed $k$, with any prescribed fixed polynomial weights in physical
distance.  Also $\sup_a|c_a/c_*-1|$ and the change of the trial
inverse in any fixed block can be made arbitrarily small.
\end{lemma}
\begin{proof}
Let $w_*=(b/k)\mathbf1$.  In a small fixed sup ball about $w_*$
\ifAlternatives
write
\[
 \mathcal G=(H_{\rm r}-E-h_0[wI+Z])^{-1},\qquad
 Z_a=\iota\mathcal G_{aa}^{\top}/M,\qquad
 \mathcal F_a(w)=M^{-1}\Tr\mathcal G_{aa}.
\]
For $\iota=0$ put $Z=0$ throughout.  For $\iota=1$ the equation
for $Z$ is a contraction on $\max_a\|Z_a\|\le C_*/M$ with
derivative $O_*(M^{-1})$ by the positive trial absorption.
Take $C_*$ large enough for the self-map property.  Iteration
from zero makes $\mathcal G$ symmetric under transpose.  Implicit
differentiation of the contraction gives first and second
derivatives of $Z$ in $w$ bounded by $C_*/M$ in the indicated
sup norms.  Thus $\mathcal F$ and its first derivative differ in
these norms from the $Z=0$ map by $O_*(M^{-1})$, and the second
derivative is bounded.

For the $Z=0$ map the derivative at $w_*$ has entries
\else
define
\[
 \mathcal G(w)=(H_{\rm r}-E-h_0[w])^{-1},\qquad
 \mathcal F_a(w)=M^{-1}\Tr\mathcal G(w)_{aa}.
\]
Positive absorption bounds the inverse and the first two derivatives
uniformly at fixed $k$. The derivative of $\mathcal F$ at $w_*$ has entries
\fi
$(h_0/M)\Tr G_{*,au}G_{*,ua}$.  By \eqref{ini:targets} its
comparison is $Q_*$, and the function value is close to $w_*$.
The third trace in \eqref{ini:targets} gives $c_*P_*$ for the
trial $T$, since $R^2=\eta Y I$ at the trial field.  These
assertions have arbitrary fixed absolute row and column accuracy
with polynomial weights.  Indeed the deterministic inverses have
exponential tails at fixed $k$ by the series in $S^0$ and its finite
propagation and norm $q<1$.  The trial products have the conjugated
bounds after Lemma~\ref{ini:patch}.  Choose the tail cutoff first,
then the finite observation errors, allowing for the small changes
\ifAlternatives
of the reference.  For the derivative of $\mathcal F$ only its
sup operator norm error from the $Z=0$ map is needed.
\else
of the reference.
\fi

The spectrum of $S^0$ lies in $[-1+c,1-\eta]$ by the fixed
holding lower bound.  For nonnegative $t$ use
$|1-b^2t|^2=(1-t)^2+4tY^2$, and for negative $t$ use $1-|t|$.
Consequently $\|Q_*\|_{\ell^2\to\ell^2}\le C\eta$.
Moreover
\[
 (I-Q_*)^{-1}=I+\eta b^2(I-b^2 S\otimes\Pi)^{-1}
\]
has bounded absolute row sums uniformly in large $k$.  The
site inverse on group constants has bounded $\ell^2$ norm by
the same gap.  Conjugation by a small exponential in distance to
a site preserves this bound up to a constant by finite range and
stochasticity.  Exponential entry decay and planar volume growth
then give bounded absolute row sums.  On the complement the
inverse inside the second term is the identity.

Denote the sup norm bound for $(I-Q_*)^{-1}$ by $B$.  Choose
a radius $r$ so small that $\mathcal F'$ varies by at most
$1/(4B)$ in the ball.  Require the derivative error at $w_*$
to be at most $1/(4B)$ and the residual at most $r/(4B)$.
The map
$w\mapsto w+(I-Q_*)^{-1}(\mathcal F(w)-w)$
is then $1/2$-Lipschitz and maps the ball into itself.  Its iterates
\ifAlternatives
give a measurable root.  Successive inversion of the two linearized
equations gives the local Jacobian assertion.  The positive scalar
absorption dominates the $O_*(1/M)$ matrix shift and implies
$\Im G\succ0$.  We can reduce $r$ as needed by reducing the residual
afterwards.  At the resulting root the scalar matrix is exactly
\else
give a measurable root. The linearization is invertible by the same
contraction, and $\Im G\succ0$ by positive absorption. Shrinking
the residual lets us decrease $r$ arbitrarily. At the root
\fi
$Q_{au}=(h_0/M)\Tr G_{au}G_{ua}$.  The product comparisons transfer
to it and to $T$ by continuity in the conjugated norms, giving
both absolute sums and hence the claimed $\ell^2$ bound by Schur.
\ifAlternatives
This distinguishes the scalar analytic bound from inversion of
the full Jacobian with its real transpose term.
\fi
\end{proof}

\subsection{The initial form and the complex current}

\begin{proposition}[Spatial comparison]\label{ini:form}
\lean{Band2D.Entry.form}\uses{ini:root,ini:current}
With the above root put
\[
\ifAlternatives
 D_{au}=\tau(U_{au}U_{au}^*),\quad P^0_{au}=d_uD_{au},\quad
 P=P^0+\diag(1-P^0\mathbf1),\qquad
 \mathcal L=[d](I-P).
\]
Then $P$ is Markov with invariant measure $d$.  In the complex
class $P=P^0$, while in the real class $P$ is reversible.
\else
D_{au}=\tau(U_{au}U_{au}^*),\qquad P_{au}=P^0_{au}=d_uD_{au},
 \qquad\mathcal L=[d](I-P).
\]
Then $P$ is Markov with invariant measure $d$.
\fi
For any fixed $\epsilon_{\rm in}>0$, large $k$ and the corresponding
local accuracies, define on real group fields
\begin{equation}\label{ini:energy}
 E_*(f)=\inf_{v\ {\rm site}}\left\{
 Y^2\langle v,(I-S)v\rangle+\|f-v\|_{2,c}^2\right\}.
\end{equation}
One has
\begin{align*}
 k^{-1} f^\top\mathcal L f&\ge(1-\epsilon_{\rm in})E_*(f),\\
 k^{-1}|f^\top\mathcal L g|&\le C\sqrt{E_*(f)E_*(g)}
\end{align*}
with $C$ uniform in large fixed $k$.
\end{proposition}
\begin{proof}
\ifAlternatives
The positive root of Lemma~\ref{ini:root} satisfies the hypotheses
of Lemma~\ref{both:ward}.  In particular $\tau A_a=1$ and
\[
 \Im C^{-1}=-(I+\iota[A]/n),\qquad
 \Im C=C^*(I+\iota[A]/n)C=C(I+\iota[A]/n)C^* .
\]
In particular $\|C\|\le1$ and
$\int_u U_{ua}^*U_{ua}\preceq A_a$,
$\int_u U_{au}U_{au}^*\preceq A_a$, with equality in the
complex class.  The kernel $T_{au}=c_a d_uD_{au}$ therefore
has both marginals $c$ for $\iota=0$.  For $\iota=1$ it is
symmetric and its marginals are at most $c$.
This proves the Markov assertions and, in both cases,
\else
Apply Lemma~\ref{both:ward} to the root of Lemma~\ref{ini:root}.
Both Grams equal $A_a$ and $\tau A_a=1$, so
$T_{au}=c_a d_u D_{au}$ has both marginals $c$. This proves the
Markov assertion and gives
\fi
\[
 k^{-1}f^\top\mathcal L f
       =\frac12\sum_{a,u}T_{au}|f_a-f_u|^2.
\]
\ifAlternatives
The extra holding probability has disappeared from the form.
\fi

For the deterministic comparison, $P_*$ is stochastic and
diagonalization of $I-S\otimes\Pi$ gives
\[
 c_*\langle f,(I-P_*)f\rangle
  =\inf_z\left\{\frac{Y^2}k\langle z,(I-S\otimes\Pi)z\rangle
                      +c_*\|f-z\|_2^2\right\}.
\]
Indeed $c_*=\eta Y^2/k$.  Restricting $z$ to site fields changes
only the orthogonal complement of group constants, multiplying
its optimized coefficient by $1+\eta$.  Replacing $c_*$ in the
restricted infimum by $c_a$ gives \eqref{ini:energy} up to the
prescribed relative accuracy.

For an explicit error estimate, let $\mathcal D(f)$ be the sum
of squared differences over all group pairs at equal or neighboring
sites.  At fixed $k$, $\mathcal D(f)\le C_* E_*(f)$ by inserting
the minimizing site field, the lower bond bound and
$\min c_a\ge c(k)>0$.  For pairs of distance at most $r$ use
paths of length $O(1+r)$, with at most $C_*(1+r)^4$ endpoint
pairs able to use each edge.  Cauchy--Schwarz on these paths gives
\[
 \sum_{r_{au}\le r}|f_a-f_u|^2\le C_*(1+r)^5 E_*(f).
\]
Allowing one more group index of a triple of diameter at most
$r$ costs at most $C_*(1+r)^2$.  Hence a sufficiently small
polynomially weighted error from Lemma~\ref{ini:root} makes the
symmetric form error an arbitrarily small multiple of $E_*(f)$.
Choose $k$ large first for $1+\eta$, then take the local accuracies
small enough.  This proves the lower bound and the corresponding
upper bound for the symmetric part.  Polarization or form
Cauchy--Schwarz gives its bilinear estimate.

It remains to estimate the complex antisymmetric part.  Use
Definition~\ref{ini:current} with $H'=H_{\rm r}$ and $w=\nu$
frozen at the final root.  The two absorption identities with
$\iota=0$ hold for the inverse along this interpolation with the
fixed $R_w$, so $S_t$ is unitary and $K_t^*=-K_t$.  Set
$\Psi_t(f,g)=M^{-1}\Tr([f]S_t[g]S_t^*)$.  Differentiating gives
\begin{align*}
 \partial_t\Psi_t(f,g)
   &=M^{-1}\Tr\!\left(([f]K_t-K_t[f])(S_t[g]S_t^*-[g])\right),\\
 \Psi_1(f,g)-\Psi_0(f,g)
   &=\sum_{a,u,j} B_{auj}(H_{\rm r},\nu)
                       (f_a-f_u)(g_j-g_a).
\end{align*}
The subtracted term has zero trace against the commutator.
Unitarity gives the second difference on expanding the matrix
product.  At $t=0$ the expression is symmetric in $f,g$, and at
$t=1$ its off-diagonal coefficients are $4T_{au}$.

Under the clipped product law with the deterministic trial field,
transposing the array transposes $S_t$.  This exchanges $f$ and
$g$ in $\Psi_t$.  The law is invariant under this operation since
clipping commutes with transposition.  Thus the sum with
$\bar B_{auj}$ has zero antisymmetric part.  Individual coefficients
may have nonzero means.  The actual coefficients differ from these
centers by arbitrarily little on each chosen finite neighborhood,
by Proposition~\ref{ini:tests}, the small bond perturbation and
the small movement of the field.  Both families have exponential
tails in the diameter at fixed $k$ by the conjugated product
bounds.  The preceding path estimate for triples and
Cauchy--Schwarz in the two differences bound their error, also
with $f,g$ exchanged, by any prescribed multiple of
$\sqrt{E_*(f)E_*(g)}$.  Choose the tail cutoff first and the
near accuracies second.  This gives the sector bound without
requiring any symmetry after sequential selection.
\end{proof}

\begin{lemma}[Mass and compactness]\label{ini:compact}
\lean{Band2D.Entry.compact}\uses{ini:form}
A rectangle of sides comparable to $r\ell_0$ has $c$-mass
comparable to $r^2$ for $1\le r\le L/\ell_0$.  For every fixed
$\gamma>0$, with $\epsilon_{\rm in}$ sufficiently small and $k$
sufficiently large,
\[
 \langle f,Pf\rangle_d\le\gamma\|f\|_{2,d}^2+
           \frac{C_\gamma}k\sum_Q
              \left(\int_{a\in Q}|f_a|\right)^2 .
\]
Here $Q$ are cells in a partition into rectangles with sides
comparable to $\ell_0$, and the form is on real fields (or its
real part on complex fields).  The same upper bound holds for $P^0$.
\end{lemma}
\begin{proof}
\ifAlternatives
\input{Gaussian-RBM-ver2-supplement/entrance-compactness.tex}
\else
Each site has $c$-mass comparable to $\ell_0^{-2}$ by
Lemma~\ref{ini:root}. Thus a square of side $r\le\ell_0$ has mass
$O((r/\ell_0)^2)$, and unit cells have mass comparable to one.
Apply the deterministic compactness bound \eqref{spa:compact}
of Theorem~\ref{spa:endpoint} to the zero-length interval without
changes, with $m(0)=c$, $E_0(v)=Y^2\langle v,(I-S)v\rangle$.
The entrance inequalities are Proposition~\ref{ini:form}.
The path residual vanishes, the velocity conditions are vacuous
and the only loss is $\epsilon_{\rm in}$. The proof of that bound
uses only the cell averages and the lower form estimate, so this
specialization is independent of the flow. Here $P^0=P$.
\fi
\end{proof}

\subsection{Optical and spatial margins}

\begin{proposition}[Uniform entrance columns]\label{ini:margins}
\lean{Band2D.Entry.margins}\uses{ini:root,ini:block,both:ward}
For constants $C,\lambda_*>0$ independent of large fixed $k$,
the above choices give
\begin{align*}
 \|A_a-I\|&\le C k^{-1/2}\sqrt{\log(2+k)},&
 \|U_{aa}\|&\le C,\\
 \|U_{ua}\|&\le C k^{-1/2}f_k(r_{ua})\qquad(u\ne a).
\end{align*}
One may decrease $c_0$ in $f_k$ by a fixed factor.
For each fixed $m_0\ge0$ and $p=2,4$ one has in both orientations
\begin{equation}\label{ini:mom}
 \sup_a\int_u(1+\rho_{ua})^{m_0} e^{p\lambda_*\rho_{ua}}
                       \|U_{ua}\|^p\le C_{m_0} k^{1-p/2}.
\end{equation}
The reversed orientation here uses $U_{au}^*$ in place of $U_{ua}$.
\end{proposition}
\begin{proof}
Fix $R_k=\lceil A_0\sqrt k\log(2+k)\rceil$ with $A_0$ a
sufficiently large constant.  Require the trial comparison through
$R_k+2R_{\rm band}$, allowing total additive error at most
$k^{-1/2} f_k(R_k+2R_{\rm band})$ after passage to the root.
This is a positive fixed tolerance once $k$ is fixed.  It follows
\ifAlternatives
from Proposition~\ref{ini:tests} and Lemmas~\ref{ini:padding}
and~\ref{ini:root}, using the reduced rate from the padding lemma.
The required radius may be chosen after that rate because its
value in the padding estimate is independent of the radius.
\else
from Proposition~\ref{ini:tests} and Lemma~\ref{ini:root}.
\fi

For small fixed $\gamma_0>0$ put
$\mathcal N=\max_{a,u}e^{\gamma_0 r_{au}/\sqrt k}\|G_{au}\|$.
It is finite on the torus.  For $r_{au}>R_k$ let $\chi_a$ be the
indicator of the site ball of radius $R_k$ about $x_a$.  Then
\[
 G_{au}=[\chi_a,G]_{au}
   =(G[G^{-1},\chi_a]G)_{au}
   =\sum_{j,l}G_{aj}(\chi_a(l)-\chi_a(j))(H_{\rm r})_{jl}G_{lu}.
\]
Both types of shift are block diagonal.  At most $Ck^2(1+R_k)^2$
bounded middle blocks occur, and $r_{aj}$ lies within $R_{\rm band}$
of $R_k$.  Use the finite comparison on the first leg and
$\mathcal N$ on the last.  For $\gamma_0$ less than half the
available rate, the triangle inequality gives
\[
 e^{\gamma_0 r_{au}/\sqrt k}\|G_{au}\|
 \le C k^2(1+R_k)^2 k^{-1/2}e^{-cR_k/\sqrt k}\mathcal N
 \le k^{-1}\mathcal N
\]
by choosing $A_0$ large and then $k$ large.  Inside the ball
the weighted maximum is bounded by the finite comparison.
Thus $\mathcal N\le C$, and substitution recovers the small
prefactor outside the ball.  Together with $|ky_a-Y|<1/k$
this gives the claimed bounds.

For \eqref{ini:mom}, $d_u\asymp k^{-1}$ pays for the diagonal
and cancels the number of groups per site off it.  The annuli
$1+r_{au}\asymp 2^{-j}\sqrt k$ inside the diffusion length
up to fixed factors cost at most $C k\,2^{-2j}(1+j)^{p/2}$ in the
site sum of $f_k^p$.  Outside, sum on shells of width $\sqrt k$,
using exponential decay and at most $C k(j+1)^2$ sites on shell
$j$.  This proves the assertion for $\lambda_*$ sufficiently small,
including any fixed polynomial factor.  The bounds are identical
after reversing the two labels.
\end{proof}

\begin{theorem}[Initial data for the moving frames]\label{ini:entrance}
\lean{Band2D.Entry.entrance}\uses{ini:compact,ini:margins,ini:tests,law:initialRank}
Fix the compactness accuracies, a positive optical margin and a
positive accuracy for the lower comparison in
Proposition~\ref{ini:form}.  Fix the finitely many angular powers
and accuracies described below.  Take $k$ sufficiently large
after the choices independent of $k$, then take the trial radii
large and the trial errors small at that fixed $k$.
The positive root, the analytic bound $1/8$, the two spatial form
bounds, mass and compactness, and the optical and column estimates
of Lemma~\ref{ini:root} through Proposition~\ref{ini:margins}
\ifAlternatives
hold with the following probability guarantees.
\begin{enumerate}
\item In the real class take $H_{\rm r}=H^{\rm in}$ at entrance
in the construction with moving frames. The joint failure probability for the fixed energy is at
most $C_* MV e^{-b_*M}$.  For any prescribed $D_0>0$ this is at
most $V^{-D_0}$ if $\log V\le cM$ and $c>0$ is sufficiently small.
\item In the complex class these conclusions hold deterministically
for every accepted array with the small bond perturbation specified
before Lemma~\ref{ini:root}.  The original local probabilities and
incidences are those of Proposition~\ref{ini:tests}.  The coupling
in Section~\ref{p:C-E} produces such a reference almost surely for sufficiently
large $M$.  The estimates on the signed sources use the separate
list events there.
\end{enumerate}
In both cases the following normalized directional tests can be
\else
hold deterministically on every accepted array with the bond
perturbation allowed in Lemma~\ref{ini:root}. The local failure
bounds and incidence counts are those of Proposition~\ref{ini:tests}.
The coupling in Section~\ref{p:C-E} produces such a reference almost surely for large
$M$. The signed sources are controlled by the list events there.

The following normalized directional tests can be
\fi
started below any prescribed fixed positive tolerance, uniformly
on the full unit spheres in both orientations.  Write
$f_u=\|U_{ua}e\|^2$ for $\|e\|=1$, or use $U_{au}^*e$ in place
of $U_{ua}e$, and set $\phi_t(x)=x^2/(x+t)$.  With fixed positive
$\epsilon_j$, fixed even $q_0,p_0>0$ and
$w_\lambda(t)=(1+(t/R_0)^{p_0})e^{\lambda t}$ the tests are
\[
 \epsilon_j^{-1}\int_u\phi_{R_j^2/k}(f_u)\quad(j=1,2),\qquad
 \int_u(\delta_0\rho_{ua})^{q_0}\phi_{R_1^2/k}(f_u),\qquad
 K_W^{-2}\int_u w_\lambda(\rho_{ua})^2 f_u .
\]
Here one can first take each $R_j$ large after its $\epsilon_j$,
$\delta_0$ small after the first threshold, $K_W$ large, then
$R_0$ large and $\lambda>0$ small.  The second threshold can
also be taken after the weight choices.  These choices can all
\ifAlternatives
precede $k$.  In particular the real tolerance $1/16$ and the
complex tolerance $1/512$ are available.
\else
precede $k$. In particular the tolerance $1/512$ is available.
\fi
\end{theorem}
\begin{proof}
\ifAlternatives
The real failure estimate follows from Lemma~\ref{ini:padding}.
\fi
For the complex assertion, apply Proposition~\ref{ini:tests}
to the forbidden events used in Section~\ref{p:C-E}.  Their role here is only
to specify a set of allowed arrays and bounds on the individual
product probabilities.  The positive root and all the deterministic
comparisons were proved on that set with the allowed perturbation.
The construction in Section~\ref{p:C-E} of an accepted array and its perturbation
uses just these local probabilities, incidence bounds and the
Gaussian map bound of Lemma~\ref{ini:patch}.  It precedes any test
of the list costs.  No product-law union over the complex torus
is involved.

For the angular assertions, \eqref{ini:mom} and
$\phi_t(x)\le x^2/t$ bound the first two unweighted tests by
$C/(\epsilon_j R_j^2)$ and the polynomial test by
$C_{q_0}\delta_0^{q_0}/R_1^2$.  The unweighted second power is
bounded by $\|A_a\|$ by the absorption identities.  In the last
test, for $R_0\ge1$ and $\lambda\le\lambda_*/2$, the tail of the
integral beyond $\rho=s$ is bounded by $C_{p_0}e^{-\lambda_*s}$
by \eqref{ini:mom}.  On a fixed bounded interval $w_\lambda^2-1$
is uniformly small by the stated choices.  This proves the
normalized estimates, including exponentially small tails beyond
$\rho=M$.  A cutoff with values in $[0,1]$ can only decrease these
tests.  The spherical potentials are bounded by their pointwise
suprema.  The optical estimate in Proposition~\ref{ini:margins}
puts every eigenvalue of $A_a$ inside the prescribed neighborhood
of one, so both the upper bound and the zero initial count below
a fixed lower threshold hold.  Also $X_a\le\|A_a\|$ by $\tau A_a=1$.

We record the implications for square averages and fourth powers.
For $\Psi_{ua}^2=\tau((U_{ua}^*U_{ua})^2)$, both $\Psi_{ua}^2$
and $D_{ua}^2$ are bounded by $4\|U_{ua}\|^4$, since $n_a/n\le2$.
Thus each normalized fourth integral with a fixed polynomial
weight and sufficiently small exponential slope is $O(1/k)$,
\ifAlternatives
also in the reverse orientation.  In particular this includes
the directional fourth powers for the real flow with moving frames.  The corresponding
\else
also in the reverse orientation. The corresponding
\fi
unnormalized trace integral is $O(n/k)$, below any fixed positive
exponential cap in $M$ for large $M$.  For ordered squares $Q,J$
of common side $r\ge\ell_0$ up to $L$, use
$1+\dist(Q,J)/r\le1+\rho_{ua}$ on the tested pairs.  Integrating
first in $u$ at power $84$ and then over the input mass
$\le Ck(r/\ell_0)^2$ gives
\[
 (r/\ell_0)^{-2}(1+\dist(Q,J)/r)^{84}
       \int_{a\in Q,\,u\in J}\Psi_{ua}^2\le C .
\]
Displacement moments of $D$ of any fixed order follow from
\eqref{ini:mom} at $p=2$.  If small high-density mass is needed
at $t=R_j^2/k$, use
$\int_u D_{ua}\mathbf1_{\{D_{ua}>t\}}\le t^{-1}\int_u D_{ua}^2
\le C/R_j^2$, also with fixed polynomial weights and with the
symmetrized density.  In angular integrals with measure $c=d/k$
the rescaled column field is $\sqrt k U$, so second integrals are unchanged
and fourth integrals increase by a factor $k$.

To finish the order of choices, first take $k$ large for the
optical margin, the factor $1+\eta$ in the form, the analytic gap
and the fixed compactness subdivisions.  At that $k$ prescribe the
finite operator accuracy of Proposition~\ref{ini:margins} and
the weighted scalar and triple errors for
Proposition~\ref{ini:form}.  The conjugated tails determine
sufficient scalar and triple radii and then their near tolerances.
Choose the root ball sufficiently small for these comparisons,
then the trial derivative and residual errors in
\ifAlternatives
Lemma~\ref{ini:root}.  In the real case apply the backward choice
of compression errors and auxiliary radii in
Lemma~\ref{ini:padding} to these final trial requirements.
\else
Lemma~\ref{ini:root}.
\fi
In the complex case choose $\tau_0$ small for the reserved
perturbation errors.  The polynomial degrees and all incidence
bounds in Proposition~\ref{ini:tests} are now fixed independently
of $M,L$.  The exponential constants may depend on these choices.
\end{proof}

\section{Paired transport and the spatial form}\label{spa:main}
We use a pair of transports and allow changes at fixed times.
The spatial argument has a deterministic endpoint. A test prescribed
at the final time is transported backwards. Its partner runs forwards
with the same forcing and possibly a different velocity. A bound on
the errors tested against these two paths gives a comparison with the
site energy, with coefficient close to one on the cost of deviations
from a site field. This coefficient will allow arbitrarily small fixed
losses in the compactness estimate.

\subsection{The two paths}

\begin{definition}[Spatial data on a prefix]\label{spa:data}
\lean{Band2D.Space.data}\uses{def:ensemble}
Let the sites form the square lattice torus of side $L$, with a finite
nonempty set of labels above each site. Label $a$ lies above $x_a$.
We identify a site field $u$ with its lift $u(x_a)$. All test fields
in this subsection are real. Use periodic maximum distance on sites.
Replacing it by a uniformly equivalent lattice distance changes only
fixed constants. Let $E_0$ be a quadratic form on sites comparable,
above and below, to the sum of squared nearest-neighbor differences
with each bond counted once.

Use ordinary time $0\le s\le t$ and allow finitely many ordered changes
at fixed ordinary times. The initial and final cuts specify which
changes are included. The states on both sides of a change are
distinguished. Integrals in $ds$ use only ordinary time. Assume that
the data are measurable and bounded at fixed size and that the
positive masses have bounded reciprocals there. Write
\[
 m(s)=d(s)/k,\qquad \Gamma_s=\diag(d(s)),\qquad
 \langle f,g\rangle_{m(s)}=\sum_a m_a(s)f_ag_a ,
\]
where $k>0$ is constant. Write $\|f\|_{m(s)}^2=\langle f,f\rangle_{m(s)}$
and similarly for $d(s)$. For ordered states at times $s\le r$, require
\begin{equation}\label{spa:decay}
 \frac{m_a(r)}{m_a(s)}
 \le e^{2\delta_y}e^{-(1-2\delta_y)(r-s)},\qquad
 0\le\delta_y\le 1/8 .
\end{equation}
In particular this applies across changes at a common ordinary time.
Let $1\le\ell_s\le L$ be the current length. A unit cell is an
axis-parallel lattice rectangle with both side lengths between
$\ell_s/2$ and $3\ell_s$. Use a partition into unit cells from a
product grid of intervals on the two circles. Such a grid is obtained
by splitting each circle into $\lfloor L/\ell_s\rfloor$ intervals as
equally as possible. Put
\[
 \mu_s(B)=\sum_{a:x_a\in B}m_a(s).
\]
Assume unit cell masses are bounded above and away from zero, and
that every lattice square of side $1\le r\le\ell_s$ has mass at most
$C(r/\ell_s)^{3/2}$. Fixed changes in the cell comparability constants
are allowed with the corresponding mass bounds.

At each state let $P_s$ be a nonnegative Markov matrix preserving
$m(s)$. Write $P_s^\dagger=\Gamma_s^{-1}P_s^\top\Gamma_s$ for its
adjoint and put
\[
 \mathcal L_s=\Gamma_s(I-P_s),\qquad
 \mathcal E_s(g)=k^{-1}g^\top\mathcal L_sg,\qquad
 E_*(f)=\min_u\{E_0(u)+\|f-u\|_{m(0)}^2\}.
\]
The minimization over site fields is strictly convex and coercive
because each site has positive mass. Require the entrance estimates
\begin{equation}\label{spa:entrance}
 \mathcal E_0(g)\ge(1-\epsilon_{\rm in})E_*(g),\qquad
 k^{-1}|f^\top\mathcal L_0g|\le C_{\rm in}\sqrt{E_*(f)E_*(g)} .
\end{equation}
Here $\epsilon_{\rm in}\ge0$. The calligraphic form acts on labels,
and $E_0$ acts on sites.
Constants $C$ below may depend on the geometric and mass bounds,
the comparison constants for $E_0$ and $C_{\rm in}$.
\end{definition}

\begin{definition}[Velocities, actions and residual]\label{spa:actions}
\lean{Band2D.Space.actions}\uses{spa:data}
Use Definition~\ref{spa:data}. At each state let
$P_o=P_s$, $P_i=P_s^\dagger$ and
$\rho_{ab}=\dist(x_a,x_b)/\ell_s$. For $\theta\ge0$ and
$\sigma=o,i$ assume
\begin{equation}\label{spa:velocity}
 B_\sigma\mathbf 1=0,\qquad
 |(B_\sigma)_{ab}|\le\theta (P_\sigma)_{ab},\qquad
 \sup_a\sum_b (P_\sigma)_{ab}(1+\rho_{ab})^8\le I_8 .
\end{equation}
Only almost every ordinary time is needed here. Put
$\Theta=(1+I_8)\theta$. The paths are absolutely continuous in
ordinary time with square integrable derivative and are held fixed
at changes. Define
\[
 D_\sigma z=\dot z+B_\sigma z,\qquad
 a_\sigma(z)=kE_*(z(0))+\int_0^t\|D_\sigma z\|_{d(s)}^2\,ds,\qquad
 A_\sigma(z)=a_\sigma(z)/k .
\]
Define a matrix primitive $H$ at every cut by
\begin{equation}\label{spa:primitive}
 H_r=\mathcal L_r-\mathcal L_0-
 \int_0^r\big(-\mathcal L_s\Gamma_s^{-1}\mathcal L_s
       +B_i^\top\mathcal L_s+\mathcal L_sB_o\big)\,ds .
\end{equation}
Here and below a subscript $0$ on state data denotes the initial cut.
Integration against $H$ means the pathwise product rule
\[
 \mathcal R_t(w,z)
 =w(t)^\top H_tz(t)-w(0)^\top H_0z(0)
 -\int_0^t\big(\dot w^\top H_s z+w^\top H_s\dot z\big)\,ds .
\]
In particular each included change contributes $w^\top\Delta\mathcal L z$
with the common value of the paths there. No bounded variation
assumption on $H$ is needed.
\end{definition}

\begin{lemma}[Paired identity]\label{spa:identity}
\lean{Band2D.Space.identity}\uses{spa:actions}
Under Definitions~\ref{spa:data} and~\ref{spa:actions}, each $g$
determines a unique outgoing path $z$ by
\[
 z(t)=g,\qquad D_o z=\Gamma_s^{-1}\mathcal L_s z .
\]
For every incoming path $w$ one has
\begin{equation}\label{spa:pair}
 w(t)^\top\mathcal L_tg
 =w(0)^\top\mathcal L_0 z(0)
   +\int_0^t\langle D_i w,D_o z\rangle_{d(s)}\,ds+\mathcal R_t(w,z).
\end{equation}
The forward equation $D_iw=v$ has a unique path for every initial
value and square integrable forcing $v$.
\end{lemma}
\begin{proof}
The outgoing ordinary coefficient is $I-P_s-B_o$ with uniform norm
at most $2+\theta$ on the maximum norm. The incoming coefficient is
$-B_i$ with norm at most $\theta$. Iteration of the integral equation
backwards or forwards converges by the exponential series, with the
same bound on successive differences giving uniqueness. The equations
then give square integrable derivatives. Apply the product rule in
Definition~\ref{spa:actions} to $\mathcal L$ using
\eqref{spa:primitive}. The term $\mathcal L_s\dot z$ cancels
$(-\mathcal L_s\Gamma_s^{-1}\mathcal L_s+\mathcal L_s B_o)z$.
The remaining ordinary integrand is
$(D_iw)^\top\mathcal L_s z=(D_iw)^\top\Gamma_s D_o z$.
\end{proof}

\subsection{Evaluation in the moving measure}

\begin{lemma}[Cell averages]\label{spa:averages}
\lean{Band2D.Space.averages}\uses{spa:data}
At any state of Definition~\ref{spa:data} suppress $s$ in $\mu_s$.
Subdivide each grid cell by halving both coordinate intervals as
equally as possible, keeping singleton intervals fixed. Denote by
$u_D$ the unweighted site average on a rectangle $D$ and by $u^{(j)}$
the corresponding step field at depth $j$, with the grid at depth zero.
Then
\begin{equation}\label{spa:averagebounds}
 \begin{split}
 \|u-u^{(j)}\|_{\mu}&\le C2^{-3j/4}\sqrt{E_0(u)},\\
 \sum_I\max_{D\subseteq I,\ \mathrm{depth}(D)=j}|u_D|^2
    &\le C(1+j)\big(\|u\|_\mu^2+E_0(u)\big).
 \end{split}
\end{equation}
If $I+l$ denotes translation by an integer offset $l$ on the grid
of cells, then
\begin{equation}\label{spa:shift}
 \sum_I|u_{I+l}-u_I|^2\le C|l|_1^2 E_0(u).
\end{equation}
\end{lemma}
\begin{proof}
Write $E(D)$ for the sum of squared differences over edges inside
$D$. For a rectangle of largest side $r$ the path from one site
to another going first horizontally and then vertically uses
any given edge for at most $r|D|$ ordered pairs. Averaging over
pairs gives, for $p=1,2$,
\[
 \sum_{x\in D}|u(x)-u_D|^p
 \le C r^p\sum_{e\subset D}|\nabla_e u|^p .
\]
Here $\nabla_e u$ denotes the difference across the edge. For $p=2$
use Cauchy--Schwarz along each path. The rectangles have bounded
aspect ratio, so any child mean differs from $u_D$ by at most
$C\sqrt{E(D)}$. The same argument on adjacent grid cells bounds
their squared mean difference by the energy on their union.
These unions have bounded overlap in each direction. Summing over
$|l|_1$ steps, each of which permutes the grid, gives \eqref{spa:shift}.

A parent still splitting at depth $h$ has largest side at most
$C2^{-h}\ell_s$, including integer rounding. Its mass is at most
$C2^{-3h/2}$ by the square bound or, at bounded depths, the grid
cell bound. The squared norm of one level of changes is therefore
at most $C2^{-3h/2}E_0(u)$ after summing over disjoint parents.
Sum the norms from $h=j$ to the singleton level. This proves the
first estimate. At depth zero it bounds the sum of squared cell means
by $C(\|u\|_\mu^2+E_0(u))$ using the lower mass. To estimate the largest change inside $I$, follow a nested chain
$I=D_0\supset\cdots\supset D_j$. Stop the chain at the first
singleton, reducing $j$ if necessary. With $r_h$
the largest side of $D_h$, the $p=1$ bound gives
\[
 |u_{D_j}-u_I|
 \le C\sum_{e\subset I}|\nabla_e u|\,b_e,\qquad
 b_e=\sum_{h<j}r_h^{-1}\one_{\{e\subset D_h\}} .
\]
By nesting and geometric decay up to rounding,
$\sum_{e\subset I}b_e^2\le C\sum_{h\le l<j}r_l/r_h
\le C\sum_{h\le l<j}2^{h-l}\le Cj$.
Cauchy--Schwarz now bounds the squared maximum by $CjE(I)$.
Summing over $I$ proves the second estimate.
\end{proof}

\begin{lemma}[Sharp evaluation]\label{spa:evaluation}
\lean{Band2D.Space.evaluation}\uses{spa:averages,spa:actions}
Assume Definitions~\ref{spa:data} and~\ref{spa:actions}, with
$\Theta$ sufficiently small. For either orientation and any path
$z$, let $u$ minimize $E_*(z(0))$. Then
\begin{equation}\label{spa:mismatch}
 \begin{split}
 \left\|\int_0^t|B_\sigma z|\,ds\right\|_{m(t)}
   &\le C\Theta\sqrt{A_\sigma(z)},\\
 \|z(t)-u\|_{m(t)}
   &\le (1+C\delta_y)\sqrt{A_\sigma(z)-E_0(u)}
                       +C\Theta\sqrt{A_\sigma(z)} .
 \end{split}
\end{equation}
The absolute value in the first integral is coordinatewise.
\end{lemma}
\begin{proof}
Both Markov matrices contract $L^2(m(s))$ by invariance and Jensen's
inequality. We first show for a fixed label field $f$ that
\[
 \|B_\sigma(s)f\|_{m(s)}\le C\Theta\sqrt{E_*(f)} .
\]
Let $v$ be its initial minimizer. The part $f-v$ is controlled by
\eqref{spa:decay} and contraction with factor $\theta$. The part
$v-v^{(0)}$ on the current grid is controlled by
Lemma~\ref{spa:averages} and the same contraction. On $v^{(0)}$
subtract the mean of the row cell $I$, using $B_\sigma\mathbf1=0$.
For a shortest grid offset $l$ the sum of absolute entries in that
row going to $I+l$ is at most $C\theta I_8(1+|l|_1)^{-8}$. Indeed
the intervening coordinate intervals have lengths comparable to
$\ell_s$. The upper cell mass and \eqref{spa:shift} now give the
claim by summing in norm over $l\in\mathbb Z^2$.

Put $A=A_\sigma(z)$, $b=1-2\delta_y$ and
$S=\sup_r\|z(r)-z(0)\|_{m(r)}$, including both endpoints of changes.
For any integrable field $v$, \eqref{spa:decay} gives
\[
 \left\|\int_0^r |v(s)|\,ds\right\|_{m(r)}
 \le e^{\delta_y}\int_0^r e^{-b(r-s)/2}\|v(s)\|_{m(s)}\,ds .
\]
For $v=D_\sigma z$ the right side is at most $C\sqrt A$ by
Cauchy--Schwarz. For $v=B_\sigma z$ split off $z(0)$, obtaining
$C\Theta\sqrt A+C\theta S$ by the fixed-field estimate and
contraction. Integrating $\dot z=D_\sigma z-B_\sigma z$ gives
$S\le C\sqrt A+C\theta S$. Absorb the last term and substitute back
to get the first bound in \eqref{spa:mismatch}.

For the second bound, apply Cauchy--Schwarz once at each label to
$z_a(0)-u(x_a)+\int_0^t(D_\sigma z)_a\,ds$, with an atom for the
initial mismatch and Lebesgue measure for the forcing. After squaring
and multiplying by $m_a(t)$ the coefficient of the weighted sum of
squares is at most
\[
 m_a(t)\left(\frac{1}{m_a(0)}+\int_0^t\frac{ds}{m_a(s)}\right)
 \le e^{2\delta_y}\left(e^{-bt}+\frac{1-e^{-bt}}{b}\right)
 \le 1+C\delta_y .
\]
Summing the weighted squares gives exactly $A-E_0(u)$. The first
bound handles the remaining velocity integral. The same upper bound
holds if the final cut includes changes at time $t$.
\end{proof}

\subsection{The endpoint comparison}

\begin{theorem}[Sector bound and compactness]\label{spa:endpoint}
\lean{Band2D.Space.endpoint}\uses{spa:identity,spa:evaluation}
Assume Definitions~\ref{spa:data} and~\ref{spa:actions}. Suppose the
residual of \eqref{spa:primitive} satisfies, for some
$\epsilon_{\rm path}\ge0$,
\begin{equation}\label{spa:patherror}
 |\mathcal R_t(w,z)|\le
    \epsilon_{\rm path}\sqrt{a_i(w)a_o(z)}
 \quad\text{for every pair of paths}.
\end{equation}
There are constants $C$ and $\lambda_0>0$ depending only on the
fixed data of Definition~\ref{spa:data} such that if
\[
 \lambda_1=\epsilon_{\rm in}+\epsilon_{\rm path}+\delta_y+\Theta
 \le\lambda_0 ,
\]
then for all $f,g$,
\begin{equation}\label{spa:forms}
 \begin{split}
 k^{-1}|f^\top\mathcal L_tg|&\le C\sqrt{E_*(f)E_*(g)},\\
 \mathcal E_t(g)&\ge(1-C\lambda_1)
           \min_u\{E_0(u)+\|g-u\|_{m(t)}^2\}.
 \end{split}
\end{equation}
For each $\xi>0$, reducing the allowed upper bound on $\lambda_1$
in terms of $\xi$ and the same fixed data gives
\begin{equation}\label{spa:compact}
 \langle g,P_t g\rangle_{d(t)}
 \le \xi\|g\|_{d(t)}^2+
       \frac{C_\xi}{k}\sum_I
       \left(\sum_{a:x_a\in I}d_a(t)|g_a|\right)^2 .
\end{equation}
One can take $C_\xi=C(1+\log_+(1/\xi))$ with $C$ independent
of $k,I_8,t$ and the number of changes. Each assertion holds for the adjoint as well.
\end{theorem}

\begin{proof}
Write $m=m(t)$, $P=P_t$ and $E=\mathcal E_t(g)$. Stationarity gives
\[
 E=\frac12\sum_{a,b}m_a P_{ab}|g_a-g_b|^2,\qquad
 \|(I-P)g\|_m^2\le 2E
\]
by Jensen's inequality. In particular no reversibility is required.
Use $z$ from Lemma~\ref{spa:identity} and put $A=A_o(z)$.
For the first partner take
\[
 w(0)=z(0),\qquad D_iw=D_o z .
\]
Then $A_i(w)=A$. Subtracting the two path equations and applying
Lemma~\ref{spa:evaluation} gives
$\|w(t)-g\|_m\le C\Theta\sqrt A$. Divide \eqref{spa:pair} by $k$
and use \eqref{spa:entrance} and \eqref{spa:patherror}. This yields
\[
 (1-\epsilon_{\rm in}-\epsilon_{\rm path})A
 \le E+C\Theta\sqrt{EA}.
\]
By $2\sqrt{EA}\le E+A$ we have
$E\ge(1-C(\epsilon_{\rm in}+\epsilon_{\rm path}+\Theta))A$.
When $B_i=B_o$, uniqueness gives $w=z$ and the comparison with $A$
has only the two losses $\epsilon_{\rm in},\epsilon_{\rm path}$.

Now take the second partner with $w(0)=f$ and $D_iw=0$. Its action
in measure $m(s)$ is $E_*(f)$ and
$\|w(t)-f\|_m\le C\Theta\sqrt{E_*(f)}$. Thus \eqref{spa:pair} gives
\[
 k^{-1}|f^\top\mathcal L_t g|
 \le \sqrt{E_*(f)}
 \big((C_{\rm in}+\epsilon_{\rm path})\sqrt A+
                             C\Theta\sqrt E\big).
\]
Since $A\le 2E$ for sufficiently small losses, first take $f=g$ to
obtain $E\le C E_*(g)$, including the case $E=0$. Taking arbitrary
$f$ gives the sector bound.

Let $u$ minimize $E_*(z(0))$. Squaring the second inequality in
\eqref{spa:mismatch} and using $0\le A-E_0(u)\le A$ gives
\[
 E_0(u)+\|g-u\|_m^2\le (1+C\delta_y+C\Theta)A .
\]
Combining with the lower comparison for $E$ proves \eqref{spa:forms}.

For compactness put $b_I=\sum_{a:x_a\in I}m_a|g_a|$.
For every site field $v$, applying \eqref{spa:averagebounds}
to $v-v^{(j)}$ and the cell maxima of $v^{(j)}$ gives
\[
 |\langle g,v\rangle_m|
 \le C\big(2^{-3j/4}\|g\|_m+\sqrt{1+j}\,\|b\|_2\big)
               \sqrt{E_0(v)+\|v\|_m^2}.
\]
Expand the minimum in \eqref{spa:forms}. Completing the square in
the last root bounds $\langle g,Pg\rangle_m$ by
\[
 (C\lambda_1+C2^{-3j/2})\|g\|_m^2+C(1+j)\|b\|_2^2 .
\]
Choose $j$ minimal with $C2^{-3j/2}\le\xi/2$ and then take
$C\lambda_1\le\xi/2$. Thus $C_\xi\le C(1+\log_+(1/\xi))$. Multiply by $k$ to get \eqref{spa:compact}.
Transposition of the bilinear bound and equality of the two quadratic
forms give the assertions for the adjoint.
\end{proof}

\begin{proposition}[Tightness of the displacement kernels]\label{spa:tight}
\lean{Band2D.Space.tight}\uses{spa:endpoint}
Use the upper sector bound of \eqref{spa:forms} and
\eqref{spa:compact} at one accuracy $\xi$. Put $P=P_t$ and
$P^{[D]}_{ab}=P_{ab}\mathbf 1_{\rho_{ab}\ge D}$ at the evaluation
time. For $D$ sufficiently large and $0<\beta<1$,
\begin{equation}\label{spa:long}
 \|P^{[D]}\|_{L^2(d(t))\to L^2(d(t))}
 \le \frac{C}{\sqrt{\beta\log D}}+4\xi+4C_\xi\beta .
\end{equation}
For $0<\xi<1$ and $C_\xi\ge1$ one also has
\[
 \|P^{[D]}\|_{L^2(d(t))\to L^2(d(t))}
 \le C\sqrt{C_\xi}\big((\log D)^{-1/2}+\sqrt\xi\big).
\]
Both bounds hold for kernels dominated in absolute value by
$P^{[D]}$ or its weighted adjoint. In particular, for a prescribed
tolerance $0<\epsilon<1/2$ it suffices to take
$\xi=c\epsilon^2/(1+\log(1/\epsilon))$ and $\log D\ge1/\xi$
with $c$ sufficiently small, independently of $I_8,k$.
The losses in Theorem~\ref{spa:endpoint} must meet the threshold
for this fixed accuracy.
\end{proposition}
\begin{proof}
Use $m=m(t)$, which gives the same operator norm as $d(t)$.
Write $\ell=\ell_t$. If there are any such pairs, $D\ell\le L/2$.
For each cell $I$ fix a site in $I$ and let $r$ denote distance to
that site. Take $u=1$ on $r\le4\ell$ and $u=0$ on $r\ge D\ell/4$,
interpolating affinely in $\log r$ between the two radii. The outer
radius lies inside a torus chart. On each dyadic shell of radius
$R$ meeting the transition the nearest-neighbor differences are
$O((R\log D)^{-1})$ on $O(R^2)$ edges. Thus $E_0(u)\le C/\log D$.
Every pair counted by $P^{[D]}$ with either endpoint in $I$ has
$|u(x_a)-u(x_b)|=1$. Since $\mathcal E_t(u)\le C E_*(u)\le C E_0(u)$,
the sum of $m_aP^{[D]}_{ab}$ on all such pairs is at most $C/\log D$.

Put $T=P^{[D]}$, $h_I(f)=\|\one_I f\|_m$ and
$b_I(f)=\sum_{a:x_a\in I}m_a|f_a|$. For nonnegative tests,
\eqref{spa:compact} divided by $k$ gives
\[
 \langle f,Tg\rangle_m\le4\sqrt{Q(f)Q(g)},\qquad
 Q(f)=\xi\|f\|_m^2+C_\xi\sum_I b_I(f)^2 .
\]
Indeed apply the quadratic bound to $sf+s^{-1}g$ and minimize
over $s>0$. Positivity also gives the domination assertion.

Take nonnegative unit tests $f,g$. On each $I$ split $f=f_-+f_+$
at $\beta^{-1/2}h_I(f)$, keeping values at or below this level
in $f_-$. Use the same split for $g$. Each upper part has support
of mass at most $\beta$ per cell, so $Q(f_+),Q(g_+)\le\xi+C_\xi\beta$.
Pairing $f_-$ with $g$ costs at most $C(\beta\log D)^{-1/2}$
by Cauchy--Schwarz in $m_aT_{ab}$, using the cell estimate on
$f_-^2$ and stationarity on $g^2$. Exchange the endpoints for
$g_-$. The quadratic bound on the two upper parts proves
\eqref{spa:long}.

For the sharper estimate put $h(f)_a=h_I(f)$ on $I$ and
$F=f_-^2/h(f)$, with $0/0=0$. Define $G$ similarly from $g$.
Since $b_I(F)\le h_I(f)$ and $F\le\beta^{-1/2}f_-$, both
$Q(F)$ and $Q(G)$ are at most $\xi/\beta+C_\xi$. Factor the two
lower parts before applying Cauchy--Schwarz in the same measure,
\[
 \langle f_-,Tg_-\rangle_m^2
 \le \langle h(f),T h(g)\rangle_m\,\langle F,TG\rangle_m
 \le \frac{C}{\log D}\left(\frac{\xi}{\beta}+C_\xi\right).
\]
The first factor uses the cell estimate at both endpoints.
Take $\beta=\xi/C_\xi$. Each upper part paired with the entire
opposite test costs at most $C\sqrt{\xi C_\xi}$ since the cell
masses are bounded and $Q(f),Q(g)\le C C_\xi$. This proves the
second bound. The tolerance follows from the logarithmic bound
on $C_\xi$ in Theorem~\ref{spa:endpoint}.
\end{proof}

\ifAlternatives
\input{Gaussian-RBM-ver2-supplement/velocities.tex}
\else
\subsection{The complex velocities}
\begin{proposition}[Identification of the velocities]\label{spa:models}
On the complex branch of Definition~\ref{both:frame} put
\[
 V^o_{ab}=U_{ab}U_{ab}^*,\quad V^i_{ab}=U_{ba}^*U_{ba},\qquad
 P_{ab}=d_b\tau(V^o_{ab}),\quad (B_\sigma)_{ab}=d_b\tau(F_aV^\sigma_{ab}).
\]
For the centered clock of Lemma~\ref{both:spend}, $P$ is Markov
with invariant measure $d$ and the first two conditions of
\eqref{spa:velocity} hold.
\end{proposition}
\begin{proof}
By Lemma~\ref{both:ward}, $\sum_b d_b V^\sigma_{ab}=A_a$ in both
orientations. Taking traces gives row sums one for $P$ and
$P^\dagger$, since $\tau(V^i_{ab})=\tau(V^o_{ba})$ even at unequal
group sizes. Inserting $F_a$ gives row sums $\tau(F_aA_a)=0$
for $B_\sigma$. The required domination follows from
$-\theta I\preceq F_a\preceq\theta I$.
\end{proof}
\fi

\ifAlternatives
For both applications $m_a=h y_a^2$ with $h=h_0e^{-s}$. The bound
\else
Here $m_a=h y_a^2$ with $h=h_0e^{-s}$. The bound
\fi
$|\log(y_a(r)/y_a(s))|\le\delta_y(1+r-s)$ implies \eqref{spa:decay}.
The site form $E_0(u)=Y^2u^\top(I-S)u$ has the required comparison
for $Y$ in a compact subinterval of $(0,\infty)$. Retain the
nearest-neighbor bonds for the lower bound. For the upper bound join
the endpoints of each supported pair by a bounded length lattice path
\ifAlternatives
and count the bounded number through each edge. In the real case a
quadratic entrance upper bound implies the bilinear one in
\eqref{spa:entrance} by Cauchy--Schwarz for the symmetric form.
The complex case uses the bilinear entrance estimate itself.

The matrix equations must identify the residual in
\eqref{spa:primitive} for these velocities. Both models contribute
a centered primitive and integrated feedback errors. The real model
also contributes the extra transpose contractions. The complex model
includes the adopted controls and the ordered changes of the form.
Estimate \eqref{spa:patherror} is an
input in both cases. It must allow paths chosen after observing the
\else
and count the bounded number through each edge. Proposition~\ref{ini:form}
gives \eqref{spa:entrance}. Chapter~\ref{p:C-P} identifies the residual
in \eqref{spa:primitive} from the centered noise, feedback, controls
and ordered changes. Estimate \eqref{spa:patherror} must hold for
paths chosen after observing the
\fi
prefix. The mass comparisons are needed through its endpoint, while
\eqref{spa:velocity} uses only the ordinary coefficients before the
cut. Thus a proposed final change requires the endpoint Markov and
mass comparisons and its contribution to \eqref{spa:patherror},
without any subsequent ordinary evolution.

\chapter{The complex flow and the stopping argument}\label{p:C-J}

\section{Probability scales and the rank bound}\label{p:C-O}
\hypertarget{chap-C-O}{}
\ifAlternatives
We study complex Hermitian Gaussian matrices with $M=W^2$ coordinates at each of $V=L^2$ sites. Write $N=MV$. The original count, also implied by the stronger result in Section~\ref{spectral:sets}, is 
\dsp{C-O-1}{\lim_{M\to\infty}\frac1N\,\mathbf E
 \#\{j:\lambda_j\in I,\ R_{1/2}(\psi_j)\le L^{1/10}\}=0
 \quad\text{if}\quad M=o(\log V),\quad \log V\le cM^2 .}
 Here $I$ is a fixed compact bulk interval, and $c>0$ is sufficiently small. The radius is the least radius of a site ball carrying half the mass, with unrestricted center. See Section~\ref{part-C-J-1} for the variance profile. The estimate concerns the density of exceptional states in finite volume. It allows some localized eigenvectors.
\else
We prove Theorem~\ref{thm:complex} for the model in
Definition~\ref{def:ensemble} with $\iota=0$. The count
\eqref{complex:count} controls the fraction of exceptional bulk
eigenvectors in finite volume, allowing each vector to choose its
own center.
\fi

\subsection{Fluctuations of the spatial form and of individual columns}\label{part-C-O-1}
A single trajectory at fixed real energy is enough. The time $s$ parametrizes a decreasing reserve of Gaussian variance, $h=h_0e^{-s}$. At each step one exposes a part of that variance. In the remaining metric the normalized resolvent has a unitary scattering matrix. Its squared block norms give a Markov transition $P$ with two conserved marginals. The spatial quadratic form of $I-P$ is the object for which the time of order $M^2$ is affordable.

In normalized traces the centered noise over a unit interval has size $1/n$, $n=M/k$, where the number $k$ of groups per site is large and fixed. The smooth spatial drift error has size $1/n^2$. The leading equation for the form is a matrix Riccati equation with two transports. Testing against arbitrary backward solutions poses a problem of adaptedness. Sections~\ref{part-C-P-5}--\ref{part-C-P-6} move the smooth spatial cutoffs by the two predictable velocities, leaving the arbitrary rough part to integration by parts. Simultaneous square estimates at a fixed gap of spatial levels put the time count and the logarithm of the volume under \textbf{one} square root. The resulting bound is of order 
\dsp{C-O-2}{\frac{\sqrt{1+\log N}}n+\frac{1+T}{n^2}+\frac{\sqrt{1+T}}n ,
                  \qquad T\simeq .90\log V .}
 It is small for $c$ small. The sharp coefficient in the resulting lower form estimate is what allows a subsequent high-frequency estimate on the transition.

A direction in an individual column has noise of size $1/\sqrt n$. A fixed tolerance then has an exceptional probability on the scale $e^{-bM}$. When $\log V$ is of order $M^2$ there can be very many such events. Requiring all columns to stay good by a direct union bound would discard the exponent in \eqref{formula:C-O-2}.

\subsection{Two arrays and a rank budget}\label{part-C-O-2}
The reference array is chosen to make a suitable collection of tests reliable. The actual array must finish with independent Gaussian entries. The two use the same covariance at each exposure. On ordinary intervals the reference uses the canonical coordinates and the actual array their Brownian innovations after a change of probability law. Under that law a local sum of stopped exponential tests excludes the rare errors which would spoil a whole subspace. Other tests only mark their label when a primitive exceeds its tolerance. The weight of a label in this sum is its current measure at the start of the block. Thus the marked labels have very small mass even on a late block with many microscopic coordinates. The excess of the reference drift produces an actual signed matrix difference.

On a prescribed growing spatial region, the accumulated squared control is at most $C_* c M^2$ outside an exceptional event small enough for the full volume. The construction in Sections~\ref{p:C-D}--\ref{correction:cost} fits all the directions needed for continuation by one Hermitian correction per cell, leaving a rank bounded by a constant times that action divided by $n$. On a marked label the accumulated displacement is cleared before a fresh contraction is selected. Section~\ref{optical:rank} accounts for all the directions in the selected span over time. Under the law conditioned on a putative failure at one label, the extra squared control also has order $cM^2$ with positive probability. Removing the combined forcing in a bounded time window gives reference tests with a strict margin. Each selected direction consumes a fixed amount of the squared Hilbert--Schmidt difference. This accounts for the choice even before the fresh draw. The result at a fixed label or on one relevant list is a rank bound of order $C_* cM$.

\subsection{Return of the signed discrepancies}\label{part-C-O-3}
At a spectral width $\eta$ we need the total rank to be $o(N\eta)$
for a vanishing fraction of exceptional vectors. This gives the
original condition $o(Nh^{.65})$ at $\eta=h^{.65}$.
The direct comparison uses $\eta=h^{2/3}$ and retains the
quantitative rank bound of Section~\ref{joint:terminal}. A small rank \textbf{per initial cell} can still give a much larger total rank. Accordingly each discrepancy is kept for at most two intervals of length $H\asymp M$ and then inserted back into the reference. There is one waiting cohort and one active cohort. The overlap is essential to the estimates, since a large loss per cohort would eventually exceed the permitted accuracy.

The active normalization uses the imaginary Gram of the physical source waves plus a decreasing scalar floor. This makes a near-null direction affordable early and allows a bounded normalized inverse at return. The clock damps large wave rows. Just before return, spatial control of the inverse is built up from its unweighted norm as the physical length grows. The critical renewal argument is \eqref{formula:C-S-524}--\eqref{formula:C-S-525}. Solve on both ages with zero right hand side on the old cohort. Propagate backwards through the births, using two extra products of the signed remainder recorded at each birth. They multiply the residual by factors paid from the marked list. The much larger raw source factors occur only on the additive data. Thus the next inverse has a fresh bound, uniform in the number of previous returns.

The argument in Sections~\ref{p:C-H}--\ref{moment:returns} propagates a high power of the full spatial fourth moment. It uses the original column sum before taking a power of order $n$, a compensation for the input contraction and four adaptive rows in the same Hermitian correction. The resulting fourth-root bound $e^{\gamma M}$ is weak enough for the tilted trajectory, yet strong enough both to control changes on sets of tiny mass and to allow a final spectral comparison.

\subsection{The last Gaussian draw}\label{part-C-O-4}
At $h\asymp V^{-.90}$ the residual rank is at most $Nh^{.70}$. The remaining array is exposed in one independent Gaussian draw. Its covariance is exactly the outstanding reserve. Together with the previous increments this gives the required marginal, including the branches on which a comparison failed earlier. A broad spectral window of the \textbf{preterminal} array is measurable before that last draw. This permits a conditional second moment calculation with the fourth bound just obtained, since $e^{\gamma M}=h^{-o(1)}$. Only after the draw do we remove the rank error in a narrower positive spectral kernel of the completed array. The projection estimate \eqref{complex:projection} counts eigenvectors with any witnessing center. Section~\ref{complex:direct} uses the rank bound before rounding its
exponent. After fixing the terminal time, \eqref{complex:widen}
widens the window by a factor $R$ at a diagonal cost of $R^2$
and reduces the number of grid centers by a factor of order $R$.\ifAlternatives\ Proposition~\ref{shr:count} gives a direct proof at the original height. The pair estimate after that proposition also controls the local squared mass of the spectral kernel.\fi

\subsection{Normalization and stopping conventions}\label{part-C-O-5}
Sections~\ref{joint:start}--\ref{joint:closing} follow the order in which
the estimates are used. In particular, we apply the return estimate
of Section~\ref{p:C-R} only after the argument in
Section~\ref{transfer:renewal} has controlled the incoming inverse.

\begin{itemize}
\item
In Section~\ref{p:C-E}, $c_a=hy_a^2$ and the columns in angular tests are $\sqrt k$ times those in Chapter~\ref{p:C-J}. The physical counting matrix is the same. The trace divisor is always $M/k$.

\item
A star on a bound permits dependence on already fixed constants, including $k$, independently of $M,V$ and the final volume coefficient. The coefficient $c$ in Theorem~\ref{thm:complex} is chosen last.

\item
A stopped assertion is applied through the candidate first failure. A probability estimate made on the changed law uses the entire stopped experiment. Conditioning on a proposed failure in Section~\ref{p:C-K} entails a second drift and is confined to that argument.

\item
Small angular powers are scalar tests on a sphere, normalized to have threshold one. The pointwise wave bounds in Section~\ref{p:C-S} use operator norms of the horizontal concatenation. The fourth powers in Section~\ref{p:C-H} use the unnormalized Schatten trace.

\end{itemize}
\hypertarget{complex-concordance}{}\subsection{Where the estimates are proved}\label{part-C-O-6}
The table identifies the estimates used at several stages of the
construction. The last row gives the output at a single energy.

\par\noindent\begingroup\small
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.21\linewidth}p{.77\linewidth}@{}}
\toprule
Source & Role in the proof\\
\midrule
\S\S\,\ref{ini:main}--\ref{ini:estimates} &
Initial tests and their margins, including the heat estimate of Lemma~\ref{ini:heat}.\\
\S\,\ref{p:C-E} &
Initial coupling on fixed patches. \S\,\ref{part-C-E-4} couples the reduced Gaussian arrays with the cutoff specified in \S\,\ref{part-C-J-4}.\\
\S\S\,\ref{part-C-L-2}--\ref{part-C-L-5} &
Construction of the two processes, the canonical law and the action bounds.\\
\S\S\,\ref{law:sparse}--\ref{law:complete} &
Microscopic flags and completion under the native law. \S\S\,\ref{part-C-L-8}--\ref{part-C-L-10} treat clearing, pulses and the fresh Gaussian increments.\\
Chapter~\ref{p:C-P} &
Scalar response, the spatial form and its error on both moving path spaces, intervention costs, gap, volume and temporal comparison.\\
Chapter~\ref{p:C-A} &
Angular tests, directional tails, scalar feedback and aggregate fourth moments on pairs of squares.\\
\S\S\,\ref{p:C-D}--\ref{correction:cost} &
One simultaneous Hermitian correction per unit cell and the dual estimate \eqref{formula:C-D-323}.\\
\S\S\,\ref{p:C-H}--\ref{moment:returns} &
Fourth moments of columns at the full exponential weight up to the terminal time. Lemma~\ref{shr:extract} quantifies the allowed loss.\\
\S\S\,\ref{p:C-M}--\ref{wave:bounds} &
Joint physical Gram matrix, mixed rows, future squares and pointwise wave bounds.\\
\S\S\,\ref{p:C-K}--\ref{optical:rank} &
Inertia of the combined optical and wave matrix, the lower optical count and the cumulative rank of repeated contractions.\\
\S\S\,\ref{p:C-S}--\ref{transfer:renewal} &
Both mixed sums, right-coordinate updates and simultaneous renewal of the inverse for the two ages.\\
\S\,\ref{p:C-R} &
Return of a complete signed perturbation, the scalar shift and the two marginal identities used in \S\,\ref{part-C-P-9}.\\
\S\,\ref{joint:terminal} &
Fixed-energy output for the common spectral estimate.\\
\bottomrule
\end{tabular}\par\endgroup

The wave and optical estimates in Chapter~\ref{ch:waves} use the
conditional action bound \eqref{both:entropy}.
The conditional martingale inequalities are collected in
Section~\ref{sec:conditional-tails}. Lemma~\ref{both:complete} gives the
Gaussian completion at a stopping time. The bound on a single
microstep is \eqref{step:crossing}. The scalar restoration estimate
\eqref{both:insert} and the angular formula \eqref{sphere:ito}
are used for the joint correction and the wave estimates.

The norm and trace limits
in this branch use Haagerup and Thorbj{\o}rnsen \cite[Theorem~7.1]{HaagerupThorbjornsen2005}
and Male \cite[Theorem~1.6]{Male2012} for a fixed family of Gaussian
matrices at fixed accuracy. Lemma~\ref{ini:strong} checks the
hypotheses for the deterministic group projections.

\section{Construction at a fixed energy}\label{joint:start}
\hypertarget{chap-C-J}{}
\subsection{The exceptional count at radius \(L^{1/10}\)}\label{part-C-J-1}
\ifAlternatives
Use Definition~\ref{def:ensemble} with $\iota=0$. In particular
$N=MV$, $V=L^2$, $M=W^2$, and $\mathbf E|H_{ij}|^2=S_{xy}/M$
for $i\in x$, $j\in y$. We use bounded planar packing, the fixed
range and the lower bounds on holding and the four coordinate
neighbors. With $\Pi_z$ the projection at site $z$, the count in
Section~\ref{both:model} is
\dsp*{C-J-3}{n_r(I)=\#\{j:\lambda_j\in I,\ \max_x\sum_{z:d(x,z)\le r}
                           \|\Pi_z\psi_j\|^2\ge1/2\}.}
 \textbf{Baseline count.} There is a constant $c>0$, depending at most on the compact bulk interval and fixed bounds, such that
\else
Use $n_r(I)$ from Section~\ref{both:model} with $\iota=0$.
We use planar packing, fixed range and the
lower bounds on holding and the four nearest neighbors.
Taking $\alpha=1/10$ in \eqref{complex:count} will give
\fi
\dsp{C-J-4}{M=o(\log V),\quad \log V\le cM^2
       \quad\Longrightarrow\quad
           N^{-1}\mathbf E n_{L^{1/10}}(I)\longrightarrow0 .}
 This includes sufficiently small fixed positive coefficients of $W^4$ and every $\log V\asymp W^{2.1}$. No spatial invariance or positive semidefiniteness of $S$ is assumed.

Fix one $E\in I'$ throughout the construction. Its filtration may
depend on $E$. Only statistics of the completed matrix will be
compared across energies. The order of conditioning is specified in
Sections~\ref{part-C-J-4}--\ref{joint:terminal} below.

\subsection{Coordinates and the two matrix processes}\label{part-C-J-2}
Use the group sizes and frames of Definition~\ref{both:frame},
with $0<h_0<\sigma_0/2$, fixed large $k$ and $\tau=\Tr/n$ for
$n=M/k$, also when $n$ is nonintegral. Equation~\eqref{both:cov}
with $\iota=0$ gives
\dsp{C-J-5}{\begin{gathered}
 h=h_0 e^{-s},\quad \ell=\sqrt{k/h},\quad
 G=(H_{\rm r}-E-h[J^*J\nu])^{-1},\quad
 \nu_a=M^{-1}\operatorname{Tr}J_aG_{aa}J_a^*,\quad y_a=\Im\nu_a,\\
 R=[\sqrt{hy}\,J],\qquad C=RGR^*,\qquad d_a=khy_a^2,\qquad
 U_{ab}=C_{ab}/\sqrt{d_ad_b},\quad A_a=\Im U_{aa},\quad X_a=\tau A_a^2 .
 \end{gathered}}
In the coordinates of Definition~\ref{both:frame} the entrance tests
use $d/k$ and $\sqrt k U$. The transition in ordinary summation and
the analytic derivative in counting coordinates are
\[
 P_{ab}=d_b\tau(U_{ab}U_{ab}^*),\qquad
 Q_{ab}=\sqrt{d_ad_b}\,\tau(U_{ab}U_{ba}).
\]
By Lemma~\ref{both:ward}, $C^*C=CC^*=\Im C$ and both column
Grams in density units equal $A_a$, with $\tau A_a=1$.

Start with $J_a=I_{n_a}$ and the reduced array of
Definition~\ref{ini:data}. Its within-group variance deduction
$h_0/M$ gives the initial value of the reserve with contraction $X\mapsto h B_a\operatorname{Tr}(B_a X)/M$, $B_a=J_a^*J_a$. Write $Z^\pm(P_0)=[d]^{-1/2}RG^{(*)}P_0$ for the two physical waves of source matrix $P_0$. The active inputs use the right basis fixed at the block start. Set $\mathbb B_a=[Z_a^+,Z_a^-]/S_{\rm row}$ on the full clock list at $a$, $S_{\rm row}=K_0/\sqrt k$. At each microstep start set $D_a=\mathbb B_a\mathbb B_a^*(tI+\mathbb B_a\mathbb B_a^*)^{-1}$, zero for an empty list. Freeze $D_a$ on the microstep. Evolve
\dsp{C-J-6}{\dot J_a=-F_aJ_a/2,\qquad
 F_a=\kappa(A_a-X_a I)+\lambda_0(D_a-\tau(A_aD_a)I).}
Updating both centerings continuously gives $\tau(A_aF_a)=0$.
Choose the rates so $\|F\|\le\theta\le .002$ on the upper optical
guard. By Lemma~\ref{both:spend} the covariance rate before
congruence is $(h/M)(X+FX+XF)$, with smooth square root since
$2\theta<1$. Apply this square root to the centered innovation of Section~\ref{part-C-L-4}. The
displacement is the actual array minus the reference.

For the comparison at a single height ordinary time ends at
\dsp*{C-J-7}{T=\Delta\lfloor\log(h_0 V^{.90})/\Delta\rfloor,\qquad h(T)\asymp V^{-.90}.}
More generally we may replace $.90$ by any fixed $a\in[.90,1)$.
Lemma~\ref{shr:extract} checks the horizon and rank bounds
for this choice. A block has fixed length $0<\Delta<1/4$ and $\lceil M\Delta\rceil$ equal microsteps. A cohort interval has length $H=h_1M+O(\Delta)$ rounded to whole blocks. Births throughout one interval constitute its waiting list. They spend the next interval as the active list and return at its end. The last births at a boundary are waiting until \textbf{after} the preceding return. Initialize with entrance discrepancies waiting and an empty active list. The final interval can be incomplete. For these last cohorts include the deterministic future grids through their nominal ends, at most $T+2H+O(\Delta)$, continuing only the formula for the length. Restrict every tested history and every exposure to times through $T$. These extra grids have the same polynomial time count and the same bound on the age. Even $e^{h_2M}\ell(T+2H+O(\Delta))/L=o(1)$ by the lower volume hypothesis. Freeze ordinary time throughout all intermediate slots.

\subsection{Choice of constants}\label{part-C-J-3}
$C_0$ denotes bounds independent of large $k$ here. A star allows dependence on fixed choices independently of $c,M,V$. Per-block losses over a life of length $H$ must be small at the correct rate. A small fixed coefficient cannot be put into $o(M)$.

\textbf{Regular margins.} Take $0<\alpha\le1/16$ fixed. Use numerical enlargements for actual and shadow tests. Fix sphere approximation errors below $1/512$ on regular columns and sufficiently small compared with $\alpha$ on optics. For $t\ge1$,
$\Phi_r(tx)=t^2x^2/(tx+r)\le t^2\Phi_r(x)$. Doubling the input
multiplies the squared norm by four, so the tail test on the ball
of radius two is at most $16$ times its unit ball bound. The convexity
estimate in Lemma~\ref{ini:sphere} now gives a numerical Lipschitz
bound on the unit ball, uniformly in $r$. Hence one potential
coefficient works for
both tail tolerances. Take the even powers $q>122,p_0>200$ sufficiently large for the numerical angular drift constants in Chapter~\ref{p:C-A}, Sections~\ref{wave:tests} and~\ref{p:C-K}.

Choose the finitely many compactness accuracies of Section~\ref{part-C-A-4}, including those for the spatial tail of the transition. Chapter~\ref{p:C-P} bounds the sharp lower form loss by a numerical multiple of 
\dsp*{C-J-8}{\epsilon_{\rm in}+\delta_y+\epsilon_{\rm path}+C(I_8)\theta ,}
 in the notation of initial tolerance, temporal log ratios, total form pairing error and displacement eighth moment. The finite dyadic depth for the high-frequency error, and hence the cell-average coefficient, can be fixed independently of $I_8,k$. Take $\epsilon_{\rm in},\delta_y,\epsilon_{\rm path}$ small and reserve room for $C(I_8)\theta$.

Now take the first tail tolerance $\epsilon_1$ sufficiently small, $R_1$ large and the polynomial distance coefficient small. The high part and low part in Section~\ref{part-C-A-4} then give the uniform eighth moment $I_8$ and tight moments through order 60, even with the prescribed enlargements. Choose $\theta$ small, then $0<\lambda_0\ll\theta$, and set the analytic norm cap $1/2$. Fix the regular weighted bound $K_W$, large distance scale $R_0$ and small exponential rate, using tightness for the short multiplier. Use a fixed block length $\Delta<1/4$.

\textbf{Spatial and clock margins.} Set $s_j=s_{\rm base}e^{j\Delta/256}$. At each block start use $s_0,s_1$ for packet and regular second weights, respectively. Inside the block increase the packet slope and the regular \textbf{fourth} slope, initially $s_1-M^{-6}$ for the latter, at logarithmic rate $1/16$. Set the regular second slope equal to the fourth plus $M^{-6}$ throughout. Decrease all slopes by $M^{-4}$ at each of a bounded number of sparse operations per check. Between jumps the regular second slope $\lambda_2$ satisfies
$\dot\lambda_2=(\lambda_2-M^{-6})/16$. The continuous offset thus costs
$O_*(M^{-6})$ per block relative to growth at logarithmic rate $1/16$.
The $O_*(M)$ checks cost a further $O_*(M^{-3})$ in total, including
the subsequent growth of each decrement. Hence at the next block
we may reset the packet and regular second slopes to $s_0$ and $s_1$.
In physical units both slopes decrease. At ordinary block ends one has packet slope $>s_{15}$ and regular fourth slope $>s_{16.5}$. Use $s_{16.5}$ for the regular second comparison in Section~\ref{p:C-D}, $s_{15}$ for the packet stack, $s_{14}$ for end pairs, $s_{13}$ for Schur summation, $s_{12},s_{11}$ for the right changes, $s_{10}$ for the returning rows and $s_9,s_8$ for the full and shifted inverse. Lower slopes including $s_6,s_4$ remain available for the shift and the new activation. Since $s_{17}e^{-\Delta/2}<s_0$, crude exponential localization at an intermediate slope at the preceding boundary is available at all required physical distances in the next block. On microsteps the angular weights are frozen and then decreased at the check. The continuous decrease for Section~\ref{p:C-H} and the future-square tests is dominated by the corresponding frozen weight. For the comparison of the packet and regular multipliers within one microstep, the $O(M^{-1})$ relative change is smaller than their fixed gap.

Take $C_w$ in the pointwise row bound and $Y$ in the future-square bound large using the short multiplier split of Sections~\ref{part-C-M-4}--\ref{part-C-M-5}. Both are independent of $K_0,k$. Thus the constants $C_{\rm geom}$ multiplying a right-basis change in Section~\ref{part-C-S-6} have the same independence. Choose $t$ in \eqref{formula:C-J-6} small for the active damping. Use the falling floor 
\dsp*{C-J-9}{\eta(v)=e^{L_0-\mu v},\quad L_0+L_e=\mu H,\quad 0\le v\le H.}
 Take $\mu>0$ small so $C_{\rm geom}\mu$ fits the active margin proportional to $\lambda_0$ and the inverse growth margin from $2^{e^{-\Delta/4}}<2$. Fix $L_e/L_0$ small, then $\beta$ so fixed multiples of $\beta H$ in Sections~\ref{part-C-S-7}--\ref{part-C-S-9} are much smaller than $L_e$. Take $0<\kappa\ll\beta$. The active basis error need not fit the discounted margin $\beta$. Discounted rows use a constant basis on retained inputs. The lower comparison of Section~\ref{optical:comparison} needs only $RR^*\succeq(1-\epsilon'\Delta)I$ on \textbf{full} active components. The $\mu$ term has the favorable sign there. On a compressed local list use only the two upper estimates of Section~\ref{part-C-S-6}.

Fix the coefficient of $\mathbb B\mathbb B^*$ in Section~\ref{optical:comparison} at least $\lambda_0/(\kappa t)$. Take a fixed lookback long enough for the smallest comparison rate and its shadow. Decrease the second angular tolerance $\epsilon_2$ for all small bracket and injection conditions, choose $R_2$ large for it and $K_0$ sufficiently large relative to $R_2$. The outer radius in the displacement tail used for pair squares depends only on the first test, so this choice can include the pair drift. Fix small error allowances for regular angular and optical impulses over the lookback. Finally choose $k$ large to fit all previously specified errors, in particular $C_0/\sqrt k$ and $C_0/k$ in Section~\ref{p:C-R}. The rate choices involved in those two bounds have no dependence on $k$.

\textbf{Finite tolerances and exponential rates.} Fix the pair cap in Sections~\ref{part-C-A-6}--\ref{part-C-A-9} to dominate the low-density forcing in Section~\ref{part-C-A-6} and the entrance, and choose the initial accuracies. Fix the pulse factor $s_{\rm pulse}\in(0,1)$ small enough for the simultaneous reset on the selected subspace. Choose the angular primitive bounds, the row, Gram and mixed test precisions, and then the projection precision in Section~\ref{p:C-D} small enough for the additive allowances of Sections~\ref{p:C-S} and~\ref{p:C-K}. In particular the negative error in a right change is small relative to the chosen optical margin \textbf{per block}. Any amplification on a fixed lookback is now just a constant. Fix a padding ratio $\zeta$ for the angular input spheres in Section~\ref{wave:bounds} sufficiently small for their Gibbs errors. In Section~\ref{p:C-H} choose $p=\lfloor\alpha_p n\rfloor$ with small $\alpha_p>0$. Constants from the joint root estimate that contain $n^{1/(2p)}$ are bounded for large $M$ by an absolute constant once $\alpha_p$ is fixed.

Let $b_1>0$ be smaller than the available exponent for every near test of Section~\ref{part-C-L-3} and the entrance rejection exponent of Section~\ref{part-C-E-4}. Take $0<h_2\ll b_1$ for the side $e^{h_2M}\ell$ of the likelihood tiles. Make the provisional dimension ceiling $r_0 M$ small enough that the \textbf{entire} domain fits the padded spheres and $C_*r_0+O(h_2)<b_1/2$ in the hard-net count. The clock centering error on these inputs may be made arbitrarily small by decreasing $r_0$. Neither the weight precisions nor the martingale tolerances need then be decreased. Fix $\delta>0$ with slack for the flag mass. Take the absolute comparison floor $\eta_*=e^{-d_*M}$, then $H=h_1 M+O(\Delta)$, with 
\dsp*{C-J-10}{0<C_*h_1\ll d_*\ll\delta/100,\qquad 3h_1<h_2 .}
 Use in $C_*$ the physical growth bounds in Section~\ref{part-C-S-3} and Section~\ref{p:C-K}, enlarged for the finite products with the comparison floor. No coefficient in this requirement grows like $1/h_1$.

Use windows of length at most $BM$ for Section~\ref{p:C-H}, with $0<B<h_1$. Fix $\gamma>0$ small enough for 
\dsp*{C-J-11}{C\gamma M\ll L_e,\qquad
 \gamma\ll\min(\delta/10^4,\alpha_p/k,b'B)}
 where $b'$ is the negative drift constant of Section~\ref{part-C-H-5}. Take the provisional cumulative pulse fraction $\zeta_p$ small enough for all errors per lookback in Section~\ref{optical:comparison} and the comparisons of Chapter~\ref{p:C-P}, with $C_*\zeta_p B\ll\gamma$ in Section~\ref{p:C-H} and $\zeta_p|\log s_{\rm pulse}|/k\ll h_1$ in Section~\ref{part-C-S-3}. The restriction involving $\zeta_p B$ is needed only for the
per-epoch version of Section~\ref{p:C-H}. The action and mark constants cover the fixed union exponents before taking $c$ small. The remaining restrictions have the forms 
\dsp*{C-J-12}{C_* c M\ll\min(r_0M,\zeta_p n,L_e),\quad
 C_* c M^2\ll p\gamma M,\quad C_*\sqrt{Bc}\ll\gamma,\quad
 C_*(\sqrt c+c^{1/4})\ll1 .}
 The last comparison is against a finite set of specified positive tolerances. There is a fixed positive choice independent of $M$. A prescribed cost bound on a history is never used in advance to choose which martingales to include in the likelihood.

\subsection{Initial state and construction on a stopped space}\label{part-C-J-4}
Apply Sections~\ref{ini:main}--\ref{ini:estimates} with $\iota=0$.
At height $h_0$ the trial root is $b/k$, with
$b=(-E+i\sqrt{4-E^2})/2$ and $\eta_0=h_0/k$. In these units
$S^0=S\otimes\Pi-\eta_0 I$, with $\Pi$ the uniform $k$-projection.
The trial analytic and transition comparisons of Lemma~\ref{ini:free}
are $\eta_0 b^2(I-b^2 S^0)^{-1}$ and $\eta_0(I-S^0)^{-1}$.
Proposition~\ref{ini:block} supplies the operator bounds used in the
initial powers. The additional interpolation tests of
Proposition~\ref{ini:form} have centers computed under the clipped
product law, which is invariant under transposition. We will only
use the bounds on the tests after sequential acceptance.

Apply Section~\ref{part-C-L-2} and Section~\ref{part-C-E-4} to the unordered site bonds, with the fixed
$\tau_0$ of \eqref{formula:C-E-69} small enough for Section~\ref{part-C-E-5}. By the fixed degree bound the
embedded small parts cost at most $C\tau_0$ also under the fixed
conjugations on radius $R_k+2R_{\rm band}$. Theorem~\ref{ini:entrance}
now supplies the positive root, mass, $\|Q\|\le1/8$, optical margins
and angular tests almost surely for the accepted reference. In converting
the estimates in Section~\ref{part-C-E-5}, the fourth integral in $d$ is $1/k$ times its
entrance value and $\Phi_{R_j^2/k}(x)\le kx^2/R_j^2$. The weighted
version covers the polynomial and initial exponential tests. Passing
to the unnormalized trace costs $O(n)$. For Sections~\ref{part-C-A-6}--\ref{part-C-A-9} integrate first over
outputs at weight $84$, then over an input square of side $m\ell$ and
mass at most $Ckm^2$.

On an initial bond $\|\Delta_e\|_{\rm HS}^2\le C X_e/M$ by \eqref{formula:C-E-66}--\eqref{formula:C-E-68}. The removed rank is at most $C X_e/(M\tau_0^2)$, including the reflected block. A thin signed factor has norm at most $C(X_e/M)^{1/4}$. At entrance the frame inverses are bounded for fixed $k$, so on the lists below the physical input has size at most $C_* M^{1/4}$. The dual factor uses just the first block of the stack in Section~\ref{part-C-S-5}. Its norm is bounded by $C_*\sqrt{X_e/M}$ by the displacement norm and $\|C\|\le1$. All such births are in the initial waiting group. The support convention permits the fixed band enlargement with bounded multiplicity. Use the discounts of Section~\ref{part-C-S-5} with initial squared costs $C_*X_e/M$. A failure of the list budgets stops the construction before using those caps.

On the product extension of Section~\ref{part-C-L-2} reveal the entrance history first.
Use independent ordinary Brownian coordinates, separate slots for
predictable contractions and a fresh completion segment. At fixed
$M,V$ this calendar is finite, and a skipped slot spends zero.
On each open interval Lemma~\ref{both:jacobian} continues the incoming
root smoothly for frozen data under the optical and analytic guards.
Equivalently its Itô equations preserve the root equation. Bounded
$y^{\pm1},J^{\pm1}$ on the stopped horizon bound $\|G\|$ by
absorption, then $\nu$ by its trace formula. The ordinary integrals
have finite bracket there. Localization therefore continues the
solution to the first tested exit. After each successful discrete
comparison use the local root constructed below.

\textbf{Identifying the local roots.} At every proposed jump choose the following common iteration for \eqref{formula:C-L-125}, Sections~\ref{part-C-A-8}--\ref{part-C-A-9}, \eqref{formula:C-D-302}, \eqref{formula:C-H-357} and \eqref{formula:C-R-541}. Use the frozen kernel $\mathcal C^b$ in the incoming measure $d$, its scalar derivative $\mathcal Q^b$ and the diagonal of a density kernel $\operatorname{diag}_d$. Set $e_0=0$ and 
\dsp*{C-J-13}{\begin{aligned}
 \mathcal R_b(f)&=(I-\mathcal C^b[f])^{-1}\mathcal C^b
                -\mathcal C^b-\mathcal C^b[f]\mathcal C^b,\\
 e_{m+1}&=(I-\mathcal Q^b)^{-1}
      \big(g+\tau\operatorname{diag}_d\mathcal R_b(e_m)\big).
 \end{aligned}}
 For clearing, repair and return, $g=\tau\operatorname{diag}_d(\mathcal C^b-\mathcal C)$ and $e=(\nu'-\nu)/y$. For a pulse take $\mathcal C^b=S^{\rm p}\mathcal C_1 S^{\rm p}$, with $\mathcal C_1$ the endpoint before exterior legs in Section~\ref{part-C-L-9}. Then 
\dsp*{C-J-14}{g_a=\tau\big((S_a^{\rm p})^2(U_{aa}(1)-U_{aa}(0))\big),\quad
 \nu'_a/y_a=\tau\big((S_a^{\rm p})^2U_{aa}(0)\big)+e_a,\quad
 y'_a/y_a=\alpha_a+\Im e_a.}
 The indicated inverse is the same finite matrix in all norms used for a given jump. The iterations therefore agree at each step and have the same limit on the incoming data where the component estimates apply. With zero forcing take zero. This rule needs no small supremum of the full real pulse displacement. For physical comparisons first remove the two exterior factors by \eqref{formula:C-L-129}.

Use Sections~\ref{part-C-L-3}--\ref{part-C-L-4} with all potential and hard tests below in the \textbf{same} tile sum. During an ordinary interval the reference uses the canonical coordinates. The stochastic logarithms in Section~\ref{part-C-L-4} are explicit predictable functions of that evolving path, constant in the other slots in the sense of zero increment. Drift subtraction defines the actual array on this space, including its accrued displacement before a clearing. Stop ordinary changes of law on any first failure, including a tile action reaching a deterministic upper bound $2C_A cM^2$, twice the estimate of Section~\ref{part-C-L-5}. The bounded action excludes reaching zero likelihood on the canonical law, since the logarithm has a finite limit for each factor. Products of these factors are bounded martingales at fixed volume by their deterministic upper bounds and the orthogonality of disjoint Brownian coordinates. The resulting law $\mathbb Q$ leaves the entrance distribution unchanged. Under it the centered innovations are jointly Brownian with the unchanged pulse coordinates. In particular a selected pulse still has its specified conditional law. The actual matrix contains no conditioning drift. On an exit spend the remaining actual reserve immediately, using the convex interpolation of covariances if a pulse was partially spent. The total bracket in each real linear test is then its deterministic initial reserve. Section~\ref{part-C-L-11} computes the marginal on the entire probability space. The added array is conditionally Gaussian with the original reserve given the entrance history, and the completed array has the required marginal after averaging that history.

\section{Estimates up to the first stop}\label{joint:tests}
\subsection{Simultaneous tests and rank bounds}\label{part-C-J-5}
In the following construction each continuous guard is tested through its first hit. For each discontinuous operation form a \textbf{proposal} on its incoming data and test it before proceeding. The state is not required to meet all the ordinary stops on a fictitious interpolation through a jump. The algebraic paths in Sections~\ref{p:C-D} and~\ref{p:C-R}, and the frozen Gaussian slots of Chapter~\ref{p:C-L}, have their own bounds. An overrun inside one of those calculations is a competing first failure. A first tie at an ordinary time can be resolved by continuity of all estimates from the left. At a discrete slot the internal order below specifies the last data available. After exit all unused estimates use zero ordinary integrands. A fixed energy and finite dimension are understood in this definition.

Use these simultaneous guards, with the fixed enlargements specified in the component proofs.

\begin{enumerate}
\item
\textbf{Ordinary field and form.} Require positive $y$, the analytic bound $\|Q\|\le1/2$, the upper volume in $d/k$ at unit scale and the eligible square mass comparison of Chapter~\ref{p:C-P}. Require 
\dsp{C-J-15}{|\log(y_a(s)/y_a(u))|\le\delta_y(1+|s-u|)}
 for all ordered endpoints of ordinary and completed states, allowing different slots at the same ordinary time. Choose $\delta_y$ small for Chapter~\ref{p:C-P}, Chapter~\ref{p:C-L} and the readout. Impose the sector upper estimate and the compactness comparisons of Section~\ref{part-C-P-11} at the prescribed finite tolerances. These are tests of finite matrices or quadratic inequalities on a finite-dimensional unit sphere. The spatial weight for a distance is always evaluated at the indicated scale. The upper mass and sector constants can be fixed uniformly for large $k$.

\item
\textbf{Regular columns.} Use $0\preceq A_a\preceq(1+\alpha)I$, the auxiliary upper cap $X_a\le1+\alpha/4$, the two unweighted $\Phi$ tests with parameters $R_j^2/k$, the first polynomial $\Phi$ test and the exponential second test in both orientations. More explicitly, for $z_b=U_{ba}v$ or $U_{ab}^* v$ on the unit sphere, take $\phi_r(t)=t^2/(t+r)$, $r_j=R_j^2/k$, and $w_\lambda(\rho)=(1+(\rho/R_0)^{p_0})e^{\lambda\rho}$ with $\rho=\operatorname{dist}(x_a,x_b)/\ell$. The regular tests are 
\dsp*{C-J-16}{\frac1{\epsilon_j}\int_b\phi_{r_j}(|z_b|^2),\qquad
 \int_b(\delta_0\rho)^q\phi_{r_1}(|z_b|^2),\qquad
 \frac1{K_W^2}\int_b w_\lambda(\rho)^2 |z_b|^2 ,}
 where $\int_b$ uses $d_b$. Use the regular second slope in the last test and a smooth mask $\chi(\rho/M)$ equal to one on $[0,1]$ and zero on $[2,\infty)$ for its potential only. At a microscopic check apply the spatial decrease for the elapsed microstep as in Section~\ref{part-C-A-10}. It contributes no spatial drift on the open interval with frozen weights. The normalized column thresholds are one. Use the upper potential barriers $1/3$ for columns and $1+\alpha/2$ for optics at block starts. Use the remote estimate of Section~\ref{part-C-L-7} to pass from a cutoff potential to the full exponential norm, and the frozen-weight oscillations on the microsteps. Test the pair-square bound Sections~\ref{part-C-A-6}--\ref{part-C-A-9} at the cap of Sections~\ref{part-C-A-6}--\ref{part-C-A-7} in both orders on all equal-side square pairs with side at least $\ell$. Finally impose $(P_a^W)^{1/4}\le e^{\gamma M}/2$ of Section~\ref{p:C-H} on every ordinary and completed state. The larger value $e^{\gamma M}$ is available for the intermediate comparisons at their specified lower weights.

\item
\textbf{Ranks and sources.} Maintain the provisional ceilings $r_0 M$ on local input dimensions and $\zeta_p n$ on total pulse rank at each fixed label, not merely per block. Require the pointwise bounds of Sections~\ref{part-C-S-2}--\ref{part-C-S-4} for each source family, second norms at most two, future-square bounds at most $2Y$, and the prefix Gram and mixed estimates in Section~\ref{part-C-S-2}. Use the block-start caps of Section~\ref{part-C-S-4} and the basis, slope and renewal rules of Sections~\ref{part-C-S-6}--\ref{part-C-S-9}. The enlarged continuous tests are imposed only on the already present columns. At each birth an incoming test is specified by a deterministic operation, and its ordinary increment estimates start at the next block.

\end{enumerate}

\subsubsection*{Deterministic grids and dimension bounds}
For each spatial site use the union, over all deterministic observation blocks, of past boxes of radius $M^{40}\ell_{\rm obs}$ and age at most $3H+O_*(1)$. Include near tiles and initial physical bonds and all fixed-factor enlargements needed in the comparisons. Use the same construction for the windows of Section~\ref{p:C-H}, of duration at most $BM$. At age $v$ there are at most $\operatorname{poly}(M)e^v$ unit cells. Include \textbf{one copy} of a likelihood tile in a given block if any of its relevant subcells is present. The count including the time unions is at most $\operatorname{poly}(M)e^{3H+O_*(1)}$. This is below $e^{b_1 M/4}$ and these boxes are much smaller than the likelihood tile side $e^{h_2M}\ell$ at the earliest time of interest. The likelihood tiles themselves fit in the torus since $e^{h_2M}\ell(T)/L\to0$. Add also individual tiles, each anchor's boundedly many near tiles per block, and the weighted square lists of Section~\ref{part-C-L-5} for Chapter~\ref{p:C-P}. Weighted large squares use both bounds in \eqref{formula:C-L-106}, without a small-area estimate for their whole unweighted list.

By Sections~\ref{part-C-L-5}--\ref{part-C-L-6} and the entrance law, except with probability $\le e^{-D cM^2}$ for any prescribed fixed large $D$, one has on all short lists simultaneously 
\dsp{C-J-17}{\sum X_i\le C_{*,D} cM^2,\qquad
  \#\{i:X_i\ge e^{-b_1M/2}\}+\sum_j (A_j^{\rm cost})^2
                +\sum_j r_j\le C_{*,D}cM .}
 Here $X_i$ is the squared Brownian action, distinct from $X_a$ in \eqref{formula:C-J-5}, $A_j^{\rm cost}$ is the unit-cell displacement cost of Section~\ref{correction:cost} including that of a clearing, and $r_j$ is the birth rank. For the last term use the deterministic inequality in Section~\ref{correction:cost} $\operatorname{rank}Y_j\le C_*(A_j^{\rm cost})^2$ on any proposed repair. Before asserting that rank count, one only needs the first two estimates for the actions and the disjoint-interval estimate Section~\ref{part-C-L-6}. At a proposed excess the cost and forcing are computed using pre-repair data. The previous estimates thus apply to it. Integrality also shows that every birth is on a marked parent. Exponentially small unmarked costs may not be summed over all space without weights, which is why Chapter~\ref{p:C-P} and Section~\ref{p:C-H} use their own localized sums.

Components joined at threshold $M^{12}$ in the active end scale have diameter at most $M^{14}$ there. Otherwise the first exploration collecting more than the allowed number of nonzero dimensions would still lie in the prescribed enlargement about its initial site. Use full components in \eqref{formula:C-J-6} and for the lower guard in Section~\ref{optical:comparison}. A label's clock list throughout an active interval can contain all such components meeting the $M^{20}$ neighborhood of that label at the end scale. For angular row tests use the centers within $M^6$ at block start. The clock and local conventions differ there only by the omitted row tail of Section~\ref{part-C-S-3}. At each phase a center enters this angular cutoff at most once. Its witness dimension, and incoming and outgoing dimensions at a cohort change, are therefore charged a bounded number of times on the \textbf{time union} in \eqref{formula:C-J-17}. Distinct oriented maps and the auxiliary tests add fixed factors.

For a hard scalar test on a history, take a bounded-overlap grid of enlarged boxes at each relevant future scale, containing every required local list as a sublist. For the future-square tests include the corresponding grid cells and fixed enlargements through the end of the phase. No hard net is put on each microscopic label. Use all already present inputs of a box, with both orientations where required. In particular in a mixed or radial comparison use the initial metric 
\dsp{C-J-18}{F_-^2=\Im(P_{\rm all}^*G_-P_{\rm all})+\eta_*^2 I}
 for the joint active and waiting physical columns. For spatial pairs use the end-grid cells, the deterministic factor $e^{s_{14}\rho_{ij}({\rm end})}$, and fixed current coordinates. In these compression tests freeze the discounts at block start. In the actual angular and square equations evolve the discounts. The hard mixed tests use $M^{-8}$ on the auxiliary left basis only. Use the continuous weights for future squares and a net of mesh at most $\Delta/100$. Sections~\ref{part-C-M-1}--\ref{part-C-M-6} prove the required bracket bound $C_*/n$ per scalar test and the drift estimates on these domains, including the apparent singularity in \eqref{formula:C-J-18}. For example, with $z^\pm=Z^\pm(p)$ for a single physical input, 
\dsp*{C-J-19}{z^+-z^-=2i\mathcal C^* z^+,\qquad
        \|z^+-z^-\|_\infty\le C\|z^+\|_2 .}
 The Hermitian noise and real scalar contributions to the imaginary compression are paired with this difference \textbf{before} any absolute value. The remaining $\Im u$ is controlled pointwise. This puts a bound $C_*/n$ on the radial bracket in the joint starting metric up to its enlarged first hit, independently of the small floor. The mixed term instead uses a tested left row. The auxiliary loss $M^8$ is restored in two additive sums in Section~\ref{part-C-S-7} and is absent in the repeated birth estimate.

At any tile the hard test multiplicity is at most $\operatorname{poly}(M)\exp((C_*r_0+O(h_2))M)$. This uses the prospective ceiling at the start, including all fixed enlargements, and bounded spatial overlap at each of polynomially many future times. Section~\ref{part-C-L-3} uses weight one on those tests and $d_a(0)$ on microscopic angular tests, with time zero here meaning block start. In Section~\ref{part-C-L-4} the sum at entrance is $\le e^{-b_1M}/2$. One near hard crossing would force the sum to reach one. Hence these bounds hold on the adopted law, with the actual tilt included. An angular crossing instead charges its start mass for the remainder of the block. Stop and flag on the first crossing for each signed term. Keep the union of flags and clear it at every subsequent check of this block. Section~\ref{part-C-L-7} converts the start mass to current mass $\le e^{-\delta M}$ in every unit cell. Tests are valid up to all competing stops. In particular the near test argument does not involve a union at single-label tail exponent over the full torus.

After extension from the nets, the resulting operator estimates are valid for subsequent selection by zero extension in the starting coordinates. A restriction of \eqref{formula:C-J-18} uses its quadratic form on the extended vector. No claim about a principal submatrix of a signed inverse is needed. All grids can use prescribed translations on the continuous torus and deterministic assignment of boundary sites. The associated near sets are contained in a bounded number of neighboring likelihood tiles. The distant controls and centered martingales satisfy the extra bounds of Section~\ref{part-C-M-6} and Section~\ref{part-C-L-7} by the spare slope or the localized scalar dual estimates. The exponential side of the likelihood tile dominates the possible diameter $\operatorname{poly}(M)e^{3H/2}$, the volume overhead in those exponential tails, and the cost $e^{d_*M}$ from the absolute floor. The covering proof for \eqref{formula:C-J-17} has many more anchors than the hard tests. These are distinct counts.

\hypertarget{complex-competing}{}\subsection{Estimates up to the first competing stop}\label{part-C-J-6}
We detail the probability ordering. Before discussing an improved guard, stop the \emph{entire} evolution on all the enlarged guards of Section~\ref{part-C-J-5} as well as the decision-specific tests below. Allow the first hit in every stochastic estimate. Apply inequalities with fixed large failure coefficients, absorbing the finitely many families and polynomially many observation times. A bound $N^{-D}$ suffices here. In particular at volumes below the upper endpoint we do not have to change the tail probability in Chapter~\ref{p:C-P} to $e^{-DcM^2}$. When a second change of law is used, intersect its defining failure event with the \textbf{already successful prefix estimates}. Their failure probabilities are counted separately under $\mathbb Q$.

\ifAlternatives
\textbf{Ordinary estimates that need no improved optical count.} Use Lemma~\ref{both:jacobian} with $\mathscr S(X)=\tau(X)I$
for both Sections~\ref{part-C-A-2}--\ref{part-C-A-3} and Sections~\ref{part-C-P-2}--\ref{part-C-P-4}. In particular, for a unit-cell innovation $Z$ written in the old frame let $u$ denote the relative trace of the first variation. In density notation
\dsp*{C-J-20}{(I-\mathcal Q)u=-\tau\operatorname{diag}(\mathcal C Z\mathcal C),
 \qquad
 R\,\mathrm dG\,R^*=\mathcal C(-Z+[u])\mathcal C+
                         \mathcal C\mathcal V\mathcal C\,\mathrm ds .}
The last display omits summation over independent cells and uses the canonical noise. The cancellation in Lemma~\ref{both:jacobian} leaves the
two mixed contractions and the scalar square of \eqref{formula:C-P-143}, with zero
explicit frame drift in the imaginary field by $\tau(AF)=0$.
\else
\textbf{Ordinary estimates before improving the optical count.}
For each cell apply Lemma~\ref{both:jacobian} with
$\mathscr S(X)=\tau(X)I$ in the incoming frame. In the notation of
\eqref{formula:C-P-143}, the trace response is $u$.
The drift retains the two mixed contractions and the scalar square.
The explicit frame contribution to the imaginary field vanishes by
$\tau(AF)=0$. The same formula is used in Sections~\ref{part-C-A-2}--\ref{part-C-A-3}.
\fi
The pure square in the \emph{pair} evolution remains. The first tail test splits the analytic kernel at $D_s>R_1^2/k$, $D_s$ the symmetrized transition density. The large-density part has small absolute row integral. The other real density and the two kernels involving $\Im\mathcal C$ have bounded weighted $L^2$ rows. Thus the imaginary equation gives a pointwise estimate even though the real feedback is only controlled in $L^2$. The integrated variance uses the two square-pair bounds with the summable difference $84-72$ of displacement powers. The exponential estimate for a dual coefficient does not assert an exponentially weighted integrated variance. These distinctions give the coefficients needed throughout the first-hit calculation without requiring a fourth moment bound at every fixed microscopic input.

Take the path estimates of Sections~\ref{part-C-P-5}--\ref{part-C-P-11} through the stopped prefix. At prescribed not-yet-reached epochs use zero increments. These martingales use the Brownian innovations of $\mathbb Q$, and Section~\ref{part-C-L-5} pays for the first variations due to displacement. Write $\mathcal L=\operatorname{diag}(d)(I-P)$. The leading deterministic equation for $\mathcal L$ has the two clock terms $B_i^\top\mathcal L+\mathcal L B_o$ of \eqref{formula:C-P-145}, with two different velocities. Chapter~\ref{p:C-P} uses adapted transported cutoffs \textbf{inside} each smooth integrand and integration by parts with the primitive for the arbitrary remainder. A general pair of paths can be chosen after the trajectory has been observed. The cost of ordinary, sparse, repair and return contributions on the product of the two path norms is at most 
\dsp{C-J-21}{C_{*,D}\left(
   \frac{\sqrt{1+\log N}}n+\frac{1+T}{n^2}+
   \frac{\sqrt{1+T}}n+k\sqrt c+\zeta_p+c\right)+o(1).}
 For the first term the spatially averaged exponential moments are grouped by fixed gap of dyadic levels. At each gap the chronological epochs are distinct. Jensen on each level and successive conditional expectations cost a factor $2^{O(1+\log N)}$ in a squared estimate, before taking the maximum over positions. This is why one square root suffices for the temporal and spatial entropies together. For the controlled variation and simultaneous correction, the two area sums in Section~\ref{part-C-L-5} give \eqref{formula:C-L-106}. For a sparse jump in Section~\ref{part-C-P-8.2} distinguish the scattering matrix $I+2iC$ from the contraction $S^{\rm p}$. The error kernel $S^{\rm p}\Delta_C S^{\rm p}$ in that section is small on the \textbf{full} output in both orientations by \eqref{formula:C-L-129}. It is the old regular kernel that requires restriction to flagged outputs. For a return use \eqref{formula:C-R-551} on the \emph{whole} change, then Section~\ref{part-C-P-9} on its balanced coarse circulation. Each retained simple cycle is localized by \eqref{formula:C-J-17} and the sum of weighted lengths on all cycles through a point is paid by that point's time union. This does not require zero marginals of the individual source summands.

The jump inputs to \eqref{formula:C-J-21} are Sections~\ref{part-C-L-8}--\ref{part-C-L-10}, Sections~\ref{p:C-D} and~\ref{p:C-R} on their admitted incoming data. Sections~\ref{part-C-J-7}--\ref{joint:terminal} below check when each is available. With $T\le cM^2+O_*(1)$, \eqref{formula:C-J-21} is bounded by $C_{*,D}(k\sqrt c+k^2 c+\zeta_p)+o(1)$. Section~\ref{part-C-P-10} improves \eqref{formula:C-J-15} and the analytic and volume caps. In particular for the gap the drift $-Q+Q^2$ has remainder of order $\theta$ and the martingale has matrix bracket $O_*(n^{-2})$ per unit time. The two square-root measure factors in the counting isometry cancel the scalar leg normalization. The mass comparison is for a fixed square up to its expiry, allowing the $h^{-1}$ integral in the variance to cost its area. With these sharper bounds Section~\ref{part-C-P-11} gives the sector estimate and, for each of the chosen accuracies $\xi>0$, 
\dsp*{C-J-22}{\langle f,P f\rangle_d\le \xi\|f\|_{2,d}^2+
             C_\xi k^{-1}\sum_I\left(\sum_{a\in I}d_a|f_a|\right)^2 .}
 Here $I$ indexes current unit cells. The coefficient $C_\xi$ is independent of large $k$. Chapter~\ref{p:C-P} did not use this last assertion to bound its own coefficients. For a proposed last jump \eqref{formula:C-J-21} tests paths fixed through the jump. Improve the field, mass and analytic margins on its endpoint before using the compactness conclusion there.

The square bound of Sections~\ref{part-C-A-6}--\ref{part-C-A-9} uses the incoming enlarged column and pair bounds. Its high-density forcing is a small fraction of the pair cap by the second tail and the earlier tight displacement moment, and the bounded-density contribution is absorbed by choosing the cap. The centered variance on a unit interval is $\le C_*/n^2$. Linear action and end-repair variations cost $O_*(\sqrt c)$ over that interval by the summable square weights and \eqref{formula:C-J-17}, sparse corrections are exponentially small, and each isolated return changes the fourth root by $O_*(c^{1/4})$. The eligible squares are deterministic until their expiry. Their number is a fixed power of $V$, so the strictly damped comparison in Chapter~\ref{p:C-A} improves the cap with total failure
$V^{O(1)}\operatorname{poly}(M)e^{-c_*n^2}$ by Section~\ref{part-C-A-1}.
For fixed $D$ reduce $c$ so this is at most $e^{-DcM^2}$,
in particular $o(M^{-1})$.

\subsection{Weighted moments and optical probabilities}\label{joint:mom}
Section~\ref{part-C-H-5} gives the drift of the sum of unweighted and weighted powers with a fixed floor and cumulative input compensation. This is a sum of $p$-th powers of column integrals. The trace factor $n$ in \eqref{formula:C-H-342} occurs outside the large power. Under $\mathbb Q$ the adopted drift costs the local action of \eqref{formula:C-H-355}. At a repair Section~\ref{p:C-D} supplies the same four adaptive rows as Section~\ref{part-C-H-7} in one stack. The \hyperlink{window-cost}{block sum} in Section~\ref{part-C-H-2}
bounds both the drift cost in \eqref{formula:C-H-355} and the repair costs in
\eqref{formula:C-H-373}, including unmarked repairs. At a sparse contraction the input factor $\alpha_a^{-2p}$ is cancelled by the compensation. A return costs $O_*(c^{1/4})$ in the log of the $4p$-th root
by Section~\ref{part-C-R-4}. \eqref{formula:C-H-387} subtracts each cost when incurred. The provisional cumulative cap permits $\delta_1=\zeta_p$
and $N_{\rm res}=0$ in the \hyperlink{calc:C-H-389}{first-hit estimate}.
Thus the logarithmic separation in the final unit of a window
is at least
\dsp*{C-J-23}{\min(4\gamma,b' B)pM
   -C_* pcM-C_* cM^2-o_*(pM) .}
 By Section~\ref{part-C-J-3} this pays for all windows and anchors. Short initial windows start with polynomial-size columns. Use the \textbf{provisional} fraction on all admitted pulses. Sections~\ref{part-C-L-8}--\ref{part-C-L-10} and Section~\ref{p:C-D} use the fourth bound only on incoming data. The frozen-slot argument estimates each pulse internally, Section~\ref{moment:returns} charges a hit in the completed state, and a pulse rejected for prospective rank has no contribution.

\subsubsection*{Two probability bounds at one label}
Apply \eqref{formula:C-K-441} first, then \eqref{formula:C-K-442}.
The first estimate counts performed pulses. The second includes
the proposed pulse and uses the optical improvement from the first.

For each estimate separately, Section~\ref{part-C-K-3} conditions
$\mathbb Q$ on first failure at label $a$ if its probability is
$p_f\ge e^{-D'cM^2}$, $D'>D+5$. By \eqref{both:entropy} the
additional ordinary drift has expected squared action at most
$2\log(1/p_f)$. With conditional probability at least $7/8$ it
costs at most $16D'cM^2$. Pulses already executed enter only
through their pathwise bounds. For the combined near action $E_I$
of \eqref{formula:C-K-447}, \eqref{formula:C-J-17} now gives
\dsp*{C-J-24}{E_{[0,T]}\le C_{*,D'} cM^2 .}
The bound holds on each far tile as well. The near drift on a
bounded interval costs $O_*(\sqrt{E_I/n})$ in Hilbert--Schmidt
norm before choosing singular directions by \eqref{formula:C-K-461}
and its packet counterpart.

For the lower count use the full list
$L_a=A_a+C_{\rm opt}\mathbb B_a\mathbb B_a^*$ with
$C_{\rm opt}\ge\lambda_0/(\kappa t)$. Since $X_a\ge x_a=n/n_a$,
the \hyperlink{calc:C-K-465}{clock comparison} including the
microstep error gives
\dsp*{C-J-25}{F_a\preceq\kappa(L_a-x_a I)+\lambda_0 e_D I.}
Section~\ref{part-C-K-5} propagates the good subspace for $L_a$
over block-aligned intervals using $\dot u=\kappa u(x_a-u)$ from
$1-\eta/2$. The gain $\kappa\eta/8$ at a full endpoint and the
gap $\eta/2$ inside pay for the signed errors and the loss of
$O_*(E_I/n)$ dimensions. The centered primitive is tested by a net
at this label alone. Removing the positive Gram only at evaluation
gives \eqref{formula:C-K-441} with $r_{\rm in}=0$,
\dsp*{C-J-26}{\#\{\lambda(A_a)<1-\eta\}
 \le 2\sum r_a^{\rm pulse}+J_a^{\rm sw}+\operatorname{rank}\mathbb B_a
                 +C_{*,D'}cM.}
Here $J_a^{\rm sw}$ counts the full outgoing and incoming dimensions
at switches. Under the provisional rank fractions the
\hyperlink{calc:C-K-468}{trace bound} gives
$(1+X_a)^2/4<1+\alpha/16$. This improves the auxiliary guard and
yields $X_a A_a-A_a^2\preceq(1+\alpha/16)I-A_a$.

For the cumulative rank, Sections~\ref{part-C-K-6}--\ref{part-C-K-8}
compare the actual maps with those omitting the combined near
forcing on bounded overlapping intervals. The comparison maps
retain the actual pulse contractions. Their powers are at most
$1/32$ on the target intervals and the optical comparison is
\eqref{formula:C-K-473}. Thus every witness in
Section~\ref{part-C-J-7} has a fixed gap. For the response energy
\eqref{formula:C-K-479}, including both packet norms and the
measure $d_b({\rm start})\prod\alpha_b^2$, \eqref{formula:C-K-481}
bounds the running supremum $R_I$ of the adjusted square root by
\dsp*{C-J-27}{R_I^2\le C_*R_I\sqrt{E_I/n}+C_* J_a^{\rm add}(I).}
The same estimate bounds the sum of principal decreases by
$C_*(E_I/n+J_a^{\rm add}(I))$. At a proposed last pulse the virtual
contractions act on the right for regular and optical differences,
on the left for packets. Orthogonality within each list pays for
the combined span even if lists overlap. Assigning each check to
one target, the \hyperlink{calc:C-K-482}{bounded-overlap sum} and
\eqref{formula:C-J-17} give cumulative rank $\le C_{*,D'}cM$.
Only additions are charged for the packet dimensions.

In each comparison the centered estimates succeed with conditional
probability $1-o(1)$. Their intersection with the action bound
has positive conditional probability, contradicting first failure.
A union over the $kV$ labels proves both assertions.

\section{Corrections, returns and removal of the stops}\label{joint:closing}
\hypertarget{complex-stops}{}\subsection{Ordinary evolution and sparse contractions}\label{part-C-J-7}
Use Sections~\ref{part-C-J-4}--\ref{joint:mom} as stopped estimates, including every candidate transition with its specified incoming inequalities. The following is the induction on the deterministic calendar. We spell out what is available on each side of a discontinuity. In particular the two signed systems at a return share the same physical coordinates.

\textbf{Ordinary pieces.} At block start hold all physical inputs and their right bases fixed. The waiting raw denominator for a source born at $s_i$ is $e^{8\gamma M+\beta(s-s_i)}$, the dual denominator is $D_i e^{\beta(s-s_i)}$, and the auxiliary denominator is $D_b e^{\beta t_{\rm age}}$. In \eqref{formula:C-J-18} the joint right input consists of all active and waiting physical columns \textbf{without discounts or basis changes}. Freeze the starting discounts on the designated left inputs, on the separate discounted Gram tests and on raw waiting inputs in spatial pairs. Both orders of the spatial pairs in \eqref{formula:C-S-488} use only the raw waiting and normalized active columns, as in \eqref{formula:C-M-392}. The dual is tested on the left against $G$ using its minus wave, with no adjoint test requiring a dual plus row. Its Gram over a jump is compared using the transferred minus wave and the identity of the two Grams. In row and square tests the discounts evolve continuously. Use Sections~\ref{part-C-M-4}--\ref{part-C-M-6}, Section~\ref{part-C-K-4.5} and Section~\ref{part-C-L-7} at the measured angular weights. For example the squared-increment test of a unit directional column has trace bracket rate $C_*$ for the column, and the bracket rate of the martingale in its squared norm stopped at radius $b_0$ is $C_* b_0^2/n$. A fixed microstep tolerance thus has exponent of order $n/t_*$ with $t_*=\Delta/\lceil M\Delta\rceil$. The adapted drift costs at most $C_*\sqrt{t_* c M^2/n}$ by the whole-map and convolution estimates. This suffices for all labels, including those already flagged. Between checks retain the full second-column bound, using the remote part $\rho\ge M$ of Section~\ref{part-C-L-10} and the controlled angular potential on its complement. The remote part has a strict decrement at the next weight, since $Mt_*$ is bounded below. The same interior estimate controls the delayed clock through a check.

Before any block-end addition Section~\ref{part-C-S-4} improves the second and future-square tests from the whole list inequalities \eqref{formula:C-S-488}. On a fixed future square start the scalar comparison at the beginning of the block or the last upcrossing of $9Y^2/16$ in squared norm. At the end the bound on the net is 
\dsp*{C-J-28}{Y^2\big(\max(1-\Delta,9/16)+.03\Delta\big).}
 This leaves $.8\Delta Y^2$ of room after passage to the operator. Ordinary prefixes stay below the enlarged caps. Use the full budget of Sections~\ref{part-C-J-6}--\ref{joint:mom} on other guards at a continuous first hit, including the optical lower count before the upper drift improvement. No ordinary estimate requires interpreting the full angular primitive after a near flag.

\textbf{Clearing and selection.} At each check apply the elapsed decrease of the physical weights, then allow two further slope decreases of $M^{-4}$, one for the clearing and one for the possible contraction, also when skipped. On the complete flag set in this block clear the outstanding ordinary displacement of the actual array into the reference. In counting coordinates the physical change is $R^*Z R$ with $Z$ supported there. Section~\ref{part-C-L-6} and Section~\ref{part-C-L-8} give the change and Section~\ref{part-C-L-10} the scalar solution, with old exterior legs removed as in \eqref{formula:C-L-129}. This uses the incoming fourth bound and the small mass, also on repeated clearings. Signed discrepancies installed in earlier blocks are untouched. Check the endpoint estimates of Sections~\ref{part-C-J-5}--\ref{joint:mom} including this operation before the decision.

Use the spherical potentials of Section~\ref{part-C-A-10}, Sections~\ref{part-C-K-6}--\ref{part-C-K-7} and Section~\ref{part-C-M-7}. The trigger is above $B_j+\nu_j$ at an interior check, above $B_j-\nu_j$ at the last check, with $B_j=1/3$ or $1+\alpha/2$ and $\nu_j$ as in Section~\ref{part-C-K-7}. For an unflagged label the damped recurrence costs at most twice the absolute prefix bound on the primitive, plus small allowed changes. This follows by partial summation on the observed path, since the multiplier of earlier increments is nondecreasing in their time and at most one. This excludes a trigger outside the cleared set. At any regular trigger select orthonormal witnesses on successive complements for \textbf{all} regular tests above $1/8$ or the optical test above $1+\alpha/3$. Use the masked exponential test here. For each triggered packet family take the left singular spaces above $1/\sqrt8$ in normalized units, for both tests where applicable. Strict inequalities allow measurable choices as in Section~\ref{part-C-L-7}. Form the span of all selected subspaces at this label and test its dimension \textbf{before} exposing the slot. The virtual charge of Section~\ref{joint:mom} admits the selection with strict margin, since $C_{*,D}cM<\zeta_p n$. There are no outstanding ordinary displacements on the nonidentity legs of this contraction.

\textbf{One simultaneous contraction.} Write $S_a^{\rm p}=I-(1-s_{\rm pulse})P_a^{\rm sel}$ for these factors and $\alpha_a=\tau((S_a^{\rm p})^2 A_a)$. In the old frame the fresh Hermitian Gaussian multiplier on label $a$, in a diagonalizing basis, has real Hilbert--Schmidt coordinate variances 
\dsp*{C-J-29}{\frac{1-s_i^2s_j^2}{n d_a}}
 where $s_i,s_j$ are eigenvalues of $S_a^{\rm p}$. Both arrays receive the same physical increment. In Section~\ref{part-C-L-9} interpolate the whole complex shift from $\tau(U_{aa})I$ to $(S_a^{\rm p})^2\tau((S_a^{\rm p})^2 U_{aa})$ in these units. The absorption stays at least $s_{\rm pulse}^4 I$, and the frozen contraction cancels the linear shift. The conditional failure bound $e^{-2M^3}$ covers all attempted slots. Set $J'_a=S_a^{\rm p}J_a$ and use the root of Section~\ref{part-C-L-10}. The old-leg change of $G$ in both orientations is $\le e^{-\delta M/100}$ in the indicated second and fourth norms. Up to that error the density legs on a regular column are $S_b^{\rm p}/\sqrt{\alpha_b}$ on the left, $S_a^{\rm p}/\sqrt{\alpha_a}$ on the right, and $d'_b=\alpha_b^2d_b$. In a packet row only the output leg occurs. For the physical compressions use \eqref{formula:C-L-129} first, with no exterior contraction substituted for the physical change. Section~\ref{part-C-S-3} gives a total error per operation at most 
\dsp*{C-J-30}{\operatorname{poly}(M)e^{2d_*M+C_* H-\delta M/100}\le e^{-\delta M/200}}
 even on the joint starting metric. The two Gram signs are therefore available.

The principal actions contract the corresponding potentials up to the input or row scalar cost $C_*r_a^{\rm pulse}/n$. In the selected families the good complement and the $s_{\rm pulse}$ bound on the selected span give strict reset margins. A family without a trigger has the trigger bound plus its scalar and small errors. With the microstep oscillation estimate this keeps the actual caps even at a label with no remaining primitive guarantee. The final check has the margins for the still pending interventions. Apply Chapter~\ref{p:C-P}, Chapter~\ref{p:C-A} and Section~\ref{moment:returns} at the completed pulse, using the compensation of Section~\ref{moment:returns} on this first possible hit. At an interior check begin the next microstep.

\subsection{Correction at the end of an interval}\label{joint:repair}
Correct the remaining displacement on each unit cell. In the old counting frame split its Hermitian multiplication $Z_i=Z_i^0+X_i^{\rm hi}$ at absolute spectral value $e^{10\gamma M}$. Keep $X_i^{\rm hi}$ in the change to the reference. Its support on labels in this cell has mass at most $(A_i^{\rm cost})^2 e^{-20\gamma M}$. In Section~\ref{part-C-D-3} use the two orientations of the regular column at the lowered second weight and its restriction to the high set amplified by $e^{3\gamma M}$, all required horizontal packet adjoints (including the old raw and dual and the unweighted auxiliary), and the four rows for Section~\ref{part-C-H-7}. Each is charged by squared cost, independently of the number of input columns. Use $s_{16.5}$ for the regular second comparison and $s_{15}$ for packet rows. For the fourth-power comparison at the lowered regular slope retain its $M^{-6}$ separation from the second one.

There is just one Hermitian minimizer of $\operatorname{Tr}Y_i^2/2$ for each fixed stack $\mathscr T_i$ with $\|\mathscr T_i(Z_i^0-Y_i)\|\le\varepsilon$. The positive multiplier identities of \eqref{formula:C-D-289} give 
\dsp*{C-J-31}{\operatorname{rank}Y_i\le 2\varepsilon^{-2}\|\mathscr T_i Z_i^0\|_{\rm HS}^2
             \le C_*(A_i^{\rm cost})^2 .}
 The four adaptive nonnegative weights lie in a product of compact convex balls. The continuous update \eqref{formula:C-D-293}--\eqref{formula:C-D-296} has a common fixed point and the box selection in Section~\ref{p:C-D} is Borel. Thus the choice applied here is exactly the one tested by Section~\ref{moment:returns}, including on an unmarked cell. No derivative of a chosen minimizer is used. Sections~\ref{part-C-D-4}--\ref{part-C-D-7} invert the joint correction $Z-Y$, then solve the simultaneous scalar problem at cost $O_*(\sqrt c)$ in the supremum of cell $L^2$ norms plus the imaginary supremum. Use the resulting estimates of Chapter~\ref{p:C-P}, Chapter~\ref{p:C-A} and Section~\ref{moment:returns} at this endpoint. In the source estimates \eqref{formula:C-S-505} uses the two opposite signs of the spatial conjugations. It gives arbitrarily small fixed compression errors and \eqref{formula:C-S-507} with scalar cost at most $\beta\Delta/4$ on unmarked boxes.

\subsubsection*{Recording the signed error}
The new discrepancy per cell is $R^*Y_i R$. Throughout Section~\ref{part-C-S-5} the spectral decomposition is taken \textbf{on $Y_i$ before congruence}. Thus $Y_i=p_i\Sigma_i p_i^*$ with the absolute square roots in $p_i$, and $P_i=R^*p_i$. If $R'=D_e R$ is the new frame then $R'^{-*}P_i=D_e^{-1}p_i$. This proves the required $\operatorname{poly}(M)e^{5\gamma M}$ cost in that frame. Direct spectral factors of the physical matrix would not give this bound. With $Y_i'=D_e^{-1}Y_iD_e^{-1}$ form a thin common left factor $H_i^{\rm dual}$ of the two blocks $Y_i'C'^*$ and $Y_i'\mathcal U'$, where $\mathcal U'$ consists of the old discounted raw and dual minus rows in the new frame. Section~\ref{part-C-D-8} and Section~\ref{part-C-S-5} give 
\dsp*{C-J-32}{\operatorname{rank}H_i^{\rm dual}\le\operatorname{rank}Y_i,\qquad
                 \|H_i^{\rm dual}\|\le C_* A_i^{\rm cost}.}
 The new dual source is $R'^*H_i^{\rm dual}$. Use the denominator $D_i$ of Section~\ref{part-C-S-5} including the square root of one plus the nearby simultaneous count. Thus its maximum logarithm summed over occupied blocks on an enlarged list costs $O_*(cM)$ by \eqref{formula:C-J-17}. The whole inserted row is as small a fixed fraction of its cap as required. Only the older rows were needed in the two products. Use the same convention on the entrance bonds with no earlier rows.

\subsubsection*{Changes of the right coordinates}
Test the old active compression $T_{AA}=P_A^*G P_A$ in its old basis $S_t$ and write $D_t=S_t^*(\delta T_{AA})S_t$. Apply the end-pair bounds in both signs, from $s_{14}$ to $s_{13}$ by cell Schur summation. \eqref{formula:C-S-510} gives $\|D_t\|\le\epsilon'\Delta$ also in the signed conjugations. Here signed norms mean the maximum of the plain operator norm and the norms under similarity by either sign of the diagonal exponential about any anchor. The active component update is 
\dsp*{C-J-33}{\mathcal R_t=\big(I+\Im D_t-(1-e^{-2\mu\Delta})
                   (I-\widehat Z_t^*\widehat Z_t)\big)^{-1/2},
            \qquad S_{t+\Delta}=S_t\mathcal R_t ,}
 with the \textbf{old} normalized Gram. Indeed $I-\widehat Z_t^*\widehat Z_t=\eta(t)^2 S_t^* S_t$. Thus on full components $\mathcal R_t\mathcal R_t^*\succeq(1+\epsilon'\Delta)^{-1}I$. For the upper estimate the old Gram uses the cell second estimate of \eqref{formula:C-S-494} at the new, larger length. Section~\ref{part-C-S-6} bounds the signed deviation from identity by $C_{\rm geom}(\mu+\epsilon')\Delta$. Its contribution to a square and a row with weights through $s_{11}$ fits their reserved margins, independent of large $k$. For angular weights $L_-,L_+$ use $L_-^{-1}\mathcal R_t L_+$ in that order. Neither this upper bound nor the unweighted upper bound grows on coordinate restrictions. For the lower bound always keep the full components. For discounted families the retained basis is fixed, and discount by $e^{-\beta\Delta}$ absorbs the small additive Gram changes even with the simultaneous insertion in a new orthogonal input summand. This proves the induction at each ordinary boundary with no return due.

\subsection{Two ages at a return}\label{joint:ages}
We give details of the uniformity in the number of epochs. Use $A,B$ here for the returning and waiting families, respectively. Write $K_A=\Sigma_A+T_{AA}$, $B_A=\Im T_{AA}$. All $K$'s with Hermitian signatures are invertible by the imaginary equation and invertibility of the signature. Define the size allowance of Section~\ref{part-C-S-1} by 
\dsp*{C-J-34}{\mathcal E=\exp\big(C(\gamma M+\beta H)+C_*cM+O_*(1+\log M)\big),
                      \qquad \log\mathcal E\ll L_e .}
 Only a fixed number of products within the estimates of Sections~\ref{part-C-S-7}--\ref{part-C-S-9} is allowed in this notation. In particular we need independent initialization bounds at each epoch. The first collection can use $A$ empty.

\begin{itemize}
\item
During the active interval \eqref{formula:C-S-507} propagates the joint regularized wave norm in both directions on retained coordinates with block log cost $\le\beta\Delta+C_*a_l+o(M^{-3})$. Here $a_l=0$ on unmarked enlarged lists and otherwise $1+$ the sum of local squared costs. By \eqref{formula:C-J-17} its sum is $O_*(cM)$. Thus the unweighted auxiliary second test follows from \eqref{formula:C-S-517} on each prefix, with denominator at least $4E_r$ as in Section~\ref{part-C-S-7}. The auxiliary tests can be implemented on $M^4$-connected pieces at activation since the omitted Gram blocks and the resulting root errors are $o(e^{-M^3})$. These pieces have diameter $O(M^5)$ then. Use the exact $S_b=(I+B_A(0))^{-1/2}$ in the algebra. Mixed increments summed with the left basis $S_b$ give \eqref{formula:C-S-518} and \eqref{formula:C-S-521}. The factor $M^8$ and the auxiliary discounts are restored once in each additive summand. For $K_A v=w$, $\|B_A^{1/2}v\|\le\sqrt{\|v\|\|w\|}$. Hence given the initial inverse bound, \eqref{formula:C-S-518} and the small floor $\eta_*$ imply $\|K_A^{-1}\|\le\mathcal E$ through the interval.

\item
For $\widehat K=S_t^* K_A S_t$, \eqref{formula:C-S-519} by the imaginary identity gives $\|\widehat K^{-1}\|\le1+\eta(t)^2\|K_A^{-1}\|=1+o(1)$ on the last $50\log M+O_*(1)$ units. At the first such boundary temporarily remove the entries between $M^4$-connected pieces. Their smallness comes from the \textbf{matrix} and the crude signed bounds. Invert the cut matrix by perturbing the full inverse. The bounded oscillation on a piece at slope $M^{-10}$ and restoration of the omitted entries give signed inverse norms at most two. The new-scale interpolation at successive boundaries allows the slope to increase by $e^{\Delta/4}$ up to $s_9$. The preceding norm at the increased slope costs at most $(1+o(1))2^{e^{-\Delta/4}}$ by three lines. The two inverse right factors and the resolvent correction by $D_t$ fit the remaining margin by Section~\ref{part-C-S-8}. This gives a signed bound of three for the full family after restoring all separated components. The row estimate at $s_{10}$ is $C_w K_0/\sqrt k$. Both estimates use the completed right update before any physical return.

\item
Now apply Section~\ref{p:C-R} to the \textbf{whole signed sum}. At fixed shift the kernel change is $-Z_l^+\widehat K^{-1}(Z_a^-)^*$ using the normalized rows. \eqref{formula:C-R-538}--\eqref{formula:C-R-540} keep the input subspaces fixed until after taking the trace pairing, giving a first power of $r_j/n$ in the summed errors. For the final shift $e=(\nu'-\nu)/y$ this yields 
\dsp*{C-J-35}{|e_a|\le C_* E(a),\qquad E(a)=\sum_j(r_j/n)e^{-b\rho_{aj}},
                       \qquad \sup_a\sum_{\rm slots}E(a)\le C_*c}
 by \eqref{formula:C-J-17}. The directional second and optical losses are respectively $C_0/\sqrt k+C_*c$ and $C_0/k+C_*c$ at the reset weights. Chapter~\ref{p:C-P} uses \eqref{formula:C-R-551}, Chapter~\ref{p:C-A} and Section~\ref{moment:returns} use Section~\ref{part-C-R-4}. For the physical inverse algebra one can first apply $-R^*[e]R$ to the old inverse matrix, then add $P_A\Sigma_A P_A^*$. This gives the very same new physical resolvent. The normalized shifted inverse is bounded by four at $s_8$ by Section~\ref{part-C-R-3} and Section~\ref{part-C-S-8}. The shift alone obeys \eqref{formula:C-S-507} with one extra bounded log cost. The old active row is dropped before the return. The previous waiting tests also expire on that incoming state. Only the new basis will be tested on the returned state, beginning with the activation bounds below.

\item
To initialize the next inverse, solve $(\Sigma+P^*G_{\rm f}P)u=(0,w)$ on the joint list of complete neighboring old components and one incoming component, with $G_{\rm f}$ shifted as just described. The new inverse applied to $w$ is $u_B$ by the Schur complement. At the terminal comparison the wave length is $\le\sqrt{\|u_B\|\|w\|}$, independent of $u_A$. Propagate backwards as in Section~\ref{part-C-S-7}, keeping both the wave length on the sources already born and the maximum of the raw and dual discounted evaluations on the residual $G_{\rm f}Pu-G_l P_{\le l}u_{\le l}$. At each birth \eqref{formula:C-S-524} uses $u_j=\Sigma_j(w_j-P_j^*G_{\rm f}Pu)$. The terms multiplying the residual are exactly the two products used to choose $H_j^{\rm dual}$. Their logarithmic charges sum to $O_*(cM)$. The raw factor of order $\operatorname{poly}(M)e^{5\gamma M}$ multiplies the \textbf{additive} data $\|w_j\|$ only, and one restores the raw discount at a source's own evaluation. \eqref{formula:C-S-525} gives 
\dsp*{C-J-36}{\|u_B\|\le\mathcal E\big(\sqrt{\|u_B\|\|w\|}+\|w\|+\eta_*\|u\|\big).}
 The crude absorbed resolvent bound gives $\|u\|\le e^{C_*H}\|u_B\|$. After absorption and reinstatement of omitted old components this proves the initial inverse bound with constants independent of the incoming inverse estimate. The use of $\eta_*$ costs no repeated inverse floor.

\item
It remains to initialize the new rows, since an inverse bound alone does not suffice for the new clock. For $S_t^*T_{AB}$ and $T_{BA}S_t$ use \eqref{formula:C-S-521} for an unweighted bound $\mathcal E e^{L_e}$ and \eqref{formula:C-S-529} for the signed version at $s_8$. The update of the old term uses the interpolation exponent $e^{-\Delta/2}<1$ on its previous signed norm and adds at most $\mathcal E$ in the old active coordinates. Division by the unweighted allowance gives an invariant bounded interval. Woodbury in the shifted frame now gives the new raw rows and cell second bounds of size $\mathcal E e^{L_e}$ at $s_6$. Since $L_0$ exceeds $L_e+\log\mathcal E$ with slack, the new basis $e^{-L_0}(I+e^{-2L_0}B_B^{\rm new})^{-1/2}$ initializes the spatial guards with exponentially small inputs. For the auxiliary use instead $v=(I+B_B^{\rm new})^{-1/2}x$, $\|x\|\le1$. Its true new wave has norm at most one and $\|u_A\|=\|K_A^{-1} T_{AB}v\|\le\mathcal E$ by \eqref{formula:C-S-521} and Section~\ref{part-C-S-7}. The factor $\eta(H)\|u_A\|$ is negligible. Thus Section~\ref{part-C-S-9} bounds the new auxiliary row by $C_*(1+e^{8\gamma M+\beta H})$ before division, allowing its fresh denominator $D_b$ of size \eqref{formula:C-S-485}. This avoids importing the previous auxiliary constant into the next activation.

\end{itemize}

\subsubsection*{The shifted inverse on the older family}
Here is the detail behind the use of \eqref{formula:C-S-521} in the last step. Fix one incoming component $B$ and take all complete active components with a center within $M^{12}$ current lengths of $B$. By the $M^{14}$ diameter bound their union with $B$ fits one enlarged history box at the nominal return scale of $B$. Restrict the earlier tests by zero extension. Omitted pairs cost $o(e^{-M^3})$ by Section~\ref{part-C-S-3}, even with the $O(M^5)$ auxiliary support enlargement and fixed volume powers. Thus the list estimate extends to the full active family $A$ on the left without summing a uniform bound over lists. The full old inverse is available by separation of the old components.

Let $G_e$ denote the shifted pre-return resolvent, $K_e=\Sigma_A+P_A^*G_eP_A$, $B_e=\Im K_e$ and $B_0$ the active Gram at activation. Section~\ref{part-C-R-3} gives 
\dsp*{C-J-37}{\|S_b^*(T^e_{AB}-T_{AB})\|
 \le C_*c\,\|Z_A^-S_b\|_2\|Z_B^+\|_2
 \le C_*c E_r D_{\rm raw}e^{\beta H}.}
 Use the reverse orientation for $T^e_{BA}S_b$. On active inputs the same estimate has right factor $\|Z_A^+v\|_2$. This extends \eqref{formula:C-S-518} by one summand, and the scalar comparison extends \eqref{formula:C-S-517} to $B_e$ with a bounded factor in $E_r$. Repeat the absorption after \eqref{formula:C-S-519} for $K_e$. Since $S_b=(I+B_0)^{-1/2}$ and $K_e^{-1}B_e K_e^{-*}=-\Im K_e^{-1}$, 
\dsp*{C-J-38}{\|K_e^{-1}S_b^{-*}\|^2\le
 (1+E_r^2\eta_*^2)\|K_e^{-1}\|^2+E_r^2\|K_e^{-1}\|.}
 Multiplying by the shifted estimate on $S_b^*T^e_{AB}$ now gives $\|K_e^{-1}T^e_{AB}\|\le\mathcal E$, with the same argument for the adjoint data. Using a bound with the additional $e^{L_e}$ here would lose the floor gain in Section~\ref{part-C-S-9}.

\subsection{Exponent bounds for the two ages}\label{joint:exponents}
For example take $L_0=100L_e$, then $\beta H,\gamma M\le10^{-6}L_e$ by the order in Section~\ref{part-C-J-3}. Write 
\dsp*{C-J-39}{x=\gamma M+\beta H+C_*cM+C_*(1+\log M).}
 Choose the last two constants large enough for the fixed mark, polynomial and constant losses. Taking $c$ small gives $x<L_e/10^4$ eventually. The following bounds use generous numerical factors to distinguish losses incurred at each activation from those allowed only inside one interval.

\begin{enumerate}[nosep]
\item
Use $E_r\le e^x$, raw denominator with discount $\le e^{8x}$ and raw birth factor $\le e^{6x}$. Take the auxiliary denominator of Section~\ref{part-C-S-9}, including the running discount, at most $e^{12x}$. Its initialization is checked in item 4.

\item
In \eqref{formula:C-S-524} the product of the nonbirth losses has logarithm at most $3\beta H+C_*cM+O_*(1)$. The birth losses, including the fixed conversion between $b+\omega d^0$ and its two components, have total log $O_*(cM)$ by \eqref{formula:C-J-17} and \eqref{formula:C-S-509}. Allow $e^{5x}$ for the whole product. Sum the additive data with one $e^{6x}$, then restore the $e^{8x}$ at each coordinate's recovery. The polynomial number of summands fits inside $e^{30x}$ for the coefficient of \eqref{formula:C-S-525}. The floor costs $e^{30x-d_*M+C_*H}=o(1)$. Absorb it, complete the square, and restore the negligible omitted components to obtain the \textbf{same} initial inverse bound $e^{65x}$ at every activation, starting with the empty old list.

\item
In \eqref{formula:C-S-518} each term restores the discounted auxiliary and $M^8$ once and costs one $E_r$ for the right wave. In \eqref{formula:C-S-521} the corresponding right bound is twice the discounted raw denominator, and at each birth use $2E_r e^{6x}$. Thus $e^{20x},e^{30x}$ suffice for \eqref{formula:C-S-518}, \eqref{formula:C-S-521} respectively. The initial inverse times $S_b^{-*}$ has norm at most $e^{66x}$ by \eqref{formula:C-S-519}. In the active inverse inequality the product of this with the factor in \eqref{formula:C-S-518} is at most $e^{86x}$. After absorbing the floor and completing the square one has $\|K_t^{-1}\|\le e^{180x}$. From \eqref{formula:C-S-517} applied to $K_t^{-*}$ and $-\Im K_t^{-1}=K_t^{-1} B_t K_t^{-*}$ one gets $\|K_t^{-1} S_b^{-*}\|\le e^{190x}$. Consequently $\eta(t)^2\|K_t^{-1}\|\le e^{-2L_e+180x+O_*(\log M)}=o(1)$ on the final inverse interval.

\item
From \eqref{formula:C-S-521}, \eqref{formula:C-S-529} and the final bounded inverse in normalized coordinates one may use $e^{L_e+40x}$ for the signed mixed bound. Cell convolution at the reserved fixed gaps gives $e^{L_e+50x}$ for new raw rows and second norms and $e^{2L_e+110x}$ for the new signed Gram. These fit the initial spatial normalization. In the auxiliary calculation $\|u_A\|\le e^{230x}$ by \eqref{formula:C-S-521} and item 3, so $e^{-L_e}\|u_A\|=o(1)$. The new auxiliary denominator need only dominate $4E_r$ and a fixed constant times $1+e^{8\gamma M+\beta H}$ by Section~\ref{part-C-S-9}. This validates the choice in item 1. The bounds $e^{180x},e^{190x},e^{230x}$ are never used in item 2 to set the next initial inverse constant.

\end{enumerate}
This completes a return and the next activation. At the first epoch boundary the same argument with the zero old space gives the initialization from the entrance and later births. The comparisons use full restrictions by zero extension for previously recorded inequalities, and no stochastic test is evaluated retroactively in a newly selected basis.

\subsection{First exit and terminal rank}\label{joint:terminal}
Induct in slot order. On each ordinary interval the enlarged bounds improve up to the first continuous contact. At a jump the bounds on the proposal use incoming data, including the earlier completed operations at the same time. When both optical tests are due at a jump, use the regular comparison from the incoming state first to bound the new upper spectrum. Now use inertia and the trace inequality to improve $X_a$ on the endpoint. Its improved value is used for the next ordinary drift. The provisional dimension and cost checks use the prospective list, the virtual rank check precedes the fresh pulse, and the regular high test includes every admitted operation even at a competing post-test. Thus a simultaneous loss does not require a new admissible state to justify its own estimate. The total failure bound is $O(N^{-D}+e^{-DcM^2})=o(M^{-1})$ for sufficiently large fixed $D$, after allowing for the stated finite and polynomial unions. All constants are uniform on $I'$.

At the last boundary the arrays differ only by the remaining signed sources. Their ages are at most $2H+O_*(1)$. At their oldest scale the torus has $O_*(Vh e^{2H})$ unit cells. By \eqref{formula:C-J-17}, or by summing the block bounds over the last two intervals, the total remaining rank is 
\dsp*{C-J-40}{\le \operatorname{poly}(M)Vh e^{2H}\le N h^{.70}}
 since $M=o(\log V)$. This bound permits arbitrary overlap of their physical ranges.

\noindent\textbf{Terminal estimates.}
Complete each branch with the remaining covariance as in
Section~\ref{law:complete}. For the horizon $.90$, Lemma~\ref{shr:extract}
gives frame and field bounds $O_*(h^{-.003})$ and a fourth moment
allowance $V^{o(1)}$. For the stronger conclusion,
Section~\ref{complex:direct} retains the sharper rank bound
$\operatorname{poly}(M)Vh e^{2H}$ before choosing the horizon
and estimating the sum of errors.

\chapter{Gaussian coupling and change of measure}\label{p:C-L}

\section{Initial coupling and the two matrix processes}\label{p:C-E}
\hypertarget{chap-C-E}{}
For angular tests use the measure and rescaled columns $c_a=d_a/k$ and $U^{\rm reg}=\sqrt k U$ of Section~\ref{part-C-J-2}. In the initial coupling we write $U$ for $U^{\rm reg}$. In Section~\ref{part-C-E-4} use the fixed cutoff $\tau_0$ of Section~\ref{part-C-J-4}. Section~\ref{part-C-L-5} supplies the bounds on exposures throughout the full range of \eqref{formula:C-J-4}.

\subsection{The local probability bounds}\label{part-C-E-1}
Use Sections~\ref{ini:main}--\ref{ini:estimates}, in particular Proposition~\ref{ini:tests}.
The local tests use independently sampled physical bonds with the
reduced variances in Definition~\ref{both:frame}. Denote their upper
failure bounds by $p_v$ and use the standard Gaussian coordinate map
$D_e$ of a physical bond $e$. Its Hilbert--Schmidt Lipschitz
constant including reflection is at most $C/\sqrt M$.
The lists of probes have bounded support and bounded incidence at
each fixed $k$ and accuracy. The construction that follows is needed
because a union over sites at this stage would exceed the available
probability bound.
\subsection{Simultaneous local conditioning and the rank discrepancy}\label{part-C-E-4}
List all independent physical blocks in deterministic order. Work with the full list of local forbidden events $A_v$ in Section~\ref{part-C-E-1}, including the physical block norm events. Let $d_v\le d_0$ be the number of variables in its support and take a deterministic $p_v<1$ bounding its original probability, using $p_v=e^{-c_k M^2}$ on scalar tests and $p_v=e^{-c_k M}$ on the other tests after decreasing the constants. Omit empty supports. Use the original product law to define 
\dsp*{C-E-63}{q_{v,j}=\Pr(A_v\mid \text{first }j
                           \text{ variables of its support}),
          \qquad q_{v,d_v}=\mathbf1_{A_v}.}
 The probabilities for the unexposed coordinates here are \textbf{always the product probabilities}, including at a history produced by the conditioned construction. They can be defined at every history by explicit finite Gaussian integration.

Suppose all previously chosen comparison variables satisfy $q_{v,j}\le p_v^{1-j/d_v}$ at their current partial supports $j<d_v$, and all finished events have been avoided. For the next block draw a proposed Gaussian variable. On every affected support impose 
\dsp*{C-E-64}{q_{v,j+1}\le p_v^{1-(j+1)/d_v}\quad(j+1<d_v),\qquad
 q_{v,d_v}=0\quad(j+1=d_v).}
 By averaging over the proposed variable, the failure probability of one new inequality is at most $p_v^{1/d_v}$ by Markov, and the same bound holds at the last step by the preceding partial bound. For $j=0$ the previous condition is just the assumption on $p_v$. The total rejection probability satisfies 
\dsp{C-E-65}{p_e\le \sum_{v:\ e\in{\rm supp}(A_v)}p_v^{1/d_v}
                  \le C_k e^{-c'_k M}.}
 This is uniform over every admitted history. Choose the comparison variable from its Gaussian law conditional on all these requirements. Induction enforces the probes and the physical cap simultaneously everywhere. This is a sequential conditional law. It need not be the product law conditioned on the intersection of the original events.

The coupling uses F\"ollmer's drift \cite{Follmer1986} for a conditioned
Wiener measure, in the form stated by Lehec \cite[Theorem~2]{Lehec2013}.
For the coupling implement the one-block step by the following entropy construction. Here are details for the possibly nonsmooth cutoffs. Given the past, let $W$ be standard Brownian motion on $[0,1]$ in the real Gaussian coordinates of the next block. Impose the acceptance event on $W_1$. Its likelihood process is $L_t=\Pr({\rm accept}\mid W_t)/(1-p_e)$. For $t<1$ the numerator is a strictly positive heat convolution, so $dL_t=L_t u_t\cdot dW_t$ with $u_t=\nabla\log L_t$ in the spatial variable. This prescription is measurable in the history. Under the accepted law $B_t=W_t-\int_0^t u_r\,dr$ is Brownian by change of measure, initially away from $t=1$. With $d_e=-\log(1-p_e)$, $X_e=\int_0^1 |u_t|^2\,dt$, it satisfies 
\dsp{C-E-66}{\int_0^1 u_t\cdot dB_t+\tfrac12 X_e=d_e,\quad
       \mathbb E[X_e\mid{\rm past}]=2 d_e,\quad
       \boxed{\mathbb E[e^{X_e/8}\mid{\rm past}]\le e^{d_e/2}.}}
 In fact $\log L_t\le d_e$ and its drift under the accepted law is $|u_t|^2/2$. Stopping first at bounded action and $t<1$ gives expected action $\le 2d_e$. Thus the martingale extends in $L^2$, the drift has finite integral and $B$ extends to time one as Brownian. The terminal likelihood is the constant $e^{d_e}$ almost surely under this law. This proves the first two claims. The stochastic exponential with integrand $-u/2$ has expectation at most one by localization, and its terminal exponent is $X_e/8-d_e/2$. This proves the last claim. In particular even the small probabilities of nontrivial action satisfy 
\dsp*{C-E-67}{\Pr(X_e>t\mid{\rm past})\le
            \frac{e^{d_e/2}-1}{e^{t/8}-1}\qquad(t>0).}

Use $D_e W_1$ for the provisional comparison block $H'_e$ and $D_e B_1$ for the actual block $H^{\rm in}_e$. The actual variables are independent original Gaussians since the conditional law of the innovation is constant given the entire past. In particular all entries of the actual block have their prescribed joint law, even if that block was touched by many overlapping tests. In physical units 
\dsp{C-E-68}{\Delta_e=H^{\rm in}_e-H'_e,\qquad
              \|\Delta_e\|_{\rm HS}^2\le C X_e/M .}
 Here $\Delta_e$ is recorded as one rectangular off-diagonal block, or one Hermitian diagonal block.

At this height a spectral cutoff in the physical block itself suffices. Split $\Delta_e=\Delta_e^{\rm sm}+\Delta_e^{\rm big}$ by singular values at $\tau_0$, keeping the smaller singular components in the first term. Use absolute eigenvalues on the diagonal and the same adjoint splitting on reversal. Form 
\dsp{C-E-69}{H_{\rm r}=H'+\sum_e \Delta_e^{\rm sm},\qquad
           H^{\rm in}=H_{\rm r}+\sum_e \Delta_e^{\rm big}}
 where the sums now include the Hermitian embeddings. Every small correction preserves support, so $\|H_{\rm r}-H'\|\le C \tau_0$ globally by the bounded physical block degree, also under every fixed spatial conjugation used at entrance. The reference $H_{\rm r}$ therefore satisfies the fixed margins of the tests with arbitrarily small extra tolerance by choosing $\tau_0>0$ sufficiently small, then taking $M$ large. The estimates in Section~\ref{part-C-E-5} below for the initial data use the corrected reference directly and thus require no interpolation through an operator-irregular initial sample. For any collection $\mathcal I$ of bonds, 
\dsp{C-E-70}{\sum_{e\in\mathcal I}\operatorname{rank}
                           (\Delta_e^{\rm big}\ \text{embedded})
                 \le C M^{-1}\tau_0^{-2}\sum_{e\in\mathcal I}X_e .}
 The fixed factor two from embedding a rectangular block is included. A diagonal-GUE control estimate for an off-diagonal physical perturbation is unnecessary here.

The list bound for the fixed cutoff is \eqref{formula:C-J-17}, proved using Section~\ref{part-C-L-2} and Section~\ref{part-C-L-5}. Assign a physical bond to the initial cell of its first endpoint in deterministic site order. Its reflected support lies in the same fixed enlargement. Record the columns in Section~\ref{part-C-J-4}, with their actual physical supports.

\subsection{Transfer to the initial state}\label{part-C-E-5}
The small operator-norm part installed in \eqref{formula:C-E-69} has finite range and
norm at most the fixed degree times $\tau_0$. Apply the root,
form and initial power estimates in Sections~\ref{ini:main}--\ref{ini:estimates} with
the corresponding tolerance. In particular the operator fourth
bound implies the normalized trace fourth bound by the factor
$n_a/n\le2$ on an input at $a$. Each remaining signed block has
its measurable spectral factorization with the square roots of
the absolute nonzero eigenvalues on the columns. This gives the
waiting sources of Section~\ref{part-C-J-4}.

\hypertarget{chap-C-L}{}
\subsection{The comparison at one energy}\label{part-C-L-1}
Fix one deterministic bulk energy. All the probability estimates below concern the same experiment.
Use Definition~\ref{def:ensemble} and the packet notation of Section~\ref{part-C-J-4}. Here $n=M/k$, $n_a=n+O(1)$, $\tau=\operatorname{Tr}/n$, $h=h_0e^{-s}$, $\ell=\sqrt{k/h}$, 
\dsp*{C-L-91}{G=(H_{\rm r}-E-[hJ^*J\nu])^{-1},\quad
 \nu_a=M^{-1}\operatorname{Tr}J_aG_{aa}J_a^*,\quad
 y_a=\Im\nu_a,\quad R_a=\sqrt{hy_a}J_a,\quad d_a=khy_a^2.}
 Write $C=RGR^*$ in counting coordinates, or for the unitarily equivalent operator with density kernel $U_{ba}=C_{ba}/\sqrt{d_bd_a}$ and measure $d$. In a kernel expression $\int_b$ denotes $\sum_b d_b$. The columns of the two orientations are $Y_a e=(U_{ba}e)_b$ and $\widetilde Y_a e=(U_{ab}^*e)_b$. Initially and after each retuning, 
\dsp*{C-L-92}{\Im C=C^*C=CC^*,\qquad
 A_a=\Im U_{aa}=Y_a^*Y_a=\widetilde Y_a^*\widetilde Y_a,\qquad \tau A_a=1 .}

The following are stopped conclusions for any fixed large $D$, for sufficiently small fixed $c>0$, $M=o(\log V)$, $\log V\le cM^2$.

\begin{enumerate}
\item
There is a single experiment producing the prescribed actual law, including on all exit branches in the sense that the unconditional completed matrix is native. The history available before every pulse leaves its Gaussian coordinates fresh. The initial coupling keeps its distribution.

\item
Up to the first competing stop the near hard tests hold almost surely, the cumulative microscopic flags in a block have mass $\le e^{-\delta M}$ per current unit cell, and the near angular primitives are small until the first local flag. The action, mark and area estimates below hold simultaneously with failure at most $e^{-DcM^2}$. They include the operation at a proposed budget excess.

\item
The ordinary interior and distant estimates below have the same probability margin. Every admitted sparse clearing and pulse has the claimed scalar solution and the two physical column errors, each at most $e^{-\delta M/100}$ in the specified weights. Conditional on its past, each pulse has failure at most $e^{-2M^3}$ for sufficiently large $M$. There are $O_*(M^3)$ possible pulse slots.

\item
Selection is on the cleared state, with a prospective rank stop. The bound on the cumulative rank is a separate conclusion. Here it is enough to stop before an unaffordable selection and expose no new noise on its account.

\end{enumerate}
All coefficients used below are evaluated on the open ordinary stops of Section~\ref{part-C-J-5}, or at specified enlarged stops within an operation. These include the local volume and temporal bounds, both second column bounds, the weak fourth guard, the analytic gap, the angular tail and optical bounds, and the enlarged source bounds. Section~\ref{part-C-L-12} records the exact local estimates used from the other parts of the proof. No statement below takes persistence of a stop as an event on which to condition the experiment.

\subsection{The finite calendar and the two matrices}\label{part-C-L-2}
Use the reduced entrance law of Definition~\ref{ini:data}, with
$0<h_0<\sigma_0/2$ and variance deduction $h_0/M$ within each group.
Each patch test uses $d_v\le d_{\rm supp}$ independent physical
blocks, has failure probability $p_v\le e^{-b_E M}$, and each block
meets boundedly many tests. Hence the sequential coupling in
\eqref{formula:C-E-65} gives rejection probability
$p_e\le C_*e^{-b_E M/d_{\rm supp}}$ on every admitted history.
With $d_e^*=-\log(1-p_e)$ and $X_e=\int_0^1|u_e|^2\,dt$,
\eqref{formula:C-E-66} gives
\dsp{C-L-93}{E[X_e\mid\text{past}]=2d_e^*,\qquad
 E[e^{X_e/8}\mid\text{past}]\le e^{d_e^*/2}.}
The innovations give independent
actual endpoints with the reduced product law. By
\eqref{formula:C-E-68}--\eqref{formula:C-E-70}
the squared Hilbert--Schmidt cost per bond is at most $C_*X_e/M$,
and the rank after Hermitian embedding is at most
$C_*X_e/(M\tau_0^2)$. Bounded overlap makes the part absorbed into the reference
$O_*(\tau_0)$ in operator norm, within the margins of
Theorem~\ref{ini:entrance} for sufficiently small $\tau_0$.

Write $\mathcal F_0$ for the resulting whole entrance history. On its product extension under $P^0$ take independent standard real Brownian coordinates in the Hermitian Hilbert--Schmidt spaces. Use a deterministic chronological subdivision into ordinary blocks of length $\Delta$, each subdivided into $\lceil M\Delta\rceil$ equal ordinary intervals of length $t_*$, each followed by a unit Brownian slot. The ordinary horizon is the deterministic rounded horizon in Section~\ref{part-C-J-2}. Ordinary time pauses during the slots. A final unit interval is reserved for completion. Equivalently use independent increments of one large vector Brownian motion on this stretched calendar, with unused coordinates ignored. Use the augmented filtration of what has been exposed, including $\mathcal F_0$. All additional choices at interventions can be Borel functions of these data. In particular an unused slot need never be inspected in advance.

At a block start fix the source coordinates, their physical maps, their discounts as functions of ordinary time, the test boxes, the nets and the other test data of Section~\ref{part-C-L-3}. At a microstep start evaluate the regularized live contraction $D_a$ of \eqref{formula:C-J-6} and freeze it. In the ordinary interior use 
\dsp*{C-L-94}{\dot J_a=-F_aJ_a/2,\qquad
 F_a=\kappa(A_a-\tau(A_a^2)I)
      +\lambda_0(D_a-\tau(A_aD_a)I),\qquad \|F_a\|\le\theta<1/2 .}
 Only $D_a$ is delayed. In particular $\tau(A_aF_a)=0$ identically. Define the linear factor 
\dsp{C-L-95}{\mathscr L_a Z=\sqrt{h/M}\,J_a^*
          \big[(I+\mathcal L_{F_a}+\mathcal R_{F_a})^{1/2} Z\big]\,J_a ,}
 where the square root acts on $Z$, and the two operators are left and right multiplication. The sum is a real self-adjoint operator on Hermitian matrices and its lower spectral bound is $1-2\theta$. Evolve the reference by $\mathscr L_a\,dW_a^0$ with \textbf{unmodified} Brownian coordinates. Evolve the actual matrix by $\mathscr L_a(dW_a^0-u_a\,ds)$, with $u_a$ computed in Section~\ref{part-C-L-4}. The actual matrix has no influence on the ordinary coefficients except through data fixed earlier or a competing stop.

This order defines a strong local construction on $P^0$. Indeed $I-\mathcal Q$, $\mathcal Q_{ab}=\tau(U_{ab}U_{ba})$ in density units, is the scalar Jacobian in the variables $\delta\nu/y$. Its inverse exists on the gap stop. The implicit function theorem on the current branch and \eqref{formula:C-L-95} give locally smooth coefficients. At fixed finite size the elapsed time, the bounds on $F$, the invertible contractions and the temporal ratio stops bound $J^{\pm1},y^{\pm1}$ by finite constants. The lower bound on $R^*R$ bounds $G$ and hence the real part of $\nu$. On bounded sets of $H_{\rm r}$ the coefficients and their continued implicit derivatives are bounded on the stopped region. Localization in $H_{\rm r}$ can be removed by the finite bracket of its increments. This gives continuation up to the indicated competing stops. The integrals defining $u$ use the already defined canonical coefficients. There is no equation for a conditional expectation of a path involving its own conditional drift.

At a check first apply the elapsed decrease of physical distances. Clear the reference difference on the entire set flagged so far in this block, with a scalar restoration. Choose all witnesses on that new state, using the prospective weights. Test the prospective cumulative ranks before exposing the slot. If allowed, spend the covariance of the common contraction in one slot as in Section~\ref{part-C-L-9}, and retune. At a block end correct only the outstanding difference, then record its remaining signed part in the post-repair frame. Do the active right update, the specified whole-cohort return if due, and the new activation on the returned state. A last-block birth enters the waiting list before this return. A new source first enters ordinary certificates in the next block. All these endpoints are decisions on the current history. Previously installed signed discrepancies remain in physical coordinates until their return. Throughout, the actual minus reference matrix is the sum of those discrepancies and the outstanding ordinary difference. A failed or uncompleted operation invokes Section~\ref{part-C-L-11} immediately.

\section{The likelihood and its action bounds}\label{law:likelihood}
\subsection{Tests on each tile}\label{part-C-L-3}
Use ordinary block-start tiles of side comparable to $B=e^{h_2M}$ in current scaled units, subdivided into unit cells with bounded overlap of fixed enlargements. Each tile owns disjoint Brownian coordinates for this entire block. A tile is near an anchor or a prescribed test box if it meets its $B$-neighborhood. The number of such tiles is bounded by a fixed constant $J_0$. In fact for $H=h_1M+O(1)$ and $3h_1<h_2$ the largest tested box over three epochs has diameter at most $\operatorname{poly}(M)e^{3H/2}=o(B)$. The ordinary angular cutoffs and the $O(M^6)$ pointwise source lists fit the same convention. At the latest tested time $B\ell=o(L)$ by Section~\ref{part-C-J-2}.

For every test take the stochastic differential of the canonical scalar observable, with the predictable derivative evaluated at its current state. Write $m_{ij}=\int g_{ij}\,dW_i^0$ for the restriction to a near tile $i$ of the signed real coefficient of test $j$. Include both signs of every real part and every required imaginary part. Ignore its finite variation and jumps in defining $m_{ij}$. Freeze $m_{ij}$ on pulse slots. Concatenate through a whole block without restarting at a check. Include the following two types.

\begin{itemize}
\item
For each microscopic label use the logarithmic spherical integrals of the optical, two unweighted tail, weighted tail and cutoff second tests in both required orientations, as well as the corresponding pointwise packet tests for each fixed horizontal family. The unweighted auxiliary family has only its unweighted test. For a real test $f(e)$ on a sphere of complex dimension $r$, the potential is $(\Lambda r)^{-1}\log\int e^{\Lambda r f}\,d\sigma$. Its noise coefficient is the Gibbs average of the coefficients of $f$. Its extra drift is $\Lambda r/2$ times the Gibbs variance of these coefficients. Thus a uniform scalar bracket rate $C_*/n$ bounds the potential bracket by Jensen. Use $r=n_a$ with a harmless change of $\Lambda$ for the regular sphere, and $r=\lfloor\zeta n\rfloor$ padded by zeros for the packet spheres. The latter extra drift is $O_*(\Lambda\zeta)$. There are boundedly many such tests at each label. Weight each signed test by $d_a(0)$ at block start.

\item
For the source tests use weight one. Use all already born active and waiting columns jointly for the regularized physical Gram in starting coordinates $(\Im(P^*G_-P)+e^{-2d_*M}I)^{-1/2}$, and the mixed rows with these right inputs and the discounted raw, dual or auxiliary left inputs as required. Use the $M^{-8}$ factor on the discounted auxiliary left row in the mixed test, only in the comparisons for \eqref{formula:C-S-518} and \eqref{formula:C-S-521}. Include both orientations for the overlap. Test the unweighted Grams in the fixed active and discounted coordinates separately, and the spatial second tests with distance to each future eligible square $Q$ of centers, on the input coordinates in $Q$. Include the spatial mixed pairs of occupied source cells in the block-end grid with the deterministic factor $e^{s_{14}\rho_{ij}^{\rm end}}$ of the spatial argument of Section~\ref{p:C-S} for active-active, active-waiting and waiting-active pairs that already exist. Use the starting discounts fixed for the compression comparisons, including these pairs. Use the evolving discounts for the row and square tests. Use fixed-radius sphere nets on the chosen starting domains, two nets for a bilinear test. The entries are scalar tests on these nets. All normalizations and pair factors enter the integrand before its bracket is estimated.

\end{itemize}
Here and below $d_*$ denotes the floor exponent of Section~\ref{part-C-S-2}. On a net of radius $\varepsilon<1/4$, the norm of a Hermitian form or a rectangular bilinear form is bounded by its largest absolute net evaluation divided by $1-2\varepsilon$, by Lemma~\ref{ini:sphere}. For a linear map, approximating only the input gives the denominator $1-\varepsilon$. Apply this pathwise, including to partial increments. For the positive spatial second test use mesh $\varepsilon\le\Delta/100$, to retain an endpoint margin of order $\Delta$. For example, if the squared norm drift is at most $-Y^2$ above $3Y/4$ in norm, the last crossing of that level or the start of the block gives upper bound $\max(9/16,1-\Delta)Y^2$ at the end plus twice the primitive and the accumulated upward errors. This argument uses the difference of two observed primitive values, with no stochastic integral begun at a last crossing. With primitive and upward errors each $\le\Delta Y^2/100$, passage from the net retains strict slack. For a regularized Gram the net is taken \textbf{after} the change to starting coordinates. This is why its size contains no inverse floor.

Use deterministic covering grids of fixed-factor enlarged boxes at the prescribed observation times, along with future unit squares and their fixed enlargements. Every necessary local history fits in a tested box. For fixed scale, box side is bounded below in current units, and only $O_*(B^2)$ boxes meet the enlargement of a given tile. Use polynomially many times and scales. Within one box use only its occupied source cells and their pairs. Impose a provisional list dimension cap $r_0 M$ at block start, stopping before setting up a block if this budget already fails. Take $r_0$ small enough to fit the padded sphere including bounded multiplicities. Every occupied cell costs at least one dimension, so the pair count is polynomial. The real dimension of the spheres for each test is at most $C_* r_0 M$. Nets of radius $\varepsilon$ have size $\le (1+2/\varepsilon)^{C_* r_0 M}$ by disjoint balls. The total number of hard terms per tile is consequently at most 
\dsp{C-L-96}{\operatorname{poly}(M) B^2 e^{C_{\rm net}r_0 M}.}
 Restrict to later selected subspaces only after extending the whole-list bounds. This permits arbitrary later restrictions by zero extension and linear combination in the indicated metric. The proof does not put separate hard tests on all microscopic outputs. The sum of the microscopic weights charged to a tile is at most $C_* B^2$ by bounded mass per unit cell. Both counts are conditional on the history when the tests are chosen. No net is taken over histories.

\subsection{A positive change of law on the full filtration}\label{part-C-L-4}
Use the ordinary coefficient bounds $d[m_{ij}]/ds\le C_j/n$ up to the common stops. Place an explicit bracket stop there if needed. Fix a strictly positive per-tile tolerance $b_j$ small compared to the required full primitive tolerance divided by $J_0$, allowing for both complex parts and net approximation. There are finitely many families of bounds. Choose $t_j>0$ with 
\dsp*{C-L-97}{t_j b_j-t_j^2 C_j\Delta/2>8kb_1}
 for one sufficiently small $b_1>0$. Decrease $b_1$ also so $d_e^*\le e^{-b_1M}$ in \eqref{formula:C-L-93}. Take $h_2<b_1/100$ and eventually $2h_2+C_{\rm net}r_0<b_1/2$. Let $a_M=e^{-b_1M}$. Stop each signed $m_{ij}$ at its first upper crossing of $b_j$, flagging the label in the microscopic case. Both the stopped value and the stopped bracket are kept. With the weights $\omega_{ij}$ above put 
\dsp{C-L-98}{S_i=\sum_j e^{-2b_1M}\omega_{ij}
             \exp(t_j n m_{ij}-t_j^2 n^2[m_{ij}]/2),
 \quad L_i=\frac{1-S_i}{1-S_i(0)},\qquad
 u_i=-\frac{\sum_j S_{ij}t_j n g_{ij}}{1-S_i},}
 where $S_{ij}$ denotes the summand and the coefficient is zero after its stop. Stop the sum at one. Also stop all decisions at the first time a tile action $X_i=\int|u_i|^2$ reaches $2C_A c M^2$ or any other competing stop is met. This action cutoff will have the required failure bound by Section~\ref{part-C-L-5}. Equations \eqref{formula:C-L-96}--\eqref{formula:C-L-98} give $S_i(0)\le a_M/2$, thus $d_i^*=-\log(1-S_i(0))\le a_M$. Extend $L_i$ as one before its block and constant afterwards. Take skipped factors equal to one.

On the canonical law the construction can first be made up to $1-S_i\ge1/m$ for all indices and continued as $m$ increases. At any possible approach to zero the log likelihood $\log L_i=\int u_i\,dW_i^0-X_i/2$ has a finite limit almost surely, since its martingale has bounded bracket by the action cutoff. This contradicts a zero limit of $L_i$. Thus with this cutoff there is almost surely no zero even on $P^0$. This argument uses only finitely many indices at fixed volume. There is one sum per tile. Separate sums on the same Brownian coordinates would have a nonzero cross drift in their product.

The continuous martingales $L_i$ are mutually orthogonal across distinct tile-block indices, despite dependence of the integrands on the whole past. Their product $L$ is a local martingale bounded by $\exp(\#\text{indices}\,a_M)$, a deterministic finite number at fixed volume. It is a true martingale with $E_{P^0}[L_{\rm end}\mid\mathcal F_0]=1$. Set $dQ=L_{\rm end}\,dP^0$. This is equivalent to $P^0$ with the cutoff. The Cameron--Martin--Girsanov theorem
\cite[pp.~63--64]{TehranchiStochasticCalculus} gives joint Brownian innovations 
\dsp*{C-L-99}{dB_i=dW_i^0-u_i\,ds}
 on ordinary times and unchanged Brownian motions on the slots and completion interval. In particular, conditional on any pulse entrance history the entire fresh slot has its original law. Indeed $L$ is constant through the slot and its subsequent factors have conditional mean one given the slot. The actual noise is $\mathscr L\,dB$ on ordinary intervals. The reference still follows its canonical equation.

A hard crossing would contribute at least $e^{6b_1M}$ to its tile sum, impossible. Each microscopic crossing contributes at least $d_a(0)e^{6b_1M}$ until the block ends. For a unit cell the union of all flags by a given time therefore has starting mass at most $C_*e^{-6b_1M}$ by bounded near multiplicity. Current unit cells fit in bounded enlargements of starting cells. With the provisional within-block ratio bound, the current mass in every such cell is at most 
\dsp{C-L-100}{d_0=e^{-\delta M},\qquad \delta=b_1.}
 This is a cumulative statement within the block. Until the first flag of a label, both signs bound its unrestricted near canonical primitive by $J_0 b_j$. Hard primitives have this bound for all prefixes. These are bounds on $\int g\,dW^0$, including the actual $\int g u\,ds$ on $Q$. Values after a microscopic crossing are not asserted to bound the subsequent unrestricted primitive. The label stays eligible for all later clearings and contractions of the block.

\subsection{Action, lists and area estimates}\label{part-C-L-5}
Under $Q$ put $Z_i=\int u_i\,dB_i$. At each prefix 
\dsp*{C-L-101}{Z_i+X_i/2=\log L_i\le d_i^*,\qquad [Z_i]=X_i .}
 For choices $0\le t_i\le1$ known at the respective starts, orthogonality and the nonnegative stochastic exponential on $-\sum_i t_i Z_i/2$ give 
\dsp{C-L-102}{E_Q\exp\left(\tfrac18\sum_i t_i X_i-\tfrac12\sum_i t_i d_i^*\right)
 \le1.}
 Indeed $t_i/4-t_i^2/8\ge t_i/8$. For $z>0,\lambda>0$ the factors 
\dsp*{C-L-103}{\frac{1+v(d_i^*-Z_i)}{1+v d_i^*},\qquad v=2(e^\lambda-1)/z}
 are one before their respective starts and nonnegative local martingales afterwards. Their product over selected indices, with selection at each start, has expectation at most one. Since $d_i^*-Z_i\ge X_i/2$, for a list of length at most $q$, 
\dsp{C-L-104}{E_Q\exp\left(\lambda\sum_i1_{\{X_i\ge z\}}\right)
 \le (1+2(e^\lambda-1)a_M/z)^q.}
 For entrance indices use \eqref{formula:C-L-93}, concavity for the weighted exponential and conditional Markov for the marks. Iterated expectation in the entrance exposure order gives the same estimates. The post-entrance proofs hold conditionally on $\mathcal F_0$, so deterministic lists combining both kinds obey \eqref{formula:C-L-102}--\eqref{formula:C-L-104}.

Take $z=e^{-b_1M/2}$ and $q\le e^{b_1M/4}$. For a deterministic list the action tail at $C_A cM^2$ is $\le\exp(-C_A cM^2/8+o(1))$. The mark tail at $C_m cM$ is $\le\exp(-C_m b_1 cM^2/8+o(1))$ by $\lambda=b_1M/8$. For any prescribed finite family of at most $\operatorname{poly}(M)V^{C_{\rm geo}}$ lists choose $C_A,C_m$ large compared to $D+C_{\rm geo}+1$ in these exponents. Take slightly larger thresholds for actual stops. This includes singleton action stops, all near tiles along the entire calendar at each label, and all the tubes in Section~\ref{part-C-J-4}. For a tube extending over three epochs, the number of earlier unit cells at age $v$ is at most $\operatorname{poly}(M)e^v$ by $\ell_{\rm end}^2/\ell^2=e^v$. The number of parent tiles is at most a constant times this number. Unions over observation times at the same anchor still give $q\le\operatorname{poly}(M)e^{3H+O(1)}$. Nonnegativity covers all prefixes including the test of an attempted excess. Later explored components must be contained in these deterministic lists. At distance threshold $M^{12}\ell_{\rm end}$ the exploration to the first total rank larger than $C_R cM$ takes at most $C_R cM+1$ occupied centers, so fits in a ball of radius $M^{14}\ell_{\rm end}$ for large $M$.

For a lattice square $Q_0$ let $p_j=|Q_j|/|Q_0|$ on an enlarged unit subcell square $Q_j\subset Q_0$ and zero otherwise. Bounded overlap yields $\sum_j p_j\le C_*(1+T)/\Delta$. At each successively smaller dyadic ratio of lengths the maximum $p_j$ decreases geometrically and there are $O(1/\Delta)$ blocks, hence $\sum_j p_j^2\le C_*/\Delta$. Let $X_j^{\rm sub}$ be actions on these disjoint subcell coordinates before enlargement. For any deterministic $0\le w_j\le1$ with
$a_M\sum_j w_j=o(1)$, take $t_i=\max_{j\in i}w_j$ (zero for an
empty parent). Then $\sum_i t_i d_i^*=o(1)$ and
$\sum_j w_jX_j^{\rm sub}\le\sum_i t_i X_i$ by disjointness.
Thus \eqref{formula:C-L-102} gives the same $C_AcM^2$ bound as
for lists. For $w_j=\min(1,M^4p_j)$ this reads
\dsp*{C-L-105}{\sum_{p_j\ge M^{-4}}X_j^{\rm sub}
        + M^4\sum_{p_j<M^{-4}}p_jX_j^{\rm sub}\le C_A cM^2.}
Use Cauchy--Schwarz once, omitting zero weights. Since
$p_j^2/w_j\le p_j^2+M^{-4}p_j$,
\dsp{C-L-106}{\sum_j p_j\sqrt{\Delta X_j^{\rm sub}}/n
 \le\frac1n\left(\sum_j\frac{\Delta p_j^2}{w_j}\sum_j w_j X_j^{\rm sub}\right)^{1/2}
 \le C_{*,D} k\sqrt c+C_{*,D}\sqrt{c(1+T)}/(Mn).}
The estimate holds simultaneously over all lattice squares by
the same union bound as for lists.

For returns, assign rank to the actual unit birth cell, spending
at most $C_*X_i/M$ once per parent. The area ratios $b_j$ of all
candidate returns for a fixed test square sum to at most
$\operatorname{poly}(M)e^{3H}$, since areas grow by at most $e^{3H}$
and there are polynomially many time pairs. Bounded recenterings
cost a fixed factor. Use the same parent maximum with
$w_j=\min(1,e^{aM}b_j)$, $0<a<b_1/4-3h_1$. The penalty is $o(1)$.
Dividing the rank by $n$ gives total weighted fraction $O_{*,D}(c)$
and $O_{*,D}(ce^{-aM})$ on $b_j<e^{-aM}$, even for parents with
both sizes. The spatial placement of charges at a joint return
is treated separately.

\subsection{The outstanding displacement}\label{part-C-L-6}
In this subsection $Z_a^{\rm disp}$ denotes a Hermitian multiplier. Let $l_a$ be the block start or the last successful clearing of label $a$ in this block, taking its post-pulse value as the new start. In the pre-operation frame its outstanding multiplier is 
\dsp{C-L-107}{Z_a^{\rm disp}(t)= -R_a(t)^{-*}
        \left(\int_{l_a}^t\mathscr L_{a,s}u_a(s)\,ds\right)R_a(t)^{-1}.}
 The sign is actual minus reference. Common pulse increments cancel. An installed source is excluded. Every contraction at $a$ follows its full clearing, so $\|J_a(s)J_a(t)^{-1}\|\le e^{\theta\Delta/2}$ on this interval regardless of the decisions at other labels. Inserting \eqref{formula:C-L-95} gives 
\dsp*{C-L-108}{d_a(t)\|R_a(t)^{-*}\mathscr L_{a,s}u_a(s) R_a(t)^{-1}\|_{\rm HS}^2
 \le (1+2\theta)e^{2\theta\Delta}\frac{h_s}{n h_t}|u_a(s)|^2 .}
 Indeed the squared covariance norm before congruence is at most
$(1+2\theta)h_s/M$ by Lemma~\ref{both:spend}. The two relative
frame factors cost $e^{2\theta\Delta}$ after squaring, and
$d_a(t)$ cancels the two powers of $y_a(t)$. At each operation in the block charge only labels receiving the clearing or the final correction, writing $A_j^2=\int_{a\in j}\operatorname{Tr}\big[(Z_a^{\rm disp})^2\big]$ on those labels in unit subcell $j$. Time Cauchy--Schwarz on the disjoint successive intervals of each label gives 
\dsp{C-L-109}{\sum_{\rm operations}A_j^2\le C_* \Delta X_j^{\rm sub}/n .}
 At an attempted operation the same bound holds up to and including its proposed cost. During the ordinary evolution the current multiplier of $\mathscr L u$ has integrated cell cost $\le C_*\sqrt{\Delta X_j^{\rm sub}/n}$. Thus both linear costs after multiplication by $1/\sqrt n$ fit \eqref{formula:C-L-106}. Sparse clearings use their own small support estimates below.

With an endpoint rank bound $r_j\le C_*A_j^2$ from the Hermitian repair and the entrance estimate in Section~\ref{part-C-L-2}, \eqref{formula:C-L-102}--\eqref{formula:C-L-109} give 
\dsp{C-L-110}{\sum X_i\le C_{*,D}cM^2,\qquad
   \#\text{marks}+\sum_j A_j^2+\sum_j r_j\le C_{*,D}cM}
 on the lists above, counting a parent once per block. Entrance costs use $\|\Delta_e\|_{\rm HS}^2$ in place of $A_j^2$. A nonzero birth forces a mark by integrality. Choose $C_R$ larger than the constant for the dimensions in \eqref{formula:C-L-110}, absorbing the bounded multiplicities. Then $C_R c<r_0$ for sufficiently small $c$. There is no circular dependence on $C_{\rm net}$. The bracket and per-test tolerances used in Section~\ref{part-C-L-4} need only the original fixed enlarged stops, independently of how small a fraction of $n$ the eventual list occupies.

\section{Selection, sparse changes and scalar restoration}\label{law:sparse}
\subsection{Ordinary interiors, distant inputs and the selection rule}\label{part-C-L-7}
Work under $Q$ on stopped prefixes and distinguish the scalar
feedback $u^{\rm fb}$ of Section~\ref{part-C-A-2} from the ordinary
control $u$ of \eqref{formula:C-L-98}. For the comparison in
\eqref{formula:C-L-100} use \eqref{formula:C-P-208} with the
control estimate \hyperlink{calc:C-H-384}{on each block}.
The centered bracket and ordinary drift rates of $\log y_a$ are
$O_*(n^{-2})$ and $O_*(n^{-1})$, respectively. The control costs
$O_{*,D}(\sqrt c)$ and the principal jumps cost
$O_*(\sum r_a/n)$, besides the small insertion errors. These
estimates improve the provisional comparison up to the first
competing stop, retaining the deterministic $h$ factor in $d$.
At each check use only earlier jumps to test the incoming flags.
The proposed jump is included only in the next comparison.

We record a weighted multiplication estimate used also on the sparse intervals. Let $w(r)=(1+(r/R_0)^{p_0})e^{\lambda r}$, $p_0>200$. If an operator $C_0$ has both weighted directional $L^p$ column bounds $H_p$, $p=2$ or $4$, then for $b_i=\int_{l\in i} w_{la}|D_l x_l|$, 
\dsp{C-L-111}{\|w_{\cdot a} C_0[D]x\|_p
  \le C_*H_p\left(\sum_i R_{ia}^{-p_0} b_i+\|(b_i)_i\|_{\ell^p}\right).}
 Indeed $w_{ba}/(w_{bl}w_{la})\le C_*(R_{bl}^{-p_0}+R_{la}^{-p_0})$ follows by the triangle inequality. For the second term of this quotient take the whole output norm before summing inputs. For the first take that norm on each output cell and convolve in the cell indices. Minkowski and the directional bound suffice even if the lengths of individual output contributions are taken before summing. The same proof with the indicated constants uniform also gives \eqref{formula:C-L-111} after time integration, with each $b_i$ integrated first, when the output measure is uniformly comparable to a fixed measure and the weights are frozen.

\hypertarget{step-estimate}{\textbf{One microstep.}}
Freeze the second and angular multipliers and use the starting
$L^2$ measure. For each unit input, the centered Hilbert martingale
$N$ in a regular column has trace bracket rate at most $C_*$ and
operator covariance rate at most $C_*/n$ by the ordinary coefficients
listed in Section~\ref{part-C-L-12}. These rates suffice for every microstep estimate below.
Indeed in \eqref{eq:hilbert-tail} take $V=C_*t_*$, $v=C_*t_*/n$
and tail parameter $x^2n/(32 C_*t_*)$. If $C_*t_*\le x^2/2$,
then $\sqrt V+x/4<x$ and hence
\begin{equation}\label{step:crossing}
 \Pr\left\{\sup_{t\le t_*}\|N_t\|\ge x
          \,\middle|\,\mathcal F_{\rm start}\right\}
 \le \exp\big(-x^2n/(32 C_*t_*)\big).
\end{equation}
A half-net with at most $5^{2n_a}$ points converts
the directional estimate to an operator bound at $2x$.

The ordinary finite-variation coefficient apart from the control
has bounded length. For the controlled bare term $C[Z']z$ with
$z=Y_a e$ define over the microstep
\dsp*{C-L-112}{a_i^2=\int\!\int_{l\in i}\|Z_l'\|_{\rm HS}^2\,ds,\qquad
  v_i^2=\int\|1_i w z(s)\|_{2,d(s)}^2\,ds .}
 Here $Z'$ is the current-frame multiplier of $\mathscr L u$. Then $\max_i a_i^2\le C_{*,D}cM^2/n$ and $\sum_i v_i^2\le C_*t_*$. In the integrated \eqref{formula:C-L-111}, $\int b_i\,ds\le a_i v_i$. Thus the whole control costs at most $C_{*,D}\sqrt{t_* c M^2/n}$. For the feedback term replace $a_i$ by the time $L^2$ norm of the local scalar $L^2$ multiplier. This is $\le C_{*,D}\sqrt{cM^2}/n$ by convolution of the cell standard deviations in \eqref{formula:C-P-149}. The output normalization term uses the same bound for each single imaginary multiplier, by Cauchy--Schwarz in time against $w z_b$ and then summing over $b$. The input normalization is scalar. The final bound is arbitrarily small for small $c$. For a local packet row in its normalized units use the same trace and covariance bounds. Its near control costs $C_{*,D}\sqrt{t_* cM^2/n}$ directly by the bounded number of near tiles. The distant control satisfies the smaller upper bound derived in the next paragraph. A fixed $1/4$ net on each starting input sphere costs $\exp(O_*(n))$, and $n/t_*\ge M^2/k$. For example if the logarithm of the number of anchors and times is at most $C_{\rm geo}cM^2+O_*(\log M)$, one may take $(D+C_{\rm geo}+1)c<c_*\varepsilon^2/(2k)$ after fixing the constant in the net bound. This proves the interior and row estimates used in Section~\ref{wave:row} at any prescribed fixed small tolerance.

For clarity, the spatial separation used for distant tests is on \textbf{innovation} cells. Suppose one such cell is at scaled distance $r\gtrsim B$ from the tested anchor or box. The ordinary coefficient bounds giving the following reduction are the normalized row and column stops and \eqref{formula:C-P-149}. In regular columns the bare input on the innovation cell has $L^2$ tail $\le C_*e^{-a r}$ with $a>0$. On the cutoff exponential test the output costs only $e^{O_*(M)}$ by its mask. Polynomial tests have the same tail after lowering the input slope, using \eqref{formula:C-L-111} with polynomial weight. The optical test can use the unweighted Gram. A packet row on a local tuple has centers within $O(M^6)$, so its multiplier costs at most $e^{O_*(M^6)}$ and the outer row has exponential decay. For sources in a tested box all necessary weighted waves have $L^2$ tail $\le e^{-a' r}$ outside the half-distance region for some $a'>0$. In fact its centers have distance $o(B)$ from the box anchor. The stronger crude spatial rate for mixed columns absorbs the packet rate. The regularized coefficients cost $e^{d_*M}$, fixed powers of the volume and $e^{O_*(M^5)}$ are harmless, and even the full logarithm of a spatial pair factor is $o(B)$. This also gives pointwise tails from $d_{\min}\ge e^{-O_*(M^2)}$. For unweighted auxiliary columns use their support within $O(M^5)$ of their assigned centers. Thus bare compression terms are exponentially small there. In a weighted square test use the weighted column estimate with input restricted to that cell and the weight relative to the square.

For the scalar feedback split the affected field into the region within $r/2$ of the anchor and its complement. On the first, the $L^2$ root mean square of $u^{\rm fb}$ from this cell, and the pointwise standard deviation of $\Im u^{\rm fb}$, are bounded by $C_*r^{-20}/n$ by \eqref{formula:C-P-149}. Pair the first against an $L^2$ product and the second against an $L^1$ product. In the imaginary part of a regularized physical compression use $z^+-z^-=2i C^*z^+$ in the real multiplier, so one arm is bounded pointwise. For mixed terms the pointwise arm is already available, with the pair factor split between the spatial weights. For a spatial square moment use Minkowski on the outer weighted columns followed by $\int_l W_Q(l)|z_l|\,|u_l^{\rm fb}|$ and Cauchy--Schwarz. For a regular column use \eqref{formula:C-L-111} or the unweighted version on the masked output with the weighted estimate on its input. On the exterior half the preceding exponential tails apply. These arguments give a total scalar coefficient on the distant cell bounded by $C_* (1+r)^{-10}/n$ for the hard tests, and at least the weaker decay $C_* (1+r)^{-6}/n$ for the regular angular and pointwise tests. Packet interior coefficients in each unit noise direction use the same split on the weighted outer row and the pointwise input tuple. All deterministic Itô terms are summed before the split.

Using exponent 6 throughout, the sum of the absolute distant controlled variations per block is $\le C_{*,D}\sqrt{cM^2}\,B^{-4}/n=o(1)$ by time Cauchy--Schwarz per cell and packing. The centered scalar distant bracket is $\le C_* B^{-10}/n^2$ by orthogonality. The exponential inequality pays for every test, including all nets and prefixes. For fixed bounds on the number of tests at each start, random choices of their coordinates cost no extra entropy. One can pad the indices by zero integrands. Hence hard primitives including distant terms have any prescribed fixed tolerances, after choosing $b_j$ small. For microscopic tests the primitive conclusion applies until the first near flag. The proof works with all other estimates stopped at their first loss.

Here is the deterministic implication for eligibility. Let $B_j$ be the endpoint barrier of a normalized angular potential and $b'_j<B_j$ its inward comparison level with rate $a_j>0$ in Section~\ref{part-C-M-7}. Take $0<\nu_j<\tfrac1{10}(1-e^{-a_j\Delta})(B_j-b'_j)$ separately for each test. For nonnegative damping and nonincreasing endpoint factors, the error of a concatenated additive primitive through any check is bounded by twice its maximum absolute prefix, by integration by parts with the increasing backward weight in $[0,1]$. This is an inequality for observed paths, even if these weights use later contractions. Use the actual scalar differential inequality and the scalar nonincrease of the principal pulse action from Section~\ref{part-C-L-10}. The remaining errors at one label cost $C_*\sum r_a/n+O_*(M e^{-\delta M/100})$ in a block. With these errors and the primitive bound each below $\nu_j/5$, an unflagged label never crosses $B_j+\nu_j$ at an interior check, or $B_j-\nu_j$ at the last check. Here the inward differential uses the improved $X$ guard whenever the optical comparison needs it. It suffices to have this improvement at the stopped prefixes.

After clearing, compute all triggers with these prospective weights. In the regular input space remove successive orthonormal witnesses in the remaining complement while any actual normalized column test is $>1/8$ or the optical quadratic form is $>1+\alpha/3$, when a regular test triggered. In each triggered packet family add the left singular spaces above $S/\sqrt8$ and $X/\sqrt8$ for its unweighted and weighted matrices where applicable. Use a common orthogonal projection $P_a$ onto their span. Strict inequalities permit countable dense searches in a measurably chosen orthonormal basis of each complement. The singular subspaces use spectral projections. If a trigger arises outside the flagged set, stop before the slot. The preceding implication excludes this on the stated estimates. For a rank excess leave a virtual contraction to the rank comparison. Otherwise use $S_a=I-(1-s_0)P_a$ with fixed $s_0>0$ sufficiently small. A regular input has component of length $\le s_0$ on the removed span after contraction. Its other component satisfies the witness bounds. For the packet maps each orthogonal output complement satisfies the singular cutoff and the other part costs at most $s_0$ times the provisional norm. Convexity and the uniform bounded-cap Lipschitz constants give strict reset margins for small $s_0$ and small rank fraction. For untriggered tests one uses the potential contraction in Section~\ref{part-C-L-10}. This rule uses the observed cleared state in every family.

\subsection{Clearing the full displacement on the tiny set}\label{part-C-L-8}
At the endpoint of the ordinary microstep apply the elapsed distance decrease first. Put $H_*=e^{\gamma M}$ with $10^4\gamma<\delta$. At the old fourth slope use $w_0$. Drop this slope by $M^{-4}$ before each of clearing and pulse, keeping the new second slope $M^{-6}$ above the corresponding fourth. Denote these second weights by $w_1,w_2$. The two successive ratios, including the one starting from the pre-pulse fourth slope, are bounded by $\exp(-\rho/(2M^4))$. Planar packing gives 
\dsp{C-L-113}{\|w_{\rm next}x\|_2\le C_*M^2\|w_{\rm old}x\|_4,\qquad
 \|1_F w_{\rm next}x\|_2\le C_*M^2d_0^{1/4}\|w_{\rm old}x\|_4}
 by Hölder, since the fourth powers of those ratios integrate to $O_*(M^8)$ and $O_*(M^8d_0)$ respectively. Here $F$ is the cumulative flagged set. Use the fixed slack in \eqref{formula:C-L-100} for every conversion of frames. These tiny slope decreases can be repeated through $O_*(M^3)$ checks with total loss $O_*(1/M)$.

Take the multiplier $Z=1_F Z^{\rm disp}$ of \eqref{formula:C-L-107} and add $R^*Z R$ to the reference. In \eqref{formula:C-L-111} at $w_0$ use 
\dsp*{C-L-114}{b_i\le A_i d_0^{1/4}\|1_i w_0 x\|_4 .}
 Consequently $C[Z]$ has weighted fourth norm $\le C_*H_* A_{\max}d_0^{1/4}=o(1)$, with $A_{\max}\le C_*\sqrt M$ by \eqref{formula:C-L-109}. The Neumann inverse gives $C^f=(I+C[Z])^{-1}C$ and column differences $\le C_* A_{\max}H_*^2 d_0^{1/4}$ at weighted fourth power in norm. This holds also for adjoints by applying the same calculation to $C^*$. The second-norm change at $w_1$ follows by \eqref{formula:C-L-113}. The inverse absorption remains $I$ since $Z$ is Hermitian.

For $g_a=\tau(U^f_{aa}-U_{aa})$ use $C^f-C=-C[Z]C^f$. The spatial fourth norm over $a\in J$ of a kernel arm with other endpoint $l\in i$ in Hilbert--Schmidt norm is $\le C_*\sqrt n H_* R_{Ji}^{-8}$ by summing a basis and using the weight. Hence 
\dsp*{C-L-115}{\|1_Jg\|_2\le C_* H_*^2\sum_i R_{Ji}^{-8} A_i\sqrt{d_0} .}
 This uses $\int_{i\cap F}\|Z_l\|\le A_i\sqrt{d_0}$ and the normalized trace. The imaginary part is small uniformly by the difference of column Grams. All these estimates hold along $t Z$, $0\le t\le1$. Use the scalar restoration of Section~\ref{part-C-L-10} with $S=I$. This clearing leaves zero ordinary discrepancy on $F$ and creates no birth. It touches neither the old physical sources nor the actual reserve.

\subsection{One simultaneous pulse, with a fresh draw}\label{part-C-L-9}
Condition now on the history after clearing, restoration and selection. All quantities in this subsection use the just cleared frame and its $d$, fixed during the pulse. Use a Brownian Hermitian multiplier $dZ_l$ with independent real Hilbert--Schmidt coordinates in a basis diagonalizing $S_l$. Its variances on the diagonal and on both real off-diagonal coordinates are 
\dsp*{C-L-116}{\frac{1-s_{l,i}^2s_{l,j}^2}{n d_l}\,dv ,}
 where $s_{l,i}$ are the eigenvalues and $v\in[0,1]$ is pulse time. The reference and actual matrices both receive $R^* dZ R$. These variables are centered and independent given the past by Section~\ref{part-C-L-4}. The insertion contraction in the old counting frame is 
\dsp*{C-L-117}{dZ_l\,X\,dZ_l=
          \big(I\tau X-S_l^2\tau(S_l^2 X)\big)\,dv/d_l}
 in the Itô multiplication table. Move the \textbf{whole complex shift} linearly from $\tau(U_{ll}(0))I$ to $S_l^2\tau(S_l^2 U_{ll}(0))$. The inverse absorption at time $v$ is 
\dsp*{C-L-118}{(1-v)I+v S_l^2\alpha_l,\qquad
  \alpha_l=\tau(S_l^2 A_l),\qquad
  s_0^2\le\alpha_l\le1,\qquad 1-\alpha_l\le C_*r_l/n,\quad r_l=\operatorname{rank}P_l.}
 In particular it is $\succeq s_0^4 I$ throughout. In the inverse formula $dC=-C\,d(C^{-1})C+C\,d(C^{-1})C\,d(C^{-1})C$ the linear shift cancels the contraction at the old field. The exact remaining equation is 
\dsp{C-L-119}{dC_v=-C_v\,dZ\,C_v+C_v[q_v]C_v\,dv,\qquad
 q_{v,l}=\tau(\delta U_{ll})I-S_l^2\tau(S_l^2\delta U_{ll}),
 \quad \delta U=U(v)-U(0).}
 The multiplier $q_v$ vanishes off $F$. A linear motion of only the imaginary part would leave an uncontrolled real diagonal in this equation.

Take $w$ at the incoming fourth slope and $w_2$ at the new
second slope, so $w_2/w\le e^{-\rho/(2M^4)}$. Use as common stops the
doubled directional fourth bound $C_* H_*$ at $w$ in either
orientation and $\max_l\|\delta U_{ll}\|=H_*^5$. We will
obtain the second bound at $w_2$ by the slope decrease.
Set $R_{ij}=1+\dist(i,j)/\ell$ on cells and $z=e^{-\delta M/64}$.

\begin{itemize}
\item
For any scalar diagonal matrix element the noise bracket rate is $\le C_*H_*^4/n$ by Cauchy--Schwarz on the two fourth arms. Its drift is $\le C_*H_*^7\sqrt{d_0}$ by Hölder on $F$ cellwise, summing the exponential decay of the two arms and using $|q_v|\le C_*H_*^5$. Fixed $1/4$ nets in both orbital variables and the real and imaginary parts bound the diagonal stop by $\exp[-c_* n H_*^6+O_*(n+\log V)]$.

\item
For a column $x_b=U_{ba}(v)e$ let $B_b$ denote its vector trace bracket rate. The variance is dominated by the full Hermitian covariance, hence 
\dsp{C-L-120}{B_b\le\int_{l\in F}D_{bl}|x_l|^2,\qquad
 D_{bl}=\tau(U_{bl}^*U_{bl}),\qquad
                  \|w^2 B\|_2\le C_* H_*^4\sqrt{d_0}.}
 Indeed $\|w_{\cdot l}^2 D_{\cdot l}\|_2\le C_*H_*^2$ by summing the directional fourth bounds. Apply the cell proof of \eqref{formula:C-L-111} to the squared weights and this scalar kernel. The input masses on cells are $\le\sqrt{d_0}\|1_i w x\|_4^2$, with $\ell^2$ norm $\le C_*H_*^2\sqrt{d_0}$. For the drift use $\int_{i\cap F}w|q_vx|
\le C_*H_*^5d_0^{3/4}\|1_iwx\|_4$ in \eqref{formula:C-L-111}.
Thus its weighted fourth norm is $\le C_*H_*^7\sqrt{d_0}$.

\item
For $f=w(x(v)-x(0))$ stop also at $\|f\|_4=z$. The first and second derivatives of $|f_b|^4$ cost $4|f_b|^3$ and at most $12|f_b|^2$. The integrated drift and bracket for $\|f\|_4^4$ up to that stop are thus bounded by 
\dsp*{C-L-121}{C_*(z^3 H_*^7+z^2 H_*^4)\sqrt{d_0},\qquad
 C_*z^6 H_*^4\sqrt{d_0}.}
 For the bracket, pair $|f|^3$ with the scalar square function $\sqrt{w^2 B}$ in $L^{4/3},L^4$. Its square is bounded by \eqref{formula:C-L-120}, without requiring independence of the output labels. The drift is $o(z^4)$ and the ratio of the squared threshold to the bracket is at least $c_*z^2 H_*^{-4}d_0^{-1/2}\ge e^{\delta M/3}$.

\item
At every pulse time the same fourth estimate gives the
second estimate. Indeed \eqref{formula:C-L-113} yields
\dsp*{C-L-122}{\|w_2(x(v)-x(0))\|_2
 \le\|w_2/w\|_4\|f\|_4\le C_*M^2 z .}
The factor $M^2$ is absorbed by the slack from $1/64$ to $1/70$.
The estimate holds at any slope below the incoming fourth slope
by a fixed positive multiple of $M^{-4}$.

The second columns at $w_2$ therefore remain bounded. The
corresponding covariance estimates follow directly. For a unit
real innovation $Z'$ with $\int_l\|Z_l'\|_{\rm HS}^2\le1/n$,
\eqref{formula:C-L-120} and \eqref{formula:C-L-111} give
\dsp*{C-H-380}{\int_b w_{2,ba}^2 B_b
 \le C_*\int_F w_2^2|x|^2
 \le C_*M^4H_*^2\sqrt{d_0},\qquad
 b_i\le\|1_i Z'\|_{2,{\rm HS}}\,d_0^{1/4}\|1_i w_2 x\|_4.}
Use \eqref{formula:C-L-113} on the current column for the first
bound. The second gives operator covariance at most
$C_*H_*^2\sqrt{d_0}/n$. Neither estimate requires another stopping time.

\item
For the diagonal test $g_a(v)=\tau(S_a^2\delta U_{aa})$ in the fixed Hilbert norm of cell $J$, its trace bracket rate is at most 
\dsp*{C-L-123}{M^{O(1)}
  \int_{l\in F}\!\int_{a\in J}\|U_{al}\|_{\rm HS}^2\|U_{la}\|_{\rm HS}^2
       \le M^{O(1)} H_*^4 d_0.}
 Use the fourth arms based at $l$ summed over an orbital basis, followed by the cell sum over $l$. Its drift norm is at most $M^{O(1)}H_*^7\sqrt{d_0}$ from the diagonal calculation. This drift is $o(z)$. Apply \eqref{eq:cosh-tail} to the cell
martingale at $z/2$ with the displayed trace bound. The exponent
is at least $z^2/(\operatorname{poly}(M)H_*^4d_0)$.

\end{itemize}
For the real scalar martingales use Lemma~\ref{lem:martingale-ineq}
in one dimension, stopping the bracket at $v$ to obtain
$\Pr(\sup M\ge x,[M]\le v)\le e^{-x^2/(2v)}$. Use a $1/2$-net of the input sphere for the columns, and the two $1/4$-nets above for the diagonal. Their total cardinality over all anchors, cells and orientations is $\exp(O_*(n+\log V))$. After extension from the net the column changes in both norms and the cell diagonal norms are $\le e^{-\delta M/70}$. This strictly improves the enlarged stops and leaves conditional failure $\le e^{-2M^3}$. If the simulation stops earlier for an unrelated reason these estimates concern the prefix only.

There is also a direct pointwise test during the slot for any of the packet tuples fixed at block start. Write $Z^{\rm wave}=d^{-1/2}RG^{(*)}P$ in the frozen frame, $L_a$ for the packet weight on the input at output $a$, and $K_Z$ for its pointwise cap. Require the enlarged bounds at all outputs of that same tuple. Use the strict difference of regular and packet slopes. It gives 
\dsp*{C-L-124}{\|1_{i\cap F} w^{\rm p}_{a\cdot}\widetilde Y_a(v)\|_{2\to L^2}
 \le C_* H_* d_0^{1/4} e^{-a_0\rho_{ai}},\qquad a_0>0 ,}
 by Hölder. For unweighted tuples replace $w^{\rm p}$ by one. The input satisfies $\|Z_l^{\rm wave}L_a\|\le C_*K_Z w^{\rm p}_{al}$ by the triangle inequality. Therefore, in units $K_Z$, the trace bracket at $a$ on one input is $\le C_* H_*^2\sqrt{d_0}$ by the preceding column inequality averaged over an output basis. Its drift is $\le C_*H_*^6 d_0^{3/4}$ by summing the same estimate against $\sqrt{d_0}\sup|q|$. The squared-length stop at $z$ with a source-domain net gives the required tiny increment. One may double the initial bounds for this tuple simultaneously at all outputs, then sum failure bounds over all tested tuples and outputs, still $\exp(O_*(M^2))$ terms. This avoids assuming the same local selection at a different output. The corresponding clearing follows by applying the frozen inverse equation to the wave, with coefficient at most $C_*\sup_i A_i H_*d_0^{1/4}$ on its weighted pointwise norm. The scalar insertion below uses the same outer row, now paired with the cell $L^2$ norm of its scalar shift and the summable slope difference.

\subsection{Scalar restoration and the actual pre-leg error}\label{part-C-L-10}
In the pulse case take $C^b=S C_1 S$ in counting coordinates, $g_a=\tau(S_a^2 \delta U_{aa}(1))$. Thus $\Im(C^b)^{-1}=-[\alpha]$. For clearing take $C^b=C^f$, $g$ from Section~\ref{part-C-L-8}, $S=I$ and $\alpha=1$. In both cases the desired field is the solution of 
\dsp{C-L-125}{C(e)=((C^b)^{-1}-[e])^{-1},\qquad
 e=g+\tau\operatorname{diag}(C(e)-C^b),\qquad
 \nu'_a/y_a=\tau(S_a^2 U_{aa}(0))+e_a,}
 where the diagonal is in density coordinates and the initial kernel is the one before this operation. To check the scaling, $J'=SJ$ and the new shift in the old physical frame is $S_a^2 \nu'_a/y_a$, so pulling off the two $S$ factors leaves the scalar insertion $e_a I$. Put $\sigma_a=\alpha_a+\Im e_a$.

Use the norm $\|e\|_{\rm loc}=\sup_J\|1_J e\|_2+\|\Im e\|_\infty$ on the real space of complex fields. We have $\|g\|_{\rm loc}\le e^{-\delta M/75}$. For the pulse imaginary part use 
\dsp*{C-L-126}{\Im U_{aa}(1)=Y_a(1)^*[S^2\alpha]Y_a(1).}
 Subtract the old Gram, using Section~\ref{part-C-L-9} and the small restriction of the old column to $F$ from \eqref{formula:C-L-113}. The trace multiplier $S_a^2$ is bounded. The clearing uses its ordinary Ward identity. In particular no real diagonal supremum bound is needed here.

The derivative at zero of the right side of \eqref{formula:C-L-125} is the scalar density kernel $\mathcal Q^b_{al}=\tau(U^b_{al}U^b_{la})$. Its absolute row and transposed row changes from $\mathcal Q$ are at most $C_*\sup_a r_a/n+O_*(e^{-\delta M/75})$. To see this, the small column differences before the explicit $S$ factors pair with bounded directional columns by Cauchy--Schwarz averaged on a basis. An inner $S_l^2-I$ is supported on $F$ where the old columns are small. In the outside normalized trace, $S_a^2-I$ has rank $r_a$ so the same directional pairing costs $C_*r_a/n$. The same calculation applies to $P^b_{al}=\tau((\Re C^b)_{al}(\Re C^b)_{la})$ with the Hermitian real part. The small fraction preserves the analytic gap by Schur. The operator $I-\mathcal Q^b$ has a bounded inverse on the cell $L^2$ supremum norm. Indeed conjugation by $e^{\varepsilon\operatorname{dist}(\cdot,K)/\ell}$ changes $\mathcal Q^b$ in operator norm by $O_*(\varepsilon)$ uniformly in a cell $K$, using both exponential Schur sums from the directional second bounds. Thus its inverse from $K$ to $J$ has norm $\le C_* e^{-\varepsilon\rho_{KJ}}$, a summable estimate.

For imaginary parts it is important that a full row deficit for $P$ is unnecessary. In the old state put $D_s=(D+D^\top)/2$, $P_h=P1_{\{D_s>r_1\}}$, $P_l=P-P_h$, with $r_1=R_1^2/k$. Then $P\le D_s$. The first angular bound and convexity give $\sup_a\int_l D_s1_{\{D_s>r_1\}}\le C\epsilon_1<1/2$ with rounding slack since $t1_{t>r_1}\le2\phi_{r_1}(t)$. For $(I-\mathcal Q^b)e=f$ use 
\dsp*{C-L-127}{(I-P_h-(P^b-P))\Im e
   =\Im f+(P_l-D_B^b)\Im e+(\Im\mathcal Q^b)\Re e ,
 \qquad D_B^b(a,l)=\tau((\Im C^b)_{al}(\Im C^b)_{la}).}
 The operator subtracted on the left has absolute row mass $<3/4$ for small rank fraction. On the right $P_l\le r_1$ with exponentially summable row masses. The density blocks of $\Im C^b=(C^b)^*[\alpha] C^b$ are exponentially bounded by pairing the weighted columns, and $|\Im\mathcal Q^b|\le 2\sqrt{P^b D_B^b}$. Thus the three kernels multiplying $e$ have summable local $L^2$ row norms. Apply the first inverse bound to $e$ and the row inverse to its imaginary part. This proves bounded inversion on the whole local space.

\hypertarget{scalar-restoration}{\textbf{One contraction for all the scalar corrections.}}
We give the weighted version here for use in Chapter~\ref{p:C-A} and Sections~\ref{p:C-D} and~\ref{p:C-H}.
In \eqref{formula:C-L-125} take a frozen $C^b$ satisfying the preceding bounds.
Specifically we need both weighted second columns, an $L^2$ gap
for $\mathcal Q^b$, $\Im(C^b)^{-1}=-[\alpha]$ with
$0<c_*\le\alpha\le C_*$, and the strict row deficit and summable
kernels just proved for the imaginary equation. The weighted columns
give exponential displacement bounds in both orientations.
For a positive envelope $E$ put $E_*=\sup E$, take $E(J)$ at the
center of a cell and suppose
\[
 E(a)/E(l)\le C(1+\rho_{al})^{24}e^{b\rho_{al}},\qquad
 \|e\|_E=\sup_J\frac{\|1_J e\|_2}{E(J)}
                  +\sup_a\frac{|\Im e_a|}{E(a)} ,
\]
with $b>0$ sufficiently small. The inverse just constructed is
bounded in this norm. Indeed the cell decay dominates the envelope
ratio. For $P_h+(P^b-P)$, inserting a small exponential in the
absolute row sum costs $O_*(b)$ by the displacement bound.
Sum its inverse series at a slope strictly larger than $b$ to
absorb the polynomial factor as well. The three kernels on the
right of \hyperlink{calc:C-L-127}{the imaginary equation} have
exponentially summable local $L^2$ rows, so the same ratios apply.

The two basic bounds in the constant case are
\dsp*{C-L-128}{\|C^b[e]\|_{2\to2}\le C_*\|e\|_{\rm loc},\qquad
 \|1_J C^b[e]\|_{\rm HS}\le C_*\sqrt n \|e\|_{\rm loc}.}
The first follows from \eqref{formula:C-L-111} by cell
Cauchy--Schwarz, also in the current second weight. For the second
sum squared column norms restricted to $J$ against $|e_l|^2$.
Their exponential decay gives the local factor $E(J)$ when using
the envelope. More precisely, with $D=C^b[e]$ and $Y_a^b$ the
column at $a$, one has
\begin{equation}\label{both:insert}
 \begin{aligned}
 \|D\|&\le C_* E_*\|e\|_E,&
 \|1_J D\|_{\rm HS}&\le C_*\sqrt n\, E(J)\|e\|_E,\\
 \|D Y_a^b\|+\|[\Im e]Y_a^b\|&\le C_*E(a)\|e\|_E .
 \end{aligned}
\end{equation}
For the last line sum the $L^1$ input of $[e]Y_a^b$ on each cell
by Cauchy--Schwarz against the exponentially decaying column.
The explicit imaginary multiplier is estimated in $L^2$ directly.
All estimates hold for the adjoint orientation with conjugate field.

In degree $m\ge1$ of $\tau\operatorname{diag}(D^m C^b)$ use
$1_J D$ once, the operator bound $m-1$ times and the final
directional column. The normalized trace contributes $O(n^{-1/2})$
against the Hilbert--Schmidt factor. Thus the cell $L^2$ bound is
$C_*^{m+1} E(J)E_*^{m-1}\|e\|_E^m$. Expand
$\Im C(e)=C(e)^*[\alpha+\Im e]C(e)$ in real homogeneous degrees.
Use the last line of \eqref{both:insert} at the first insertion
on an input column or at the explicit imaginary multiplier, and
$C_* E_*\|e\|_E$ elsewhere. This gives the same bound with $E(a)$
for the imaginary part. No pointwise bound on $\Re e$ enters.

Let $C_I$ bound the inverse of $I-\mathcal Q^b$. For bounded
$\|g\|_E$ take $R_*=2 C_I(\|g\|_E+1)$ with a common upper bound
on the right. Replacing one factor at a time by a difference gives
a Lipschitz constant $C_*(R_*)E_*$ for the sum of degrees at least
two on $\|e\|_E\le R_*$. Choose $E_*$ so that
$C_I C_*(R_*)E_*<1/2$ and $R_*E_*<c_*/2$.
Applying the inverse to $g$ plus this remainder contracts the ball.
Iteration from zero selects a measurable solution with
$\alpha+\Im e>0$. If $g=0$, take zero. The Neumann series also
bounds the weighted columns along $te$, $0\le t\le1$.

For clearing and the pulse take $E=e^{-\delta M/75}$ constant.
This gives the required radius $C_* e^{-\delta M/75}$ in the
local norm and changes the weighted second columns by
$O_*(e^{-\delta M/75})$. For the fourth columns use \eqref{formula:C-L-111} with the
outer fourth bound and $b_i\le\|1_i e\|_2\|1_i w x\|_2$ on the
inner second column. This costs $O_*(H_* e^{-\delta M/75})$ at
the post-operation fourth weight.

For the actual physical resolvent remove the exterior legs exactly. With $R_+= [\sqrt\sigma]S R$ and $C_+=[\sqrt\sigma] C(e) [\sqrt\sigma]$, the identity in the old counting frame is 
\dsp{C-L-129}{\Delta_C=R(G_+-G)R^*
      =S^{-1}(C(e)-C^b)S^{-1}+C_1-C,}
 where $C_1=C^f$ for a clearing. In the two old-measure orientations \eqref{formula:C-L-129} has second and fourth directional errors $\le e^{-\delta M/100}$ at the corresponding new weights. This follows from Sections~\ref{part-C-L-8}--\ref{part-C-L-9}, the scalar bounds, $s_0>0$ fixed and $10^4\gamma<\delta$. The fourth norm in the unnormalized Schatten fourth space costs at most $\sqrt{n_a}$ times the directional fourth norm by summing a basis. This polynomial also fits the same exponent with the slack from $1/75$ to $1/100$.

In density units the principal changes, up to the same errors, are 
\dsp{C-L-130}{Y_a\longmapsto [\alpha_b^{-1/2} S_b]Y_a S_a\alpha_a^{-1/2},
 \qquad d_b\longmapsto\alpha_b^2 d_b,\qquad
 A_a\longmapsto\alpha_a^{-1} S_a A_a S_a .}
 Indeed the exact density factors use $\sigma$ in place of $\alpha$ and $\sigma-\alpha$ is exponentially small. For the output the second power is contractive in new measure, $\alpha^2\phi_r(t/\alpha)\le\phi_r(t)$, and the fourth power cancels the measure factor. A change of $d$ multiplies both integrals in the pair-square fourth test and cancels both scalar legs. For the input a contraction preserves the upper spherical integrals by Jensen and unitary invariance, since every contraction is a convex combination of unitaries by singular value decomposition and independent diagonal signs. The regular integrands are convex on the input ball by monotonicity and convexity of $\phi_r$. The extra scalar in that input costs $O_*(r_a/n)$ on the stopped tests. A pointwise external row has principal left action $S_a/\sqrt{\alpha_a}$ with the same cost. The sole right scalar in the individual fourth power costs $\alpha_a^{-2}$, exactly the factor canceled by the high-moment compensation. For the remote part of the regular second test, the cutoff $\rho\ge M$ shrinks as a set. Its exponential weight decreases by a factor $\le e^{-c_\lambda M t_*}<1$ uniformly, using physical slope decrease at rate at least $3/8$. A small provisional fraction and the interior error thus give a strict contraction with arbitrarily small additive error, including the allowed ordinary endpoint insertion. This justifies use of the cutoff with full second guards.

For any physical input maps $P_1,P_2$, 
\dsp*{C-L-131}{P_1^*(G_+-G)P_2=(R^{-*}P_1)^* \Delta_C(R^{-*}P_2).}
 Taking the Hermitian imaginary part for equal maps gives both signs of the Gram comparison. For a cell-to-cell operator estimate use the directional second column error times the square root of the input cell mass, and sum by Schur after a fixed slope loss. The opposite column bound gives the density $2\to\infty$ bound by duality. Thus the regularized compressions and source-pair comparisons cost at most 
\dsp*{C-L-132}{\operatorname{poly}(M)\exp(-\delta M/100+2d_*M+C_*H)}
 per operation when the physical columns in the required conjugations obey the crude $e^{O_*(H)}$ bound. A weighted second test also has the favorable explicit counting leg $[\sqrt{\sigma}] S$ up to exponential error. These errors are summable for the choices in Section~\ref{part-C-L-12}. A one-sided comparison via contraction alone would give no lower relative Gram estimate.

\section{Completion and conditioning on a first failure}\label{law:complete}
\subsection{Completion on every branch and a second conditioning}\label{part-C-L-11}
Use Lemma~\ref{both:complete} under $Q$ with the centered innovations
of Section~\ref{part-C-L-4}. For a Hermitian test $T=(T_a)_a$, its variance at $\iota=0$ is
\dsp*{C-L-133}{\mathcal V_{h,J}(T)=\sum_a (h/M)\operatorname{Tr}\big[(J_a T_a J_a^*)^2\big].}
By \eqref{both:rate} its spending rate is
\dsp*{C-L-134}{\sum_a(h/M)\{\operatorname{Tr} Y_a^2+2\operatorname{Tr}(F_aY_a^2)\},
 \qquad Y_a=J_aT_aJ_a^* .}
The rate is that of \eqref{formula:C-L-95} even for noncommuting matrices. At a pulse,
$(hy)^2/(nd)=h/M$ at each label. Thus the independent Brownian draw in Section~\ref{part-C-L-9} driving \eqref{formula:C-L-119} spends $\mathcal V_{h,J}-\mathcal V_{h,SJ}$, with the partial
variance given by \eqref{both:pulse}. Deterministic reference
operations spend zero. At first exit turn off all subsequent
comparison factors and stochastic logarithm coefficients. Complete
on a fresh unit Brownian segment, using the same rule at the scheduled
end on success. No spectral test of this draw enters the likelihood.
For the total actual increment $X_T$ including completion,
\eqref{both:cf} gives
\dsp*{C-L-135}{E_Q[\exp(i X_T({\rm end}))\mid\mathcal F_0]
       =\exp(-\mathcal V_{h_0,I}(T)/2).}
Hence the completed matrix has the native law on the whole space.

\hypertarget{second-law}{\textbf{Conditioning on a possible first failure.}}
If $\Gamma$ has $Q$-probability $p>0$, the density process of
$Q_\Gamma$ relative to $Q$ has the explicit representation
\dsp*{C-L-136}{D_s=\frac{E_{P^0}[L_{\rm end}1_\Gamma/p\mid\mathcal F_s]}{L_s}.}
Under $P^0$ the numerator is bounded at fixed volume. Brownian
martingale representation after the initial $\sigma$-field
\cite[p.~67]{TehranchiStochasticCalculus} and the quotient rule,
localized away from $L=0$, give $dD=g_{\rm all}\cdot dB$ under $Q$.
Here $B$ consists of the innovations of all slots. Put
$v=g_{\rm all}/D_-$ for $D_->0$ and zero otherwise.

For $f_\epsilon(x)=(x+\epsilon)\log(x+\epsilon)$, It\^o's formula
and $0\le D\le1/p$ give
\[
 \frac12 E_Q\int\frac{|g_{\rm all}|^2}{D_-+\epsilon}\,ds
 \le E_Q\big[f_\epsilon(D_{\rm end})-f_\epsilon(D_0)\big].
\]
This remains valid if information is revealed by jumps or only some
Brownian coordinates are retained. The omitted continuous bracket
and the convex jump remainders are nonnegative. Let
$\epsilon\downarrow0$ by monotone convergence on the left and
bounded convergence on the right. Since $D_{\rm end}=1_\Gamma/p$
and the predictable density is $D_-$, this yields
\dsp*{C-L-137}{E_{Q_\Gamma}\log D_0+
 \tfrac12 E_{Q_\Gamma}\int |v|^2
        \le\log(1/p).}
The first term equals $E_Q[D_0\log D_0]\ge0$ by Jensen, even
when $\Gamma$ depends on the entrance. Keeping only the ordinary
coordinates $g$ of $g_{\rm all}$ and writing $u^{(2)}=g/D_-$ with
the same zero convention gives
\begin{equation}\label{both:entropy}
 \frac12 E_{Q_\Gamma}\int|u^{(2)}|^2\,ds
 =\frac12 E_Q\int_{D_->0}\frac{|g|^2}{D_-}\,ds
 \le\log(1/p)-E_Q[D_0\log D_0].
\end{equation}
Integration by parts with $D$ shows that $B-\int v\,ds$ is a
continuous local martingale under $Q_\Gamma$ on the positive set.
The bracket is unchanged, so the shifted process is Brownian.
On the ordinary clock this subtracts just $\int u^{(2)}ds$.
Indeed the first visit to $D\le\epsilon$ has $Q_\Gamma$-probability
at most $\epsilon$ by stopping the density. A slightly larger
threshold covers left limits. This removes the localization,
since the action is finite by \hyperlink{calc:C-L-137}{the full bound}.
For $p\ge e^{-D'cM^2}$ the expected additional action is at most
$2D'cM^2$. Stopping it at $16D'cM^2$ costs at most $1/8$ in
conditional probability. Previously proved estimates can be included
in $\Gamma$ through the putative first failure. Pulse drivers need
not stay centered, and no fresh pulse estimate is applied after
this conditioning.

\subsection{Order of constants, stops and remaining inputs}\label{part-C-L-12}
Choose the fixed optical and angular margins, Gibbs accuracy and powers, clock rates, spatial gaps, $\Delta$, unweighted tail tolerances, row constants, large fixed $k$ and entrance tolerances according to Section~\ref{part-C-J-3} and the local estimates. Fix the per-family insertion tolerances, packet sphere fraction and the positive contraction factor $s_0$ first. Take the per-tile tolerances $b_j$ small for the prefix budgets of Section~\ref{part-C-L-3} and Section~\ref{part-C-L-7}. The normalized bracket constants $C_j$ use only the enlarged fixed caps. Take $b_1$ as in Section~\ref{part-C-L-4} and $\delta=b_1$, then $h_2<b_1/100$. Choose $d_*,h_1>0$ successively small so $3h_1<h_2$ and $2d_*+C_*h_1<\delta/200$ for all the crude physical transfers in Section~\ref{part-C-L-10}. Fix the moment-window coefficient below $h_1$ and $\gamma$ small enough for $10^4\gamma<\delta$ and for the independent lifetime and moment comparisons. Take the provisional pulse fraction $\xi$ sufficiently small also for $\xi|\log s_0|/k\ll h_1$. Choose $r_0$ for \eqref{formula:C-L-96}--\eqref{formula:C-L-98} and the provisional dimension requirements. Choose probability constants for all unions and then $C_R$ from \eqref{formula:C-L-110}. A smaller actual rank stop only restricts the original enlarged stops and has no effect on the uniform test coefficients. Take $c$ last for $C_R c<r_0$, all rank fractions, and the fixed-tolerance estimates in Section~\ref{part-C-L-7}. Every positive parameter is independent of $M$. Finitely many simultaneous estimates can use $D+1$ in place of $D$.

We list the inputs in the notation of the
index in Section~\ref{part-C-O-6}.

\begin{itemize}
\item
Proposition~\ref{ini:tests} gives the patch probabilities and
bounded incidence. Theorem~\ref{ini:entrance} gives the margins
after the cutoff in \eqref{formula:C-E-69}.

\item
The ordinary tests need the two column bounds on enlarged stops, the localized scalar bounds in \eqref{formula:C-P-149} and the regular angular and optical differential inequalities of Section~\ref{part-C-A-5}, with the frozen multipliers and the improved $X$ when invoked. For the interior test on a fixed input one needs trace bracket $O_*(1)$, covariance norm $O_*(1/n)$ and ordinary drift length $O_*(1)$ in its normalized weighted Hilbert norm. See Chapter~\ref{p:C-A} and Section~\ref{p:C-K}. The analytic gap, volume, compactness and pair-square inputs are stopped assumptions in Section~\ref{part-C-L-2}, Section~\ref{part-C-L-4} and Section~\ref{part-C-L-7}. Their propagation belongs to Chapter~\ref{p:C-P} and the regular estimates.

\item
The packet and hard tests need the same interior bounds on the pointwise normalized tuples, scalar bracket $C_*/n$ on each of the starting unit arguments in Section~\ref{part-C-L-3}, uniform partial comparisons and the inward drifts of Section~\ref{part-C-M-6} and Section~\ref{part-C-M-5}. The spatial, pointwise and unweighted stops used in Section~\ref{part-C-L-7}, Section~\ref{part-C-L-9} and Section~\ref{part-C-L-10} must be available on full joint lists, including any old inputs needed when several centers coalesce. The stronger crude localization in the assigned centers and the control of omitted rows and right updates are needed here. See Sections~\ref{wave:bounds} and~\ref{transfer:new}. No source coefficient may be sampled using an unobserved birth.

\item
The weak fourth guard in Sections~\ref{part-C-L-8}--\ref{part-C-L-9} is used only on the incoming ordinary data. Its improvement, including charged impulses, is in Section~\ref{moment:returns}. Ordinary boundary decisions need measurable Hermitian repairs with rank $\le C_* A_j^2$ and the stated map/field margins, and the return and renewal estimates on the current cohorts. See Sections~\ref{p:C-D}--\ref{correction:cost} and~\ref{transfer:renewal}--\ref{p:C-R}. Rank and lower optical improvement use Sections~\ref{optical:comparison}--\ref{optical:rank} on this same law with a virtual last contraction. No bound on integrated active rank was used here.

\end{itemize}
One stops on the first inadmissible decision, action overrun or loss of any required enlarged input, and on the first failed internal comparison in a sparse operation. Within one ordinary interval the estimates use the enlarged caps up to the current instant. After clearing, the prospective rank is tested before exposing the pulse. At ordinary block end the corrections and right changes are checked before adding new tests. A failed analytic decision does not change the validity of Section~\ref{part-C-L-11}. Thus these law and intervention estimates require no conditioning on later regularity. They supply one part of the stopped proof and by themselves give no spectral conclusion.

\chapter{Spatial estimates for the complex flow}\label{p:C-P}
We apply the comparison of Section~\ref{spa:main} to the complex flow.
The two test paths run in opposite time directions with the same
forcing. We estimate the evolution of the spatial form along these
paths between interventions, then bound its jumps at corrections and
returns. Together these bounds control the analytic gap and the volume.

\section{Evolution of the spatial form}\label{transport:evolution}
\hypertarget{chap-C-P}{}
\subsection{Scope and precise inputs}\label{part-C-P-1}
We use the synchronous construction of Sections~\ref{part-C-J-2}--\ref{part-C-J-5}. We prove the path, analytic and volume estimates up to competing stops and deduce the directional sector and compactness bounds. The ordinary randomness is tested in the common filtration under the law used for the comparison. Every assertion below concerns a single prescribed bulk energy, with constants uniform on the chosen compact interval. No success of the later construction is presumed.

Write $V=L_{\rm tor}^2,\ N=MV,\ M=W^2,\ n=M/k$, with fixed large $k$. The group sizes are $n_a=n+O(1)$. Use exactly $\tau=\operatorname{Tr}/n$ everywhere. Write $c_{\rm vol}$ for the coefficient in $M=o(\log V),\ \log V\le c_{\rm vol} M^2$. The horizon $T$ is defined in Section~\ref{part-C-J-2} and $\ell_s=\sqrt{k/h_s},\ h_s=h_0e^{-s}$. The ordinary time $s$ is frozen at every intervening operation. One can keep the extra slots in chronological time, with all ordinary integrands zero there. Tests are fixed during these slots. Stochastic assertions use stopped coefficients and maximal inequalities through arbitrary ordinary prefixes. Changes at a common ordinary time are ordered as in Sections~\ref{part-C-J-4}--\ref{part-C-J-5}, and an estimate including a proposed change uses its incoming state and its proposed data. No assertion about the regular path inside a separate auxiliary pulse interpolation is needed.

The comparison has the root and variables 
\dsp*{C-P-138}{\begin{gathered}G=(H_{\rm r}-E-h[J^*J\nu])^{-1},\quad
 \nu_a=M^{-1}\operatorname{Tr}J_aG_{aa}J_a^*,\quad y_a=\Im\nu_a>0,\\
 R_a=\sqrt{hy_a}J_a,\quad C=RGR^*,\quad d_a=khy_a^2,\quad c_a=d_a/k .\end{gathered}}
 Square brackets denote multiplication. Identify counting coordinates with $L^2(d)$ by multiplying density vectors by $\sqrt d$. In the latter space the kernel of $C$ is $U_{ab}=C_{ab}^{\rm count}/\sqrt{d_ad_b}$. Kernel products and $\int_a$ use measure $d$. We will specify counting matrices explicitly. Put $A_a=\Im U_{aa}$, $D_{ab}=\tau U_{ab}U_{ab}^*$, $P_{ab}=d_bD_{ab}$ in ordinary summation and $\mathcal Q(a,b)=\tau U_{ab}U_{ba}$ as a density. From $\Im C^{-1}=-I$ we get $\Im C=C^*C=CC^*,\ \|C\|\le1,\ \tau A_a=1$, and $D$ has both integrals one.

Use the following provisional caps. They are tested up to a common adapted first exit, with fixed enlargements for incoming states where required.

\begin{itemize}
\item
The two weighted column norms of Section~\ref{part-C-A-1} are bounded with weight at least a fixed multiple of $(1+\rho)^{200}$, $\rho_{ab}=\operatorname{dist}(x_a,x_b)/\ell$. For changes needing exponential weights use the actual positive slopes in Sections~\ref{part-C-J-4}--\ref{part-C-J-5}. Write $R_{ab}=1+\rho_{ab}$ when there are two spatial subscripts. Unit cells of side comparable to $\ell$ have bounded packing and upper mass $O(k)$ in $d$. The upper volume bound in $c$ is uniform in large $k$. The two $D$-displacement moments of order eight have a common cap $I_8$ independent of large $k$. Section~\ref{part-C-A-4} gives this last fact using the first polynomial angular test, splitting at $R_1^2/k$ and applying Cauchy--Schwarz on the low part with annular volume $O(k r^2)$.

\item
The counting matrix $Q_{ab}=\sqrt{d_ad_b}\mathcal Q(a,b)$ has norm $\le q_0\le1/2$. For $D_s=(D+D^\top)/2$, the high part $1_{\{D_s>r\}}D_s$ has row integral below a fixed number $<1$, say $1/2$. This follows by convexity from the two first unweighted angular tests and $t1_{t>r}\le 2t^2/(t+r)$, allowing $n_a/n=1+O(1/n)$. The subscript on $D_s$ here means symmetrization.

\item
For $\Psi_{ab}^2=\tau((U_{ab}^*U_{ab})^2)$ put 
\dsp{C-P-139}{b_a^2=1+\int_b R_{ab}^{72}(\Psi_{ab}^2+\Psi_{ba}^2).
 \qquad \int_{a\in J} b_a^2\le C_*}
 on each unit cell. This follows by applying the cap in Sections~\ref{part-C-A-6}--\ref{part-C-A-9} to both orders of pairs of squares of side $\lceil\ell\rceil$ and summing the power $84-72=12$ on the cell grid. Propagation of the square bound in Sections~\ref{part-C-A-6}--\ref{part-C-A-9} is a separate argument.

\item
The centered clock satisfies $\dot J_a=-F_aJ_a/2,\ F_a=F_a^*,\ \|F_a\|\le\theta,\ \tau(A_a F_a)=0$, predictably. Initially $y_a\asymp1/k$ with $k$-uniform factors and the comparison in Proposition~\ref{ini:form} holds with loss $\epsilon_{\rm in}$ and bounded sector constant. For preliminary weight comparisons impose $|\log(y_a(t)/y_a(s))|\le\delta(1+|t-s|)$ for a small fixed $\delta<1/8$, including distinct endpoints at one time. This can itself be tested as a stop. Section~\ref{part-C-P-10} improves it. The initial analytic norm is $\le q_0/4$. The concrete choice $q_0=1/2$ uses the entrance norm $1/8$.

\end{itemize}
A star on a constant allows dependence on fixed caps, $k$, and calendar constants, independently of $M,V,c_{\rm vol}$. Constants needed before $k$ will be specified separately. For any fixed $D_0>0$, except on a set of probability $\le N^{-D_0}$, the ordinary centered martingale and feedback drift on \textbf{all} admissible path pairs and prefixes obey 
\dsp{C-P-140}{\left|\int_0^t w^\top(dN+\mathcal R\,ds)z\right|
 \le C_{*,D_0}\left(\frac{\sqrt{1+\log N}}{n}
                 +\frac{1+T}{n^2}+\frac{\sqrt{1+T}}n\right)
                     \sqrt{a_i(w)a_o(z)} .}
 The three terms come from distinct arguments below. For the martingale by itself only the first is needed. Under the intervention inputs in Sections~\ref{part-C-P-8}--\ref{part-C-P-9} add $C_{*,D_0}(k\sqrt{c_{\rm vol}}+\zeta_{\rm pulse}+c_{\rm vol})+o(1)$ to this coefficient, with the exception probabilities for those inputs and the likelihood area estimate added separately. At fixed small volume coefficient the loss is fixed and can be made as small as prescribed by taking that coefficient last.

\subsection{Derivation from the common clock}\label{part-C-P-2}
Let $\Gamma=[d],\ T_{ab}^{\rm pair}=d_a d_bD_{ab},\ \mathcal L=\Gamma-T^{\rm pair}$ in counting coordinates. Below write $T_p=T^{\rm pair}$. For a normalized inverse also off the root define $\mathcal L=\operatorname{diag}(T_p{\mathbf 1})-T_p$, keeping both marginals zero. Indeed $S=I+2iC$ is unitary and 
\dsp{C-P-141}{f^\top\mathcal L g=(4n)^{-1}\operatorname{Tr}([f][g]-[f]S[g]S^*).}
 This follows from the off-diagonal entries and zero row sum. At the root the diagonal measure in this formula is $\Gamma$ before subtracting $T_p$. Tests are real. Complex Fourier tests below mean their real and imaginary components.

Use the centered innovations under the changed law. Keep the ordinary Hamiltonian control separate. Apply Lemma~\ref{both:spend} with $\iota=0$ and
$\mathsf K_a(X)=hJ_a^*J_a\operatorname{Tr}(J_a^*J_a X_{aa})/M$.
Write $Z=R^{-*}dH_{\rm cen}R^{-1}$ and suppress $ds$ in contractions $\mathbf E_0$. The Hermitian covariance in the $J$ frame is $h\mathcal T_{F_a}/M$. Since $nd_a=Mhy_a^2$, the covariance of $Z_a$ is $\mathcal T_{F_a}/(nd_a)$, with eigenvalues $(1+F_{a,l}+F_{a,j})/(nd_a)$ in an eigenbasis of $F_a$. Thus
\dsp{C-P-142}{\mathbf E_0 Z_a X Z_a=d_a^{-1}((I+F_a)\tau X+I\tau(F_a X)),\qquad
 \mathbf E_0|\operatorname{Tr} Z_a X|^2\le C(n d_a)^{-1}\|X\|_{\rm HS}^2 .}
 Different groups have orthogonal innovations. No conditioning on eventual success is admissible in this calculation.

In Lemma~\ref{both:jacobian} the pure square cancels $G\dot{\mathsf K}(G)G$. For clarity, the two contributions in the middle of the square at $a$ are
\[
  \mathbf E_0 Z_a(d_a U_{aa}) Z_a
  =\tau(U_{aa})(I+F_a)+\tau(F_aU_{aa})I .
\]
The first cancels differentiation of $hJ_a^*J_a$, the second differentiation of the two trace factors $J_a,J_a^*$. The latter scalar is real by $\tau(F_a A_a)=0$.
Write $u_a+v_a\,ds=d_a^{-1}\tau(R\,dG\,R^*)_{aa}^{\rm count}$ for the remaining implicit response with the frame held fixed. Since $\mathscr S(X)=\tau(X)I$, taking these traces in the lemma gives the same scalar operator $I-\mathcal Q$ at both orders. Its inverse exists for any fixed gap $\|\mathcal Q\|\le q_0<1$ in this symmetry. Thus
\dsp{C-P-143}{\begin{aligned}
 R\,dG\,R^*&=-C(Z-[u])C+C\mathcal V C\,ds,\\
 u&=(1-\mathcal Q)^{-1}\omega,\qquad \omega_a=-\tau(CZC)_{aa},\\
 \mathcal V&=[v]+\mathcal B,\quad
 \mathcal B=\mathbf E_0([u]C[u]-ZC[u]-[u]CZ),\\
 v&=(1-\mathcal Q)^{-1}g,\qquad g_a=\tau(C\mathcal B C)_{aa}.
\end{aligned}}
 Diagonal kernels on the right are densities. The explicit change of $J$ contributes $-y_a\tau(A_aF_a)$ to $\dot y_a$, hence $dy_a/y_a=\Im u_a+\Im v_a\,ds$. By orthogonality \eqref{formula:C-P-143} splits into linear innovations and additive contractions per unit source cell. A control contributes just the first variation with its own implicit scalar response.

Set 
\dsp*{C-P-144}{(B_o)_{ab}=d_b\tau(F_aU_{ab}U_{ab}^*),\quad
 (B_i)_{ab}=d_b\tau(F_aU_{ba}^*U_{ba}),\quad D_\sigma z=\dot z+B_\sigma z .}
By Proposition~\ref{spa:models} both transports annihilate constants, with entrywise majorants $\theta P,\theta P^*$ in the respective orientations. The bare exterior derivative $-(I+F)/2$ on each leg contributes $-2T_p-\Gamma B_o-B_i^\top\Gamma$ to the pair drift. The $-CZC$ square gives $T_p\Gamma^{-1}T_p+B_i^\top T_p+T_pB_o$ by \eqref{formula:C-P-142} at the join. The bare measure derivative is $-\Gamma$. Subtraction gives exactly
\dsp{C-P-145}{d\mathcal L=(-\mathcal L\Gamma^{-1}\mathcal L+B_i^\top\mathcal L+
                  \mathcal L B_o)\,ds+dN+\mathcal R\,ds+d\mathcal L_{\rm ctl}.}
 For \eqref{formula:C-P-141} take real derivatives along 
\dsp*{C-P-146}{[\sqrt{1+\Im e}](C^{-1}+Z'-[e])^{-1}[\sqrt{1+\Im e}].}
 Denote the derivatives for Hermitian $Z'$ and for $e$ by $\partial_Z,\partial_e$ in their indicated directions. The first variation at $(Z,u)$ is $dN$. The rest of the ordinary drift in \eqref{formula:C-P-145} is $\mathcal R=\partial_v\mathcal L+\mathbf E_0(\partial_Z\partial_u\mathcal L+\tfrac12\partial_u^2\mathcal L)$. This follows by expanding the inverse and both square roots, with the pure $Z$ square already accounted for. Each variation separately has zero marginals.

For absolutely continuous paths fixed at changes let 
\dsp{C-P-147}{E_0(v)=(\Im m_{\rm sc})^2 v^\top(I-S_{\rm var})v,\quad
 E_*(f)=\inf_v(E_0(v)+\|f-v\|_{2,c(0)}^2),\qquad
 a_\sigma(z)=kE_*(z_0)+\int_0^t\|D_\sigma z\|_{2,d}^2 ds .}
Here $v$ is a site field repeated in the groups, and $E_0\asymp\|\nabla v\|_2^2$ by fixed ellipticity and finite range. For $z_t=g,\ D_oz=\Gamma^{-1}\mathcal L z$, substitute \eqref{formula:C-P-145} in \eqref{spa:primitive}. Lemma~\ref{spa:identity} gives
\dsp{C-P-148}{w_t^\top\mathcal L_t g=w_0^\top\mathcal L_0 z_0+
 \int_0^t\langle D_iw,D_oz\rangle_d\,ds+
 \int_0^t w^\top(dN+\mathcal R\,ds+d\mathcal L_{\rm ctl})z
       +\sum w^\top\Delta\mathcal L z.}
 The ordinary $dN$ pairing for paths selected afterwards is defined pathwise by the product rule against the continuous primitive. At fixed system size all finite-action paths on a stopped interval have finite variation. The linear terminal problem is pathwise solvable since the coefficients are bounded there.

\subsection{Scalar estimates from one innovation cell}\label{part-C-P-3}
We prove the estimates used in Chapter~\ref{p:C-A}, Section~\ref{p:C-H} and Chapter~\ref{ch:waves} at a single state. Only the two column bounds with weight $R^{200}$, bounded cell mass and packing, a fixed gap $q_0<1$, the high row deficit of Section~\ref{part-C-P-1} and the pair bound \eqref{formula:C-P-139} with exponent $40$ in place of $72$ are needed here. In particular, this calculation requires no conclusion about spatial transport or persistence of the stops.

In Sections~\ref{part-C-P-3}--\ref{part-C-P-4} restrict $Z$ to one unit cell $i$. Put $w_j(a)=R_{ia}^j$, $r_a=\Im u_a$ and $\sigma_a=(\mathbf E_0|u_a|^2)^{1/2}$. The threshold $r$ in Section~\ref{part-C-P-1} has no index. We claim
\dsp{C-P-149}{\begin{aligned}
 \Big\|\int_a f_a u_a\Big\|_{\rm sd}&\le C_* n^{-1}\|w_{-20}f\|_2,\quad
 \|w_{20}\sigma\|_2+\sup_a w_{20}(a)\|r_a\|_{\rm sd}\le C_* n^{-1},\\
 \|w_{16}v\|_2&\le C_*n^{-2},\\
 \|w_8\Im v\|_\infty+
 \|w_8 C\mathcal V w_8\|_{\rm HS}+\|w_8\mathcal V C w_8\|_{\rm HS}
 &\le C_* n^{-1}.
\end{aligned}}
 The subscript ${\rm sd}$ denotes the instantaneous Gaussian standard deviation. All assertions here are inequalities for frozen coefficients.

Two oriented column bounds give $\|(\Im C)_{ab}\|\le C_*R_{ab}^{-100}$ by factoring $C^*C$ and assigning the distance to one or the other leg. Low polynomial conjugations of $C,C^*$ are bounded. Indeed their cell blocks have norm $O_*(R_{JK}^{-200})$ by the weighted column and Cauchy--Schwarz on the input cell. Sum on the cell grid. For $\mathcal Q$, the absolute kernel is bounded by the doubly stochastic $D_s$ of Section~\ref{part-C-P-1}. Hence 
\dsp*{C-P-150}{\|1_J\mathcal Q^m1_K\|\le
 \min(q_0^m,C_*(1+m)^{160}R_{JK}^{-160}) .}
 The second bound follows by summing in each direction using the displacement moment of an $m$-step chain, with $(\sum l_i)^{160}\le m^{159}\sum l_i^{160}$. Taking the geometric mean and summing gives order 80 cell decay of the inverse. This transfers positive and negative $L^2$ weights through 20, also for vector-valued noise coefficients.

For the bare dual variance in \eqref{formula:C-P-143} use \eqref{formula:C-P-142} and 
\dsp*{C-P-151}{\left\|\int_a U_{la}f_a U_{al}\right\|_{\rm HS}^2
 \le C_* n \int_a |f_a|^2 D_{al}}
 by the row bound at $l$. Multiply by $C/n^3$ and integrate over $l\in i$, using the displacement moment at $a$. Also 
\dsp*{C-P-152}{\|\omega_a\|_{\rm sd}^2\le Cn^{-2}\int_{l\in i}\Psi_{al}\Psi_{la}.}
Indeed $\|U_{la}U_{al}\|_{\rm HS}^2\le n\Psi_{la}\Psi_{al}$ by Schatten H\"older. Integrating uses exactly
\[
 \int_a w_{20}(a)^2\|\omega_a\|_{\rm sd}^2
 \le \frac{C_*}{n^2}\int_{l\in i,a}R_{al}^{40}
             (\Psi_{al}^2+\Psi_{la}^2)\le C_* n^{-2}.
\]
Transfer the two bounds to $u$ by the adjoint inverse on $f$ and the inverse on Gaussian coefficients, respectively. For the bare imaginary part write $U_{al}=U_{la}^*+2i(\Im C)_{al}$. The first trace is real. The other has test matrix with squared Hilbert--Schmidt norm $\le C_* n D_{la}R_{al}^{-200}$, proving the pointwise estimate for $\Im\omega$.

For $H=\Re C,\ B=\Im C,\ P^R_{ab}=\tau H_{ab}H_{ba},\ D^B_{ab}=\tau B_{ab}B_{ba}$, we have $P^R+D^B=D_s,\ \Re\mathcal Q=P^R-D^B$. Split $P^R=P_h+P_l$ on $D_s>r$ and its complement. If $(1-\mathcal Q)z=f$, then 
\dsp*{C-P-153}{(1-P_h)\Im z=\Im f+(P_l-D^B)\Im z+(\Im\mathcal Q)\Re z .}
 The last three kernels have uniformly bounded $L^2$ rows with weight $R_{ab}^{20}$, by $P_l\le r$, the bound on $B$, and $|\Im\mathcal Q|\le2\sqrt{P^R D^B}$. The inverse on the left preserves the corresponding supremum weight by interpolating the geometric row deficit with the displacement estimate for its powers. Apply this with $z=u$, using the integrated noise bound. This proof does not use a pointwise estimate on $\Re u_a$.

For the drift denote the three contractions in $\mathcal B$ by $D_0-T_1-T_2$, in the order of \eqref{formula:C-P-143}. In density coordinates $(T_1)_{la}=G_{la}U_{la},\ (T_2)_{al}=U_{al}G_{la}$ where $G_{la}=\mathbf E_0 Z_l u_a$ in this paragraph. Orthogonality and \eqref{formula:C-P-142} give 
\dsp{C-P-154}{\int_l\|G_{la}\|_{\rm HS}^2\le C\sigma_a^2/n.}
 For instance take the adjoint of the map from Hermitian tests with squared norm $\int_l\|\cdot\|_{\rm HS}^2$ to their integrated pairings with $Z$. Its norm is $\le C/\sqrt n$.

Write $w=w_8$. The column at $a$ of $CT_1$ is the composition of $U_{\cdot a}$ with the row of operators $C_{\cdot l}G_{la}$, $l\in i$. The latter has squared HS norm after output weighting by $w_{16}$ at most $C_*\int_l\|G_{la}\|_{\rm HS}^2$. Thus $\|w_{16}CT_1 w\|_{\rm HS}\le C_*n^{-3/2}$. The transposed estimate holds for $T_2 C$ by taking adjoints and conjugating the scalars. On the other side, 
\dsp*{C-P-155}{\|(T_1 C)_{l,\cdot}w\|_{\rm HS}^2
 \le \left(\int_a w(a)^2\|G_{la}\|_{\rm HS}^2\right)
       \left(\int_a w(a)^{-2}\|U_{la}C_{a,\cdot}w\|_{\rm HS}^2\right).}
 The last parenthesis is $O_*(n)$ by the row operator bound and Ward. Integrate over $l\in i$ to obtain $\|wT_1 Cw\|_{\rm HS}\le C_*n^{-1}$, also for $CT_2$. For $CD_0$ use $\|w_{16} C[u]\|\le C_*\|w_{16}u\|_2$ by Cauchy--Schwarz with columns, and $\|C[u]w\|_{\rm HS}\le C_*\sqrt n\|wu\|_2$. This gives the stronger $n^{-3/2}$ rate, in reverse order for $D_0C$ as well. In the diagonal trace defining $g$, pair the favorable product in each term with the remaining bounded column or row. For example 
\dsp*{C-P-156}{|\tau(CT_1 C)_{aa}|^2\le C_*n^{-1}\|(CT_1)_{a,\cdot}\|_{\rm HS}^2 .}
 This yields $\|w_{16}g\|_2\le C_*n^{-2}$, hence the same for $v$. The contribution of $[v]$ to the last two HS norms in \eqref{formula:C-P-149} costs $C_*\sqrt n\|w^2 v\|_2$.

For the pointwise imaginary drift one needs $\|w(\Im\mathcal B)w\|\le C_*n^{-1}$. In the skew difference of $T_1+T_2$ the factors involving $B$ use \eqref{formula:C-P-154} and its bounded kernel. The others contain $G'_{la}=\mathbf E_0 Z_l r_a$. For example 
\dsp*{C-P-157}{\left|\int_a w(a)G'_{la}U_{la}x_a\right|^2
 \le n\int_a w(a)^2\|G'_{la}\|_{\rm HS}^2|x_a|^2 .}
 Integrate over $l\in i$ and use \eqref{formula:C-P-154} for $r_a$ and its pointwise bound. The other term follows by adjunction. In $D_0$, the $B$ term costs $C_*\mathbf E_0\|wu\|_2^2$. Each other term has a multiplier $r$ at an end. Use $\mathbf E_0\|w[r]x\|_2^2\le C_*n^{-2}\|x\|_2^2$ and $\mathbf E_0\|w[u]C^{(*)}\|^2\le C_* n^{-2}$. Finally 
\dsp*{C-P-158}{\Im(C\mathcal B C)=C^*(C\mathcal B+(C\mathcal B)^*+\Im\mathcal B)C}
by $\Im C=C^*C$. The identity holds with any $H$ replacing $\mathcal B$, by expanding the two occurrences of $C^*C=(C-C^*)/(2i)$. For $Y_a=U_{\cdot a}$ the triangle inequality and column bound give $\|w^{-1}Y_a\|\le C_*/w(a)$. Testing the identity on these columns therefore bounds $w(a)\|\Im(C\mathcal B C)_{aa}\|$ by $C_*/n$. Take the normalized trace and apply the split inverse above to obtain $\|w\Im v\|_\infty\le C_*/n$. This proves \eqref{formula:C-P-149}. Repeating the identity with $H=\mathcal V$ gives
\[
 \sup_a w(a)\|\Im(C\mathcal V C)_{aa}\|\le C_*/n .
\]
Indeed $\|w C[v]w\|_{\rm HS}\le C_*\sqrt n\|w_{16}v\|_2$ and the imaginary multiplier uses just $\|w\Im v\|_\infty$ on one side.

\hypertarget{cell-feedback}{\textbf{A common bound for the middle factor.}}
We give a single estimate for Chapters~\ref{p:C-A} and~\ref{ch:waves}. Use superscript
$i$ for one source cell, $w_j(a)=R_{ia}^j$ and
$\mathcal V^i=[v^i]+\mathcal B^i$. A hat denotes conjugation by a
positive scalar weight for which both directional $L^2(d)$ column
bounds of $\widehat C$ are $O_*(1)$. This is the only weighted
hypothesis on the conjugated kernel. For $\sharp$ denoting the
operator or its adjoint, we claim
\begin{equation}\label{feedback:middle}
 \|w_{20}(\widehat{\mathcal B^i})^\sharp x\|_2
       \le C_*n^{-1}\|w_{-20}x\|_\infty .
\end{equation}
Normalize the rightmost norm to one. With $G_{la}=\mathbf E_0 Z_lu_a^i$
as in \eqref{formula:C-P-154}, equations \eqref{formula:C-P-149}--\eqref{formula:C-P-154} give
\[
 \int_{l\in i,a}w_{20}(a)^2\|G_{la}\|_{\rm HS}^2\le C_* n^{-3}.
\]
For $T_1$ the output $l$ lies in $i$. At that label apply
Cauchy--Schwarz in $a$ using
$\int_a\|\widehat U_{la}\|_{\rm HS}^2\le C_*n$. For $T_2$ the input
$l$ lies in $i$, so apply the directional row bound at $a$ to
$(G_{la}x_l)_{l\in i}$. In detail,
\[
 \begin{aligned}
 \|w_{20}\widehat T_1 x\|_2^2
 &\le C_*n\int_{l\in i,a}\|G_{la}\|_{\rm HS}^2 |x_a|^2
      \le C_*n^{-2},\\
 \|w_{20}\widehat T_2 x\|_2^2
 &\le C_*\int_{l\in i,a} w_{20}(a)^2\|G_{la}\|_{\rm HS}^2 |x_l|^2
      \le C_*n^{-3}.
 \end{aligned}
\]
Adjunction exchanges these two arguments. For $D_0$, Cauchy--Schwarz
in the Gaussian variables and the row bound give
\[
 \|w_{20}\widehat D_0 x\|_2\le
 C_*(\mathbf E_0\|w_{20}u^i\|_2^2)^{1/2}
     (\mathbf E_0\|[u^i]x\|_2^2)^{1/2}\le C_*n^{-2},
\]
also with the adjoint. This proves \eqref{feedback:middle}.

For cells $I,J$ put $x_J=\one_J x$. The two useful forms are
\begin{equation}\label{feedback:dual}
 \begin{aligned}
 \sum_i\|\one_I(\widehat{\mathcal V^i})^\sharp x_J\|_2
    &\le C_*n^{-1}R_{IJ}^{-20}\|x_J\|_\infty,\\
 \sum_i\|\one_I(\widehat{\mathcal V^i})^\sharp x_J\|_1
    &\le C_*n^{-1}R_{IJ}^{-20}\|x_J\|_2 .
 \end{aligned}
\end{equation}
For $\mathcal B^i$ the first bound follows by summing
$R_{Ii}^{-20}R_{iJ}^{-20}$, since one distance is at least half the
distance from $I$ to $J$ and the other factor is summable by packing.
For $[v^i]$ only $I=J$ occurs, with cost
$C_* n^{-2}R_{Ii}^{-16}$ by \eqref{formula:C-P-149}. Dualize each individual cell
operator before summing to obtain the second line with the same
bounds. Thus both estimates also allow a different input for each
$i$, using the supremum of its indicated norm on $J$.
The diagonal term only needs the weight $16$ because it transfers
no mass between distinct cells.

\subsection{Brackets and drift of the ordinary form}\label{part-C-P-4}
For a fixed insertion label $x$ let $F_x=[f-f_x],\ G_x=[g-g_x],\ H_x=Z_x-u_x I$, where the clock matrix is unrelated to this test multiplier. The differential from that insertion is balanced separately by \eqref{formula:C-P-141}. Center both tests at $x$ before differentiating. The two leg derivatives disappear because the centered tests vanish there. Differentiating $\Im C$ on the diagonal and the two factors of $T_p$ gives 
\dsp{C-P-159}{f^\top dN_i g=\int_x
 \left\{2\Re\tau H_x(C G_x C^* F_x C)_{xx}
                 -\Im\tau H_x(C F_xG_x C)_{xx}\right\}.}
 Here $N_i$ is the form noise due to the source cell $i$. For an arbitrary deterministic matrix field $K$ at this state, \eqref{formula:C-P-142}, \eqref{formula:C-P-149} and $|\tau K|^2\le 2\|K\|_{\rm HS}^2/n$ show 
\dsp{C-P-160}{\mathbf E_0\left|\int_x\tau H_x K_x\right|^2\le
 C_*n^{-3}\int_x R_{ix}^{-40}\|K_x\|_{\rm HS}^2 .}
 This uses the squared triangle inequality between the two correlated terms. Put $o_x(f)=\sup_y R_{xy}^{-20}|f_y-f_x|$. Each diagonal product in \eqref{formula:C-P-159} has operator norm $\le C_*o_x(f)o_x(g)$ by weighted columns at the endpoints. Therefore 
\dsp{C-P-161}{\mathbf E_0|f^\top dN_i g|^2\le C_*n^{-2}
                  \int_x R_{ix}^{-40}o_x(f)^2 o_x(g)^2.}

For an arbitrary input let $A=\Gamma^{-1}dN_i$ or $\Gamma^{-1}dN_i^\top$. The same bound below holds for $A=\Gamma^{-1/2}dM_i\Gamma^{1/2}$ for the counting analytic martingale $M_i$ or its transpose. For $W=1$ or $W_b=R_{bp}^{24}$, with any center $p$, 
\dsp{C-P-162}{\mathbf E_0\int_b W_b|(Af)_b|^2
       \le C_* n^{-2}\int_y R_{iy}^{-12}W_y|f_y|^2 .}
 To see all the terms for the transposed form, put $g=e_b/d_b$ in \eqref{formula:C-P-159}. The contributions are 
\dsp*{C-P-163}{2\Re\int_x\tau H_x U_{xb}(C^* F_x C)_{bx}
 -\Im\int_x (f_b-f_x)\tau H_x U_{xb}U_{bx}
 +\Im\tau H_b(C^* F_b C)_{bb}.}
 For the final summand combine the two subtraction terms by $CC^*=(C-C^*)/(2i)$. Interchanging the tests in \eqref{formula:C-P-159} gives the other orientation, with triple term $(C F_x C^*)_{xb}U_{bx}$ after renaming the input and last term involving $CF_bC^*$. In $Q_{ab}=\tau(C_{ab}^{\rm count}C_{ba}^{\rm count})/\sqrt{d_ad_b}$ the $y$ factors cancel identically. Differentiating gives just the two uncentered triples with $C[f]C$ in place of the quadratic product and corresponding opposite outside kernels.

For the first triple consider $L_{bx}=(C^*[f]C)_{bx}$. Then $L_{bx}L_{bx}^*\preceq C_*\int_y |f_y|^2 U_{yb}^*U_{yb}$ by the bounded column at $x$. Insert this into \eqref{formula:C-P-160} for $K_x=U_{xb}L_{bx}$, using 
\dsp*{C-P-164}{R_{ix}^{-40}W_b\le R_{iy}^{-12}W_yR_{xb}^{12}R_{by}^{36}.}
 Sum first in $x$ using $\int_x R_{xb}^{12}U_{xb}^*U_{xb}\preceq C_*I$, then in $b$ by the weighted trace moment at $y$, which costs $C_*n$. A row in place of a column uses the other Section~\ref{part-C-A-1} orientation, including for the analytic terms. The $f_x$ subtraction uses the bounded $B_{bx}$ in place of $L_{bx}$ and the row moment at $x$.

For the quadratic term write $U_{bx}=U_{xb}^*+2iB_{bx}$. The $B$ part uses \eqref{formula:C-P-160} with squared HS bound $C_*nD_{xb}R_{xb}^{-200}$ before the scalar difference. The other bare trace is real. The remaining square costs 
\dsp*{C-P-165}{C_*n^{-2}\int_x R_{ix}^{-40}D_{xb}|f_b-f_x|^2}
 by Jensen and the pointwise imaginary estimate. In the last summand the bare trace is again real, and the squared normalized trace of $C^*F_b C$ at $b$ is $\le\int_y D_{yb}|f_y-f_b|^2$. All these bounds integrate to \eqref{formula:C-P-162} by moving weights along the single edge and using both displacement moments. This step avoids any unaveraged $\Psi^2$ assumption.

We next prove two deterministic bounds for the feedback drift from $i$. Let $J(x)$ denote an epoch cell of side comparable to $\ell$. In the second estimate suppose $|f_y-f_x|\le\alpha_{J(x)}R_{xy}^3$, and likewise for $g,\beta$. Then 
\dsp{C-P-166}{\begin{aligned}
 \sum_b R_{ab}^3\big(|\mathcal R_{i,ab}|+|\mathcal R_{i,ba}|\big)
    &\le C_* n^{-1}d_a R_{ia}^{-8},\\
 |f^\top\mathcal R_i g|&\le C_* n^{-2}\sum_J R_{iJ}^{-8}\alpha_J\beta_J.
\end{aligned}}
 For the first use density kernels of 
\dsp*{C-P-167}{A_0=-CZC,\quad A_1=C[u]C+\tfrac12\{[r],C\},\quad
 Y=C\mathcal V C+\{[\Im v/2-\mathbf E_0 r^2/8],C\}
 +\tfrac14\mathbf E_0[r]C[r]+\tfrac12\mathbf E_0\{[r],A_0+C[u]C\}.}
 Here $\{\ ,\ \}$ denotes the anticommutator and $Y$ is the extra drift of $C$. In either orientation, 
\dsp*{C-P-168}{\left(\mathbf E_0\|(A_j)_{a,\cdot}w_8\|_{2,\rm HS}^2\right)^{1/2}
 \le C_*n^{1/2-j}R_{ia}^{-8}\quad (j=0,1).}
 For $A_0$, \eqref{formula:C-P-142} gives $C_*n\int_{l\in i}D_{al}D_{lb}$ for the squared block norm. Use both moments. For $C[u]C$ use $\|C_{a,\cdot}w_{-8}\|\le C_*R_{ia}^{-8}$ and $\mathbf E_0\|w_8[u]Cw_8\|_{\rm HS}^2\le C_* n\|w_{16}\sigma\|_2^2$. End multipliers use the pointwise $r$ estimate. The unweighted row or column norm of $Y$ at $a$ is $\le C_* n^{-1/2}R_{ia}^{-8}$, using \eqref{formula:C-P-149} with the outside row bound for the first term and Cauchy--Schwarz blockwise for the others. In the trace product with $Y$ put the third displacement power on $C$. Every quadratic correction has at least one $A_1$, so the weighted bounds just proved handle $R_{ab}^3\le R_{ia}^3R_{ib}^3$. Include the diagonal $d_a(2\Im v_a+\mathbf E_0r_a^2)$. This gives the first line of \eqref{formula:C-P-166}. For the analytic feedback drift $Y_i^Q$, use opposite blocks instead of adjoints and omit all scalar leg derivatives. The identical bound gives 
\dsp{C-P-169}{\sum_b\sqrt{d_b/d_a}\left(|Y^Q_{i,ab}|+|Y^Q_{i,ba}|\right)
 \le C_*n^{-1}R_{ia}^{-8}.}

For the second line of \eqref{formula:C-P-166} differentiate \eqref{formula:C-P-159} with $H_b=-u_b I$, renaming the first insertion $b$. The $\partial_v$ term follows at once by \eqref{formula:C-P-149} on cells. For $\partial_Z\partial_u$ replace one $C$ by $-CZC$, or use the adjoint. From $b$ to the new insertion $x$ each arm $X$, with orientations adjusted, has 
\dsp*{C-P-170}{\left(\int_x\|X_{xb}\|_{S_4}^4\right)^{1/4}
 \le C_* n^{1/4} b_b^{1/2}\times
       \text{the oscillation factors assigned to that arm}.}
 A single kernel uses \eqref{formula:C-P-139} at that label, retaining the factor $b_b$. Any attached differences on a single arm cost at most six displacement powers. Longer arms have operator norm $\le C_*R_{xb}^{-12}$ times the assigned factors. Indeed transfer twelve powers across the at most three kernels and the six powers from the two differences to the weighted endpoints and intermediate factors. For a middle factor the operator with kernel $R_{yz}^p U_{yz}$ for $p\le18$ is bounded by cell summation using the directional estimate and Cauchy--Schwarz on each input cell. Equivalently use the bounded conjugations by $R_{\cdot b}^{\pm p}$ and the two endpoint bounds. By \eqref{formula:C-P-142} and $S_4S_4\subset S_2$, the standard deviation of the unnormalized trace between the two arms at $Z$ is at most $C_* b_b\alpha_{J(b)}\beta_{J(b)}$. The outer trace supplies $1/n$, and $\int_{b\in J} b_b\sigma_b\le C_* n^{-1}R_{iJ}^{-20}$ by \eqref{formula:C-P-139}, \eqref{formula:C-P-149}.

For $\partial_u^2$ replace one $C$ by $A_1$ or its adjoint. Also differentiate $u_b/(1+t\Im u_b)$ at zero, the local direction in the newly normalized frame. The terms at $b$ alone cost $C_*\sigma_b^2$ times the two oscillations. In a two-label term the covariance costs $\sigma_b\sigma_x$. After the oscillations the normalized trace kernel is bounded by 
\dsp*{C-P-171}{C_*\big(R_{bx}^{-12}+R_{bx}^{12}(D_{bx}+D_{xb})\big).}
 For two single arms this is trace Cauchy--Schwarz. For a longer arm use the preceding operator bound with extra decay if needed and the inequality $2pq\le p^2+q^2$. A scalar multiplier at an intermediate endpoint splits a product in the same way. The displayed kernel is Schur bounded in $d$, so pairing $1_J\sigma$ with $\sigma$ costs $C_*n^{-2}R_{iJ}^{-20}$. This proves \eqref{formula:C-P-166}.

\section{Path estimates for the ordinary evolution}\label{transport:path}
\subsection{Deterministic decomposition on the two moving path spaces}\label{part-C-P-5}
\hypertarget{moving-grid}{}The decomposition in this subsection works for either symmetry. It uses only the initial site energy and mass bounds, the time comparison \eqref{formula:C-P-172}, upper cell masses, and the velocity and displacement bounds in Definition~\ref{spa:actions}. The two velocities may coincide.

Choose $r_0\in[\ell_0,2\ell_0)$ so $r_J=2^Jr_0=L_{\rm tor}$, and put $r_j=2^jr_0$. We can assume $r_0\ge2$. Use half-open squares $\mathcal Q_j$ on the continuum torus with a common grid origin. Assign each lattice site to its unique square. The side lengths and corners need not be integral, and $|Q|=r_j^2$ denotes continuous area. Use shortest periodic integer offsets for translates $Q+r_jl$, breaking ties deterministically.

Take $s_m=2m\log2$, $I_m=[s_m,s_{m+1}]$ truncated at the horizon or the prefix. Then $\ell\asymp r_m$ on $I_m$ and $m\le J$ since $\ell\le L_{\rm tor}$. We do not subdivide epochs at ordinary blocks or checks. Write $d_m=d(s_m)$. At each boundary take a single common cut through the slots, assigning each discrete change to exactly one epoch. Either one-sided choice works. The provisional temporal comparison gives
\dsp{C-P-172}{d(s,a)\asymp d_m(a)\quad(s\in I_m),\qquad
 d_{m'}(a)\le C e^{-c_0(m'-m)}d_m(a)\quad (m'\ge m)}
 for numerical $c_0>0$. In particular all weight changes inside a single epoch are allowed in the next argument. A final time on an epoch boundary may also be represented by the preceding epoch.

Fix a path $z$ with index $\sigma=i$ or $o$. Denote its initial minimizing site field by $u$, dropping the innovation notation for this subsection. The positive initial site masses ensure uniqueness. Ellipticity and the bulk bound give $\|\nabla u\|_2^2\le C E_0(u)$ for forward lattice differences in counting norm. On each side separately solve the adapted equation
\dsp*{C-P-173}{\dot\xi_a=-\sum_b (B_\sigma)_{ab}
     (l_{ab}+\xi_b-\xi_a),\qquad \xi_a(0)=0 ,}
 where $l_{ab}$ is a fixed shortest lift of $x_b-x_a$. No jumps are made in $\xi$. The displacement bound follows from $\|\xi(t)\|_\infty\le\theta\int_0^t(I_8\ell_s+2\|\xi(s)\|_\infty)\,ds$. Since $\ell_s$ grows at rate $1/2$, $|\xi|+|\dot\xi|\le C(I_8)\theta\ell$. These paths are independent of the choice of $z$ in the sense that the matrix trajectory alone determines them.

\hypertarget{moving-fourier}{}Let $u_j$ be the trigonometric extension of the lattice Fourier cutoff $\chi(r_j p)\widehat u(p)$ on $p\in(2\pi/L_{\rm tor})\mathbb Z^2\cap[-\pi,\pi)^2$, with smooth real even $\chi$ equal to one on the unit ball and zero outside radius two. Put $h_j=u_j-u_{j+1}$, so $u_J$ is constant. For $Q$ at level $j<J$ define
\dsp*{C-P-174}{A_Q^2=r_j^{-2}\sum_x (1+\operatorname{dist}(x,Q)/r_j)^{-20}|h_j(x)|^2 .}
 Then 
\dsp{C-P-175}{r_0^{-2}\|u-u_0\|_{\ell^2}^2+\sum_{j,Q}A_Q^2\le C\|\nabla u\|_2^2 .}
Indeed the weights sum to a bounded amount at each level, the bands $1/2\le r_j|p|\le2$ have bounded overlap, and the lattice difference symbol dominates $c|p|$ on the frequency square. Parseval also controls the first term since its multiplier vanishes on $r_0|p|\le1$.

On any fixed enlargement of $Q$, the rescaled derivatives of $h_j$ through order ten are $O(A_Q)$. Reproduce the detail from site samples using a smooth frequency cutoff equal to one on its band and supported in $|p|\le3/r_j<\pi$. The derivative kernel of order $i$ at $v$ is bounded by $C_B r_j^{-2-i}(1+\operatorname{dist}(v,0)/r_j)^{-B}$ for every fixed $B>2$, by periodizing the rapidly decaying rescaled Euclidean inverse transform and using $r_j\le L_{\rm tor}$. Take $B$ large and apply Cauchy--Schwarz with the defining weight of $A_Q$. For a positive order derivative of $u_j$ use the same bound with $i-1$ on a component of $\nabla u$. The factor $ip_l/(e^{ip_l}-1)$ converts a forward difference to a derivative and has uniformly bounded rescaled derivatives on the multiplier support.

Extend $|\nabla u|$ by unit squares and let $G_u$ be its centered maximal average over squares on the periodic extension. Then $\|G_u\|_{L^2}\le C\|\nabla u\|_2$. Sides above $L_{\rm tor}$ cost at most four times the torus average. For smaller squares cover a compact subset of $\{G_u>\lambda\}$ by a finite family in a fixed enlargement of a period. Select disjoint squares in decreasing order of side length. Their triples cover the family, so the measure of the level set for these smaller squares is bounded by $C\lambda^{-1}\int_{|\nabla u|>\lambda/2}|\nabla u|$. Integration in $\lambda$ gives the claim.

On a fixed enlargement of $Q'=Q+r_j l$, the rescaled derivatives through order ten, including order zero, of $u_j-u_j(x_Q)$ are bounded by
\dsp{C-P-176}{C r_j\langle l\rangle^3\inf_Q G_u,\qquad \langle l\rangle=1+|l|,}
where $x_Q$ is the center. The same holds with both occurrences of $j$ in the function replaced by $j+1$ if $j<J$. For positive derivatives sum the kernel bound in annuli of radii $2^p r_j$, $p\ge0$, about the evaluation point. The mass of $|\nabla u|$ there is at most $C r_j^2(2^p+\langle l\rangle)^2\inf_Q G_u$ by enlarging around any point of $Q$. This costs two powers of the offset. Integration along a lifted segment from $x_Q$ costs one more for the value. In particular the moved smooth part
\dsp*{C-P-177}{H_z(s,a)=u_m(x_a+\xi_a(s)),\qquad r_z(s,a)=z_a(s)-H_z(s,a) \quad(s\in I_m)}
 has oscillations as in \eqref{formula:C-P-166}, with $\beta_J=C r_m\inf_J G_u$ on level $m$ cells $J$, and $\sum_J\beta_J^2\le C\|\nabla u\|_2^2$. Use \eqref{formula:C-P-176} for both values relative to the same cell center. A bounded shift of either evaluation is included.

\hypertarget{moving-residual}{}The path bound we need is
\dsp{C-P-178}{\|\nabla u\|_2^2+
 \sum_m\left(R_m(z)^2+\int_{I_m}\|\dot r_z\|_{2,d_m}^2\,ds\right)
 \le C_* a_\sigma(z),\qquad
 R_m(z)=\|\sup_{I_m}|r_z|\|_{2,d_m}.}
Derivatives here are only inside an epoch. Since $\sum_{a:x_a=x}d_a(0)\le Ck/r_0^2$, the initial squared residual is at most $2k\|z(0)-u\|_{2,c(0)}^2+Ckr_0^{-2}\|u-u_0\|_2^2$, controlled by \eqref{formula:C-P-175} and the initial action. On entering epoch $m>0$ the residual jumps by $h_{m-1}(x+\xi)$. Its squared $d_m$ norm is at most $C_*\sum_{Q\in\mathcal Q_{m-1}} A_Q^2$ by the enlarged-square bound and the upper cell mass. These costs sum by \eqref{formula:C-P-175}.

Write $u_m=u_J+\sum_{j=m}^{J-1}h_j$. The constant contributes zero. For $j\ge m$ Taylor expand $h_j$ along the chosen lifted segments. The first order term from $B_\sigma$ cancels $\dot\xi_a\cdot\nabla h_j(x_a+\xi_a)$ exactly. For $x_a\in Q$ at level $j$ the remaining bound is
\dsp*{C-P-179}{C(I_8)\theta (\ell/r_j)^2
       \sum_l\langle l\rangle^{-6}A_{Q+r_jl}.}
 Each segment has length $O(\ell R_{ab})$. To meet a distant square requires $R_{ab}\ge c\langle l\rangle$, leaving six powers from the row moment after the two lengths. The $d_m$ mass of a $j$-square is $O_*((r_j/r_m)^2)$. Thus the $L^2(d_m)$ cost is at most $C_*\theta 2^{-(j-m)}(\sum_{Q\text{ at }j}A_Q^2)^{1/2}$. Square summation over epochs by geometric convolution proves $\sum_m\int\|D_\sigma H_z\|_{2,d_m}^2ds\le C_*\theta^2\|\nabla u\|_2^2$.

To see the absorption, put $q_m^2=\int_{I_m}\|\dot r_z\|_{2,d_m}^2$. Since $\dot r_z=D_\sigma z-D_\sigma H_z-B_\sigma r_z$, the $L^2(d)$ contractions of $P,P^*$ and the numerical bounds in \eqref{formula:C-P-172} give
$\sum_m q_m^2\le C_*a_\sigma(z)+C\theta^2\sum_m R_m(z)^2$.
Let $b_i$ be the $d_i$ norm of the jump at $s_i$, using the initial norm at zero. Coordinatewise integration and \eqref{formula:C-P-172} give
$R_m\le C\sum_{i\le m}e^{-c_0(m-i)/2}(b_i+q_i)$.
Geometric convolution then yields $\sum_m R_m^2\le C_*a_\sigma(z)+C\sum_m q_m^2$. Both coefficients in the absorption are numerical. This proves \eqref{formula:C-P-178} for small $\theta$, including truncated intervals. The same proof applies to $w$ with its own $B_i,\xi$.

\subsection{Stochastic primitives, maximal estimates and entropy}\label{part-C-P-6}
\hypertarget{moving-brackets}{}\textbf{Inputs for the martingale estimate.}
Let $N$ be the continuous form martingale, with zero row and column sums. It suffices that its instantaneous contractions satisfy
\[
 \begin{aligned}
 \mathbf E_0|f^\top dN\,g|^2
   &\le C_*n^{-2}\int_x o_x(f)^2o_x(g)^2,\\
 \mathbf E_0\int_a W_a|(Af)_a|^2
   &\le C_*n^{-2}\int_a W_a|f_a|^2,
 \qquad A=\Gamma^{-1}dN\ \text{or}\ \Gamma^{-1}dN^\top ,
 \end{aligned}
\]
for $W=1$ or $W_a=R_{ap}^{24}$ about any label $p$, where $o_x(f)=\sup_y R_{xy}^{-20}|f_y-f_x|$. In the complex case sum \eqref{formula:C-P-161}--\eqref{formula:C-P-162} over source cells by orthogonality, using $\sup_a\sum_i R_{ia}^{-12}\le C$. The proof below uses these two aggregate bounds and the decomposition of Section~\ref{part-C-P-5}. It allows equal velocities and a symmetric martingale.

Use full deterministic epochs truncated at $T$, setting all integrands to zero after the competing exit. For an unreached epoch use zero primitives and arbitrary positive initial weights. Start each martingale in the actual filtration at the deterministic epoch boundary, including all earlier auxiliary slots.

\textbf{Two remainders.} Let 
\dsp*{C-P-180}{X_s=\int_{s_m}^s\Gamma_m^{-1/2}\,dN\,\Gamma_m^{-1/2},
 \qquad \Gamma_m=[d_m].}
Both matrix brackets are bounded by $C_*n^{-2}I$ on the epoch. Use the second aggregate bound with $W=1$ on $f=\Gamma_m^{-1/2}x$ in both orientations, comparing output normalizations by \eqref{formula:C-P-172}. The epoch has bounded duration and the frozen weight requires no differentiation.

Use Lemma~\ref{lem:martingale-ineq} conditionally at the start
of the epoch. In \eqref{eq:matrix-tail}, $n_1=n_2=kV$ gives
$2kV e^{-x^2/(2v)}$ for a crossing at $x$ with bracket cap $v$.
For the vector and scalar primitives below \eqref{eq:cosh-tail}
gives $2e^{-x^2/(2v)}$ with the trace bracket cap.

Thus $\sup_m\sup_{I_m}\|X_s\|\le C_{*,D_0}\sqrt{1+\log N}/n$ outside probability $\le N^{-D_0}/10$, after increasing the constant. For $p=\sqrt{d_m}r_w,\ q=\sqrt{d_m}r_z$, ordinary integration by parts bounds $\int p^\top dX q$ by 
\dsp*{C-P-181}{\sup\|X\|\big(\sup\|p\|+\int\|\dot p\|\big)
             \big(\sup\|q\|+\int\|\dot q\|\big).}
 Each parenthesis is square summable in $m$ by \eqref{formula:C-P-178} and the bounded epoch lengths. This already controls all such pairs, with no adaptedness restriction.

\hypertarget{moving-cutoffs}{}\textbf{Universal cutoffs.} In coordinates $(v-x_Q)/r_j$ take a smooth partition by translates of a fixed bump. Divide a nonnegative compactly supported bump positive on the closed centered unit square by its periodic sum. Multiply the function by this partition element and expand in a Fourier series on a larger fixed box. Multiply each basis exponential by a second smooth cutoff supported inside this box and equal to one on the partition support. Translate, rescale and periodize on the torus. Even on the coarsest levels the overlap is bounded. The resulting functions $\phi_{Q,\nu}$ have fixed enlarged supports, supremum $O(1)$ and Lipschitz constant $C\langle\nu\rangle/r_j$ for $\nu\in\mathbb Z^2$. Summing the expansions over $Q$ reconstructs the function everywhere. Integrate by parts eight times in a largest frequency coordinate when the frequency is nonzero. This bounds the detail coefficient at $Q,\nu$ by $C\langle\nu\rangle^{-8} A_Q$ and the low pass coefficient after subtraction at $x_Q$, at $Q'=Q+r_jl,\mu$, by
\dsp{C-P-182}{C\langle\mu\rangle^{-8} r_j\langle l\rangle^3\inf_Q G_u .}
 These are continuum coefficients, independent of time inside an epoch. The cutoffs themselves are evaluated at the two appropriate moved coordinates. Their indices are deterministic, their time evolutions adapted and absolutely continuous. For $j\ge m$ a moved cutoff has 
\dsp*{C-P-183}{o_x(\phi_{Q,\nu})\le
 C\langle\nu\rangle(r_m/r_j)(1+\operatorname{dist}(x,Q)/r_j)^{-16}.}
 Use the Lipschitz bound and the length $O(\ell R_{xy})$ between lifts. Far from $Q$ a nonzero difference requires $R_{xy}\gtrsim1+\operatorname{dist}(x,Q)/r_j$.

\textbf{Two smooth arguments.} For $Q,Q'$ as above take the maximum absolute primitive on $I_m$ of $\phi_{Q,\nu}^{i\,\top}dN\,\phi_{Q',\mu}^{o}$, using superscripts for the two transports. Include the swapped choice of which argument has the detail. The total bracket is bounded by 
\dsp{C-P-184}{v_{m,Q,l,\nu,\mu}=C_* n^{-2}
 \langle\nu\rangle^2\langle\mu\rangle^2\,2^{-2(j-m)}\langle l\rangle^{-24}.}
Indeed use the first aggregate bound. One normalized distance plus one is at least $c\langle l\rangle$. It pays 24 of the 32 powers in the squared decay. Summing the remaining powers against $d$ costs $O_*((r_j/r_m)^2)$ by planar packing. This recovers two of the four small derivative powers.

\textbf{One smooth argument.} Take an output square $Q$ at level $m$, and a moved cutoff on $Q'=Q+r_ml$. Use the vector primitive 
\dsp*{C-P-185}{X^Q_s=\int_{s_m}^s 1_Q\Gamma_m^{-1/2}\,dN\,\phi_{Q',\nu}^{o}}
and its transposed counterpart on the other side. Its trace bracket is bounded by $C_*n^{-2}\langle l\rangle^{-24}$. In the second aggregate bound center $W$ at a label in $Q'$. The input has bounded $d$-mass support within a fixed enlargement and the output weight is at least $c\langle l\rangle^{24}$. Integrating against the normalized remainder by parts costs the maximal norm of this primitive times
\dsp*{C-P-186}{B_Q=\sup_{I_m}\|1_Q\sqrt{d_m}r\|_2+
               \int_{I_m}\|1_Q\sqrt{d_m}\dot r\|_2\,ds .}
 Disjoint output cells and \eqref{formula:C-P-178} give $\sum_{m,Q} B_Q^2\le C_*a_\sigma$. The moved smooth function stays \textbf{inside} the primitive. No time variation of that function is multiplied by a maximal increment.

\hypertarget{moving-square}{}\textbf{Simultaneous square estimate.} Let $Y_Q$ be the squared scalar or vector maximum divided by eight times its bracket cap, taking complex vectors in real coordinates with the trace cap for these coordinates. Integration of the vector tail gives $\mathbf E(e^{Y_Q}\mid\mathcal F_{s_m})\le 1+2\int_0^\infty e^{-3t}\,dt\le2$. For scalar arrays fix $j-m,l,\nu,\mu$ and the orientation. For vector arrays fix $l,\nu$ and the orientation. Missing indices have $Y_Q=0$. In either array different spatial levels correspond to distinct epochs. For a dyadic square $Q_0$ include itself among its descendants. Jensen with weights $|Q|/|Q_0|$ at a fixed level gives the same conditional moment bound for the level average, measurable by the end of its epoch. Conditioning from the latest epoch backwards gives
\dsp*{C-P-187}{\mathbf E\exp\left(\frac1{|Q_0|}\sum_{Q\subseteq Q_0}|Q|Y_Q\right)
 \le 2^{J+1}.}
 No independence within a level is used. We have $J=O(1+\log N)$, polynomially many choices of $Q_0$, offsets (minimum periodic representatives) and scale gaps, and countably many frequencies. Use summable failure weights proportional to $\langle\nu\rangle^{-4}\langle\mu\rangle^{-4}$, omitting an unused index. Increasing constants makes the joint failure $\le N^{-D_0}/10$, and gives 
\dsp{C-P-188}{\sum_{Q\subseteq Q_0}|Q|Y_Q\le
 C_{D_0}(1+\log N+\log\langle\nu\rangle+\log\langle\mu\rangle)|Q_0|.}
Consequently $\sum_Q |Q|Y_Q\inf_Q G^2$ is bounded by this coefficient times $\|G\|_2^2$. At each height take the maximal dyadic squares on which the infimum of $G^2$ exceeds that height. They are disjoint, lie in the level set and cover every contributing descendant. Integrate in height. This allows $G$ to depend on the entire trajectory. The number of temporal scales adds to the logarithm of the spatial count in the squared estimate.

\textbf{Summing the tests.} On epoch $m$, telescope the pair of low passes from $m$ to $J$, using a detail on the first side paired with level $j$ on the second, then level $j+1$ on the first paired with a detail on the second. The pair of constants vanishes. For a detail on $Q$, subtract the other low pass at $x_Q$ by the appropriate zero marginal. For each fixed scale gap, offset and frequency pair, the scalar estimate reduces by \eqref{formula:C-P-182}--\eqref{formula:C-P-184} to 
\dsp*{C-P-189}{C_*n^{-1}2^{-(j-m)}\langle l\rangle^{-9}
  \langle\nu\rangle^{-7}\langle\mu\rangle^{-7}
      \sum_Q A_Q r_j\sqrt{Y_Q}\inf_Q G .}
 Here the sum includes the levels with the fixed gap. By Cauchy--Schwarz, \eqref{formula:C-P-175}, \eqref{formula:C-P-188}, $r_j^2=|Q|$ and the maximal inequality this has the desired action product, with the square root of the coefficient in \eqref{formula:C-P-188}. For a mixed pair subtract the smooth value at the output center on each $Q$ before expanding, again by a zero marginal. The same estimate holds with $j=m,\ B_Q$ in place of $A_Q$, and a single frequency factor $\langle\nu\rangle^{-8}$. All remaining gap, offset and frequency sums converge absolutely with these logarithms. This proves the martingale assertion of \eqref{formula:C-P-140}.

\hypertarget{moving-pathwise}{}All integrals in the probability estimates were predictable. For a fixed moved cutoff $\Phi$ and output-restricted matrix primitive $\mathcal Y$, the vector primitive satisfies $K(s)=\mathcal Y(s)\Phi(s)-\int_{s_m}^s\mathcal Y\dot\Phi\,du$ at all times almost surely by Itô's product rule. Substitution and ordinary integration by parts identify the pairing against $dK$ with the one against $d\mathcal Y\,\Phi$ for every absolutely continuous remainder simultaneously. The same product rule applies to two cutoffs. Intersect over the countably many indices. At fixed size, the variation of a moved cutoff per label on an epoch is $O_*(\langle\nu\rangle)$ by the velocity bound. Decay to order eight gives absolute convergence in supremum plus variation. Thus coefficients selected after observation may be inserted pathwise, without a union over terminal data or trajectories.

\subsection{Summing the ordinary drift}\label{part-C-P-7}
For the smooth pair in \eqref{formula:C-P-166} the sum over source cells costs $C_*n^{-2}\sqrt{a_i(w)a_o(z)}$ per epoch by \eqref{formula:C-P-176}. For a mixed pair subtract the value of the smooth input at the rough label by the vanishing marginal, using the first line of \eqref{formula:C-P-166} with the third displacement power. After cell summation and Cauchy--Schwarz this costs $C_*n^{-1} R_m(w)\sqrt{a_o(z)}$, or its reverse, per epoch. For two remainders use both absolute marginals and \eqref{formula:C-P-172}, paying $C_*n^{-1} R_m(w)R_m(z)$. Sum by \eqref{formula:C-P-178} over $O(1+T)$ epochs. The three costs are respectively $O_*((1+T)/n^2),\ O_*(\sqrt{1+T}/n),\ O_*(1/n)$ in action units. Together with Section~\ref{part-C-P-6} this proves \eqref{formula:C-P-140}.

\section{Changes of the form at interventions and returns}\label{transport:changes}
\subsection{Controls, block changes and sparse operations}\label{part-C-P-8}
This subsection states exactly which deterministic information from the intervention estimates is used. A zero variation of either transport path is imposed throughout all jumps. At every intermediate ordinary state use the actual $d$ in a coefficient and \eqref{formula:C-P-172} only after that coefficient has been estimated.

\subsubsection{Area packing for localized balanced variations}\label{part-C-P-8.1}
Index the ordinary block subcells by $j$, with fixed enlarged squares $Q_j$ of side comparable to $\ell$ during the block. Let $X_j$ be their ordinary subactions. Use \eqref{formula:C-L-102}, \eqref{formula:C-L-106} and \eqref{formula:C-L-109}. The two costs, continuous and block end, are bounded by 
\dsp{C-P-190}{\eta_j=C_*\sqrt{\Delta X_j}/n,\qquad
 \mathfrak b=\sup_{Q_0}|Q_0|^{-1}\!
       \sum_{j:Q_j\subset Q_0}|Q_j|\eta_j
       \le C_{*,D_0} k\sqrt{c_{\rm vol}}+o(1).}
 Here $Q_0$ ranges over squares including the torus. Integer roundings and fixed enlargements only cost fixed factors. The integrated density cost of the control and the cost of
the outstanding displacement are both $\le C_*\sqrt{\Delta X_j/n}$
by \eqref{formula:C-L-109} and the bound immediately following it.
Dividing by $\sqrt n$ gives $\eta_j$. Sparse clearings are charged
separately. For the second bound in \eqref{formula:C-P-190} use
\eqref{formula:C-L-106} with $X_j^{\rm sub}=X_j$ and $c=c_{\rm vol}$.
The weights are exactly $p_j=|Q_j|/|Q_0|$ for contained squares
and zero otherwise. The second term there is
$O_{*,D_0}(\sqrt{c_{\rm vol}(1+T)}/(Mn))=o(1)$ since
$T\le c_{\rm vol}M^2$. The square union in that estimate gives
failure at most $e^{-D_0 c_{\rm vol}M^2}$ upon increasing constants.
Nonnegative costs cover all prefixes.

For each charge suppose its counting variation $K_j$ of $\mathcal L$ has both zero marginals and 
\dsp{C-P-191}{\sum_b (|K_{j,ab}|+|K_{j,ba}|)\le d_a \,d\eta_j R_{aQ_j}^{-12} .}
 Here $d\eta_j$ is a positive cost measure, with total per subcell at most \eqref{formula:C-P-190} up to constants. The analytic variation has the analogous bound with left side $\sum_b\sqrt{d_b/d_a}(|dQ_{ab}|+|dQ_{ba}|)$ and no $d_a$ on the right. The absolute log-$y_a$ change obeys that latter bound as well.

We verify this interface. For the continuous control differentiate the normalized inverse at the current state. For a block change use the simultaneous construction of Section~\ref{p:C-D}, with $V_j$ its retained Hermitian operator on the input cell, $A_j^2=\int_{l\in j}\operatorname{Tr}Z_l^2$ for the original multiplier. The required frozen deterministic outputs are the two weighted column bounds for $C_t=(I+tC\sum_j V_j)^{-1}C$ and 
\dsp*{C-P-192}{\|C_t V_j\|_{\rm HS}+\|C_t^* V_j\|_{\rm HS}\le C_* A_j\qquad(0\le t\le1).}
 For a continuous first variation at $t=0$ these follow directly by integrating the squared column estimate against $Z_l^2$. Take each partial derivative $-C_t V_j C_t$ at the same state. Its column and opposite column at $a$ have HS norm $\le C_* A_j R_{aj}^{-40}$ by restricting the adjacent column to the input cell. Thus a normalized trace pairing against the other bounded operator column costs $C_* A_j R_{aj}^{-40}/\sqrt n$, including absolute summation over the opposite label by Cauchy--Schwarz. The diagonal in $\mathcal L$ is set by the row sum, and the partial derivative is balanced because a real variation of a Hermitian shift preserves \eqref{formula:C-P-141}.

For the scalar restoration use the actual field $e=(\nu'-\nu)/y=\sum_j e_j$ in the old coordinates. The needed local bounds from the simultaneous correction are 
\dsp*{C-P-193}{\|1_I e_j\|_{2,d}\le C_* (A_j/\sqrt n)R_{Ij}^{-24},\qquad
 |\Im(e_j)_a|\le C_* (A_j/\sqrt n)R_{aj}^{-24}}
and bounded weighted columns along the interpolation for $e$.
For a finite repair, Section~\ref{part-C-D-5} gives the envelope
$E_j(a)=\widehat\eta_j e^{-b\rho_{aj}}$ with $\widehat\eta_j\le A_j/\sqrt n$.
Apply \eqref{formula:C-D-307} and use
$e^{-b\rho}\le C_b(1+\rho)^{-24}$. Splitting $e$ in proportion to
the envelopes requires no differentiability of the selected repair.
For the ordinary first variation, evaluate the Gaussian linear
coefficients in \eqref{formula:C-P-149} on the control vector of
action rate $|u_{\rm ctl}|^2$. This gives the same two bounds with
power $20$ and coefficient $C_*|u_{\rm ctl}|/n$. Both powers
suffice for the decay in \eqref{formula:C-P-191}.
For the finite repair take the partial derivative along $e_j$ of 
\dsp*{C-P-194}{[\sqrt{1+t\Im e}](I-tC_1[e])^{-1}C_1[\sqrt{1+t\Im e}].}
 The variation of each real coefficient near $t$ preserves \eqref{formula:C-P-141}. For the interior derivative use a neighboring column $Y_a$ and bound $\|1_I[e_j]Y_a h\|_1\le\|1_I e_j\|_2\|1_IY_a h\|_2$. The other factor maps $L^1(d)$ to $L^2(d)$ by the directional bound. Summing in $I$ and also treating the adjoint gives the required $R_{aj}^{-12}$ decay with coefficient $C_*A_j/\sqrt n$. Explicit scalar leg derivatives use the imaginary bound. Pairing columns in trace proves \eqref{formula:C-P-191}. For the analytic counting operator, the two scalar legs cancel the change of $\sqrt{d_a d_b}$ in the denominator. The log of $y_a$ uses just the imaginary bound. This argument applies to the full simultaneous correction irrespective of the number of subcells. It uses no favorable sign of the control.

To sum the path pairings, subtract $u_m(x_{Q_j})$ independently from each path on epoch $m$ by the two zero marginals. For a smooth part \eqref{formula:C-P-176} bounds the difference by $C r_m R_{aQ_j}^3\inf_{Q_j}G_u$, also when the square is only comparable in size to an epoch cell. Hence $\sum_a d_a R_{aQ_j}^{-12}$ times the corresponding squared difference inside the sum costs at most $C_*|Q_j|\inf_{Q_j}G_u^2$ by volume. Integrate the level sets of the infimum. Among squares above each level choose disjoint squares in decreasing size order. All squares are contained in triples of selected ones, so \eqref{formula:C-P-190} bounds the sum by $C_*\mathfrak b\|G_u\|_2^2$. For the remainders, at any fixed epoch and label $a$ one has $\sum_j\int_{I_m}R_{aQ_j}^{-12}\,d\eta_j\le C\mathfrak b$. Indeed the squares here have comparable sides and those at distance $\le 2^l r_m$ are contained in one square of area $O(2^{2l}r_m^2)$. Apply \eqref{formula:C-P-190}, then sum the decaying weights. Now \eqref{formula:C-P-172}, \eqref{formula:C-P-178} bound the remainder cost. Cauchy--Schwarz against $|K_j|$ with both absolute marginals proves the bound $C_*\mathfrak b\sqrt{a_i a_o}$ for the sum of absolute pairings. The same fixed-label estimate gives $O_*(\mathfrak b)$ per epoch for log density and for the operator norm of the sum of entrywise absolute analytic variations, by Schur with the epoch weights $\sqrt{d_m}$.

\subsubsection{Sparse clearings and common contractions}\label{part-C-P-8.2}
Use the following outputs of the sparse operation estimates in Chapter~\ref{p:C-L} and Section~\ref{p:C-D}, before any slope reset. At each successful proposed endpoint the counting operator is 
\dsp*{C-P-195}{C'=[\sqrt{\beta}](D_c C D_c+H)[\sqrt{\beta}],\qquad
 \beta_a=y'_a/y_a,\qquad |\beta_a-1|\le C_*r_a/n+\varepsilon .}
 Here $D_c$ is the positive contraction with $D_c-I$ supported on the flagged set $F$ and of local rank $r_a$, zero rank for a clearing. For each unit cell $I$, $d(F\cap I)\le d_0=e^{-\delta_F M}$. The full columns of $H,H^*$ and the columns of $C,C^*$ restricted on the output to $F$ have operator norm $\le\varepsilon=e^{-b_F M}$ with weight $R_{\cdot a}^{20}$ in the old density frame, for some fixed $b_F>0$. In the notation of \eqref{formula:C-L-125}--\eqref{formula:C-L-130}, one has $\beta=\sigma,\ D_c=S,\ H=S\Delta_C S$, with $1-\alpha_a=\tau((I-S_a^2)A_a)\le C r_a/n$ and exponentially small $\sigma-\alpha$. The restriction follows from the weak fourth guard by Hölder with cell mass and the available exponential dominating the target polynomial, summing the decaying cell bounds when $\delta_F>4\gamma$. Use the provisional bound $\zeta_{\rm pulse}=\sup_a\sum_{\rm slots} r_a/n\ll1$, later improved by the rank argument. There are polynomially many operations on the synchronous calendar.

With $E=S'-S$ these estimates imply 
\dsp{C-P-196}{\|E\|\le C_*\varepsilon,\qquad
 n^{-1}\sum_b R_{ab}^{8}(\|E_{ab}\|_{\rm HS}^2+\|E_{ba}\|_{\rm HS}^2)
 \le C_*d_a(\varepsilon^2+r_a/n).}
 For the first assertion sum cell block norms for $H,1_F C,C1_F$ by the two weighted column bounds and the uniform $O(\varepsilon)$ part of the leg change. At anchor $a$, the opposite leg change uses the restriction to $F$. The near leg $D_c-I$ has HS norm $\le\sqrt{r_a}$, and the scalar part costs $O(\sqrt n(\varepsilon+r_a/n))$. This proves the second bound.

For the two rough arguments we need the stronger trace conclusion 
\dsp{C-P-197}{\sum_b\left(\frac{|\Delta\mathcal L_{ab}|+|\Delta\mathcal L_{ba}|}{d_a}
 +\sqrt{\frac{d_b}{d_a}}(|\Delta Q_{ab}|+|\Delta Q_{ba}|)\right)
 \le C_*(\varepsilon+r_a/n).}
 Take arbitrary signs under the sum over $b$ in a column pairing. For $H$ and the opposite leg the bound follows by the operator column estimates. At the anchor the trace against $D_c-I$ costs its trace norm $\le r_a$ times the two operator norms, divided by $n$. The same calculation with the two orientations paired treats $Q$, canceling $\sqrt{\beta}$ against the counting denominator. The form diagonal uses the row sum. Sum \eqref{formula:C-P-197} at fixed $a$ on each epoch before taking any supremum. By \eqref{formula:C-P-172} and Cauchy--Schwarz on the nonnegative absolute entries, the rough pair costs $C_*(\zeta_{\rm pulse}+o(1))R_m(w)R_m(z)$. The same bound on the coefficient controls the accumulated analytic jumps in Schur norm and the absolute changes of $\log y_a$. This avoids multiplying a maximal single rank by the number of checks.

For any smooth argument $f=H_w$ use $J_A(f)=n^{-1/2}\|[[f],A]\|_{\rm HS}$. From \eqref{formula:C-P-196}, \eqref{formula:C-P-176} and the mass of $F$ per cell, 
\dsp*{C-P-198}{J_E(f)^2\le C_*(\varepsilon^2+d_0)a_i(w),\qquad
 J_S(f)^2\le C_*a_i(w).}
 For a remainder both commutators are $O_*(R_m(w))$ by the row and column sums. Put $Z=\log(S'S^*)$, anti-Hermitian, and $S_t=\exp(tZ)S$. The series at the identity and the product rule give $J_Z(f)\le C(J_E(f)+\|E\|J_S(f))$ and $J_{S_t}(f)\le J_S(f)+J_Z(f)$. Differentiating \eqref{formula:C-P-141} yields 
\dsp*{C-P-199}{w^\top\Delta\mathcal L z=-(4n)^{-1}\int_0^1
       \operatorname{Tr}([[w],Z]\,[S_t,[z]]S_t^*)\,dt ,}
 since $\operatorname{Tr}([[w],Z][z])=0$. For a smooth argument on the other side take the adjoint scattering matrices and swap the tests. Thus every pairing with at least one smooth part is exponentially small in action units. Summing over the polynomially many operations and using \eqref{formula:C-P-178} for the rough pair gives the total loss $C_*\zeta_{\rm pulse}+o(1)$. Only endpoint information enters this comparison.

\subsection{Directed changes at returns}\label{part-C-P-9}
Use \eqref{formula:C-R-536} and \eqref{formula:C-R-551} for the \textbf{whole} proposed return including the scalar shift. For every slot let $H=\Delta\mathcal L$, real and balanced. With fixed $b,b'>0$ use 
\dsp{C-P-200}{\sum_l e^{b'\rho_{al}}(|H_{al}|+|H_{la}|)
      \le C_*d_a E(a),\qquad
 E(a)=\sum_j (r_j/n)e^{-b\rho_{aj}}.}
 The row sum includes the diagonal. In this subsection $r_j$ denotes a returned rank at its assigned center, unrelated to the smoothing radii. Assume for every spatial anchor $x$ the sum over slots of the ranks of centers at scaled distance $\le M^{30}$ from $x$ is at most $C_*c_{\rm vol}M$, and the total dimension is at most $\exp(O_*(M^2))$. Thus $\sup_x\sum_{\rm slots} E(x)\le C_*c_{\rm vol}+o(1)$, also if $b$ is decreased by a fixed factor. Here and below one may use lattice anchors enlarged by one lattice step. Return slots are separated by $h_1 M+O_*(1)$. The analytic change costs $O_*(c_{\rm vol})$ per slot and the log field change at $a$ costs $C_*E(a)$. All constants here may depend on the fixed slope gaps and $k$ through \eqref{formula:C-P-200}, before choosing $c_{\rm vol}$.

We give a direct grid proof of the directed estimate. At each slot let $I$ run over an epoch grid of side comparable to $\ell$, rounding to lattice sites. Let $g_I,f_I$ be the means of the two initial minimizing fields on $I$. Subtract their extensions and write $z=g+z'$, $w=f+w'$. We claim the bound 
\dsp{C-P-201}{\sum_{\rm slots}\sum_a d_a E(a)|z'_a|^2 +\qquad
 \sum_{\rm slots}\sum_{a,b}|H_{ab}|\,|g_{I(a)}-g_{I(b)}|^2 \le (C_*c_{\rm vol}+o(1))a_o(z).}
 Indeed the remainder in \eqref{formula:C-P-178} is controlled by $\sup E$ and the separated slots. For the smooth part and its difference from a cell average use the following estimate. For $Q_j$ of side comparable to $\ell$ about center $j$, the difference of $g_I$ from the average on $Q_j$ is $\le C\ell(1+\rho_{Ij})^3\inf_{Q_j}G_u$. Apply the lattice $L^1$ Poincaré bound $\sum_D|u-u_D|\le C\,{\rm side}(D)\sum_D|\nabla u|$ on a square containing both cells, then divide by either cell area. The lattice bound follows by averaging horizontal and vertical paths between pairs in $D$. For the moved smooth value the same bound follows by summing the rapid kernel of Section~\ref{part-C-P-5} over successively doubled cells around the evaluation and using this Poincaré estimate on the enclosing squares. The smoothing kernel preserves constants. These estimates also bound the mean difference in the second sum with an extra factor $C R_{ab}^3$. Sum \eqref{formula:C-P-200} using exponential decay to pay for these powers and the volume bound. The cost for center $j$ is at most $C_*(r_j/n)|Q_j|\inf_{Q_j}G_u^2$. Integrate $G_u^2$ and use the fixed-anchor list bound over all slots. This proves \eqref{formula:C-P-201} and its transpose. Two remainders now use Cauchy--Schwarz. One remainder uses a vanishing marginal and the second sum. The symmetric part of the pairing of the cell means uses two differences.

For the remaining skew part let $D_{IJ}$ be the skew part of the cell sums of $H$. Its positive entries are a circulation, since both marginals of $H$ vanish. Subtract weighted simple directed cycles successively, each time removing an edge of minimum weight on the chosen cycle. The result expresses the pairing as a sum, with nonnegative weights, of 
\dsp*{C-P-202}{\sum_{(I,J)\in\mathcal A}(f_I g_J-f_J g_I).}
 Delete whole cycles containing an edge longer than $M^5$ cell units or with an endpoint farther than $M^5$ from every positive-rank center. Their total weight is $O(e^{-c_*M^5})$ by \eqref{formula:C-P-200} after all volume factors. Their full pairing is negligible because constants can be subtracted on each cycle, a site oscillation is $\le C L_{\rm tor}\|\nabla u\|_2$ by paths, and the number of vertices per cycle is $\le V$. All these factors and the slot count are $\exp(O_*(M^2))$.

For retained cycles the associated centers lie within distance $O(M^5)$ along consecutive edges. Each connected chain of such centers lies in a ball of radius $M^8$ in scaled units. Otherwise exploration through the first $M^2$ distinct centers fits within $O(M^7)$, contradicting the list bound. If fewer centers occur the same radius follows directly. All path lengths and distances below use the comparable grid units.

Route each oriented edge $e=(I,J)$ of one simple cycle by a shortest coordinate grid path of length $l_e$, without repeated grid edges. Then 
\dsp{C-P-203}{\sum_{e\in\mathcal A}\frac{|f_I-f_J|^2}{(1+l_e)^4}
 \le C\sum_{p\in\mathcal U_{\mathcal A}}|\nabla_{\rm grid} f(p)|^2.}
 Here $\mathcal U_{\mathcal A}$ consists of the \textbf{distinct} undirected nearest-neighbor edges used by that cycle. Indeed Cauchy--Schwarz on each path costs $l_e$. At a fixed grid edge $p$ the resulting coefficient sums at most $\sum_I(1+\operatorname{dist}_{\rm grid}(I,p))^{-3}\le C$, because the starting vertices of the simple cycle are distinct. This is the planar summability gain. Subtract one initial value of each function on the cycle. Its alternating pairing is bounded by twice the product of the sums of absolute increments. Hence by \eqref{formula:C-P-203} it costs at most 
\dsp*{C-P-204}{C\left(\sum_{e\in\mathcal A}(1+l_e)^4\right)
   \left(\sum_{\mathcal U_{\mathcal A}}|\nabla_{\rm grid} f|^2\right)^{1/2}
   \left(\sum_{\mathcal U_{\mathcal A}}|\nabla_{\rm grid} g|^2\right)^{1/2}.}
 Each nearest-neighbor difference of means squared is bounded by $C\sum|\nabla u|^2$ on the two cells and a fixed enlargement, by lattice $L^2$ Poincaré divided by cell area. These enlarged supports have bounded overlap on one grid. Apply Cauchy--Schwarz over cycles and slots with the cycle weight times $\sum_e(1+l_e)^4$. For a fixed original lattice edge charged by some cycle, all of that cycle's edges start within $M^{10}$ scaled units of this anchor. At a given slot the sum of the associated weighted lengths to the fourth power is therefore at most 
\dsp*{C-P-205}{C_*\sum_{\rho_{aj}\le M^{11}} r_j/n+O(e^{-c_* M^5})}
 by summing \eqref{formula:C-P-200} over this ball just once. Indeed the cycle weights on each edge sum to at most $D_{IJ}^+$, and the integral of each center's exponential is $O_*(1)$. The anchor bound across slots now gives 
\dsp{C-P-206}{\sum_{\rm slots}|w^\top H z|\le
       (C_*c_{\rm vol}+o(1))\sqrt{a_i(w)a_o(z)} .}
 In particular there is no factor from the largest cycle or the cluster diameter. The argument never centers individual unbalanced pieces of the frozen perturbation.

\section{Analytic gap, volume and compactness}\label{transport:closing}
\subsection{Improving the weight, analytic and mass stops}\label{part-C-P-10}
The centered estimates in this subsection hold together with \eqref{formula:C-P-140} after allocating finitely many additional fractions of $N^{-D_0}$ and increasing constants. The intervention estimates hold on the events specified in Sections~\ref{part-C-P-8}--\ref{part-C-P-9}. Put 
\dsp*{C-P-207}{\epsilon_{\rm st}=C_{*,D_0}\sqrt{1+\log N}/n,\qquad
 \epsilon_{\rm ch}=C_{*,D_0}(k\sqrt{c_{\rm vol}}+\zeta_{\rm pulse}+c_{\rm vol})+o(1).}

For $\log y_a$ the continuous bracket rate is $O_*(n^{-2})$ by \eqref{formula:C-P-149} and summation over unit cells. Its ordinary absolute drift rate is $O_*(n^{-1})$, including the quadratic correction. Use the scalar maximal inequality on each epoch at every label, and add the absolute log changes of Sections~\ref{part-C-P-8}--\ref{part-C-P-9}. Splitting any time interval into the intersected epochs gives 
\dsp{C-P-208}{|\log(y_a(t)/y_a(s))|\le
 C(\epsilon_{\rm st}+\epsilon_{\rm ch}+C_*/n)(1+|t-s|).}
 This includes any verified operation at the end of the interval. If the coefficient is below the prescribed $\delta$, the temporal comparison improves. The use of \eqref{formula:C-P-172} for the stopped estimates is thus consistent.

For the counting analytic matrix the $y$-independent formula is 
\dsp*{C-P-209}{Q_{ab}=h\,\operatorname{Tr}(J_aG_{ab}J_b^* J_bG_{ba}J_a^*)/M .}
 Put $F'_{ab}=\tau(F_a C_{ab}^{\rm count} C_{ba}^{\rm count})/\sqrt{d_a d_b}$. The ordinary equation has bare drift 
\dsp*{C-P-210}{-Q+Q^2-F'-(F')^\top+QF'+(F')^\top Q .}
 Indeed differentiating $h,J_a^*J_a,J_b^*J_b$ gives the negative terms and the three placements in the quadratic contraction \eqref{formula:C-P-142} give the positive terms. The bound $\|F'\|\le\theta$ follows by trace Cauchy--Schwarz and domination by the symmetrized Markov kernel under the counting isometry. The feedback drift has norm $O_*(1/n)$ by \eqref{formula:C-P-169} and Schur. Both analytic brackets have rate $O_*(n^{-2})$ by \eqref{formula:C-P-162} and the counting isometry, with complex conjugation for the adjoint. The matrix maximal inequality on each epoch bounds every centered primitive by $O(\epsilon_{\rm st})$ simultaneously. Variation of constants against $e^{-(t-s)}$ sums the ordinary primitive over epochs with bounded geometric cost by integration by parts. The analytic changes obey the same summation since the absolute Schur bounds or isolated return norms cost $O(\epsilon_{\rm ch})$ per epoch. Thus before a first exit and through an estimated jump 
\dsp*{C-P-211}{\|Q_t\|\le e^{-t}\|Q_0\|+(1-e^{-t})
       (q_0^2+2(1+q_0)\theta+C_*/n)+C(\epsilon_{\rm st}+\epsilon_{\rm ch}).}
 For $q_0\le1/2$ this has a strict margin with $\theta$ small, then the other coefficients small.

For a lattice square $B$ of side $r$ set $Y_B=\sum_{x_a\in B}y_a^2$ and consider prefixes while $\ell\le C_0r$, with a fixed $C_0$ sufficient for the comparable cells. The provisional volume bound gives $Y_B\le C_*r^2$. From the dual bound of \eqref{formula:C-P-149} with $1_B$ and $y^2=(kh)^{-1}d$, the centered bracket rate is 
\dsp*{C-P-212}{\le C_* n^{-2}(kh)^{-2}\sum_i\int_{a\in B} R_{ia}^{-40}
 \le C_* n^{-2}\ell^2 r^2.}
 The final integral uses $d$. This improves the cruder bound obtained by treating all labels as fully correlated. Since $\ell^2$ grows exponentially, the total bracket to expiry costs $C_*r^4/n^2$. The drift from $\Im v$ costs $C_*r^2/n^2$ per unit time by its cell $L^2$ bound in \eqref{formula:C-P-149}, summing source-cell decay on each output cell meeting $B$, and covering by $O_{C_0}((r/\ell)^2)$ cells. The bracket of $y$ in its square obeys the same drift bound by \eqref{formula:C-P-149}. Scalar maximal inequalities and a union over the polynomial-in-$V$ square family give a relative ordinary error $\le C(\epsilon_{\rm st}+C_*(1+T)/n^2)$, in units of $r^2$.

A charge \eqref{formula:C-P-191} costs at most $C_*d\eta_j |Q_j|(1+\operatorname{dist}(Q_j,B)/r)^{-6}$ in $Y_B$, by $y^2=(kh)^{-1}d$, the volume estimate and eligibility. Cover squares at successive distances by enlargements of $B$ and apply \eqref{formula:C-P-190} to get $O_*(\mathfrak b r^2)$ through the entire eligible interval. A sparse slot costs $O_*((\varepsilon+d_0) r^2)$ by cell covering. For returns compare $\sup_I E$ on each unit cell with its average there, by the exponential envelope. The total cost on $B$ is bounded by $C_*\int_{C B}\sum_{\rm slots} E(x)\,dx$ with a fixed enlargement and hence by $C_*c_{\rm vol} r^2+o(r^2)$. These comparisons use the incoming masses. Thus for any prescribed fixed small relative error, after fixing $k$ and then taking $c_{\rm vol},\zeta_{\rm pulse}$ sufficiently small we obtain 
\dsp*{C-P-213}{\sup_{\rm eligible}|Y_B(t)-Y_B(0)|\ll r^2/k .}
 Here $\ll$ means an arbitrarily small fixed multiple. The initial comparison $Y_B(0)\asymp r^2/k$ consequently gives uniform upper and lower masses in $c$ for cells comparable to $\ell$, and upper masses $O((r/\ell)^2)$ on larger squares. For $1\le r\le\ell_t$, use the last eligible time $s$ with $\ell_s\asymp r$, or $s=0$ when $r<\ell_0$. By \eqref{formula:C-P-208} with coefficient $\delta<1/8$, 
\dsp{C-P-214}{\sum_{x_a\in B} c_a(t)\le C(r/\ell_t)^{3/2}.}
 Indeed the measure decays at rate at least $1-2\delta$, or power at least $2-4\delta$ in the length ratio. For small initial squares include the initial $O((r/\ell_0)^2)$ factor. The constants of these volume comparisons are independent of large $k$.

\subsection{The common deterministic endpoint}\label{part-C-P-11}
Use the two actions in Section~\ref{spa:main}. The velocity
identification is Proposition~\ref{spa:models}. The preceding estimates
give the temporal comparison, the cell masses and the simultaneous
path error needed by Theorem~\ref{spa:endpoint}. The initial form
comparison is the complex entrance conclusion. Thus the sector and
sharp lower bounds are \eqref{spa:forms}, the compactness bound is
\eqref{spa:compact}, and the displacement bound follows from
Proposition~\ref{spa:tight}. The upper bound for a lifted site field uses
$E_*(f)\le E_0(f)$. All estimates hold through the cut.
\subsection{Stopping and the required estimates}\label{part-C-P-12}
All comparisons use the incoming state up to a prefix. On a continuous attempted crossing use zero ordinary integrands afterwards. At a jump use the incoming caps for the proposed change and evaluate \eqref{formula:C-P-148} through its endpoint using paths fixed there. The proof of \eqref{formula:C-P-178} uses measures only on the ordinary epochs, so a first proposed terminal jump never requires a post-jump measure bound for the preceding path estimate. Prove \eqref{formula:C-P-208}, the mass and analytic margins first at that endpoint. Then Theorem~\ref{spa:endpoint} applies there. There is no first step requiring \eqref{spa:forms} or \eqref{spa:compact} in the estimates \eqref{formula:C-P-149}--\eqref{formula:C-P-214} leading to \eqref{formula:C-J-21}. In particular an external angular or pair argument may impose them provisionally and use these improvements at its own first exit.

At the prescribed fixed energy the ordinary failure probability in \eqref{formula:C-P-140}, \eqref{formula:C-P-208} and Section~\ref{part-C-P-10} jointly is $\le N^{-D_0}$ with constants adjusted for that fixed $D_0$. Equation \eqref{formula:C-P-190} adds at most $e^{-D_0c_{\rm vol}M^2}$ under the likelihood input. Add the separate failure probabilities of the other inputs by union, without conditioning the ordinary martingales on success. Since $n=M/k,\ \log N\le c_{\rm vol}M^2+\log M$, the first three terms in \eqref{formula:C-J-21} cost $O_{*,D_0}(k\sqrt{c_{\rm vol}}+k^2c_{\rm vol})+o(1)$. For a prescribed compactness loss one can fix the uniform depth and sector constants, choose $\theta$ small after $I_8$, then fix all remaining caps, $k$ and the probability exponents, then choose the provisional pulse fraction and $c_{\rm vol}$ sufficiently small. The $N^{-D_0}$ probability itself suffices without replacing $\log N$ by $c_{\rm vol} M^2$ at smaller volumes.

The inputs to this path estimate are the entrance comparison in Proposition~\ref{ini:form} and initial masses and gap, existence of the adapted root and the innovation law through the competing stops, the angular, optical and Sections~\ref{part-C-A-6}--\ref{part-C-A-9} caps of Section~\ref{part-C-P-1} through that time, the deterministic frozen and restored estimates listed in Section~\ref{part-C-P-8.1}, the sparse pre-leg and field bounds, flag mass and cumulative contraction fraction in Section~\ref{part-C-P-8.2}, and the full-batch input \eqref{formula:C-P-200}, field and list estimates of Section~\ref{part-C-P-9}. For the order in which these bounds improve, see
Sections~\ref{part-C-J-6}--\ref{joint:mom}. Neither a single-label fourth moment at fixed tolerance nor a pointwise real scalar martingale estimate is needed for the ordinary part. The proof is for the selected synchronous clock. The primitive argument in Section~\ref{part-C-P-6} does not assert the same reduction for an unbounded chronological epoch with partially active labels.

\chapter{Column estimates for the complex flow}\label{p:C-A}
Use the common filtration and the measure of Section~\ref{part-C-J-2}. Microscopic angular weights are frozen inside each microstep. The spatial decrease in the angular tests is applied at the check.

\section{Column differentials and angular tails}\label{column:differentials}
\hypertarget{chap-C-A}{}
\subsection{Assumptions for the column comparison}\label{part-C-A-1}
Let $n=M/k$, $n_a=n+O(1)$, $\tau=\operatorname{Tr}/n$, $h=h_0e^{-s}$, $\ell=\sqrt{k/h}$, $\rho_{ab}=\operatorname{dist}(x_a,x_b)/\ell$, $R_{ab}=1+\rho_{ab}$. Use Section~\ref{part-C-J-4}. Thus 
\dsp*{C-A-226}{d_a=khy_a^2,\qquad
 U_{ba}=\frac{J_bG_{ba}J_a^*}{k\sqrt{y_b y_a}},\qquad
 C=[\sqrt{hy}J]G[\sqrt{hy}J]^*}
 with the last expression in counting coordinates. We use $C$ also for the unitarily equivalent integral operator with kernel $U$ on $L^2(d)$. Put $Y_a e=(U_{ba}e)_b$. Every column hypothesis and conclusion includes the adjoint kernel $U_{ab}^*$. Write $B=\Im C$, $A_a=B_{aa}$ in density notation and $D_{ab}=\tau(U_{ab}U_{ab}^*)$. The identities are 
\dsp*{C-A-227}{B=C^*C=CC^*,\qquad 0\prec B\preceq I,\qquad
 Y_a^*Y_a=A_a,\qquad \tau A_a=1 .}
 They follow from $\Im C^{-1}=-I$, and from $y_a=M^{-1}\operatorname{Tr}\Im J_aG_{aa}J_a^*$. In particular the scalar integral operator $P_D$ with kernel $D$ and its transpose are Markov.

Use the following bounds through the first competing stop, as in
Sections~\ref{part-C-J-6}--\ref{joint:mom}. The ordinary law
is never conditioned on their future persistence.

\begin{itemize}
\item
For the \textbf{coefficient bounds} use analytic norm $\|\mathcal Q\|_{2,d}\le1/2$ with kernel $\mathcal Q_{al}=\tau(U_{al}U_{la})$, upper mass $\int_{\rho_{ab}\le r}1\le C k(1+r)^2$ about every anchor, bounded packing of unit cells, $A_a\preceq(1+\alpha)I$ with $0<\alpha\le1/16$, and the angular and pair stops defined below. Only the drift gains for the two angular tail tests use sector and compactness. No lower bound on the individual spectral values of $A_a$ is used.

\item
The \textbf{path comparison} supplies, with $c_{\rm reg}=d/k$, an upper bound $C_{\rm sec}$ times the site Dirichlet energy on $\langle f,(1-P_D)f\rangle_{c_{\rm reg}}$ for lifted site tests, and 
\dsp{C-A-228}{\langle f,P_D f\rangle_d
 \le \gamma_0 \|f\|_2^2+\frac{C_{\gamma_0}}k
             \sum_I\left(\int_I |f|\right)^2.}
 Here $I$ ranges over unit cells. These are precisely the needed parts of Section~\ref{part-C-P-11}. We specify finitely many $\gamma_0>0$ before the eighth moment is known. The upper constants must be available independently of large $k$ and the later eighth moment. Conversely, the coefficient bounds for the path calculation in Section~\ref{part-C-A-3} require just the provisional stops. This distinction permits a simultaneous first-exit argument.

\item
The \textbf{clock} is $\dot J_a=-F_aJ_a/2$, $F=F^*$, $\tau(A_a F_a)=0$, $\|F_a\|\le\theta\le .002$. The optical comparison uses $F_a=\kappa(A_a-X_a I)+\lambda_0(D_a^{\rm clk}-f_a I)$, $X_a=\tau A_a^2$, $f_a=\tau(A_aD_a^{\rm clk})$, $0\preceq D_a^{\rm clk}\preceq I$, with $f_a$ small as indicated below. This allows a delayed $D^{\rm clk}$. The lower-count input is $(1+X_a)^2/4\le1+\alpha/16$. The lower-count proof can use the coefficient estimates prior to this improvement.

\item
The \textbf{law and intervention inputs} are the near primitives in Sections~\ref{part-C-L-3}--\ref{part-C-L-5} up to flagging, squared drift action $\le C_D c M^2$ on each likelihood tile per block and on the prescribed near lists, and $\sup_i d(F_{\rm flag}\cap i)\le e^{-\delta M}$ at an intervention. Here $\log V\le c M^2$ and $\delta>10^4\gamma>0$. Use the weak directional $L^4$ cap $e^{\gamma M}$ at the current fourth slope from Section~\ref{part-C-H-1} only in sparse operations and the high multiplier split. Require the HS cost bound in \eqref{formula:C-A-262} below on the actual KKT stacks including any added rows. Require the return bounds in Section~\ref{part-C-R-1} with a fixed slope reserve and local ranks as in Section~\ref{part-C-A-9}. The proof of the weak cap, the estimates producing Section~\ref{part-C-R-1} and the choice of adaptive extra rows are separate. The cumulative pulse rank at each label is provisionally at most $\zeta_{\rm pulse} n$. We need this fraction arbitrarily small for the upper comparisons. The regular shadow and forcing inequalities used to improve the fraction are included here.

\item
At entrance use the regular margins in Section~\ref{part-C-E-5}, both orientations. Sufficient conditions are $A_a\preceq(1+\alpha/16)I$, directional polynomially weighted fourth powers $\le C_j/k$ in $d$ for each fixed needed polynomial, a common exponential tail for the directional second powers at the available slope, and a uniform fixed upper bound for the initial pair powers. For the last condition it suffices to have $\sup_a\int_b R_{ba}^{84}\tau|U_{ba}|^4\le C_*$ initially, by the volume assumption. $C_*$ here may depend on $k$.

\end{itemize}
Sections~\ref{part-C-A-2}--\ref{part-C-A-5} give the column differentials and the stochastic and deterministic error bounds. Sections~\ref{part-C-A-6}--\ref{part-C-A-7} treat pairs of squares. On the synchronous schedule the pair stop improves uniformly outside $V^{O(1)}\operatorname{poly}(M)\exp(-c_*n^2)$ for fixed sufficiently small $c$. The angular inequalities give interior control at the same entropy, the prescribed near primitive bound in quadratic variation, the deterministic unflagged trigger implication and a reset by the regular witnesses. The only single-label estimates at speed $n$ are used inside the likelihood or on a further tilted law for a prescribed label. They do not imply the full-volume conclusion alone.

\subsection{Exact centered differentials}\label{part-C-A-2}
Apply \eqref{formula:C-P-142} in the frame $\mathscr R=[\sqrt{hy}J]$, with $Z=\mathscr R^{-*}\mathrm dH\,\mathscr R^{-1}$ for the centered increment and $\mathbf E_0$ the contraction per unit time. The covariance and its largest eigenvalue give
\dsp{C-A-229}{\mathbf E_0 Z_l H Z_l=\frac{(\tau H)(I+F_l)+\tau(F_l H)I}{d_l},\qquad
 \int_l\|Z_l'\|_{\rm HS}^2\le(1+2\theta)/n}
 for any unit real Brownian direction denoted by a prime.

\ifAlternatives
Writing $\xi=-Z+[u]$ and $V=\mathcal V$, the fixed-frame equation \eqref{formula:C-P-143} becomes
\dsp{C-A-230}{\begin{aligned}
 \mathscr R\,\mathrm dG\,\mathscr R^*&=C\xi C+C V C\,\mathrm ds,\\
 (I-\mathcal Q)u&=-\tau\operatorname{diag}(CZC)=:\omega,\qquad
 V=[v]+\mathcal B,\\
 \mathcal B&=\mathbf E_0\big([u]C[u]-ZC[u]-[u]CZ\big),\\
 (I-\mathcal Q)v&=\tau\operatorname{diag}(C\mathcal B C)=:g .
\end{aligned}}
\else
Use $u,v,\omega,g,\mathcal B$ from \eqref{formula:C-P-143}
with $\xi=-Z+[u]$ and $V=\mathcal V$. In this notation
\begin{equation}\label{formula:C-A-230}
 \mathscr R\,\mathrm dG\,\mathscr R^*= C\xi C+CVC\,\mathrm ds .
\end{equation}
\fi
Diagonal traces use the density kernel. Put $r_a^{\rm n}=\Im u_a$, $v_a^{\rm n}=\Im v_a$, $N=C\xi C$, $T=CVC$. Since $\mathrm dy_a/y_a=r_a^{\rm n}+v_a^{\rm n}\,\mathrm ds$, the relative differential of $y_a^{-1/2}$ is
\[
 -\tfrac12 r_a^{\rm n}+
 \big(\tfrac38\mathbf E_0(r_a^{\rm n})^2-\tfrac12 v_a^{\rm n}\big)\mathrm ds .
\]
Apply this rule at both ends of $U_{ba}$ and differentiate $d_b=khy_b^2$. The two scalar noises contribute the product with coefficient $1/4$, and their products with $N_{ba}$ each have coefficient $-1/2$. Thus
\dsp{C-A-231}{\begin{aligned}
 \mathrm d U_{ba}={}&N_{ba}-\tfrac12(r_b^{\rm n}+r_a^{\rm n})U_{ba}\\
 &+\left(T_{ba}-\tfrac12(F_bU_{ba}+U_{ba}F_a)
         +t_{ba}U_{ba}-\tfrac12\mathbf E_0[(r_b^{\rm n}+r_a^{\rm n})N_{ba}]\right)\mathrm ds,\\
 t_{ba}={}&-\tfrac12(v_b^{\rm n}+v_a^{\rm n})
   +\mathbf E_0\left(\tfrac38((r_b^{\rm n})^2+(r_a^{\rm n})^2)
                           +\tfrac14 r_b^{\rm n}r_a^{\rm n}\right),\\
 \mathrm d d_b/d_b={}& 2 r_b^{\rm n}+
             (-1+2v_b^{\rm n}+\mathbf E_0(r_b^{\rm n})^2)\mathrm ds .
\end{aligned}}
 The diagonal $a=b$ is included. Adjointing gives the other orientation with conjugate scalar insertion. Under a change of Brownian law, add the first-order terms on its drift direction to all these equations. In particular the reference sees \textbf{plus} its adopted drift when the actual path uses the drift-subtracted innovations. The accumulated physical displacement to clear has the opposite sign. No quadratic control term occurs in the Itô contraction.

\subsection{Scalar and operator coefficients}\label{part-C-A-3}
For a radial weight $W(r)=(1+(r/R_0)^{p_0})e^{\lambda r}$ take $p_0>200$ and $\lambda$ in a fixed positive compact interval. The provisional top is $\|W_{\cdot a}Y_a\|\le K_W$ into $L^2(d)$. It includes the frozen distances on the interior of each microstep. Use also the two provisional single-cell fourth sums 
\dsp{C-A-232}{\int_{l\in I,x}R_{lx}^{72}\,(\Psi_{lx}^2+\Psi_{xl}^2)\le K_4,
 \qquad \Psi_{lx}^2=\tau((U_{lx}^*U_{lx})^2).}
 Section~\ref{part-C-A-6} derives \eqref{formula:C-A-232} from the provisional deterministic square tests. All constants denoted by $C_*$ below can depend on the fixed stops including $k$ when used in a term vanishing with $n$ or $c$.

\subsubsection*{Scalar inversion}
For one source cell $i$ write $w_j(x)=R_{ix}^j$ and $E_i(x)=\exp(\sigma\rho_{ix})$. At some sufficiently small fixed $\sigma>0$ one has 
\dsp{C-A-233}{\left\|\int_x f_x u_x^i\right\|_{\rm sd}\le C_*n^{-1}\|E_i^{-1}f\|_2,\qquad
 \|w_{36}\sigma_u\|_2+\sup_x E_i(x)\|\Im u_x^i\|_{\rm sd}\le C_* n^{-1},
 \qquad \sigma_u(x)^2=\mathbf E_0|u_x^i|^2.}
 The first estimate is a covariance operator estimate. Equivalently, $\|E_i u^{i\prime}\|_2\le C_*/n$ in any unit Brownian direction, by duality in real and imaginary parts. The integrated second moment of the full Gaussian coefficient only uses a polynomial weight in \eqref{formula:C-A-233}. Confusing it with the preceding operator estimate would introduce a dimension factor.

We strengthen \eqref{formula:C-P-149} using the exponential column bounds. The \hyperlink{calc:C-P-151}{dual variance calculation} gives for $\int_x f_x\omega_x$ the bound
\dsp*{C-A-234}{Cn^{-3}\int_{l\in i}\left\|\int_x U_{lx} f_x U_{xl}\right\|_{\rm HS}^2
 \le Cn^{-2}\int_{l\in i,x}D_{xl}|f_x|^2 .}
Here the row norm is at most $\sqrt{1+\alpha}$. Exponential displacement of the opposite columns gives the factor $E_i^{-1}$ on $f$. The \hyperlink{calc:C-P-152}{integrated variance calculation} uses \eqref{formula:C-A-232} with exponent $72=2\cdot36$. More generally exponent $2j$ suffices for $\|w_j\sigma_u\|_2$, $20\le j\le36$. For the imaginary part use $\|B_{xl}\|\le C_*/W_{xl}$ by pairing columns and transferring $W_{xl}\le C_* W_{bx} W_{bl}$. The same real trace cancellation as in Chapter~\ref{p:C-P} bounds the remaining variance by $C_* n^{-2}\int_{l\in i}W_{xl}^{-2}D_{lx}$.

For $D_s=(D+D^\top)/2$, $|\mathcal Q|\le D_s$. The row and column sums of $(e^{t\rho}-1)D_s$ are $\le C_* t$ for sufficiently small $t\ge0$ by the two top bounds. Conjugation by the distance exponential about any cell, in either sign, therefore changes $\mathcal Q$ by $\le C_* t$ in norm. The gap gives an exponentially decaying cell-to-cell norm for $(I-\mathcal Q)^{-1}$, by applying the positive conjugation about the input cell. This transfers the first two bare estimates, with any smaller exponential slope in the first, since cell convolution by an exponentially decaying kernel is bounded on $\ell^2$ and $\ell^\infty$. In particular the first estimate is transferred by the adjoint inverse on the scalar test. The same argument gives uniform local $L^2$ inversion with an envelope $\mathcal E>0$ satisfying 
\dsp{C-A-235}{\mathcal E(x)/\mathcal E(y)\le C R_{xy}^{24}e^{\sigma\rho_{xy}}}
 for smaller $\sigma$. It uses bounded packing, irrespective of single-label masses.

Use the imaginary equation of Chapter~\ref{p:C-P} with $P=P^R$, $D_B=D^B$ and threshold $r_1$. The provisional first unweighted tail test of Section~\ref{part-C-A-4} gives $\sup_x\int_y P_h(x,y)\le 4\epsilon_1<1/4$. For $(I-\mathcal Q)z=f$ we have
\dsp{C-A-236}{(I-P_h)\Im z=\Im f+(P_l-D_B)\Im z+(\Im\mathcal Q)\Re z .}
 The three kernels acting on $z$ on the right have exponentially summable local $L^2$ row norms by $P_l\le r_1$, the bound on $B$, and the displacement of $D_s$. Their application to a Gaussian coefficient is bounded in scalar standard deviation by duality from the first estimate of \eqref{formula:C-A-233}. The inverse on the left has exponentially summable absolute rows by $\sup_x\int e^{t\rho_{xy}}P_h(x,y)<1$ at small $t$. This proves \eqref{formula:C-A-233}, reducing $\sigma$ if needed. For deterministic inputs with a local $L^2$ envelope \eqref{formula:C-A-235} and $\sup |\Im f|/\mathcal E$ finite, the same proof uses the already obtained local $L^2$ norm of $z$ and transfers both bounds. Polynomial factors in \eqref{formula:C-A-235} are absorbed after summing the inverse series at a higher slope. The argument persists for frozen $\mathcal Q^b,P^b$ with sufficiently small absolute row and column changes and the same uniform top bounds, by replacing $P_h$ with $P_h+(P^b-P)$ and keeping $P_l$. In the corresponding identities one uses $B^b=(C^b)^*[\alpha^b]C^b$ whenever $\Im (C^b)^{-1}=-[\alpha^b]$ with bounded positive $\alpha^b$. This is the alternative in Section~\ref{part-C-P-1}.

\subsubsection*{Mixed finite variation}
Continue with one source $i$ and omit its index. Write $T_1=\mathbf E_0 ZC[u]$, $T_2=\mathbf E_0[u]CZ$, $T_0=\mathbf E_0[u]C[u]$, so $\mathcal B=T_0-T_1-T_2$. With $w=w_8$, 
\dsp{C-A-237}{\begin{aligned}
 &\|w CT_1 w\|_{\rm HS}+\|w T_2 C w\|_{\rm HS}
   +\|w CT_0 w\|_{\rm HS}+\|w T_0 C w\|_{\rm HS}\le C_*n^{-3/2},\\
 &\|w T_1 C w\|_{\rm HS}+\|w CT_2 w\|_{\rm HS}+\|w\Im\mathcal B\,w\|
    \le C_* n^{-1},\\
 &\|w_{16}v\|_2\le C_* n^{-2},\qquad
 \|w CVw\|_{\rm HS}+\|w VCw\|_{\rm HS}
   +\sup_x w(x)\big(|\Im v_x|+\|\Im(CVC)_{xx}\|\big)\le C_*n^{-1}.
\end{aligned}}
These are the intermediate product and diagonal estimates proved with \eqref{formula:C-P-149}, with $T_0=D_0$. All HS norms in \eqref{formula:C-A-237} are operator HS norms. For $G_{lx}=\mathbf E_0 Z_lu_x$, \eqref{formula:C-P-154} and \eqref{formula:C-A-233} give the stronger integrated weight
\dsp{C-A-238}{\int_l\|G_{lx}\|_{\rm HS}^2\le C\sigma_u(x)^2/n,\qquad
 \int_{l,x}w_{36}(x)^2\|G_{lx}\|_{\rm HS}^2\le C_* n^{-3}.}
The kernels are $(T_1)_{lx}=G_{lx}U_{lx}$ and $(T_2)_{xl}=U_{xl}G_{lx}$. For later use, the \hyperlink{calc:C-P-155}{Cauchy--Schwarz estimate for $T_1 C$} in the reverse orientation bounds the squared HS norm of the column of $CT_2$ at $l\in i$ after output weighting by
\dsp*{C-A-239}{C_*\left(\int_x w(x)^2\|G_{lx}\|_{\rm HS}^2\right)
                     \left(\int_x \|U_{xl}\|_{\rm HS}^2\right)
 \le C_* n\int_x w(x)^2\|G_{lx}\|_{\rm HS}^2 .}
Integrate using \eqref{formula:C-A-238}. The other products and the \hyperlink{calc:C-P-156}{diagonal trace estimate} use only $w_{20}$, so \eqref{formula:C-A-237} holds already with exponent $40$ in \eqref{formula:C-A-232}.

In the \hyperlink{calc:C-P-157}{estimate of $\Im(T_1+T_2)$} the terms with $B$ cost $C_*n^{-3/2}$ in weighted HS by \eqref{formula:C-A-238}. In the remaining terms \eqref{formula:C-A-233} gives the stronger bound $\int_l\|G'_{lx}\|_{\rm HS}^2\le C_* n^{-3}E_i(x)^{-2}$ for $G'_{lx}=\mathbf E_0 Z_l\Im u_x$. The \hyperlink{calc:C-P-158}{identity used for the imaginary diagonal} is
\dsp*{C-A-240}{\Im(CHC)=C^*(CH+(CH)^*+\Im H)C}
for $H=\mathcal B$ and $H=V$. Its application at the end of Section~\ref{part-C-P-3} gives the last supremum in \eqref{formula:C-A-237} without a pointwise estimate for $\Re v$.

\subsubsection*{Full spatial weight on an outside operator}
For $W_b=W(\rho_{ba})$ and any vector $z$, 
\dsp{C-A-241}{\sum_i\mathbf E_0\|W C[u^i]z\|_2^2\le C_* n^{-2}\|W z\|_2^2,\qquad
 \left\|W\sum_i CV^i W^{-1}\right\|\le C_* n^{-1}.}
 The first bound follows from $C_*\int_l |u_l^i|W_l|z_l|$, by \eqref{formula:C-A-233} and $\sup_l\sum_i R_{il}^{-8}<\infty$. For the second, conjugate every factor by $W$, retaining the original scalar coefficients. The elementary quotient bound 
\dsp{C-A-242}{\frac{W_b}{W_{bl}W_l}\le C_*\min(R_{bl},R_{la})^{-p_0}}
 follows from the triangle inequality and the polynomial factor.
Thus $\widehat C=WCW^{-1}$ has both directional bounds. Apply
\eqref{feedback:dual} to the inner factor and
\eqref{formula:C-L-111} with $p=2$ to the outer $C$.
For inputs $z^{(i)}$ put $a_K=\sup_i\|\one_K W z^{(i)}\|_2$. Then
\[
 b_J:=\sum_i\int_J W_l |(V^i z^{(i)})_l|
 \le \frac{C_*}{n}\sum_K R_{JK}^{-20}a_K,\qquad
 \Big\|W\sum_i CV^i z^{(i)}\Big\|_2\le C_*\|b\|_{\ell^2}
 \le \frac{C_*}{n}\|a\|_{\ell^2}.
\]
This proves \eqref{formula:C-A-241} and the version for lists. For distance to a
square at a fixed smaller slope, the spare exponential on the
outer kernel supplies summable decay in $R_{bl}$ uniformly in
the square, so the same convolution has no area factor.
\ifAlternatives
For the finer Hilbert--Schmidt bounds we give the split of the
outside kernel. Both directional norms of $\widehat C=WCW^{-1}$ are bounded. Split the \emph{outermost} conjugated kernel into $H_1$ on $\rho_{bl}\le\rho_{la}$ and $H_2$ on its complement. The directional bounds survive after multiplying the first by $R_{bl}^{16}$ and the second by $R_{la}^{16}$. If $\widehat V^i=WV^iW^{-1}$, then 
\dsp*{C-A-243}{\|1_J H_1\widehat V^i1_K\|_{\rm HS}\le C_*n^{-1}R_{Ji}^{-5}R_{Ki}^{-5},
 \qquad
 \|H_2\widehat V^i1_K\|_{\rm HS}\le C_*n^{-1}R_{ia}^{-5}R_{Ki}^{-5}.}
 Indeed the outer column at $l$ in the two respective norms with the extra output weights $R_{bi}^5$ or $R_{ia}^5$ has norm at most $C_* R_{li}^5$. For $T_1$ use $l\in i$ on this outside leg and \eqref{formula:C-A-238} with the input weight. For $T_2$ the input lies in $i$, so only $R_{li}^5$ enters the first factor of the preceding HS Cauchy--Schwarz bound. For $T_0$ the first factor uses $\|w_5 u^i\|_2$ and the second $\sqrt n\|w_5 u^i\|_2$. For $[v^i]$ the bound uses $\sqrt n\|w_{10}v^i\|_2$. In each case the inner $\widehat C$ needs only its unweighted directional bounds. The first display sums by cell convolution, the second by the triangle inequality in the output followed by Cauchy--Schwarz in $i$. This proves the asserted operator bound on the entire domain, without summing the norms of $V^i$ themselves.
\fi

\subsection{Uniform constants for angular tails}\label{part-C-A-4}
At a label $a$ take $z=Y_a e$ on a unit input and write $H_b=|z_b|^2$. Set 
\dsp*{C-A-244}{\phi_r(t)=\frac{t^2}{t+r},\quad r_j=R_j^2/k,\quad
 w_b=(\delta_0\rho_{ba})^q,\qquad
 F_j=\int_b\phi_{r_j}(H_b),\qquad F_q=\int_b w_b\phi_{r_1}(H_b).}
 Take $q>122$ even, $\epsilon_j>0$ small, $R_j$ large, $\delta_0$ small, in the order of Section~\ref{part-C-A-10}. The stops are $F_j\le\epsilon_j$ ($j=1,2$), $F_q\le1$ and $\int W^2H\le K_W^2$ on every unit input. During a microstep all these distances can be the frozen distances. In computations on a shadow, $H^0$ is its density, with the normalized squared or tail tests bounded by 16 and $\int H^0\le C_0$ for an absolute constant fixed below. It may vanish off a mask. The actual $H$ still supplies the noise and drift coefficients. Constants $C$ in this subsection may depend on these numerical enlargements only unless indicated.

By convexity and $\phi_r(\lambda t)\le\max(\lambda,\lambda^2)\phi_r(t)$ the two trace densities $D_{\cdot a}$, $D_{a\cdot}$ satisfy the same tests up to a factor two, since $n_a/n=1+O(1/n)$. This proves the assertion before \eqref{formula:C-A-236}. For $f=H$, a trace density or an enlarged shadow, split at $r=r_j$ as $f_-+f_+$ on $f\le r$ and $f>r$. Write $v=\phi_r'(H^0)$, allowing $H^0=H$. From $\phi_r'=1-r^2/(r+t)^2$ one gets $0\le v\le1$, $v^2\le4\phi_r(H^0)/r$, $vH^0\le2\phi_r(H^0)$ and $t\phi_r''(t)\le2\phi_r'(t)$. Consequently 
\dsp{C-A-245}{\int f_-^2\le Cr\epsilon_j,\quad \int f_+\le C\epsilon_j,\quad
 \int v f\le C\epsilon_j,\quad \int v\le C/r.}
 The third uses Cauchy--Schwarz on the low part and holds for any relative location of the centers. For $r_1$ we also have $\int w f_-^2\le Cr$, $\int w f_+\le C$, $\int w v^2\le C/r$ with each weight centered at its own input. On a dyadic annulus $\rho\asymp L\ge1$ this bounds the $j'$th displacement moment of $f$ by $C_{\delta_0,q}(L^{j'-q}+R_1 L^{j'+1-q/2})$ using the mass bound on the low part. For $j'<q/2-1$ the tails vanish uniformly in large $k$. This fixes the eighth moment, and also the 60th moment used in Section~\ref{part-C-A-6}. Replacing the frozen scale by the current scale can only decrease a positive moment.

For $D_L=D\mathbf1_{\rho\ge L}$ apply Proposition~\ref{spa:tight}
with $\xi=\gamma_0$ in \eqref{formula:C-A-228}. For the current
distance the sharper estimate gives, also for the transpose,
\[
 \|P_{D_L}\|_{2\to2}
 \le C\sqrt{C_{\gamma_0}}\big((\log L)^{-1/2}+\sqrt{\gamma_0}\big).
\]
By Theorem~\ref{spa:endpoint},
$C_{\gamma_0}\le C(1+\log(1/\gamma_0))$ for $0<\gamma_0<1$.
For tolerance $\eta$ choose $\gamma_0$ so the second term is
at most $\eta/2$, then take $\log L_\eta\ge1/\gamma_0$.
Even without the logarithmic estimate, \eqref{spa:long} gives
$C(\beta\log L)^{-1/2}+4\gamma_0+4C_{\gamma_0}\beta$ by choosing
$\gamma_0$, then $\beta$, then $L_\eta$. All choices precede
$\delta_0$. A frozen distance at least $2L_\eta$
implies a current distance at least $L_\eta$ throughout the microstep.

For every prescribed small numerical $b>0$ we can now ensure 
\dsp{C-A-246}{I_0=\int v P_D H\le b\epsilon_j,\qquad I_q=\int wv P_D H\le C_{\rm num}}
 with $C_{\rm num}$ independent of all chosen powers, $k$, and spatial constants. For $I_0$ use \eqref{formula:C-A-245} for $H_+$ and \eqref{formula:C-A-228} on $\sqrt r\,v+H_-/\sqrt r$. The upper bound is $C(\epsilon_j^2+\gamma_0\epsilon_j+C_{\gamma_0}/R_j^2)$. For $I_q$ use $x=\rho_{ba}$, $y=\rho_{la}$, $z'=\rho_{bl}$ at join $l$.

\begin{enumerate}
\item
If $y<x/(4q)$, $w_b\le2(\delta_0 z')^q$. Integrate $v_bD_{bl}$ with this weight by the high mass and low Cauchy--Schwarz bounds after \eqref{formula:C-A-245}, giving a numerical constant. Then integrate $H_l$.

\item
If $y\ge (1-1/(4q))x$, $w_b\le2w_l$. For $H_+$ use the Markov column and for $H_-$ use $w_b\le2\sqrt{w_bw_l}$ and the $L^2$ contraction.

\item
Otherwise $z',y\ge x/(4q)$. On $x\le1/\delta_0$ use $w_b\le1$. Else use $w_b\le(4q)^q w_l$ for $H_+$ and \eqref{formula:C-A-245}, giving $C(4q)^q\epsilon_1$. For $H_-$ use $w_b\le(4q)^{q/2}\sqrt{w_b w_l}$ and the long-jump estimate, costing $C(4q)^{q/2}\eta$ for $1/(4q\delta_0)\ge2 L_\eta$. The factor two allows the frozen length.

\end{enumerate}
Choose $\eta,\epsilon_1$ so the last two errors are at most one. This proves \eqref{formula:C-A-246}. The second unweighted tolerance only reuses the same compactness error for $b$.

\subsection{Directional and optical coefficients}\label{part-C-A-5}
In \eqref{formula:C-A-231} the bare term on direction $e$ is $-CZz$. Its pointwise trace bracket is $\le(1+2\theta)P_D H$ by \eqref{formula:C-A-229}. The positive Hessian contribution on $\phi_r$ is at most five times this bound times $v$, by the derivative inequalities preceding \eqref{formula:C-A-245}. Thus \eqref{formula:C-A-246} controls the bare injections even on the shadow. For the linear martingale pair the bare standard deviation squared for a test gradient $g_b=v_b z_b^0$, suppressing a numerical factor two, is bounded by $C n^{-1}\int_l H_l |(C^*g)_l|^2$. For any unit input $u$ at $l$, 
\dsp*{C-A-247}{|\langle u,(C^*g)_l\rangle|^2\le \int_b v_b|U_{bl}u|^2\int_b v_b H_b^0
 \le C\epsilon_j^2 .}
 On $H_+$ use this estimate, on $H_-$ use $\|g\|_2^2\le C\epsilon_j$ and $\|C\|\le1$. For $wg$ instead, the low bound uses $\int w^2 H^0\le C_*$ by the top stop, independently of $k$. The weighted first factor in the display is $\le C+C(q)\epsilon_1 w_l$. Use region 1 of \eqref{formula:C-A-246} with $|U_{bl}u|^2$ on that region and $w_b\le(4q)^qw_l$ elsewhere. The second weighted factor is numerical. Integrating on $H_+$ proves the two angular bracket bounds in \eqref{formula:C-A-248}.

For the top test the following split avoids constants growing with $p_0$ in the leading terms. Put $m(r)=1$ for $r\le R_0/(10p_0)$ and $m(r)=2^{p_0}e^{\lambda r}$ otherwise. Then $W(x+y)\le2(W(x)m(y)+m(x)W(y))$ when $\lambda R_0\le1/10$, by the logarithmic derivative of the polynomial factor for a short argument, and doubling its larger argument otherwise. We may take $\|m_{\cdot a}Y_a\|\le2$. Indeed past $C_1 R_0$ the ratio $m/W$ is as small as needed relative to $K_W$, for fixed large $C_1$. In the intermediate annulus take $\lambda C_1R_0\le1$ and use the uniform vanishing tails in Section~\ref{part-C-A-4} for large $R_0$. The inner ball uses the optical bound. Squaring the split now gives $\int W^2P_D H\le C K_W^2$ by the two weighted column sums. For a unit Brownian direction the HS norm of $W C Z'Y_a$ is $\le C K_W/\sqrt n$. Indeed in the first piece of the split compose the row $(W_{bl}U_{bl}Z_l')_l$ at $b$ with $(m_{la}U_{la})_l$, of norm at most two. A residual scalar ratio in $[0,1]$ can be inserted as a diagonal contraction depending on $b$. Integrating the squared HS norm of the row costs at most $K_W^2\int_l\|Z'_l\|_{\rm HS}^2$. In the second piece interchange $W,m$. This argument applies before any output mask or gradient, and controls the whole input sphere jointly.

The feedback noise on any direction costs $C_*/n$ in root mean square weighted second norm by \eqref{formula:C-A-241}, including the normalization terms by \eqref{formula:C-A-233} summed in squares. Its finite variation, and the products with the normalization noise, cost $C_*/n$ by \eqref{formula:C-A-237}, \eqref{formula:C-A-241} and Cauchy--Schwarz with the bare trace bracket. The measure noise and its cross terms in \eqref{formula:C-A-231} obey the same bounds after integrating the gradient, including on the shadow. The derivative on a unit Brownian input of the whole column has weighted HS norm $\le C_*/\sqrt n$ since $n_a$ feedback directions can be summed in squares. In particular, for $Z_W=\int \chi W^2 H^0$ with $0\le\chi\le1$ a frozen mask, the full quadratic variation rates satisfy 
\dsp{C-A-248}{\begin{aligned}
 [F_j]'&\le (C/n)(\epsilon_j^3+r_j\epsilon_j)+C_*/n^2,\\
 [F_q]'&\le (C(q)\epsilon_1+C_{\rm top}r_1)/n+C_*/n^2,\\
 [Z_W]'&\le C K_W^4/n+C_*/n^2 .
\end{aligned}}
 Here $C_{\rm top}$ is fixed before large $k$ and we doubled the constants for adding correlated terms. The ordinary drifts with weights frozen are bounded above by 
\dsp{C-A-249}{-F_j+C(b+\theta)\epsilon_j+o_*(1),\quad
 -F_q+C_{\rm num}+o_*(1),\quad
 -Z_W+C_{\rm num} K_W^2+o_*(1).}
 These include the exact $-1$ from the measure. For the copied metric derivatives in a shadow use Cauchy--Schwarz against $v$ or $wv$. In the first case \eqref{formula:C-A-245} applies also to the actual input $F_a e/\theta$. In the second case both actual and shadow have the same anchor, so the weighted low and high bounds following \eqref{formula:C-A-245} cost a numerical constant. On the top test use the two weighted second caps. For the additional full shadow test $G^0=\int H^0$, the drift is $\le-G^0+C+C\theta\sqrt{G^0}+o_*(1)$ and the bracket is $\le C(\epsilon_2+r_2)G^0/n+C_*/n^2$ by splitting $H$ at $r_2$ and using $\|C^*\|_{2\to\infty}\le\sqrt{1+\alpha}$.

On the optical diagonal, \eqref{formula:C-A-231} gives $dA_a=M_a+(-\{F_a,A_a\}/2+\mathcal E_a)\mathrm ds$, where 
\dsp{C-A-250}{M_a=\Im N_{aa}-r_a^{\rm n}A_a,\qquad
 \|\mathcal E_a\|\le C_*/n,\qquad
 \sup_{|e|,|f|\le1}\mathbf E_0|e^*M_af|^2
 \le C(\epsilon_2+r_2)/n+C_*/n^2,\qquad
 \|M'_a\|_{\rm HS}\le C_*/\sqrt n .}
 To see the bare variance, replace $U_{al}$ by $U_{la}^*+2iB_{al}$ before taking the imaginary part. The Hermitian leading term drops out. It suffices to bound $\int_l |U_{la}e|^2|B_{la}f|^2$ and the exchanged expression. On the high part use $\|B_{la}\|\le1+\alpha$ and \eqref{formula:C-A-245}, on the low part use $\int |B_{la}f|^2\le1+\alpha$ by $B=C^*C$. The feedback on a unit input uses the global bound $\|u'\|_2\le C_*/n$ from \eqref{formula:C-A-233} by summing the squares of the dual estimates over cells, and $\sup_a|\Im u'_a|\le C_*/n$. Use the imaginary identity after \eqref{formula:C-A-238} with $H=[u']$. The HS derivative follows also by differentiating the Gram including the measure in \eqref{formula:C-A-231}. For the drift use \eqref{formula:C-A-237} summed over $i$ and scalar Cauchy--Schwarz for the pairing of $r_a^{\rm n}$ with each fixed matrix element of $\Im N_{aa}$. This avoids any commutation assumption on $F,A$. For a controlled direction on a bounded interval with action $E$, the HS variation of the optical matrix and of the two weighted column maps is $\le C_*\sqrt{E/n}$ by time Cauchy--Schwarz. This is the forcing bound for Section~\ref{part-C-M-5} and Section~\ref{part-C-K-3}. The estimate is valid for any restricted subset of the Brownian inputs.

\section{Fourth moments for pairs of squares}\label{column:pairs}
\subsection{The deterministic square family and the bare Hessian}\label{part-C-A-6}
For all ordered integer lattice squares $Q,J$ of the same side $r$ between $\ell$ and the torus side, impose the provisional cap $X\le K$ on 
\dsp{C-A-251}{X=m^{-2}D_*^{84}\mathcal O(Q,J),\qquad
 m=r/\ell,\qquad D_*=1+\operatorname{dist}(Q,J)/r,\qquad
 \mathcal O(Q,J)=\int_{a\in Q,b\in J}\Psi_{ba}^2 .}
 Each such test is followed from time zero until expiry. For unit cells $A,I$ the provisionally available tests at integer side comparable to $\ell$ give $\mathcal O(A,I)\le C K R_{AI}^{-84}$ by covering. If the torus is smaller than a fixed multiple of $\ell$ the full torus square suffices. Thus \eqref{formula:C-A-232} follows by summing $R^{-12}$ on cells. Also 
\dsp*{C-A-252}{\mathcal O(A\cap Q,J)\le C K D_*^{-84},\qquad
 \mathcal O(i,J)\le C K D_*^{-84}R_{iQ}^{84}.}
 Indeed, at distance below $r$ from $J$ sum the unit estimates by packing, and beyond $r$ sum at most $C m^2$ cells, with gain $m^{-84}$ relative to the distance measured in units of $r$. Apply the triangle inequality for a cell $i$ not meeting $Q$. The same statements apply after exchanging input and output. All constants here are geometric.

Given any small numerical $\eta>0$, first fix the outer cutoff by the first-test moment tail of Section~\ref{part-C-A-4} with power 60. Then choose $\epsilon_2$ small enough that 
\dsp{C-A-253}{\sup_l\int_a R_{la}^{60}(D_{la}^++D_{al}^+)\le \eta,\qquad
 D^+=D1_{D>r_2},\qquad D^-=D-D^+}
 by the inner mass bound \eqref{formula:C-A-245} in both orientations. The definition of $R_2$ may be postponed. The full 120th displacement moment has some fixed bound by the top.

Take the summand in \eqref{formula:C-A-251} \textbf{before} differentiating its measure. It equals $k^{-2}h^2\tau|J_bG_{ba}J_a^*|^4$. In particular every explicit scalar $y$ variation disappears, also for a control or finite scalar leg. The two heights give $-2X$ and $m^{-2}$ gives $+X$. The metric costs at most $4\theta X$. For a variation $L$ of a block $U$, the quadratic coefficient of $\tau|U|^4$ is bounded by $4\tau(UU^*LL^*)+2\tau(U^*U L^*L)$ by expanding the square of $U^*L+L^*U$. It is a nonnegative quadratic form, so one may bound the sum of bare and feedback variations by twice each separate cost. Write $X_{ba}^o=U_{ba}U_{ba}^*$ and $Y_{ba}^o=U_{ba}^*U_{ba}$. For bare innovation restricted to cell $i$, \eqref{formula:C-A-229} leaves the two integrals 
\dsp*{C-A-254}{\int_{a\in Q,b\in J,l\in i}D_{la}\tau(X_{ba}^o X_{bl}^o),
 \qquad \int_{a\in Q,b\in J,l\in i}D_{bl}\tau(Y_{ba}^o Y_{la}^o)}
 up to numerical factors. The second is the first in the adjoint orientation with $Q,J$ exchanged. In the first split $a$ into unit cells $A$ meeting $Q$. On the high part, the scalar kernel $1_iD^+1_A$ has $L^2$ operator norm $\le C\eta R_{iA}^{-60}$ by \eqref{formula:C-A-253} and Schur. Apply it in the $a$ index on the Hilbert-valued field $(X_{ba}^o)_{b\in J}$ with normalized HS norm. The resulting sum is at most 
\dsp*{C-A-255}{C\eta \sum_{A:A\cap Q\ne\varnothing}
    R_{iA}^{-60}\sqrt{\mathcal O(A\cap Q,J)\mathcal O(i,J)}
 \le C\eta K D_*^{-84}R_{iQ}^{-10}.}
 The spare exponent is $60-2-42=16$. On the low part put $T_{ba}=\int_{l\in i}D^-_{la} X_{bl}^o$. Factoring as row times multiplier times its adjoint gives $T_{ba}^2\preceq(1+\alpha)\int_{l\in i}(D^-_{la})^2 X_{bl}^o$. Thus 
\dsp*{C-A-256}{D_*^{84} R_{iA}^{24}
 \int_{a\in A\cap Q,b\in J}\tau(T_{ba}^2)
 \le C r_2\int_{l\in i,a,b}R_{la}^{108}D_{la} R_{bl}^{84}D_{bl}\le C_* ,}
 by $D_*\le R_{la}R_{bl}$, $R_{iA}\le C R_{la}$. The last constant is independent of $K$. Pair against $X_{ba}^o$ in normalized HS and sum $R_{iA}^{-12}$. The resulting bound for both bare injections, before the normalization in \eqref{formula:C-A-251}, is 
\dsp*{C-A-257}{(C\eta K+C_*\sqrt K)D_*^{-84}(R_{iQ}^{-10}+R_{iJ}^{-10}).}
 For $L=C[u^i]C$, put $D_*^{42}R_{iQ}^{4}$ on $L_{ba}$, dominated on each joining label by $R_{bl}^{42}R_{il}^4R_{la}^{46}$ up to a constant. Compose the row with the weighted column on the right, placing any remaining scalar ratio on that column. Then 
\dsp*{C-A-258}{D_*^{84}R_{iQ}^8 L_{ba}L_{ba}^*
 \preceq C_*\int_l R_{bl}^{84}R_{il}^8 |u_l^i|^2 X_{bl}^o.}
 Test against $X_{ba}^o$, integrate in $a$ first by row Ward and then in $b$ by the weighted trace column. Equation \eqref{formula:C-A-233} gives $C_{*,K}n^{-2}D_*^{-84}R_{iQ}^{-8}$ before normalization. Adjointing accounts for the other quadratic term.

\subsection{Linear square coefficients and closure}\label{part-C-A-7}
Let $\mathcal K$ have kernel $1_{a\in A\cap Q,b\in J}U_{ba}U_{ba}^*U_{ba}$. For any $\widetilde C$ with bounded directional columns, Cauchy--Schwarz gives 
\dsp*{C-A-259}{\|\mathcal K\widetilde C^*\|_{\rm HS}\le C_*\sqrt{n\mathcal O(A\cap Q,J)}.}
 Indeed $|\langle f,\mathcal K g\rangle|^2$ is at most $\int_{a,b}|U_{ba}^*f_b|^2$ times $\int_{a\in A\cap Q,b\in J}|U_{ba}^*U_{ba}g_a|^2$. The first factor is $\le C\|f\|^2$. Sum the second on $g=\widetilde C^* e_j$ over an orthonormal basis to use the directional column bound. This proof works also with kernel weight $R_{ba}^{72}$ by putting the same weight in both scalar sums. In that case, using the top bound for the first sum gives the weighted estimate directly. Indeed, a variation $-C H C$ costs at most $C_* \sqrt{\Omega_Q/n}\|CH\|_{\rm HS}$ in absolute derivative of $\Omega_Q=\int_{a\in Q,b} R_{ba}^{72}\Psi_{ba}^2$. Integrate with a positive floor to get the square-root bound.

Put $s_b=(1+\operatorname{dist}(b,Q)/r)^{42}$, $t_l=R_{li}^8$. The linear derivative for $CHC$ satisfies 
\dsp{C-A-260}{\frac4n|\operatorname{Tr}\mathcal K^*CHC|
 \le C_*\sqrt{\mathcal O(A\cap Q,J)/n}\,D_*^{-42} R_{iA}^{-8}
                          \|[s]CH[s]^{-1}[t]\|_{\rm HS}.}
 To see it, the last column on $a\in A\cap Q$ after the indicated conjugation and extracting $R_{iA}^{-8}$ is $R_{iA}^8 s_l U_{la}/t_l$. Its directional norm is bounded since the scalar ratio is $\le C R_{la}^{50}$. The output $s_b^{-1}$ on $J$ gains $D_*^{-42}$. The preceding factorization and HS pairing give \eqref{formula:C-A-260}. In a unit real input at $i$, $H=-Z'+[u^{i\prime}]$ gives last norm $\le C_*n^{-1/2}$ by \eqref{formula:C-A-229}, \eqref{formula:C-A-233} and the weighted columns. For $H=V^i$ it is $\le C_{*,K}/n$ by the HS proof of \eqref{formula:C-A-237}, replacing all kernel factors in the products by $[s]C[s]^{-1}$ and keeping the original $u,v$. Indeed $s_b/s_l\le R_{bl}^{42}$, leaving the required directional weights for both rows and columns. No Ward equality for the conjugated operator is used.

Sum $R_{iA}^{-8}$ over cells meeting $Q$. Before normalization the linear drift and the standard deviation per unit time from $i$ cost respectively $C_{*,K}n^{-3/2}D_*^{-84}R_{iQ}^{-6}$ and $C_{*,K}n^{-1}D_*^{-84}R_{iQ}^{-6}$. Since $\sum_i(R_{iQ}^{-6}+R_{iJ}^{-6})\le C m^2$ and the Brownian cells are orthogonal, we obtain for the ordinary centered equations 
\dsp{C-A-261}{\mathfrak dX\le -(1-4\theta)X+C\eta K+C_*\sqrt K+o_{*,K}(1),
 \qquad [X]'\le C_{*,K}/(m^2 n^2).}
 Here $\mathfrak d$ is the upper drift density, with the control counted separately. This retains the full spatial exponent in \eqref{formula:C-A-251} without taking a supremum over individual fourth moments.

For a Brownian drift of subcell action $X_i^{\rm sub}$ on a block the variation costs $\le C_{*,K}m^{-2}R_{iQ}^{-6}\sqrt{\Delta X_i^{\rm sub}}/n$ by the linear standard deviation estimate, using the comparable lengths during the block. Subcells can be fixed in physical space for a block. The same bound holds for the ordinary correction by Section~\ref{part-C-A-8}. The inputs needed are 
\dsp{C-A-262}{\max_i X_i^{\rm sub}\le C_D c M^2,\qquad
 A_i^2=\int_{l\in i}\operatorname{Tr}Z_l^2\le C_*\Delta X_i^{\rm sub}/n,
 \qquad \|T_i Z_i^0\|_{\rm HS}^2\le C_* A_i^2 .}
 Here $Z_i$ is the outstanding physical displacement in the current frame, $Z_i^0$ its clipped part and $T_i$ the complete correction stack. The first two bounds are \eqref{formula:C-J-17} and
\eqref{formula:C-L-109}. For the last, the row estimates of
Section~\ref{part-C-D-3} use only the entering columns and
$Z_i^0$, so they apply before deciding on the correction. Thus the total variation over a unit interval from these terms is $\le C_{*,K,D}\sqrt c$. The sparse errors are exponentially small and a return costs $O_*(c^{1/4})$ in fourth root by Section~\ref{part-C-A-9}.

For precision, take $\theta$ so $1-4\theta\ge.99$, $C\eta\le1/128$, then $K$ so that $C_*\sqrt K\le K/128$ and $X(0)\le K/8$. Take $M$ large and $c$ small so the upper drift source in \eqref{formula:C-A-261} is $\le K/32$ and all positive controlled and jump errors per unit interval are $\le K/64$, counting an isolated return on the cap $2K$. The scalar maximal inequality on each deterministic unit interval gives 
\dsp*{C-A-263}{\Pr\{\sup |M_X(t)-M_X(t_0)|>K/128\}
 \le2\exp\{-K^2 n^2/(2\cdot128^2 C_{*,K})\}.}
 Use Lemma~\ref{lem:martingale-ineq} with bracket cap $v$ to obtain $\exp(-x^2/(2v))$ per sign. Stop the centered martingale also on partial intervals. Integration by parts with the damping multiplier costs at most twice this primitive. From $X\le K/4$ at a unit start one stays below $K/2$ and ends a full unit below $K/4$. There are $\le L^5$ ordered tests for ordinary axis-aligned square positions (up to a fixed factor), and $O(1+T)$ time intervals. This pays for every test and all its prefixes on decreasing $c$ after $k,K$. There is no iteration of a cell covering loss. During a continuous correction use the internal cap $2K$ in \eqref{formula:C-A-260} and the same small total variation bound to exclude an interior crossing.

\section{Column estimates at corrections and returns}\label{column:changes}
\subsection{The simultaneous correction and scalar restoration}\label{part-C-A-8}
This subsection proves the deterministic transfers used above. All columns and operators in the next calculations are in the old frame. Hermitian projections are performed separately on the counting-coordinate spaces of the input cells. Physical projection factors are obtained by congruence with $\mathscr R$.

\textbf{Projection.} Given a stack $T$ and Hermitian $Z^0$, minimize $\operatorname{Tr}Y^2/2$ over Hermitian $Y$, writing $V^0=Z^0-Y$, subject to $V^0 T^*T V^0\preceq\varepsilon^2 I$. The constraint defines a closed convex set and $V^0=0$ is strictly feasible. The minimizer is unique. By the finite-dimensional separating hyperplane theorem applied to the convex upper image of objective and constraint, there is a positive semidefinite multiplier $\Lambda$, with objective multiplier normalized to one by strict feasibility. With $H=T^*T$, the stationarity and complementary slackness equations are 
\dsp*{C-A-264}{Y=H V^0\Lambda+\Lambda V^0 H,\qquad
 V^0HV^0\Lambda=\Lambda V^0HV^0=\varepsilon^2\Lambda .}
 For the second identity, a zero trace product of positive matrices implies a zero product. Hence $\operatorname{Tr}V^0HY=\operatorname{Tr}\Lambda V^0H^2V^0+\varepsilon^2\operatorname{Tr}\Lambda H\ge0$, and $\operatorname{Tr}V^0Y=2\varepsilon^2\operatorname{Tr}\Lambda\ge0$. In particular 
\dsp*{C-A-265}{\|TV^0\|\le\varepsilon,\quad
 \|TY\|_{\rm HS}^2+\|TV^0\|_{\rm HS}^2\le\|TZ^0\|_{\rm HS}^2,\quad
 \operatorname{rank}Y\le 2\|TZ^0\|_{\rm HS}^2/\varepsilon^2,\quad
 \|Y\|_{\rm HS}\le\sqrt{\operatorname{rank}Y}\|Z^0\|.}
 Use $\operatorname{rank}Y\le2\operatorname{rank}\Lambda$ and $\|Y\|_{\rm HS}^2\le\operatorname{Tr}Z^0Y$ for the last two assertions. The minimizer depends continuously on the data at fixed dimension and positive precision. Bounded inputs give bounded minimizers by the feasible competitor $Y=Z^0$. Every feasible competitor is approximable by strictly feasible ones by interpolating toward this competitor. Taking subsequences proves continuity. Additional adaptive rows are allowed whenever their simultaneous selection satisfies \eqref{formula:C-A-262}.

\textbf{Weighted inverse.} Split the multiplier spectrally at $L=e^{10\gamma M}$ as $Z_i=Z_i^0+X_i$, with $X_i$ supported on $\chi$, the labels with a discarded eigenvalue in this preliminary split. Then $d(\chi\cap i)\le A_i^2/L^2$. Use $W$ at an intermediate regular slope below the old fourth slope by at least a fixed fraction of $M^{-4}$. Hölder and the weak cap give 
\dsp*{C-A-266}{\sup_a\|\chi W_{\cdot a}Y_a\|
 \le e^{\gamma M}\left(C_*M^8 A_*^2/L^2\right)^{1/4}=:s_\chi,
 \qquad A_*=\max_i A_i .}
 Indeed the fourth power of the ratio of the decreasing weights sums against the restricted mass with the planar packing factor $O(M^8)$. Thus $B_0s_\chi=o(1)$ for $B_0=e^{3\gamma M}$. Include in each stack $W_{\cdot i} C1_i$, its opposite orientation and their restrictions multiplied by $B_0\chi$. Each costs $O_*(A_i)$ in HS on $Z_i^0$, by summing columns in a block eigenbasis. Take $V_i=V_i^0+X_i$, $Y_i=Z_i^0-V_i^0$. Here $Y_i$ denotes the removed matrix on a cell, distinct from a column $Y_a$. By \eqref{formula:C-A-262} the removed rank is $\le C_* A_i^2/\varepsilon^2$ and its norm is $\le C_* A_i L/\varepsilon$.

In any conjugation by $W_{\cdot a}$ write $P=C(\oplus_i V_i^0)$, $Q'=C(\oplus_i X_i)=Q'\chi$, using the direct sums as right factors. Then 
\dsp*{C-A-267}{\|P\|+B_0\|\chi P\|\le C_*\varepsilon,\qquad
 \|Q'\|+B_0\|\chi Q'\|\le C_* A_* .}
 Indeed the column operator on each input cell has the respective bounds at weight $W_{\cdot i}$. Transfer via \eqref{formula:C-A-242} according as $\rho_{bi}\le\rho_{ia}$ or not. In the first case use the norm on output cell $J$ with gain $R_{Ji}^{-p_0}$ and sum by convolution. In the second use the entire output norm with gain $R_{ia}^{-p_0}$ and sum by Cauchy--Schwarz. Ratios on the input cell are bounded above and below by fixed constants. For a nonlocal block of $V_i^0$ the split is by the \emph{center} of $i$ before applying its operator norm. The same proof works for lower exponential conjugations with a fixed gap, either sign, by Schur on the cell norms.

In each of these conjugations put
$\|f\|_\#=\max(\|f\|,B_0\|\chi f\|)$, with either operator or
Hilbert--Schmidt norms on input maps. The large multiplier only
acts on the restricted input. Indeed $Q'=Q'\chi$ gives
\dsp*{C-A-268}{\|(P+Q')f\|_\#
 \le C_*(\varepsilon\|f\|+A_*\|\chi f\|)
 \le C_*(\varepsilon+A_*/B_0)\|f\|_\#.}
Take the last coefficient below $1/2$. For $0\le t\le1$ the
Neumann series for $T_t=(I+t(P+Q'))^{-1}$ has norm at most two
in this norm. The incoming $Y_a$ and $CV_i$ have norms
$O_*(1)$ and $O_*(A_i)$ respectively by the restricted columns
and the stack. Applying $T_t-I=-tT_t(P+Q')$ to the first and
$T_t$ to both gives, with $C_t=T_tC$,
\dsp{C-A-269}{\|W_{\cdot a}(Y_a(t)-Y_a)\|\le C_*(\varepsilon+A_*/B_0),\quad
 \|\chi W_{\cdot a}Y_a(t)\|\le C_*/B_0,\quad
 \|W_{\cdot i}C_t V_i\|_{\rm HS}\le C_* A_i .}
 For the adjoint repeat with $C^*$, since $V=V^*$. These statements also hold with $X_i=0$ and no restricted rows when no physical clipping is required.

\textbf{Scalar root.} The tangent $-C_t V_i C_t$ has HS column at $a$ bounded by $C_* A_i/W_{ai}$ by \eqref{formula:C-A-269} and the restriction of the last column to $i$. Its normalized traced diagonal has local $L^2$ norm on cell $J$ at most $C_* \eta_i/W_{Ji}$ by pairing the first factor's HS row with the last directional column, $\eta_i=A_i/\sqrt n$. The imaginary trace is bounded pointwise by $C_*\eta_i/W_{ai}$ by differentiating the Ward Gram in the real Hermitian direction. Absolute rows of changes of $\mathcal Q$, $D_s$ and $P$ cost the same by pairing the two columns under normalized trace Cauchy--Schwarz. Thus at $C^b=C_1$ the scalar forcing $g=\tau\operatorname{diag}(C^b-C)$ and the changes needed in \eqref{formula:C-A-236} have envelope 
\dsp*{C-A-270}{\mathcal E=\sum_i\mathcal E_i,\qquad
 \mathcal E_i(a)=\eta_i R_{ai}^{-24} e^{-\sigma\rho_{ai}},\qquad
 \sup\mathcal E\le C_*\sup_i\eta_i .}
 Use a sufficiently small $\sigma$ from Section~\ref{part-C-A-3}. Omit zero summands, and do nothing if all vanish. This envelope satisfies \eqref{formula:C-A-235}. To restore the root, solve 
\dsp{C-A-271}{C(e)=(I-C^b[e])^{-1}C^b,\qquad
 e=g+\tau\operatorname{diag}(C(e)-C^b),\quad
 \|e\|_{\mathcal E}=\sup_J\|1_J e\|_2/\mathcal E(J)
                   +\sup_a|\Im e_a|/\mathcal E(a).}
Apply the contraction in Section~\ref{part-C-L-10} with
$E=\mathcal E$ and $\alpha^b=1$. Its inverse estimate is precisely
\eqref{formula:C-A-236} with the envelope \eqref{formula:C-A-235}.
The column convolution in \eqref{formula:C-A-269} gives
$\|C^b[e]\|\le C_*u$, $u=\sup_J\|1_J e\|_2$, including conjugation
by $W_{\cdot a}$. Thus \eqref{both:insert} applies at the required
weight, and $C_*\sup_i\eta_i$ bounds $\sup\mathcal E$. The selected
solution of \eqref{formula:C-A-271} has $1+\Im e>0$ for small $\sup_i\eta_i$. Its
new legs and measure are
\dsp*{C-A-272}{D_e=[\sqrt{1+\Im e}],\quad C'=D_e C(e)D_e,\quad d'_a=(1+\Im e_a)^2d_a .}
 Both weighted columns change by at most $C_*(\varepsilon+A_*/B_0+\sup\eta_i)$ including measure identification. Decompose $e_i=e\mathcal E_i/\mathcal E$. Then $\|R_{\cdot i}^8e_i\|_2\le C_*\eta_i$ and $|\Im(e_i)_a|\le C_*\mathcal E_i(a)$. Differentiating the normalized retuning in each real direction $e_i$ gives column changes $\le C_*\mathcal E_i(a)$ in ordinary second norm, by the same input argument and both explicit legs. The inverse has imaginary part $-I$ after the legs, so both marginals of the associated balanced form derivative vanish. This supplies the local column and scalar inputs of Section~\ref{part-C-P-8}.

For \eqref{formula:C-A-260} during the frozen homotopy, $H=V_i$ has last norm $\le C_*A_i$ by \eqref{formula:C-A-269} since both ends of $V_i$ are in $i$ and $s_b/s_l\le R_{bl}^{42}$. Along the subsequent $te$ retuning in old units the last norm for $H=[e_i]$ is $\le C_*\sqrt n\|R_{\cdot i}^8e_i\|_2\le C_* A_i$. The scalar legs cancel in \eqref{formula:C-A-251}. Thus the total square change attributed to $i$ is $\le C_*\sqrt K\,m^{-2}R_{iQ}^{-6}\eta_i$, proving the correction bound used in Section~\ref{part-C-A-7}.

\subsection{Sparse changes, returns and external maps}\label{part-C-A-9}
\textbf{Sparse operations.} Use \eqref{formula:C-L-129}--\eqref{formula:C-L-130}
under the centered pulse law. The principal kernel is $S_bU_{ba}S_a$
before the scalar factors, with $S=I$ at clearing. In both
orientations the directional $L^2,L^4$ errors at the new weights
are at most $e^{-\delta M/100}$. In \eqref{formula:C-A-271} take
$C^b=SC_1S$, $\alpha_b=\tau(S_b^2 A_b)$ and the constant envelope
of Section~\ref{part-C-L-10}. That section checks the changes of
$\mathcal Q,P$ and the imaginary forcing, using the separate local
$L^2$ bound from Section~\ref{part-C-L-9} for the full forcing.

The ratio $a_b=y'_b/y_b$ differs from $\alpha_b$ by at most
$e^{-\delta M/100}$. The measure $a_b^2d_b$ and the two density
factors $a_b^{-1/2}a_a^{-1/2}$ give the angular and optical
comparisons following \eqref{formula:C-L-130}. Only the affected
input pays $O_*(r_a^{\rm pulse}/n)$. In the pair test both factors
cancel and both principal contractions decrease the Schatten norm.
For the pre-leg error $E_{\cdot a}$, summing an orthonormal basis gives $\|WE_{\cdot a}\|_{L^4(S_4)}\le\sqrt{n_a}\|WE_{\cdot a}\|_{2\to L^4}$. Thus Minkowski on the fourth root of \eqref{formula:C-A-251} costs at most $C_*\operatorname{poly}(M)e^{-\delta M/100}$, using $\int_Q1\le Ck m^2$ and $D_*^{84}\le C_* W_{ba}^4$ on $Q\times J$. This covers the polynomial number of prefixes without any rank charge to the pair test.

\textbf{Return.} Use \eqref{formula:C-R-538} before taking
the trace and the \hyperlink{calc:C-R-548}{fourth-power estimate}
for the pair test. Section~\ref{part-C-R-4} gives a change of
$O_*(c^{1/4})$ in the pair fourth root. The column and optical
changes are at most $C_1'/\sqrt k$ and $C_1'/k$, respectively,
plus $O_*(c)$ from scalar restoration. Here $C_1'$ is fixed
before large $k$. The column tests are Lipschitz on the stopped balls in weighted second norm and relative measure error. Indeed $\phi'_r\le1$ and $\sup w/W^2<\infty$, and the normalizing factors $\epsilon_j$ are fixed before $k$. The same estimates apply to copied jumps in the shadow.

\subsubsection*{Joint maps through a constrained correction}
Use a packet map $q$ in old units and a diagonal $L_b$ of center weights $w_{bj}$ as in Section~\ref{part-C-S-2}, with packet slope separated from the current regular slope by a fixed gap, or use $L_b=I$. Suppose $\|q(b)L_b\|\le X_0$ in horizontal operator norm. Include $(1_i q L_i)^*/X_0$ in the KKT stack, where $L_i$ is evaluated at the cell center. Each such row costs $\le C_* A_i$ in HS on $Z_i^0$ by the pointwise bound integrated against $\operatorname{Tr}[(Z_l^0)^2]$ and bounded weight ratios inside a cell. The argument uses full tuples. If omitted columns jointly have norm $\le e^{-M^3}$ after weighting on this cell, the omitted products cost $\le e^{-M^3/2}$ by the elementary physical cap on $Z_i^0,Y_i$. The projection and multiplier estimates give 
\dsp*{C-A-273}{\|V_i^0 qL_i\|\le C_*\varepsilon X_0,\qquad
 \|X_i qL_i\|\le C_* A_i X_0,\qquad
 \|Y_i qL_i\|\le C_*A_i X_0+e^{-M^3/2}.}
 Negligible remainders can be absorbed in fixed positive tolerances. Write $C_e=C(e)$ and $q_e=q-C_e(V-[e])q$ for the plus map, with the adjoint version for a minus map. First at the frozen stage use $C^b$ and $V$. The row of $C^b$ at $a$ restricted to $i$ costs $\le C_*/W_{ai}$ by \eqref{formula:C-A-269} in the opposite orientation. Restricted to $\chi\cap i$ it costs an additional factor $B_0^{-1}$. Sum against $\|L_i^{-1}L_a\|\le C_* w_{ai}$ using the fixed gap. At scalar retuning the operator $C^b[e]$ on this horizontal row norm costs $C_*\sup_J\|1_J e\|_2$ by the same weighted row argument. With $\eta_{\rm loc}=\sup_J\|1_J e\|_2+\|\Im e\|_\infty$ this proves 
\dsp{C-A-274}{\sup_a\|(q_e(a)-q(a))L_a\|
       \le C_* X_0(\varepsilon+A_*/B_0+\eta_{\rm loc}) .}
 The explicit normalization and measure cost $O_*(X_0\eta_{\rm loc})$.

For dual births take $L=I$, $X_0=O_*(1)$. The removed column $C Y_i$ satisfies the weighted HS estimate $\le C_*A_i$, including the restricted factor $B_0^{-1}$, directly by the two projection square bounds. Thus the proof of \eqref{formula:C-A-269} applies to this input as well, yielding $\|W_{\cdot i} C^b Y_i\|_{\rm HS}\le C_*A_i$. The scalar inverse in the same conjugation yields $\|W_{\cdot i} C_e Y_i\|_{\rm HS}\le C_* A_i$. This use of the restricted row on \textbf{both} the retained and removed parts is available in Section~\ref{part-C-J-5}. It gives in particular the weaker Section~\ref{part-C-A-9} bound. For an old minus map use $q_{\rm post}=q-C_e^*(V-[\bar e])q$. Since $\|1_j(V-[\bar e])q\|\le C_*(1+A_j)$ on the nearby cells, summing with the just proved exponential decay gives 
\dsp*{C-A-275}{\|Y_i C_e^*\|\le C_* A_i,\qquad
 \|Y_i q_{\rm post}\|\le C_* A_i(1+A_{\rm near})+O_*(e^{-M^3/2}),}
 where $A_{\rm near}$ is the maximum within radius $M^{12}$. Outside this range one can use the crude $e^{O_*(M)}$ cap for the bounded multiplier and removed part, and the multiplier cost for $X_j$. If every cell includes the map up to the same negligible omissions, the direct near estimate suffices everywhere. Under the frame change $Y_i'=D_e^{-1}Y_iD_e^{-1}$, $q'_{\rm post}=D_e q_{\rm post}$ in counting coordinates. Thus the two products become $D_e^{-1}Y_i C_e^* D_e$ and $D_e^{-1}Y_i q_{\rm post}$. The concatenated left factor in Section~\ref{part-C-S-2} has range in $\operatorname{ran}Y_i'$ and hence the prescribed rank. These bounds avoid a large multiplier norm in the leading dual estimate.

For the global second change let $D$ be a positive diagonal radial weight on labels and $D_{\rm in}$ its values at centers. Assume both ratios $D_b/D_l,D_l/D_b\le C_*w_{bl}$ and $D_b/D_j,D_j/D_b\le C_*e^{-\delta_s\rho_{bj}}w_{bj}$, $\delta_s\ge M^{-C}$, $\delta_s\le1$. Put $K_q=\|DqD_{\rm in}^{-1}\|$ and $m_0=\sup_i d(\chi\cap i)$. For unit $x$, 
\dsp*{C-A-276}{\|\chi D q D_{\rm in}^{-1}x\|_2^2
 \le C_* X_0^2\sum_j|x_j|^2\int_\chi e^{-2\delta_s\rho_{bj}}\,d_b
 \le C_*X_0^2m_0\delta_s^{-2}.}
The fixed regular gap permits this conjugation in the
\hyperlink{calc:C-A-268}{weighted inverse estimate}. Put
$f=DqD_{\rm in}^{-1}$. In conjugated coordinates
\[
 \|(T_1-I)f\|\le 2\|(P+Q')f\|_\#
 \le C_*(\varepsilon K_q+A_*\|\chi f\|).
\]
Use the preceding restriction estimate and
$\|DC^b[e]D^{-1}\|\le C_*\eta_{\rm loc}$ for scalar restoration.
This gives
\dsp{C-A-277}{\|D(q_e-q)D_{\rm in}^{-1}\|
 \le C_*(\varepsilon+\eta_{\rm loc}) K_q+
                       C_* A_*X_0\sqrt{m_0}/\delta_s .}
 On a fixed-gap pure exponential conjugation at an active compression the change of the fixed-coordinate resolvent has the exact form $-(q_e^-)^*(V-[e])q^+$. The estimate for $V^0$ uses 
\dsp*{C-A-278}{\|D V^0 q^+ D_{\rm in}^{-1}x\|^2
   \le C_*\varepsilon^2 X_0^2\sum_{i,j}e^{-2\delta_s\rho_{ij}}|x_j|^2}
 by orthogonality of the output cells and the projected stack. The same bound applies with $\eta_{\rm loc}$ for $[e]$ and $A_*$ for $X$. In the high term the other factor is restricted to $\chi$, so \eqref{formula:C-A-274} and the restricted estimate above gain $\sqrt{m_0}$ there. Using \eqref{formula:C-A-277} with the reciprocal weight on the other factor gives the compression error $C_*X_0((\varepsilon+\eta_{\rm loc})K_q+(1+A_*)X_0 e^{-c_*\gamma M})$ for fixed $\delta_s$ and both signs. This proof uses the norm of the whole change.

At the very same slope a sufficient input for the two conjugations of $q$ about any anchor $a$ is the horizontal bound plus $\sup_i\|w_{\cdot i} q P_i\|\le K_c$, with $P_i$ the projection of all centers in $i$. For the negative sign the ratio $w_{aj}/(w_{ab}w_{bj})\le C_*(R_{ab}^{-p_0}+R_{bj}^{-p_0})$ can be placed inside the horizontal row. Integrate the squared output bound $C_*X_0^2\sum_j(R_{ab}^{-2p_0}+R_{bj}^{-2p_0})|x_j|^2$ by mass. For the positive sign use \eqref{formula:C-A-242} for $w_{ab}/(w_{aj}w_{bj})$ and split by $\rho_{bi}\le\rho_{ai}$, with $i$ the cell of $j$. On this region the analogous bound with $R_{bj}^{-2p_0}$ suffices. On the other region apply $K_c$ to $P_i w_{ai}L_a^{-1}x$ and sum the resulting $C_*K_c R_{ai}^{-p_0}\|P_i x\|$. Thus both norms are at most $C_*(X_0+K_c)$, with no count of centers in one cell. For a leading constant independent of large $k$, use $X_0=O(1/\sqrt k)$ against the factor $\sqrt k$ from mass, or use $K_c$ and a fixed slope gap by cell Schur as in Section~\ref{part-C-S-6}. Section~\ref{part-C-S-8} propagates the full inverse in the chosen calendar.

\section{Spherical tests and first crossings}\label{column:sphere}
\subsection{Spherical stopping and frozen time steps}\label{part-C-A-10}
\hypertarget{sphere-calculus}{}Let $L_{\rm sph}>0$ be fixed, $\Phi(f)=(L_{\rm sph}n)^{-1}\log\int e^{L_{\rm sph}n f}\,\mathrm d\sigma$ on the unit sphere with uniform probability. The tests are $F_j/\epsilon_j,F_q,Z_W/K_W^2$ and $e^*A_a e$. On the actual top test take a smooth nonincreasing cutoff $\chi(\rho/M)$, equal to one through 1 and zero beyond 2, with bounded derivative. A shadow uses its fixed output mask instead. For a nonnegative convex test on the input ball growing at most like degree four under dilation, the directional derivative on this ball in any unit direction has absolute value $\le16\sup f$ by the two supporting inequalities at $e\pm g$. Thus the maximum on the sphere is within $16(\sup f)\varepsilon+2(n_a/n)\log(1+2/\varepsilon)/L_{\rm sph}$ of $\Phi(f)$ by a Euclidean covering and invariance. In particular each cap of radius $\varepsilon$ has measure at least
$(1+2/\varepsilon)^{-2n_a}$. The same argument applies to a product
of spheres with a separately convex test, by taking the two caps
independently. A contraction in a slot decreases $\Phi$. Indeed
its diagonal singular values are expectations of independent signs.
The singular value decomposition writes the contraction as a convex
combination of unitaries, so apply Jensen to the exponential and use
invariance. This argument holds pointwise for random contractions.
Also $\Phi(t f)\le t\Phi(f)$ for $0\le t\le1$.

Write $\lambda=L_{\rm sph}n$, use $\langle\cdot\rangle_\lambda$
for the instantaneous Gibbs average, and write the test differential
as $df=b\,ds+g\cdot dB$. Differentiating the log integral gives
\begin{equation}\label{sphere:ito}
 d\Phi=\langle g\rangle_\lambda\cdot dB+
 \left[\langle b\rangle_\lambda+
 \frac{\lambda}{2}\big(\langle |g|^2\rangle_\lambda-
                   |\langle g\rangle_\lambda|^2\big)\right]ds .
\end{equation}
The extra rate is at most $\lambda/2$ times the supremum bracket
rate. Convexity of the log moment generating function gives
$\langle f\rangle_\lambda\ge\Phi(f)$. All statements hold on
the enlarged caps.

Fix $L_{\rm sph}$ large enough that the approximation error is at most $\min(1/2048,\alpha/100)$ on the needed normalized caps, including 16. For the shadow $G^0$ apply this in units of $C_0$. On frozen microsteps of length $t_*=\Delta/\lceil M\Delta\rceil$ use \eqref{formula:C-A-248}--\eqref{formula:C-A-249}. The additional upper drift sources from the spherical correction are bounded respectively by 
\dsp*{C-A-279}{C L_{\rm sph}(\epsilon_j+r_j/\epsilon_j),\quad
 C(q)L_{\rm sph}\epsilon_1+C_{\rm top} L_{\rm sph}r_1,\quad
 C L_{\rm sph},\quad C L_{\rm sph}(\epsilon_2+r_2)}
 up to $o_*(1)$ in the four test types. All bracket rates are $\le C_*/n$ on every subset of Brownian inputs. For the optical test use $\kappa(XA-A^2)\preceq\kappa((1+X)^2 I/4-A)$. The additional positive clock contributes a nonpositive anticommutator after averaging because the Gibbs average of $ee^*$ commutes with $A$ and is positive. Its scalar compensation is bounded by $\lambda_0(1+\alpha) f_a$. These arguments also prove for the separately convex potential of $|e^*Zg|^2/b_0^2$ on two spheres, $\|Z\|\le b_0$, with centered optical forcing $M_a$ and homogeneous drift $-\kappa Z-\lambda_0\{D^{\rm clk},Z\}/2$, an upper drift $-2\kappa\Phi+C(1+L_{\rm sph})(\epsilon_2+r_2)/b_0^2+o_*(1)$. Indeed the homogeneous drift acts by contracting both inputs and \eqref{formula:C-A-250} bounds the Hessian and bracket. The covering argument uses the two independent sphere measures, with $L_{\rm sph}$ enlarged once. This supplies the centered optical response bound on bounded windows in the further tilted law.

At the check multiply the polynomial test by $e^{-qt_*/2}$. For the top squared norm the ratio of the new to old squared weights on $\rho\ge R_0$ is at most $e^{-p_0 t_*/4}$ for large $M$. The negative logarithmic derivative of the squared polynomial factor at elapsed time $u$ is $p_0 v/(1+v)$ with $v=(\rho/R_0)^{p_0}e^{-p_0u/2}\ge1/2$ for $0\le u\le t_*$ and large $M$. The exponential part also decreases since $\dot\lambda/\lambda\le1/16$. The inner loss in this comparison costs at most $(1-e^{-p_0t_*/4})(2e)^2 C_0/K_W^2$ in normalized units and the cutoff motion costs $\le C t_*$ by the full top bound. Subsequent downward slope resets are favorable.

The following sufficient order gives strict margins.

\begin{enumerate}
\item
Fix the optical accuracy and numerical $C_0$ large enough for the shadow $G^0$ drift in Section~\ref{part-C-A-5} to be inward above $C_0/4$. Fix $L_{\rm sph}$ as above. Choose $q>122$ and $p_0>200$ sufficiently large that the numerical positive drift per unit time of each normalized weighted test, including the spherical and cutoff terms, divided by its endpoint damping rate is $<1/4096$. In this choice allow one extra unit in the numerator for the polynomial spherical term and enforce this unit afterwards. Choose $K_W$ sufficiently large that the inner loss coefficient is $<1/4096$ and entrance has its desired slack. These choices may be increased for finitely many additional tests with numerical coefficients.

\item
Choose $b$ and an upper bound on $\theta$ so the first source in \eqref{formula:C-A-249} divided by $\epsilon_j$ is $<1/4096$. Choose the finitely many compactness tolerances and $\eta$ of \eqref{formula:C-A-246} as in Section~\ref{part-C-A-4}. Choose $\epsilon_1$, then $R_1$, then $\delta_0$ so \eqref{formula:C-A-246} and the first spherical smallness constraints hold with slack. This sets $I_8$ and the 60th moment uniformly in $k$. Reduce $\theta$ for the energy comparisons and choose $\lambda_0,\kappa$ within that ceiling. Choose $R_0$ large and the positive slope range sufficiently small for Section~\ref{part-C-A-5} and entrance. These choices determine $C_{\rm top}$ independently of large $k$.

\item
After the optical and clock tolerances, including any $b_0$ used on shadows, choose $\epsilon_2$ sufficiently small for \eqref{formula:C-A-253}, \eqref{formula:C-A-250}, the second unweighted sphere, the $G^0$ sphere, and all optical and packet bracket requirements. Choose $R_2$ to meet \eqref{formula:C-A-246} and entrance, and take $k$ large after the remaining fixed spatial and packet tolerances. Thus all $r_j$ terms are arbitrarily small. In particular the optical spherical source and compensation can be bounded together by $\kappa\alpha/16$ by requiring sufficiently small $f_a$. The $k$-independent return tolerances permit enlarging $k$ for those impulses. Then fix $K$ as in Section~\ref{part-C-A-7}, and $M$ sufficiently large for the lower order terms. The likelihood exponent can be chosen after the remaining small thresholds and the provisional rank fractions can be decreased afterwards. Choose $c$ last.

\end{enumerate}
With these choices the potential inequalities across a microstep and endpoint multiplier have deterministic part 
\dsp{C-A-280}{\Phi_{\rm next}\le e^{-a_j t_*}\Phi_{\rm old}
            +(1-e^{-a_jt_*})b_j+\text{primitive and jump terms},}
 where $a_j>0$ is fixed, $b_j<1/512$ on the four column tests and $b_A\le1+\alpha/5$ on the optical one. One may use the continuous rates 1 on the column tests, adding $q/2$ or $p_0/4$ on the weighted tests, and $\kappa$ for optical. Indeed integrate the frozen bound first and apply the endpoint multiplier second, absorbing the $O_*(t_*^2)$ additive error by strict slack. For $G^0$ use a fixed inward barrier below the cap. The primitive in \eqref{formula:C-A-280} is the ordinary martingale term evaluated on the canonical increment including its drift under the changed law. When concatenating microsteps its coefficients are products of damping factors. Integration by parts and summation by parts bound its aggregate contribution by twice the largest absolute prefix of the undamped primitive. One never pays the per-block tolerance at each microstep.

\subsection{Interior and remote control}\label{angular:remote}
For completeness here are the concentration details used with \eqref{formula:C-A-280}. Work first on the law with centered drift-subtracted innovations and stop on a factor two variation of the measure inside a microstep. At a fixed label $\mathrm d\log y$ has centered bracket rate $\le C_*/n^2$ and absolute ordinary drift $\le C_*/n$ by \eqref{formula:C-A-233}, \eqref{formula:C-A-237}. Over a fixed window the control costs $\le C_*\sqrt{C_D c M^2}/n$ by the pointwise estimate in \eqref{formula:C-A-233}, time Cauchy--Schwarz and summation over cells per block. Thus at any fixed tolerance $x$ the centered probability is at most $2e^{-x^2 n^2/C_*}$ over this window. The actual ratios include the known height, the pulse costs $O_*(r_a^{\rm pulse}/n)$ and fixed arbitrarily small end changes on boundedly many blocks. This improves the temporary measure comparison with arbitrary fixed accuracy on decreasing $c$.

For one direction with frozen full spatial weight the centered
column martingale $N_t$ has trace bracket rate at most $C_*$
and operator covariance rate at most $C_*/n$ by Sections~\ref{part-C-A-3}--\ref{part-C-A-5}.
For $C_*t_*\le x^2/2$ use \eqref{step:crossing} and the
half-net in Section~\ref{part-C-L-7}. The directional failure
is at most $2e^{-x^2 n/(32 C_* t_*)}$ and the net has at most
$5^{2n_a}$ points at operator threshold $2x$.
Ordinary drift costs $O_*(t_*)$. For the control use
the cell estimate of Section~\ref{part-C-L-7} with
$a_i^2=\int_0^{t_*}\int_i\|Z'_l\|_{\rm HS}^2\,\mathrm ds$ and
$v_i^2=\int_0^{t_*}\int_i W_l^2|z_l|^2\,\mathrm ds$ for the actual
drift direction. By \eqref{formula:C-A-229}, \eqref{formula:C-A-262},
$\max a_i\le C_*\sqrt{cM^2/n}$ and $\sum_i v_i^2\le C_*t_*$.
Thus the integrated input in \eqref{formula:C-A-242} costs $a_i v_i$ on cell $i$
and $C_*\sqrt{t_*cM^2/n}=O_*(\sqrt c)$ in total. For the multiplier
and the output leg, the local and pointwise time $L^2$ bounds
of Section~\ref{part-C-L-7} are $C_*\sqrt{cM^2}/n$ here by the dual of \eqref{formula:C-A-233}.
Thus every prescribed small interior error $e_*>0$ is attained outside a union of the preceding bounds, including reversed columns. Since $n/t_*\ge M^2/k$, $c$ can pay for all labels, microsteps and directions. These estimates use only the open caps until the first crossing.

On the tail $\rho\ge M$ at the next check the old tail applies and $W_{\rm next}/W_{\rm old}\le e^{-c_\lambda M t_*}\le\zeta<1$. Therefore the full remote norm obeys 
\dsp*{C-A-281}{H_{\rm next}\le\zeta' H_{\rm old}+C_* e_*+
               C_* v\,1_{\{\text{end}\}}+e^{-c_*M},\qquad \zeta'<1,}
 where the provisional rank fraction and relative measure errors are small enough, and $v$ bounds the chosen fixed block-end changes. The initial tail and all later tails can be kept arbitrarily small by the entrance and these tolerances. This bridges the cutoff potential and full operator cap.

An innovation unit cell $i$ in a distant tile has $R_{ia}\gtrsim e^{h_2M}$. On a mask of radius $O_*(M)$ the bare unweighted column bound gains the exponential tail of the actual input on $i$ and loses at most $e^{O_*(M)}$ from the output weight. For unrestricted polynomial tests transfer the polynomial through the outer kernel first, then use the exponential input. For the feedback, split multiplier labels at half the source distance. On the inside the dual and pointwise imaginary bounds \eqref{formula:C-A-233} gain exponential decay, and on the outside use the preceding input tail argument. The output leg and measure contributions use \eqref{formula:C-A-233} on the mask or the actual exponential tail in unrestricted polynomial tests. For the optical term use the unweighted Gram derivative. Thus each regular scalar coefficient, also at the current Gibbs gradient, costs $\le C_*R_{ia}^{-6}/n+C_*e^{-c_*\rho_{ia}}$ in standard deviation. On a block the centered far bracket is $\le C_* e^{-10 h_2 M}/n^2$ by packing and orthogonality. The variation against controls is $o(1)$ by time Cauchy--Schwarz per cell and \eqref{formula:C-A-262}. The same reasoning applies on a fixed shadow window under the further tilt with combined action bound there. The centered primitive for a prescribed shadow label on a window of length $S$ has total bracket $\le C_* S/n$, so its fixed threshold $x$ costs at most $2e^{-x^2n/(2C_* S)}$. The actual scalar measure's near controlled variation on the shadow is $O_*(\sqrt c)$ by \eqref{formula:C-A-233}. All these assertions are valid with the evaluated coefficients stopped at any earlier loss.

\subsubsection*{Trigger implication}
Use the potential barriers $B_j=1/3$ on columns, $B_A=1+\alpha/2$ on optical at block boundaries. Choose $0<\nu_j<(1-e^{-a_j\Delta})(B_j-b_j)/10$, also small relative to the fixed cap margins. The thresholds at intermediate and final checks are $B_j+\nu_j$ and $B_j-\nu_j$, respectively. Up to the first near flag, take the two signed near primitive thresholds so their sum over the bounded near tiles, after the factor two in \eqref{formula:C-A-280}, is $<\min_j\nu_j/10$. Choose the remaining cumulative errors in a block below $\min_j\nu_j/4$. These include the pulse scalar costs, sparse residuals, distant errors and any insertions. Iterating \eqref{formula:C-A-280} from the block start shows a strict trigger can only occur on an already flagged label. On every label, including one flagged earlier, if no trigger occurs then the pre-pulse value is at most the threshold. A pulse for another purpose is favorable up to its charged errors. At a trigger select successive orthonormal directions in the remaining complement exceeding $1/8$ on any actual normalized column test or $1+\alpha/3$ on optical. Existence and measurability use a countable dense list for strict inequalities in the finite-dimensional complement. At termination the good complement has all these bounds. On the span of witnesses, enlarged by other prescribed witnesses, contract by a common sufficiently small fixed $s_{\rm p}$. For any unit input the resulting vector differs from one in the good ball by at most $s_{\rm p}$. The cap Lipschitz estimate then gives strict reset margins, including the scalar cost, for sufficiently small provisional rank fraction. A proposed rank overflow is tested before the actual pulse, as required in the rank comparison. Between checks use the interior estimates above and the remote norm to maintain the full open caps. Neither the spherical approximation error nor the near primitive threshold is charged separately at the $O(M)$ checks per block.

This proves the ordinary and intervention inequalities needed in the regular first-exit calculation. The bounds in Section~\ref{part-C-A-1} enter up to the stop, and
Section~\ref{optical:rank} gives the cumulative rank comparison
under the second change of law. In particular the proof takes the weak fourth barrier as an input only at operations. The primary ordinary feedback loop uses the provisional pair estimate and the first angular stop, then improves the pair with the second angular stop. There is no ordinary single-label fourth assumption.

\chapter{Hermitian corrections and fourth moments}\label{ch:correction}
At the end of an interval, one Hermitian correction must act
on all prescribed directions in a cell. The rows used to construct it
also enter the estimate of the spatial fourth moment. We first bound
the cost of the correction and then follow that moment through the
ordinary evolution and the discrete changes.

\section{A simultaneous Hermitian correction}\label{p:C-D}
\hypertarget{chap-C-D}{}
The construction uses the measured discrepancy after the last clearing and contraction of a block. The dependence of the chosen correction on all four high-moment tests is allowed.

\subsection{Statement and data at the decision}\label{part-C-D-1}
Fix the earlier constants of Section~\ref{part-C-J-3} and then $k$. Let $M=W_{\rm band}^2$, $M=o(\log V)$, $\log V\le c M^2$, $n=M/k$, $n_a\in\{\lfloor n\rfloor,\lceil n\rceil\}$, $\tau=\operatorname{Tr}/n$. All unspecified constants below may depend on the fixed data including $k$, uniformly for small $c$ and sufficiently large $M$. In particular a constant here is never used as a numerical constant in choosing a rate before $k$.

Use Section~\ref{part-C-J-4} with $R=[\sqrt{hy}\,J]$, $d_a=khy_a^2$, $C=RGR^*$ in counting coordinates. With the isometry $f\mapsto[\sqrt d]f$ identify this with the integral operator of kernel $U_{ba}=C_{ba}/\sqrt{d_bd_a}$. Write $\int_b$ for summation against $d_b$. Only density kernels are used for directional columns and diagonal traces. Denote the maps into $L^2(d)$ with blocks $U_{ba}$ and $U_{ab}^*$ by $Y_a^+,Y_a^-$. Below $Y_i$ \textbf{without} a superscript is a discarded Hermitian matrix on a unit cell. All unqualified Hilbert--Schmidt norms on operators use the indicated Hilbert structures. For a multiplier on cell $i$ put 
\dsp*{C-D-282}{A_i^2=\int_{l\in i}\operatorname{Tr} Z_l^2,\qquad
 A_*=\max_i A_i,\qquad \eta_i=A_i/\sqrt n .}
 This cost is different from the Hilbert--Schmidt norm of the multiplication operator.

Use the following data through the instant just before the jump.

\begin{itemize}
\item
In units $\ell=\sqrt{k/h}$ write $\rho$ for distance. Take disjoint unit cells of bounded diameter and packing, with $d(i)\le C_*$. Outer weights have the form $w_s(r)=(1+(r/R_0)^{p_0})e^{s r}$ with $p_0>200$, $s$ in a fixed compact subinterval of $(0,\infty)$. Take pre-jump weights $W=w_\lambda$, $W_2=w_{\lambda+M^{-6}}$. Use the full, uncut Section~\ref{part-C-A-1} for both orientations with $W_2$ and the cap in Section~\ref{part-C-H-1} 
\dsp*{C-D-283}{N_a^w(U^\pm)=\left(\int_b w_{ba}^4\operatorname{Tr}|U^\pm_{ba}|^4\right)^{1/4}
 \le H_* = e^{\gamma M},\qquad w=1,W .}
 Here $U^+_{ba}=U_{ba}$, $U^-_{ba}=U_{ab}^*$. The angular martingale cutoff at distance $M$ alone would be insufficient. Assume $\|\mathcal Q\|_{2,d}\le q_0<1$, $\mathcal Q_{ab}=\tau(U_{ab}U_{ba})$ in densities, and the first unweighted tail in Section~\ref{part-C-A-1} small enough for the split in Section~\ref{part-C-D-5}. For the pair-square conclusion take the pre-jump cap $K$ of Sections~\ref{part-C-A-6}--\ref{part-C-A-9}.

\item
Use the actual pre-jump joint pointwise operator caps $X_0$ on the old horizontal maps $q$ of Section~\ref{part-C-S-2} in each required orientation. For weighted rows this means $\|q_b L_b\|\le X_0$, with $L_b$ diagonal on assigned centers and $w_{\rm p}$ of strictly lower slope than the new regular test. Use the unweighted cap separately where needed. The list may use the full family with extensions by zero. If only local tuples are tested, a fixed decrease of packet slope and the already available pre-jump remote estimates must bound the omitted rows jointly at that output by $e^{-M^3}$ in cap units. Thus the full row with negligible enlargement can be included. For example $\exp(C_* H)$ at a stronger slope times $e^{-bM^6}$ from the assigned-center cutoff suffices even with $e^{O_*(M^2)}$ terms. For unweighted auxiliary maps one uses their pre-jump localization to the activation neighborhoods. Only a fixed number of families occurs, independently of the number of sources.

\item
Take the Hermitian multiplier $Z$ actually outstanding in the current frame and $A_*\le C_*\sqrt{cM}$, as proved below from the pre-decision action. Use the action bounds of Section~\ref{part-C-J-5} on the indicated enlarged lists when summing. No bound on the sum of all costs on the torus, proposed ranks, updated columns, new roots or future success enters these hypotheses.

\end{itemize}
For any prescribed small precision $\varepsilon>0$ satisfying Section~\ref{part-C-D-9} there is a measurable choice of \textbf{one} signed discrepancy per unit cell, supported on that cell, and a single simultaneous change of the reference followed by one local solution of the coupled scalar equation. Its rank is $\le C_*\varepsilon^{-2}A_i^2$. The full regular second and optical errors at the new weights are at most 
\dsp{C-D-284}{C_*(\varepsilon+A_* e^{-3\gamma M}+\max_i\eta_i).}
 The same bound in units $X_0$ holds for the indicated old pointwise packet rows. The real scalar displacement is estimated in local $L^2$, the imaginary part also pointwise, with size $C_*\max\eta_i$ and the exponential decomposition in Section~\ref{part-C-D-5}. Sections~\ref{part-C-D-6}--\ref{part-C-D-8} give the other conclusions including the moment cost, physical source bounds and the distinction between absolute and relative tests. All claims about intermediate operations use the old data.

The new regular second weight $w_2'$ can be taken at slope $s_{16.5}$ at a block end in the schedule of Section~\ref{part-C-J-3} with $s_j=\sigma_0' e^{j\Delta/256}$, the packet stack at $s_{15}$. At a clearing use the decrease in Section~\ref{part-C-L-8}. In both cases write $w_4'$ for the same weight with $M^{-6}$ less slope. We need $w_2'(r)/W(r)\le e^{-r/(2M^4)}$, which holds for large $M$ since $\Delta$ is fixed and the cumulative microstep losses over a block are $O_*(M^{-3})$. The new second and fourth weights in the proof refer to the entire polynomial-exponential weights. Subsequent decreases for right updates or return are allowed.

\subsection{Sign and size of the displacement}\label{part-C-D-2}
Use \eqref{formula:C-L-107} with $\xi_a=u_a$ and
$Z_a=Z_a^{\rm disp}$. The sign is actual minus reference, with
installed sources excluded. The interval starts just after the
last clearing and any contraction there. By the
\hyperlink{calc:C-L-108}{frame estimate} and \eqref{formula:C-L-109},
\dsp*{C-D-285}{d_a(t)\|R_a(t)^{-*}\mathscr L_{a,s}\xi_a(s) R_a(t)^{-1}\|_{\rm HS}^2
 \le \frac{(1+2\theta)e^{2\theta\Delta}}{n}\,
                 \frac{h(s)}{h(t)}|\xi_a(s)|^2 .}
On the fixed subcells this gives, including the proposed cost,

\dsp{C-D-286}{\sum_{\text{clearings and end repair in this block}} A_i^2
 \le C\Delta X_i^{\rm sub}/n,\qquad
 X_i^{\rm sub}=\int_{\rm block}\sum_{a\in i}|\xi_a|^2\,ds .}
 A cell cost here uses just the displacement actually cleared or repaired. Cells fixed within a block have bounded diameter and packing at every intermediate length. Refinement at tile edges has bounded multiplicity. By the individual action stop $X_i^{\rm sub}\le C_{*,D}cM^2$ this gives $A_*\le C_{*,D}\sqrt{\Delta k c M}$ and $\max\eta_i\le C_{*,D} k\sqrt{\Delta c}$. The prospective rank can thus be checked using action alone.

\subsection{One Hermitian projection with adaptive rows}\label{part-C-D-3}
Apply the Hermitian projection of Section~\ref{part-C-A-8}
to the entire stack $T$, with $M_0=T^*T$ and $V^0=Z^0-Y$.
The minimizer is continuous for fixed dimensions and positive
precision. The trace inequalities following the
\hyperlink{calc:C-A-264}{multiplier identities} give
\dsp{C-D-289}{\|TV^0\|\le\varepsilon,\quad
 \|TV^0\|_{\rm HS}^2+\|TY\|_{\rm HS}^2\le\|TZ^0\|_{\rm HS}^2,\quad
 r=\operatorname{rank}Y\le2\varepsilon^{-2}\|TZ^0\|_{\rm HS}^2,\quad
 \|Y\|_{\rm HS}\le\sqrt r\,\|Z^0\| .}
Here $\rank Y$ is at most twice the dimension of the active
eigenspace of $V^0M_0V^0$ by the same multiplier identity.

Split by absolute \textbf{spectral} value $L=e^{10\gamma M}$, writing $Z_i=Z_i^0+X_i$, with $X_i$ above $L$. Let $\chi$ project onto all labels with any high component. Then 
\dsp{C-D-290}{m_0=\max_i d(i\cap\chi)\le A_*^2 L^{-2},\qquad
 \max_{a,\pm}\|\chi w'_{2,\cdot a}Y_a^\pm\|
       \le \sigma_\chi=C_* M^2 H_* m_0^{1/4}
       \le \operatorname{poly}(M)e^{-4\gamma M}.}
 Apply Cauchy--Schwarz to the restricted square using the old fourth norm and sum $e^{-2\rho/M^4}$ over the cells, costing $O(M^8)$ before taking a fourth root. In particular $B_0=e^{3\gamma M}$ satisfies $B_0\sigma_\chi\le1$.

On cell $i$ concatenate the following rows vertically. One may use the whole cell as domain. To keep even the low spectral input support, take the domain to be the range of $1_{\{0<|Z_i|\le L\}}$ and extend both outputs by zero afterwards. This projection acts separately at each label and commutes with scalar spatial weights. The argument works in either convention. It only needs cell support. Keep $X_i$ in full throughout.

\begin{enumerate}
\item
Use $w'_{2,\cdot i} C^{(*)}1_i$ and $B_0\chi w'_{2,\cdot i} C^{(*)}1_i$ for both orientations. Their Hilbert--Schmidt norms after $Z_i^0$ are $\le C_* A_i$ by \eqref{formula:C-D-290}, Section~\ref{part-C-A-1} and bounded within-cell weight ratios. In fact the squared sum for one row is the integral over $l\in i$ of the squared Hilbert--Schmidt norms of the weighted directional maps at $l$ applied to $Z_l^0$.

\item
Use $(1_i q L_i)^*/X_0$ for the required horizontal families, including both active and waiting orientations, the raw and dual minus waves and the unweighted auxiliary pair. Include the unweighted versions with their own caps where used. Zero families can be omitted. For each such row the squared cost after $Z_i^0$ is 
\dsp*{C-D-291}{X_0^{-2}\int_{l\in i}\operatorname{Tr}[(Z_l^0)^2 q_l L_i^2 q_l^*]
       \le C_* A_i^2 .}
 Only a joint pointwise operator norm appears. This remains true on the restricted domain. Changing the fixed row scalings changes the constants in \eqref{formula:C-D-289}.

\item
For each of $w=1,W$ and both orientations take $\mathcal C_i=w_{\cdot i} C^{(*)}1_i$. Put $P_l^w=N_l^w(U^\pm)^4$ with the corresponding orientation and $p=\lfloor\alpha_p n\rfloor\ge2$. Define 
\dsp*{C-D-292}{B_i^w=\left(1+\sum_\pm\int_{l\in i}(P_l^w)^p\right)^{1/(4p)},\qquad
 f_b(D)=\|(\mathcal C_i D)_{b,\cdot}\|_{\rm HS}.}
 The row at $b$ has output in density coordinates, so $\int_b f_b(D)^2=\|\mathcal C_i D\|_{\rm HS}^2$. From the multiplier formula, Minkowski in $L^2(d_b)$ and $\|U\|\le\|U\|_{S_4}$, 
\dsp{C-D-293}{\|f(Z_i^0)\|_4^2
 \le C_*\int_{l\in i}\operatorname{Tr}|Z_l^0|^2\sqrt{P_l^w}
 \le C_* (B_i^w)^2 A_i^{2-1/p}(\sqrt{2n}L)^{1/p}
 \le C_* (B_i^w)^2 A_i^{2\theta_p}.}
Here $\theta_p=1-1/(2p)$. Use H\"older with exponent $2p$
on $\sqrt P$ and interpolate the other factor between its
integral $A_i^2$ and supremum $2nL^2$. The choices in
Section~\ref{part-C-D-9} give $(\sqrt{2n}L)^{1/p}\le2$.
Keep this exponent in the four rows
\dsp*{C-D-294}{\frac{A_i^{1/(2p)}}{B_i^w}[\sqrt{\vartheta}]\,\mathcal C_i,
 \qquad \vartheta\ge0,\quad\|\vartheta\|_{2,d}\le1}
 with independently varying $\vartheta$. If $A_i=0$ set the retained and removed operators to zero. Otherwise \eqref{formula:C-D-293} gives squared cost
$\le C_* A_i^{1/p+2\theta_p}=C_* A_i^2$ uniformly by duality.

\end{enumerate}
Solve \eqref{formula:C-D-289} with this whole stack and update each of the four weights to 
\dsp*{C-D-295}{\frac{f_b(V_i^0)^2}{\|f(V_i^0)\|_4^2+A_i^{2\theta_p}(B_i^w)^2}.}
 This is a continuous self-map of the product of four positive closed balls, at the fixed pre-jump data. Brouwer gives a common fixed point. With $x=\|f(V_i^0)\|_4^2$, $a=A_i^{2\theta_p}(B_i^w)^2$, the corresponding row in \eqref{formula:C-D-289} gives $x^2/(x+a)\le C_* a$. Thus 
\dsp{C-D-296}{\|f(V_i^0)\|_4+\|f(Y_i)\|_4\le C_* A_i^{\theta_p} B_i^w,\qquad
 r_i\le C_*\varepsilon^{-2} A_i^2,\qquad
 \|Y_i\|\le C_*\varepsilon^{-1}A_i L .}
The first assertion for $Y_i$ uses \eqref{formula:C-D-293} and
the triangle inequality. This also gives the bound with
$A_i^{1-1/p}$ since $A_*^{1/(2p)}\le2$, but the exponent
$\theta_p$ matches the spatial sum below.

Everything is Borel. Choose bases of spectral ranges by applying Gram--Schmidt to the projected coordinate vectors in order, skipping zero residuals on their Borel strata. Use the isometry $[\sqrt d]$ on each weight to obtain a fixed compact domain. The residual of the self-map is measurable in the data and continuous in the four variables. Bisect closed boxes and choose the first subbox with residual minimum zero on its compact intersection with the domain. Skip empty intersections. For each possible box compute the infimum on a deterministic countable dense subset of that intersection. The nested limit gives a measurable selection. One can also select a multiplier if desired. Its trace equals $\operatorname{Tr} V_i^0Y_i/(2\varepsilon^2)$, so search bounded positive matrices in successive integer boxes for the first with minimum residual zero, then bisect. No derivative of a selected optimum enters a homotopy.

\subsection{Simultaneous inversion at the second regular weight}\label{part-C-D-4}
Put $w=w'_2$, $V_i=V_i^0+X_i$, $V=\bigoplus_i V_i$ (temporarily denoting the retained operator), $P=C\bigoplus_i V_i^0$, $Q=C\bigoplus_i X_i=Q\chi$. These are the frozen data. In the unweighted norm and in every conjugation by $w_{\cdot a}$, 
\dsp{C-D-297}{\|P\|+B_0\|\chi P\|\le C_*\varepsilon,\qquad
 \|Q\|+B_0\|\chi Q\|\le C_* A_* .}
Apply the \hyperlink{calc:C-A-267}{cell estimate} in
Section~\ref{part-C-A-8}. For $P$ the two rows on cell $i$ have
bound $\varepsilon$ by \eqref{formula:C-D-289}. For $Q$ the bound
is $C_*A_i$ by \eqref{formula:C-D-290} and the same eigenbasis
calculation as for $Z_i^0$. In particular, restricting the input
to any union of cells replaces $A_*$ by the maximum there. The
same local bound holds for $P$ using the Hilbert--Schmidt estimate
in \eqref{formula:C-D-289}. These transfers use the center of the
input cell even when $V_i^0$ mixes labels inside it.

Use the \hyperlink{calc:C-A-268}{norm of Section~\ref{part-C-A-8}}
and $Q=Q\chi$. For $0\le t\le1$,
\dsp*{C-D-298}{T_t=(I+t(P+Q))^{-1},\qquad C_t=T_t C,\qquad
 \|T_t f\|_\#\le 2\|f\|_\#,\qquad T_t-I=-t T_t(P+Q).}
Consequently for $\|f\|_\#\le b$, in either operator or
Hilbert--Schmidt norm,
\dsp*{C-D-299}{\|(T_t-I) f\|\le C_* t(\varepsilon+A_*/B_0)b,\qquad
 \|\chi T_t f\|\le C_* b/B_0 .}
 Apply this at center $a$ to $Y_a^\pm$ and at $i$ to $C^{(*)}D_i$ for any $D_i=V_i^0,X_i,V_i,Y_i$, using the amplified Hilbert--Schmidt bounds in \eqref{formula:C-D-289} for \textbf{both} terms. With $Y_a^\pm(t)$ denoting columns of $C_t,C_t^*$, respectively, this proves 
\dsp{C-D-300}{\begin{aligned}
 \|w_{\cdot a}(Y_a^\pm(t)-Y_a^\pm)\|
   &\le C_* t(\varepsilon+A_*/B_0),\qquad
 \|\chi w_{\cdot a}Y_a^\pm(t)\|\le C_*/B_0,\\
 \|w_{\cdot i}C_t^{(*)}D_i\|_{\rm HS}
       +B_0\|\chi w_{\cdot i}C_t^{(*)}D_i\|_{\rm HS}&\le C_* A_i .
\end{aligned}}
 This strengthens \eqref{formula:C-A-269} before retuning. The inverse of $C_t$ is $C^{-1}+tV$, Hermitian minus $iI$. Both Ward identities persist. No uniform smallness of $T_t-I$ on arbitrary inputs follows from \eqref{formula:C-D-300}.

For \textbf{pure clearing} take $P=0$, $X=Z=\chi Z\chi$ on the flagged set with mass $\le e^{-\delta M}$ per cell. In \eqref{formula:C-D-290} use $\sigma_\chi=C_*M^2 H_* e^{-\delta M/4}$, take $B_0^{-1}=\sigma_\chi$ and put $\varepsilon=0$ in \eqref{formula:C-D-297}--\eqref{formula:C-D-300}. There is zero discarded rank. The inverse formula holds for every prefix, without a pointwise bound on any high multiplier.

\subsection{Diagonal forcing and the simultaneous scalar equation}\label{part-C-D-5}
Write $\widehat\eta_i=\eta_i$ for a repair and $\widehat\eta_i=\sigma_\chi\eta_i$ for clearing. At every frozen prefix the derivative is the sum of $-C_t V_i C_t$. Each direction separately preserves unitarity of $I+2iC_t$ to first order. Its two column derivatives have Hilbert--Schmidt norms bounded by 
\dsp{C-D-301}{C_* \sqrt n\,\widehat\eta_i e^{-b_0\rho_{ai}}}
 for some fixed $b_0>0$, by \eqref{formula:C-D-300} and restricting the final column to $i$, also to $\chi$ for clearing. Differentiate the Ward Gram at $a$ to bound the imaginary part of the normalized diagonal trace by \eqref{formula:C-D-301} divided by $\sqrt n$ up to constants. For the full trace in $L^2(d)$ pair the row of $C_t V_i$ against the restricted column. The normalized trace gains $C_*/\sqrt n$ against that row's Hilbert--Schmidt norm since the column has at most $2n$ input dimensions and bounded operator norm. The integral of the squared row norm is the Hilbert--Schmidt square in \eqref{formula:C-D-300}. This gives the same bound $C_*\widehat\eta_i e^{-b_0\rho_{Ji}}$ on the trace in each cell $J$.

The integrated changes of the scalar kernels $\mathcal Q$ and $P_R(a,l)=\tau((\Re C)_{al}(\Re C)_{la})$, written in densities, have absolute row and reversed row sums at $a$ bounded per $i$ by $C_*\widehat\eta_i e^{-b_0\rho_{ai}}$. Pair each differentiated column against the opposite bounded one by Hilbert--Schmidt Cauchy--Schwarz, allowing arbitrary signs in the summation. The same estimate times $d_a$ applies to the rows and columns of the derivative of the directed form $L$ of \eqref{formula:C-P-141}, including the changing diagonal. Its two marginals vanish separately for each $i$ by the unitary tangent. These arguments use the fixed old measure.

Let $C^b=C_t$ for any chosen frozen prefix, $C_b(e)=(I-C^b[e])^{-1}C^b$, $g=\tau\operatorname{diag}(C^b-C)$. In old density units the root equation is 
\dsp{C-D-302}{e=g+\tau\operatorname{diag}(C_b(e)-C^b),\qquad e=(\nu'-\nu)/y .}
 This follows by inserting $h[B(\nu'-\nu)]=R^*[e]R$ into the physical inverse. For small fixed $b>0$ use 
\dsp*{C-D-303}{E_i(a)=\widehat\eta_i e^{-b\rho_{ai}},\quad E=\sum_i E_i,\qquad
 \|f\|_E=\sup_J\frac{\|1_J f\|_{2,d}}{E(J)}
             +\sup_a\frac{|\Im f_a|}{E(a)} .}
 Weights on a cell are comparable to their center values, $E(a')/E(a)\le e^{b\rho_{a'a}}$ and $E_*=\sup E\le C_*\max\widehat\eta_i$. Zero envelope gives the zero solution. Otherwise $\|g\|_E\le C_*$ by \eqref{formula:C-D-301}.

We check the inputs to the contraction in Section~\ref{part-C-L-10} for \eqref{formula:C-D-302}. The derivative at zero is $\mathcal Q^b$
of the frozen kernel, with $L^2(d)$ norm at most $q_0+C_*E_*<1$
by the absolute row comparisons. Both weighted columns give uniform
Schur sums with $e^{b_0\rho}$ after decreasing $b_0$. In the
conjugation argument of \eqref{formula:C-A-235} choose
$s>0$ so the $C_*s$ perturbation preserves the gap, then $b<s/2$.
This yields cell norms $\le C_* e^{-s\rho_{JK}}$ for the inverse.

For the imaginary equation use $D_{al}=\tau(U_{al}U_{al}^*)$,
$D_s=(D+D^\top)/2$ and the old split $P_R=P_h+P_l$ at $D_s>r$.
Here the subscript $s$ denotes symmetrization. Convexity of
$\phi_r(t)=t^2/(t+r)$ and the first directional Section~\ref{part-C-A-1} test give
$\sup_a\int_l\phi_r(D_s(a,l))\le2\epsilon_1$ for large $M$,
allowing the rounding $n_a/n$. Since $P_R\le D_s$, the row mass
of $P_h$ is at most $4\epsilon_1<1/2$ and $P_l\le r$.
For $P_h^b=P_h+(P_R^b-P_R)$ the absolute row sum stays below one
even with $e^{b\rho}$ by \eqref{formula:C-D-301}, \eqref{formula:C-D-300} and small $b$. With
$B^b=\Im C^b$ and $D_B^b(a,l)=\tau(B^b_{al}B^b_{la})$ in densities,
the identity in Section~\ref{part-C-L-10} reads
\dsp*{C-D-304}{(1-P_h^b)\Im u=\Im f+(P_l-D_B^b)\Im u+(\Im\mathcal Q^b)\Re u .}
The three kernels on the right have the exponential $L^2$ row
bounds of Section~\ref{part-C-L-10} by \eqref{formula:C-D-300}, the Ward column pairing for $B^b$, and
$|\Im\mathcal Q^b|^2\le4 P_R^b D_B^b$. Thus the inverse estimate
holds on the full real normed space.

For $D=C^b[e]$, Minkowski and Cauchy--Schwarz on $J$ give
$\|w'_{2,\cdot J}D1_J\|\le C_*\|1_J e\|_2$.
The proof of \eqref{formula:C-D-297} gives $\|D\|\le C_* E_* \|e\|_E$ even at full
conjugation. In this notation \eqref{both:insert} gives
\dsp*{C-D-305}{\|1_J D\|_{\rm HS}\le C_*\sqrt n E(J)\|e\|_E,\qquad
 \|D Y_a^+(t)\|+\|[\Im e]Y_a^+(t)\|\le C_* E(a)\|e\|_E .}
Indeed the first squared norm is
$\int_l |e_l|^2\|1_J Y_l^+(t)\|_{\rm HS}^2$ and the second
uses exponential column decay against the input-cell bound.
The imaginary identity used in the contraction specializes to
\dsp*{C-D-306}{\Im C_b(e)=C_b(e)^*(I+[\Im e])C_b(e)}
since the frozen absorption is $I$. All hypotheses of Section~\ref{part-C-L-10} now
hold, so \eqref{formula:C-D-302} has the selected measurable solution with
$\|\Im e\|_\infty<1/2$.

The scalar interpolation uses $u e$, $0\le u\le1$ after the common frozen move, with $a_l(u)=1+u\Im e_l$, $D_u=[\sqrt{a(u)}]$. Its normalized counting kernel $D_u C_b(u e)D_u$ has inverse imaginary part $-I$. Its measure is $a(u)^2 d$ and density kernel $a_b(u)^{-1/2} U_b(u e)_{bl}a_l(u)^{-1/2}$, where $U_b(u e)$ denotes the kernel of $C_b(u e)$. The Neumann series in the full conjugation gives an additional column error $\le C_* E_*$ including these legs in the common isometry. This proves \eqref{formula:C-D-284} and the optical Gram estimate. The solution at any frozen prefix also obeys the same bounds. The interpolation itself only has to join the endpoints and can be off the root between them.

\section{Spatial cost, signed support and rank}\label{correction:cost}
\subsection{Local form, density and pair charges}\label{part-C-D-6}
Split $e_i=e E_i/E$ after solving \eqref{formula:C-D-302}. Then for the cell center $J$ and any fixed $m$, 
\dsp{C-D-307}{\|1_J e_i\|_2\le C_* E_i(J),\quad |\Im(e_i)_a|\le C_* E_i(a),\quad
 \|(1+\rho_{\cdot i})^m e^{b\rho_{\cdot i}/2}e_i\|_2\le C_{*,m}\widehat\eta_i .}
 In a tube of radius $M^{15}\ell_{\rm end}$, or any fixed enlargement, the $L^2$ norm of $e$ is $\le C_*(\sum_{\rm near}\widehat\eta_i^2)^{1/2}+e^{-M^{10}}$ by cell convolution in $\ell^2$. Use twice the tube for the nearby cells. The remote exponential survives summing $e^{O_*(M^2)}$ cells.

At $u e$ differentiate the normalized path in each \textbf{real} direction $e_i$. Its inverse has imaginary part $-I$ for every such small independent change. The two marginals of each form derivative vanish by \eqref{formula:C-P-141}. Its inner derivative is $C_b(u e)[e_i] C_b(u e)$ and the two explicit derivatives use $\Im e_i/(2a(u))$. The same cell and column argument as in Section~\ref{part-C-D-5} gives column operator bounds $\le C_* E_i(a)$ for all three terms and both orientations. Thus their absolute form row and column sums at $a$ are $\le C_*d_a E_i(a)$, their absolute analytic row and reversed row changes in old density units are $\le C_* E_i(a)$, and the logarithmic derivative of the new measure has this last bound. For the analytic operator in counting coordinates the square-root weights on its kernel cancel the changing density denominators, so the same estimates apply with Schur weight $\sqrt d$. This gives the exponential version of \eqref{formula:C-P-191} and the corresponding analytic and density bounds of Section~\ref{part-C-P-8}, with unit supports enlarged by a fixed factor. In particular every factor of $\eta_i$ in the resulting linear charges is replaced by $\widehat\eta_i$ even at clearing.

For the pair estimate use $X_{QJ}$ from \eqref{formula:C-A-251}
with $D=D_*$, on both parts of the homotopy up to the first value $2K$.
The scalar legs cancel against the two measures. For a unit cell $A$
meeting $Q$, the covering in Section~\ref{part-C-A-6} gives
$\mathcal O(A\cap Q,J)\le CKD^{-84}$ throughout this interval.
For the cubic kernel $\mathcal K$ in Section~\ref{part-C-A-7}
the Cauchy--Schwarz estimate there reads in operator order
\dsp*{C-D-308}{\mathcal K^*\mathcal K\preceq C_*[1_{A\cap Q}(a)\int_{b\in J}(U_{ba}^*U_{ba})^2] .}
 For the current inner kernel $C_\circ$ and insertion $H_i$ use
\eqref{formula:C-A-260} with the same $s,t$ and
$\widetilde C=R_{iA}^8[t]^{-1}[s]C_\circ 1_{A\cap Q}$.
The required directional weights are at most $C(1+\rho_{la})^{50}$
by the same quotient estimate, so the absolute derivative on $A$ is bounded by
\dsp*{C-D-309}{C_* \sqrt{\mathcal O(A\cap Q,J)/n}\,D^{-42}R_{iA}^{-8}
            \|[s] C_\circ H_i[s]^{-1}[t]\|_{\rm HS}.}
 For $H_i=-V_i$ the last factor is $O_*(A_i)$ by \eqref{formula:C-D-300} and the input support. At clearing restrict $\widetilde C$ also to $\chi$ on output and gain $\sigma_\chi$ by \eqref{formula:C-D-300}. For $H_i=[e_i]$ the last factor is at most $C_*\sqrt n\|t e_i\|_2$ by $s_b/s_l\le(1+\rho_{bl})^{42}$ and \eqref{formula:C-D-307}. Sum over $A$ and normalize to obtain the absolute bound 
\dsp{C-D-310}{C_*\sqrt K\,m^{-2} (1+\operatorname{dist}(i,Q)/\ell)^{-6}\widehat\eta_i}
 per cell, with the reversed estimate exchanging $Q,J$. The weight sum in $i$ costs $O(m^2)$. Thus total variation here is $\le C_*\sqrt K\max_i\widehat\eta_i$, less than $K/2$ for small $c$. This excludes the provisional $2K$ even at an intermediate point. It also proves the cell fourth estimates used under the homotopy by summing the unit pair decay.

For the area charge of the end repairs apply \eqref{formula:C-P-190}
to $\eta_i=A_i/\sqrt n\le C\sqrt{\Delta X_i^{\rm sub}}/n$
by \eqref{formula:C-D-286}. With
$p_i=|Q_i|/|Q|$ for descendants of $Q$ and zero otherwise, \eqref{formula:C-L-106}
gives
\dsp*{C-D-311}{\sum_i p_i\eta_i\le C_{*,D}k\sqrt c+
             C_{*,D}\sqrt{c(1+T)}/(Mn).}
 Clearings have negligible total even on $O_*(M^3)$ checks by \eqref{formula:C-D-290} with their flag mass. These estimates supply the hypothesis of the area version of Section~\ref{part-C-P-8}. For the eligible-square mass, in units of $\sum y_a^2$, divide the local $d_a$ bound by $kh$ and use the upper mass per unit cell. For $r\ge\ell$ the relative charge in units $r^2$ of cell $i$ is bounded by $C_*\widehat\eta_i(\ell/r)^2 e^{-b\,\operatorname{dist}(i,Q)/(2\ell)}$. Sum on dyadic enlargements of $Q$ by the same area estimate, with the exponential absorbing the enlarged area. The fixed-label per-unit-time log change is $\le C_*(1+\Delta^{-1})\max\eta_i+o(1)$ by exponential packing. One does not sum this last maximum over the entire horizon. The same per-unit bound holds for the gap errors and for \eqref{formula:C-D-310} with its $\sqrt K$ factor.

\subsection{Both fourth weights at every proposed jump}\label{part-C-D-7}
Set $\zeta=M^{-6}/2$, and use $w'=1,w_4'$ with matching $w=1,W$. If $D_i$ act within disjoint input cells, the following estimate uses only the right \textbf{second} columns from \eqref{formula:C-D-300} and the old $f$ of Section~\ref{part-C-D-3}. 
\dsp{C-D-312}{\left\|w'_{\cdot a}\sum_i C D_iY_a^+(t)\right\|_{L^4(d;S_4)}^2
 \le C_*\sum_i e^{-2\zeta\rho_{ia}}\|f(D_i)\|_4^2.}
 At output $b$ concatenate rows $(C D_i)_{b,\cdot}$ on their orthogonal cells with scalar factors $w'_{ba}/(w'_{ia}e^{\zeta\rho_{ia}})$. The weight quotient bounds the squared Hilbert--Schmidt norm by $C_*\sum_i e^{-2\zeta\rho_{ia}}f_b(D_i)^2$. The common right column consisting of blocks $w'_{ia}e^{\zeta\rho_{ia}}1_i Y_a^+(t)$ has bounded operator norm by \eqref{formula:C-D-300}. Bound $S_4$ by $S_2$, then apply Minkowski to the squares. The reverse orientation is identical. If $D_i=X_i$, restrict this right column to $\chi$, gaining $B_0^{-2}$ in \eqref{formula:C-D-312}. The first estimate of \eqref{formula:C-D-293} with the old cap gives $\|f(X_i)\|_4\le C_* A_i H_*$ without a multiplier cutoff. Since $\sum_i e^{-2\zeta\rho_{ia}}\le C M^{12}$, the additive high error in fourth norm is at most $\operatorname{poly}(M)e^{-2\gamma M}$ per column. At a clearing it is at most $\operatorname{poly}(M)H_*^2 e^{-\delta M/4}$.

Use $C_t-C=-t C V C_t$. For the low term use \eqref{formula:C-D-296} in \eqref{formula:C-D-312}. Since $B_i^w\le C_* H_*$ we already obtain the crude $\operatorname{poly}(M) H_*$ on \textbf{every} frozen column, including a first proposed failure. For a pure clearing the \hyperlink{calc:C-L-114}{cell bound}
of Section~\ref{part-C-L-8} gives $\|CZ\|_{4\to4}\le
C_* H_* A_* e^{-\delta M/4}$ even at the old weight. The
directional estimate there gives the stated Schatten estimate
after summing a basis.

For the joint estimate use the window of Section~\ref{part-C-H-1}
of length at most $BM$, with $\ell\le\ell_{\rm end}$.
Put $\pi_a=\exp(-M^{-9}\dist(a,x)/\ell_{\rm end})$ and
$m_a=d_a\pi_a g_a$, where $e^{-C_*\delta_1p}\le g_a\le1$.
For $w=1,W$ put $\mathfrak P_w=\sum_{\pm,a}m_a(P_a^w)^p$.
Write $F=D_f+\mathfrak P_W+C_P^p\mathfrak P_1$ with
$D_f=(C_2n)^p C_*M^{18}e^{BM+O_*(1)}$ as in
Section~\ref{part-C-H-5}. Its $4p$-th root is the joint
$L^{4p}(m;L^4(d;S_4))$ norm with a floor coordinate and
multipliers $1,C_P^{1/4}$. Write $dm_a$ for summation with mass $m_a$.

For inputs beyond $M^{15}\ell_{\rm end}$ the weight $\pi_a$ is
at most $e^{-M^6}$. For inner inputs and cells beyond twice that
radius we have $\zeta\rho_{ia}\gtrsim M^9$. The preceding crude
bound makes both errors negligible even after $e^{O_*(M^2)}$
losses and the $4p$-th root. On a set $I$ of remaining cells put
$a_I^2=\sum_{i\in I}A_i^2$ and abbreviate $B_i=B_i^w$.
Since $\pi_a/\pi_i\le e^{M^{-9}\rho_{ia}}$ for the cell center,
packing and the lower bound on $g$ give
\dsp*{C-D-313}{\int e^{-4p\zeta\rho_{ia}}B_i^{4p}\,dm_a
 \le C_*M^{12}\pi_i B_i^{4p}
 \le C_*M^{12} e^{C_*\delta_1p} F .}
Use \eqref{formula:C-D-296} in \eqref{formula:C-D-312}.
The exponents $1/\theta_p$ and $2p$ are conjugate, so
\dsp*{C-H-371}{\sum_{i\in I}e^{-2\zeta\rho_{ia}}A_i^{2\theta_p}B_i^2
 \le a_I^{2\theta_p}\left(\sum_{i\in I}e^{-4p\zeta\rho_{ia}}B_i^{4p}\right)^{1/(2p)}.}
Raising to $2p$ leaves a single sum. Integrate using the
\hyperlink{calc:C-D-313}{packing bound} and disjointness of cells,
\dsp*{C-H-372}{\sum_a m_a\sum_{i\in I}e^{-4p\zeta\rho_{ia}}B_i^{4p}
 \le C_* M^{12}\sum_{i\in I}\pi_i B_i^{4p}
 \le C_* M^{12}e^{C_*\delta_1p}(\mathfrak P_w+D_f).}
Indeed the constant in $(B_i^w)^{4p}$ costs
$\sum_i\pi_i\le C_*M^{18}e^{BM}$, and on $i$ the ratio
$\pi_i/\pi_l$ is bounded. Taking the $4p$-th root absorbs the
polynomial since $p\asymp M$. The relative increment from the
low cells is therefore at most
\dsp{C-D-314}{C_*a_I^{\theta_p}
 \le C_*\left(\sum_{i\in I} A_i^{2\theta_p}\right)^{1/2}
 \le C_*|I|^{1/(4p)}a_I^{\theta_p}.}
Only the first bound is needed. It is independent of the number
of cells. Constants multiply only increments.

For the retuning write $U'$ for the frozen kernel, $Y''_a$ for the column of $C_b(u e)$, and $P_l'=N_l^{w'}(U')^4$. Its left column at $l$ may be large. For any multiplier $Z$ of density cost $A$ the two-kernel estimate is 
\dsp*{C-D-315}{\|w'_{\cdot a} C^b[Z]Y''_a\|_{L^4(S_4)}^2\le C_* A^2 L_a,\qquad
 L_a=\left\|\int_l(w'_{la})^2\sqrt{P'_l}\,(Y''_{la})^*Y''_{la}\right\|.}
The proof works for any left and right kernels with the indicated
bounds. Factor through the column $w'_{la}(P'_l)^{1/4}Y''_{la}$.
In the row $w'_{bl}U'_{bl}Z_l/(P'_l)^{1/4}$ include the bounded
weight quotient and omit zero columns. By Minkowski the row times
its adjoint has $L^2(d_b;S_2)$ norm at most
$C_*\int_l\|Z_l\|_{\rm HS}^2=C_*A^2$.
Indeed expand $Z_l Z_l^*$ in rank-one terms and use the fourth
norm at $l$. The column has squared norm $L_a$, giving the claim
by positive order. For a maximizing unit input at $a$ apply Jensen
to the bounded directional measure of the right column. Replace
its density by the trace only after taking the power to get
\dsp*{C-D-316}{\int L_a^{2p}\,dm_a\le n C_*^{2p} \int (P'_l)^p\,dm_l .}
 The reversed sum of this trace, with the $\pi$ ratio, is $O_*(n)$ by the reversed second estimate and the $M^{-6}$ slope surplus. Compensation costs $e^{C_*\delta_1p}$ absorbed above.

Apply this with $Z=u[e]$ on twice the inner tube. By \eqref{formula:C-D-307} its density cost is $\le C_* a_j+e^{-M^8}$, where $a_j^2=\sum_{\rm enlarged}A_i^2$ in a further enlargement for repair $j$. Thus the relative increment of the frozen joint root is at most $C_*a_j+o(M^{-4})$. For remote multipliers use \eqref{formula:C-D-312} with the frozen left kernel, right $Y''$, and $\|f([1_i e])\|_4\le C_*\sqrt n\|1_i e\|_2\sup_l (P'_l)^{1/4}$. This gives exponential suppression on inner inputs and, applied without restriction, a crude $\operatorname{poly}(M)H_*$ on every retuned column before invoking the outer $\pi$ tail. Final output normalization cancels exactly against the measure. The net input factor in the moment at $a$ is $a_a(u)^{2-2p}$, costing $O_*(a_j/\sqrt n)+o(M^{-4})$ in log root on the inner tube by \eqref{formula:C-D-307}. This proves the comparison at both weights. For a clearing use the local $\widehat\eta$ bound in this last crude estimate directly. Its second and fourth pre-leg errors and final additional scalar errors are then $\le e^{-\delta M/100}$ for $\delta>10^4\gamma$, and \eqref{formula:C-D-307} controls the local scalar even where its real part could be large pointwise.

Apply \eqref{formula:C-D-314} to the whole enlargement.
By \eqref{formula:C-D-286}, tiles below the mark threshold
contribute at most $C_*\operatorname{poly}(M)e^{BM-b_1M/2}$
to $a_j^2$. If there are marks, write $A_{\mathcal T}^2$
for the squared cost on tile $\mathcal T$ and use
$x^{\theta_p}+x\le2(1+x^2)$. Thus
\dsp{C-D-317}{\frac{\log^+(F_{\rm after}/F_{\rm before})}{4p}
 \le C_*(a_j^{\theta_p}+a_j)+o(M^{-4})
 \le C_*\sum_{\mathcal T\ {\rm marked}}(1+A_{\mathcal T}^2)+o(M^{-4}).}
Compare every prefix of the homotopy to the same initial state.
Charge only the maximum over the interpolation. A clearing costs
$o(M^{-4})$. Section~\ref{part-C-H-2} sums the first bound in
\eqref{formula:C-D-317} together with the ordinary drift costs.

\subsection{Signed supports, row costs and lists}\label{part-C-D-8}
Use the old right coordinates throughout this subsection. For a physical input $P_{\rm in}$ let $q^\pm=[d]^{-1/2}R G^{(*)}P_{\rm in}$ be its density waves. For weighted families the stack, its adjoint and \eqref{formula:C-D-289} give 
\dsp{C-D-318}{\|V_i^0 q L_i\|\le C_* X_0\min(\varepsilon,A_i),\qquad
 \|Y_i q L_i\|+\|X_i q L_i\|\le C_* X_0 A_i .}
 The high bound follows by the multiplier cost alone. For $q_t^+=(I+tCV)^{-1}q^+$ the difference is $-t C_t V q^+$. Pair at $a$ against $Y_a^-(t)$ restricted to cell $i$, additionally restricted to $\chi$ on the high term. Since $\|L_i^{-1}L_a\|\le C_* w_{{\rm p},ia}$, \eqref{formula:C-D-300} and the fixed slope gap give the pointwise weighted row change $\le C_*X_0(\varepsilon+A_*/B_0)$. On this row norm $C_t[e]$ costs $C_*\sup_i\|1_i e\|_2$ by the same cell argument. Apply the scalar inverse to $q_t^+$, then multiply by the explicit $a_a(1)^{-1/2}$ in density units. This proves \eqref{formula:C-D-284} in cap units for each family, including the unweighted auxiliary by taking $L_i=I$. For the minus signs replace $C$ by $C^*$ and $e$ by $\bar e$. For a near center set of old columns the assertions pass by input restriction.

For the following absolute second comparisons take a spatially weighted tuple with $L_b=\operatorname{diag}_j w_{{\rm p},bj}$. For the auxiliary with $L_b=I$ use the local regularized comparison below and \eqref{formula:C-S-507}, \eqref{formula:C-S-517} instead. Given any positive output weight $D$ varying by bounded ratios in a cell and corresponding input weights $D_j$, assume both ratios $D_i/D_j$ and $D_j/D_i$ are $\le C_* w_{{\rm p},ij}e^{-b'\rho_{ij}}$ with fixed $b'>0$. This covers both signed conjugations after a fixed loss and the future-square estimate for inputs in the square with $D_j=1$. For a unit input $x$, squaring \eqref{formula:C-D-318} and summing disjoint cells yields 
\dsp*{C-D-319}{\|[D] V^0 q D_{\rm in}^{-1}x\|_2^2\le C_*X_0^2\varepsilon^2
                   \sum_{i,j}e^{-2b'\rho_{ij}}|x_j|^2\le C_*X_0^2\varepsilon^2 .}
 Use the same bound with $A_*$ for $X$ and $\sup_i\|1_i e\|_2$ for the scalar. On the high term the opposite wave gains $C_* X_0\sqrt{m_0}$ in restricted second norm by the same sum with the mass on $\chi$ and the post-change pointwise row bound. For the wave change use the horizontal row estimate just proved, before the explicit legs. Write $z_b=q_e(b)-q(b)$ and $\delta_q=\varepsilon+E_*+A_*/B_0$. Then, in either orientation, 
\dsp*{C-D-320}{\begin{aligned}
 \|[D]z D_{\rm in}^{-1}x\|_2^2
 &\le C_*X_0^2\delta_q^2
       \int_b\sum_j\frac{D_b^2\|x_j\|^2}{D_j^2 w_{{\rm p},bj}^2}\\
 &\le C_*X_0^2\delta_q^2
       \sum_j\|x_j\|^2\int_b e^{-2b'\rho_{bj}}
 \le C_*X_0^2\delta_q^2 .
 \end{aligned}}
 Indeed $z_b L_b$ acts on $D_b L_b^{-1}D_{\rm in}^{-1}x$ as a single operator. Bounded cell mass and packing give the last inequality. The same calculation applies to reciprocal weights. It needs no comparison of two output weights at distinct cells. The exterior scalar legs and the isometry for the new density cost $O_*(E_*)$ in relative terms.

Thus the changes and the physical compression difference 
\dsp*{C-D-321}{\delta T=-(q_e^-)^*(V-[e])q^+}
 with the newly computed minus wave \textbf{before} scalar legs, obey the fixed additive tolerances of Section~\ref{part-C-A-9} at the indicated spare slope, assuming the corresponding old second test $K_Z$. More precisely the low plus scalar term in the compression is $\le C_* X_0 (K_Z+X_0\delta_q)(\varepsilon+E_*)$ up to the negligible high remainder. The high part costs $\le C_* X_0^2 A_*\sqrt{m_0}$. The wave change in second norm is $\le C_*(X_0+K_Z)(\varepsilon+E_*+A_*/B_0)$ including the legs. No norm obtained by summing basis vectors of a possibly large old input has been used.

These are \textbf{absolute} comparisons in units of the packet caps. In the regularized metric of Section~\ref{part-C-S-5} an input $u$ is tested with $N_\pm(u)^2=\|q_\pm(u)\|_2^2+\eta_*^2\|u\|^2$, $\eta_*=e^{-d_* M}$, where $\pm$ here denote time sides. The global bound on $T_t$ and its inverse from \eqref{formula:C-D-297} is only $C_*(1+A_*)$. Here is the local version. Let $\mathcal B_1$ consist of the cells within $M^6$ current units of the supports of a tested finite history. Enlarge it by another $M^6$ units to obtain $\mathcal B_2$ for the costs. Both enlargements fit the history boxes. Physical coefficients in either frame are $\le e^{C_*H}\|u\|$ up to polynomials by the elapsed clock, the provisional pulse fraction, and \eqref{formula:C-D-296} at earlier births. This uses only old sources and the just proved scalar ratio. Thus each outside wave tail beyond the first enlargement is $O(e^{-M^4})\eta_*\|u\|$ by the regular exponential bounds, bounded support-cell masses and the history size. The same holds for the frozen wave. For the old wave $f$, restrict the input of $P+Q$ to the
enlargement and its complement. By the local estimate after
\eqref{formula:C-D-297} and the \hyperlink{calc:C-D-298}{inverse bound},
\dsp*{C-D-322}{\|(T_t-I)f\|\le 2t\|(P+Q)f\|_\#
 \le C_*t\big(A_{\rm near}\|f\|+A_* e^{-M^4}\eta_*\|u\|\big).}
Here $A_{\rm near}=\max_{i\in\mathcal B_2}A_i$.
The reverse estimate follows from $T_t^{-1}-I=t(P+Q)$ applied to
the frozen wave. Thus the restricted norm is needed only on the
image of $P+Q$, with no loss of $B_0$ on the old wave.

For the scalar step we retain the contribution from outside
$\mathcal B_2$. For each cell $J\in\mathcal B_1$,
\eqref{formula:C-D-307} gives
\[
 \|1_J e\|_{2,d}+\sup_{a\in J}|\Im e_a|
 \le C_*\sum_i\widehat\eta_i e^{-b\rho_{Ji}}
 \le \frac{C_*}{\sqrt n}
       \big(A_{\rm near}+A_*e^{-b'M^6}\big)
\]
for some fixed $b'>0$. Indeed $\widehat\eta_i\le A_i/\sqrt n$.
For $i\notin\mathcal B_2$ reserve half the exponential for the
distance to $J$. The remaining exponential is summable by cell
packing, as in Section~\ref{part-C-D-6}.

Write $q_t$ for the frozen wave, $q_e$ for the wave after the
scalar insertion in the old measure and
$N_t(u)^2=\|q_t\|_2^2+\eta_*^2\|u\|^2$. By
\eqref{formula:C-D-300} and Cauchy--Schwarz on each input cell,
\[
 \|C_t[e]q_t\|_2
 \le C_*\left(\sum_J\|1_J e\|_2^2\|1_J q_t\|_2^2\right)^{1/2}.
\]
Indeed the bound from $J$ to an output cell $K$ carries a factor
$e^{-b'\rho_{KJ}}$ after decreasing $b'$, so the cell convolution
is bounded on $\ell^2$. Outside $\mathcal B_1$ use the uniform
bound $C_*A_*/\sqrt n$ on $\|1_J e\|_2$ and the frozen wave tail
above. With $D_1=[\sqrt{1+\Im e}]$ this yields
\[
 \|C_t[e]q_t\|_2+\|(D_1^{\pm1}-I)q_t\|_2
 \le C_*\frac{A_{\rm near}}{\sqrt n}\|q_t\|_2
       +o(M^{-4})N_t(u).
\]
For the explicit factors use the pointwise imaginary bound and
$|\Im e|<1/2$. The same convolution with the uniform bound gives
$\|C_t[e]\|\le C_*A_*/\sqrt n<1/2$ for small $c$.
Since $q_e-q_t=(I-C_t[e])^{-1}C_t[e]q_t$, the preceding estimate
also bounds $\|D_1q_e-q_t\|_2$ up to a fixed factor. Here $D_1q_e$
is the new wave transported isometrically to the old measure.
Thus the relative change of the regularized norm is at most
$C_*A_{\rm near}/\sqrt n+o(M^{-4})$. Taking $c$ smaller if necessary
gives the same bound in the reverse direction, with a larger constant.
For the other orientation use $C_t^*$ and $\bar e$.

Therefore the ratio of the two regularized norms and its reciprocal are bounded by $C_*(1+A_{\rm near})^{C_*}$, and by $1+o(M^{-4})$ on an unmarked enlargement, where \eqref{formula:C-D-286} bounds every local cost exponentially. A marked block spends at most $C_*a_l$ in log ratio, with $a_l=1+\sum_{\rm near} A_i^2$ there and zero otherwise. In the mixed test put $V-[\bar e]$ on the old minus row and use the new wave on the right. On the enlargement, \eqref{formula:C-D-318} and the square sum in \eqref{formula:C-D-307} give norm $\le C_*X_0(\sum_{\rm near}A_i^2)^{1/2}$ up to remote errors. The exterior wave error remains negligible even against $e^{O_*(M^2)}$ intermediate norms of the product on all cells, by the cellwise bound \eqref{formula:C-D-318}. This proves the jump part of Section~\ref{part-C-S-5} with a mixed prefactor allowed to depend on $k$, without a loss of $\eta_*^{-1}$ on the principal comparison. For a clearing the old-frame resolvent difference itself is exponentially small by Sections~\ref{part-C-D-4}--\ref{part-C-D-7}, with norm $\le C_*e^{-\delta M/100}$ also in smaller signed slopes by cell integration and Schur. The direct physical product with two arbitrary inputs then costs at most $\operatorname{poly}(M)e^{2d_*M+C_*H-\delta M/100}$ in the regularized metric.

For births set $t=1$, $C_e=C_b(e)$ in old coordinates. A useful sharpening is 
\dsp{C-D-323}{\|w'_{2,\cdot i} C_e^{(*)}Y_i\|_{\rm HS}\le C_* A_i,\qquad
 \|Y_i q_e^-\|\le C_* X_0 A_i .}
 For the first use \eqref{formula:C-D-300} and the scalar inverse at full weight. For the second expand the minus wave as $q_e^-=q^- - C_t^*Vq^-+ C_t^*[\bar e]q_e^-$. Apply $Y_i$ and sum the localized adjoint of \eqref{formula:C-D-300} against \eqref{formula:C-D-318}, using its $\chi$ gain on $Xq^-$. The last term uses the post-repair pointwise bound just proved and the local scalar estimate. Thus \eqref{formula:C-D-323} has no maximum cost from a neighbor.

Add $R^* V R$ to the reference. The actual matrix and covariance are unchanged. The remaining new physical discrepancy is $\sum_i R^*Y_iR$. Write $Y_i=p_i\Sigma_i p_i^*$ with $p_i$ the nonzero eigenvectors times square roots of absolute eigenvalues and $\Sigma_i$ the signs. Record $P_i=R^*p_i$, using the counting isometry before the physical congruence. This preserves the sign of actual minus reference and the cell support, even for a nonlocal matrix within that cell. Only the inertia of $Y_i$ is relevant. Never require its sign to commute with the incoming shift. Old signed sources are unchanged. If $R'=D_1R$, the current framed discrepancy is $Y_i'=D_1^{-1}Y_iD_1^{-1}$ and the raw factor has norm $\le C_*\varepsilon^{-1/2} A_i^{1/2} e^{5\gamma M}$ in that frame. In counting units, 
\dsp*{C-D-324}{Y'_i C'^*=D_1^{-1}Y_i C_e^* D_1,\qquad
 Y'_i q'_{\rm post}=D_1^{-1}Y_i q_e^- .}
 A thin factor of the concatenation for all preceding discounted raw and dual minus rows and the first displayed product has rank $\le r_i$, support $i$ and norm $\le C_* A_i$ by \eqref{formula:C-D-323}. Take a square root of the product with its adjoint on its range. The right factors are contractions by polar decomposition. This construction is measurable by the same basis rule as Section~\ref{part-C-D-3}. It uses only previously present rows at the new reference, before adding this simultaneous group.

For each deterministic history of Section~\ref{part-C-J-4}, sum \eqref{formula:C-D-286} once over the disjoint cell shares in each distinct tile-block. By \eqref{formula:C-D-296} the sum of new ranks is $\le C_{*,D}\varepsilon^{-2}\Delta k c M$. Each nonzero rank forces a mark. The entrance contributes $\le C_* cM$ by Sections~\ref{part-C-J-4}--\ref{part-C-J-5} at its fixed cutoff. The list size over at most $3H+O(1)$ time and polynomial spatial enlargements at final length is $\operatorname{poly}(M)e^{3H+O(1)}$ by packing, still of that form upon union over all times at a fixed anchor. Thus $3h_1<b_1/4$ and the prescribed action and mark tests suffice. Each component connected at return radius $M^{12}$ has diameter $<M^{14}$ in return units, since the first exploration with more than the cap on rank would still be in the $M^{14}$ box. Each center is charged at most once per growing phase of a list and per fixed family, including switches. Consequently the sum of $a_l$ on these lists is $O_{*,D}(cM)$, and the sum of all ranks divided by $n$ in such a neighborhood over return slots is $O_{*,D}(kc)$. The return itself needs the separate directed estimate. In particular no estimate here integrates the active rank in time.

For a dual insertion one can take its initial denominator $D_i$ to be a large fixed constant times $(1+A_i)\sqrt{1+m_i}$, where $m_i$ counts simultaneous births in an enlargement about its center containing every potentially relevant tested box. Within any one list the sum over occupied blocks of the maximum $\log D_i$ is $O_{*,D}(cM)$, by charging a further fixed enlargement once per block, using $\log(1+m_i)\le m_i$ and \eqref{formula:C-D-286}, \eqref{formula:C-D-296}. A raw denominator $e^{8\gamma M}$ absorbs the polynomial and the simultaneous multiplicity once. The two weighted columns at the new root give output row and centered second norm bounds for a unit input supported in $i$ by a fixed constant, using duality for the row and Cauchy--Schwarz with $d'(i)\le C_*$ for the column. On future squares containing the center the weight is no larger than the centered one. Squared operator norms of horizontal concatenations are subadditive. Hence the indicated denominators give any prescribed fixed small injection in both tests, using the spare slope on remote tails.

\subsection{Quantitative order and stopping}\label{part-C-D-9}
The following sufficient choices make explicit which tolerances can be reduced after the earlier constants have been fixed.

\begin{itemize}
\item
Keep $\Delta$, regular cap and slope margins and the rates of Section~\ref{part-C-J-3} fixed. In particular $\kappa\ll\beta$, and the upper right change of size $C\mu\Delta$ has its own active margin. Fix a positive target $v$ smaller than the block and shadow allowances in Section~\ref{p:C-K} after all Lipschitz factors, the scalar ratio tolerance per block, and the comparison tolerances in Sections~\ref{p:C-S} and~\ref{p:C-H}. For example require $v\ll\min(\Delta,\delta_y\Delta,\beta\Delta,\lambda_0\Delta,\varepsilon'\Delta,c_\eta\kappa\Delta/(1+C_0),1-q_0)$ in the respective cap units, with additional fixed factors for bounded lookback windows, geometric losses and pair margins. Here $C_0,c_\eta,\varepsilon'$ are the lower comparison coefficient, numerical restoring margin and desired right comparison tolerance. The change in each angular tail follows from $0\le\phi'_r\le1$, Cauchy--Schwarz with the full second weights and bounded measure ratios. For the measure dependence also use $\phi_r(t)\le t$. This applies to fixed polynomial tails, cutoff tests, optical forms and contractions on the input side. The spherical log integrals are 1-Lipschitz in uniform distance. Choose the injection bounds $\ll v$ with squared errors $\ll\beta\Delta$.

\item
Let $C_{\rm reg}$ dominate the fixed factors in \eqref{formula:C-D-284}, \eqref{formula:C-D-297}, \eqref{formula:C-D-310}, \eqref{formula:C-D-318}, the additive compression and row estimates and the desired normalized tests. Take $C_{\rm reg}\varepsilon<v/10$. The Hilbert--Schmidt constants in \eqref{formula:C-D-289}--\eqref{formula:C-D-300} are bounded independently of shrinking $\varepsilon$ at fixed row scalings. The rank and source constants can grow after this choice. Fix $\alpha_p$ for the ordinary comparison. Choose $h_2\ll b_1$, $\delta$ within the flag exponent, $d_*,h_1$ with $3h_1<h_2<b_1/4$ and $2d_*+C_*h_1<\delta/200$ for the crude physical products. In these crude bounds a provisional cumulative pulse fraction $\zeta_{\rm pulse}$ costs $\zeta_{\rm pulse}|\log s_0^{\rm pulse}|/k\ll h_1$ in the coefficient of $M$.

\item
Take $0<B<h_1$, $10\gamma k/\alpha_p<(\log2)/2$, $10^4\gamma<\delta$, $\gamma\ll b'_{\rm drift} B$ for Section~\ref{part-C-H-1} and $\gamma M\ll L_e$ for Section~\ref{p:C-S}. Shrink the provisional rank caps to give $C_*\delta_1 B\ll\gamma$. Finally choose $c$ with $C_{*,D}k\sqrt{\Delta c}$ small enough for the contraction in Section~\ref{part-C-D-5} and $C_{\rm reg} C_{*,D}k\sqrt{\Delta c}<v/10$. Impose also $C_{*,D}k\sqrt c$ below the path margin, $C_{*,D}\varepsilon^{-2}\Delta k^2 c$ below all list fractions with multiplicities, $C_{*,D}(\sqrt{Bc}+c)\ll\gamma$, $C_{*,D} c\ll\gamma\alpha_p/k$, and the logarithmic loss bound of Section~\ref{part-C-S-7} $C_{*,D} c M\ll L_e$. The fixed constants in \eqref{formula:C-D-314} are finite before the choice of $c$. Then take $M$ large. All exponential remainders above are smaller than the required fixed tolerances and the designated sparse errors.

\end{itemize}
In particular a proposed end repair is decided from an admitted past, the current action and the actual outstanding displacement. The frozen, scalar, pair and moment estimates bound the whole proposed operation before any attempt to continue the process. The high cap itself at a putative loss must be tested by the compensated power argument using \eqref{formula:C-D-317}. A deterministic individual post-jump bound of $H_*$ has not been assumed. The projection works for all cells at once, with no fallback at individual labels.

\section{Evolution of the spatial fourth moment}\label{p:C-H}
\hypertarget{chap-C-H}{}
All estimates are stopped at a prescribed real energy. Only the stated incoming data may be used at a jump.

\subsection{Statement and domain}\label{part-C-H-1}
Use $M=W_{\rm band}^2$, $M=o(\log V)$, $\log V\le cM^2$, fixed large $k$, $n=M/k$, $n_a=n+O(1)$, $\tau=\operatorname{Tr}/n$. Write $\int_a$ for summation with mass $d_a$ and $\|\cdot\|_{S_j}$ for the unnormalized Schatten norm. We use Section~\ref{part-C-J-4} in the following form 
\dsp*{C-H-325}{\begin{gathered}
 h=h_0e^{-s},\quad \ell=\sqrt{k/h},\quad \rho_{ab}=\operatorname{dist}(a,b)/\ell,\quad R_{ab}=1+\rho_{ab},\\
 G=(H_{\rm r}-E-[hJ^*J\nu])^{-1},\quad \nu_a=M^{-1}\operatorname{Tr}(J_aG_{aa}J_a^*),\quad y_a=\Im\nu_a>0,\\
 R_{\rm fr}=[\sqrt{hy}\,J],\qquad C=R_{\rm fr}G R_{\rm fr}^*,\qquad d_a=khy_a^2,\qquad
 U_{ba}=\frac{C_{ba}}{\sqrt{d_bd_a}}=\frac{J_b G_{ba}J_a^*}{k\sqrt{y_b y_a}}.
 \end{gathered}}
 In products below $C$ acts by the density kernel $U$ on $L^2(d)$, equivalently by the counting matrix above via $[\sqrt d]$. A density diagonal always uses the kernel. A multiplier $[z]$ acts by pointwise multiplication. From $\Im C^{-1}=-I$ we have $\Im C=C^*C=CC^*$. Set $Y_a e=(U_{ba}e)_b$, $A_a=\Im U_{aa}$, $D_{ba}=\tau U_{ba}^*U_{ba}$, $\mathcal Q_{ab}=\tau(U_{ab}U_{ba})$ as densities. Then $Y_a^*Y_a=A_a$, $\tau A_a=1$, and both marginal sums of $D$ are one. In column estimates the opposite orientation replaces $C$ by $C^*$, $U_{ba}$ by $U_{ab}^*$, and $D$ by its transpose. Both orientations have the same column Grams at $a$.

The following are the primitive conditions up to competing stops, with fixed bounds independent of $c,M,V$. $C_*$ may change between uses and depend on fixed choices.

\begin{enumerate}
\item
The schedule in Sections~\ref{part-C-J-4}--\ref{part-C-J-5} runs to deterministic $T\le cM^2+O_*(1)$, in blocks of fixed length $\Delta<1/4$ with $O(M)$ checks per block. The ordinary increments have the covariance rate \eqref{both:rate} at unit speed on all labels and $\dot J=-F_{\rm met}J/2$ with $F_{\rm met}$ Hermitian, $\|F_{\rm met}\|\le\theta\le .002$ and $\tau(A_a F_{{\rm met},a})=0$. They carry the predictable Sections~\ref{part-C-L-3}--\ref{part-C-L-5} drift on the same filtration as the pulses in Section~\ref{part-C-L-9}. Section~\ref{part-C-H-2} specifies the likelihood input. Entry has $d_a(0)\ge c_*>0$, or more generally $d_a(0)\ge M^{-O_*(1)}$.

\item
Unit cells have bounded diameter and mass, with $O_*((1+r)^2)$ cells at distance $\le r$ in current units. The analytic stop is $\|\mathcal Q\|_{2\to 2}\le q_0<1$. In each orientation use 
\dsp{C-H-326}{\begin{aligned}
 W(r)&=(1+(r/R_0)^{p_0})e^{\lambda r},\quad p_0>200,\qquad W_2(r)=W(r)e^{M^{-6}r},\\
 \|W_{2,\cdot a}Y_a\|_{\mathrm{op}}&\le K,\quad
 \int_b\frac{|U_{ba}e|^4}{|U_{ba}e|^2+r_1}\le\epsilon_1\quad(\|e\|=1),\\
 \sup_{i}\int_{a\in i,b}R_{ba}^{40}\tau |U_{ba}|^4&\le K_\Omega .
 \end{aligned}}
 Here $r_1>0$ is fixed, $\epsilon_1$ sufficiently small numerically. The second norm takes values in $L^2(d)$, and $K$ may be large. The last bound follows from Sections~\ref{part-C-A-6}--\ref{part-C-A-9} on pairs of squares of side comparable to $\ell$ by covering cells by a bounded number of squares and summing $R^{-84+40}$. This is the only fourth-power assumption on ordinary states besides stopping at the first proposed crossing of the estimate being proved. Use the continuously moving distance for $W$ with $\lambda$ in a fixed compact positive interval and $\dot\lambda\le\lambda/16$. A second-norm stop with spatial weight frozen at the microstep start dominates the current one. Slopes have only downward jumps. Allow a drop $M^{-4}$ per sparse operation or repair, a fixed number per check, and the slack in Section~\ref{part-C-R-1} at each scheduled return.

\item
At checks clear the entire outstanding displacement on the flagged labels, before contracting them. The mass used is at most $d_0=e^{-\delta M}$ per unit cell. The pulse projections are selected from past data with $\sum r_a^{\rm pulse}\le \delta_1 n$ at each label \textbf{per deterministic unit epoch}, including the proposed pulse. An unaffordable proposal is a competing stop. The flag bound in the initial measure from Sections~\ref{part-C-L-3}--\ref{part-C-L-5} suffices as explained below. At a block end use a single Hermitian projection per input cell as in Section~\ref{part-C-D-3}, with all auxiliary rows fixed before the four adaptive weights are chosen. For these additional rows $T_i^{\rm ext}$ the required input is $\|T_i^{\rm ext} Z_i^0\|_{\rm HS}\le C_* A_i^{\rm cost}$ on the low multiplier in Section~\ref{part-C-H-7}. A bounded number of adjoints of joint density row maps with bounded pointwise operator norm gives this by squaring on the multiplier's orbital eigenbasis. At each cohort return use the two whole-space Section~\ref{part-C-R-1} bounds in Section~\ref{part-C-H-9}. Slots are spaced $h_1 M+O_*(1)$ apart.

\end{enumerate}
In particular \eqref{formula:C-H-326}, the external rows and Section~\ref{part-C-R-1} are used at the times specified, without assuming that the corresponding tests survive the next operation. We can stop at a failure of one of these inputs. All trial operations whose preconditions hold count in the comparison even if they cross the high threshold or simultaneously fail another post-test.

For $w=1,W$ and either orientation put 
\dsp*{C-H-327}{P_a^w=\int_b w_{ba}^4\operatorname{Tr}|U_{ba}|^4,\qquad H_*=e^{\gamma M}.}

\textbf{Conclusion.} For any fixed failure coefficient $D_*>0$, take constants in the order of Section~\ref{part-C-H-10}. Uniformly up to the first competing stop, except on a set of probability $\le e^{-D_*cM^2}$ for large $M$, all ordinary and completed states satisfy $(P_a^W)^{1/4}<H_*/2$ for every $a$ and both orientations. The frozen Section~\ref{part-C-L-9} evolutions also have bound $H_*$ at their designated lowered weights. Section~\ref{part-C-H-10} explains the same bound for the auxiliary Section~\ref{part-C-D-3} and field interpolations, if tested. The scalar equation is imposed at the actual states. Neither the future validity of \eqref{formula:C-H-326} nor a microscopic upper bound on a real scalar coefficient is used.

\subsection{Filtration, local actions and exterior weights}\label{part-C-H-2}
Use the chronological filtration and the changed law $Q$ of
Sections~\ref{part-C-L-2}--\ref{part-C-L-5}, including the action
cutoff. Write $\zeta_i=u_i$ and $X_i=\int|\zeta_i|^2\,ds$ on the
stopped prefix. Ordinary increments are $dB+\zeta\,ds$ under $Q$,
and the pulse coordinates remain Brownian. In \eqref{formula:C-L-102}
take $t_i=\one_{\{i\in\mathcal I\}}$ for a deterministic list and
use $d_i^*\le e^{-b_1M}$ to get
\dsp{C-H-328}{\mathbf E\exp(\tfrac18\sum_{\mathcal I} X_i)
 \le \exp(\tfrac12 |\mathcal I| e^{-b_1 M}).}
 Include every individual tile, and for each site $x$ and deterministic right endpoint $s_f$ of a unit epoch (including $T$), the tiles intersecting a fixed enlargement of the ball of radius $M^{15}\ell_f$, $\ell_f=\ell(s_f)$, over the preceding $\lfloor BM\rfloor$ units, truncated at zero. Include edge blocks in full. The number of tile-block indices in a list is at most $\operatorname{poly}(M)e^{BM+O_*(1)}$ by two-dimensional packing, since $\ell_f^2/\ell(s)^2=e^{s_f-s}$. Take $B<b_1$. The list count is at most $\operatorname{poly}(M)V^{O(1)}$. By \eqref{formula:C-H-328}, each list has total action $\le C_{*,D_*}cM^2$ with the requested probability and arbitrary fixed exponent slack. These bounds may be stopped prospectively. In a block write $Z$ for the remaining physical displacement in the current frame and $A_i^2=\int_{a\in i}\operatorname{Tr} Z_a^2$ on the corrected portion of a subcell $i$ (thus $A_i=A_i^{\rm cost}$). With $\xi=\zeta$, \eqref{formula:C-D-286} reads
\dsp{C-H-329}{\sum_{\rm block\ operations} A_i^2\le C_*\Delta X_i^{\rm sub}/n .}
Use the fixed subcells of the block, comparable to current unit
cells. In particular $A_{\max}\le C_*\sqrt{cM}$. At block $j$
write $a_j^2$ for the sum of squared repair costs in the enlarged
ball. Let $\mathcal I_j$ contain each parent tile meeting that
enlargement once, including the local controls of
\eqref{formula:C-H-355}. By disjointness and Cauchy--Schwarz in time,
\[
 a_j+\frac1{\sqrt n}\int_{\text{block }j}\|\zeta_{\rm loc}\|\,ds
 \le C_* b_j,\qquad
 b_j^2=\frac\Delta n\sum_{i\in\mathcal I_j}X_i,\qquad
 \sum_j b_j^2\le C_*cM .
\]
This proves $\sum_j a_j^2\le C_*cM$ as well.

\hypertarget{window-cost}{\textbf{Summation over blocks.}}
The number $J$ of blocks is $O_*(1+BM)$. For $q=1$ or
$q=\theta_p=1-1/(2p)$, H\"older gives
\[
 \sum_j b_j^q\le J^{1-q/2}(C_*cM)^{q/2}\le C_*M\sqrt{Bc}.
\]
Here $p=\lfloor\alpha_p n\rfloor\asymp M$ and $B,c$ are fixed.
There is a sharper bound on the same lists. Since $B<h_1<b_1/4$,
\eqref{formula:C-L-104} gives at most $C_*cM$ marked tile-blocks
simultaneously, with the same failure allowance as in
Section~\ref{part-C-L-5}. Blocks without a mark have total squared
cost at most $C_*\operatorname{poly}(M)e^{BM-b_1M/2}$, hence
negligible $q$-sum. On the other blocks replace $J$ by $C_*cM$
in the preceding inequality. Thus $\sum_j b_j^q\le C_*cM$.
All these estimates hold on stopped prefixes. The marks only
bound sums after the fact and are never used to select integrands.

Freeze $\pi_a=\exp(-M^{-9}\operatorname{dist}(a,x)/\ell_f)$.
At each completed pulse multiply $g_a$ by $\alpha_a^{2p}$,
where $\alpha_a=\tau(S_a^2 A_a)$ uses the pre-pulse optical matrix.
Start with $g_a=1$. Under the cumulative rank cap of
Section~\ref{part-C-J-5} keep this product throughout the evolution.
If only the per-epoch cap of Section~\ref{part-C-H-1} is assumed,
reset it to one at each epoch end after any checks there.
In both cases the rank since the last initialization is at most
$\delta_1 n$ at each label. Since $1-C_*r_a^{\rm pulse}/n\le
\alpha_a\le1$ by \eqref{formula:C-H-326},
\dsp*{C-H-330}{e^{-C_*\delta_1 p}\le g_a\le 1,\qquad
 dm_a=\pi_a g_a d_a,\qquad
 \mathfrak P_w=\sum_\pm\sum_a m_a(P_a^w)^p .}
 A window can start inside an epoch, retaining the existing $g$. For a nonnegative density $K_{al}$, Jensen gives 
\dsp{C-H-331}{\|K\|_{L^j(m)\to L^j(m)}
 \le\big(\sup_a\int_l K_{al}\big)^{1-1/j}
 \big(\sup_l\int_a K_{al}\pi_a g_a/(\pi_l g_l)\big)^{1/j}.}
 For $j\ge p$ the cost of $g$ is $\le e^{C_*\delta_1}$. Both Schur sums with either $\pi$ ratio are bounded for $\widehat D=w^2D$ and its transpose by \eqref{formula:C-H-326}, since the ratio costs at most $e^{M^{-9}\rho}$. Fixed products retain these bounds. At $w=1$ we may insert low polynomial factors such as $R^8$. By convexity of $t^2/(t+r_1)$, averaging a basis with the $n_a/n$ correction gives $\sup\int D1_{D>r_1}\le 4\epsilon_1$ in both directions. The same holds for $D_s=(D+D^\top)/2$. The $\pi$ ratio increases these bounds by $O_*(M^{-9})$ by the exponential displacement moment. Thus the high unweighted kernels in \eqref{formula:C-H-331} have arbitrarily small norm. Use plain $d$ for the output $L^2$ estimates below.

\subsection{Ordinary coefficients derived from the covariance}\label{part-C-H-3}
\ifAlternatives
Use \eqref{formula:C-P-142} with $F=F_{\rm met}$ and $R=R_{\rm fr}$. Until Section~\ref{part-C-H-5} omit the predictable shift. Thus $Z=R_{\rm fr}^{-*}dH_{\rm r}R_{\rm fr}^{-1}$ is centered, $\mathbf E_0$ denotes contraction per unit time, and the independent label blocks have covariance bounded by $(1+2\theta)/(n d_l)$, with
\dsp*{C-H-332}{\mathbf E_0 Z_l X Z_l=d_l^{-1}\big((I+F_{{\rm met},l})\tau X+I\tau(F_{{\rm met},l}X)\big).}
For an innovation cell $i$, write $T^i,\widetilde T^i,D_0^i$ for the terms $T_1,T_2,D_0$ of Section~\ref{part-C-P-3}. With $\mathcal Q$ acting on densities, the coefficients of \eqref{formula:C-P-143} are
\dsp*{C-H-333}{\begin{aligned}
 \omega_a^i&=-\int_{l\in i}\tau(U_{al} Z_l U_{la}),\qquad u^i=(I-\mathcal Q)^{-1}\omega^i,\\
 T^i&=\mathbf E_0 Z^i C[u^i],\qquad \widetilde T^i=\mathbf E_0 [u^i] C Z^i,\qquad
 D_0^i=\mathbf E_0 [u^i] C[u^i],\\
 \mathcal B^i&=D_0^i-T^i-\widetilde T^i,\quad
 v^i=(I-\mathcal Q)^{-1}\tau\operatorname{diag}(C\mathcal B^i C),\qquad V^i=[v^i]+\mathcal B^i.
 \end{aligned}}
\else
Apply \eqref{formula:C-P-142}--\eqref{formula:C-P-143}
with $F=F_{\rm met}$, $R=R_{\rm fr}$ and centered
$Z=R_{\rm fr}^{-*}dH_{\rm r}R_{\rm fr}^{-1}$ until Section~\ref{part-C-H-5}.
For cell $i$ denote $T_1,T_2,D_0,\mathcal V$ of Section~\ref{part-C-P-3} by
$T^i,\widetilde T^i,D_0^i,V^i$, respectively.
\fi
Orthogonality removes all cross contractions between cells. Summing the linear terms and the individual drifts yields
\dsp{C-H-334}{R_{\rm fr}dG R_{\rm fr}^*=\sum_i C(-Z^i+[u^i])C+\sum_i C V^i C\,ds,\qquad
 dy_a/y_a=\sum_i(\Im u_a^i+\Im v_a^i\,ds).}
The reverse orientation follows by taking adjoints.

The inputs to \eqref{formula:C-P-149} hold here. In \eqref{formula:C-H-326} the two $W_2$ bounds dominate the polynomial weights of order $200$, and \eqref{formula:C-H-331} gives the high row deficit for the symmetrized kernel. The gap is fixed. The last bound in \eqref{formula:C-H-326} has exactly the exponent $40$ used in the \hyperlink{calc:C-P-152}{integrated variance estimate}. For any current test $f$, with $R_i=1+\rho_{\cdot i}$ and $\mathrm{sd}$ denoting conditional standard deviation in modulus, we obtain
\dsp{C-H-335}{\begin{aligned}
 \|\textstyle\int_a f_a u_a^i\|_{\rm sd}&\le C_* n^{-1}\|R_i^{-20}f\|_2,\quad
 \mathbf E_0\|R_i^{20}u^i\|_2^2\le C_* n^{-2},\quad
 \sup_a R_{ai}^{20}\|\Im u_a^i\|_{\rm sd}\le C_* n^{-1},\\
 \|R_i^{16} v^i\|_2&\le C_* n^{-2},\qquad
 \sup_a R_{ai}^8|\Im v_a^i|\le C_* n^{-1}.
 \end{aligned}}
In \eqref{formula:C-A-233} take $j=20$, row bound $K$ and
gap $1-q_0$. The conjugation cost $C_*\sigma$ can be kept below
$(1-q_0)/2$, and the high row mass in \eqref{formula:C-H-331}
stays below $1/2$ at that small slope. In the present notation
\eqref{formula:C-A-236} reads
\dsp{C-H-336}{(I-P_h)\Im e=\Im f+(\Im\mathcal Q)\Re e+(P_l-D_B)\Im e .}
Thus $R_i^{-20}$ on the test and $R_{ai}^{20}$ on the imaginary
part in \eqref{formula:C-H-335} may be replaced by
$e^{-\sigma\rho_{\cdot i}}$ and $e^{\sigma\rho_{ai}}$, respectively.
The integrated variance retains its polynomial weight.

For the drift suppress $i$ and set $G_{lx}=\mathbf E_0 Z_l^i u_x^i$, zero unless $l\in i$. Applying \eqref{formula:C-P-154} and then \eqref{formula:C-H-335} gives
\dsp{C-H-337}{\int_l\|G_{lx}\|_{\rm HS}^2\le (C/n)\|u_x^i\|_{\rm sd}^2,\qquad
 \int_{l,x}R_{xi}^{40}\|G_{lx}\|_{\rm HS}^2\le C_* n^{-3}.}
\ifAlternatives
The kernels of $T,\widetilde T$ at $(l,x),(x,l)$ are $G_{lx}U_{lx},U_{xl}G_{lx}$. With $w_i=R_i^8$, the first two lines of \eqref{formula:C-A-237} give
\dsp*{C-H-338}{\begin{aligned}
 \|w_i CT w_i\|_{\rm HS}+\|w_i\widetilde T Cw_i\|_{\rm HS}
 +\|w_i CD_0 w_i\|_{\rm HS}+\|w_i D_0 Cw_i\|_{\rm HS}&\le C_*n^{-3/2},\\
 \|w_i TCw_i\|_{\rm HS}+\|w_i C\widetilde T w_i\|_{\rm HS}
 +\|w_i(\Im\mathcal B)w_i\|_{\rm op}&\le C_* n^{-1}.
 \end{aligned}}
Here the order of multiplication matters. As in the proof of \hyperlink{calc:C-P-155}{the mixed product bounds}, $CT$ and $\widetilde T C$ allow a one-sided weight $R_i^{16}$ on the outside $C$, since the intervening label lies in $i$. The reverse products cost an additional $\sqrt n$. For $\Im(T+\widetilde T)$ the \hyperlink{calc:C-P-157}{estimate with $G'_{lx}=\mathbf E_0 Z_l^i\Im u_x^i$} is
\dsp*{C-H-339}{\left|\int_x G'_{lx}U_{lx}w_i(x)z_x\right|^2
 \le n\int_x\|G'_{lx}\|_{\rm HS}^2 w_i(x)^2 |z_x|^2 .}
After integration in $l$ the right-hand side costs $C_*n^{-2}\|z\|_2^2$ by the pointwise estimate in \eqref{formula:C-H-335} and the first bound in \eqref{formula:C-H-337} applied to $\Im u_x^i$. The \hyperlink{calc:C-P-156}{normalized trace on the favorable products} supplies $n^{-1/2}$ for $v^i$. For its imaginary part the corresponding \hyperlink{calc:C-P-158}{Ward identity} is
\dsp*{C-H-340}{\Im(C\mathcal B C)=C^*\big(C\mathcal B+(C\mathcal B)^*+\Im\mathcal B\big) C}
Together with \eqref{formula:C-H-336} this gives the weight $R_{ai}^8$ on $\Im v_a^i$ in \eqref{formula:C-H-335}.
\else
The two products $G_{lx}U_{lx}$ and $U_{xl}G_{lx}$ are precisely
those in \eqref{formula:C-A-237}. Thus $CT,\widetilde T C$
and the two products with $D_0$ cost $O_*(n^{-3/2})$, while
$TC,C\widetilde T$ and the imaginary operator bound cost $O_*(n^{-1})$
with weights $R_i^8$ on both sides. For the one-sided weight
$R_i^{16}$ and the $n^{-1/2}$ normalized-trace gain use
\hyperlink{calc:C-P-155}{the product estimate} and
\hyperlink{calc:C-P-156}{the diagonal pairing}. The
\hyperlink{calc:C-P-157}{imaginary estimate} and
\hyperlink{calc:C-P-158}{Ward identity} give the last bound of \eqref{formula:C-H-335}.
\fi
\subsection{The full fourth weight and the middle of the feedback}\label{part-C-H-4}
Suppress the superscript $w$. Write $\mathcal N_a(X)=\|w_{\cdot a} X_{\cdot a}\|_{L^4(d;S_4)}$. First allow a left kernel $U$ and a different right kernel $Y$ with both directional second bounds \eqref{formula:C-H-326}. Define 
\dsp*{C-H-341}{L_a=\left\|\int_l w_{la}^2\sqrt{P_l}\,Y_{la}^*Y_{la}\right\|,\qquad
 P_l=\mathcal N_l(U)^4 .}
 For a matrix multiplier $Z$, 
\dsp{C-H-342}{\mathcal N_a(C[Z]Y)^2\le C_* L_a \int_l\|Z_l\|_{\rm HS}^2,\qquad
 \sum_a m_a L_a^{2p}\le n C_*^{2p}\sum_l m_l P_l^p .}
These are the \hyperlink{calc:C-D-315}{two-kernel bound} and
\hyperlink{calc:C-D-316}{its integrated form} from
Section~\ref{part-C-D-7}. There the proof uses only the displayed
fourth norms of the left kernel and the two directional second
bounds of the right one. Here $\pi_a g_a/(\pi_lg_l)\le
e^{M^{-9}\rho_{al}+C_*\delta_1p}$, so the surplus in
\eqref{formula:C-H-326} absorbs the spatial ratio. The trace is
taken after Jensen, leaving the single factor $n$ outside the power.

By \eqref{formula:C-A-229} a real unit innovation has multiplier cost squared $\le C/n$. Its combined scalar response has $L^2(d)$ norm $\le C_*/n$ by summing the squared dual estimates in \eqref{formula:C-H-335} over independent cells. Thus $[u]$ has multiplier cost squared $O_*(1/n)$ too, since $\int_l\|u_l I_{n_l}\|_{\rm HS}^2=\int_l n_l|u_l|^2$. In a column the output scalar cancels exactly since
\dsp{C-H-343}{d_b\operatorname{Tr}|U_{ba}|^4
 =\frac{h}{k^3 y_a^2}\operatorname{Tr}|J_bG_{ba}J_a^*|^4 .}
 The remaining input scalar coefficient has standard deviation $O_*(1/n)$ by \eqref{formula:C-H-335}. Differentiating the fourth power, \eqref{formula:C-H-342} gives 
\dsp{C-H-344}{\frac{d\langle P_a\rangle}{ds}
 \le \frac{C_*}{n}\big(P_a^{3/2}L_a+P_a^2/n\big).}

For the quadratic feedback term we have 
\dsp{C-H-345}{\sum_i\mathbf E_0\mathcal N_a(C[u^i]C)^2
 \le \frac{C_*}{n}\int_l\sqrt{P_l}\widehat D_{la}.}
 Indeed Minkowski bounds each unsquared norm by $C_*\int_l P_l^{1/4}|u_l^i|\sqrt{n\widehat D_{la}}$. Apply Cauchy--Schwarz with $R_{li}^4$ on $u_l^i$, use \eqref{formula:C-H-335}, and sum $R_{li}^{-8}$.

For the deterministic terms group by the cell $j$ of the \textbf{left intermediary} $l$ in $C V C$. This need not be the innovation cell. Write $v=\sum_i v^i$ and use the following three kernels in $\sum_i\mathcal B^i$, 
\dsp*{C-H-346}{G_{lx}=\sum_i\mathbf E_0 Z_l^i u_x^i,\qquad
 G^{\leftarrow}_{lx}=\sum_i\mathbf E_0 u_l^i Z_x^i,\qquad
 H_{lx}=\sum_i\mathbf E_0 u_l^i u_x^i .}
 They multiply $U_{lx}$ on the left, right, or as a scalar. Uniformly in $j$, 
\dsp{C-H-347}{\|1_j v\|_2\le C_* n^{-2},\qquad
 \int_{l\in j,x}\left(\|G_{lx}\|_{\rm HS}^2+\|G^{\leftarrow}_{lx}\|_{\rm HS}^2+n|H_{lx}|^2\right)
 \le C_*n^{-3}.}
 For $G$ only $i=j$ occurs. For $G^{\leftarrow}$ the disjoint $x$ cells allow summing \eqref{formula:C-H-337} with decay $R_{ji}^{-40}$. For $H$ each covariance has local $L^2(d_l d_x)$ norm at most $C_* n^{-2}R_{ji}^{-20}$ by \eqref{formula:C-H-335} and Cauchy--Schwarz, so its \textbf{norms} are summable. Use \eqref{formula:C-H-335} also for $v$.

For $w=W$ the outer quotient satisfies 
\dsp*{C-H-348}{\frac{w_{ba}}{w_{bl}w_{la}}
 \le C_* (R_{bj}^{-4}+R_{ja}^{-4})\qquad(l\in j).}
This is \eqref{formula:C-A-242} with exponent reduced from $p_0$ to $4$ and $l$ replaced by its cell. When $x$ occurs also use $w_{la}\le C_*w_{lx}w_{xa}$. After taking out the displayed decays, the contribution of $j$ is pointwise dominated in weighted $S_4$ norm by $(R_{bj}^{-4}+R_{ja}^{-4})h_j(b)$, where
\dsp{C-H-349}{\|h_j\|_{L^4(d_b)}^2\le
 \frac{C_*}{n}
 \left(\int_{l\in j}\sqrt{P_l}\widehat D_{la}+
       \int_{l\in j,x}\sqrt{P_l}\widehat D_{lx}\widehat D_{xa}\right).}
 Indeed for a mixed term, the two middle and right operator norms cost at most $n\sqrt{\widehat D_{lx}\widehat D_{xa}}$. Apply Minkowski in $b$, leaving $P_l^{1/4}$, then Cauchy--Schwarz with \eqref{formula:C-H-347}. The scalar covariance uses its absolute value. The $v$ term has one operator norm and costs only $C_*n^{-3}$ in square. For $w=1$ retain just $R_{ja}^{-4}$ and allow factors $R^8$ on each density on the right, since $R_{ja}\le C R_{lx}R_{xa}$.

Sum the $R_{ja}^{-4}$ part by Cauchy--Schwarz. For the output part take $L^4$ norms on output cells, use convolution by $R_{bj}^{-4}$ from $\ell^2$ to $\ell^2$ and $\|\cdot\|_{\ell^4}\le\|\cdot\|_{\ell^2}$. Thus 
\dsp{C-H-350}{\mathcal N_a\left(\sum_i CV^i C\right)
 \le C_* n^{-1/2} ((K\sqrt P)_a)^{1/2}}
 with $K$ the sum of the two positive operators on the right of \eqref{formula:C-H-349}, now over all $l$. These have bounded \eqref{formula:C-H-331} norms. In particular no fixed loss of spatial slope, cell multiplicity or dimension is paid in the leading drift.

\subsection{Drift after taking the power, including the shift of law}\label{part-C-H-5}
On ordinary intervals $g,\pi$ are fixed. By \eqref{formula:C-H-343}, $m_a P_a^p$ is a constant times 
\dsp*{C-H-351}{h^{p+1} y_a^{2-2p}
 \left(\sum_b w_{ba}^4\operatorname{Tr}|J_bG_{ba}J_a^*|^4\right)^p .}
 The deterministic height and metric rates give at most $[-(p+1)+4\theta p]m_a P_a^p$. The spatial rate for $W$ is at most $-(7/4)p m_a P_a^{p-1}\int_b\lambda\rho_{ba}W_{ba}^4\operatorname{Tr}|U_{ba}|^4$. This argument holds also when the rate fails to commute with the blocks, by the ideal inequality for Schatten norms.

The coefficient of order two in $\operatorname{Tr}|U+tX|^4$ is $\operatorname{Tr}(U^*X+X^*U)^2+2\operatorname{Tr}(U^*U X^*X)$. It is nonnegative and bounded by $4\operatorname{Tr}(UU^*XX^*)+2\operatorname{Tr}(U^*U X^*X)$. Separate the bare and scalar noises at cost two in this quadratic form. The scalar part contributes at most $C\sqrt{P_a}$ times \eqref{formula:C-H-345}, the drift insertion at most $4P_a^{3/4}$ times \eqref{formula:C-H-350}. Multiplying by $pm_a P_a^{p-1}$ and summing costs $O_*(p/\sqrt n)\mathfrak P_w$ by Hölder and \eqref{formula:C-H-331} at $2p$.

For the bare part the contraction gives at most $C\sqrt{P_a}(\|w_{\cdot a}^2 T\|_{L^2(S_2)}+\|w_{\cdot a}^2 T'\|_{L^2(S_2)})$ for 
\dsp*{C-H-352}{T_b=\int_l D_{la}U_{bl}U_{bl}^*,\qquad
 T'_b=\int_l D_{bl} U_{la}^*U_{la}.}
 The constant is numerical by the rate bound. With $W$, Minkowski in $l$ for $T$ and ordinary Schur in $b,l$ for $T'$ bound the sum of norms by $C_*((\widehat D^\top\sqrt P)_a+\sqrt{P_a})$. At unit weight split both $D$ factors at $r_1$. For the high part the same proof has numerical constants, with $D1_{D>r_1}$ in the first term and $4\epsilon_1$ in the second. Thus its integrated contribution is $\le C\epsilon_1 p\mathfrak P_1$ for all large $M$, choosing $\delta_1$ small. Each low operator is $\le r_1 A_b$ or $\le r_1 A_a$ and its integrated trace is $\le n$, by Ward. Here only the fixed optical bound is needed. Hence the low norms cost $O_*(\sqrt n)$.

For precision on the power corrections, take the martingale of $P_a$ with $y_a$ in \eqref{formula:C-H-343} held fixed in its denominator. Its standard deviation is $\le C_*n^{-1/2}P_a^{3/4}L_a^{1/2}$ by \eqref{formula:C-H-342}. Its Itô correction at power $p$ is bounded after summation by 
\dsp*{C-H-353}{\frac{C_*p^2}{n}\sum_{\pm,a} m_a P_a^{p-1/2} L_a
 \le \frac{C_*p^2}{n}\mathfrak P_w}
 by Hölder with exponent $2p$ on $L_a$, since $n^{1/(2p)}$ is bounded. For $y_a^{2-2p}$ the drift and variance cost $O_*(p/n+p^2/n^2)\mathfrak P_w$ by \eqref{formula:C-H-335}, and the cross variation costs $O_*(p^2/n^{3/2})\mathfrak P_w$ by the same Hölder estimate. These computations can be read as polynomial differentiation at zero before any division by $P_a$.

Consequently, choosing $\epsilon_1$ and then $\alpha_p$ sufficiently small, the unweighted drift has a fixed negative coefficient times $p\mathfrak P_1$ plus $p(C_* n)^p\sum_a\pi_a d_a$. Here use $\sqrt{nP_a}\le \eta P_a+C_\eta n$ and $x^{p-1}y\le\eta x^p+C_\eta^p y^p$ for any fixed small $\eta$. In the weighted case, after summation all possibly positive coefficients are bounded by $C_*p\mathfrak P_W$. Choose a fixed radius so that outside this radius the spatial derivative absorbs that coefficient with a strict margin. On its complement the weighted column integral is $\le C_* P_a^1$, so Young's inequality leaves a negative coefficient times $p\mathfrak P_W$ and $pC_*^p\mathfrak P_1$. Choose $C_P$ sufficiently large, then $C_2$ sufficiently large, and set 
\dsp*{C-H-354}{D_f=(C_2 n)^p C_* M^{18} e^{BM+O_*(1)},\qquad
 F=D_f+\mathfrak P_W+C_P^p\mathfrak P_1 .}
 The deterministic geometric factor dominates $\sum_a\pi_a d_a$ and $\sum_i\pi_i$ over unit cells at each time in the window. This follows by packing at length $\ell(s)$ against the exponential at length $M^9\ell_f$. For $D_f$ fixed on the window the unshifted drift is at most $-b'pF+(1+b')pD_f$ for some fixed $b'>0$.

The predictable shift contributes the first derivative only. For a unit direction, \eqref{formula:C-H-342} and \eqref{formula:C-H-335} bound the absolute derivative of $\mathfrak P_w$ by $C_*p n^{-1/2}\mathfrak P_w$ by Hölder. Localize to the ball of radius $3M^{15}\ell_f$ and call the corresponding coordinates $\zeta_{\rm loc}$. Outside the inner ball of radius $M^{15}\ell_f$ the tests have $\pi_a\le e^{-M^6}$. Before the first crossing $P_a\le H_*^4$ and $L_a\le C_*H_*^2$, so even $e^{O_*(M^2)}$ volume and power factors leave negligible error. For inner tests and unit remote controls, a bare insertion or a scalar insertion outside the doubled ball has a gain $e^{-c_*M^9}$ in the right column of \eqref{formula:C-H-342} from $W_2/W$. Inside the doubled ball the remote scalar insertion is exponentially small in $L^2$ by the exponential dual estimate of Section~\ref{part-C-H-3}. The remote input normalization is equally small by its pointwise imaginary estimate. One can sum over all remote cells even with $e^{O_*(M^2)}$ overhead. Thus up to the common stop, 
\dsp{C-H-355}{\operatorname{drift} F
 \le -b'p F+(1+b')p D_f+
 C_*p n^{-1/2}\big(\|\zeta_{\rm loc}\|+e^{-M^5}\|\zeta_{\rm all}\|\big)F .}
The \hyperlink{window-cost}{block sum} with $q=1$ bounds the
integral of the last coefficient on any prefix by
$C_*pM\min(\sqrt{Bc},c)+o(1)$. For the remote term sum the
individual action bounds \eqref{formula:C-H-328} over at most
$e^{O_*(M^2)}$ tiles before using $e^{-M^5}$.

\section{Fourth moments across interventions and returns}\label{moment:returns}
\subsection{A local scalar restoration lemma}\label{part-C-H-6}
We record the argument used at the jumps. Work in old density units. Suppose $C^b$ has both weighted second columns bounded, $\Im(C^b)^{-1}=-[\alpha]$ with $1/2\le\alpha\le 2$, and the absolute row and column sums of $\mathcal Q^b-\mathcal Q$ and $P^b-P$ are sufficiently small. Here $\mathcal Q^b,P^b$ are obtained from this kernel exactly as in Section~\ref{part-C-H-3}. Use a positive envelope $E_a$ with $E_a/E_l\le e^{\mu\rho_{al}}$ for sufficiently small fixed $\mu$, including the constant case. Write 
\dsp*{C-H-356}{\|e\|_E=\sup_J\|1_J e\|_2/E_J+\sup_a |\Im e_a|/E_a,}
 with $E_J$ evaluated at a cell center. If the forcing $f$ has $\|f\|_E\le C_*$ and $\sup E$ is sufficiently small, then 
\dsp{C-H-357}{C(e)=(I-C^b[e])^{-1}C^b,\qquad
 e=f+\tau\operatorname{diag}(C(e)-C^b)}
 has a selected solution with $\|e\|_E\le C_*$, positive relative mass factor $\beta_a=\alpha_a+\Im e_a$, and bounded weighted second columns in both orientations. If the forcing is zero use zero. We use the solution obtained by contraction from zero.

This is the contraction in Section~\ref{part-C-L-10}
with $g=f$ and the present envelope. Indeed small Schur changes
preserve the $L^2$ gap, and the inverse proof of Section~\ref{part-C-H-3} applies
to $\mathcal Q^b$. In \eqref{formula:C-H-336} take
$P_h^b=P_h+P^b-P$ and the old $P_l$. The strict absolute row
deficit persists at small exponential slope by the weighted
displacement sums. The other kernels retain exponential cell
$L^2$ decay since $\Im C^b=(C^b)^*[\alpha]C^b$.

Here is the weight transfer used for products. Let $w$ be a weight of the form $W$ or $W_2$ at the available slope. If $C^b$ has weighted directional columns into $L^j(d)$ bounded by $H_j$ for $j=2$ or $4$, then for a block multiplier $Z$ and vector $x$, 
\dsp{C-H-358}{\|w_{\cdot a} C^b[Z]x\|_j\le C_* H_j\|(b_i)_i\|_{\ell^j},
 \qquad b_i=\int_{l\in i}w_{la}|Z_l x_l|.}
This is \eqref{formula:C-L-111} with the first term
absorbed by Hölder, as $R_{ia}^{-4}$ is summable. More explicitly
$w_{ba}/(w_{bl}w_{la})\le C_*(R_{bi}^{-4}+R_{ia}^{-4})$, so the
same cell convolution applies to absolute lengths and to squared
weights for a scalar kernel with bounded weighted $L^j$ columns.

For $j=2$ this gives the conjugated bound in \eqref{both:insert}
at the available slope. Thus the series estimates in Section~\ref{part-C-L-10} apply throughout
$te$, $0\le t\le1$, with cell bound
$C_*^{m+1} E_J(\sup E)^{m-1}\|e\|_E^m$ in degree $m$ and
Lipschitz constant $C_*(R)\sup E$ for the remainder on radius $R$.
The endpoint density kernel and masses are
\dsp{C-H-359}{U'_{ba}=\beta_b^{-1/2} U(e)_{ba}\beta_a^{-1/2},\qquad d'_a=d_a\beta_a^2 .}
 In every fourth column the output factors cancel identically. The input factor in $P_a$ is $\beta_a^{-2}$.

\subsection{A single correction and the sum over all cells}\label{part-C-H-7}
We apply Sections~\ref{part-C-D-3}--\ref{part-C-D-7} with
$P_a^{1/4}\le H_*$ before the jump. Use $\widetilde W=w'_2$,
at least $M^{-4}/3$ below the old fourth slope and $M^{-6}$
above the new one. For the split
\dsp*{C-H-360}{L=e^{10\gamma M},\qquad Z_i=Z_i^0+X_i,\qquad
 \chi=1_{\{\|Z_a\|>L\}},}
where $X_i$ contains the spectral values of absolute size $>L$,
\eqref{formula:C-D-290} gives in both orientations
\dsp{C-H-361}{\sup_a\|\chi\widetilde W_{\cdot a}Y_a\|
 \le C_* H_* (M^8 A_{\max}^2/L^2)^{1/4}\le e^{-3\gamma M}.}
Take the external rows of Section~\ref{part-C-H-1} together with
the ordinary and restricted rows of Section~\ref{part-C-D-3}.
For $w=1,W$ the four adaptive rows there use
\dsp*{C-H-362}{B_i=\left(1+\sum_\pm\int_{l\in i}(P_l^w)^p\right)^{1/(4p)},\qquad
 f_b(D)=\|(w_{\cdot i} C^{(*)}1_i D)_{b,\cdot}\|_{\rm HS},}
in the two orientations. Since $\gamma\ll\alpha_p/k$, the factor
$(\sqrt{2n}L)^{1/p}$ in \eqref{formula:C-D-293} is bounded.
Use $\theta_p=1-1/(2p)$ as there.
The single measurable projection of \eqref{formula:C-D-296} thus
has rank $\le C_*A_i^2/\varepsilon^2$, Hilbert--Schmidt norm at
most $L$ times the square root of the rank, and
\dsp{C-H-365}{\|f(V_i^0)\|_4+\|f(Z_i^0-V_i^0)\|_4\le C_* A_i^{\theta_p} B_i .}

Set $V_i=V_i^0+X_i$, $P=C\bigoplus_i V_i^0$ and
$Q=C\bigoplus_i X_i=Q\chi$. In every conjugation by
$\widetilde W_{\cdot a}$, \eqref{formula:C-D-297} reads
\dsp*{C-H-366}{\|P\|+e^{3\gamma M}\|\chi P\|\le C_*\varepsilon,\qquad
 \|Q\|+e^{3\gamma M}\|\chi Q\|\le C_* A_{\max}.}
With $B_0=e^{3\gamma M}$, \eqref{formula:C-D-300} gives for
$C_t=(I+tP+tQ)^{-1}C$ throughout $0\le t\le1$,
\dsp{C-H-368}{\begin{aligned}
 \|\widetilde W_{\cdot a}(Y_a(t)-Y_a)\|&\le C_*(\varepsilon+A_{\max}e^{-3\gamma M}),\\
 \|\chi\widetilde W_{\cdot a}Y_a(t)\|&\le C_* e^{-3\gamma M},\qquad
 \|\widetilde W_{\cdot i} C_t V_i\|_{\rm HS}\le C_* A_i .
 \end{aligned}}
 Both orientations use the same Hermitian $V_i$.
At $C^b=C_1$ the estimates of Section~\ref{part-C-D-5}
apply with $\alpha=1$ and $E(a)=\sum_i(A_i/\sqrt n)e^{-\mu\rho_{ai}}$
for small fixed $\mu>0$. In particular \eqref{formula:C-D-301}
controls the normalized trace in local $L^2$ and its imaginary part
pointwise, and the Schur changes are $O_*(\sup E)=O_*(\sqrt c)$.
The scalar solution of \eqref{formula:C-H-357} is therefore the one
in \eqref{formula:C-D-302}. On the doubled inner ball $\mathcal B_2$,
\eqref{formula:C-D-307} and the tube estimate following it yield
\dsp{C-H-369}{\|1_{\mathcal B_2}e\|_2\le C_* a_j/\sqrt n+e^{-M^{10}},\qquad
 \|\Im e\|_\infty\le C_*\sqrt c .}
 Use the $\ell^2$ convolution bound on the cell envelopes for nearby $i$ and the exponential distance for those outside the enlarged ball defining $a_j$.

\subsubsection*{Cost of the whole step, including unmarked cells}
Use the new fourth weight $w'$ or one, and $s_0'=M^{-6}/2$. For any $D_i$ supported at both ends in $i$, with $Y'_a$ the frozen corrected column of $C^b$, 
\dsp{C-H-370}{\left\|w'_{\cdot a}\sum_i C D_i Y'_a\right\|_{L^4(S_4)}^2
 \le C_*\sum_i e^{-2s_0'\rho_{ia}}\|f(D_i)\|_4^2 .}
This is \eqref{formula:C-D-312} at $t=1$. Apply it in
$C^b-C=-\sum_i C V_i C^b$. The $X_i$ terms gain $e^{-6\gamma M}$
on the right of \eqref{formula:C-H-370} by \eqref{formula:C-H-368}.
Their fourth norm costs $\operatorname{poly}(M)e^{-2\gamma M}$.
For the low terms take $a_I=a_j$, $\zeta=s'_0$ and
$m_a=\pi_a g_a d_a$ in the \hyperlink{calc:C-H-371}{cell sum}
of Section~\ref{part-C-D-7}. The first bound of
\eqref{formula:C-D-314} costs $C_*a_j^{\theta_p}$, including
unmarked cells. For the scalar step \eqref{formula:C-H-369}
bounds the squared density cost on $\mathcal B_2$ by
$C_*a_j^2+e^{-M^9}$ including the trace factor $n_l$.
The input leg in \eqref{formula:C-H-359} costs
$O_*(a_j/\sqrt n)$ in log root up to the remote error, by
\eqref{formula:C-D-307}. Thus the first inequality of
\eqref{formula:C-D-317} applies. The remote errors there are
$O_*(e^{-\gamma M})$, so
\dsp{C-H-373}{\log^+(F_+/F_-)\le
 C_*p\big(a_j^{\theta_p}+a_j+e^{-\gamma M}\big).}
This uses only the incoming moment. The
\hyperlink{window-cost}{same block sum} as for the drift gives
\dsp*{C-H-374}{\sum_{j=1}^J (a_j^{\theta_p}+a_j)
 \le C_*\sum_{j=1}^J(b_j^{\theta_p}+b_j)
 \le C_* M\min(\sqrt{Bc},c).}

\subsection{Every sparse operation}\label{part-C-H-8}
Take $\delta>10^4\gamma$. In each clearing or pulse let $w_o$
be the incoming fourth weight and $w_+$ the new second weight.
Their slopes differ by $M^{-4}-M^{-6}$. For the flagged set
$\mathcal F$, \eqref{formula:C-L-113} gives
\dsp{C-H-375}{\|w_{+,\cdot a}x\|_2\le C_*M^2\|w_{o,\cdot a}x\|_4,\qquad
 \|1_{\mathcal F}w_{+,\cdot a}x\|_2\le C_*M^2d_0^{1/4}\|w_{o,\cdot a}x\|_4 .}

\textbf{Clearing.} Apply Section~\ref{part-C-L-8} to $tZ$,
$0\le t\le1$. Its \hyperlink{calc:C-L-115}{forcing estimate}
gives, with $f=\tau\operatorname{diag}(C^b-C)$,
\dsp*{C-H-376}{\|1_J f\|_2\le C_*H_*^2\sqrt{d_0}\sum_i R_{Ji}^{-8} A_i .}
The fourth change at $w_o$ is $O_*(H_*^2 A_{\max} d_0^{1/4})$,
and \eqref{formula:C-H-375} controls the second change at $w_+$.

\textbf{Pulse.} Condition after clearing, scalar restoration and
the prospective rank test. Section~\ref{part-C-L-4} gives the
centered law on this slot. In the old measure and with $S_a$
the selected contraction, \eqref{formula:C-L-119} reads
\dsp{C-H-377}{dC_t=-C_t\,dW_{\rm pul}\, C_t+C_t[q(t)] C_t\,dt,\qquad
 q_a(t)=I\tau(\delta U_{aa}(t))-S_a^2\tau(S_a^2\delta U_{aa}(t)).}
The full complex shift is interpolated, so $q$ involves only
$\delta U=U(t)-U(0)$ and is supported on $\mathcal F$.
Use Section~\ref{part-C-L-9} with $F=\mathcal F$, $w=w_o$,
$w_2=w_+$ and $z=e^{-\delta M/64}$. For every unit input and
both orientations, $v(t)=Y_a(t)e$ satisfies throughout the slot
\dsp*{C-H-378}{\|w_o(v(t)-v(0))\|_4\le 2z,\qquad
 \|w_+(v(t)-v(0))\|_2\le C_*M^2z .}
Here the factor two allows for the input net.
The \hyperlink{calc:C-L-121}{fourth-power calculation} only
uses enlarged fourth bounds and the diagonal stop. In particular
the second estimate follows from the first without any further
stochastic test. The \hyperlink{calc:C-L-123}{cell estimate} controls
$\tau(S_a^2\delta U_{aa})$ on the same event.
The conditional error $e^{-2M^3}$ per slot already covers all
labels, cells and nets. Summing over the $O_*(M^3)$ possible slots
costs at most $e^{-M^3}$. No future success enters the conditioning.

\textbf{Restoration and compensation.} In \eqref{formula:C-H-357}
take $C^b=SC(1)S$ and $\alpha_a=\tau(S_a^2 A_a)$ for a pulse,
or $S=I$, $\alpha=1$ for clearing. These are exactly the two
cases of \eqref{formula:C-L-125}. Section~\ref{part-C-L-10}
checks the Schur changes, the imaginary forcing and the constant
envelope $e^{-\delta M/75}$ for small $\delta_1$. By
\eqref{formula:C-L-129}--\eqref{formula:C-L-130}, after removing
the principal contractions, the fourth error in $L^4(d;S_4)$
is $\le e^{-\delta M/100}$, including the $\sqrt{n_a}$ cost
of summing a basis. The same slope estimate within the frozen
pulse leaves room from $H_*/2$ to $H_*$.
Finally \eqref{formula:C-H-359} cancels the output normalization and the contraction is favorable at both ends. In the input summand of the joint power the measure and normalization give $\beta_a^{2-2p}$. Multiplying by the new compensator $\alpha_a^{2p}$ gives $\beta_a^2(\alpha_a/\beta_a)^{2p}\le\exp(C_*p e^{-\delta M/100})$. The floor absorbs the small additive fourth error by Minkowski. Thus every sparse update costs at most $C_*p e^{-\delta M/100}$
in positive log change. In the per-epoch version each reset
of $g$ costs at most $C_*\delta_1p$ by the
\hyperlink{calc:C-H-330}{lower bound on the product}. No sum of the largest rank over the microsteps is used.

\subsection{The simultaneous return}\label{part-C-H-9}
In old units take the data in Section~\ref{part-C-R-1} on the \textbf{whole} returning space. Write $P_{\rm src}$ for the physical columns, $\Sigma$ for their signature, $S$ for the right basis, $K=S^*(\Sigma+P_{\rm src}^*GP_{\rm src})S$, and $Z^\pm=[d]^{-1/2}R_{\rm fr}G^{(*)}P_{\rm src}S$. For every $a$, with $D_a(t)=[e^{t\rho_{aj}}]_j$ on the assigned centers, assume 
\dsp*{C-H-382}{\|Z_a^\pm D_a(\lambda_1)\|\le C_1'/\sqrt k,\qquad
 \|D_a(\pm\lambda_2)K^{-1}D_a(\mp\lambda_2)\|\le C_1'}
 at fixed $\lambda_1>\lambda_2>\lambda_{\rm post}$ with fixed slack above the post-return second slope. The pre-return regular slope exceeds $\lambda_1$. The total rank of centers in each unit cell is $\le C_*c M$, as on the lists in Section~\ref{part-C-J-5}. These are conditions at the return proposal.

Use the factorization \eqref{formula:C-R-538} at
$t=\lambda_1$, $s=\lambda_2$. It gives $B_{ba}=-Z_b^+K^{-1}(Z_a^-)^*$
as a sum over input groups, with
\dsp*{C-H-383}{\|B_{ba}\|\le C_* e^{-\lambda_2\rho_{ba}},\qquad
 \|B_{ba}^{(j)}\|\le C_* e^{-\lambda_2\rho_{ba}}e^{-(\lambda_1-\lambda_2)\rho_{aj}},\qquad
 \rank B_{ba}^{(j)}\le r_j .}
By \eqref{formula:C-R-540} and Section~\ref{part-C-R-3} the
Schur changes and the scalar solution are $O_*(c)$, using the
local rank bound for this one slot. These proofs use only the
incoming data above and the fixed slope gaps. They apply before
testing the proposed endpoint. Apply the
\hyperlink{calc:C-R-549}{joint norm estimate} of
Section~\ref{part-C-R-4} with $q_a=g_a$ and the fixed floor
$D_f$. It gives $\log^+(F_+/F_-)\le C_*p c^{1/4}$ per return.
There are at most $2+B/h_1$ slots in a window. Neither an inverse
on a subset nor a bound on the younger family after return is needed.

\subsection{Stopping and extraction of a single column}\label{part-C-H-10}
The temporal estimate \eqref{formula:C-P-208} applies up to the
first competing stop. On each block the control part is bounded by
\dsp*{C-H-384}{(C_*/n)\sum_i R_{ai}^{-8}\sqrt{\Delta X_i^{\rm sub}}
       \le C_{*,D_*}\sqrt c}
by the individual tile bounds in \eqref{formula:C-H-328} and packing.
For the centered part use the bracket $O_*(n^{-2})$ and drift
$O_*(n^{-1})$ of $\log y_a$ in Section~\ref{part-C-P-10}.
The scalar maximal inequality at tolerance $C_{*,D_*}\sqrt c$
costs at most $e^{-(D_*+2)cM^2}$ after the label and block unions.
The jump costs there include $O_*(r_a^{\rm pulse}/n+e^{-\delta M/100})$
at a pulse, an exponentially small clearing cost, $O_*(\sqrt c)$
at a repair and $O_*(c)$ at a return. Hence $d_a=khy_a^2$ stays
comparable to its block-start value and, by the entrance bound,
\dsp{C-H-385}{\log d_a\ge -C_*(1+cM^2+\log M).}
At a check use only the earlier operations for the ratio.
Thus \eqref{formula:C-L-100} applies to the incoming flags. Then
test the proposed update, improving the provisional ratio through
its endpoint. A failed temporal primitive is charged separately.

Test for the first crossing of $H_*/2$ in the ordinary evolution or at any completed intervention. Entry is polynomial by $\|C\|\le1$, the entry mass bound and the weighted second columns. More explicitly $\sup_{a,b}\|U_{ba}\|$ is polynomial by the counting bound, but for a weighted fourth norm use instead $\sup_b W_{ba}\|U_{ba}\|\le K/\sqrt{\min d}$ from \eqref{formula:C-H-326} and integrate the remaining weighted square. The pulse estimates of Section~\ref{part-C-H-8} cover frozen intermediate states with margin. At an ordinary simultaneous hit take the limiting value using the pre-hit estimates. At a jump first test all preconditions. If one fails, stop the comparison there. Otherwise evaluate the jump with its pre-jump estimates, including the post-value even when that value triggers a failure. Test sparse estimates during the pulse on enlarged stops as in Section~\ref{part-C-H-8}. If one of their primitive estimates fails, charge that event before assigning a high-power failure. These rules also apply at coincident calendar times by ordering the suboperations as in Sections~\ref{part-C-J-4}--\ref{part-C-J-5}.

If an auxiliary prefix of a deterministic interpolation is also tested, include its first offending value as the proposed update and stop there. In \eqref{formula:C-H-368}--\eqref{formula:C-H-373} replacing $V$ by $tV$ in the frozen resolvent uses exactly the same upper costs, since the adaptive projection is fixed before $t$ varies. For field interpolation replace $e$ by $te$ in the inverse and in \eqref{formula:C-H-359}. The estimates of Sections~\ref{part-C-H-6}--\ref{part-C-H-9} are uniform along this segment, with $\beta=\alpha+t\Im e$ at a pulse and the same compensator. The two paths are tested consecutively with the designated new weights. Each offending value is measurable from the data at the operation by continuity on a compact interval. Charge only the jump to that value, or the completed jump if none occurs. This introduces no sum over a mesh. The signed addition in Section~\ref{p:C-R} is a single operation on the entire returning space and its field interpolation starts only after that addition.

For each deterministic window use ordinary elapsed time $u\in[0,u_f]$ and keep $F$ frozen while a pulse is being revealed. At its update take the value with the new compensators. Let $N_{\rm res}$ count resets of $g$, each charged separately.
It is zero with the cumulative cap and at most $BM+1$ otherwise. Let $J$ be the sum to date of $\log^+(F_+/F_-)$ at the actual updates, and $A$ the time integral of the last coefficient in \eqref{formula:C-H-355}. On prefixes satisfying the preceding budgets, 
\dsp{C-H-386}{J+A\le C_*p M\min(\sqrt{Bc},c)+C_*\delta_1p N_{\rm res}+o_*(pM)}
by \eqref{formula:C-H-355}, \eqref{formula:C-H-373} and
Sections~\ref{part-C-H-8}--\ref{part-C-H-9}. The bound with
$\sqrt{Bc}$ alone in place of the minimum uses only the action
estimate. With the cumulative cap and the mark estimate, the
total is $O_*(pcM)+o_*(pM)$. $J$ is adapted. In particular the value of a pulse cost need only become known at its endpoint. Stop the calculation on a failed precondition or at the prescribed first exit. With ordinary time stopped there as well, the process 
\dsp{C-H-387}{\exp(b'pu-J-A) F+(1+b')p D_f\int_u^{u_f}\exp(b'pv)\,dv}
 is a nonnegative supermartingale. Indeed \eqref{formula:C-H-355} bounds the continuous drift, and each jump is nonpositive by the definition of $J$. This includes a pulse interval during which the test is constant until the update. Localize the continuous martingale first and apply conditional Fatou. A window with an earlier stopped history may be assigned zero from the start. No future budget or success event is inserted into the expectation.

For a hit in the last unit of a window centered at its offending label's site, $\pi_a=1$ and \eqref{formula:C-H-385} give 
\dsp*{C-H-388}{\log F_{\rm hit}\ge 4p\gamma M-4p\log 2-C_* (1+cM^2+\log M)-C_*\delta_1 p .}
 Multiply by the exponential in \eqref{formula:C-H-387}, using $u\ge\max(0,u_f-1)$ and \eqref{formula:C-H-386}. At a full window the initial $\log F$ is $\le4p\gamma M+O_*(p\log M+BM)$, by the previous cap and packing. At a window starting at zero the first term $4p\gamma M$ can be dropped by the entry estimate. The remaining integral in the initial value of \eqref{formula:C-H-387} costs at most $\exp(b'pu_f+O_*(p\log M+BM))$. Thus the difference between the log threshold and the log initial value is bounded below by 
\dsp*{C-H-389}{\min(4\gamma,b' B)\,pM
 -C_*pM\min(\sqrt{Bc},c)-C_*\delta_1pN_{\rm res}
 -C_*cM^2-o_*(pM).}
For truncated windows use $4\gamma$ in the first minimum.
The loss in either version is bounded by
$C_*pM(\sqrt{Bc}+\delta_1 B)+C_*cM^2+o_*(pM)$. All constants in the leading losses can be bounded uniformly for sufficiently small provisional $\delta_1$ and $\gamma k/\alpha_p$. Choose the numerical high tail tolerance first, then the fixed local constants and $\alpha_p$ as in Section~\ref{part-C-H-5}. Take $0<B<\min(1,h_1,b_1)$, $0<\gamma\ll\min(b'B,\delta/10^4,\alpha_p/k)$ and $C_*\delta_1 B\ll\gamma$. Finally take $c$ sufficiently small that $C_*\sqrt{Bc}\ll\gamma$ and $C_* c M^2\ll\gamma p M$, including all fixed desired failure coefficients. The maximal inequality gives $\exp(-c' pM)$ per anchor and window for some fixed $c'>0$. The $\operatorname{poly}(M)V$ union over sites and endpoints, the primitive action and temporal failures and all pulse failures fit $e^{-D_*cM^2}$ by the choices with slack. The final partial epoch is covered by taking its deterministic endpoint as well.

This proves the claimed stopped high-power bound on the original tilted filtration. The step that avoids accumulation from unmarked cells is \eqref{formula:C-H-370} followed by Hölder \textbf{before} the spatial sum is raised to $2p$. The ordinary estimate uses only the two directional second norms, a small tail, the analytic gap and the averaged fourth power in \eqref{formula:C-H-326}, in addition to the clock, covariance and volume. The production of those caps, the external stack bounds, the likelihood certificates, the affordable ranks and the input in Section~\ref{part-C-R-1} remains outside this implication.

\chapter{Wave estimates and cumulative rank}\label{ch:waves}
The optical test selects directions for contraction. To bound
the sum of the selected ranks we need estimates for the waves generated
by all active sources, including sources chosen at earlier times.
We establish these estimates before conditioning on a possible failure
at a fixed label.

\section{Wave differentials and implicit feedback}\label{p:C-M}
\hypertarget{chap-C-M}{}
Test the joint physical inputs present at block start. Here a wave means one of the maps defined in Section~\ref{part-C-J-2}.

\subsection{The stopped wave estimates}\label{part-C-M-1}
Fix one bulk energy. Use synchronous time, the ordinary noise, the exponential tiles, the old and new source chronology of Chapter~\ref{p:C-J} and the right changes of Section~\ref{part-C-S-6}. All constants may be chosen uniformly given the deterministic incoming constants. At a fixed block start the following data are measurable.

\begin{itemize}
\item
There are active physical columns, already born waiting physical columns, and the dual columns born with the latter. The \textbf{right} physical inputs of the inverse problem are all the active and waiting physical columns jointly. For upper estimates on maps, use the two normalized active orientations, the discounted raw waiting pair, the discounted dual minus map and the unweighted discounted auxiliary pair of Section~\ref{part-C-S-5}. The latter uses the fixed basis localized at activation as in Section~\ref{part-C-S-5}. A tuple may have both orientations in a horizontal concatenation. Taking the tests separately for each orientation also works with a numerical enlargement in the live clock. Use the same choice throughout.

\item
The fixed coordinates of a block include its starting discounts. Inside it, the moving discounts have logarithmic derivative $-\beta$ and every active right coordinate is constant. The auxiliary inverse basis and the physical columns are constant. At the end, after repair, charge new incoming columns, the right changes and any epoch switch. Never make an increment test in retrospect on a newly chosen vector.

\item
Use the entering caps of Section~\ref{part-C-S-2} and Section~\ref{part-C-M-6}, and finite enlargements until first exit. In particular an ordinary pointwise cap on a tuple means \textbf{operator norm on the whole tuple}, in each of its tests, also when outputs are restricted to local lists. Use the auxiliary row test only without weights. In unit cells assume the volume bound, the regular optical upper bound, Section~\ref{part-C-A-1} in both orientations, the first and second Section~\ref{part-C-A-1} tails with the uniform spatial tightness in Section~\ref{part-C-A-4}, Section~\ref{part-C-A-6}, and the analytic gap. These regular hypotheses are used on the enlarged stopped domain. They do not include a bound on real feedback at each label. The ordinary contributions to the estimates below use only these regular stops, the centered bounded clock and the incoming data, together with the action and dimension precautions given below.

\item
The deterministic interface for discarding distant centers is a support bound on the physical columns, the crude right-coordinate bound of Section~\ref{part-C-M-5} from \textbf{past} updates, and $\min d\ge e^{-O_*(M^2)}$. For through-block conclusions the sparse maps and end operations must satisfy the incoming error budgets specified in Section~\ref{part-C-M-8}. Continuous estimates hold through the instant a jump is proposed, before those budgets for the new jump are used. The same is true at a competing stop on an action, a rank, a regular coefficient or a history list.

\end{itemize}
Here and below $C_*$ is independent of $c,M$ at fixed constants. A numerical constant is also independent of the large fixed powers, the small rates, $K,k$ and the geometric scales. Take any fixed $D$ and then $c>0$ sufficiently small. The following ordinary conclusions hold simultaneously on the implemented law through the first competing stop with failure probability $\le e^{-DcM^2}$, after increasing the exponent for individual unions. An ordinary increment denotes the sum of the continuous pieces, ignoring the value jumps but using the actual coefficients on each piece. The estimates include the adopted drift. Use a prescribed small constant $\epsilon>0$, chosen before the likelihood exponent.

\begin{enumerate}
\item
For one of the enlarged history boxes let $P$ be the full joint right list and 
\dsp*{C-M-390}{B_s(P)=\Im(P^*G_sP),\qquad H_-=B_-(P)+\eta_*^2 I,\qquad \eta_*=e^{-d_*M}.}
 On every prefix the ordinary increment of $H_-^{-1/2}B_s(P)H_-^{-1/2}$ has norm at most $\epsilon\Delta$. The same absolute tolerance holds without these two metric factors on each full family of fixed active or discounted input coordinates with bounded initial second norm. For a left row $Q$ in the starting discounted raw or dual coordinates, 
\dsp{C-M-391}{\big\|Q^*(\delta_{\rm ord}G)P H_-^{-1/2}\big\|\le\epsilon\Delta .}
 Include $G^*$ for rows having the opposite wave test. For the auxiliary pair replace $Q$ by $M^{-8}Q$ in this estimate alone. This polynomial factor is allowed only in the individual sums \eqref{formula:C-S-518} and \eqref{formula:C-S-521}. Arbitrary later restrictions use the quadratic form of $H_-$ on the zero-extended vector. No inverse of a restriction of a signed matrix enters.

\item
For the active-active, active-waiting and waiting-active pairs use the two unit cells $i,j$ of centers in the block-end geometry and maps $P_i,P_j$ in the \textbf{fixed} normalized active and discounted raw waiting coordinates. At every prefix 
\dsp{C-M-392}{\|P_i^*(\delta_{\rm ord}G)P_j\|
            \le\epsilon\Delta \exp(-s_{14}\rho_{ij}({\rm end})).}
 Use the minus wave on the left and plus on the right, or reverse for $G^*$. The indices $s_j=\sigma_0'e^{j\Delta/256}$ are those of Section~\ref{part-C-J-3}. For pairs outside the enclosing lists keep the endpoint tail argument of Section~\ref{part-C-S-3}. Smaller signed slopes through $s_{13}$, with polynomial factors at a further fixed loss, have operator error $C_*\epsilon\Delta$ by cell summation.

\item
Test the second norm on all the grids of future squares of centers of Section~\ref{part-C-S-2}, including the current unit-cell families. With a constant $Y$ independent of $K,k$, the ordinary drift at norms from $3Y/4$ to $2Y$ is at most $-Y^2$ for the \textbf{square} of the norm on a fixed unit input. On an input net of mesh at most $\Delta/100$ the martingale primitives including adopted drift cost at most $\Delta Y^2/100$ uniformly in prefixes. Section~\ref{wave:row} gives the transfer to all inputs.

\item
For pointwise maps, the conclusions are the interior bounds in Section~\ref{wave:row} and packet angular comparisons including the small scalar bracket in Section~\ref{part-C-M-5}. On unit intervals and bounded lookbacks at a prescribed label the scalar angular comparisons also hold with the near forcing removed under the further conditioning of Section~\ref{part-C-K-3}, with the probability and energy bounds of Section~\ref{part-C-M-7}. The rank conclusion there applies to the packet selections. The other selections and the full optical inertia argument have separate estimates.

\end{enumerate}
Here $\delta_{\rm ord}$ in \eqref{formula:C-M-391}--\eqref{formula:C-M-392} always keeps the displayed sources fixed. On the tested waves the ratio between a frozen and a moving discount is at most $e^{\beta\Delta}$. For the future-square estimate the weight varies continuously. The angular weights are frozen for each microstep, with the elapsed change applied before the sparse operations. The definitions above are also used at an attempted exit. Enlarged second norms for the wave estimates will be justified by a first crossing, without an assumption on a radial or mixed stochastic increment.

\subsection{Exact ordinary differentials}\label{part-C-M-2}
\ifAlternatives
Use \eqref{formula:C-P-142} with $\mathcal C=C$ on $L^2(d)$, density kernel $U$, $d_a=khy_a^2$ and $\tau=\operatorname{Tr}/n$ even when $n_a=n+O(1)$. For the canonical ordinary differential $Z=R^{-*}\,{\rm d}H_{\rm r}\,R^{-1}$ the real Hermitian covariance is
\dsp*{C-M-393}{X\longmapsto (X+F_lX+XF_l)/(n d_l).}
Different labels are orthogonal. Thus $\int\|Z_l'\|_{\rm HS}^2\le(1+2\theta)/n$ on unit directions by \eqref{formula:C-A-229}. Contraction per unit time gives
\dsp*{C-M-394}{\mathbf E_0 Z_l X Z_l
     =\{\operatorname{Tr}X(I+F_l)+\operatorname{Tr}(F_lX)I\}/(n d_l).}
Apply \eqref{formula:C-P-143}, writing $V=\mathcal V$. In counting coordinates the scalar response is $\tau((R\,{\rm d}G\,R^*)_{aa})/d_a=u_a+v_a\,{\rm d}s$. Equivalently, with diagonal kernels taken in density coordinates,
\dsp{C-M-395}{\begin{aligned}
 \omega_a&=-\int_l\tau(U_{al}Z_l U_{la}),&
 u&=(I-\mathcal Q)^{-1}\omega,\qquad
 \mathcal Q_{al}=\tau(U_{al}U_{la})\quad\text{as density},\\
 \mathcal B&=\mathbf E_0\big([u]\mathcal C[u]-Z\mathcal C[u]-[u]\mathcal C Z\big),&
 g_a&=\tau(\mathcal C\mathcal B\mathcal C)_{aa},\\
 v&=(I-\mathcal Q)^{-1}g,& V&=[v]+\mathcal B .
\end{aligned}}
\else
Take $\mathcal C=C$ on $L^2(d)$, $d_a=khy_a^2$,
$\tau=\operatorname{Tr}/n$ even for $n_a=n+O(1)$, and
$Z=R^{-*}\,{\rm d}H_{\rm r}\,R^{-1}$. Use
\eqref{formula:C-P-142} for the covariance and
\eqref{formula:C-A-229} for
$\int_l\|Z_l'\|_{\rm HS}^2\le(1+2\theta)/n$ on unit directions.
With $u,v,V=\mathcal V$ as in \eqref{formula:C-P-143},
the scalar response in counting coordinates is
\begin{equation}\label{formula:C-M-395}
 d_a^{-1}\tau((R\,{\rm d}G\,R^*)_{aa})=u_a+v_a\,{\rm d}s,\qquad
 \omega_a=-\int_l\tau(U_{al}Z_l U_{la}).
\end{equation}
\fi
Thus $R\,{\rm d}G\,R^*=\mathcal C(-Z+[u])\mathcal C+\mathcal C V\mathcal C\,{\rm d}s$, with both exterior legs applied after differentiation. Write
\dsp*{C-M-396}{{\rm d}y_a/y_a=r_a+b_a\,{\rm d}s,\qquad r_a=\Im u_a,\quad
  b_a=\Im v_a,\quad \sigma_a^2=\mathbf E_0 r_a^2 .}
 For fixed physical vectors let $z=z^+(p)=[d]^{-1/2}RGp$, $q=z^-(q_0)=[d]^{-1/2}RG^*q_0$. Thus 
\dsp{C-M-397}{q_0^*{\rm d}G\,p=\langle q,(-Z+[u])z\rangle_d+
                      \langle q,Vz\rangle_d\,{\rm d}s .}
For a wave with discount rate $\beta'$ equal to zero or $\beta$, put $N=\mathcal C(-Z+[u])z$. Only the output factor $J_a/\sqrt{k y_a}$ varies in the normalization, so the one-leg version of the product rule in \eqref{formula:C-A-231} gives
\dsp{C-M-398}{\begin{aligned}
 {\rm d}z={}&N-[r]z/2\\
 &+\big\{-(F/2+\beta'I)z+\mathcal C Vz+
       [3\sigma^2/8-b/2]z-\mathbf E_0([r]N)/2\big\}\,{\rm d}s,\\
 {\rm d}(d_a)/d_a={}&2r_a+(-1+2b_a+\sigma_a^2)\,{\rm d}s .
\end{aligned}}
 For minus waves replace $\mathcal C,u,V$ by $\mathcal C^*,\bar u,V^*$ in $N,\mathcal C Vz$, keeping the same $r,b$. These formulas are path identities on the canonical space. On either adopted law the control applies to the \textbf{entire linear differential}, with unchanged quadratic variation.

\subsection{The feedback as an operator on test waves}\label{part-C-M-3}
Here is a derivation from the regular stops. It is useful to retain cell suprema for the unsmoothed middle multiplier. Put $R_{ai}=1+\rho_{ai}$ for distances to a unit cell $i$, and denote noise restricted to one such cell by a superscript $i$. A slot's cells can be fixed at block start as the relative scale stays bounded. Define 
\dsp*{C-M-399}{\|x\|_{\rm cell}^2=\sum_J\sup_{a\in J}|x_a|^2 .}
 Use fixed bounded-aspect unit grids for this norm. For scalar coefficients the notation $\|\cdot\|_{\rm sd}$ denotes Euclidean length in the Gaussian coordinates.

\textbf{Scalar noise.} With $w_i=R_{\cdot i}$, 
\dsp{C-M-400}{\mathbf E_0\|w_i^{20}u^i\|_2^2\le C_*/n^2,\qquad
 \|r^i_a\|_{\rm sd}\le C_*R_{ai}^{-20}/n .}
Apply \eqref{formula:C-P-149} at the regular stops in Section~\ref{part-C-M-1}. With $D_{al}=\tau(U_{al}^*U_{al})$, $\Psi_{al}=n^{-1/2}\|U_{al}\|_{S_4}^2$ and $\mathcal I=\Im\mathcal C$, Section~\ref{part-C-A-1} supplies both weighted columns and hence $\|\mathcal I_{al}\|\le C_*R_{al}^{-100}$.
\ifAlternatives
 The \hyperlink{calc:C-P-152}{variance before inversion} is
\dsp*{C-M-401}{\|\omega_a^i\|_{\rm sd}^2\le C n^{-2}\int_{l\in i}\Psi_{al}\Psi_{la}.}
Section~\ref{part-C-A-6} bounds its integral with $w_i^{40}$ in both orders. Section~\ref{part-C-A-1} and the analytic gap give \hyperlink{calc:C-P-150}{the cell bound $C_*R_{JK}^{-80}$ for the inverse}, also on Gaussian coefficients. To identify the imaginary equation, put
\dsp*{C-M-402}{P_{al}=\tau|(\Re\mathcal C)_{al}|^2,\qquad D_{\mathcal I,al}=\tau|\mathcal I_{al}|^2 ,}
and split $P=P_h+P_l$ at $D_s=(D+D^\top)/2>r_1=R_1^2/k$. Convexity and Section~\ref{part-C-A-1} in both orientations bound the high row mass by $1/2$. Thus the \hyperlink{calc:C-P-153}{split equation}
\dsp*{C-M-403}{(I-P_h)r^i=\Im\omega^i+(\Im\mathcal Q)\Re u^i+
                                      (P_l-D_{\mathcal I})r^i}
gives \eqref{formula:C-M-400} without a lower bound on $\int_l D_{\mathcal I,al}$.
\else
Section~\ref{part-C-A-6} in both orders controls the
\hyperlink{calc:C-P-152}{variance before inversion} with weight
$w_i^{40}$. Section~\ref{part-C-A-1} and the gap give the
\hyperlink{calc:C-P-150}{inverse bound between cells}. With
$D_s=(D+D^\top)/2$ split at $D_s>r_1=R_1^2/k$. Convexity and Section~\ref{part-C-A-1}
in both orientations give high row mass at most $1/2$. Thus
\hyperlink{calc:C-P-153}{the imaginary equation} gives \eqref{formula:C-M-400}
without a lower bound on $\int_l\tau|\mathcal I_{al}|^2$.
\fi
 For the full coefficient the dual and pointwise bounds of \eqref{formula:C-P-149} give
\dsp{C-M-404}{\left\|\int f u\right\|_{\rm sd}^2
       \le C_* n^{-2}\sum_i\|w_i^{-20} f\|_2^2
       \le C_* n^{-2}\|f\|_2^2,\qquad
       \sup_a \sigma_a\le C_*/n .}
Indeed the variances add over the orthogonal cells and $\sup_a\sum_i R_{ai}^{-40}\le C_*$ by packing. Real and imaginary parts may be tested separately.

\textbf{Deterministic drift.} To evaluate a wave at a prescribed output label we estimate the middle multiplier before applying the exterior kernel. Write $D_0^i,T^i,T^{\prime i}$ for $D_0,T_1,T_2$ of Section~\ref{part-C-P-3} in source cell $i$. Then $V=\sum_i V^i$ by orthogonality. For $l\in i$, put $G_{la}^i=\mathbf E_0 Z_l u_a^i$. By \eqref{formula:C-P-154} and \eqref{formula:C-M-400},
\dsp{C-M-405}{\int_{l\in i}\|G^i_{la}\|_{\rm HS}^2
       \le C n^{-1}\|u_a^i\|_{\rm sd}^2,\qquad
 \int_{l\in i,a}R_{ai}^{40}\|G^i_{la}\|_{\rm HS}^2\le C_* n^{-3}.}
The two mixed kernels are $G^i_{la}U_{la}$ and $U_{al}G^i_{la}$ in the indicated orders.

Allow a conjugation by a positive diagonal $D_0$ such that $D_0(b)/D_0(l)$ and its reciprocal are bounded by $C_*w_{\rm p}(\rho_{bl})$, the current packet weight with its positive gap below the regular slope. The symbol $D_0$ without superscript here denotes only a conjugating weight. A hat on an operator denotes conjugation. Both rows and columns of $\widehat{\mathcal C}$ have the directional second bounds in Section~\ref{part-C-A-1} with spare factor $R_{bl}^{40}$, and squared integrated Hilbert--Schmidt length $O_*(n)$ with that weight. This follows using the regular gap \textbf{before} the cell sum. Consequently 
\dsp{C-M-406}{\|\widehat{\mathcal C}x\|_{\rm cell}
 +\|(\widehat{\mathcal C})^*x\|_{\rm cell}\le C_*\|x\|_2 .}
 In fact from input cell $K$ to any point in cell $J$ one gains $R_{JK}^{-40}$. The same argument controls $w_i^{-8}\widehat{\mathcal C}w_i^8$ and the corresponding adjoint conjugation. These statements also hold for distance to a set as anchor when the ratios obey the indicated inequality.

For either orientation, with $\sharp$ meaning the operator or its adjoint,
\eqref{feedback:middle} applies to $\widehat{\mathcal B^i}$. In particular 
\dsp{C-M-407}{\|w_i^8(\widehat{\mathcal B^i})^\sharp x\|_2
        \le C_* n^{-1}\|w_i^{-8}x\|_{\rm cell}.}
\ifAlternatives
 For $T^i$ apply Cauchy--Schwarz in $a$ against the Hilbert--Schmidt row of $\widehat U_{la}$. The square costs at most $C_* n\int_{l\in i,a}\|G^i_{la}\|_{\rm HS}^2 |x_a|^2$, as required by \eqref{formula:C-M-405}. For $T^{\prime i}$ use the bounded directional row at $a$ on the input $G^i_{la}x_l$ in $l$. The integrated square costs $C_*\int_a\int_{l\in i}w_i(a)^{16}\|G^i_{la}\|_{\rm HS}^2 |x_l|^2$, where $a$ ranges over all outputs, giving the stronger $C_*n^{-3}\|w_i^{-8}x\|_{\rm cell}^2$. Taking adjoints simply exchanges the two arguments and conjugates the coefficient. For $D_0^i$ the row bound gives 
\dsp*{C-M-408}{\|w_i^8\widehat D_0^i x\|_2
    \le C_* (\mathbf E_0\|w_i^8u^i\|_2^2)^{1/2}
             (\mathbf E_0\|[u^i]x\|_2^2)^{1/2}.}
 Use \eqref{formula:C-M-400}, also with conjugates. This proves \eqref{formula:C-M-407}.

For $g^i$ omit the conjugation. The product estimates in Chapter~\ref{p:C-P} with one exterior weight of order $16$ read
\dsp*{C-M-409}{\|w_i^{16}\mathcal C T^i\|_{\rm HS}
 +\|T^{\prime i}\mathcal C w_i^{16}\|_{\rm HS}
 +\|w_i^{16}\mathcal C D_0^i\|_{\rm HS}\le C_*n^{-3/2}.}
The \hyperlink{calc:C-P-156}{diagonal pairing} costs $O_*(n^{-1/2})$, giving $\|w_i^{16}g^i\|_2+\|w_i^{16}v^i\|_2\le C_*n^{-2}$. Also $\|w_i^8(\Im\mathcal B^i)w_i^8\|\le C_*/n$ by the \hyperlink{calc:C-P-157}{imaginary product estimate}. In particular for $G'_{la}=\mathbf E_0 Z_l r_a^i$ the square in \eqref{formula:C-M-407} is bounded by
\dsp*{C-M-410}{C_* n\int_{a}\int_{l\in i} w_i(a)^{16}\|G'_{la}\|_{\rm HS}^2 |x_a|^2
 \le C_*n^{-2}\|x\|_2^2 ,}
by the pointwise part of \eqref{formula:C-M-400} and \eqref{formula:C-M-405} with $r_a^i$. This removes the cell supremum for the imaginary part. To pass to the diagonal use the identity in Section~\ref{part-C-A-3},
\else
Indeed $\|w_i^{-20}x\|_\infty\le\|w_i^{-8}x\|_{\rm cell}$
and $w_i^8\le w_i^{20}$.
Use \hyperlink{calc:C-P-156}{the diagonal pairing} and
\hyperlink{calc:C-P-157}{the imaginary product estimate} to get
$\|w_i^{16}g^i\|_2+\|w_i^{16}v^i\|_2\le C_*n^{-2}$ and
$\|w_i^8(\Im\mathcal B^i)w_i^8\|\le C_*/n$.
The identity proved in Section~\ref{part-C-P-3} reads
\fi
\dsp{C-M-411}{\Im(\mathcal C H\mathcal C)
    =\mathcal C^*(\mathcal C H+(\mathcal C H)^*+\Im H)\mathcal C}
for any $H$. With $H=\mathcal B^i$, the final step of Section~\ref{part-C-P-3} gives $|\Im g_a^i|+|b^i_a|\le C_*R_{ai}^{-8}/n$.
The multiplication operator $[v^i]$ now satisfies \eqref{formula:C-M-407} by its weighted second bound. Its imaginary part is summable pointwise. Summing \eqref{formula:C-M-407} over $i$ by convolution on the input and output cells, and summing the weighted imaginary operator bound in the same manner, gives 
\dsp{C-M-412}{\begin{aligned}
 &\|(\widehat V)^\sharp x\|_2\le C_* n^{-1}\|x\|_{\rm cell},
 \qquad \|\widehat{\mathcal C}\widehat V\|
                  +\|\widehat V\widehat{\mathcal C}\|\le C_* n^{-1},\\
 &\|\Im V\|+\sup_a|b_a|+\sup_a\|\Im(\mathcal C V\mathcal C)_{aa}\|
                         \le C_* n^{-1}.
\end{aligned}}
 For example the output cell $J$ in \eqref{formula:C-M-407} costs the convolution of $R_{Ji}^{-8}$ with $\sum_K R_{iK}^{-8}\sup_{K}|x|$. For the second operator product use \eqref{formula:C-M-406}, for the first apply the adjoint argument, and for the last diagonal use \eqref{formula:C-M-411}. The middle multiplier is never applied to an arbitrary $L^2$ input without smoothing or a cell estimate.

\section{Quadratic and angular tests on waves}\label{wave:tests}
\subsection{Radial, bilinear and weighted square tests}\label{part-C-M-4}
All rates in this subsection concern the differential on the canonical noise. We prove the bounds at the enlarged stops, then derive the estimates for the actual prefixes in Section~\ref{part-C-M-6}. In particular we may impose an internal first crossing at $2$ for $\|H_-^{-1/2}(B_s(P)+\eta_*^2I)H_-^{-1/2}\|$. No lower bound on $B_s(P)$ is needed.

\textbf{Nearly cancelling directions.} For $p=P H_-^{-1/2}x$ put $z^\pm=z^\pm(p)$, $b=\|z^+\|_2=\|z^-\|_2$. As the imaginary part of $G^{-1}$ is $-R^*R$, 
\dsp{C-M-413}{b^2=\Im p^*G p,\qquad z^+-z^-=2{\rm i}\mathcal C^* z^+
                              =2{\rm i}\mathcal C z^- .}
 In particular $\|z^--z^+\|_\infty\le C b$ by the optical column bound. In the imaginary part of \eqref{formula:C-M-397}, subtract $z^+$ from the left vector in the bare Hermitian term and the real scalar term. The bare bracket rate is bounded by 
\dsp*{C-M-414}{\frac Cn\int |z^--z^+|^2 |z^+|^2\le C b^4/n.}
 For $\Re u$ the same product is in $L^2$ with norm $O(b^2)$, giving rate $C_* b^4/n^2$ by \eqref{formula:C-M-404}. The coefficient of $r$ is in $L^1$ with norm $\le b^2$, giving that same rate by the pointwise estimate. For the drift use $\Im V$ on the unsubtracted square and $(z^--z^+)^* Vz^+$ on the remainder. Equations \eqref{formula:C-M-412}--\eqref{formula:C-M-413} bound the latter by $2b^2\|\mathcal C V\|$. The total drift is $O_*(b^2/n)$ in absolute value. This proves the requisite uniform rates at the internal crossing, even if $b=0$. The same calculation works on any unit input of a frozen family with bounded second norm. The radial quantity is the imaginary part of a \textbf{physical compression}. It already includes the motion of the exterior legs of the wave.

\textbf{One left row.} For \eqref{formula:C-M-391}, let $q=z^-(Qy)$ on a left unit input. For any tested spatial tuple, in its fixed coordinates, the weighted row cap implies 
\dsp*{C-M-415}{|q_a|^2\le C_* \sum_j |y_j|^2/w_{aj}^2,\qquad
 \|q\|_{\rm cell}\le C_*}
 by summing over output cells. Here $j$ enumerates coordinates, even at a repeated center. The full-row assertion from local caps follows by the tail estimate in Section~\ref{part-C-M-6}. For the auxiliary row there are $O_*(M)$ centers, each physical column supported in an $O(M^5)$ ball at activation and hence throughout the epoch in scaled distances. On the union of the $M^6$ balls there are $O_*(M^{13})$ cells. The other cells are negligible by Section~\ref{part-C-M-6}. Thus $M^{-8}q$ has bounded cell norm. All these constants allow the fixed discount restoration. The two martingale terms in \eqref{formula:C-M-397} have bracket rates $\le C_*\|q\|_\infty^2 b^2/n$ and $\le C_*\|q\|_\infty^2 b^2/n^2$, respectively, by the covariance bound and \eqref{formula:C-M-404}. The drift costs $C_* b\|q\|_{\rm cell}/n$ by \eqref{formula:C-M-412} on $V^*q$. This is where the auxiliary rescaling suffices, with no such loss on any recurring mixed increment. For $G^*$ the left input has the plus orientation and the same proof applies.

\textbf{Spatial pairs.} Let $D(a)=\exp(s_{14}\rho_{aj}({\rm end}))$ about the right cell, and $d_{ij}=\exp(s_{14}\rho_{ij}({\rm end}))$. Taking the distance between the chosen cell centers, 
\dsp*{C-M-416}{d_{ij}\langle q,Vz\rangle_d=
   \langle d_{ij}D^{-1}q,\widehat V D z\rangle_d .}
 Moving the centers within their cells costs only a fixed factor in the bounds below. The input $Dz$ has bounded second norm by the grid of end cells tested with distance to the whole cell. Indeed that cell has bounded diameter in the end units and the physical weight in the grid test dominates the end weight. Alternatively the weighted row and the fixed excess slope give this bound by packing. The left vector $d_{ij}D^{-1}q$ has bounded cell norm because it costs at most $e^{s_{14}\rho_{ai}({\rm end})}$ on the old wave, leaving a fixed exponential margin. The preceding bilinear argument goes through with the conjugated drift by \eqref{formula:C-M-412}. Both multipliers of the noise commute with $D$. This proves absolute drift and bracket rates bounded by $C_*/n$ in \eqref{formula:C-M-392}. In fact, starting at $s_0,s_1$ for packet and regular weights, after the $1/16$ growth and $O_*(M^{-3})$ sparse decreases in a block, the end slopes exceed $s_{15}$ and $s_{16.5}$ respectively. Any $O_*(M^{-1})$ cumulative downward allowance is absorbed in the gaps. Earlier packet physical slopes dominate the end packet rate and the regular physical slopes dominate the contemporaneous packet rates by a uniform gap. At a newly frozen microstep this also holds with either weight continuously decreased inside the step. There is no comparison of the two exponentials at a common slope over exponentially large distances.

\textbf{Square weights.} Use $w(r)=(1+(r/R_0)^{p_0})e^{\lambda_{\rm p}r}$, $W_Q(b)=w(\operatorname{dist}(b,Q)/\ell)$ for a fixed physical square of eligible centers. The same estimates hold for the adjoint wave. Set $D=W_Q$, using $D(b)$ for this scalar weight and $D_{bl}$ for the transition density. The triangle inequality gives $D(b)/D(l)\le C_*w(\rho_{bl})$ and the reciprocal bound, with the extra regular-to-packet margin in \eqref{formula:C-M-406}. For a unit innovation, 
\dsp*{C-M-417}{\|D\mathcal C Z' z\|_2\le C_* \int\|Z'_l\|_{\rm HS}D(l)|z_l|
                      \le C_* n^{-1/2}\|Dz\|_2 .}
 For the scalar part, 
\dsp{C-M-418}{\|D\mathcal C[u^i]z\|_2\le C_*\int |u_l^i|D(l)|z_l|,\qquad
 \sum_i\mathbf E_0\|D\mathcal C[u^i]z\|_2^2
                           \le C_* n^{-2}\|Dz\|_2^2.}
 Use directional columns, then \eqref{formula:C-M-400} as in \eqref{formula:C-M-404}. The weighted drift from $\mathcal C V$ has norm at most $C_*\|Dz\|_2/n$. No factor involving the area of $Q$ occurs. For example, a summation relying only on decay in $\operatorname{dist}(l,Q)$ outside $Q$ would leave an uncontrolled sum over its interior.

We need a \textbf{numerical} bound on the positive injection. Let $p=p_0$, let $m(t)=1$ up to $R_0/(10p)$ and $m(t)=2^p e^{\lambda_{\rm p} t}$ above. Then 
\dsp*{C-M-419}{w(x+y)\le 2(w(x)m(y)+m(x)w(y)).}
 If the shorter distance is small use the logarithmic derivative bound $p/R_0+\lambda_{\rm p}$. Otherwise use $x+y\le2\max(x,y)$. Both orientations of regular columns with multiplier $m$ have second norm $\le 2$ (or a numerical enlargement). Indeed choose $C_1$ large so $m/w$ is arbitrarily small past $C_1 R_0$ relative to the regular weighted cap $K_W$. On the intermediate annulus use $m\le 2^p e$ by $\lambda_{\rm reg} C_1 R_0\le1$ and the uniform tail of Section~\ref{part-C-A-4} with $R_0$ large. The remaining region uses the optical cap. The same split permits $\|m_Q z\|_2\le C_{\rm in}\|z\|_2+\delta'\|Dz\|_2$ with arbitrarily small fixed $\delta'$ and finite $C_{\rm in}$ independent of large $k$. Here $m_Q$ uses distance to $Q$. Thus, using the contraction formula of Section~\ref{part-C-M-2}, 
\dsp{C-M-420}{\mathbf E_0\|D\mathcal C Z z\|_2^2
    \le(1+2\theta)\int_{b,l}D(b)^2 D_{bl}|z_l|^2
    \le C_{\rm num}\{K_W^2\|m_Q z\|_2^2+\|Dz\|_2^2\}.}
 Use the transposed density for the minus sign. Take $\delta'$ sufficiently small relative to $1/K_W$ and $Y$ sufficiently large for the inner term and the enlarged unweighted second norm, a fixed numerical constant. The result is $\le C_{\rm num}Y^2$ whenever $\|Dz\|_2\le2Y$. The choice is independent of $K,k$.

Apply \eqref{formula:C-M-398} to $F_Q=\int D^2 |z|^2$ with its moving measure. The linear part is $2\Re\langle Dz,DN\rangle_d+\int D^2 |z|^2 r$ and has bracket $\le C_*Y^4/n$ by \eqref{formula:C-M-404}, \eqref{formula:C-M-418} and the unit innovation bound. The measure gives $-F_Q$, $F$ costs at most $\theta F_Q$, and the discount is favorable. Apart from \eqref{formula:C-M-420}, all drift terms from feedback, scalar normalization, measure and their cross variations are $\le C_*Y^2/n$ in absolute value. For instance the mixed noise uses \eqref{formula:C-M-418} against \eqref{formula:C-M-420}, and $\big|\int D^2\mathbf E_0(r\,z^*N)\big|\le \sup\sigma\,\|Dz\|_2(\mathbf E_0\|DN\|_2^2)^{1/2}$. For $t=\operatorname{dist}(b,Q)/\ell$ the continuous logarithmic derivative of $D^2$ equals 
\dsp*{C-M-421}{-p(t/R_0)^p/(1+(t/R_0)^p)-7\lambda_{\rm p} t/8 .}
 It is $\le-p/2$ outside $t<R_0$, whose contribution to $F_Q$ is bounded numerically by the unweighted cap and $\lambda_{\rm p}R_0\le1/10$. Taking $p$ sufficiently large for the numerical coefficients, then $Y$ sufficiently large gives the stated inward drift at $F_Q\ge(3Y/4)^2$. Extra slope drops decrease the test. This use of the moving weight concerns only a second norm on a fixed input subspace. For the pointwise angular potential the argument is different.

\subsection{Pointwise angular coefficients in the actual slopes}\label{part-C-M-5}
Fix an output $a$ and a tuple at block start, with zero columns to dimension $r_*=\lfloor\zeta n\rfloor$. Write $Z^{\rm w}_l$ for the current wave row at $l$ including the discount, $L_b=\operatorname{diag}(w_{bj})$ on input centers using the microstep start distances, $S=K/\sqrt{k}$ and $X=C_wS$. In either norm let $L=L_a$ or $I$ and $H=X$ or $S$, respectively. The auxiliary pair uses $I$ only. All calculations are uniform on unit inputs $\xi$ and apply in each orientation. The full row caps at other outputs follow from local caps and the tail bound below. For a concatenation add a numerical constant by Cauchy--Schwarz.

For the bare vector differential $N^0_a=-(\mathcal C Z Z^{\rm w} L\xi)_a$, the covariance in Section~\ref{part-C-M-2} gives 
\dsp{C-M-422}{\mathbf E_0 |N^0_a|^2
 \le (1+2\theta)\int_l D_{al}|Z^{\rm w}_l L\xi|^2
 \le\begin{cases}
 C(r_2 C_2^2+\epsilon_2 S^2),&L=I,\\
 C_{\rm num}X^2,&L=L_a ,
 \end{cases}}
 where $r_2=R_2^2/k$ and $C_2$ is the enlarged numerical second cap. The unweighted estimate uses the high mass of $D_{al}$ from the second Section~\ref{part-C-A-1} tail, with the low part paired against the unweighted second norm. For the weighted estimate write $w_{aj}\le 2(w_{al}m_{lj}+m_{al}w_{lj})$ as in Section~\ref{part-C-M-4}. The ratio of the left side to the right side acts by a diagonal contraction on $\xi$ separately for each $l$. The short row $\|Z^{\rm w}_l[m_{lj}]\|$ is bounded by $C_* S+C_{\rm num}\delta'X$ from the inner and outer ranges, taking $\delta'$ sufficiently small for $K_W$ and $C_w$ sufficiently large so this is $\le X/K_W$. The two sums $\int_l w_{al}^2 D_{al}$ and $\int_l m_{al}^2D_{al}$ are at most $C K_W^2$ and $C_{\rm num}$, respectively, by the regular row bounds and the short multiplier calculation. This proves \eqref{formula:C-M-422}. For the scalar test in Section~\ref{part-C-M-5} with output vector $e$ and $L=I$, the square rate before division by $S^2$ is at most 
\dsp{C-M-423}{\frac Cn\int_l |U_{al}^*e|^2 |Z^{\rm w}_l \xi|^2
      \le \frac{C S^2}n\big(\epsilon_2+C_2^2 R_2^2/K^2\big).}
 Use the directional tail on $|U_{al}^*e|^2$. This allows the present adapted vector $(B_a^{\rm wave})^*e$ of bounded length in Section~\ref{part-C-K-5}.

For \textbf{all} input columns at once, the Hilbert--Schmidt norm of the bare derivative in one unit innovation is $\le C_* H/\sqrt n$. Use the bounded row with kernel $w_{al}U_{al}$ on the map $l\mapsto Z'_l w_{al}^{-1} Z^{\rm w}_l L$. The latter's integrated squared Hilbert--Schmidt length is bounded by $C_* H^2/n$ since $w_{aj}/(w_{al}w_{lj})$ is bounded and the row cap is an operator bound. The unweighted assertion follows by the same argument. In particular the covariance operator in the output of one vector costs $C_* H^2/n$ even when its \textbf{trace} costs order $H^2$.

To check the complete feedback at this label set $D(l)=w_{al}^{-1}$ and $x_l=D(l) Z^{\rm w}_l L\xi$. For $L=L_a$, 
\dsp*{C-M-424}{\sup_{l\in J}|x_l|\le C_*X\left(R_{aJ}^{-p}
         +\Big(\sum_j R_{Jj}^{-2p}|\xi_j|^2\Big)^{1/2}\right).}
 Indeed the weight quotient is bounded by $C_*(R_{al}^{-p}+R_{lj}^{-p})$ from the two cases in the split of Section~\ref{part-C-M-4}. In the unweighted case use $C_* S/w_{aJ}$. Summing squares over $J$ gives $\|x\|_{\rm cell}\le C_*H$ independently of the number of centers. By the bounded row of $\widehat{\mathcal C}=D\mathcal C D^{-1}$ at $a$, \eqref{formula:C-M-400} and \eqref{formula:C-M-412}, 
\dsp{C-M-425}{\sum_i\mathbf E_0 |(\widehat{\mathcal C}[u^i]x)_a|^2
      \le C_*\sum_i\mathbf E_0\|[u^i]x\|_2^2\le C_*H^2/n^2,\qquad
 |(\widehat{\mathcal C}\widehat V x)_a|\le C_*H/n .}
 For the square sum use $n^{-2}\sum_{i,J}R_{iJ}^{-40}\sup_J|x|^2$. The same bounds for the scalar noise and drift remainders in \eqref{formula:C-M-398} follow by \eqref{formula:C-M-404}, \eqref{formula:C-M-412}, and Cauchy--Schwarz with \eqref{formula:C-M-422}. The full feedback derivative in a unit innovation therefore costs $\sqrt{r_*}\,C_*H/n\le C_* H/\sqrt n$ in Hilbert--Schmidt norm. No centering estimate is lost when the row is evaluated at a microscopic output with tiny $d_a$.

\textbf{Angular comparison.} For $Y_a=Z^{\rm w}_a$ or the comparison row of Section~\ref{part-C-M-7} let 
\dsp*{C-M-426}{f(\xi)=|Y_a L\xi|^2/H^2,\qquad
 \Phi=(\Lambda r_*)^{-1}\log \int_{\mathbb S}e^{\Lambda r_* f}\,{\rm d}\sigma .}
Here $\sigma$ is uniform on the padded complex sphere. Use the
sphere estimate in Section~\ref{part-C-A-10} in
dimension $r_*$. A cap of radius $\delta'$ has mass at least
$(1+2/\delta')^{-2r_*}$. The quadratic test has Lipschitz constant
at most twice its enlarged cap. Thus large $\Lambda$ gives error
at most $1/512$ from the maximum. Right contractions decrease
$\Phi$ pointwise, even when selected adaptively.

For fixed $\xi$ the bracket rate of $f$ is $\le C_*/n$ by
\eqref{formula:C-M-422}--\eqref{formula:C-M-425} and the enlarged cap on $Y_a$. In \eqref{sphere:ito}
take $\lambda=\Lambda r_*$. The added rate is at most
$C_*\Lambda\zeta$, arbitrarily small after choosing $\zeta$.
Use $\langle f\rangle_\lambda\ge\Phi$ on the damping term.
For the unweighted active row decompose
\dsp*{C-M-427}{-F_a Z^{\rm w}_a/2=-\lambda_0 Z^{\rm w}_a/2+
     \lambda_0(I-D_a^f)Z^{\rm w}_a/2+
     \lambda_0 f_a Z^{\rm w}_a/2-\kappa(A_a-X_a I)Z^{\rm w}_a/2,}
 where $D_a^f$ is the frozen positive clock. The unweighted residual divided by $S$ in the second term is at most $\lambda_0(\sqrt{t_0}/2+e_*+o(1))/2$ by singular values in the full active pair, the interior bound in Section~\ref{wave:row}, and the cutoff error. Here $t_0$ is the fixed regularization in \eqref{formula:C-J-6} and $e_*$ the interior tolerance, allowing a fixed numerical adjustment for the pair. The same interior result implies $\|D_a^f-D_a^{\rm current}\|\le C_{t_0} e_*+o(1)$ by the inverse identity, as needed in Section~\ref{part-C-K-5}. For discounted rows retain the negative operator $-\beta I-\lambda_0 D_a^f/2$. The two remaining rates are small by $\kappa\ll\beta$ and $0\le f_a\le(1+\alpha)\operatorname{rank}(D_a^f)/n$ under the \textbf{tentative} list cap. Choose $t_0$ sufficiently small for the active error first. For the positive unweighted injection divide \eqref{formula:C-M-422} by $S^2$, take $\epsilon_2$ sufficiently small for both damping rates and \eqref{formula:C-M-423}, then $R_2$, $K$ large relative to $R_2$ and then $k$ large. Decrease the Gibbs cost as above. We obtain 
\dsp{C-M-428}{{\rm drift}\,\Phi_{\rm un}\le -a\Phi_{\rm un}+a/4096,\qquad
 a=\lambda_0/2\ \text{or}\ \beta,\qquad
 {\rm drift}\,\Phi_{\rm wt}\le C_{\rm num}.}
 These rates exclude the control in the linear differential. In the weighted test bound the second and third terms in the active decomposition by $C\lambda_0 X$ and use \eqref{formula:C-M-422}. Constants in terms vanishing as $n\to\infty$ may depend on all fixed choices. The same comparisons hold on a fixed larger cap for the row of Section~\ref{part-C-M-7}, by pairing its gradient with the actual noise, keeping the designated homogeneous drift on that row, and copying the small residuals from the actual row. For example $2\Re\langle Y_a\xi,E\xi\rangle/S^2\le 2\|Y_a\|\|E\|/S^2$ handles each unweighted residual. Both \eqref{formula:C-M-428} constants allow any sufficiently small fixed target in place of $1/4096$.

At an elapsed weight change let $T$ be the diagonal ratio of the new and old $L_a$. Outside the initial radius $R_0$, $T\le u I$ entrywise there with $u=1-p t_*/5$ for all large $M$. Indeed the polynomial logarithmic decrease has initial rate at least $p/4$, uniformly $p/4-O(p^2t_*)$ on the step, and the physical exponential rate decreases. Write $T=uT_1+(1-u)T_2$ with $T_1=\min(T/u,I)$ entrywise. Then $T_2$ is a contraction supported on the inner coordinates. Convexity, Hölder in the integral and the right contraction inequality give 
\dsp{C-M-429}{\Phi(Y_a L_a T/X)\le u\Phi(Y_a L_a/X)
                  +(1-u)(2e)^2\|Y_a\|^2/X^2 .}
 Here the argument in $\Phi$ denotes the normalized map. First take $p$ sufficiently large relative to the numerical drift, then $C_w$ large for this inner term and \eqref{formula:C-M-422}. Thus the weighted comparison also has a fixed positive damping with arbitrarily small stationary level. This calculation requires no differentiation of a moving right singular vector.

\section{From scalar tails to simultaneous wave bounds}\label{wave:bounds}
\subsection{Filtration, tails and the transfer from scalar tests}\label{part-C-M-6}
Let $\mathcal F$ contain the entrance data and the joint past of both matrices and all interventions. Start with the canonical Brownian coordinates, ordinary noises paused during pulse intervals. Continue unused coordinates independently after exit and set comparison integrands to zero there. Stop on approach to the first enlarged bound. A new list or basis enters only after its selection. At block start take measurable nets, for instance fixed Euclidean nets mapped by the current right matrix.

\textbf{Localization.} At block start retain a spare slope, e.g. $s_2>s_0$, on the physical right coordinates of the active columns from the previous update. Use the crude $e^{O_*(H)}$ physical bound on original columns through the provisional pulse count. In counting coordinates, with $P^\circ=R^{-*}P$, 
\dsp*{C-M-430}{z_b=\sum_l\sqrt{d_l}\,U_{bl}P^\circ_l .}
 For one mixed column with assigned center $j$, the coefficient from a cell at $l$ gains the spare physical decay in $\rho_{lj}$ by the old right conjugation. The row of $U$ gains the current regular exponential in $\rho_{bl}$ on that cell by Section~\ref{part-C-A-1}. Summing by packing with excess slope gives the packet-weighted tail past distance $R$ from $j$, of size $e^{O_*(H)}e^{-a_*R}$ per column with fixed $a_*>0$, both in second norm and pointwise. This holds through microstep freezing because the physical packet slope stays below both available physical rates. Original dual and waiting columns have the same bound by their cell supports. The unweighted auxiliary columns have support radius $O(M^5)$, allowing $e^{O_*(M^5)}$ instead. For local angular lists cut at $M^6$ at block start, the omitted weighted row norm at its output throughout the block is therefore $\le e^{-M^3}$, even in Hilbert--Schmidt norm and summing over all columns. A tuple chosen at another anchor, restricted to the local coordinates at this output, is a compression of the full local tuple. This proves the full-row usage in Sections~\ref{part-C-M-4}--\ref{part-C-M-5}, including the discrepancy between the large clock list and the growing angular list. For the auxiliary pair omission is unweighted. Compute with its basis localized at activation. Replacement by the exact basis at unweighted endpoints costs $O(e^{-M^3+O_*(H)})$ by the off-component Gram bound of Section~\ref{part-C-S-5}, negligible even after the tiny-floor normalization.

For a tested history or future grid let $o$ be its center. The diameter with the deterministic enlargement is $\le\operatorname{poly}(M)e^{3H/2}=o(B_{\rm tile})$, $B_{\rm tile}=e^{h_2M}$. The tiles meeting a $B_{\rm tile}$ neighborhood are near, at bounded multiplicity. For an innovation unit cell $i$ on another tile set $R=1+\rho_{io}\gtrsim B_{\rm tile}$. Use $o=a$ for an angular row. Outside radius $R/2$ all wave factors in Section~\ref{part-C-M-4} have tails $\le e^{-a_*'R}$ in second and pointwise norms. The exponential absorbs $e^{d_*M}$ from the joint metric, $e^{O_*(M^5)}$, powers of the volume and even the pair weight with logarithm $o(B_{\rm tile})$. In $W_Q$ each input center belongs to $Q$, hence this weight is bounded by the weight to that center. For an angular tuple the right factor is at most $e^{O_*(M^6)}$, negligible here.

The bare coefficient of a hard scalar test on $i$ is thus exponentially small in $R$ by \eqref{formula:C-M-397} or the unit innovation argument preceding \eqref{formula:C-M-418} with input restricted to $i$. For feedback split the joining labels at radius $R/2$. Inside, \eqref{formula:C-M-400} gains $C_* R^{-20}/n$ in $L^2$ standard deviation of $u^i$ and pointwise for $r^i$. The product paired with $u^i$ is bounded in $L^2$ by Section~\ref{part-C-M-4} after the subtraction \eqref{formula:C-M-413} for the real radial term. The product against $r^i$ has bounded $L^1$. In \eqref{formula:C-M-418} apply Cauchy--Schwarz against $W_Qz$. Outside, the wave tails suffice by the same inequalities. For a pointwise row, the bare coefficient in a unit innovation gains exponential decay by the regular outer row with excess slope. In \eqref{formula:C-M-425} cells with $\rho_{aJ}\le R/2$ gain the localized noise bound and the other cells have exponentially small $x$ by the denominator $w_{al}$ and the $M^6$ bound on input locations. The endpoint $r_a^i$ has \eqref{formula:C-M-400}. After pairing with either Gibbs gradient the scalar standard deviation on $i$ is $\le C_*R^{-10}/n$ in normalized units. The same bound holds for the vector trace standard deviation on a unit row input, using \eqref{formula:C-M-422} restricted to $i$ and the weighted regular trace row. Hilbert--Schmidt norm on the whole domain costs at most an additional $O(\sqrt n)$ in this distant estimate.

On the implemented law write the canonical ordinary driver as $\mathrm dW=\mathrm dB+\xi^{(1)}\,\mathrm ds$. Impose the tile-block action cap $C_{*,D} c M^2$ on partial actions. Cauchy--Schwarz in time and the tile cap even for each subcell bound total distant scalar control variation per block by $C_*\sqrt{c M^2}\, B_{\rm tile}^{-8}/n$. For a row Hilbert--Schmidt bound allow the factor $O(\sqrt n)$. Orthogonality gives bracket $\le C_*\Delta B_{\rm tile}^{-18}/n^2$ for the centered distant scalar primitive. At any fixed tolerance $b>0$ the maximal failure is bounded by 
\dsp{C-M-431}{2\exp\{-b^2 n^2 B_{\rm tile}^{18}/(C_*\Delta)\}.}
 The control estimates also work with the additional action in Section~\ref{part-C-M-7} cap. All Itô drifts were estimated over the entire noise.

\subsubsection*{Local coefficients and angular tests}
At setup take a tentative bound $r_0 M$ per enlarged history on input dimensions including copies for orientations and families by enlarging its fixed coefficient. Test all the already born right inputs \textbf{together} in the joint starting metric, and each needed left and right family, grid square and cell pair in its specified coordinates. Grids with bounded overlap suffice, with fixed-factor enlargements enclosing later selected histories and whole neighboring active components. Observation scales and times are polynomial in number and square sides at least a fixed multiple of the current length. A tile meets neighborhoods of at most $\operatorname{poly}(M) B_{\rm tile}^2$ grid boxes. Only occupied cells give tests, at most polynomially many pairs on each list. A complex unit sphere in dimension $r$ admits a net of radius $h$ with at most $(1+2/h)^{2r}$ elements by disjoint balls. Use products for bilinear tests. The total number of real signed hard scalar tests at a tile is at most 
\dsp{C-M-432}{\operatorname{poly}(M) B_{\rm tile}^2 e^{C_*r_0M}.}
 This holds \textbf{before} improving $r_0$. Microscopic angular tests have bounded multiplicity per label and total frozen mass $O_*(B_{\rm tile}^2)$ by volume.

Choose fixed tile tolerances $b$ sufficiently small for each full prefix tolerance after allowing the near multiplicity, signs, and real and imaginary parts. Use both signs. The canonical scalar martingale $m$ for one tile has bracket $\le C_*\Delta/n$ through the stops by Sections~\ref{part-C-M-4}--\ref{part-C-M-5}. Take $\theta_m>0$ and then a common $b_1>0$ so that 
\dsp*{C-M-433}{\theta_m b-C_*\theta_m^2\Delta/2>8k b_1 .}
 Take $2h_2+C_*r_0<b_1/2$, $3h_1<h_2$ and $r_0$ small enough also for $r_0M<\lfloor\zeta n\rfloor$ after bounded multiplicities. The bracket constants require only numerical enlarged caps. Upper bounds on the rank fraction improve small drift errors. No tolerance scales with the final choice of $r_0$. If a list already violates the setup cap, stop before that setup. The preceding repair's proposed rank is estimated from the \textbf{preceding} data and action.

In the joint Sections~\ref{part-C-L-3}--\ref{part-C-L-5} density add $e^{-2b_1M}\exp(\theta_m n m-\theta_m^2 n^2[m]/2)$ for each hard test, multiplying the analogous angular term also by its frozen $d_a$. Hold a term fixed from its first crossing and stop the tile sum $S_i$ at one. Its initial value is $\le e^{-b_1M}/2$ after any needed common reduction for regular tests. The product of $(1-S_i)/(1-S_i(0))$ is a bounded martingale at finite volume by orthogonality even with shared predictable coefficients. Concatenate conditionally at the next block. Localize away from zero and at action limits. On the adopted law reaching zero likelihood has probability zero, yielding the innovation decomposition above and unchanged centered pulse drivers. A hard crossing alone costs at least $e^{6b_1M}$, so is excluded almost surely. An angular crossing fixes a contribution $\ge d_a e^{6b_1M}$ through the remaining block, giving the cumulative flag mass bound after the within-block measure comparison. Before the first near flag the angular primitive is bounded by the sum of the near tolerances plus the error of \eqref{formula:C-M-431}. After a flag the interior and trigger tests continue. These near bounds are on canonical integrals \textbf{with} the adopted drift, because the same path is evaluated after the measure change.

For the action input use \eqref{formula:C-L-102}
with $t_i=\mathbf1_{\{i\in I\}}$. Here
$\log L_i=\int\xi_i^{(1)}\,\mathrm dB_i+X_i/2\le e^{-b_1M}$
and $X_i=\int|\xi_i^{(1)}|^2$. Thus
$\mathbf E\exp(\sum_I X_i/8)\le\exp(|I|e^{-b_1M}/2)$,
including partial actions at an exit. For individual tiles and the fixed-label near time unions the list lengths are polynomial or at most $\operatorname{poly}(M)e^{3H}$ with $3h_1<b_1/2$. Markov's inequality at $C_{*,D}cM^2$ and the union in Section~\ref{part-C-J-4} give the action caps except with probability at most $e^{-D c M^2}$ with increased exponent before the union. Birth rank and marked-block sums additionally require the entrance and intervention inputs in Section~\ref{part-C-J-5}.

\subsection{From scalar tests to row bounds}\label{wave:row}
For a Hermitian matrix the quadratic maximum on a net of radius $h<1/4$ controls its norm with factor $(1-2h)^{-1}$ by subtracting the nearest unit vector on each side. The same proof on a product net controls a rectangular bilinear form. Use real and imaginary parts and decrease tolerances by the corresponding factors. Deterministic drift errors $C_*\Delta/n$ are negligible. Apply this to the \textbf{sum} of the ordinary increments at a prefix in the original fixed coordinates. This proves \eqref{formula:C-M-391}--\eqref{formula:C-M-392} and the two Gram increments. Passing to any later subspace now evaluates a proved matrix inequality, including on adaptive combinations with very small physical image.

For a square test take the mesh $\Delta/100$. Up to the first possible enlarged crossing take the sum of sparse positive errors in the squared test $\le\Delta Y^2/100$ uniformly on unit inputs, as supplied by the sparse estimate. The maximum ordinary martingale cost for a difference of prefixes is $2\Delta Y^2/100$. If a net input stayed above $3Y/4$ from block start to elapsed time $v$ its square is at most $(1-v)Y^2+3\Delta Y^2/100$. Otherwise start from its last upcrossing, bounding the jump excess by the same jump sum. This gives $9Y^2/16+3\Delta Y^2/100$. These comparisons follow by limits of intervals of strict excess and need no optional sampling at a last crossing. The factor $(1-\Delta/100)^{-2}$ from the operator norm net improves the $2Y$ interior stop and gives squared bound $\le(1-\Delta/2)Y^2$ before nonsparse operations at a full end. This leaves room for end errors, right update and a new orthogonal summand. On each physical future square the eligible space of centers is tested now, before coalescence. A current cell fits in a tested square of comparable side, giving the cell column estimate by a single geometric factor.

\hypertarget{row-interior}{\textbf{Interior row bound.}} Start each microstep with the actual tuple and frozen weights. On a unit input in cap units let $N_*$ be the centered vector martingale from \eqref{formula:C-M-398} using $B$. Its trace bracket rate is $\le C_*$ and covariance operator rate $\le C_*/n$ by \eqref{formula:C-M-422}--\eqref{formula:C-M-425}. Apply \eqref{step:crossing} at $x=e_*/8$. For all large $M$ the crossing probability is at most $2\exp(-c_* e_*^2 n/t_*)$. The deterministic drift costs $O_*(t_*)$. The near controlled change in operator norm is bounded by $C_*\sqrt{cM^2t_*/n}$ by the Hilbert--Schmidt derivative and tile caps. The distant control is negligible by the preceding split. Taking $c$ sufficiently small, and using a fixed-radius net on the current padded sphere, proves operator oscillation $\le e_*$ in both cap units on the entire microstep. The result applies to the full clock tuple at its label by the omission estimate and applies also after a flag. There are at most $N^C\operatorname{poly}(M)$ label and step choices and an additional net cost $e^{C r_*}$. Since $n/t_*\ge M^2/k$, the union costs at most $e^{-D cM^2}$ for small $c$ and large $M$. Equation \eqref{formula:C-M-431} pays even the additional hard nets in \eqref{formula:C-M-432}. These estimates are conditional at actual starts or use martingales stopped before the next decision. They do not condition on success of a future intervention.

\subsection{Trigger and comparison with the near forcing removed}\label{part-C-M-7}
Use unweighted and weighted potentials separately on the same row. The unweighted inequality \eqref{formula:C-M-428} has a deterministic integrating factor. In the weighted comparison integrate the bounded positive drift on the step and apply \eqref{formula:C-M-429}. Take $p$ large enough and the inner fraction small enough that the weighted endpoint inequality has positive fixed damping rate, say $p/6$, and stationary comparison level $<1/2048$. Decrease the unweighted rate slightly if needed for additional errors. In either comparison, if a primitive on an entire block costs at most $\epsilon_{\rm ang}$, its cost at a later check is at most $2\epsilon_{\rm ang}$ by summation by parts, since the intervening damping factors are deterministic contractions. The same statement holds for the continuous integrating factors. There is no charge of this tolerance at every check.

For a retained update $R_*$ obeying Section~\ref{part-C-S-6} the cost on either potential is $C_{\rm num}\varepsilon\Delta$ on the enlarged caps. Factor out $1+\varepsilon\Delta$ and use right contraction. For either orientation, at a pulse act by the common contraction $S_a^{\rm p}$ on the left and charge the scalar error $C_* r_a/n$ and the negligible sparse error. The squared tests are Lipschitz in normalized operator norm on the enlarged caps. An additive retained error or joint insertion of cap-relative norm $v$ therefore costs $O_*(v)$. A new orthogonal summand can be introduced in the padded coordinate space. Unitary relabeling there costs nothing. For the weighted transfer the right contraction tested is $L_-^{-1} R_* L_+$ on the retained coordinates, so no commutation with old singular directions is used.

Use barrier $1/3$, triggers $1/3+\nu$ at interior checks and $1/3-\nu$ at block end, with $0<\nu$ below one tenth of the per-block inward margin of the relevant comparison. Decrease the sum of the primitive and additive errors in a block below $\nu/10$, using the provisional pulse fraction. At a block end take the update and new insertion cost below $\nu/2$ as well. The active update size is compared with $\lambda_0\Delta$, the discounted one with $\beta\Delta$. Before a near flag, \eqref{formula:C-M-428}--\eqref{formula:C-M-429} and the preceding bound from the block start exclude crossing either trigger. Use the pre-pulse data \textbf{after clearing}, counting the clearing among the sparse errors. Thus a label with any triggered map belongs to the already flagged set. For that map include the left singular directions exceeding $1/\sqrt8$ in cap units for both tests, and combine all selections with the other prescribed directions. On the complement the output norm is at most $1/\sqrt8$. On the selected span it is reduced by $s_{\rm pulse}$ times the enlarged cap. The squared sum, even with the provisional scalar cost, lies strictly below $1/3-\nu$ for sufficiently small $s_{\rm pulse}$. Unselected maps improve up to the same scalar and sparse errors. Newly born maps start from their actual small input bound at a boundary, testing them only in the next block. The fixed spherical error controls the actual norm with slack at each check and the microstep oscillation keeps the enlarged caps until the next one. This last argument handles a flagged label even when control of its angular primitive has stopped.

\textbf{Second law.} For a fixed label let $\mathcal E$ be the
proposed first excess on valid preceding prefixes. If its first-law
probability satisfies $p_{\mathcal E}\ge e^{-D' cM^2}$, condition
on $\mathcal E$. With $L$ the density process and $g$ its coefficient
on ordinary innovations, \eqref{both:entropy} gives
\dsp*{C-M-434}{\tfrac12\mathbf E_1\int_{L_->0}|g|^2/L_-\,\mathrm ds
       \le \log(1/p_{\mathcal E}).}
Apply the stopping rule in Section~\ref{part-C-L-11} to
$\xi^{(2)}=g/L_-$ on $L_->0$. The expected extra action is at most
$2D'cM^2$ and the stop at $16D'cM^2$ costs at most $1/8$.
The combined near action at this label over the whole path is now $\le C_{*,D'} c M^2$ by Section~\ref{part-C-M-6} on the event. The distant control estimates still apply. No assertion on centered pulse drivers after this change is needed.

Partition into deterministic target intervals of length between one and $1+2\Delta$ on block boundaries, allowing a shorter last interval. Add a fixed lookback of length $S_{\rm past}$ rounded to blocks and truncated at zero. On one such window let $Y$ be an auxiliary comparison row, initialized as the actual row. Use the same actual noise coefficients with the new centered innovations. Copy all actual ordinary increments except the combined near control, making just the following homogeneous replacements.

\begin{itemize}
\item
For an active row use $-\lambda_0 Y/2$ and copy the residual from Section~\ref{part-C-M-5} evaluated on the actual row.

\item
For discounted rows use $-(\beta I+\lambda_0 D_a^f/2)Y$. Copy the other terms from the actual row.

\item
The weighted comparison is exactly $Y L_a$ at the current frozen weight. At a pulse apply $S_a^{\rm p}$ on the left and copy the remaining actual additive change including its scalar part. Apply the same retained right transfer and copy the actual retained additive error. Give new coordinates zero comparison value. This includes a full replacement at an epoch change.

\end{itemize}
The comparison need not be a resolvent. At its fixed enlarged stops \eqref{formula:C-M-428} holds for it by the gradient argument there. The far part of the combined control is negligible. At this fixed label a centered potential primitive on the window has bracket $\le C_{*,S_{\rm past}}/n$. Its failure at any prescribed fixed threshold $b'$ is at most $2e^{-b'^2 n/C_{*,S_{\rm past}}}$ before stops. There are polynomially many windows. For the weighted test at intermediate times use the endpoint recurrence up to the previous check and add $C_{\rm num} t_*$ and the primitive change on the remaining part. The same argument with its continuous integrating factor works for the unweighted test. This improves the enlarged comparison caps. Retained right inflation can be absorbed geometrically, choosing its potential cost less than $(1-e^{-a'\Delta})/4096$ at the comparison rate $a'$ of that family. Scalar pulse costs sum to arbitrarily little under the provisional rank fraction. The sum of fixed end errors over one window is arbitrarily small by taking $v$ sufficiently small after $S_{\rm past}$. Choose the lookback so that the entering contribution is at most $1/512$ on the target. Truncated windows starting at initialization use the same bound from the initial margin. With sufficiently small remaining tolerances, the spherical comparison gives 
\dsp{C-M-435}{\|Y\|\le S/\sqrt{32},\qquad \|Y L_a\|\le X/\sqrt{32}}
 throughout the target, with the unweighted assertion alone for the auxiliary pair. Thus the exceptional probability on the second law, before extra-action exit, is $o(1)$ at that label. This assertion covers the last pre-pulse data even when no further pulse is performed.

Let $D_Z=Z^{\rm w}_a-Y$. Sum its two squared Hilbert--Schmidt norms in cap units (one for auxiliary rows) over families. Homogeneous terms are nonincreasing. Combined near forcing over a window has total norm $V_0\le C_*\sqrt{E_{\rm win}/n}$ by Section~\ref{part-C-M-5} and Cauchy--Schwarz, with $E_{\rm win}$ its combined squared action. Weight drops contract. Divide the energy by the running product of squared retained inflations, bounded by a fixed constant on the window. A new orthogonal summand of dimension $j$ adds at most $Cj$ with no cross term. A pulse removes $(1-s_{\rm pulse}^2)$ times the squared projected norm in each test. If $R$ denotes the supremum of the square root of the divided energy and $J$ the total added dimension, then $R^2$ and also all divided removals together are bounded above by $2R V_0+CJ$. Consequently the removals cost $O_*(E_{\rm win}/n+J)$ in original units. Each singular direction selected in one list has difference adjoint norm at least $1/\sqrt8-1/\sqrt{32}$ in its units by \eqref{formula:C-M-435}. Within that list the selected vectors are orthogonal. The sum of removals therefore dominates a fixed multiple of the dimension of the union of packet selections, even in a larger common projection. The last removal may be computed virtually from a proposed span.

The windows have bounded overlap. Each coordinate is charged on first local entry, and again at a replacement, at bounded multiplicity by monotonicity of physical cutoffs in a phase. A center with right mixing keeps its assigned position. The time-union list in Section~\ref{part-C-J-5} gives $\sum J\le C_* c M$. Thus the whole proposed packet rank at a label is $\le C_{*,D'} cM$ on a set of conditional probability at least $7/8-o(1)$. This contradicts a putative larger first packet excess. For a combined proposed excess one uses this same comparison together with the regular estimates on the same second law, as in Section~\ref{p:C-K}. The new centered probabilities here require only polynomial unions at a fixed label. Returning to the first law costs $e^{-D'cM^2}$ per label by contradiction, so choose $D'$ large for the label union. This argument counts no dimension merely for remaining active over time.

\subsection{Internal stops and discrete corrections}\label{part-C-M-8}
The following are the precise discrete interfaces for the continuous estimates. They are proved separately in Sections~\ref{part-C-S-3}--\ref{part-C-S-9} given the regular operations. They are needed at each intervention only after reaching its incoming state.

\begin{enumerate}
\item
At a clearing or pulse in the old exterior legs require the two directional second bounds on $R_-(G_+-G_-)R_-^*$ of size $e^{-\delta M/100}$ with regular spare slope. Multiplication on the two sides by $R_-^{-*}P_1,R_-^{-*}P_2$ gives the \textbf{exact} compression difference. Use $\|H_-^{-1/2}\|\le e^{d_*M}$, the physical bounds of Section~\ref{part-C-M-6} and the extra slope. After cell summation the absolute error in the normalized tests is at most 
\dsp*{C-M-436}{\operatorname{poly}(M)e^{2d_*M+C_*H-\delta M/100}
                        \le e^{-\delta M/200}.}
 In the auxiliary case use only the unweighted norm. This exact identity gives both directions of the Gram inequality. For the square norm the principal factor in counting coordinates is contractive. The ordinary pointwise row in density units has principal factor $S_a^{\rm p}/\sqrt{\alpha_a}$ with $1-\alpha_a=O(r_a/n)$, hence the stated cost in Section~\ref{part-C-M-7}. Apply these estimates only on admitted operations. Polynomially many sparse errors remain negligible.

\item
On this basis the first internal joint Gram crossing in Section~\ref{part-C-M-4} is excluded, since for every prefix before the end repair 
\dsp*{C-M-437}{(1-2\epsilon\Delta)H_-\preceq B_s(P)+\eta_*^2I
                                 \preceq (1+2\epsilon\Delta)H_- .}
 The proof uses the stopped net estimate at the attempted crossing. Likewise the additive Gram test on active and discounted inputs improves their provisional numerical second bound on the block, starting at squared norm $\le1+o(1)$. For a frozen list the total change is at most $2\epsilon\Delta$. Off-component terms are negligible after partition at distance $M^4$ at the phase end since the regular waves have excess spatial decay and each explored component fits a tested box. This supplies the unweighted operator cap on a union without a repeated covering constant. The auxiliary second bound also follows by applying the first estimate repeatedly to the initial Gram and the discount reserve of Section~\ref{part-C-S-7}. The ordinary estimates in \eqref{formula:C-M-391} and \eqref{formula:C-M-392} never assumed bounds on a mixed primitive. The square and angular crossings have already been excluded up to their own pending end operations in Sections~\ref{part-C-M-6}--\ref{part-C-M-7}.

\item
At a block-end repair, for the joint right norm $N_l(u)^2=\|Z_l^+(P)u\|_2^2+\eta_*^2\|u\|^2$, use the deterministic wave transfer and reverse transfer of Section~\ref{part-C-S-5}, with multiplier $\exp(\beta\Delta/4+C_* a_l+o(M^{-3}))$, where $a_l=0$ off marked lists and otherwise one plus the enlarged local sum of squared costs. For the mixed jump use the pre-repair left wave against the new right wave with the intervening multiplier from the inverse identity, as in Section~\ref{part-C-S-5}. It costs $C_*\exp(C_*a_l)N_+(u)$ on the scaled left tests. This separate input is an instantaneous algebraic estimate on the proposed repair. On spatially tested families the absolute Gram, pair, square-norm and pointwise errors can be taken arbitrarily small by the augmented pre-repair stack. Take these errors and $\epsilon$ sufficiently small for the prescribed margins, in particular $\epsilon\ll\beta$. Then \eqref{formula:C-M-391} and the joint two-sided estimate give, for the full nonbirth transition, 
\dsp{C-M-438}{e^{-g_l}N_+(u)\le N_-(u)\le e^{g_l}N_+(u),\qquad
       \|Q^*(G_+-G_-)Pu\|\le C_* e^{g_l}N_+(u),\qquad
       g_l\le\beta\Delta+C_*a_l+o(M^{-3}).}
 These are Section~\ref{part-C-S-5} with the frozen discounts on the left. The extra scalar retuning before a return costs one bounded factor, after the unshifted tests have been proved. The list estimate in Section~\ref{part-C-J-5} yields $\sum g_l\le C\beta H+C_*cM+O_*(1)$ on a history. Only the second line of the comparison in Section~\ref{part-C-S-5} has a fixed prefactor. No such prefactor occurs in a recurring radial comparison.

\item
At the same boundary combine \eqref{formula:C-M-392} with the algebraic pair error in \eqref{formula:C-S-505}. Schur summation at the smaller slope $s_{13}$ gives \eqref{formula:C-S-510}. At either signed weight its cell kernel after conjugation is bounded by $C_*\epsilon\Delta e^{-a_*\rho_{ij}}$, allowing a smaller $a_*>0$ for any fixed polynomial. Apply both signs to take the imaginary part. The old weighted Gram at the later length uses the previous square bound with $s_{13}e^{-\Delta/2}<s_0$. Thus the coefficient of the $\mu\Delta$ floor expansion in Section~\ref{part-C-S-6} uses $Y$ and geometry, independently of large $K,k$. The bounds \eqref{formula:C-S-512} control the retained coordinates. They restore the incoming angular and square margins, and the crude right bound for the \textbf{next} block. The damped active margin absorbs a fixed multiple of $\mu\Delta$ below a sufficiently small fraction of $\lambda_0\Delta$. The lower optical comparison uses the other sign of the floor and has no such cost. The discounted families have no right expansion.

\item
Treat all simultaneous births as one fresh horizontal summand. Use the thin factors of Section~\ref{part-C-S-5} after repair, including all required old discounted minus rows there, and the birth discounts covering the square root of the number of simultaneous sources in every applicable box. The frozen discounted squared Gram tolerance including repair may be made $\le\beta\Delta/4$ and the total new squared injection $\le\beta\Delta/4$. Hence the new squared cap is at most $e^{-2\beta\Delta}(1+\beta\Delta/4)+\beta\Delta/4<1$. The square and row injections are taken below their remaining margins. There is no stochastic estimate on the birth block for a column chosen at its end. In $T_{AB}$ at the instant of a waiting birth its column is paired against the then active minus wave with $R_{\rm birth}^{-*}P_{\rm new}$ on the birth cell, and conversely for $T_{BA}$. This uses the physical cap $\operatorname{poly}(M)e^{5\gamma M}$ \textbf{at birth} and the row with its pre-reset spare slope, or the auxiliary second bound in unweighted units. Its later increments are covered by \eqref{formula:C-M-391}--\eqref{formula:C-M-392}. If a return is next at the same boundary, these instantaneous data already enter the waiting list. For the next activation the renewed auxiliary and weighted entry bounds of Sections~\ref{part-C-S-7}--\ref{part-C-S-9} are needed, after the simultaneous return and its scalar comparison. Only the auxiliary mixed test is multiplied back by $M^8$ in single sums, whose total polynomial cost has logarithm $o(M)$. The renewed denominator does not use that factor at each birth.

\end{enumerate}
In particular \eqref{formula:C-M-438} and Section~\ref{part-C-S-5} use no probabilistic assumption about future persistence of a Gram, a mixed bound, a selected subspace or a later successful return. The estimates are simultaneous first-exit implications. Their application to the native ensemble still needs the regular competing estimates, the entrance, the root continuation and likelihood including the intervention laws, the deterministic interfaces in Sections~\ref{part-C-S-3}--\ref{part-C-S-9} just listed, and the joint rank, temporal and return estimates on that same calendar. This component makes no spectral conclusion on its own.

\section{Conditioning and the optical coefficients}\label{p:C-K}
\hypertarget{chap-C-K}{}
The optical bounds include the last proposed contraction, even when it has yet to be authorized by the cumulative rank comparison.

\subsection{Assumptions for the optical bounds}\label{part-C-K-1}
Let $\mathbb Q$ be the first likelihood law of Sections~\ref{part-C-L-3}--\ref{part-C-L-5} and Section~\ref{part-C-K-3} on the whole stopped calendar, extended by unused innovations after exit. Write $n=M/k$, $n_a=n+O(1)$, $\tau=\operatorname{Tr}/n$, $d_a=khy_a^2$, $T\le C+cM^2$, $k$ fixed sufficiently large, $M=o(\log V)$, $\log V\le cM^2$. A prefix includes the ordinary intervals, their left limits at the grid, and the successive states after clearing, choosing the pulse, applying it, repairing, updating the right basis, returning and activating, in Sections~\ref{part-C-J-4}--\ref{part-C-J-5} order. A pulse is one transition for these guards. Internal calculations in the frozen pulse frame require their own estimates and do not run the differential equations below. All probability statements are for failure \textbf{while the indicated prior inputs hold}. There is no requirement for those inputs to continue after this prefix.

At label $a$, let $r_a$ at a check be the dimension of the span selected in Section~\ref{part-C-K-7}, $P_a$ the orthogonal projection onto that span, and $S_a=I-(1-s_{\rm p})P_a$ with one fixed $0<s_{\rm p}<1$. Write $R_a(t)$ for the sum of these ranks through the prefix, including a proposed last choice if it is being tested. Write $J_a^{\rm add}$ for the sum of local angular input dimensions added in Section~\ref{part-C-K-2}, $J_a^{\rm sw}$ for the total active dimensions removed or added in the lower comparison, counting both orientations. These $J$'s are counts, distinct from the reserve frame $J_a$. Define 
\dsp*{C-K-439}{A_a=\Im U_{aa},\quad X_a=\tau A_a^2,\quad x_a=n/n_a,\quad
 S=K/\sqrt k,\quad B_a=S^{-1}[\,Z_a^+,Z_a^-\,],\qquad
 D_a=B_aB_a^*(t_0 I+B_aB_a^*)^{-1}.}
 Here $Z^\pm$ are active normalized waves in a full fixed list, $t_0>0$ is a fixed regularization, and the clock uses the value $D_a^f$ frozen at microstep start. The symbols $B_a,D_a$ here are unrelated to the reserve and the scalar transition. With $f_a=\tau(A_aD_a^f)$ set 
\dsp*{C-K-440}{F_a=\kappa(A_a-X_aI)+\lambda_0(D_a^f-f_aI),\qquad
 \dot J_a=-F_aJ_a/2.}

For each fixed $D_{\rm fail}>0$ and sufficiently small fixed $c>0$, simultaneously at all labels and prefixes except for an event of $\mathbb Q$-probability at most $\exp(-D_{\rm fail} c M^2)$, the following stopped conclusions hold with constants independent of $c,M,V$. 
\dsp{C-K-441}{\#\{\lambda(A_a)<1-\eta\}
 \le r_{\rm in}(a)+2R_a(t)+J_a^{\rm sw}(t)
                  +\operatorname{rank} B_a(t)+C_{*,D_{\rm fail}}cM,}
 
\dsp{C-K-442}{(1+X_a)^2/4 \le 1+\alpha/16,\qquad
 R_a(t)\le C_{*,D_{\rm fail}}(cM+J_a^{\rm add}(t))
       \le C'_{*,D_{\rm fail}}cM .}
 Here $r_{\rm in}$ counts initial eigenvalues below $1-\eta/2$. In \eqref{formula:C-K-441} count performed pulses only. At the attempted selection in \eqref{formula:C-K-442} no post-pulse estimate is required for that choice. The regular and external angular barriers propagate, every trigger is covered by a flag, and the proposed combined rank fits any sufficiently small fixed provisional fraction of $n$ once $c$ is small enough. We prove \eqref{formula:C-K-441} before using the improved $X$ for \eqref{formula:C-K-442}. In \eqref{formula:C-K-441} a full restatement with $C_{*,D_{\rm fail}}cM$ replacing all rank terms follows after \eqref{formula:C-K-442} and the list budgets, for $r_{\rm in}=0$.

\textbf{Inputs up to the common enlarged stops.}

\begin{itemize}
\item
The ordinary root and centered reserve covariance of Sections~\ref{part-C-J-2}--\ref{part-C-J-5} exist on their open domain. Under $\mathbb Q$ the canonical ordinary noise is $dW=dW^{(1)}+u^{(1)}ds$, with Brownian innovation $W^{(1)}$ in the joint filtration. The pathwise Sections~\ref{part-C-L-3}--\ref{part-C-L-5} near tests include both signs of every actual angular scalar used below at a fixed tolerance $b$ on each near tile, flagged on first crossing with the cumulative flag mass budget. The ordinary squared actions on the near tiles of each fixed label over all time, and on any one tile-block, are at most $C_{*,D_{\rm fail}}cM^2$. These are first-law and deterministic-list inputs. The second conditioning is proved in Section~\ref{part-C-K-3}.

\item
Use the volume and planar packing bounds, \eqref{spa:forms} for site cutoffs and \eqref{spa:compact} at the finitely many tolerances in Section~\ref{part-C-K-6}, $\|\mathcal Q\|_{2\to2}\le q_0<1$, and Section~\ref{part-C-P-1} on each unit cell in both orientations. Use the enlarged actual directional caps of Section~\ref{part-C-K-4}, $0\preceq A\preceq(1+\alpha)I$, $\tau A=1$, $\|F\|\le\theta$, and the provisional pulse and dimension fractions. No enhanced bound on $X$ is required in the coefficients of the lower comparison. The stochastic feedback estimates used here are proved below from these inputs.

\item
Each local wave family has a bounded operator norm into $L^2(d)$, independent of large $k$. Its row bounds, at each output, are the enlarged caps in Section~\ref{part-C-K-4}. The same bounds hold for the tuple tested at another output by dropping omitted centers with a negligible error. The input is fixed in physical and right coordinates within an ordinary block apart from the specified scalar discounts. Take the geometry, omitted-center bounds, activation, joint small insertion, right metric and repair estimates specified in Section~\ref{part-C-K-2}. These are substantive external inputs, including for active, waiting, dual and unweighted auxiliary inputs. We do not infer them from a bound on the rank alone.

\item
Use the actual clearing, pulse, repair and return estimates stated in Section~\ref{part-C-K-2}. Initial normalized regular and packet powers can be taken below $1/512$, $A(0)\preceq (1+\alpha/16)I$ and $r_{\rm in}/n$ sufficiently small. The initial full weighted remote norm must be small. These are entrance requirements. The estimates of this proof do not require any fourth moment of a shadow or any accepted outcome on the rest of the path.

\end{itemize}
These inputs may themselves be stopped at the first failure of
the estimates proved here. The order of application is given in
Sections~\ref{part-C-J-6}--\ref{joint:mom} and the stops are
removed in Sections~\ref{part-C-J-7}--\ref{joint:terminal}.

\subsection{Lists and one-step estimates}\label{part-C-K-2}
Take blocks of fixed length $0<\Delta<1/4$, $m=\lceil M\Delta\rceil$, $t_*=\Delta/m$. All angular weights are frozen during a microstep, then decreased at its end. Distances scale by $e^{-t_*/2}$. The exponential slopes can grow at rate at most $1/16$ in logarithmic units within a block and have only downward jumps. In particular the multipliers at fixed physical endpoints decrease. Each change below can be split into a finite ordered sequence at the same time. Measure estimates concern ratios on the same physical labels.

\begin{enumerate}
\item
The clock and \eqref{formula:C-K-441} use complete active components fixed throughout an active epoch, containing all components meeting the polynomial enlargement at the return scale. Angular rows can use the growing list of centers at scaled distance $\le M^6$ at block start. Assign centers permanently under right mixing. Use the two lists with omitted tail $\le e^{-M^3}$ in the appropriate row norms, also at all relevant outputs and after weighting when needed. An estimate $e^{O_*(M^5)-c_*M^6}$ suffices at the cutoff, including a fixed change of distance by one block. Thus a full-list row differs from its local restriction by a negligible amount at its anchor. At other outputs one uses their local caps and omission estimates. The lists used in the lower comparison need only unweighted estimates. The active, waiting, dual and auxiliary families can be separate maps with a bounded number of orientations. Represent each angular input on a fixed $\lfloor\zeta n\rfloor$ dimensional space by adjoining zero columns.

\item
A birth center first entering an angular list is charged in full in $J_a^{\rm add}$. Upon replacement of coordinates in a new epoch charge the entire incoming family, including any reintroduced coordinates. A removed family has zero outgoing transfer. Charge both incoming and outgoing full clock lists in $J_a^{\rm sw}$. Each center enters once per phase by monotonicity of the physical radius. There are at most a fixed number of phases and families. The time-union list in Section~\ref{part-C-J-5} for this anchor includes each component meeting the enlarged ball, using its full diameter $O(M^{14})$ at the end length. Indeed the first exploration exceeding the rank budget would still fit in that enlargement by the $M^{12}$ connection threshold and $O(M)$ steps. The relevant births lie in the tube of length at most $3H+O(1)$, $H=h_1M+O(1)$, with polynomial radial enlargement. Thus, through the tested prefix, $J_a^{\rm add}+J_a^{\rm sw}+\sup_s\operatorname{rank}B_a(s)\le C_{*,D_{\rm fail}}cM$. In this argument each tile-block contributes its total allowed births once on the time-union list, before the bounded multiplicity of phases. Ordinary changes within a full component are never counted as births.

\item
At a retained full-component coordinate update let $S_t^{\rm in}$ normalize the full Gram $G_t^{\rm in}=G_t^{\rm wave}+\eta_t^2 I$, with $\eta_{t+\Delta}=e^{-\mu\Delta}\eta_t$. In Section~\ref{part-C-S-6} the transfer $R$ satisfies 
\dsp*{C-K-443}{(RR^*)^{-1}= I+E-(1-e^{-2\mu\Delta})\,\eta_t^2(S_t^{\rm in})^* S_t^{\rm in},
 \qquad E=(S_t^{\rm in})^*(G_{t+\Delta}^{\rm wave}-G_t^{\rm wave})S_t^{\rm in}.}
 Here $R$ is the positive inverse square root, also allowing a subsequent unitary on the right for the unweighted identity. Given $\|E\|\le\epsilon'\Delta$ from the mixed Gram tests, inversion gives $RR^*\succeq(1+\epsilon'\Delta)^{-1}I$. No $\mu$ loss occurs in this lower bound. It can fail on a compression. On angular rows require the upper bounds in Section~\ref{part-C-S-6} 
\dsp{C-K-444}{\|R\|,\ \|L_-^{-1}RL_+\|\le1+\varepsilon\Delta}
 with $L_\pm$ the corresponding diagonal center weights including the slope drop. Use $\varepsilon\le C_{\rm geom}(\mu+\epsilon')$ on active rows, with $C_{\rm geom}$ fixed before $K,k$, and a sufficiently small separate $\varepsilon$ on discounted rows. Both upper bounds pass to the old and retained new coordinates because the restrictions commute with the diagonal weights. The omitted old rows contribute at most their small norms times $1+\varepsilon\Delta$. A genuinely new column always occupies an orthogonal summand of the new domain and has zero retained transfer.

\item
In the directional $L^2$ norm at the new weight, the optical operator norm, both cap-normalized wave norms when used, and relative measure ratios, the clearings and pulse remainders cost at most $e^{-\delta M/200}$, allowing fixed factors. The principal pulse is 
\dsp{C-K-445}{\begin{gathered}\alpha_a=\tau(S_a^2 A_a),\qquad
 0\le1-\alpha_a\le (1+\alpha)r_a/n,\qquad
 d_b^+=\alpha_b^2d_b,\\
 Y_a^+=[S_b/\sqrt{\alpha_b}]Y_a S_a/\sqrt{\alpha_a},\quad
 A_a^+=S_aA_a S_a/\alpha_a,\quad Z_a^+=S_a Z_a/\sqrt{\alpha_a}.\end{gathered}}
 Superscript $+$ in this display means after the pulse. It applies to both orientations. Use the corresponding bounds for complete active rows after the negligible tail. At end repairs and insertions the sum of errors on retained objects in one block is at most $v$ in these units, and the entire new row inserted has norm $\le v$ in cap units. Use both old and new full-list caps for \eqref{formula:C-K-441}. A return replaces the entire affected active list, and may cost $C_1/\sqrt k+C_*c$ in regular column norms and $C_1/k+C_*c$ in optical norm, with $C_1$ fixed before large $k$. Its scalar measure changes are small as well. Within any fixed length window only a bounded number of returns occur. If the column comparison uses the isometric measure identification, passing to literal differences costs the same order by the ratio bound. These hypotheses refer to actual changes, before extrapolating to the shadows. The full operator bound on the change of a regular column is needed even for a test that compares only a scalar power.

\end{enumerate}
\subsection{A single failure tilt for a fixed label}\label{part-C-K-3}
Let $\mathcal E$ be a measurable event of first failure at this label through any allowable prefix, intersected with the necessary input and prior-operation estimates only up to that prefix. Test \eqref{formula:C-K-441} and \eqref{formula:C-K-442} separately. If $\mathbb Q(\mathcal E)=p\ge e^{-D'cM^2}$ put $\mathbb Q_{\mathcal E}=\mathbb Q(\cdot\mid\mathcal E)$. Write $L_t=\mathbb E_{\mathbb Q}[\mathbf1_{\mathcal E}/p\mid\mathcal F_t]$ and let $g$ be the coefficient of $dW^{(1)}$ in its orthogonal martingale decomposition. Apply
\eqref{both:entropy}, retaining the initial entropy and allowing
continuous or jump terms orthogonal to $W^{(1)}$.
\dsp*{C-K-446}{\frac12\mathbb E_{\mathbb Q}\int_{L_->0}\frac{|g|^2}{L_-}\,ds
 \le \log(1/p)-\mathbb E_{\mathbb Q}[L_0\log L_0]\le D'cM^2.}
As in Section~\ref{part-C-L-11}, put $u^{(2)}=g/L_-$ on
$L_->0$ and zero otherwise. Thus
$\mathbb E_{\mathbb Q_{\mathcal E}}\int|u^{(2)}|^2\le2D'cM^2$ and
$W^{(2)}=W^{(1)}-\int u^{(2)}ds$ is Brownian on the ordinary clock
with the pulse history revealed as prescribed. This gives no
independence from future choices.

Stop the additional action at $16D'cM^2$ on the entire calendar. The conditional probability of hitting this stop is at most $1/8$. For this anchor take the bounded number of near tiles meeting its radius $e^{h_2M}$ ball in each block. Define 
\dsp{C-K-447}{\xi=u^{(1)}+u^{(2)},\qquad E_I=\int_I|\xi_{\rm near}|^2ds,\qquad
 E_{[0,T]}\le (2C_{*,D_{\rm fail}}+32D')cM^2 .}
 Here and below all first-law actions and integrands are truncated at the prefix under examination. After a stop extend them by zero. The same bound applies to each individual far tile-block, hence to a constituent innovation cell. The equality of the ordinary stochastic equations with $dW=dW^{(2)}+\xi ds$ holds up to all these stops by absolute continuity and the semimartingale substitution rule. In calculations under this law only $W^{(2)}$ is centered. In particular pulses are used via \eqref{formula:C-K-445}, a precondition along this event, irrespective of their extra drift. A first proposed excessive pulse need never be generated. A centered scalar martingale of bracket $\le C_*/n$ over a bounded window has maximum above a prescribed $b_0>0$ with probability at most $2e^{-b_0^2 n/(2C_*)}$. Polynomially many such comparisons succeed together at this single label with conditional probability $1-o(1)$. A spherical \textbf{net} at the label will be used only where the coefficient of $1/n$ is arbitrarily small, or where the time step contributes $O(1/M)$.

\subsection{Ordinary coefficients and derivatives of the full map}\label{part-C-K-4}
Use $C$ for the operator on $L^2(d)$ with density kernel $U$, $Y_a=U_{\cdot a}$ or $(U_{a\cdot})^*$, $\int_b$ for summation against $d_b$, $R_{ab}=1+\rho_{ab}$. Ward gives $\Im C=C^*C=CC^*$, $\|C\|\le1$, $Y_a^*Y_a=A_a$. The transition density $D_{bl}^{\rm tr}=\tau U_{bl}^*U_{bl}$ integrates to one in both variables. Write $\mathcal P$ for the integral operator with this density, or its transpose for the reverse orientation. The input directional caps on unit vectors $e$ with $z=Y_a e$ are 
\dsp{C-K-448}{\begin{gathered}
 \phi_r(x)=x^2/(x+r),\quad r_j=R_j^2/k,\quad w_b=(\delta_0\rho_{ba})^q,\quad
 W_b=(1+(\rho_{ba}/R_0)^{p_0})e^{\lambda\rho_{ba}},\\
 \int_b\phi_{r_j}(|z_b|^2)/\epsilon_j\le1,\quad
 \int_b w_b\phi_{r_1}(|z_b|^2)\le1,\quad
 \int_b W_b^2|z_b|^2/K_W^2\le1.
 \end{gathered}}
 Fixed enlargements are harmless in estimates that only require boundedness. Rows $Z$ of each packet family have $\|Z_a\|\le S$ and, when tested, $\|Z_a L_a\|\le X_w=C_w S$, where $(L_a)_{jj}=w_{aj}^{\rm p}$ has the polynomial factor of $W$ and a smaller exponential slope. The $L^2$ column bound is $C_2$. Use fixed multiples for horizontal concatenation. Equivalently test separate families with fixed size adjustments. The normalized active pair $B$ has $\|B\|\le C_B$ for a numerical $C_B$.

\subsubsection{Synchronous SDE}\label{part-C-K-4.1}
\ifAlternatives
To distinguish the packet rows $Z$ from the innovation, write $H_l$ for the multiplier denoted by $Z_l$ in \eqref{formula:C-P-142}. In the instantaneous frame $R=[\sqrt{hy}\,J]$ its covariance is $(I_{\rm op}+F_l\,\cdot+\cdot\, F_l)/(nd_l)$ on the real Hermitian space, so for any complex matrix $T$,
\dsp*{C-K-449}{\mathbf E_0 H_l T H_l=\frac{\operatorname{Tr}(T)(I+F_l)+\operatorname{Tr}(F_lT)I}{nd_l}.}
A unit real innovation direction $H'$ satisfies $\int_l\|H_l'\|_{\rm HS}^2\le(1+2\theta)/n$ by \eqref{formula:C-A-229}. The quadratic contractions are unchanged by either tilt. Write $v^{\rm fb},V^{\rm fb}$ for $v,\mathcal V$ of \eqref{formula:C-P-143}. Then
\dsp{C-K-450}{\begin{aligned}
 \mathcal Q_{al}&=\tau(U_{al}U_{la})\quad\text{as density},\\
 u&=(1-\mathcal Q)^{-1}(-\tau(CHC)_{aa})_a,\qquad
 \mathcal B=\mathbf E_0\big([u]C[u]-HC[u]-[u]CH\big),\\
 v^{\rm fb}&=(1-\mathcal Q)^{-1}(\tau(C\mathcal B C)_{aa})_a,\qquad
 V^{\rm fb}=[v^{\rm fb}]+\mathcal B .
\end{aligned}}
\else
Write $H_l$ for the innovation $Z_l$ of
\eqref{formula:C-P-142}, reserving $Z$ for packet rows.
Use \eqref{formula:C-A-229} on unit real innovations.
The two tilts preserve all quadratic contractions. With
$v^{\rm fb}=v$ and $V^{\rm fb}=\mathcal V$ from
\eqref{formula:C-P-143} we have
\begin{equation}\label{formula:C-K-450}
 u=(1-\mathcal Q)^{-1}(-\tau(CHC)_{aa})_a,\qquad
 V^{\rm fb}=[v^{\rm fb}]+\mathcal B .
\end{equation}
\fi
Here $u$ is the linear feedback coefficient, distinct from the likelihood drifts $u^{(1)},u^{(2)}$. Equation \eqref{formula:C-K-450} applies cell by cell, and $dy_l/y_l$ has noise $\Im u_l$ and drift $\Im v_l^{\rm fb}$.

Apply \eqref{formula:C-A-231} to the regular column $z=Y_a e$ and \eqref{formula:C-M-398} to an external wave. Both have noise $-CHz+C[u]z-\tfrac12[\Im u]z$ and drift terms $CV^{\rm fb}z-Fz/2$, together with the normalization and cross terms in those formulas. The regular column also has input noise $-\tfrac12\Im u_a\,z$ and clock drift $-Y_a F_a e/2$. A discounted external family has drift $-\beta Z$. Adjointing gives the reverse orientation. The relative differential of $d_b$ is $2\Im u_b+(-1+2\Im v_b^{\rm fb}+\mathbf E_0|\Im u_b|^2)\,ds$. At the diagonal the optical equation takes the form
\dsp{C-K-451}{dA=-\tfrac12\{F,A\}\,ds + dM_A + O_*(n^{-1})\,ds,}
 in canonical coordinates. Indeed take the imaginary part of the diagonal with its two legs. Equivalently in $Y_a^*Y_a$ the bare quadratic variation is $Y_a^*(I+F)Y_a$ by the covariance formula and $\tau(AF)=0$, cancelling the measure loss and output clock. The following estimates justify the remainders. Under either tilt all ordinary linear noise coefficients, including measure and normalization, also act on the adopted drift.

\subsubsection{Feedback from the incoming pair estimate}\label{part-C-K-4.2}
For an innovation cell $i$ put $w_j(l)=R_{li}^j$. Let $\Psi_{bl}^2=\tau((U_{bl}^*U_{bl})^2)$. The input from Section~\ref{part-C-P-1} is $\int_{l\in i}\int_b R_{bl}^{72}(\Psi_{bl}^2+\Psi_{lb}^2)\le C_*$. The standard deviation $\sigma_l$ of $u_l^i$ satisfies 
\dsp{C-K-452}{\|w_{20}\sigma\|_2+\sup_l w_{20}(l)\|\Im u_l^i\|_{\rm sd}\le C_*/n.}
Indeed Section~\ref{part-C-P-1} supplies the two orientations with exponent $72\ge40$ required in \hyperlink{calc:C-P-152}{the variance estimate}. The two column caps in \eqref{formula:C-K-448} supply the polynomial weights and the displacement moments through order $160$.
\ifAlternatives
 Together with the gap $q_0<1$ this gives \hyperlink{calc:C-P-150}{the inverse bound between cells}. In the notation of \hyperlink{calc:C-P-153}{the imaginary equation}, use $D^{\rm tr}$ for $D$, $P=P^R$, $D_I=D^B$ and split at $D_s>r_1$. Convexity of $\phi_{r_1}$ and \eqref{formula:C-K-448} give row sums $O(\epsilon_1)<1/2$ for $P_h$, allowing the rounding of $n_a$. Hence for $(1-\mathcal Q)x=z$ the equation
\dsp*{C-K-453}{(1-P_h)\Im x=\Im z+(P_l-D_I)\Im x+(\Im\mathcal Q)\Re x.}
has the required weighted supremum estimate for both stochastic and deterministic inputs. This verifies the hypotheses of \eqref{formula:C-P-149} and hence proves \eqref{formula:C-K-452}.
\else
For the split $D_s>r_1$, convexity of $\phi_{r_1}$ and \eqref{formula:C-K-448} give
high row sums $O(\epsilon_1)<1/2$ even with rounding of $n_a$.
The gap $q_0<1$ completes the hypotheses of
\eqref{formula:C-P-149}, proving \eqref{formula:C-K-452} here. In
\hyperlink{calc:C-P-153}{the imaginary equation} the present
$D^{\rm tr},P,D_I$ denote $D,P^R,D^B$, respectively.
\fi
Put $G_{lb}=\mathbf E_0 H_l u_b^i$ and omit the index $i$ below. By \eqref{formula:C-P-154}, $\int_{l\in i}\|G_{lb}\|_{\rm HS}^2\le C\sigma_b^2/n$. Write $T_{lb}=G_{lb}U_{lb}$, $T'_{bl}=U_{bl}G_{lb}$, $D_0=\mathbf E_0[u]C[u]$, so $\mathcal B=D_0-T-T'$. These are $T_1,T_2,T_0$ of \eqref{formula:C-A-237}, whose first two lines give
\dsp{C-K-454}{\|w_8 CT w_8\|_{\rm HS}+\|w_8 T'C w_8\|_{\rm HS}
       +\|w_8 CD_0 w_8\|_{\rm HS}\le C_* n^{-3/2},\qquad
 \|w_8 TC w_8\|_{\rm HS}+\|w_8 CT' w_8\|_{\rm HS}\le C_* n^{-1}.}
The remaining bounds of \eqref{formula:C-P-149} give $\|w_{16} v^{\rm fb}\|_2\le C_*n^{-2}$ and $\|w_8\Im v^{\rm fb}\|_\infty\le C_*/n$.
\ifAlternatives
 In particular the \hyperlink{calc:C-P-157}{estimate of the imaginary product} uses $\int_l\|G'_{lb}\|_{\rm HS}^2\le C_*/(n^3w_{20}(b)^2)$ for $G'_{lb}=\mathbf E_0 H_l\Im u_b$. Thus $\|w_8(\Im\mathcal B)w_8\|\le C_*/n$. By \hyperlink{calc:C-P-158}{the diagonal calculation},
\dsp*{C-K-455}{\Im(C\mathcal B C)=C^*(C\mathcal B+(C\mathcal B)^*+\Im\mathcal B)C}
and the same identity with $V^{\rm fb}$ gives $\|\Im(C V^{\rm fb} C)_{aa}\|\le C_* R_{ai}^{-8}/n$.
\else
The \hyperlink{calc:C-P-158}{diagonal estimate following the Ward
identity} with $V^{\rm fb}$ gives
$\|\Im(CV^{\rm fb}C)_{aa}\|\le C_*R_{ai}^{-8}/n$.
\fi
 Summing over $i$ costs a bounded factor by packing. This gives the feedback drift in \eqref{formula:C-K-451}. For the cross term of the scalar leg with the linear optical noise use Cauchy--Schwarz with \eqref{formula:C-K-452} and the scalar variance bound below.

\subsection{The full angular weight and packet outputs}\label{part-C-K-4.3}
Work at anchor $a$ with $W=W_{\cdot a}$. Conjugate the inner kernel by $W$, writing $\widehat U_{lb}=W_l U_{lb}/W_b$. Both directional norms are bounded by $C_*$ since $W_l/W_b\le C_* W_{lb}$. In a packet row estimate use $w^{\rm p}_{ab}/w^{\rm p}_{al}$ in place of $W_l/W_b$, with the same conclusion. Let $x$ be the transformed input, $a_J=\|1_Jx\|_2$. For either
conjugation, the second inequality in \eqref{feedback:dual} gives
a stronger bound with $R_{IJ}^{-20}$. In particular
\dsp{C-K-456}{b_I=\int_{l\in I}|(\widehat V^{\rm fb}x)_l|
      \le C_* n^{-1}\sum_J R_{IJ}^{-5}a_J .}
\ifAlternatives
 For comparison we include the direct calculation of \eqref{formula:C-K-456}. For
the scalar $v^{\rm fb}$ this follows locally from the cell sum of its $L^2$ bound. For $T$, Cauchy--Schwarz on $I\times J$ bounds the absolute integral by $\|1_{I\times J}G\|_2\,(\int_{I\times J}|\widehat U_{lb} x_b|^2)^{1/2}\le C_* n^{-3/2}R_{IJ}^{-20}a_J$ with $G$ in the matrix Hilbert--Schmidt norm. For $T'$ the reversed $G$ is next to $x$, so replace the second factor by $(\int_{I\times J}\|\widehat U_{lb}\|_{\rm HS}^2 |x_b|^2)^{1/2}\le C_*\sqrt n\,a_J$. For $D_0$ use $\sigma_l^i\sigma_b^i$ in place of $G$, at cost $C_*n^{-2}R_{Ii}^{-20}R_{Ji}^{-20}$ before the $\sqrt n$ and cell sum. This proves \eqref{formula:C-K-456}. For a linear $[u^i]$ term the corresponding $b_I$ in root mean square is $\le C_*n^{-1}R_{Ii}^{-20}a_I$ by \eqref{formula:C-K-452}.

On the outside, the quotient $W_b/(W_{bl}W_l)$ is at most $C_*(R_{bl}^{-p_0}+R_{la}^{-p_0})$ by the triangle inequality and the polynomial factors. For the first term take $L^2$ on each output cell and convolve the $b_I$ with the decaying kernel. For the second take the global output norm and sum $R_{Ia}^{-p_0} b_I$. Both use the directional column bound of \eqref{formula:C-K-448}, including arbitrary scalar coefficients of modulus $\le1$ on each block. This proves
\else
For the linear term use \eqref{formula:C-K-452}, which bounds the root mean square of
$\int_I |u_l^i x_l|$ by $C_*n^{-1}R_{Ii}^{-20}a_I$.
Now \eqref{formula:C-A-241} applies at the full slope.
Its assumptions are the two column caps, the scalar estimates just
checked, and the quotient \eqref{formula:C-A-242}.
This yields
\fi
\dsp{C-K-457}{\|W CV^{\rm fb}z\|_2\le C_*\|Wz\|_2/n,\qquad
 \mathbf E_0\|W C[u]z\|_2^2\le C_*\|Wz\|_2^2/n^2.}
 For evaluation at a packet output the outer row $(w^{\rm p}_{al}U_{al})_l$ is bounded on $L^2(d)$, so an $L^2$ bound in \eqref{formula:C-K-456} is needed in place of $L^1$. Here $x_l=(w^{\rm p}_{al})^{-1} Z_l L_a e$ and 
\dsp*{C-K-458}{\sup_{l\in I}|x_l|\le C_* X_w g_I,\qquad
 g_I=R_{aI}^{-p_0}+\bigg(\sum_j R_{Ij}^{-2p_0}|e_j|^2\bigg)^{1/2},
 \qquad \sum_I g_I^2\le C_* .}
\ifAlternatives
 Use the same quotient estimate with the diagonal weight at $l$, then packing for each fixed $j$. For unweighted inputs take $x_l=(w^{\rm p}_{al})^{-1}Z_l e$, $X_w$ replaced by $S$, $g_I=C_* R_{aI}^{-p_0}$. This includes the full fixed list for $B$. The $[v^{\rm fb}]$ and $[u^i]$ estimates now follow by multiplying their local $L^2$ bounds by these suprema. For $T$ on $I\times J$ first take Cauchy--Schwarz at $l$ against the row of $\widehat U$, whose squared Hilbert--Schmidt norm is $\le C_*n$, and then sum the squared $G$ norms in $l$. For $T'$ do the same with the reversed $G$, using $\|\widehat U_{lb}\|_{\rm HS}\|G_{bl}\|_{\rm HS}|x_b|$ as a majorant. For $D_0$ use $\sigma_l^i\sigma_b^i$ as above. This gives \eqref{formula:C-K-456} with $L^2$ on the left and $X_w g_J$ on the right. Thus packet output feedback has trace variance $\le C_*X_w^2/n^2$ and drift $\le C_*X_w/n$ in norm. The same holds in $S$ units. Normalization terms use \eqref{formula:C-K-452}, its drift counterpart and Cauchy--Schwarz with the bare trace brackets. No pointwise real feedback bound was used.
\else
This is the cell estimate in Section~\ref{part-C-M-5}
with $p=p_0$ and $\xi=e$, using the weight quotient and packing
for each fixed $j$. For unweighted inputs take
$x_l=(w^{\rm p}_{al})^{-1}Z_l e$, $X_w$ replaced by $S$ and
$g_I=C_*R_{aI}^{-p_0}$. This includes the full fixed list for $B$.
The first line of \eqref{feedback:dual} now gives \eqref{formula:C-K-456} with $L^2$
on the left and $X_w g_J$ on the right, even with power $20$.
Since the packet row has a bounded weighted $L^2$ norm,
\eqref{formula:C-M-425} gives trace variance
$\le C_*X_w^2/n^2$ and drift $\le C_*X_w/n$ in norm, also in $S$
units. Normalization uses \eqref{formula:C-K-452}, its drift counterpart and
Cauchy--Schwarz with the bare trace brackets. No pointwise estimate
on the real feedback is needed.
\fi
\subsubsection{Bare variation estimates}\label{part-C-K-4.4}
In \eqref{formula:C-K-448} a density $h=|Y_a e|^2$ or a Markov row or column satisfies 
\dsp{C-K-459}{\int h_-^2\le C r_j\epsilon_j,\qquad \int h_+\le C\epsilon_j
 \quad(h_-=h\,1_{h\le r_j}),}
 and for $j=1$ the same bounds with weight $w$ and $1$ replacing $\epsilon_j$. This follows by the two inequalities for $\phi$ above and below $r_j$, and Jensen for the trace. Annular Cauchy--Schwarz on $h_-$ using cell volume $O(k)$ gives uniformly vanishing tails for moments of order $m<(q-2)/2$ as the radius grows, with $R_1,\delta_0$ fixed. The high part uses its weighted mass.

For the top derivative use $m_0(r)=1$ up to $R_0/(10p_0)$ and $2^{p_0}e^{\lambda r}$ thereafter. Then 
\dsp{C-K-460}{W(r+s)\le2(W(r)m_0(s)+m_0(r)W(s)),\qquad
 \|m_{0,\cdot l}Y_l\|\le 2 .}
 Use the logarithmic derivative bound of $W$ for a short leg, and $r+s\le2\max(r,s)$ otherwise. For the second bound take $C_1$ large so $m_0/W$ beyond $C_1R_0$ is small relative to $K_W^{-1}$, take $R_0$ large by \eqref{formula:C-K-459}, then $\lambda C_1R_0\le1$. This gives numerical leading constants independent of $p_0$ and large $k$. For a unit input the bare trace variance at $b$ is at most $(1+2\theta)(\mathcal P h)_b$ by the covariance formula. Squaring \eqref{formula:C-K-460} and using both column sums gives $\int W^2\mathcal P h\le C K_W^2$. Also 
\dsp{C-K-461}{\|W C H' Y_a\|_{\rm HS}\le C K_W/\sqrt n .}
 For the term $W_{bl}m_{0,la}$ factor the output at each $b$ as the row $(W_{bl} U_{bl} H'_l)_l$ times the bounded map $(m_{0,la} U_{la})_l$. The ratio in $[0,1]$ making the split exact is a diagonal contraction on that map for each $b$. Integrate the squared Hilbert--Schmidt row norm over $b$ using \eqref{formula:C-K-448} at $l$ and the innovation cost. Interchange the two weights for the other term. In \eqref{formula:C-K-457} sum over $n_a$ input columns in squares. Hence \eqref{formula:C-K-461} with $C_*$ covers the whole linear column coefficient, including the scalar legs by \eqref{formula:C-K-452}. It also bounds the optical derivative by the Gram identity, including the measure derivative.

For unit orbital vectors $e,g$, the optical noise has 
\dsp{C-K-462}{\mathbf E_0|e^*dM_A g|^2/ds
 \le C(\epsilon_2+r_2)/n+C_*/n^2 .}
 In $\Im(CHC)_{aa}$ the term with $U_{al}=U_{la}^*$ cancels. Each remaining term is bounded in variance by $C/n$ times $\int_l |U_{la}e|^2|(\Im C)_{la}g|^2$ or its exchange. On the high part use \eqref{formula:C-K-459} and $\|(\Im C)_{la}\|\le 1+\alpha$, on the low part $\int_l|(\Im C)_{la}g|^2\le1+\alpha$. For feedback use \eqref{formula:C-K-457} on a single input in the Gram derivative and \eqref{formula:C-K-452}.

For a packet output on $e$ the unweighted bare trace variance is at most 
\dsp{C-K-463}{C\int_l D_{al}^{\rm tr}|Z_l e|^2\le C(r_2 C_2^2+\epsilon_2 S^2).}
 For a scalar output against a unit vector insert $|U_{al}^*g|^2/n$ in place of $D_{al}^{\rm tr}$. Applying \eqref{formula:C-K-459} to this directional density gives the same upper bound divided by $n$. In particular for $B$ the scalar variance coefficient times $n$ is at most $C(C_2^2 R_2^2/K^2+C_B^2\epsilon_2)+o_*(1)$. These estimates permit adapted unit vectors. For weighted trace variance apply \eqref{formula:C-K-460} at the packet slope. The short row $\|Z_l\operatorname{diag}(m_{0,lj})\|$ is at most $C X_w/K_W$ by first cutting where $m_0/w^{\rm p}$ is small relative to $K_W^{-1}$ and then increasing $C_w$ on the bounded ball. Thus $\int_l D_{al}^{\rm tr}|Z_l L_a e|^2\le C X_w^2$ with numerical constant. The whole-map weighted unit derivative is bounded by $C_*X_w/\sqrt n$ using the bounded outer row and 
\dsp*{C-K-464}{\int_l\|H'_l (w^{\rm p}_{al})^{-1} Z_l L_a\|_{\rm HS}^2
 \le C_* X_w^2 \int_l\|H'_l\|_{\rm HS}^2.}
 The ratio bound in Section~\ref{part-C-K-4.3} justifies the right side. Sum the feedback derivative squares over at most $O(n)$ inputs. This gives the same bound including all feedback. The unweighted result follows with $S$. All row estimates hold with numerical factors for finitely many horizontal orientations.

\subsection{Far cells and short intervals}\label{part-C-K-4.5}
For a far innovation cell $i$ put $R=R_{ia}\gtrsim e^{h_2M}$. In a regular scalar test below, the linear coefficient from $i$ has standard deviation at most $C_* R^{-6}/n$ plus $C_*e^{-c_*R}$, also for a shadow gradient. Indeed for the bare term on a mask of radius $O_*(M)$, \eqref{formula:C-K-461} without weight applied to the restricted actual input gains its exponential tail at $i$ and loses at most $e^{O_*(M)}$ on the mask. Unrestricted polynomial and unweighted tests use the same argument with polynomial output weight transferred by triangle inequality. For optical terms use the Gram formula. For feedback restrict first to inner multiplier labels $l$ with $\rho_{la}<R/2$, using \eqref{formula:C-K-452} with at least ten spare powers on this set and the argument of \eqref{formula:C-K-457}. Outside this region the restricted actual input gains an exponential tail in the unweighted estimate, including polynomial output weights or the cost of the mask. The output leg and measure derivatives use \eqref{formula:C-K-452} on the mask, or the actual exponentially small tail outside the inner region in unrestricted tests. Optical and full-list unweighted wave estimates follow by the outer row decay at $a$ with the unweighted input cap. For packet weights the loss in a local tuple is at most $e^{O_*(M^6)}$ on the outside and the same split with \eqref{formula:C-K-452} and Section~\ref{part-C-K-4.3} works inside. Whole-map derivatives in these bounds may lose $O(\sqrt n)$ by summing input squares. By planar packing, time Cauchy--Schwarz and \eqref{formula:C-K-447}, the resulting far variation is $o(1)$ even after polynomial losses, uniformly over bounded windows. Centered far scalar errors on the first law have bracket per block $O_*(e^{-10h_2 M}/n^2)$ or smaller by orthogonality, enough for the full union. In the second law the full centered noise is estimated directly.

On the first law use Sections~\ref{angular:remote} and~\ref{wave:row}
for the full regular column and the packet row, respectively.
Both estimates freeze the weights on each microstep. For the
regular column compare measures to the one at the start of
the microstep, stopping at a factor two. In cap units the trace
and operator covariance rates are at most $C_*$ and $C_*/n$.
Thus \eqref{step:crossing} gives failure at most $2e^{-c_*n/t_*}$
at a fixed small radius, enough for the nets, labels and checks
for small $c$. The control cost is $C_*\sqrt{t_*cM^2/n}$
in both comparisons, with the additional scalar bound
$C_*\sqrt{cM^2}/n$ for the regular column.
The scalar log measure estimate on any bounded window follows from \eqref{formula:C-K-452}, \eqref{formula:C-K-454} and the block action bounds, by summing $R_{ia}^{-8}$ over innovation cells. Its ordinary oscillation apart from the deterministic height is $O_{*,D_{\rm fail}}(\sqrt c)+o(1)$ outside probability $\exp(-D'cM^2)$ after increasing the constant and taking the unions. This verifies the temporary measure comparison. Thus relative microstep oscillations can be made smaller than any fixed $e_*>0$, simultaneously. We use these actual-path estimates as preconditions in the second law.

For the angular cutoff $\chi(\rho/M)$ equal to one up to $M$ and zero after $2M$, the omitted weighted norm is small. The remote set $\rho\ge M$ shrinks at checks and the ratio of weights there is $\le e^{-c_\lambda M t_*}\le q_*<1$ by positive minimum slope. The left leg of \eqref{formula:C-K-445} with its new measure is contractive, and the right scalar costs a factor $1+O(r_a/n)$. The provisional fraction, measure errors and $e_*$ can be taken sufficiently small so the remote norm after a check is bounded by $q_*'$ times its previous value plus $C_*e_*+O_*(v)$ and sparse errors, where $q_*'<1$. Add the allowed isolated return error. This proves any desired small fixed remote bound from the initial one. The weight and slope choices here are independent of the entropy coefficient $c$.

\section{Lower and upper optical bounds}\label{optical:comparison}
\subsection{Lower count before upper improvement}\label{part-C-K-5}
Work at one fixed label under the failure tilt of Section~\ref{part-C-K-3}. Use the full-component pair $B$, $C_0\ge\lambda_0/(\kappa t_0)$, and $L=A+C_0BB^*$. For the instantaneous $D$, 
\dsp*{C-K-465}{F\preceq \kappa(L-x_a I),}
 because $X\ge x_a$ by trace Cauchy--Schwarz, $f\ge0$, and $D\preceq BB^*/t_0$. For the delayed $D^f$ this holds up to $+\lambda_0 e_D I$ since $\|D-D^f\|\le e_D$. This follows from the resolvent identity for $I-t_0(t_0I+BB^*)^{-1}$, the full-list omission bound and the microstep estimate, choosing $e_*$ after $t_0,C_0$. The centering remains exact with the actual $f$.

Partition deterministic time into block-aligned intervals of lengths in $[1,1+2\Delta]$ and a possibly shorter last piece. For each, start $u=1-\eta/2$ and solve $u'=\kappa u(x_a-u)$. Then $u\ge1-\eta/2$ and at a full endpoint $u\ge1-\eta/2+m_\eta$, with a fixed $m_\eta>0$. If $0<\eta<1/4$, $\kappa<1$ and $x_a\ge1-\eta/8$, until $u$ gains $\eta/8$ its derivative is at least $\kappa\eta/8$. Take $m_\eta=\kappa\eta/8$. In $G=L-uI$ the ordinary homogeneous part is 
\dsp*{C-K-466}{\mathcal H_s G=-\tfrac12\{F+\kappa uI,G\}.}
 Indeed subtracting that term leaves $u(\kappa(L-x_aI)-F)$ and $C_0\,dB\,dB^*$ in addition to signed errors, controls and martingales. Both are positive in matrix order up to the delay error. The second term is the actual continuous bracket and is unaffected by the control. The remaining signed drift is $O_*(1/n)+O(\lambda_0 e_D)$ in operator norm by Section~\ref{part-C-K-4} and $\|B\|\le C_B$. The signed near control has integrated Hilbert--Schmidt norm $\le C_*\sqrt{E_I/n}$ by \eqref{formula:C-K-461} and its packet counterpart since multiplication by $B^*$ costs $\|B\|$. The far control is negligible.

For the centered primitive $N$ in $G$ on a unit interval, the bracket rate of $e^*Ne$ is at most 
\dsp*{C-K-467}{\frac{C}{n}\left[\epsilon_2+r_2+
      C_0^2 C_B^2\big(C_B^2\epsilon_2+C_2^2R_2^2/K^2\big)\right]+O_*(n^{-2}).}
 The vector $B^*e$ is current and adapted. This uses \eqref{formula:C-K-462}, \eqref{formula:C-K-463}, with no union over bases. For any fixed small $b_0$ the leading constant can be taken small enough that a $1/4$-net of size $\le 9^{2n_a}$ and the scalar maximal inequality give $\sup\|N\|\le b_0$ on all polynomially many intervals with conditional probability $1-o(1)$. This requires $\epsilon_2$ small after $C_0$, $K$ large after $R_2$, then $k$ large. The primitive concatenates only ordinary increments, including after basis changes.

At a pulse the principal $L$ changes by $\alpha_a^{-1}S_a L S_a-L$. Split off $(\alpha_a^{-1}-1)S_a L S_a\succeq0$. The rest has rank $\le2r_a$ by writing $(S_a-I)L S_a+L(S_a-I)$. A switch of rows with arbitrary overlaps changes the Gram by the difference of two Grams of ranks bounded by the two dimensions, using the full replacement convention. In this additive comparison drop the old row immediately before the return, charge the small optical operator error at return, then add the new row after activation. At an intervening evaluation compare with $B=0$ or drop the positive new Gram at the same rank cost. No bound on a returning row after its own removal is needed. At a full right update first apply the additive repair, then the principal $B\mapsto BR$. Its Gram increment is bounded below by $-C_B^2\epsilon'\Delta I$ by Section~\ref{part-C-K-2}. This costs $C_0 C_B^2\epsilon'\Delta$ in negative norm. The corresponding positive part need not be small relative to $\kappa$. All other additive changes of $B$ cost at most $C_0(2C_B+\|E\|)\|E\|$ for error $E$, with fixed enlargements. These estimates apply in order even at coincident times.

Treat these jumps \textbf{additively at their actual values}. The continuous propagator has the form $H\mapsto K H K^*$ where $K'=-(F+\kappa uI)K/2$ and $K$ starts at identity. It is an invertible bounded congruence over this interval, independently of all discontinuities of $F$. Subtract the centered primitive $N$ before applying it. The resulting pathwise equation contains only the extra forcing $\mathcal H_s N$, bounded by $C_* b_0$, and the evaluation adds back $N$. There is no stochastic integral against a future propagator. Positive increments remain positive, and each propagated rank cost is unchanged. The sum of propagated signed operator errors, including the primitive, is $<\min(m_\eta,\eta/2)/3$ by choice of tolerances, $k,c$. Only $O_\Delta(1)$ block-end errors are present. The propagated near-control term has Hilbert--Schmidt norm $\le C_*\sqrt{E_I/n}$.

At the full endpoint count eigenvalues of $L$ below $1-\eta/2$, and at any intermediate prefix below $1-\eta$. There is a margin $\min(m_\eta,\eta/2)$ relative to $u$. Intersect a nonnegative subspace of the propagated initial $G$ with the kernels of the propagated rank errors and the complement of the singular subspace of the controlled term above one third of this margin. The codimension increases by at most $2\sum_I r_a+J_a^{\rm sw}(I)+C_*E_I/n$. The quadratic form on this intersection meets the desired threshold. This proves the comparison even when the initial $G$ is indefinite. Iterate at full endpoints with $L$ itself. At the initial time $L\succeq A$, and at the requested evaluation pass from $L$ to $A$ by intersecting once with $\ker B^*$. Summing \eqref{formula:C-K-447} proves \eqref{formula:C-K-441} with conditional probability at least $7/8-o(1)$ on the putative failure event, a contradiction for a sufficiently large constant. In this calculation the rank of the active space has no cost proportional to the length of its life.

For $1-\eta\le x\le1+\alpha$, $(x-1)^2\le(\alpha-\eta)(x-1)+\alpha\eta$. Taking traces with $\tau A=1$, and bounding exceptional terms by a numerical constant using positivity, yields 
\dsp*{C-K-468}{X-1\le\alpha\eta+C\,\#\{\lambda(A)<1-\eta\}/n+O(1/n).}
 First take $\eta$ small, then $r_{\rm in}/n$ and the provisional pulse and dimension fractions small, then $c$ small. This gives $(1+X)^2/4\le\beta_*:=1+\alpha/16$ with strict slack. It is available as a prior guard for the rank violation event of Section~\ref{part-C-K-8}.

\subsection{Comparisons for actual columns and for shadows}\label{part-C-K-6}
Use $\Phi=(L_s m')^{-1}\log\int e^{L_s m'f(e)}d\sigma(e)$
with $m'=n$ on the regular sphere of dimension $n_a$ and
$m'=\lfloor\zeta n\rfloor$ on rows. By the
sphere estimate in Section~\ref{part-C-A-10}, the
Lipschitz bound $16\sup f$ and cap mass $\ge e^{-C m'}$ at fixed
radius allow any fixed accuracy by increasing $L_s$. This applies
also on two regular spheres. We use contraction in either input
slot, $\Phi(t f)\le t\Phi(f)$ for $0\le t\le1$, and
\eqref{sphere:ito} with $\lambda=L_s m'$. In particular the Gibbs
average of $f$ dominates $\Phi$ and the extra drift is at most
$(L_s m'/2)\sup_e d[f(e)]/ds$.

At fixed $a$ under the second law use the intervals of Section~\ref{part-C-K-5} as targets and prepend a fixed lookback $S_*$ rounded up to whole blocks, truncated at zero. The multiplicity is bounded by $C(S_*)$. Set $J_*=\{b:\rho_{ba}(\text{target end})\le3M\}$, a deterministic mask covering every target cutoff and of radius $O_{S_*}(M)$ throughout the window. For each orientation initialize $Y^0=1_{J_*}Y$ at window start. Copy the actual ordinary increments on this mask, omitting \textbf{only} the combined near control in the column. Copy the clock and feedback drifts evaluated on the actual state. Use the actual measure throughout, including its near control. Copy the actual additive changes on the mask. At \eqref{formula:C-K-445} apply the left principal factor and the right $S_a$ to the shadow, copying the remaining actual increment, including the extra right scalar correction, additively. On a row use the shadow in Section~\ref{part-C-K-6.3}. These are adapted processes under $\mathbb Q_{\mathcal E}$. They have no resolvent interpretation. They are stopped provisionally at a fixed enlargement, say 16 in each normalized power. For the shadow use the same mask in every regular test and full weight there. For the actual regular tests use the full unweighted and polynomial sums and the cutoff $\chi$ only on the exponential angular test.

\subsubsection{Regular scalar drift and variance}\label{part-C-K-6.1}
Write $h=|Y e|^2$ for actual input density, $\tilde z=Y^0 e$ for the test output extended by zero, or $\tilde z=Y e$ for the actual test. Let $\tilde h=|\tilde z|^2$, $v_b=\phi_r'(\tilde h_b)$. For a shadow also test $G=\int\tilde h$ at a fixed large numerical cap $C_G$. The deterministic measure contributes $-G$, the positive bare injection is at most $C(1+\alpha)$ and the copied metric terms cost $C\theta\sqrt G$. The bare bracket is at most 
\dsp*{C-K-469}{\frac Cn\int_l h_l|(C^*\tilde z)_l|^2
 \le \frac Cn(\epsilon_2+r_2)G ,}
 using the $2\to\infty$ column bound on the high part and $\|C\|\le1$ on the low part. Thus the potential comparison stays strictly inside $C_G$ with the stated errors below. Fix $C_G$ before $K_W$.

For the tails, $0\le v\le1$, $v^2\le4\phi_r(\tilde h)/r$, $v\tilde h\le2\phi_r(\tilde h)$, $\tilde h\phi_r''(\tilde h)\le2v$. In particular $\int v f\le C\epsilon_j$ for any actual directional or trace density $f$ by \eqref{formula:C-K-459} and Cauchy--Schwarz, and $\int v\le C/r$ by $G$. The bare positive Itô term is bounded by $C\int v\mathcal P h$ or $C\int w v\mathcal P h$. For the former, 
\dsp{C-K-470}{\int v\mathcal P h\le C\epsilon_j^2+C\gamma_0\epsilon_j+C_{\gamma_0}/R_j^2.}
 The first term uses the high part of $h$ and the estimate for $f=D^{\rm tr}_{\cdot l}$. For the rest use \eqref{spa:compact} on $\sqrt r\,v+h_-/\sqrt r$, whose squared $L^2$ norm is $O(\epsilon_j)$ and $L^1$ norm is $O(r^{-1/2})$, with cell-square coefficient $C_{\gamma_0}/k$ in $d$ units. Positivity bounds the desired cross term. Choose $\gamma_0$ for the same desired small fraction in both tests.

For the weighted injection use \eqref{formula:C-A-246} with
$H=h$ and $H^0=\tilde h$. The zero extension on the mask is allowed
there. Both tests use the same anchor and the distances frozen at the
microstep start. The long-jump estimate of Section~\ref{part-C-A-4}
therefore controls the intermediate region with
$\rho_{la},\rho_{bl}\ge\rho_{ba}/(4q)$. Its two errors are
$C(4q)^q\epsilon_1$ and $C(4q)^{q/2}\eta'$ at long-jump tolerance
$\eta'$. The choices made there bound $\int wv\mathcal P h$ by a
numerical constant independent of $q$.

For the bracket use $g=v\tilde z$ or $g=w v\tilde z$. The bare variance is at most $C n^{-1}\int h|C^*g|^2$. In the first case $\|g\|_2^2\le C\epsilon_j$ and $\sup_l|(C^*g)_l|^2\le C\epsilon_j^2$ by Cauchy--Schwarz against $v$ and any directional column. In the second $\|g\|_2^2\le C_*$ by the shadow exponential cap, and $|(C^*g)_l|^2\le C+C(q)\epsilon_1 w_l$ by the same weighted Cauchy--Schwarz with the first distance case above and $w_b\le(4q)^q w_l$ elsewhere. Split $h$ by \eqref{formula:C-K-459}. Thus the bracket rates after normalization are at most 
\dsp*{C-K-471}{C(\epsilon_j+r_j/\epsilon_j)/n,\qquad
 (C(q)\epsilon_1+C_*r_1)/n}
 respectively, up to $o_*(1/n)$ from \eqref{formula:C-K-457} and scalar cross terms. The copied metric derivative costs $C\theta$ in normalized units. For instance with input clock direction $f$ of unit norm the two Cauchy--Schwarz factors involve $\int v\tilde h$ and $\int v |Yf|^2$, both $O(\epsilon_j)$. With $wv$ they are bounded numerically by \eqref{formula:C-K-459} at the \textbf{same anchor}. The output clock is bounded in the same way. The negative term $-\int\phi$ (with the same weight when weighted) comes from the actual measure even on the shadow. At reweighting the polynomial test gets the exact factor $e^{-qt_*/2}$.

For the exponential power the positive bare term is $\le C K_W^2$ by \eqref{formula:C-K-460}, and the scalar variance rate after normalization is $\le C/n+o_*(1/n)$ by \eqref{formula:C-K-461}, pairing with the bounded weighted test output. The metric derivative has numerical cost. At a microstep end the squared weight ratio on $\rho\ge R_0$ is at most $1-p_0t_*/5$ for large $M$ by the polynomial derivative at $R_0$ and the decreasing exponential. The missing inner term costs $(p_0t_*/5)(2e_{\rm nat})^2 C_G/K_W^2$, $e_{\rm nat}=\exp(1)$. The increase of the actual cutoff costs $C t_*$ by its fixed derivative on $[1,2]$ and the full cap. The shadow has a fixed mask and no such error. All feedback, normalization and measure covariance terms in these comparisons are $o_*(1)$ in normalized drift by \eqref{formula:C-K-452}, \eqref{formula:C-K-457}, Cauchy--Schwarz, and bounded polynomial weights divided by $W^2$. In particular they do not need a small leading constant depending on the final $k$.

\subsection{Upper optical control}\label{part-C-K-6.2}
On the actual path use $f(e)=e^*Ae$. Its Gibbs average of $ee^*$ commutes with $A$ by invariance under unitaries commuting with $A$. The term $-\lambda_0\{D^f,A\}/2$ therefore has nonpositive \textbf{averaged} trace since $A$ times this average is positive. The centering costs $C\lambda_0\operatorname{rank}D^f/n$. By Section~\ref{part-C-K-5}, $XA-A^2\preceq \beta_* I-A$, by completing the square. Thus \eqref{formula:C-K-451}, \eqref{formula:C-K-462} give scalar potential drift $\le\kappa(1+\alpha/5-\Phi_A)$ by taking the dimension fraction and second tail small, then $k$ large.

For the shadow use a fixed comparator $\beta_* I$. Write 
\dsp*{C-K-472}{\mathcal K_s H=-\kappa H-\lambda_0\{D^f,H\}/2 .}
 On a window define $Z_c,D_A$ with zero initial data, homogeneous part $\mathcal K$, and forcing respectively the centered optical noise and the removed near optical control. Apply $H\mapsto S_a H S_a$ to both at pulses, no other changes. The homogeneous flow is a contraction by congruence and scalar damping. In $A-\beta_*I-Z_c-D_A$ the residual clock on the comparator is $-\lambda_0\beta_*D^f\preceq0$ and the centering is small. At pulses the comparator contributes $\beta_*(S_a^2-I)\preceq0$ after splitting the $O(r_a/n)$ scalar cost. All remaining signed errors from Section~\ref{part-C-K-2} and the far control are small on the window, including the sum $C_*\sum r_a/n$ from already performed pulses. Subtract the responses first, then apply the pathwise homogeneous propagator to the finite-variation difference. Hence on the target 
\dsp{C-K-473}{A\preceq\beta_* I+Z_c+D_A+\epsilon_A I,}
 where $\epsilon_A$ is arbitrarily small at fixed $\alpha$ by increasing $S_*$, then decreasing the error allowances. The initial excess contributes $O(e^{-\kappa S_*})$ or is zero if the window starts at initialization.

For $\|Z_c\|$ use the product sphere potential on $|e^*Z_c g|^2/b_A^2$ stopped at $\|Z_c\|=b_A$, $0<b_A\ll\alpha$. Each pulse contracts both slots. By differentiation the negative anticommutator also decreases the potential. The scalar damping contributes at most $-2\kappa\Phi$. By \eqref{formula:C-K-462} the remaining Itô cost including Gibbs correction is $\le C(1+L_s)(\epsilon_2+r_2)/b_A^2+o_*(1)$ and the bracket on the window is $O_*(1/n)$. Thus the potential stays below $1/4$ with conditional probability $1-o(1)$ at all windows by the choices of Section~\ref{part-C-K-9} and Section~\ref{part-C-K-3}. The approximation to the maximum excludes its stop. Taking $b_A+\epsilon_A\le\alpha/12$, every witness $e^*A e>1+\alpha/3$ satisfies $\|D_A e\|\ge\alpha/8$.

\subsubsection{Packet comparisons}\label{part-C-K-6.3}
Use one shadow $Z^0$ per row for both $|Z^0 e|^2/S^2$ and $|Z^0 L_a e|^2/X_w^2$. Initialize at the actual row, copy its ordinary noise and drift except the combined near control, with the following homogeneous parts applied to the shadow. For active rows use $-\lambda_0 Z^0/2$ and copy $\lambda_0(I-D^f)Z/2$ from the actual state. For discounted rows use $-\beta Z^0-\lambda_0 D^f Z^0/2$. Copy the remaining small drift of the actual row in either case. At pulses apply $S_a$ on the left and copy the remaining scalar and other errors of the actual row. Apply the same retained transfers \eqref{formula:C-K-444}, copying additive errors on retained coordinates. Put zero on new coordinates and drop retired ones. The weighted shadow is exactly $Z^0 L_a$ at every step.

For active rows $\|(I-D^f) Z\|\le S(\sqrt{t_0}/2+O(e_*))$ by the singular value formula at microstep start and the actual short increment. No assertion on $(I-D^f)Z^0$ is needed. For discounted rows the homogeneous clock acts with favorable sign on each test. The background costs $C(\kappa+\lambda_0\sup f)$ in normalized units. By \eqref{formula:C-K-463} the positive unweighted trace term can be made an arbitrarily small fraction of either damping. The normalized scalar bracket is $\le C_*/n$ by Section~\ref{part-C-K-4.4} also when paired with the enlarged shadow gradient, so the Gibbs cost is $\le C_*L_s\zeta$. For $\zeta$ sufficiently small the unweighted potential drift is at most $-a\Phi+a/4096$ with $a=\lambda_0/2$ or $\beta$ for the respective families. For weighted tests use the numerical positive trace bound of Section~\ref{part-C-K-4.4} and $\|(I-D^f) Z L_a\|\le\|Z L_a\|$. The positive drift is bounded by a numerical constant.

Apply \eqref{formula:C-M-429} before the right update, with
$T_d=L_-^{-1}L_+$, $u_*=1-p_0t_*/5$ and $X=X_w$.
The right multiplier is diagonal at this stage, and the same
inequality applies to the actual row and its shadow. For $Y=Z$ or $Z^0$,
\dsp{C-K-474}{\Phi(|Y L_- T_d e|^2/X_w^2)
 \le u_*\Phi(|Y L_- e|^2/X_w^2)
       +(1-u_*)(2e_{\rm nat})^2\|Y\|^2/X_w^2 .}
 At a coordinate update the new retained weighted test acts on the right by $L_-^{-1} R L_+$. Its order matters. Pad with zeros, divide this transfer by $1+\varepsilon\Delta$, apply contraction, then use the bounded cap for the scalar dilation. This costs at most $C_{\rm num}\varepsilon\Delta$ in either potential. Choose it below a small fraction of both the trigger margin and $(1-e^{-a\Delta})/4096$ for the corresponding damping, with separate rates on active and discounted rows. No estimate of a commutator or lower singular value of the compressed transfer enters here.

\section{Dissipation and the cumulative rank bound}\label{optical:rank}
\subsection{Recurrences, flags and gaps at the proposed choice}\label{part-C-K-7}
For every actual normalized column or row power take the boundary barrier $B_j=1/3$, and for optical $B_A=1+\alpha/2$. The preceding drift and endpoint estimates give, for a positive fixed rate $a_j$ and some $b_j<1/512$ on normalized powers or $b_A^{\rm eq}\le1+\alpha/5$ on the optical potential, 
\dsp{C-K-475}{\Phi_{\rm next}\le e^{-a_jt_*}\Phi_{\rm old}
    +(1-e^{-a_jt_*})b_j+\text{propagated primitive and jump errors}.}
 This also holds for the shadow powers at their enlarged stops. To verify it, integrate the ordinary scalar differential inequality with a nonpositive linear drift and then apply the nonnegative radial multiplier at the endpoint. For polynomial and weighted tests the resulting gain per step is at least $c q t_*$ or $c p_0 t_*$ times the initial value, with numerical $c>0$. The additive term is bounded by $(C_{\rm num}(1+L_s)+C_{\rm num}p_0 C_G/K_W^2)t_*+O_*(t_*^2)$ for the exponential column, by the weighted packet analogue with $C_w$ and a numerical enlarged inner cap for the packet, and by $C_{\rm num}(1+L_s)t_*+O_*(t_*^2)$ for the polynomial test. Taking the rates a fixed fraction of these gains and choosing the powers and inner denominators large gives the desired equilibrium with slack. For the unweighted tests the drift inequalities already have positive damping. At a partial ordinary interval the missed radial decrement costs at most $O_*(t_*)$ in this upper comparison. Across complete blocks the extra right changes in \eqref{formula:C-K-444} can be absorbed in the inward constant for the shadows, with the prescribed slack in Section~\ref{part-C-K-6.3}. Equivalently the discounted sum of these errors at any prefix is at most $C_{\rm num}\varepsilon\Delta/(1-e^{-a_j\Delta})$ plus one such error. No factor equal to the number of checks is needed for stochastic tolerance. For each prescribed endpoint the damping of earlier increments is nondecreasing from zero to at most one as their time approaches that endpoint, so integration by parts bounds their total by twice the maximum of the undamped primitive. This remains true for prefixes and any interval starting at a previous reset, using differences of primitives. This is a pathwise argument after the increments are taken.

At \eqref{formula:C-K-445} the left leg contracts the column tests in the new measure since $\alpha^2\phi_r(x/\alpha)\le\phi_r(x)$ and $\alpha^2 x/\alpha\le x$ for $0<\alpha\le1$. The right contraction decreases the spherical potential. For the optical potential use the contraction in the input and for rows the contraction on outputs. The additional scalar costs $C_*r_a/n$ at this label only. For shadows the copied scalar error costs the same in the new norm. All other additive changes cost at most their norm times a fixed constant. Indeed $0\le\phi_r'\le1$ and $1,w\le C_*W^2$, and the log integral is Lipschitz in the supremum distance of the tests. The same estimates cover the jumps from the actual measure on the shadow. Per window the total extra error is bounded by 
\dsp{C-K-476}{C_*(S_*,\Delta)(v+\sqrt c)+C_*\sum_{\rm window}r_a/n
       +C_1'/\sqrt k+o(1),}
 with the right-coordinate inflation already treated separately, and constants on the return terms independent of large $k$ for regular and optical jumps. For the shadow measure the remaining near-controlled relative variation is at most $C_*\sqrt{E_{\rm win}}/n\le C_{*,D'}\sqrt c$ by \eqref{formula:C-K-452}, taking the supremum of the \textbf{coefficient norm} over outputs before time Cauchy--Schwarz. For the far measure derivative use Section~\ref{part-C-K-4.5} on the mask. There are only $O_{S_*,\Delta}(1)$ end interventions in a window and the sparse errors are exponentially small at every check. The sum in \eqref{formula:C-K-476} uses the provisional ceiling on performed pulses only. At block repairs involving packet rows the cap-unit tolerance $v$ may be chosen after $k$. At switches all new packet coordinates have zero shadow, so no unsuppressed external return jump is required on those rows.

On the first law until the first flag at the label in a block the actual near canonical scalar primitive is bounded by $C b$, with the first likelihood drift included. The bounded overlap of near tiles and the two signs give this statement simultaneously for all prefixes. Far errors are covered by Section~\ref{part-C-K-4.5}. Choose 
\dsp*{C-K-477}{0<\nu_j<\tfrac1{10}(1-e^{-a_j\Delta})(B_j-b_j)}
 also small compared to the gap from $B_j$ to the enlarged stops. Trigger at a pre-pulse check if $\Phi_j>B_j+\nu_j$ at a nonfinal check, or $\Phi_j>B_j-\nu_j$ at the final check, always after clearing and using the final multipliers of that check. The errors of \eqref{formula:C-K-475} through a block, excluding any as yet unperformed pulse, can be made $<\nu_j/2$, including the right inflation allowance for the end transition when needed. Thus a label with no flag so far never triggers. The primitive bound is unnecessary for already flagged labels. At every check with no trigger for a test, it remains under its trigger level plus the allowed small jumps. Between checks use Section~\ref{part-C-K-4.5} and the small cutoff omission to stay inside its enlarged actual cap. At a final nontrigger the reserved margin $\nu_j$ pays for all remaining interventions, including the scalar at a pulse triggered only by other tests. If a label triggers, use the following choices on the actual pre-pulse data.

\begin{itemize}
\item
For a regular trigger select successive orthonormal input witnesses from the remaining complement whenever any actual column power exceeds $1/8$ or $e^*A e>1+\alpha/3$. Use both orientations and the cutoff in the exponential test. A countable dense list in a measurable orthonormal basis of the complement suffices for strict inequalities. After selection the entire remaining sphere satisfies these bounds by continuity.

\item
For each triggered packet map take the left singular vectors above $1/\sqrt8$ in either of its cap-normalized matrices, using both lists if both tests apply. Use spectral subspaces or measurable orthonormal bases within them. The combined pulse uses the span of those vectors and all regular witnesses. Its complement lies in every relevant good complement.

\end{itemize}
On the good complement the regular bounds just proved hold before applying the input scalar. The remaining input after contraction has length $\le s_{\rm p}$ on the bad span, costing $O(s_{\rm p})$ by the input derivative bounds at fixed caps. On a selected row the good output has normalized norm at most $1/\sqrt8$ and the bad output norm after contraction is at most $s_{\rm p}$ times its enlarged cap. Taking $s_{\rm p}$ small, then the provisional rank fraction and errors small, gives strict slack below each required barrier. Nonselected tests only incur the scalar and residual costs just estimated. No flag is needed outside the original cumulative flag set. This proves the actual recurrence assuming the prospective rank is affordable. The following argument tests affordability before applying it.

Under the second law the shadow potential primitives all have bracket $\le C_*/n$ on a window by Section~\ref{part-C-K-6}, with no need for a likelihood certificate for the shadow itself. With conditional probability $1-o(1)$ their maxima are below any prescribed small fixed tolerance on all windows. Stop on reaching an enlarged cap, on competing actual stops or on the action cutoff of Section~\ref{part-C-K-3}. The bounds \eqref{formula:C-K-475}--\eqref{formula:C-K-476}, the contraction inequalities at each jump and the additional $G$ test show that the enlarged shadow caps cannot be the first lost. Indeed start at the projected actual caps, bound the normalized power potential by its initial value plus the error allowance and the small equilibrium, and use a spherical approximation error $<1/512$ in these powers, and a fixed small fraction of $C_G$ for the auxiliary power. If the first exit were at a jump the same estimates apply directly by contraction and the bounded additive norm applied to the pre-jump data. Choose the lookback $S_*$ long enough that $e^{-a_jS_*}$ times each initial enlarged value is $<1/512$, and allow the separate optical lookback of \eqref{formula:C-K-473}. If the window starts at initialization use the strong initial cap instead. With \eqref{formula:C-K-476} and the primitive tolerances sufficiently small, every shadow normalized regular power is $\le1/32$, and the packet norms are $\le S/\sqrt{32}$ and $\le X_w/\sqrt{32}$, throughout each target, including its last pre-pulse selection. The shadow estimates apply for every selection after any number of preceding flags and interventions. These are simultaneous conditional statements at a single label, stopped on the successful additional action budget. No conditional independence of the selected inputs or upcoming witnesses is used.

\subsection{Joint dissipation and the prospective bound}\label{part-C-K-8}
Set $D_Y=1_{J_*}Y-Y^0$ separately in the two orientations and $D_Z=Z-Z^0$ for each packet row. Include the response $D_A$ of \eqref{formula:C-K-473}. In the two regular column spaces use the auxiliary measure 
\dsp*{C-K-478}{d_b^0(t)=d_b(\text{window start})\prod_{\rm pulses\ through\ }t\alpha_b^2 .}
 Use the new factor for post-pulse values. The measure is constant during ordinary times. It is comparable in both directions to the actual $d(t)$ on this fixed window by Section~\ref{part-C-K-4.5}, the deterministic height change, and the controls on nonprincipal measure jumps. These comparisons are first-law preconditions at every output. Track the sum 
\dsp{C-K-479}{\mathscr E=\sum_\pm \|W D_Y^\pm\|_{{\rm HS},d^0}^2+
 \|D_A\|_{\rm HS}^2+
 \sum_{\rm rows}\left(\|D_Z\|_{\rm HS}^2/S^2+
           \|D_Z L_a\|_{\rm HS}^2/X_w^2\right),}
 omitting the weighted term for the auxiliary row. All comparisons start with zero differences on each window. During ordinary time the differences have finite variation. The ordinary homogeneous terms are zero in regular columns and contractive in the optical and packet parts, since the left dissipative operators commute with multiplication on the right as maps on the rectangular space. The forcing consists precisely of the removed near responses, of total norm variation 
\dsp*{C-K-480}{V_0\le C_*\sqrt{E_{\rm win}/n}}
 by \eqref{formula:C-K-461}, \eqref{formula:C-K-463} and the whole-map estimates of Section~\ref{part-C-K-4.4} with the bounded length and measure comparison. In particular the factor $1/\sqrt n$ acts on the full Hilbert--Schmidt norm of the derivative, before any choice of witnesses.

At each weight change the norms decrease. At \eqref{formula:C-K-445} the regular left action has squared norm bounded by one in the successive $d^0$ measures, since the measure gains $\alpha_b^2$ and the squared leg costs at most $\alpha_b^{-1}$. In the other spaces the shadow propagated $S_a$ exactly, with the scalar error copied additively, or used the pure congruence on $D_A$. For a retained right update \eqref{formula:C-K-444} multiplies the energy by at most $(1+\varepsilon\Delta)^2$ on the affected terms. Deletion of input coordinates decreases the norms. Each new summand of dimension $j$ contributes at most $C j$ to the energy by the actual operator caps, with no cross term since the domain is an orthogonal direct sum invariant under $L_a$. In particular this remains true when old and new ranges have substantial overlap or a right change depends on the observed noise. No loss occurs at a copied additive perturbation.

Divide $\mathscr E$ by the running product of the squared inflation bounds, between 1 and a fixed $C(S_*,\Delta)$, using the largest required inflation at a simultaneous transition or the product over its finitely many stages. Let $R$ be the supremum of the square root of this divided energy on the window, $J$ its total charged added dimension. The energy inequality between jumps and the orthogonal additions give 
\dsp{C-K-481}{R^2\le2R V_0+C J,\qquad
 \sum_{\rm pulses}(\mathscr E_--\mathscr E_+)
        \le C_*(V_0^2+J).}
 For the second inequality telescope the divided energy, bounding the increases by $2R V_0+CJ$ and then restoring the fixed product. Evaluate the pulse decrease only over its principal actions, with all other changes ordered separately.

For a regular power witness $e$ the difference of the actual and shadow tests on the mask is at least $1/8-1/32-o(1)$. Outside $J_*$ the actual cutoff vanishes, and the omitted polynomial or unweighted powers are exponentially small by the full $W$ bound. Since $0\le\phi'\le1$, the test difference is at most $C_*\|W D_Y e\|_{2,d^0}$ by Cauchy--Schwarz. For an optical witness use \eqref{formula:C-K-473}. Each therefore contributes at least a fixed positive squared length in one of the regular or optical terms. Right contraction costs exactly $(1-s_{\rm p}^2)\|D P_a\|_{\rm HS}^2$ for each such difference in its own norm, before any further contraction on the left. The regular witnesses are orthonormal and all lie in $P_a$. Thus their total count times a positive constant is bounded by these decreases.

For a packet singular witness $f$ the corresponding normalized adjoint difference applied to $f$ has norm $\ge1/\sqrt8-1/\sqrt{32}$. Left contraction costs exactly $(1-s_{\rm p}^2)\|P_a D\|_{\rm HS}^2$ in that normalized term. The singular vectors in a single list are orthonormal and each list has its own term in \eqref{formula:C-K-479}. Summing bounds the sum of these counts regardless of intersections between lists. The combined rank is no larger than the sum of all counts. Even at an excessive final choice, apply just the virtual right contractions in the regular and optical terms and left contractions in the packet terms at the final pre-pulse weights. Inequality \eqref{formula:C-K-481} still holds. It uses no scalar comparison, dispersion or measure change from an unperformed pulse.

Consequently the ranks chosen on a target sum to at most $C_*(E_{\rm win}/n+J)$. Assign each check to one target only. Bounded overlap and \eqref{formula:C-K-447} now give, through the attempted choice, 
\dsp*{C-K-482}{R_a(t)\le C_*\left((2C_{*,D_{\rm fail}}+32D')c M^2/n+J_a^{\rm add}(t)\right).}
 All these inequalities hold together with conditional probability at least $7/8-o(1)$ under the assumed event of a larger first excess, a contradiction. In particular the energy argument spends no amount per time step for old ambient columns and does not multiply the horizon by a full-horizon action.

\subsection{Quantifiers and remaining checks}\label{part-C-K-9}
Fix the optical and lower thresholds, numerical cap enlargements including $C_G$, the accuracy of the sphere potentials, then $L_s$. Choose fixed even $q>122$, $p_0>200$ sufficiently large for \eqref{formula:C-K-475}, and the compactness tolerances of \eqref{formula:C-K-470} and the long part. Choose $\epsilon_1$ sufficiently small, $R_1$ large, $\delta_0$ small and the background rate ceiling $\theta$ small with these bounds. Choose $K_W$ large, $R_0$ large then the slopes small for \eqref{formula:C-K-460} and the packet split. Choose $C_w$ large for \eqref{formula:C-K-474}. Use fixed $\Delta$ and the permitted spatial slope losses. Choose $\lambda_0\ll\theta$, $t_0$ small for the unweighted active residual. Take $\mu$ small compared with $\lambda_0$ and the geometric constants of \eqref{formula:C-K-444}, then $\beta$ small as required for the external estimates, then $\kappa\ll\beta$. Set $C_0\ge\lambda_0/(\kappa t_0)$. Now the required $b_A,b_0$, lookback and activation margins can be fixed. Take $\epsilon_2$ sufficiently small, $R_2$ large for \eqref{formula:C-K-470}, then $K$ large for \eqref{formula:C-K-463} and Section~\ref{part-C-K-5}, finally $k$ large. In particular the low part in \eqref{formula:C-K-462} and the regular and optical return impulses fit the fixed tolerances. The limiting angular constants used to choose $k$ are independent of large $k$. The $o_*(1)$ terms and control constants can depend on it.

Take $\zeta$ small enough for the row Gibbs cost, the right negative tolerance $\epsilon'$ sufficiently small after $C_0$, and the upper tolerances in \eqref{formula:C-K-444} in their respective damping margins. The unweighted lower comparison puts no condition $\mu\ll\kappa$. Fix $e_*,v,b$ and the remaining primitive tolerances, then the positive first-likelihood and sparse exponents, with the provisional fractions small enough also for the scalar costs and crude frame estimates. Fix the common $s_{\rm p}>0$ sufficiently small before choosing the provisional fraction for the inverse-frame budget. Decreasing the fractions does not force a decrease of any coefficient tolerance calculated at the original enlarged caps. The constants in \eqref{formula:C-K-447} and the list and union bounds are fixed before $c$. In particular choose $c$ so the right side of \eqref{formula:C-K-442} is strictly below the provisional fraction times $n$, the actual local dimensions fit the padded spaces, and the $O_*(\sqrt c)$ errors fit every stated margin. The pulse cost in $\log\|J_a^{-1}\|$ is then $\le |\log s_{\rm p}|\,R_a(t)$ and the summed principal log normalizations are $O_*(R_a(t)/n)$.

Take $D'>D_{\rm fail}+5$ for the single-label conditioning, increasing it further for any prescribed additional fixed-power unions. A fixed label has a single lower failure event and a single cumulative rank failure event up to the competing stops. The conditional argument implies probability below $e^{-D'cM^2}$ for each. There are $kV$ labels and polynomially many ordinary grids, with $\log V\le cM^2$. The direct short-time estimates have failure $\exp(-c_* n/t_*)$ before unions, and the scalar log estimates allow the fixed multiplier in their tolerance to be increased. These give the claimed exponent after decreasing $c$. The primitive events from outside this component must separately be supplied at their own required exponent or included as competing stops. In particular no global good event is divided by the small conditional probability to infer a new centered bound.

The first-exit order is as follows. On ordinary prefixes use prior enlarged caps and Section~\ref{part-C-K-4.5}. Apply \eqref{formula:C-K-441} to improve $X$ under only the original upper cap. Use that improvement for the upper barrier and the first prospective rank test, with all actual past impulses and the current clearing included. After \eqref{formula:C-K-442} admits that selection, use \eqref{formula:C-K-445} for its action and the remaining margins for end repairs, right updates and cohort changes. The lower count treats each of those operations in the stated order. The estimates extend to the first competing threshold by continuity on ordinary pieces and by the actual transition inputs at jumps. This proves \eqref{formula:C-K-441}--\eqref{formula:C-K-442} without a continuation assumption on those conclusions. The external tasks remaining for use on the native ensemble are exactly the incoming estimates listed in Sections~\ref{part-C-K-1}--\ref{part-C-K-2}, with their own admissibility and probability proofs.

\chapter{Transfer and return of signed corrections}\label{ch:returns}
Each correction is recorded with its sign and returned after
a bounded time. We follow the sources through the overlap of two
successive cohorts, control the inverse required at the return and
then verify the scalar shift for the entire returning family.

\section{Source cohorts and their evolution}\label{p:C-S}
\hypertarget{chap-C-S}{}
The estimates in Section~\ref{part-C-S-2} are inputs to a deterministic implication. Sections~\ref{p:C-M}--\ref{wave:bounds} and Chapter~\ref{p:C-L} give the ordinary comparisons, Section~\ref{p:C-D} gives the correction and Section~\ref{p:C-R} is used only after Section~\ref{part-C-S-8} supplies its incoming bounds.

\subsection{Statement and tolerances}\label{part-C-S-1}
Use the chronology, units and lists of Sections~\ref{part-C-J-2}--\ref{part-C-J-5}. For physical inputs $P,Q$ put
\dsp*{C-S-483}{Z^\pm(P)=d^{-1/2}RG^{(*)}P,\quad T_{PQ}=P^*GQ,\quad B_P=\Im T_{PP},\quad K_P=\Sigma_P+T_{PP}.}
 A density wave is in $L^2(d)$. Its counting representative is $RG^{(*)}P$. Both Grams equal $B_P$. Write $C=RGR^*$ in counting coordinates, with the same letter for its density realization. At a field with absorption $R^*R$, $\|C\|\le1$. A source $P_i$ has its physical support in a unit birth cell, or a bounded enlargement for an entrance bond. Its signature is a Hermitian involution. Keep its center even under right mixing. All calendar choices, grids and enlargements below are fixed in advance.

Fix $0<\Delta<1/4$, $H=h_1 M+O(\Delta)$ a multiple of $\Delta$, $s_j=\sigma\exp(j\Delta/256)$ as in Section~\ref{part-C-J-3}, with the relative tests in \eqref{formula:C-S-488}. Use 
\dsp*{C-S-484}{w_s(r)=(1+(r/R_0)^{p_0})e^{sr},\qquad p_0>200,\qquad
 \eta_* =e^{-d_*M},\qquad \eta(t)=e^{L_0-\mu t},\qquad L_0+L_e=\mu H.}
Follow the waiting and return order of Section~\ref{part-C-J-2}, including
entrance bonds and the final incomplete interval. At active age
$0\le t\le H$ normalize on each entire component connected at
distance $M^{12}$ at its return scale. Put $S=K_0/\sqrt{k}$,
$X=C_wS$ and use the following rows.

\begin{itemize}
\item
For the active physical matrix $P_A$ use $\widehat Z^\pm=Z^\pm(P_A)S_t$, with $S_0=(B_A(0)+e^{2L_0}I)^{-1/2}$, updated in Section~\ref{part-C-S-6}. In formulas with $S_t$ the subscript always indicates a basis.

\item
For waiting $P_i$ use both orientations divided by $D_{\rm raw}e^{\beta(s-s_i^{\rm birth})}$, with $s$ ordinary time, $D_{\rm raw}=e^{8\gamma M}$. Use the minus wave of the dual $Q_i$ divided by $D_i e^{\beta(s-s_i^{\rm birth})}$ from Section~\ref{part-C-S-5}.

\item
For an auxiliary active pair use $Z^\pm(P_A)S_b/(D_b e^{\beta t})$, $S_b=(I+B_A(0))^{-1/2}$. Section~\ref{part-C-S-7} specifies a local implementation and Section~\ref{part-C-S-9} specifies the denominator. This pair needs only the unweighted row test.

\end{itemize}
The caps are $S$ and $X$ on $Z_a$ and $Z_a L_a$, $L_a=[w_{s_{\rm p}}(\rho_{aj})]$ on the input centers. Test each required orientation, or concatenate the bounded number of orientations in the angular comparison, using the corresponding numerical enlargements. Second norms refer to each orientation separately.

\textbf{Claim.} Under Section~\ref{part-C-S-2}, throughout every admitted prefix the above caps hold with slack at checks. Each active map has second norm $\le 1+o(1)$ at boundaries and $<2$ inside. Each discounted family has second norm $<2$. The spatial families have the future-square estimates of Section~\ref{part-C-S-4}, giving cell column bounds with a constant fixed before $K_0,k$. The changes satisfy Section~\ref{part-C-S-6} on the tested lists, the independent lower right estimate \eqref{formula:C-S-512}, and the dimension and injection requirements in Section~\ref{part-C-S-6}. Every new component, after the old return, has inverse norm $\le\mathcal E$, where a fixed finite number of enlargements is allowed in 
\dsp{C-S-485}{\mathcal E=\exp\{C(\gamma M+\beta H)+C_*cM+O_*(1+\log M)\}.}
 The same estimate holds during its active life. At full return the normalized joint inverse has both signed norms at most three at $s_9$ and the rows satisfy Section~\ref{part-C-R-1} at $s_{10}$. After the comparison scalar shift the normalized inverse has both signed norms at most four at $s_8$. The next activation starts with exponentially small spatial test values and a freshly bounded auxiliary pair. These bounds renew with the same constants at every epoch.

In \eqref{formula:C-S-485} $C$ is independent of $\beta,\gamma,c$ and $C_*$
may depend on fixed tolerances, including $\beta$, independently
of $M,c$. Use the order in Section~\ref{part-C-J-3}. In particular choose
$C_w,Y$ before $K_0,k$, $\mu$ for Section~\ref{part-C-S-6} and Section~\ref{part-C-S-8}, then
$L_e/L_0<1/20$, $\beta H\ll L_e$ with all factors in \eqref{formula:C-S-485},
and $\kappa\ll\beta$. Fix the additive errors and projection
precision before $d_*,h_1,\gamma,c$ so that
\dsp*{C-S-486}{\log\mathcal E\ll L_e,\qquad C_*H\ll d_*M\ll\delta M/100}
 for the crude physical costs below. Only coefficients of $H$ from the bounded clock, scalar ratios, the provisional pulse budget and the near-identity basis factors are needed in this last condition. The constants multiplying $cM$ may be paid by decreasing $c$ last.

\subsection{Initial inequalities}\label{part-C-S-2}
All inputs are needed only while the other enlarged stops hold, including on a competing first prefix. The local sources for these inequalities are Section~\ref{part-C-M-1} and Sections~\ref{part-C-M-4}--\ref{part-C-M-6}, Chapter~\ref{p:C-L} for the list and sparse inputs, Section~\ref{p:C-D} for the regular KKT and scalar inputs, and Sections~\ref{part-C-R-2}--\ref{part-C-R-3} for the return shift once the incoming hypotheses of Section~\ref{part-C-R-1} have been verified. The fourth and regular guards and the prospective rank estimates are competing stops. A pulse requiring more than the provisional rank is tested virtually on its pre-pulse data by the separate rank argument. The present implication runs through all pulses within that budget.

\begin{enumerate}
\item
Use the list bounds on the enlarged deterministic grids of Section~\ref{part-C-J-5}, including the time unions, initial bonds, and the proposed last operations. In particular $\sum a_l\le C_*cM$ on any such history, where $a_l=0$ on an unmarked enlarged list at block $l$ and otherwise $a_l=1+\sum_i A_i^2$ there. $A_i$ denotes the displacement cost in \eqref{formula:C-A-262}. Unmarked local costs are exponentially small. Use $\max_i A_i\le C_*\sqrt{cM}$, the entrance bounds in Section~\ref{part-C-J-4}, cell packing and unit mass upper bound $Ck$. Assume the temporal bound \eqref{formula:C-J-15}, the bounded ordinary clock, fixed pulse contraction $s_{\rm pulse}>0$, and provisional cumulative pulse fraction $\zeta_{\rm pulse}$ with $\zeta_{\rm pulse}|\log s_{\rm pulse}|/k\ll h_1$. The latter fraction can be arbitrarily small after all fixed angular tolerances.

\item
Use the regular Section~\ref{part-C-A-1} directional columns in both orientations at the contemporaneous regular second slope, and the directional fourth bound $e^{\gamma M}$ at the regular fourth slope. Enlarge by fixed factors at a proposed operation. For each clearing or pulse use the \textbf{old exterior legs} estimate in Section~\ref{part-C-L-9} in both orientations, namely directional second columns of $R_-(G_+-G_-)R_-^*$ bounded by $e^{-\delta M/100}$ with the reserved regular weight. Use the exact legs in Section~\ref{part-C-S-3}. At an ordinary end repair use the minimizer in Section~\ref{part-C-D-3} including the four adaptive rows whose squared costs are $\le C_* A_i^2$ by Section~\ref{part-C-D-3}, and the scalar correction of Section~\ref{part-C-D-5} in the old frame with 
\dsp*{C-S-487}{\|e\|_{\rm loc}:=\sup_i\|1_i e\|_{2,d}+\|\Im e\|_\infty\le C_*\sqrt c.}
 For the unmarked comparison it suffices to take this last uniform bound sufficiently small relative to $\beta\Delta$ after all fixed constants. At a return, first verify \eqref{formula:C-R-535} on the full returning space as in Section~\ref{part-C-S-8}. Section~\ref{part-C-R-3} then gives the scalar shift $e=(\nu_{\rm after}-\nu)/y$ with $\|e\|_{\rm loc}\le C_*c$. Its comparison inverse is $G_e=(G^{-1}-R^*[e]R)^{-1}$, $R_e=[\sqrt{1+\Im e}]R$. Regular continuation past interventions is a separate estimate.

\item
The following are the ordinary continuous-path inputs on each block. Include the actual drift of the adopted law in the primitives. They are sums of the ordinary increments on the intervened trajectory, omitting all jump increments. Freeze the right bases and initial discounts in compression tests. On any prescribed enlarged history list let $P$ contain all active and already born waiting physical columns, and $F=(B_P(0)+\eta_*^2I)^{1/2}$ at this block start. Here and in these tests $0$ denotes the start of the block. At every prefix require 
\dsp{C-S-488}{\begin{aligned}
 \|F^{-1}(\delta_o B_P)F^{-1}\|&\le \epsilon_o\Delta,\\
 \|Q^*(\delta_o G^{(*)})P F^{-1}\|&\le1,\\
 \|\delta_o B_{P'}\|&\le\epsilon_o\Delta,\\
 \|1_i\delta_o T_{P'P''}1_j\|&\le\epsilon_o\Delta\,e^{-s_{14}\rho_{ij}^{\rm end}} .
 \end{aligned}}
In the second test use a left discounted raw or dual map, or $M^{-D_{\rm aux}}$ times the discounted auxiliary, $D_{\rm aux}\ge8$ fixed, in the required orientations. The third test is separate for the frozen active and the discounted families (the auxiliary can use the first test). For the dual minus row the second test needs only $G$, with that minus wave on the left. The last line is for the pairs active/active, active/discounted raw waiting and the reverse, with full spheres on end-grid source cells. It suffices to test pairs at distance $\le M^6$ at the end. The arbitrarily small fixed $\epsilon_o$ is chosen after the desired end errors. By Lemma~\ref{ini:sphere} and Section~\ref{part-C-M-6}, mesh $r<1/4$ with
tolerances multiplied by $1-2r$ suffices. There is no repeated use of $M^{D_{\rm aux}}$ on raw or dual rows.

\item
For every future unit square $Q$ of centers through the end of that phase, including bounded grid enlargements, use the entire present subspace $1_Q$. In the square test let $Z$ include the actual discount and use the continuously varying weight $W_Q(b)=w_{s_{\rm p}}(\mathrm{dist}(b,Q)/\ell)$. On each unit input of a fixed $\Delta/100$ net, require drift of $\|W_Q Z1_Q x\|_2^2$ at most $-Y^2$ whenever the norm lies in $[3Y/4,2Y]$, and absolute ordinary martingale primitive at most $\Delta Y^2/100$ on every prefix. This is the scalar differential test in Section~\ref{part-C-M-4} with a constant $Y$ fixed before $K_0,k$. No estimate on the number of output cells in $Q$ enters it.

\item
For local angular tuples use the interior oscillation in Section~\ref{wave:row} $\le e_*$ in units of either cap, freezing the microstep weights, and the following scalar inequalities for the normalized squared spherical log integrals $\Phi$ on the fixed padded sphere. Use spherical accuracy at most $1/64$ in normalized squared units, or any stronger precision required for shadows. For unweighted rows take drift $\le-a\Phi+a/1024$, with $a=\lambda_0/2$ on active maps and $a=\beta$ on discounted ones. For the weighted test with frozen multipliers use drift $\le C_{\rm num}$, with $p_0$ sufficiently large compared with this numerical constant. Until a near flag, the two-sided primitive for each potential is at most $\epsilon_{\rm ang}$, arbitrarily small fixed. Take $e_*<1/50$, decreased as needed by the ordinary comparisons. After a flag the pre-pulse rule in Section~\ref{part-C-L-7} still applies on every check. No martingale bound after the flag is needed for these pointwise tests.

\end{enumerate}
Use the lists of Section~\ref{part-C-J-5}.
The $M^{14}$ component bound there allows a single enlarged grid
box for each next-return box and all neighboring active components.
This reaches back at most three epochs. Keep the fixed-lifetime,
future-square and angular lists distinct. The full sphere estimate
on an enclosing box restricts by zero extension also in the starting
metric of \eqref{formula:C-S-488}.

\subsection{Spatial rules, omitted inputs and sparse operations}\label{part-C-S-3}
Write $[D]_u$ for the maximum of its unweighted norm and all signed conjugations by $e^{\pm u\rho_{a\cdot}}$ at the indicated scale, with the same anchor on domain and range. Then $[D^*]_u=[D]_u$ and 
\dsp{C-S-489}{[D]_{\theta u}\le\|D\|^{1-\theta}[D]_u^\theta,\qquad 0\le\theta\le1.}
 This follows from three lines on scalar matrix elements since imaginary powers are unitary. Unit-cell block bounds $C e^{-u\rho_{ij}}$ imply $[D]_v\le C_{\rm geom} C$ at $v<u$, by the scalar Schur test on cell norms. The same proof works for either sign of the weight $w_v$ and distance to a set, using the triangle inequality and absorbing the polynomial in the gap. Conversely use the anchor of the input cell in $[D]_u$ to get the block bounds. Constants count cells, regardless of multiplicity of coordinates. A pointwise row at the stronger slope gives $\|Z_a 1_i\|\le C X/w_u(\rho_{ai})$. For second norms the cell estimate will come from a square, avoiding any factor from integrating a pointwise bound against mass $O(k)$.

Use the slopes in Section~\ref{part-C-J-3}. The growth rate at most $1/16$
is below $\dot\ell/\ell=1/2$. The $O(M^{-4})$ losses per check
and $M^{-6}$ separation leave packet and fourth slopes above
$s_{15},s_{16.5}$ after the last pulse. All subsequent slopes
fit the preceding block since $s_{17}e^{-\Delta/2}<s_0$. Reset
to $s_0,s_1$ only after completing all end operations.

Here is the crude bound needed at the \textbf{start} of a block. The physical maps in counting units $R^{-*}P_i$ have norm $\le e^{C_*H}$ throughout their two epochs. Indeed their birth costs are $\mathrm{poly}(M)e^{5\gamma M}$ by Section~\ref{part-C-S-5} and Section~\ref{part-C-J-4}, and frame ratios over the life cost $e^{O_*(H)}$ from $h,y,J$ and the allowed pulse losses. Discounted dual maps have the same bound by Section~\ref{part-C-S-5}. On any current cell there are at most $O_*(M)$ overlapping columns by the lists, so the same crude bound holds on the full unmixed sum with either signed conjugation at any bounded slope. The support radius in current units is bounded. For active $S_t$ retain $[S_t]_{s_2}\le e^{O_*(H)}$ at block starts. Section~\ref{part-C-S-9} initializes it. The next copy follows by multiplying the past basis at the larger scale by the right change in Section~\ref{part-C-S-6}, costing $1+C_{\rm geom}(\mu+\epsilon')\Delta$ per step by \eqref{formula:C-S-489}. The same crude bound is available just after the update at $s_{12}$. This induction uses only completed updates. Throughout the next block the physical packet exponent is strictly below the preceding $s_2/\ell_{\rm start}$ and the current regular exponent, with uniform gaps in scaled units, also under microstep freezing. Combining the physical maps with the regular directional row by cell summation proves 
\dsp*{C-S-490}{\|Z_a1_i\|\le e^{O_*(H)} e^{-u\rho_{ai}},\qquad \|1_b Z1_i\|\le e^{O_*(H)} e^{-u\rho_{bi}} ,}
 where $u$ is above the current packet slope. For the unweighted auxiliary use the $O(M^5)$ support of Section~\ref{part-C-S-7}, hence the same unweighted tails at distance $\ge M^6$. Thus omissions at $M^6$ in current units, even with a fixed-factor change of cutoff, cost $o(e^{-M^3})$ in the desired row norms. For an omitted distant spatial pair apply the same convolution to the compression $P_1^{\circ *} C P_2^\circ$ with the two assigned physical coefficient matrices. Taking endpoint differences minus the sparse jumps of \eqref{formula:C-S-492} gives negligible ordinary increments with the end weight. They absorb any fixed volume power and $\eta_*^{-2}$. For temporary subcomponents or separated full components one can use distance $M^4$ or $M^{12}$, respectively, on non-auxiliary maps.

At a sparse operation write $H_c=R_-(G_+-G_-)R_-^*$ in counting units. For any two physical maps the compression difference equals 
\dsp*{C-S-491}{(R_-^{-*}P)^*H_c (R_-^{-*}Q).}
 Pass from an old-leg column bound to a cell operator bound by Cauchy--Schwarz on the input cell (cost at most $C\sqrt{k}$), or use a reverse column for $2\to\infty$ in density. Apply the preceding crude estimates and Schur with the spare slope. In \eqref{formula:C-S-488} and the actual row and square changes the total error per operation is bounded by 
\dsp{C-S-492}{\mathrm{poly}(M)\exp(2d_*M+C_*H-\delta M/100)\le e^{-\delta M/200}.}
 For a square, restrict the input to $Q$ and use $W_Q=1$ there. For a spatial pair the end weight is below the available physical slope throughout. For the auxiliary only unweighted terms are used, so its support diameter costs no exponential. Taking imaginary parts of the exact compression identity gives the \textbf{two-sided} Gram error even where the new absorption decreases strongly.

In counting coordinates the external principal left multiplier is $\sqrt{\alpha_a}S_a^{\rm p}$, up to \eqref{formula:C-S-492}, where $S_a^{\rm p}$ is the pulse contraction and $\alpha_a=\tau((S_a^{\rm p})^2 A_a)\in[1-Cr_a/n,1]$ for pulse rank $r_a$. The density multiplier is $S_a^{\rm p}/\sqrt{\alpha_a}$ since $d'_a/d_a=\alpha_a^2$ up to the same error. Thus square norms contract up to \eqref{formula:C-S-492} and row tests incur only $O(r_a/n)$ at the particular output. Both principal factors are identity for a clearing. Sum \eqref{formula:C-S-492} over all checks. Charge scalar pulse costs at a fixed label by its cumulative budget.

\subsection{Ordinary intervals and checks}\label{part-C-S-4}
At a block start assume active normalization, discounted raw and dual squared second norms at most one, the auxiliary bound of Section~\ref{part-C-S-7}, all square tests at most $Y$ and all angular potentials at most $1/3$. The auxiliary denominator will give even smaller initial values. Work up to the first enlarged stop. All incoming columns are absent until a block endpoint. By \eqref{formula:C-S-488} and \eqref{formula:C-S-492} the regularized Gram stays between $(1\pm2\epsilon_o\Delta)F^2$. On any tested list the absolute Gram changes in frozen active and discounted coordinates are at most $2\epsilon_o\Delta$. For the active full sum the starting Gram is block diagonal up to $o(e^{-M^3})$ by Section~\ref{part-C-S-3} and the $M^{12}$ separation. For the discounted families one may run this estimate on separate fixed collection lists. To obtain a global norm without a covering constant, split centers at distance $M^4$ at the epoch end. Every resulting component fits in a tested list and the off-component Gram is negligible by Section~\ref{part-C-S-3}. The same procedure works on a prefix with only already born coordinates. This improves the provisional second bound two. The auxiliary instead uses the first inequality in \eqref{formula:C-S-488} and the reserve in Section~\ref{part-C-S-7}.

Apply the square comparison of Section~\ref{wave:row} to each net input. Its two
errors are $2\Delta Y^2/100$ for a difference of martingale
prefixes and at most $\Delta Y^2/100$ for \eqref{formula:C-S-492}, including a
jump across $3Y/4$. The squared norm is at most
$(1+.03\Delta)Y^2$ throughout and just before the end repair is
\dsp*{C-S-493}{\le Y^2\{\max(1-\Delta,9/16)+.03\Delta\}.}
 Pass to the operator by dividing squared bounds by $(1-\Delta/100)^2$. These improve the provisional $2Y$ and leave at least $.8\Delta Y^2$ of endpoint slack. Whenever a present unit source cell $i$ is needed, enclose it in a tested square of comparable side (the next grid suffices at an intermediate time). Changing distance to that square to distance to the cell center costs a fixed factor just for this inference. Hence 
\dsp{C-S-494}{\|1_b Z1_i\|\le C_{\rm geom}Y/w_{s_{\rm p}}(\rho_{bi}).}
 The original square norms themselves continue to be tested, without multiplying by the conversion factor.

For the angular margins use the right contraction inequality of
Section~\ref{part-C-M-5} and \eqref{formula:C-M-429} with $p=p_0$. The ratio
$T$ of successive weights is at most $u=1-p_0t_*/5$ outside
$R_0$ by the polynomial ratio $(1+e^{-p_0t_*/2})/2$ and the
decreasing physical exponent. With $s_{\rm p}R_0\le1$ the inner
term in that comparison gives
\dsp*{C-S-495}{\Phi(Z_aL_aT/X)\le u\Phi(Z_aL_a/X)+(1-u)(2e_{\rm nat})^2\|Z_a\|^2/X^2 ,}
 where $\Phi(D)$ uses $\|Dx\|^2$ and $e_{\rm nat}=\exp(1)$. Choose $p_0,C_w$ so that $5C_{\rm num}/p_0+(2e_{\rm nat})^2(2/C_w)^2\le1/256$. Unweighted damping follows directly by integration. Thus on a label yet to be flagged a whole prefix is bounded by 
\dsp*{C-S-496}{e^{-a_j v}\Phi(0)+(1-e^{-a_j v})/128
     +2\epsilon_{\rm ang}+C_*\sum_{\text{pulses at }a}r_a/n+o(1)}
at elapsed time $v$ at a check, with $a_j=a$ or $p_0/5$.
The summation by parts in Section~\ref{part-C-M-7} charges the primitive once per
block. At each pulse first use the principal contraction of Section~\ref{part-C-S-3},
then charge its scalar loss.

Use the triggers $1/3+\nu_j$ inside the block and $1/3-\nu_j$
at its last check, with
$\nu_j<(1-e^{-a_j\Delta})(1/3-1/128)/10$ and total error
below $\nu_j/4$. By Section~\ref{part-C-M-7} only a flagged label can trigger.
After clearing, the common selection of left singular vectors
above $1/\sqrt8$ gives squared norm at most
$1/8+4s_{\rm pulse}^2$ on each triggered test before scalar
and \eqref{formula:C-S-492} errors. Choose $s_{\rm pulse}$ to keep the result below
$1/4$. The untriggered tests retain their thresholds up to the
same errors. Spherical accuracy and interior oscillation then
give strict slack at the actual caps and at least $\nu_j/2$ in
potential for the last operations. Under the enlarged cap two,
an additive normalized error $v$ costs at most $5v$ in potential
by the uniform change in the squared tests. Factoring out
$1+\epsilon\Delta$ before applying right contraction costs at
most $12\epsilon\Delta$. Enlarge these constants for a bounded
number of simultaneous families.

\section{New sources and changes of coordinates}\label{transfer:new}
\subsection{A simultaneous correction and its new sources}\label{part-C-S-5}
Use the single projection of Sections~\ref{part-C-D-3}--\ref{part-C-D-4}, suppressing the counting isometry in products.
Split the displacement $Z_i^0+X_i$ at absolute spectral value
$e^{10\gamma M}$. The high part $X_i$ is supported on labels
$\chi$ of mass at most $m_*=A_*^2e^{-20\gamma M}$ per cell,
where $A_*=\max_i A_i$. For either regular column at $s_{16.5}$,
the restricted second norm by \eqref{formula:C-D-290} is
\dsp*{C-S-497}{\le C_* e^{\gamma M}m_*^{1/4}\le C_* M^{1/4} e^{-4\gamma M}.}
Here the old fourth slope has a fixed surplus over $s_{16.5}$,
so the fourth powers of the weight ratios in the Hölder estimate sum
to $O_*(1)$. Use both rows $w_{\cdot i}C^{(*)}1_i$ and their
$e^{3\gamma M}\chi$ restrictions at $s_{16.5}$, the four adaptive
rows and the adjoints of $1_i ZL_i$ at $s_{15}$. Include the
unweighted auxiliary pair and the raw and dual minus waves.
The horizontal cost in Section~\ref{part-C-D-3} is
\dsp*{C-S-498}{\|Z_i^0 Z L_i\|_{\rm HS}^2
 \le \sum_{b\in i}d_b\,\operatorname{Tr}((Z_b^0)^2)\,\|Z_b L_i\|^2
 \le C_* A_i^2.}
Here $Z_b^0$ is the displacement block and $Z_b$ the wave row.
The bound uses the full horizontal cap and bounded ratios of weights
within a cell. Include remote centers or use the omission bound in Section~\ref{part-C-S-3}.
With the regular rows estimated in the multiplier eigenbases,
\eqref{formula:C-D-296} gives $Y_i=Z_i^0-V_i^0$ with
\dsp*{C-S-499}{\operatorname{rank}Y_i\le C_* A_i^2,\qquad
 \|Y_i\|\le C_* A_i e^{10\gamma M}.}
Set $V=V^0+X_{\rm hi}$, $X_{\rm hi}=\bigoplus_i X_i$.
For a cap $X_0$ (use $S$ without weight),
\hyperlink{calc:C-D-318}{\eqref{formula:C-D-318}} reads
\dsp{C-S-500}{\|V_i^0 Z L_i\|\le C_*\min(\epsilon,A_i)X_0,\quad
 \|Y_i Z L_i\|+\|X_i Z L_i\|\le C_* A_i X_0.}
 The constants on the small-precision terms can be fixed independently of $\epsilon$ by fixing the row rescalings first. The high multiplier estimate uses the pointwise row integral directly. No submultiplicative estimate using $\|X_i\|$ is needed.

\subsubsection*{Restricted inverse and row transfer}
Take $P=CV^0$, $D=CX_{\rm hi}=D\chi$, $J=(I+P)^{-1}$.
In \eqref{formula:C-D-297} the high operator $Q$ is
our $D$ and $B_0=e^{3\gamma M}$. By Section~\ref{part-C-S-3} the estimates at
$s_{16.5}$ give, in either orientation and both signs through $s_{16}$,
\dsp*{C-S-501}{[P]\le C_*\epsilon,\quad [D]\le C_* A_*,\quad
 [\chi P]\le C_*\epsilon e^{-3\gamma M},\quad
 [\chi D]\le C_* A_* e^{-3\gamma M}.}
At $t=1$ the inverse from Section~\ref{part-C-D-4} reads
\dsp*{C-S-502}{(I+CV)^{-1}=J-JD(I+\chi JD)^{-1}\chi J,\qquad \chi J=\chi-\chi P J .}
The only small inverse required here beyond $J$ has
$\|\chi JD\|\le C_* A_*e^{-3\gamma M}$. Apply
\eqref{formula:C-D-300} to a regular column and to
$Y_i$ on the right of $C_V=(I+CV)^{-1}C$. The column costs
$C_*$, or $C_*e^{-3\gamma M}$ on $\chi$. For the second input,
\dsp{C-S-503}{\|e^{s_{16}\rho_{\cdot i}}C_VY_i\|_{\rm HS}
 +e^{3\gamma M}\|\chi e^{s_{16}\rho_{\cdot i}}C_VY_i\|_{\rm HS}\le C_*A_i.}
 All estimates hold also for $C_V^*$ and with the retained step multiplied by any factor in $[0,1]$.

Apply the row estimate following \eqref{formula:C-D-318} to $Z^b=Z-C_V VZ$.
The opposite column restricted to cell $i$ costs
$C_*e^{-s_{16}\rho_{ai}}$, with the extra $e^{-3\gamma M}$
on $\chi$. This pays for $\|L_i^{-1}L_a\|\le C_*w_{s_{15}}(\rho_{ai})$
in \eqref{formula:C-S-500}, giving row change $C_*X_0(\epsilon+A_*e^{-3\gamma M})$.
For $Z_e=(I-C_V[e])^{-1}Z^b$ apply the same row sum with
$\|1_i e\|_2$ on cell $i$. The relative cost of the inverse is
$O_*(\sup_i\|1_i e\|_2)$. The exterior legs and the change of
measure cost $O(\|\Im e\|_\infty)$, giving a total relative
error $O_*(\|e\|_{\rm loc})$.
Use $C_V^*,\bar e$ for the opposite wave and $L_i=I$ for the
unweighted auxiliary.

For a signed weight $D'$ through $s_{14}$ about a point or
square, the gap from $s_{15}$ verifies the two ratio conditions
in Section~\ref{part-C-D-8}. Thus the squared norm
of the conjugated $V^0 Z$ on $x$ is bounded by
\dsp*{C-S-504}{C_*\epsilon^2 X_0^2\sum_{i,j} e^{-2b\rho_{ij}}\|1_j x\|^2
 \le C_*\epsilon^2 X_0^2\|x\|^2}
for some fixed $b>0$. Indeed, on output cell $i$ use
\eqref{formula:C-S-500} with input
$D'_iL_i^{-1}(D'_{\rm in})^{-1}x$. Here $D'_i$ is the weight
at the cell center and is comparable to the weight throughout $i$.
In the same bound replace $\epsilon$ by
$A_*$ for $X_{\rm hi}$, by $\|e\|_{\rm loc}$ for $[e]$ or by
$\sqrt{m_*}$ for restriction of the wave to $\chi$. The reverse
row bound gives $[C_V\chi]_{s_{14}}\le C_*e^{-3\gamma M}$.
For the scalar series use $\|1_i e f\|_1\le\|1_i e\|_2\|1_i f\|_2$.
Together with \eqref{formula:C-S-494}, the \hyperlink{calc:C-D-320}{second norm estimate}
therefore makes the absolute change arbitrarily small also on $1_Q$,
where the input weight is one. Keep the original square with its
decreased weight for the main term.

The compression identity of Section~\ref{part-C-D-8}
in the same frozen coordinates is
\dsp{C-S-505}{\delta T=-(Z_e^-)^*(V-[e])Z^+}
 before any new legs. The left adjoint needs the opposite conjugation. In the high term its restriction to $\chi$ gains $\sqrt{m_*}$ from the new pointwise bound, paying $A_*$. This proves arbitrarily small fixed errors through $s_{14}$ for the spatial compression, including active/discounted pairs and the discounted raw Gram. For the discounted dual Gram use the minus-wave change at the same second weight. In the counting isometry expand $Z_1^*Z_1-Z_0^*Z_0$ and bound its norm by $(2\|Z_0\|+\|Z_1-Z_0\|)\|Z_1-Z_0\|$. In particular the latter is an additive error \textbf{without} a mark multiplier.

\subsubsection*{Nearly invisible inputs and mixed rows}
For the joint physical list apply the local comparison following
the expansion of $T_t f$ in Section~\ref{part-C-D-8}.
Normalize by $\|Fu\|=1$, so $\|u\|\le e^{d_*M}$. The $M^6$
enlargements there are allowed by Section~\ref{part-C-S-2}. By Section~\ref{part-C-S-3} the tail
$o(e^{-M^3})$ remains negligible after restoring the floor.
Only $D$ needs the local maximum because $J$ and
$(I+\chi JD)^{-1}$ have bounded signed norms. Both transfer
directions, including the reverse $I+P+D$, thus cost at most
$C_*(1+\max_{\rm near}A_i)^{C_*}$. On unmarked boxes
$P1_i=O_*(A_i)$ with exponential output decay gives
$1+o(M^{-3})$ before scalar restoration. By Section~\ref{part-C-D-8}
the scalar step, including the distant contribution, costs at most
$1+C_*A_{\rm near}/\sqrt n+o(M^{-4})$ in either direction.
Since $A_{\rm near}\le A_*\le C_*\sqrt{cM}$ and $n=M/k$,
this fits the allowance $e^{\beta\Delta/4}$ for small $c$.

For the mixed estimate use the reversed order in \eqref{formula:C-S-505}, with
$(V-[e])^*q$ paired against the new right wave. For any unit input
$x$ of the spatial left map, the row bound of Section~\ref{part-C-M-4} gives
\dsp*{C-S-506}{\sum_i \sup_{b\in i}|q_b|^2\le C_* \sum_{i,j} w_{ij}^{-2}\|1_jx\|^2\le C_* .}
 Thus the scalar costs $C_*\|e\|_{\rm loc}$. The low and high parts use \eqref{formula:C-S-500}, by the local maximum and the same sum on the input weights, or by the enlarged list squared costs. For the auxiliary only, $O_*(M)$ clusters of radius $O(M^5)$ enlarged by $M^6$ use $O_*(M^{13})$ cells, with negligible tails. The factor $M^{-8}$ covers the square root of this count and a possible $O_*(\sqrt M)$ cost.

Consequently with $N_l(u)=(\|Z_l^+(P)u\|_2^2+\eta_*^2\|u\|^2)^{1/2}$, a full nonbirth step, including the block, sparse changes and end repair, obeys 
\dsp{C-S-507}{e^{-g_l}N_+(u)\le N_-(u)\le e^{g_l}N_+(u),\qquad
 \|Q^*(G_+-G_-)Pu\|\le C_*e^{g_l}N_+(u),\qquad
 g_l\le\beta\Delta+C_*a_l+o(M^{-3}).}
 Use the left conventions of \eqref{formula:C-S-488} and the active auxiliary adjoint test also. Choose $\epsilon_o\ll\beta$ and enlarge the coefficient of $a_l$ for fixed constants on marked blocks. The exponentially small localization error in initial units is absorbed by rearranging against $N_-$, then using the reverse comparison. This proof controls a regularized norm on the whole sphere, including kernel directions. A single final scalar comparison step without a birth obeys \eqref{formula:C-S-507} with an additional bounded log cost. The same estimates on (nonbirth) prefixes follow by keeping only the operations performed.

\subsubsection*{Dual factor and joint injections}
Use \eqref{formula:C-D-323} with
$D_e=[\sqrt{1+\Im e}]$ and $C_e=(I-C_V[e])^{-1}C_V$.
In the old frame $\|Y_i C_e^*\|\le C_*A_i$.
For the old discounted raw and dual minus rows $q$ the identity
used there is
\dsp*{C-S-508}{q_e=q-C_V^*Vq+C_V^*[\bar e]q_e .}
Thus $\|Y_i q_e\|\le C_*A_i$ for the entire old tuple since
the high term in \eqref{formula:C-S-500} gains $e^{-3\gamma M}$ by \eqref{formula:C-S-503}, and
the scalar term uses the post-repair row. In the new frame
$R'=D_eR$, $Y_i'=D_e^{-1}Y_iD_e^{-1}$, the products are
\hyperlink{calc:C-D-324}{$D_e^{-1}Y_i C_e^*D_e$ and
$D_e^{-1}Y_i q_e$}.

Take the factors of Section~\ref{part-C-D-8}. In $Y_i=p_i\Sigma_i p_i^*$
the absolute square roots enter $p_i$ before congruence. Then
$P_i=R^*p_i$, $R^*Y_iR=P_i\Sigma_iP_i^*$ and
$\|R'^{-*}P_i\|\le C_*\sqrt{A_i}e^{5\gamma M}$. For the horizontal
pair $[Y_i'C'^*,Y_i'\mathcal U']$ use only the old discounted
minus rows in $\mathcal U'$, before simultaneous insertion.
Its thin left factor $H_i$ has contractive right factors,
$\rank H_i\le\rank Y_i$, $\|H_i\|\le C_*A_i$. Put $Q_i=R'^*H_i$.
The $M^6$ cutoff costs the error in Section~\ref{part-C-S-3}. At entrance take only the first
block with $\|Y_i\|\le C_*\sqrt{X_i^{\rm entrance}/M}$,
charging each nonzero bond once.

Choose $D_i=C_{\rm inj}(1+\|H_i\|)\sqrt{1+m_i}$ where $m_i$ counts simultaneous nonzero births in a deterministic box large enough to contain each applicable list about $i$, at the known future return length. $C_{\rm inj}$ is fixed sufficiently large. On every required list 
\dsp{C-S-509}{\sum_l\max_{i\ {\rm born\ at}\ l}\log D_i\le C_*cM}
with empty maximum zero. Indeed $\|H_i\|\le C_*A_i$ allows
the logarithmic bound of Section~\ref{part-C-D-8}, and $\|H_i\|/D_i$
still pays for each dual injection. The new regular columns give
row and cell second bounds $C_*\|H_i\|/D_i$ for the dual and
$C_*M^{1/4}e^{-3\gamma M}$ for the raw input. As there, sum
the squared norms on each tested box using $1+m_i$ and apply Section~\ref{part-C-S-3}
to the remote row tails. For any fixed $v>0$ the injected norms
are at most $vS,vX$ on rows and $v$ in the second and square
tests, including at entrance.

\subsection{End coordinates and the induction on completed blocks}\label{part-C-S-6}
Fix any sufficiently small $\epsilon'>0$, after the constants in the lower optical comparison. By \eqref{formula:C-S-488}, Schur from $s_{14}$ to $s_{13}$, \eqref{formula:C-S-492} and \eqref{formula:C-S-505}, the active compression change in the old right basis satisfies 
\dsp{C-S-510}{[D_t]_{s_{13}}\le\epsilon'\Delta,\qquad D_t=S_t^*(T_{AA}(t+\Delta)-T_{AA}(t))S_t .}
 Take $\epsilon_o$ and the KKT and scalar errors sufficiently small. Both orders with one old discounted waiting input satisfy the identical estimate. Weights in \eqref{formula:C-S-510} are at the new length. For $\Im D_t$ use $(LD_tL^{-1}-(L^{-1}D_tL)^*)/(2i)$ for every positive diagonal $L$. This requires both signs.

On each complete active component define 
\dsp*{C-S-511}{\begin{aligned}
 \mathcal R_t&=\{I+\Im D_t-(1-e^{-2\mu\Delta})(I-\widehat Z_t^*\widehat Z_t)\}^{-1/2},\\
 S_{t+\Delta}&=S_t\mathcal R_t .
 \end{aligned}}
 The Gram in this formula is at the \textbf{old} endpoint and restricted to this component. This is exactly $S_{t+\Delta}^*(B_A(t+\Delta)+\eta(t+\Delta)^2I)S_{t+\Delta}=I$. The old Gram has signed bounds $\le C_{\rm geom}Y^2$ at $s_{13}$ at the next scale by \eqref{formula:C-S-494}, \eqref{formula:C-S-489}, and $s_{13}e^{-\Delta/2}<s_0$. This constant is independent of $K_0,k$. The power series in the conjugated norms and the negative sign of the floor give 
\dsp{C-S-512}{[\mathcal R_t^{\pm1}-I]_{s_{13}}\le C_{\rm geom}(\mu+\epsilon')\Delta,\qquad
 \mathcal R_t\mathcal R_t^*\succeq (1+\epsilon'\Delta)^{-1}I .}
 The geometric constant now includes $Y$. For the second inequality use $I-\widehat Z_t^*\widehat Z_t=\eta(t)^2 S_t^*S_t\succeq0$. In particular the lower comparison for a row $Z$ loses at most $\epsilon'\Delta ZZ^*$ before the independently small additive errors. It has no term proportional to $\mu$.

Before taking this right factor the square test still has at least $.7\Delta Y^2$ room at $s_{13}$ by Sections~\ref{part-C-S-4}--\ref{part-C-S-5}. For the added factor the block from source $j\subset Q$ to output $b$ through intermediate cell $i$ gains $e^{-s_{13}(\rho_{bi}+\rho_{ij})}$ by \eqref{formula:C-S-494} and \eqref{formula:C-S-512}, with prefactor $C_{\rm geom}Y(\mu+\epsilon')\Delta$. For cells cut by $Q$ restrict their input. The triangle bound $\rho_{bQ}\le \rho_{bi}+\rho_{ij}+O(1)$ pays for the $s_{11}$ square weight with summable decay on each edge. Schur gives 
\dsp*{C-S-513}{\|W_{Q,s_{11}} Z(\mathcal R_t-I)1_Q\|\le C_{\rm geom} Y(\mu+\epsilon')\Delta .}
 The same calculation for an angular weight uses 
\dsp*{C-S-514}{L_-^{-1}\mathcal R_t L_+
 =(L_-^{-1}L_+)\big(I+L_+^{-1}(\mathcal R_t-I)L_+\big).}
 The first factor contracts and the second has norm $\le1+C_{\rm geom}(\mu+\epsilon')\Delta$ by \eqref{formula:C-S-512} and the gap to $s_{11}$. This also gives the unweighted upper bound. Choose $C_{\rm geom}(\mu+\epsilon')$ small enough that the square change in norm is $\le Y\Delta/20$, the angular potential cost is $\le\nu_j/8$ on active tests and the inverse comparison of Section~\ref{part-C-S-8} holds. These upper costs compete only with active damping of order $\lambda_0$ or larger. Choose $\epsilon'$ separately for the lower optical tolerance. At end repairs the arbitrarily small additive errors in both cap units can satisfy all the other margins including the lower optical one.

There is no right expansion for discounted maps. For the old discounted raw or dual coordinates the frozen additive Gram errors including repair can be taken $\le\beta\Delta/4$ by Sections~\ref{part-C-S-4}--\ref{part-C-S-5}. Inserting fresh columns in their own summand with squared mass $\le\beta\Delta/4$ gives 
\dsp*{C-S-515}{e^{-2\beta\Delta}(1+\beta\Delta/4)+\beta\Delta/4<1 .}
 The component argument in Section~\ref{part-C-S-4} absorbs the negligible tails. The same injection is chosen below the square and discounted angular margins. For an angular list growing at cutoff $M^6$, restrict both sides of the right transfer by coordinate projections. This preserves the two upper estimates as the projections commute with the diagonal weights. Omitted old inputs cost the error in Section~\ref{part-C-S-3} times the full transfer bound. A new input crossing the cutoff has negligible \textbf{actual} row after mixing by the updated spare slope, and all its dimensions are charged. The epoch-long clock list contains whole relevant active components. Its difference from the local angular tuple has negligible row, so the delayed projection comparison extends to that list by continuity at fixed positive regularization. Use \eqref{formula:C-S-512} on the full components for the lower inequality. Each assigned center enters a local list at most once per phase by monotonicity of $\ell$. At an epoch change charge all incoming coordinates again, and the outgoing ones for the lower rank count. At switches with no compatible basis the entire incoming domain is new and its transfer from old coordinates is zero. Total dimensions per label are $\le C_*cM$ by the time-union lists. This is the dimension charge for the pulse-rank argument, independent of the duration of a source.

Thus square and angular entrance margins and the crude basis induction of Section~\ref{part-C-S-3} continue after this block. At a return boundary retain the pre-reset values through $s_{10}$ including \eqref{formula:C-S-494}. All of this is proved before changing the old physical reference by the returning cohort.

\section{Renewal of the inverse at cohort boundaries}\label{transfer:renewal}
\subsection{Unweighted transport and renewal of the inverse}\label{part-C-S-7}
For an active component starting with $\|K_0^{-1}\|\le\mathcal E$ from the fresh estimate below, take $S_b=(I+B_0)^{-1/2}$. For actual tests split this component into pieces connected at distance $M^4$ at activation, of diameter $O(M^5)$. Use only the block-diagonal $B_0$ in forming the tested auxiliary basis. Off-piece entries cost $o(e^{-M^3})$ by the original physical support and regular columns. The identity 
\dsp*{C-S-516}{(I+B)^{-1/2}=\pi^{-1}\int_0^\infty t^{-1/2}(I+B+tI)^{-1}\,dt}
 and the resolvent identity give the same size error in $S_b$ since both Grams are nonnegative. This error remains negligible through the life, even in the initial metric of \eqref{formula:C-S-488}. The tested basis has the local support used in Section~\ref{part-C-S-3} and Section~\ref{part-C-S-5}. Use the exact basis in the following algebra.

Apply \eqref{formula:C-S-507} on the active restriction to obtain 
\dsp{C-S-517}{B_t\preceq E_r^2(B_0+\eta_*^2I),\quad
 B_0\preceq E_r^2(B_t+\eta_*^2I),\qquad E_r=\exp\{\beta H+C_*cM+O_*(1)\}.}
 This holds on all prefixes. Thus $Z_t^\pm S_b$ has second norm $\le 2E_r$, so $D_b\ge 4 E_r$ suffices for that guard, including unweighted mixtures of components by Section~\ref{part-C-S-3}. It needs no mixed estimate. Provided the entrance row requirement on $D_b$ in Section~\ref{part-C-S-9} is met and $D_b$ is of size \eqref{formula:C-S-485}, sum the mixed increments \eqref{formula:C-S-507} with this fixed left basis. Transport each right norm to the terminal prefix, restore the discount and $M^{D_{\rm aux}}$ once per summand. There are $O_*(M)$ terms, so 
\dsp{C-S-518}{\|S_b^*(K_t-K_0)v\|\le\mathcal E(\|Z_t^+v\|_2+\eta_*\|v\|).}
 For any of the signed matrices $K=\Sigma+P^*GP$, $Ku=0$ implies $RG Pu=0$, hence $Pu=0$ and then $\Sigma u=0$. Thus $K$ is invertible. Moreover 
\dsp{C-S-519}{-\Im K^{-1}=K^{-*}BK^{-1}=K^{-1}BK^{-*},\qquad
 \|B^{1/2}K^{-1}B^{1/2}\|\le1 .}
 For the last inequality take the imaginary pairing of $Kv=B^{1/2}x$ with $v$. At activation $\|K_0^{-1}S_b^{-*}\|^2\le\|K_0^{-1}\|^2+\|K_0^{-1}\|$. For $K_tv=w$, \eqref{formula:C-S-518} applied in $K_0v=w-(K_t-K_0)v$ gives 
\dsp*{C-S-520}{\|v\|\le\mathcal E\{\|w\|+\sqrt{\|v\|\|w\|}+\eta_*\|v\|\}.}
Absorb the floor and complete the square, with explicit
constants as in the exponent check of Section~\ref{joint:exponents}, item 3. By \eqref{formula:C-S-517} and \eqref{formula:C-S-519} also $\|K_t^{-1} S_b^{-*}\|\le\mathcal E$. The same conclusions hold with adjoints. On a union of complete components the estimates persist by the $M^{12}$ separation.

At every prefix, writing $B$ in a subscript for the \textbf{waiting} cohort, 
\dsp{C-S-521}{\|S_b^*T_{AB}\|+\|T_{BA}S_b\|\le\mathcal E.}
 At each new birth the first product uses the old fixed-basis minus wave, bounded by $2E_r$ in second norm, times the new physical factor in its birth frame. Later changes use \eqref{formula:C-S-507} on the joint list restricted to the waiting right input, whose norm is bounded by $2D_{\rm raw} e^{\beta H}$ by Sections~\ref{part-C-S-4}--\ref{part-C-S-6}. Use the adjoint test for the other product. Sum the polynomially many terms on the list as in \eqref{formula:C-S-518}. All estimates are local to a list containing the active components around the waiting component at its eventual return length. Distant blocks are negligible by Section~\ref{part-C-S-3}, including the auxiliary support allowance. No recurrent mixed inequality on a waiting row pays an auxiliary polynomial.

\subsubsection*{Fresh inverse, independent of the preceding inverse bound}
At a completed epoch, once Section~\ref{part-C-S-8} has established the incoming inverse bound, use Section~\ref{part-C-R-3} to compute the scalar shift. In the inverse algebra apply this shift \textbf{before} adding the signed perturbation. Its two-sided and mixed estimates are the final case of \eqref{formula:C-S-507}. Write $G_{\rm f}, R_{\rm f}$ for this shifted comparison. Fix one complete incoming $B$ component and include the complete neighboring $A$ components within a polynomial enlargement, with every omitted active center at distance at least $M^{12}$ from $B$ in the current scale. Use a joint physical list for this history. Solve 
\dsp*{C-S-522}{(\Sigma+P^*G_{\rm f}P)u=(0,w),\qquad f=G_{\rm f}Pu .}
 By the Schur complement $u_B$ is the new inverse on $w$ after inserting $A$. All quantities in the next argument use the local system. Set $e_l=f-G_lP_{\le l}u_{\le l}$, $b_l=\|R_lG_lP_{\le l}u_{\le l}\|$, including $A$ from the start and waiting inputs as they are born. At the final step $e_{\rm f}=0$, $b_{\rm f}^2\le\|u_B\|\|w\|$. Let $d_l^0$ be the maximum of $\|Q^* e_l\|$ over the separate discounted dual \textbf{and raw} waiting tests present then, zero for an empty set. At a nonbirth, \eqref{formula:C-S-507} gives 
\dsp*{C-S-523}{b_-\le e^{g_l}(b_++\eta_*\|u\|),\quad
 d_-^0\le e^{\beta\Delta}d_+^0+C_*e^{g_l}(b_++\eta_*\|u\|).}
 Choose fixed $\omega>0$ with $\omega C_*\le\beta\Delta$. Thus $b+\omega d^0$ propagates backwards with multiplier $\le e^{g_l+2\beta\Delta}$ including its floor allowance.

At a simultaneous birth write $P^\circ=R^{-*}P_j$, $Y=P^\circ\Sigma_j P^{\circ *}$, $C=RGR^*$ in the \textbf{post-repair} frame, and $\zeta_+=RGP_{\le j}u_{\le j}$. Here $j$ can denote the direct sum of births in this step. Substitute $u_j=\Sigma_j(w_j-P_j^*f)$ to get 
\dsp{C-S-524}{\begin{aligned}
 CP^\circ u_j
 &=CP^\circ\Sigma_j w_j-CY\zeta_+-(R^*YC^*)^*e_+,\\
 Q^*e_-&=(Q-R^*Yq)^*e_+ +q^*P^\circ\Sigma_j w_j-q^*Y\zeta_+,
 \qquad q=RG^*Q .
 \end{aligned}}
 The first line bounds the reinserted wave in $b_-\le b_++\|CP^\circ u_j\|$. Each newly added term on $e_+$ in these two lines is a fresh dual test times a contraction before discounts. For $m$ simultaneous births sum the separate estimates using at most a polynomial in $1+m$. Its logarithm and that of the largest $D_i$ fit $C_*a_l$ on the enlarged birth list by Section~\ref{part-C-S-5} and \eqref{formula:C-S-509}. The same cost bounds $\|CY\|$ and $\|Y q\|$ by the two product estimates of Section~\ref{part-C-S-5}. If an old row was omitted at a remote center, the error acting on $e_+$ is negligible against $\eta_*\|u\|$, since $\|R e_+\|\le e^{O_*(H)}\|u\|$ by frame comparison. Consequently the birth multiplier on $b+\omega d^0$ is at most $(1+1/\omega)e^{C_*a_l}$. The factor $\mathrm{poly}(M)e^{5\gamma M}$ multiplies \textbf{only} $\|w_j\|$. At most $C_*cM$ birth blocks occur.

Iteration, with the sum of floors and data bounded by their polynomial count times their maximum, gives $b_l+d_l^0\le\mathcal E(b_{\rm f}+\|w\|+\eta_*\|u\|)$. At a source's own birth recover $P_j^*f$ from $P^{\circ *}\zeta_++P_j^*e_+$. The second term uses its raw discounted test with the factor $D_{\rm raw}$ restored once. Therefore 
\dsp{C-S-525}{\|u_B\|\le\mathcal E\{\sqrt{\|u_B\|\|w\|}+\|w\|+\eta_*\|u\|\}.}
Use $u_A=-K_A^{-1}T_{AB}u_B$ and the exact identity $K_A^{-1}=\Sigma_A-\Sigma_A P_A^*G_{\rm after}P_A\Sigma_A$ with the shifted field. The absorbed resolvent after adding a Hermitian perturbation is contractive in that frame. Thus even without \eqref{formula:C-S-518}, $\|u\|\le e^{O_*(H)}\|u_B\|$. This absorbs the floor in \eqref{formula:C-S-525}. The scalar quadratic in
Section~\ref{joint:exponents}, item 2 gives the fresh bound $\|(K_B^{\rm after})^{-1}\|\le\mathcal E$. Reinstating omitted full active components changes the Schur complement negligibly. Indeed the cross terms between active components and the omitted $T_{AB}$ have norm $o(e^{-M^3})$ by separation in the comparison frame, and the crude inverse bound just used applies to either system. The inverse identity gives the same fresh bound. In the first collection use $A$ empty. This proof of the new activation constant does not use \eqref{formula:C-S-521} or any fine bound inherited from $A$.

\subsection{The normalized inverse at the first return}\label{part-C-S-8}
At a boundary in one actual component let $\widehat K_t=S_t^* K_t S_t$. Then 
\dsp*{C-S-526}{\|\widehat K_t^{-1}\|\le 1+\eta(t)^2\|K_t^{-1}\| .}
 Indeed stack $B_t^{1/2},\eta(t) I$ on both sides of $K_t^{-1}$. The stack differs from the normalized inverse only by isometries since $S_t^*(B_t+\eta(t)^2 I)S_t=I$. By \eqref{formula:C-S-519} the matrix of block bounds is a rank-one scalar matrix with entries $1,\eta\sqrt{\|K_t^{-1}\|},\eta\sqrt{\|K_t^{-1}\|},\eta^2\|K_t^{-1}\|$. On the final $50\log M+O_*(1)$ units, rounded to whole blocks, the bound is $1+o(1)$ by Section~\ref{part-C-S-7} and $\log\mathcal E\ll L_e$.

At the first boundary of that interval $\widehat K_t$ has crude signed norm $e^{O_*(H)}$ at a fixed positive slope by Section~\ref{part-C-S-3}, the cell support of $\Sigma$ and the regular column bounds. Temporarily cut at connectivity distance $M^4$ there. Dropped blocks are negligible even at half this slope, and every piece has diameter $O(M^5)$. Perturb the full inverse to obtain the inverse of the cut matrix with norm $1+o(1)$. Conjugation at $M^{-10}$ costs $\exp(O(M^{-5}))$ on each piece by oscillation of distance. Restore the small omitted matrix by a Neumann series. This gives signed norms at most two without assuming the conditioning of any inverse of a selected subset.

Increase the tested slope from $s$ to $s'=\min(s_9,e^{\Delta/4}s)$ at the next boundary. The old inverse at this new scale costs at most $u=(1+o(1))2^{\exp(-\Delta/4)}$ by \eqref{formula:C-S-489}. The exact update is 
\dsp*{C-S-527}{\widehat K_{t+\Delta}^{-1}=
 \mathcal R_t^{-1}(I+\widehat K_t^{-1}D_t)^{-1}
             \widehat K_t^{-1}\mathcal R_t^{-*}.}
 If the small errors in \eqref{formula:C-S-510}--\eqref{formula:C-S-512} are at most $b\Delta$ with $b\le 1/100$, the new signed bound is at most $(1+b\Delta)^2u/(1-u b\Delta)<2$ for large $M$. Indeed $(1-e^{-\Delta/4})\log2>\Delta/7$ on this interval of $\Delta$. The number of steps suffices since $M^{-10}e^{50\log M/4}\to\infty$. At the final boundary use Section~\ref{part-C-S-3} at the post-update higher slope and $M^{12}$ separation to include all components. This yields $[\widehat K_H^{-1}]_{s_9}\le3$. The pre-reset rows are bounded by $C_w K_0/\sqrt k$ at $s_{10}$ by Section~\ref{part-C-S-6}. This verifies the bounds required in Section~\ref{part-C-R-1} with constants fixed before large $k$. Use $C_w K_0$ for the row constant there and \eqref{formula:C-S-489} to decrease the inverse slope from $s_9$ to $s_8$.

With \eqref{formula:C-R-535} now verified, apply \eqref{formula:C-R-540} to the whole returning family. Section~\ref{part-C-R-3} then solves \eqref{formula:C-R-541} and gives \eqref{formula:C-R-536}. In the inverse algebra first shift the pre-return reference to $G_e$. Applying the scalar part of Section~\ref{part-C-S-5} with available rows and columns at $s_{10}$ gives an $O_*(c)$ change in the normalized active compression at $s_8$ by \eqref{formula:C-S-505}, and the shifted normalized inverse has signed norm at most four there by a Neumann series. Use the old $S_H$ throughout this comparison. The same scalar transfer preserves the row and cell bounds at any fixed intermediate slope, say $s_9$, up to bounded factors. The shifted Gram for arbitrary inputs obeys \eqref{formula:C-S-507} by $I-C[e]$ and its inverse, including the new scalar legs. Thus the last step required in Section~\ref{part-C-S-7} is available. Adding $P_A\Sigma_A P_A^*$ and applying this scalar shift commute in the physical inverse matrix. The actual post-return waves computed next use the shifted frame.

\ifAlternatives
\subsubsection*{An alternative initial slope under stronger assumptions}
The following variant replaces the cut into connected components
when a bound on $K_{t_0}$ itself is available. The return argument
above does not require that bound. Suppose that for a boundary $t_0$
and $0<a<1/20$,
\[
 \|K_{t_0}\|,\ \sup_{t\ge t_0}\|K_t^{-1}\|\le E,\qquad
 \log E\ll a L_e,\qquad \eta(t_0)=e^{-aL_e+O(\mu\Delta)} .
\]
Use the same normalization, with $\eta$ decreasing at logarithmic
rate $\mu$. Assume both signed conjugations of $K_{t_0},S_{t_0}$
at a fixed slope $s_*$ cost at most $e^{C_*H}$ and $L_e/H$ is
fixed and positive. The \hyperlink{calc:C-S-526}{unweighted bound}
gives $\|\widehat K_t^{-1}\|\le1+\eta(t)^2E=1+o(1)$ for $t\ge t_0$.
Since $\|S_{t_0}\|\le2e^{aL_e}$, interpolation by
\eqref{formula:C-S-489} bounds the conjugates of $\widehat K_{t_0}$
by $e^{5aL_e}$ on $|\Re s|\le s'$ for sufficiently small fixed $s'>0$.
Imaginary conjugations are unitary. On the real interval $|s|\le s'/2$,
Cauchy's formula bounds the difference from $s=0$ by
$2|s|e^{5aL_e}/s'$. A Neumann series now gives inverse norm at most
two at both signs of $s_{\rm in}=s'e^{-6aL_e}/4$.

Increase the slope at each step to $\min(s_{\rm out},e^{\sigma_0\Delta}s)$
with $0<\sigma_0<1/2$. At the next length interpolation gives
$u\le(1+o(1))2^{\exp(-(1/2-\sigma_0)\Delta)}$.
The \hyperlink{calc:C-S-527}{same inverse update} costs at most
$(1+b\Delta)^2u/(1-u b\Delta)<2$ provided $\mathcal R_t^{-1}-I$
and $D_t$ have signed norms at most $b\Delta$ at the new slope
with $b$ sufficiently small for $\sigma_0$. The available time
$(1-a)L_e/\mu+O(\Delta)$ suffices to reach a fixed $s_{\rm out}$
when $\sigma_0(1-a)/\mu>6a$.
\fi

\subsection{Both renewals at one boundary}\label{part-C-S-9}
Use only old active data and already born waiting inputs. For one incoming component keep the same complete nearby active components as in Section~\ref{part-C-S-7}. At every completed block boundary on that list, \eqref{formula:C-S-517} and the floor normalization give 
\dsp*{C-S-528}{\|S_t^*S_b^{-*}\|^2=\|S_t^*(I+B_0)S_t\|
 \le \eta(t)^{-2}+ E_r^2(1+\eta_*^2\eta(t)^{-2}).}
 Hence $U_t=S_t^*T_{AB}$ and $T_{BA}S_t$ have unweighted norms at most $\mathcal E e^{L_e}$ by \eqref{formula:C-S-521}. The increment on already born waiting columns in the old active coordinates costs $\mathcal E$ in both signs at $s_8$ at the new scale by \eqref{formula:C-S-510}, restoring their discounts at most $D_{\rm raw}e^{\beta H}$ once for that term. For columns born at this boundary, in the updated active basis use the pre-reset active minus wave at $s_{10}$ on each birth cell times its new physical input factor in that same frame. The block estimate has an exponential gap to $s_8$ and a polynomial times $e^{5\gamma M}$ prefactor. Sum within the list. Thus for $m_t$ the maximum of both signed norms at $s_8$ and zero for an empty list, \eqref{formula:C-S-489} yields 
\dsp{C-S-529}{m_{t+\Delta}\le(1+C_{\rm geom}(\mu+\epsilon')\Delta)
       \big((E e^{L_e})^{1-\theta}m_t^\theta+E\big)+E,\qquad
 \theta=e^{-\Delta/2},}
 with a single uniform envelope $E$ of size \eqref{formula:C-S-485}. The left multiplication for existing columns is $\mathcal R_t^*$. In deriving this inequality both signs are essential. Dividing by $E e^{L_e}$ gives an invariant interval $[0,C_\Delta]$ since $\theta<1$. Initially the waiting list is empty, with the first epoch handled separately by $A$ empty. The scalar shift at the last boundary costs at most another $E$ on these mixed entries by Section~\ref{part-C-S-8}. Repeat for the reverse orientation. No repeated cell convolution constant enters the power of $M$.

In shifted coordinates the coefficient of the old normalized wave is therefore 
\dsp*{C-S-530}{\Psi=-\widehat K_H^{-1} S_H^*T_{AB},\qquad
 [\Psi]_{s_8}\le\mathcal E e^{L_e}.}
 For omitted components one needs weighted control too. The old compressed cross term from the incoming component to omitted active centers is negligible at $s_8$ by the higher-slope crude bound of Section~\ref{part-C-S-3} at the final update and the $M^{12}$ separation. Off-component terms of the normalized active inverse are negligible at $s_8$ by the same perturbation as in Section~\ref{part-C-S-8}, also after the scalar change. Thus the local result is valid for the whole active family on that input. Woodbury gives the exact new raw plus wave 
\dsp*{C-S-531}{Z_B^{\rm new}=Z_B^{e}+\widehat Z_A^{e}\Psi .}
 The minus wave uses the adjoint compression and reversed cross term. By fixed slope losses the rows and cell second norms at $s_6$ are bounded by $\mathcal E e^{L_e}$. For example a block from $j$ to $a$ is bounded by the sum over active cells $i$ of $C_*\mathcal E e^{L_e} e^{-s_9\rho_{ai}-s_8\rho_{ij}}$, plus the fresh waiting term. Transfer $w_{s_6}(\rho_{aj})$ and sum the residual exponentials in both indices for the horizontal row. For cell columns use \eqref{formula:C-S-494} on each output cell and the same convolution. The incoming raw term costs only $C_*D_{\rm raw}e^{\beta H}$. This proof holds for every incoming component. Distinct incoming components are separated at least $M^{12}$ even at this earlier scale, so their tails and cross Grams are negligible after a fixed loss.

Consequently the new raw Gram has signed norms at $s_4$ at most $C_*(\mathcal E e^{L_e})^2$ by \eqref{formula:C-S-494} in the new units and cell Schur on both orientations. On each new component the new basis 
\dsp*{C-S-532}{S_0^{\rm new}=e^{-L_0}(I+e^{-2L_0}B_B^{\rm new})^{-1/2}}
 has inner factor exponentially close to identity there by the power series. This initializes $[S_0^{\rm new}]_{s_2}$, the spatial rows and all square tests with exponentially small values. For a square of any future size use the new cell kernels with the gap from $s_4$ to $s_2$, distance to the square and the fact that its input weight equals one. Thus even a very large square incurs a fixed Schur constant. This alone supplies the spatial initialization, without a prior weighted comparison on the new basis.

The unweighted auxiliary requires a different bound. On each new component take $v=(I+B_B^{\rm new})^{-1/2}x$, $\|x\|\le1$, and $u_A=-K_A^{-1}T_{AB}v$ on the shifted data. By Section~\ref{part-C-S-7} and the \hyperlink{calc:C-J-37}{shifted version} of \eqref{formula:C-S-521} and
the \hyperlink{calc:C-J-38}{inverse bound} in Section~\ref{joint:ages}, $\|u_A\|\le\mathcal E$. This statement uses the full old inverse and both orientations as needed. The true new wave on $v$ has second norm at most one. Since the shifted and unshifted active wave lengths are comparable by the scalar transfer,
\dsp*{C-S-533}{\|S_H^{-1}u_A\|
 \le (1+O_*(c))\big(1+\|Z_B^e v\|_2\big)+\eta(H)\|u_A\|+o(1).}
 The negligible term includes the old off-component Gram. The floor term is $o(1)$ by $L_e\gg\log\mathcal E$. The actual auxiliary pointwise row is bounded by applying the old normalized row to this coefficient and adding the shifted raw waiting row. Thus its norm is $\le C_*(1+D_{\rm raw}e^{\beta H})$ with a fixed constant independent of any inherited auxiliary bound. The same holds for the minus orientation. The full row across components follows by separation and the crude physical support of the block approximation to $S_b$. For a small prescribed initial cap fraction $v_0$, take for example 
\dsp*{C-S-534}{D_b=4E_r+ C_*(1+D_{\rm raw}e^{\beta H})/(v_0 S)}
 with the fixed constant sufficiently large. This is a fresh deterministic denominator of size \eqref{formula:C-S-485} at every activation. It supplies the unweighted second and pointwise requirements in Section~\ref{part-C-S-7} and Section~\ref{part-C-S-4}. Using the coarse spatial bound $\mathcal E e^{L_e}$ as this denominator would spend the final floor reserve.

There is no use of the incoming auxiliary row in proving the outgoing inverse. Start with no active columns and the discounted entrance injections from Section~\ref{part-C-S-5}. In each epoch first use Sections~\ref{part-C-S-3}--\ref{part-C-S-6} through the last repair, then unweighted active transport, then Section~\ref{part-C-S-8} and its scalar solution, then \eqref{formula:C-S-524}--\eqref{formula:C-S-525} and Section~\ref{part-C-S-9}. The comparison of old auxiliary rows at each preceding activation is thereby available when needed. Summed mark losses occur only inside the current one- or two-epoch estimates, and the fresh inverse and fresh auxiliary denominator have constants independent of the number of completed returns. A final incomplete epoch uses just the ordinary and block-end induction. This proves the stated single-trajectory implication.

\section{Joint return and the scalar shift}\label{p:C-R}
\hypertarget{chap-C-R}{}
This section proves the deterministic step used between Section~\ref{part-C-S-8} and Section~\ref{part-C-S-9}. Its hypotheses are tested on the incoming state only.

\subsection{Statement}\label{part-C-R-1}
Use the incoming variables \eqref{formula:C-J-5} and Definition~\ref{both:frame}
at a single proposed return. Write $C=RGR^*$ in counting
coordinates and $\mathcal C$ for its copy with kernel $U$ on
$\mathcal H=\bigoplus_a\mathbb C^{n_a}$ with measure $d$.
Thus $\int_b=\sum_b d_b$, $\tau=\Tr/n$ and $|n_a-n|\le1$.
Distances $\rho$ use the current $\ell$. As in Section~\ref{part-C-J-3},
$C_0$ is independent of large $k$ and $C_*$ allows dependence on
choices made before $c$.

Assume the following on incoming data.

\begin{itemize}
\item
$\int_{\rho_{ab}\le u}1\le C_0 k(1+u)^2$, including $u=1$. The regular columns in both orientations have operator norm into $\mathcal H$ at weight $w_{\lambda}(r)=(1+(r/R_0)^{p_0})e^{\lambda r}$ at most $C_0$, at a slope above $s_{10}$. Here $s_j=s_{\rm base}\exp(j\Delta/256)$ as in Section~\ref{part-C-J-3}. It suffices to have this bound at $s_{10}$ with fixed losses below it. The analytic kernel $\mathcal Q_{ab}=\tau(U_{ab}U_{ba})$ in measure $d$ satisfies $\|\mathcal Q\|_{2\to2}\le1/2$, or any fixed bound strictly below one. Use the first angular bound $\int_b\Phi_r(|U_{ba}e|^2)\le\epsilon$ and its reverse for every unit $e$, with $\Phi_r(x)=x^2/(x+r)$ and $r=R_1^2/k$. A fixed small numerical $\epsilon$ suffices.

\item
The source sum is $P\Sigma P^*$ with diagonal signature $\Sigma^*=\Sigma^{-1}$. Write $\widehat K=S^*(\Sigma+P^*GP)S$ in an invertible input basis and $Z^\pm=[d]^{-1/2}R G^{(*)}P S$. For each anchor $a$ let $D_a(t)$ multiply all assigned input coordinates of group $j$ by $\exp(t\rho_{aj})$. Assume 
\dsp{C-R-535}{\|Z_a^\pm D_a(s_{10})\|\le K_0/\sqrt k,\qquad
  \|D_a(\pm s_8)\widehat K^{-1}D_a(\mp s_8)\|\le3.}
Use both signs on the full source space. The passage from
separated components to this inverse is proved at the end of
Section~\ref{part-C-S-8}. The basis need not preserve the original centers.

\item
Group $j$ has input dimension $r_j$. For each spatial point the sum of $r_j$ over all slots and all groups within $M^{30}$ in the respective scaled distances is at most $C_*cM$. Each group is used once. The local cap for a single attempted slot suffices until summation over slots. One may use a strict prospective fraction first and improve it before the return. The output for a list bound $R$ is linear in $R/n$ wherever we write $O_*(c)$.

\end{itemize}
Then the exact new reference $H_{\rm r}+P\Sigma P^*$ has a positive solution of the implicit equation with field $\nu'=\nu+y e$ satisfying, for some fixed small $b>0$, 
\dsp{C-R-536}{|e_a|\le C_* E(a),\qquad E(a)=\sum_j (r_j/n)e^{-b\rho_{aj}},\qquad
 \sup_x\sum_{\rm slots} E(x)\le C_*c .}
For the last bound use the dimension sum inside $M^{30}$.
The tail is $\exp(O_*(M^2)-b M^{30})=o(c)$ for fixed $c$.
This also works for every smaller fixed $b>0$ and for points
between sites by the triangle inequality.

At the reset slope $s_1$, the directional second change costs $C_0/\sqrt k+C_* c$ in norm, the optical change costs $C_0/k+C_*c$, and the fixed normalized angular test changes are bounded by $C_0/\sqrt k+C_*c$. The pair-square fourth root changes by $O_*(c^{1/4})$. For the extreme moment in Section~\ref{part-C-H-9} the positive log change of its floored $4p$-th root is $O_*(c^{1/4})$. The analytic operator changes in norm by $O_*(c)$. In the scalar transition form the full change is balanced with a row and transpose envelope given in \eqref{formula:C-R-551} below. The shift is small in precisely the pre-return frame needed for the Schur system involving both generations.

\subsection{Rank before the absolute value}\label{part-C-R-2}
Keep the old shift while adding $P\Sigma P^*$. The imaginary
part of the physical inverse remains strictly negative, and the
argument preceding \eqref{formula:C-S-519} gives
invertibility of $\Sigma+P^*GP$. Woodbury in the old measure gives
\dsp*{C-R-537}{B_{la}=U^b_{la}-U_{la}=-Z_l^+\widehat K^{-1}(Z_a^-)^* .}
 Put $s=s_8$, $t=s_{10}$. Insert $D_a(-s)D_a(s)$ on the two sides of the inverse. The left row $Z_l^+D_a(-s)$ costs at most $K_0 k^{-1/2}e^{-s\rho_{la}}$ by \eqref{formula:C-R-535} and $\rho_{lj}+\rho_{aj}\ge\rho_{la}$. The right column $D_a(s)(Z_a^-)^*$ costs at most $K_0 k^{-1/2}$. Hence 
\dsp{C-R-538}{\|B_{la}\|\le C_0 k^{-1} e^{-s\rho_{la}},\qquad
 B_{la}=\sum_j L_{lj}^{(a)}T_{ja},
 \quad
 \|L_{lj}^{(a)}\|\le C_0 k^{-1/2}e^{-s\rho_{la}},\quad
 \|T_{ja}\|\le C_0 k^{-1/2}e^{-(t-s)\rho_{aj}} .}
 The factorization inserts the projection onto group $j$ immediately before the right column. In particular $T_{ja}$ has range of dimension at most $r_j$ and is independent of $l$. Apply the other sign to the adjoint for the reverse estimate. The bound for the whole $B_{la}$ must be used before taking a sum over $j$ for the directional tests. Integrating its square against $w_{s_6}^2$ costs at most $C_0/k$ by volume. Its diagonal norm is at most $C_0/k$. Both constants are independent of large $k$.

For the trace pairing with a column $Y_{la}$ of $U$ or $U^b$ or their adjoints, project first at the fixed end $a$. Write $T_{ja}$ as a sum of at most $r_j$ rank-one matrices with unit singular vectors. On each one, Cauchy--Schwarz gives 
\dsp*{C-R-539}{\int_l e^{b'\rho_{la}} e^{-s\rho_{la}}\|Y_{la}u\|\le C_*\qquad(|u|=1,\ 0<b'<s).}
 Therefore the integral of the absolute normalized trace of $Y_{la}^*B_{la}$, with this smaller exponential weight, is bounded by $C_* E(a)$ if $b<t-s$. For $B_{aa}$ itself use the same rank expansion without integration. Expanding the two factors of the real and analytic transition changes gives 
\dsp{C-R-540}{|\tau B_{aa}|\le C_*E(a),\qquad
 \int_l e^{b'\rho_{al}}\big(|\delta D_{la}|+|\delta D_{al}|
               +|\delta\mathcal Q_{al}|+|\delta\mathcal Q_{la}|\big)
       \le C_* E(a),}
 where $D_{la}=\tau(U_{la}^* U_{la})$ and $\delta$ keeps $d$ fixed. In the analytic product use $U_{al}^*$ as the opposite column. The rank gain is linear because the tested right vectors are fixed during the whole sum. A Hilbert--Schmidt estimate on both factors would generally give only a square-root gain.

\subsection{A contraction in the envelope of all returns}\label{part-C-R-3}
The normalized correction at the old shift is $g_a=\tau B_{aa}$. For a trial $e$ the correct kernel in the old measure is that of 
\dsp{C-R-541}{\mathcal C_e=(I-\mathcal C^b[e])^{-1}\mathcal C^b,\qquad
 e=g+\mathcal Q^b e+\mathcal N(e),}
where $\mathcal N$ sums the diagonal traces of degree at least
two. This is \eqref{formula:C-D-302} with the frozen
kernel from Section~\ref{part-C-R-2}. The physical shift is $R^*[e]R$ in the old legs
since $\tau U_{aa}=\nu_a/y_a$. With no returned inputs take $e=0$.

Reduce $b$ in \eqref{formula:C-R-536}--\eqref{formula:C-R-540} as needed and put
$\|v\|_E=\max_a|v_a|/E(a)$. Use the density split of Section~\ref{part-C-D-5},
now for the full complex equation. With $D_s=(D+D^\top)/2$,
convexity and $\Phi_r(\lambda x)\le\max(\lambda,\lambda^2)\Phi_r(x)$
give $\int_l\Phi_r(D_s(a,l))\le2\epsilon$, including the rounding
$n_a/n$. Since $|\mathcal Q|\le D_s$, its part on $D_s>r$ has
row mass at most $4\epsilon$. Add the error in \eqref{formula:C-R-540} to this part.
Its absolute row mass stays below $1/2$ even with $e^{b\rho}$,
by the old exponential moment and $\sup E\le C_*c$. Choose
$\epsilon$ first with slack. The remaining density is at most $r$.

Write $q_0<1$ for the incoming analytic bound. The Schur
argument of Section~\ref{part-C-D-5} with \eqref{formula:C-R-540} gives
$\|\mathcal Q^b\|_{2\to2}\le q_0+O_*(c)$ and conjugation by
$e^{-2b\rho_{a\cdot}}$ costs $O_*(b)$ uniformly in $a$.
For $v=(I-\mathcal Q^b)^{-1}u$ the conjugated geometric series gives
\dsp*{C-R-542}{\|e^{-2b\rho_{a\cdot}}v\|_2\le C_*\|u\|_E E(a)}
 since $E(l)\le E(a)e^{b\rho_{al}}$ and the exponential is summable in measure $d$. In the row $a$ of $v=u+\mathcal Q^b v$ the bounded-density part has bounded $L^2(d)$ norm even after multiplication by $e^{2b\rho_{a\cdot}}$, by the exponential moment. The residual part costs at most $E(a)\|v\|_E/2$. Taking the supremum proves 
\dsp*{C-R-543}{\|(I-\mathcal Q^b)^{-1}u\|_E\le C_*\|u\|_E .}
 The proof works on each finite torus with constants uniform in $L$. It carries no factor involving $1/\min E$.

For the nonlinear terms, the column at $a$ after one neighboring multiplication by $e$ costs at most $C_* E(a)\|e\|_E$ as a map into $\mathcal H$, by the weighted directional bound. Every other insertion costs $\|e\|_\infty$ and every intervening unweighted $\mathcal C^b$ has norm at most one by Ward. The terminal row costs a constant, and $|\tau V|\le(n_a/n)\|V\|$. Thus on a ball $\|e\|_E,\|f\|_E\le D$, 
\dsp*{C-R-544}{\|\mathcal N(e)-\mathcal N(f)\|_E
 \le C_* \|e-f\|_E \sum_{j\ge2} j(D\sup E)^{j-1}.}
 If the marked difference is not the first multiplier, charge the weight to the first and use $\|e-f\|_\infty\le\sup E\|e-f\|_E$ at the difference. Choose $D$ larger than twice the linear bound on the solution, then take $c$ small. This proves \eqref{formula:C-R-536} and uniqueness in the indicated ball. The map obtained by iteration is measurable and $1+\Im e\ge1-C_*c$. In particular 
\dsp*{C-R-545}{\|\Im e\|_\infty+\sup_{\text{cells }J}\|1_J e\|_{2,d}\le C_* c .}
 The same $e$ may now be applied to the pre-return matrix for the calculation on younger columns. Indeed the two additive perturbations in the inverse are $P\Sigma P^*$ and $-R^*[e]R$. They commute as additions without any commutation of the two matrices under multiplication. For example the pre-return compression change in normalized coordinates is 
\dsp*{C-R-546}{(Z^-)^*[e](I-\mathcal C[e])^{-1} Z^+ .}
To bound this by $C_*c$ through $s_8$, apply Section~\ref{part-C-S-3}. The
$s_{10}$ columns and \eqref{formula:C-R-535} give cell bounds
$C_* e^{-s_{10}\rho_{IJ}}$ for $\mathcal C$ and $Z^\pm$
by Cauchy--Schwarz on the input cell and integration on the
output cell, respectively. Schur with the fixed gap gives both
signed norms, and $\|e\|_\infty=O_*(c)$ permits the Neumann
series. For $\mathcal C^b$ use \eqref{formula:C-R-538} strictly below $s_8$.
The bound three on the incoming normalized inverse therefore
gives the bound four after the shift in the same basis, as in Section~\ref{part-C-S-8}. For an
unnormalized joint input $u$, the two equal Grams bound the
compression change by $C_*c\|Z^+(u)\|_2^2$, even at a tiny floor.

\subsection{The remaining tests and the two balance identities}\label{part-C-R-4}
Use $\alpha_a=1+\Im e_a$, and denote the density kernel in \eqref{formula:C-R-541} by $U(e)$. After the shift set 
\dsp*{C-R-547}{d'_a=d_a\alpha_a^2,\qquad U'_{la}=(\alpha_l\alpha_a)^{-1/2} U(e)_{la}.}
At $s_5<s_8$ expand the change as
$\mathcal C^b[e](I-\mathcal C^b[e])^{-1}\mathcal C^b$.
Conjugate the middle about $a$ as in Section~\ref{part-C-R-3} and use weighted
directional columns at both ends. In either orientation
$\|U(e)_{la}-U^b_{la}\|\le C_*c e^{-s_5\rho_{la}}$.
The isometry back to the old measure gives
$(\alpha_l/\alpha_a)^{1/2} U(e)_{la}$. Consequently \eqref{formula:C-R-538} gives
column change $C_0/\sqrt k+C_*c$ at $s_1$ and imaginary diagonal
change $C_0/k+C_*c$. The tail comparison in Section~\ref{part-C-A-9} now
applies since $0\le\Phi_r'\le1$, $\Phi_r(x)\le x$, and the spare
exponential absorbs every fixed polynomial weight. The angular
normalizations precede $k$. The bound holds on the whole sphere
and hence for the corresponding log integrals.

The factorization in \eqref{formula:C-R-538} bounds the trace
norm of $B_{la}$ by summing $r_j\|L_{lj}^{(a)}\|\|T_{ja}\|$.
For $b<s_{10}-s_8$ this is at most $C_* n E(a)e^{-s_8\rho_{la}}$.
Keeping the full decay on all four factors gives 
\dsp*{C-R-548}{\tau|B_{la}|^4\le \|B_{la}\|^3 \|B_{la}\|_{S_1}/n
 \le C_* E(a)e^{-4s_8\rho_{la}} .}
 The retuning difference satisfies the same estimate with
$C_*c^4$ and $s_5$ in place of $C_*E(a)$ and $s_8$.
For Sections~\ref{part-C-A-6}--\ref{part-C-A-9} the two factors
of $d$ cancel the fourth powers of both changed legs. For two squares of side $r_{\rm sq}=m\ell$ with $m\ge1$, the integral over the output label using half the exponential is $O_*(1)$ and the input volume costs $O_*(m^2)$. The remaining half dominates $(1+\operatorname{dist}(Q,J)/r_{\rm sq})^{84}$. Dividing by $m^2$ and applying Minkowski proves the asserted $O_*(c^{1/4})$ change in the fourth root. The change of a weight bound at a dropped slope throughout these estimates is understood as an upper comparison at the lower slope.

For Section~\ref{part-C-H-9} integrate the
\hyperlink{calc:C-R-548}{fourth-power bound} in $l$ with weight
$1$ or $w_{s_1}^4$. Since $s_1<s_5<s_8$ and $E(a)\le C_*c$,
the unnormalized Schatten fourth norm before the scalar factors
is at most $C_*(nc)^{1/4}$ in both orientations. The output leg cancels with $d'_l$ and the input leg costs $\alpha_a^{-1/2}$. On the joint root with positive compensators $q_a\le1$ fixed across this change, 
\dsp*{C-R-549}{\left(\sum_{\pm,a} d'_a\pi_a q_a(P_a^{\rm new})^p\right)^{1/(4p)}
 \le(1+C_*c)
 \left[\left(\sum_{\pm,a}d_a\pi_a q_a P_a^p\right)^{1/(4p)}
             + C_* (nc)^{1/4}\left(\sum_a d_a\pi_a\right)^{1/(4p)}\right].}
The factor $2^{1/(4p)}$ for the two orientations is included in
$C_*$. Since $D_f\ge (C_2 n)^p\sum_a d_a\pi_a$, the additive
part, even with multiplier $C_P^{1/4}$, costs at most
$C_*c^{1/4}D_f^{1/(4p)}$. Minkowski with the unchanged floor
coordinate therefore bounds the log increase of $F^{1/(4p)}$
by $C_*c^{1/4}$, including at a proposed last return.

In counting units put $\mathcal T^t_{al}=\tau((C_t)_{al}(C_t)_{al}^*)$
and $\mathcal L^t=\operatorname{diag}(\mathcal T^t\mathbf1)-\mathcal T^t$.
By the two Ward identities in Lemma~\ref{both:ward}, both
marginals vanish whenever $\Im(C_t^{-1})=-I$, including at the
frozen endpoint. Apply \eqref{formula:C-R-540} there, adjusting the diagonal by the
row sum. For retuning split $e=\sum_j e^{(j)}$ with
$e^{(j)}_a=e_a(r_j/n)e^{-b\rho_{aj}}/E(a)$ and use
\dsp*{C-R-550}{C_t=[1+t\Im e]^{1/2}(I-t C^b[e])^{-1}C^b[1+t\Im e]^{1/2}.}
 This is also defined when varying the real coefficients of each $e^{(j)}$ independently near $t\mathbf1$. Its inverse still has imaginary part $-I$. Each partial derivative of the balanced form thus has both marginals zero. In the old measure an interior derivative has one insertion $[e^{(j)}]$ between the two shifted kernels. Each of the two exterior derivatives is multiplication on the corresponding side by $[\Im e^{(j)}/(2(1+t\Im e))]$. In the column at $a$, transfer the small envelope by $e^{-b\rho_{lj}}\le e^{b\rho_{la}}e^{-b\rho_{aj}}$. The remaining weighted directional bound follows from the insertion estimate and cell Schur summation above, at a smaller positive slope. This gives a column and adjoint column norm bounded by $C_* (r_j/n)e^{-b\rho_{aj}}$, also for the derivative with a smaller exponential on the output. Normalized trace Cauchy--Schwarz and summation over $j$ yield, for the \textbf{whole} change $H$, 
\dsp{C-R-551}{H\mathbf1=H^\top\mathbf1=0,\qquad
 \sum_l e^{b''\rho_{al}}(|H_{al}|+|H_{la}|)\le C_* d_a E(a) .}
 Here $0<b''<b'$ can be decreased after the choice of $b$. The analytic pairing on counting measure $\tau((C_t)_{al}(C_t)_{la})$ has the same absolute bound on its difference. For the analytic operator in the counting isometry the paired numerator is divided by $\sqrt{d_a d_l}$ initially and by $\alpha_a\alpha_l\sqrt{d_a d_l}$ finally. The latter two additional factors cancel exactly against the exterior legs in the product of two blocks. Equivalently, treat their reciprocals as diagonal multipliers $I+O_*(c)$ and apply weighted Schur with weights $\sqrt{d_a}$ to the numerator difference divided by $\sqrt{d_a d_l}$. This gives operator norm change $O_*(c)$.

The frozen summands indexed by $j$ in \eqref{formula:C-R-538} need not have either vanishing marginal. Use only \eqref{formula:C-R-551} for the full change in the directed form calculation. Its summation on transported paths is a separate step. The sum over slots of each fixed label's absolute log field change is bounded by \eqref{formula:C-R-536}. For any physical square eligible throughout its counted slots, the scaled average of the absolute mass change is bounded by $C_*$ times the spatial average of $E$ on a fixed enlargement. Indeed the supremum of $E$ on a unit cell is at most a fixed multiple of its infimum by the triangle inequality. Each cell has $d$-mass $O_*(1)$ and area comparable to $\ell^2$. Sum the enlarged square averages using \eqref{formula:C-R-536}. This is the estimate for the time-normalized mass, and involves no sum of per-slot spatial suprema.

All estimates in Sections~\ref{part-C-R-1}--\ref{part-C-R-4} are on the incoming state of the batch. In particular the proof has not used the condition number of any subset inverse, the normalization of the next cohort, the optical lower count after this change, or the stationary distribution of any completed law.

\chapter{Spectral comparison and localization lengths}\label{shr:main}
We write $\mu$ for the native law of Definition~\ref{def:ensemble}.
\ifAlternatives
 The common estimates below apply both to Chapter~\ref{p:C-J} and to the
additional real argument in Section~\ref{p:R-J}.
Sections~\ref{complex:direct}--\ref{spectral:sets} use the complex
inputs to control all coordinate sets. The subsequent
single-height estimates give a second proof of the original count
and treat zero discrepancy in both symmetries.

\else
We apply the spectral comparison to the complex ensemble.
The projection argument itself works in either symmetry.
\fi

\section{Estimates for the final Gaussian increment}\label{spectral:draw}
\subsection{Data before the final Gaussian draw}\label{shr:before}

Use the group sizes, trace divisor, frames and covariance of
Definition~\ref{both:frame}, and $N=MV$. Constants are uniform
in deterministic $E\in I'$ and the allowed profiles. Here
$\log M=o(\log V)$, as in the complex construction.
\ifAlternatives The additional real application has the same
restriction and permits either diagonal convention.\fi
The real proof in Chapter~\ref{sec:noise} needs no such restriction.

\begin{definition}[Terminal data at one energy]\label{shr:record}
\lean{Band2D.Spectral.record}\uses{both:frame,def:ensemble}
At a prescribed $E$ and deterministic reserve height $0<h\le h_0<1$,
use a past sigma field $\mathcal F$ and a success event
$\mathcal G\in\mathcal F$, with $\Pr(\mathcal G^c)\le p_V$.
The completed matrix $H$ has law $\mu$ on the whole space.
On $\mathcal G$ the following conditions hold.
\begin{enumerate}
\ifAlternatives
\item The Hermitian matrices $H^-,H_{\rm r}$ are measurable in the
past. Put $D_*=H^--H_{\rm r}$. There are past-measurable invertible
group frames $J_l$, real in the real case, and $B_l=J_l^*J_l$. The conditional
completion is
\[
 H=H^-+\mathcal W,\qquad
 \mathcal W=[\sqrt h\,J_l^*X_lJ_l].
\]
Here brackets assemble diagonal blocks. The $X_l$ are independent of
the past and each other, GUE when $\iota=0$ and GOE when $\iota=1$,
with off-diagonal second absolute moment $1/M$ and real diagonal
variance $(1+\iota)/M$.
\item All reference data are measurable in the past and satisfy
\[
 \begin{gathered}
 G^{-1}=H_{\rm r}-E-\Sigma,\qquad
 \Sigma=[\mathcal K(G)],\\
 \mathcal K(Z)_l=\frac hM
    \big(B_l\Tr(B_l Z_{ll})+\iota B_l Z_{ll}^{\top}B_l\big),\\
 \nu_l=M^{-1}\Tr(B_lG_{ll}),\qquad y_l=\Im\nu_l>0,\\
 d_l=khy_l^2,\qquad
 U_{al}=\frac{J_aG_{al}J_l^*}{k\sqrt{y_ay_l}} .
 \end{gathered}
\]
In the complex case the shift is equivalently $h[J_l^*J_l\nu_l]$.
\else
\item The arrays $H^-,H_{\rm r}$ and invertible frames $J_l$
of Definition~\ref{both:frame} are $\mathcal F$-measurable.
Put $D_*=H^--H_{\rm r}$. The conditional completion is
\[
 H=H^-+\mathcal W,\qquad \mathcal W=[\sqrt h\,J_l^*X_lJ_l],
\]
where the $X_l$ have the normalization of that definition and are
independent of $\mathcal F$ and of each other.
\item The branch $G$ of Definition~\ref{both:frame} and its reference
data are $\mathcal F$-measurable. With $y_l=\Im\nu_l>0$ and
$\mathcal K$ as in \eqref{both:cov}, we use
\[
 G^{-1}=H_{\rm r}-E-\Sigma,\quad \Sigma=[\mathcal K(G)],\qquad
 U_{al}=\frac{J_aG_{al}J_l^*}{k\sqrt{y_ay_l}} .
\]
In the complex case $\Sigma=h[J_l^*J_l\nu_l]$.
\fi
\item For a fixed $\xi>0$ and a deterministic $A_4\ge1$,
\[
 \begin{gathered}
 \max_l\{y_l,y_l^{-1},\|J_l\|,\|J_l^{-1}\|\}\le C_*h^{-\xi},\\
 \sum_l d_l w_{la}^2\|U_{al}^*v\|^2\le C_*,
 \qquad \sum_l d_l\|U_{al}^*v\|^4\le A_4
 \quad(\|v\|=1,\ v\text{ in group }a).
 \end{gathered}
\]
Weight one suffices for the comparison at a fixed height. We retain
$w_{la}=(1+\rho_{la})^{200}$ for the weighted estimates, where
$\rho_{la}=\dist(x_l,x_a)/\sqrt{k/h}$.
\end{enumerate}
There is no requirement to construct all these data jointly at
different $E$ or $h$.
\end{definition}

\begin{lemma}[Terminal estimates]\label{shr:extract}
\lean{Band2D.Spectral.extract}\uses{shr:record,cal:complexCalendar,rcl:flow,law:native}
In the complex regime fix $.90\le a<1$, $\xi>0$ and $B>0$.
Run the construction of Chapter~\ref{p:C-J} to the last whole block with
\begin{equation}\label{complex:horizon}
 T=\Delta\lfloor\log(h_0 V^a)/\Delta\rfloor,\qquad
 h=h_0e^{-T},\qquad V^{-a}\le h<e^\Delta V^{-a}.
\end{equation}
With the volume coefficient sufficiently small, this gives
Definition~\ref{shr:record} at each prescribed $E$ with
\begin{equation}\label{complex:data}
 \rank D_*\le r_*:=\left\lceil C_* M^{C_*} Vh e^{2H_{\rm age}}\right\rceil
      =N h^{1-o(1)},\qquad A_4\le e^{4\gamma M}=h^{-o(1)},
 \qquad p_V\le V^{-B}.
\end{equation}
Here $H_{\rm age}=h_1M+O_*(1)$ is the cohort length and $r_*$ is
deterministic and independent of $E$. In particular, $a=.90$,
$\xi=.003$ give $p_V=o(M^{-1})$, $\rank D_*\le Nh^{.70}$ and
$A_4=V^{o(1)}$.

\ifAlternatives
In the real regime Section~\ref{p:R-J} gives Definition~\ref{shr:record} with
$D_*=0$, $A_4\le C_*$ and $p_V\le V^{-D_0}$ for any fixed
$D_0,\xi>0$, $0<a_0<1$ and each deterministic $V^{-a_0}\le h\le h_0$,
with the stated spatial weight, upon reducing the volume coefficient.
This includes $\xi=.003$ and $h=V^{-.90}$.
\fi
\end{lemma}
\begin{proof}
Use the histories after all operations due at the horizon and before
completion. Lemma~\ref{both:complete} applies by
Section~\ref{part-C-L-11}\ifAlternatives\ and by
Section~\ref{part-R-F-7}\fi, including exits.
On success the group formula in Definition~\ref{shr:record} realizes
the residual covariance since, for $Z_l=J_lT_{ll}J_l^*$,
$\operatorname{Var}\Tr(Z_lX_l)=(1+\iota)\Tr Z_l^2/M$
and the blocks are independent.

For the complex construction we first check that the calendar in
Section~\ref{part-C-J-2} admits \eqref{complex:horizon}. Its duration and enlarged
grids satisfy
\[
 T\le\log V\le cM^2,\qquad
 \frac{e^{h_2 M}\ell(T+2H_{\rm age}+O_*(1))}{L}
 \le C_* V^{-(1-a)/2}e^{O_*(M)}=o(1).
\]
Thus all enlarged cells and lists used in the packing estimates fit.
The number of blocks is $O_*(1+\log V)$, each age is unchanged
and the last cohort may be incomplete. The time terms of \eqref{formula:C-J-21}
are bounded with $\log V$ in place of $T$. The ordinary estimates
and the comparisons at a return use the current length and the
age bound on each prefix. These are the only horizon restrictions
before counting the final ranks.

The last repair leaves only the installed signed sources. Their
ages are at most $2H_{\rm age}+O(1)$ for $H_{\rm age}=h_1M+O(1)$.
The final rank estimate of Section~\ref{joint:terminal} bounds the sum of ranks by
$\operatorname{poly}(M)Vh e^{2H_{\rm age}}$. Since $a<1$ and
$M=o(\log V)$, we have
$e^{O_*(M)}=h^{-o(1)}$ and $Vh\to\infty$, proving the rank
estimate in \eqref{complex:data}. In particular $r_*/(Nh^{.70})\to0$. For the failure probability use Chapter~\ref{p:C-J} with $D_1>\max\{2,B+1\}$ and then
choose $c$ sufficiently small. Indeed
\[
 p_V\le C_*(N^{-D_1}+e^{-D_1cM^2})\le 2C_*V^{-D_1}
\]
because $\log V\le cM^2$.

Choose $\delta_y$ and $\theta$ below $\xi/3$ in Section~\ref{part-C-J-3},
before fixing the smaller rates and $c$. The logarithmic cost in each of
$\|J_l\|,\|J_l^{-1}\|$ is at most $\theta T/2$ during the ordinary
evolution. At each nonidentity contraction it is at most
$|\log s_{\rm pulse}|$. The number at that label is bounded by
its cumulative rank $O_*(cM)$, hence the latter cost is $o(T)$.
The two sides of the temporal comparison \eqref{formula:C-J-15} give
\[
 \max\{y_l(T),y_l(T)^{-1}\}
 \le \max\{y_l(0),y_l(0)^{-1}\}\exp(\delta_y(1+T)).
\]
Both initial factors are bounded for fixed $k$. This gives all four
bounds with loss $h^{-\xi}$. For $\xi=.003$ even $\theta\le.002$
and $\delta_y<.002$ suffice.
The opposite orientation of the second-column estimate controls
$U_{al}^*v$. For the fourth power, pointwise for each unit input,
\[
 \|U_{al}^*v\|^4
 \le v^*(U_{al}U_{al}^*)^2v
 \le\Tr\big((U_{al}U_{al}^*)^2\big).
\]
Sum in $d_l$ and drop the weight, which is at least one, in the
opposite orientation of the estimate in Section~\ref{p:C-H}. The trace in this fourth moment is
\emph{unnormalized}. We obtain the directional allowance
$A_4=e^{4\gamma M}=V^{o(1)}$ using the complex volume regime.

\ifAlternatives
In the real case the precompletion physical matrix itself is the
reference. Apply \eqref{formula:R-J-16} at the chosen horizon. Transpose symmetry
gives $U_{al}^*v=\overline{U_{la}\bar v}$, so its complex unit
column tests give exactly the required adjoint estimates. The fixed
positive exponential slope in Section~\ref{p:R-J} dominates $w_{la}$ up to a fixed
factor. The prescribed range of $h$ implies
$T\le a_0\log V$ and $\sqrt{k/h}=o(L)$ uniformly. Section~\ref{p:R-J} gives the
claims after the stated fixed choices of $\xi,a_0,D_0$.
\fi
\end{proof}

\subsection{Physical coordinates and the final shift}
\begin{lemma}[Physical input and shift]\label{shr:physical}
\lean{Band2D.Spectral.physical}\uses{shr:record}
On the successful past of Definition~\ref{shr:record}, for every
unit $e$ in group $a$ put $g=G^*e$ and let $g_l$ be its restriction
to group $l$. Then
\[
 \begin{gathered}
 \sum_l w_{la}^2\|g_l\|^2\le C_* h^{-1-6\xi},\qquad
 \sum_l\|g_l\|^4\le C_* A_4 h^{-1-10\xi},\\
 \|\Sigma_l\|\le C_*h^{1-4\xi}\|G_{ll}\|,\qquad
 \|\Sigma\|\le C_* A_4^{1/4}h^{3/4-(13/2)\xi}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Set $v=J_a^{-*}e$, with $J_a^{-*}=(J_a^{-1})^*$.
The exact coordinate identity is
$g_l=k\sqrt{y_ay_l}\,J_l^{-1}U_{al}^*v$.
In the square, pay $C_*h^{-4\xi}$ for the two inverse frames and
use $y_l=d_l/(khy_l)$. The remaining factor outside the weighted
column sum is bounded by
$C_* h^{-1-4\xi} y_a\max_l y_l^{-1}$.
In the fourth power the two frames cost $C_*h^{-8\xi}$ and
$y_l^2=d_l/(kh)$. The analogous factor is
$C_*h^{-1-8\xi}y_a^2$. These give the first two claims.
For the shift,
\[
 \|\mathcal K(G)_l\|
 \le(h/M)(n_l+\iota)\|B_l\|^2\|G_{ll}\|.
\]
Here transpose preserves the operator norm. Take the supremum in the
fourth estimate over all unit inputs at $l$, retaining its diagonal
term, to bound $\|G_{ll}\|\le C_* A_4^{1/4} h^{-1/4-(5/2)\xi}$.
Substitution gives the result.
\end{proof}

\subsection{Native windows and conditional Gaussian estimates}\label{spectral:windows}

For self-adjoint $K$, energy $E$ and $t>0$, put
\[
 T_t(K)=t\Im(K-E-it)^{-1}=(I+(K-E)^2/t^2)^{-1}.
\]
The dependence on $E$ will be implicit. For a coordinate set $\Lambda$,
write $\Tr_\Lambda$ for the trace of the principal compression.

We use the same observation for deleting a coordinate and for
removing the signed discrepancy. For $T>0$, $A=T^{1/2}$ and a
subspace $F$, let $P$ project onto $AF$. Then
\[
 \langle x,A(I-P)Ax\rangle=\min_{y\in F}\langle x-y,T(x-y)\rangle .
\]
This is squared distance to $AF$. In particular, for fixed $F$
the remaining form is monotone in $T$, even when its projection
changes. For $F=\C e_i$, completing the square gives
$T-Te_i e_i^*T/T_{ii}$.

The following determinant bound is a form of the higher-order
Minami estimate~\cite{Minami1996,GrafVaghi2007,BellissardHislopStolz2007}.
Here one-variable spectral averaging suffices.

\begin{lemma}[Principal determinants and trace tails]\label{shr:averaging}
\lean{Band2D.Spectral.averaging}\uses{def:ensemble}
Under $\mu$, fix a set $\Lambda$ of $q\ge1$ scalar coordinates
and $t>0$. Put $T=T_t(H)$ and $X=\Tr_\Lambda T$. For every
integer $p\ge1$ and $\theta\ge0$,
\[
 \mathbf E_\mu \sum_{\substack{J\subset\Lambda\\|J|=p}}\det T_{JJ}
 \le\binom qp(C_0\sqrt M\,t)^p,\qquad
 \mathbf E_\mu e^{\theta X}
 \le\exp\big(C_0q\sqrt M\,t(e^\theta-1)\big).
\]
Thus for $u\ge C\sqrt M$,
$\Pr_\mu\{X\ge qtu\}\le(C\sqrt M/u)^{qtu}$.
In particular $\Pr_\mu\{X>qtu\}\le(C\sqrt M/u)^p$ whenever
$u>0$ and $qtu\ge p$. On the full space,
\[
 \mathbf E_\mu\Tr T\le C_0\sqrt M Nt,\qquad
 \mathbf E_\mu\left(\frac{\Tr T}{Nt}\right)^2\le CM
 \quad(Nt\ge1).
\]
\end{lemma}
\begin{proof}
Write $H^{(i)}$ for the minor deleting $i$ and $R$ for the
remaining indices. The Schur complement of $T_{ii}$ satisfies
\[
 T_{RR}-T_{Ri}T_{iR}/T_{ii}
 =((T^{-1})_{RR})^{-1}
 =\big(I+t^{-2}((H^{(i)}-E)^2+H_{Ri}H_{iR})\big)^{-1}
 \preceq T_t(H^{(i)}).
\]
For $i\in J$, restrict to $J'=J\setminus\{i\}$ and take determinants.
Thus $\det T_{JJ}\le T_{ii}\det(T_t(H^{(i)})_{J'J'})$.
Only the first factor depends on $H_{ii}$. Given all other entries,
the diagonal resolvent is $(H_{ii}-z_i)^{-1}$ with $\Im z_i\ge t$
by Schur complementation. The density bound $C\sqrt M$ gives
\[
 \mathbf E_i T_{ii}
 \le C\sqrt M\,t\int_{\R}\frac{\Im z_i}{|v-z_i|^2}\,\dd v
 =C\pi\sqrt M\,t .
\]
This applies to every minor with the same constant. Iterate down
to the empty determinant $1$, then sum over $J$.

For $0\le\lambda\le1$, convexity gives
$e^{\theta\lambda}\le1+(e^\theta-1)\lambda$. Multiplying over the
eigenvalues of $T_{\Lambda\Lambda}$ and expanding in principal
minors yields
\[
 \mathbf E_\mu e^{\theta X}
 \le\mathbf E_\mu\det(I+(e^\theta-1)T_{\Lambda\Lambda})
 \le (1+C_0\sqrt M\,t(e^\theta-1))^q .
\]
Take $\theta=\log(u/(C_0\sqrt M))$ and $C\ge eC_0$ for the tail.
The power bound is trivial for $u<C\sqrt M$. Finally use $p=1,2$
and $(\Tr T)^2=\Tr(T^2)+2\sum_{i<j}\det T_{\{i,j\},\{i,j\}}$
with $\Tr(T^2)\le\Tr T$.
\end{proof}

\begin{lemma}[Conditional Gaussian estimates]\label{shr:fresh}
\lean{Band2D.Spectral.fresh}\uses{shr:record}
On any successful past of Definition~\ref{shr:record}, for any
past-measurable positive semidefinite matrix $Q$,
\[
 \mathbf E_{\rm fresh}\mathcal W Q\mathcal W
 =[\mathcal K(Q)]
 \preceq \frac{2h}{M}\big[\,\|B_l\|^2 \Tr_l Q\,I_l\,\big],
\]
where $\Tr_l$ denotes the trace in group $l$.
For a centered Gaussian vector $Z$ on a real Euclidean space,
including the realification of a complex space, set
$s^2=\mathbf E\|Z\|^2$. If $s^2>0$ and $u>0$ then
\[
 \Pr\{\|Z\|^2>u\}\le \exp(1/2-u/(4s^2)).
\]
For $s^2=0$ the probability is zero.
\end{lemma}
\begin{proof}
The conditional covariance is \eqref{both:cov}, proved from
\eqref{both:entries} in Lemma~\ref{both:spend}. Independence and
centering kill the off-block expectations and real frames preserve
the transpose term when $\iota=1$.
Both $Q_{ll}$ and $Q_{ll}^\top$ are positive semidefinite with norm
at most $\Tr_l Q$, and $\Tr(B_lQ_{ll})\le\|B_l\|\Tr_l Q$.
This proves the order bound.

If $\lambda_j$ are the eigenvalues of the real covariance of $Z$,
then $\sum_j\lambda_j=s^2$. For positive $s^2$, the scalar Gaussian
integral yields
\[
 \log\mathbf E\exp\big(\|Z\|^2/(4s^2)\big)
 =-\frac12\sum_j\log\big(1-\lambda_j/(2s^2)\big)\le\frac12
\]
by $-\log(1-x)\le2x$ on $[0,1/2]$. Apply Markov's inequality.
When $s^2=0$ the norm vanishes almost surely.
\end{proof}

\begin{lemma}[Comparison before and after the last draw]\label{shr:draw}
On a successful past in Definition~\ref{shr:record}, let
$0<\eta\le\omega$ and set
\[
 A=T_\eta(H)^{1/2},\qquad T_-=T_\omega(H^-),\qquad
 s_l=\Tr_l T_-,\qquad g_i=G^*e_i .
\]
For every $u>0$,
\begin{equation}\label{shr:norm}
 \Pr_{\rm fresh}\{\|\mathcal W\|>C_*h^{1/2-2\xi-u}\}
 \le 4kVM^2\exp(-c_1h^{-2u}/M).
\end{equation}
Before imposing any condition on the draw, one has
\begin{equation}\label{shr:variance}
 \begin{aligned}
 \sigma_i^2:=\mathbf E_{\rm fresh}\|T_-^{1/2}\mathcal Wg_i\|^2
 &\le C_* h^{1-4\xi} M^{-1}\sum_l s_l\|(g_i)_l\|^2\\
 &\le C_* M^{-1} A_4^{1/2} h^{1/2-9\xi}
                         \left(\sum_l s_l^2\right)^{1/2}.
 \end{aligned}
\end{equation}
Whenever $\|\mathcal W\|\le\omega$,
\begin{equation}\label{complex:order}
 A^2=T_\eta(H)\preceq T_\omega(H)\preceq3T_-\preceq9T_\omega(H).
\end{equation}
For the next bounds it suffices that $A^2\preceq3T_-$.
Let $P_*$ project onto $\operatorname{ran}(AD_*)$ and set
$K_*=A(I-P_*)A$. Then $0\preceq K_*\preceq T_\eta(H)$ and
\begin{align}
 \|T_\eta(H)-K_*\|_{\HS}^2&\le\Tr(AP_*A)\le\rank D_*,
     \label{shr:projrank}\\
 (K_*)_{ii}=\|(I-P_*)Ae_i\|^2
 &\le 2(\eta+\|\Sigma\|)^2\|g_i\|^2+
        6\|T_-^{1/2}\mathcal Wg_i\|^2 .\label{shr:projdiag}
\end{align}
\end{lemma}
\begin{proof}
The scalar Gaussian tail for each real component and a union bound
give the right side of \eqref{shr:norm} for the event that any
entry of any $X_l$ exceeds $h^{-u}/M$ in modulus. Otherwise
$\|X_l\|_{\HS}\le h^{-u}$ since $n_l\le M$. Use
$\mathcal W_l=\sqrt h J_l^* X_l J_l$ and $\|J_l\|\le C_*h^{-\xi}$.
In \eqref{shr:variance} both $g_i$ and $T_-$ are past-measurable.
Apply Lemma~\ref{shr:fresh} with $Q=T_-$ and then Cauchy--Schwarz
with the fourth moment in Lemma~\ref{shr:physical}.

If $\|\mathcal W\|\le\omega$, then
$\|(H^--E)v\|^2\le2\|(H-E)v\|^2+2\omega^2\|v\|^2$. Hence
\[
 \|v\|^2+\omega^{-2}\|(H^--E)v\|^2
 \le 3\big(\|v\|^2+\omega^{-2}\|(H-E)v\|^2\big),
\]
and the same holds with $H,H^-$ interchanged. Inversion reverses
the order, proving \eqref{complex:order} since $\eta\le\omega$.

Taking $F=\operatorname{ran}D_*$ in the distance formula removes
$D_*$ at a cost of $\rank P_*\le\rank D_*$. The difference $AP_*A$
is a positive contraction, giving \eqref{shr:projrank}. The construction is
measurable, for the range projection of $R$ is the limit of
$R(R^*R+tI)^{-1}R^*$ as $t\downarrow0$. The identity
\[
 e_i=(H-E-D_*-\mathcal W-\Sigma^*)g_i
\]
follows by taking the adjoint of the reference inverse. Apply
$(I-P_*)A$ on the left. The term with $D_*$ vanishes, and
$\|A(H-E)\|\le\eta$ by the spectral theorem.
Now $\|A\|\le1$ and $A^2\preceq3T_-$ bounds
$\|A\mathcal Wg_i\|^2$ by $3\|T_-^{1/2}\mathcal Wg_i\|^2$.
Squaring the sum of the two bounds gives \eqref{shr:projdiag}.
\end{proof}

\section{Spectral windows and proof of the complex theorem}\label{spectral:proof}
\subsection{Comparing spectral projections at two heights}\label{complex:direct}

We prove Theorem~\ref{thm:complex}.
There are two steps. At each energy we project away the range of the
signed discrepancy. We then use the resulting diagonal estimate at
neighboring energies to control the variance of the last Gaussian
draw. A scalar quadratic inequality closes the estimate. Widening the
window afterwards reduces the number of projections we need.

\paragraph{Choice of the terminal time.}
Write $\delta$ for the loss in the terminal exponent, independently
of the flag threshold in Chapter~\ref{p:C-J}. Fix $0<\delta<1/100$, put $a=1-\delta$ and take
$0<\xi\le\delta/100$. Use Lemma~\ref{shr:extract} at
\eqref{complex:horizon} with any prescribed failure power $B$. Take
\begin{equation}\label{complex:heights}
 h\asymp V^{-a},\qquad \eta=h^{2/3},\qquad \omega=h^{1/2-\delta}.
\end{equation}

\paragraph{A quantity on the native probability space.}
Let $\mathcal G_\eta$ be an equally spaced grid on $I'$ containing
its endpoints, of spacing between $\eta/2$ and $\eta$. Write
$T_t(E)=T_t(H)$ at center $E$ and $A_E=T_\eta(E)^{1/2}$.
For $E\in\mathcal G_\eta$ define
\begin{equation}\label{complex:minimum}
 k_E=\min_{P=P^*=P^2,\ \rank P\le r_*}
          \max_i\big(A_E(I-P)A_E\big)_{ii}.
\end{equation}
This is a continuous function of $H$ by compactness. Given a
minimizer, put $K_E=A_E(I-P)A_E$, $R_E=A_E P A_E$. Then
\[
 T_\eta(E)=K_E+R_E,\qquad 0\preceq K_E,R_E\preceq T_\eta(E),
 \quad \max_i(K_E)_{ii}=k_E,\quad \Tr R_E\le r_*.
\]
All subsequent deterministic bounds hold for any minimizer.

Fix one grid energy and use only its coupling from Chapter~\ref{p:C-J}. We show that
with native probability at least $1-C_B V^{-B}$,
\begin{align}
 \Tr T_\omega(E)&\le N\omega h^{-\xi},\label{complex:trace}\\
 k_E&\le C_*\big(h^{1/3-6\xi}+A_4^{1/2}h^{1/2-19\xi}\big)
   +C_{B,*}(\log V) A_4^{1/2} h^{1/2-9\xi}
        \left(\sum_l (\Tr_l T_\omega(E))^2\right)^{1/2}.
 \label{complex:one}
\end{align}
For \eqref{complex:trace} apply Lemma~\ref{shr:averaging} with
$q=N$, $t=\omega$, $u=h^{-\xi}$. Since $C\sqrt M h^\xi=o(1)$ and
$N\omega h^{-\xi}\gg\log V$, the failure probability is $o(V^{-B})$.

Apply Lemma~\ref{shr:draw} with $u=\xi$. On a successful past the
exceptional probability in \eqref{shr:norm} is at most
$4kVM^2\exp(-c_1 h^{-2\xi}/M)=o(V^{-B})$. Hence
$\|\mathcal W\|\le C_*h^{1/2-3\xi}\le\omega$ off that event.
The Gaussian tail in Lemma~\ref{shr:fresh} gives
$\|T_-^{1/2}\mathcal Wg_i\|^2\le C_B(\log V)\sigma_i^2$
for all $i$, except with conditional probability $O(V^{-B})$.
We intersect with \eqref{complex:order} only after this estimate.
In particular no completed trace enters the conditioning.

The projection $P_*$ of Lemma~\ref{shr:draw} is admissible in
\eqref{complex:minimum} by \eqref{complex:data}. For the deterministic
term in \eqref{shr:projdiag}, Lemma~\ref{shr:physical} gives
\[
 (\eta+\|\Sigma\|)^2\|g_i\|^2
 \le C_*\big(h^{1/3-6\xi}+A_4^{1/2}h^{1/2-19\xi}\big).
\]
Use \eqref{shr:variance} with $s_l\le3\Tr_l T_\omega(E)$ from
\eqref{complex:order} and $M^{-1}\le1$ in the Gaussian term.
This proves \eqref{complex:one}. It involves only $H$. A union bound therefore gives
\eqref{complex:trace}--\eqref{complex:one} at all grid points
with error $O_B(\eta^{-1} V^{-B})$, without any coupling across
different energies.

\subsection{Control of the broad spectral window}\label{spectral:broad}
For all real $x$ let $d_x=\min(1,\dist(x,\mathbb R\setminus I'))$,
and set $K=\max_{E\in\mathcal G_\eta} d_E^2 k_E$.
For a grid center $E$ write $d=d_E$, restrict the sum to
$F\in\mathcal G_\eta$ with $|F-E|\le d/2$, and put
$b_F=(1+|F-E|^2/\omega^2)^{-1}$. We claim
\begin{equation}\label{complex:cover}
 d^2 T_\omega(E)\preceq C d^2\sum_F b_F T_\eta(F)
                      + C\omega^2 I,\qquad \sum_F b_F\le C\omega/\eta .
\end{equation}
For $d\le4\eta$ the last operator term suffices since $\omega\ge\eta$.
Otherwise, at any eigenvalue with $|\lambda-E|\le d/4$, a grid
point within $\eta$ of $\lambda$ belongs to the sum. Its narrow
multiplier is at least $1/2$ and $b_F$ is comparable to the broad
multiplier. For $|\lambda-E|>d/4$ the latter is at most
$16\omega^2/d^2$. This proves the comparison by spectral calculus.
Intervals of length $\omega$ contain $O(\omega/\eta)$ centers,
and the weights decay quadratically.

Here $d_F\ge d/2$, so $d^2\Tr_l K_F\le4MK$.
Put $t_l=\Tr_l T_\omega(E)\le M$. Multiply the group trace of
\eqref{complex:cover} by $t_l$ and sum. Since
$\sum_l t_l\Tr_l R_F\le M\Tr R_F\le Mr_*$, we obtain
\begin{equation}\label{complex:squares}
 d^2\sum_l t_l^2
 \le CM\left[(\omega K/\eta+\omega^2)\Tr T_\omega(E)
                     +d^2(\omega/\eta)r_*\right].
\end{equation}
The rank is paid once over the whole space, with the factor $d^2$
even at the endpoints.

Multiply \eqref{complex:one} by $d_E^2$, use $d_E^2\le d_E$ on
the square root and insert \eqref{complex:trace} and
\eqref{complex:squares}. Maximizing gives
\begin{align*}
 K&\le h^{-o(1)}\bigg[h^{1/3-6\xi}+h^{1/2-19\xi}\\
 &\hspace{3em}
 +h^{-9\xi}\sqrt{Vh}\left(
 h^{-\xi/2}\frac{\omega}{\sqrt\eta}\sqrt K
 +h^{-\xi/2}\omega^{3/2}
 +\sqrt{\frac{r_*\omega}{N\eta}}\right)\bigg].
\end{align*}
Here $M$, $\log V$ and $A_4$ are all bounded by $h^{-o(1)}$.
Use $b\sqrt K\le K/2+b^2/2$ and $r_*/N\le h^{1-o(1)}$.
All three window terms are controlled by one scale, since
\[
 \omega^{3/2},\ \sqrt{h\omega/\eta}\le \frac{\omega^2}{\eta}
       =h^{1/3-2\delta},\qquad
 (Vh)h^{-19\xi}\asymp h^{-\delta/(1-\delta)-19\xi}\le h^{-2\delta}.
\]
Indeed $\delta/(1-\delta)+19\xi<2\delta$.
Thus $K\le h^{1/3-4\delta}$ eventually. The choice $\eta=h^{2/3}$
balances the deterministic cost $\eta^2/h$ with $h/\eta$ from
squaring the coefficient of $\sqrt K$ at $\omega=\sqrt h$.
For grid centers within $o(1)$ of $I$, $d_E$ is bounded below, so
\begin{equation}\label{complex:small}
 k_E\le C_{I,I'} h^{1/3-4\delta}\le V^{-1/3+5\delta}.
\end{equation}

\ifAlternatives
\paragraph{Local form and individual powers.}
For $d>0$ divide \eqref{complex:cover} and \eqref{complex:squares}
by $d^2$ to obtain, with the same restricted sum,
\begin{equation}\label{complex:local-cover}
 T_\omega(E)\preceq C\sum_F b_F T_\eta(F)+C\omega^2 d^{-2}I,
 \qquad \sum_F b_F\le C\omega/\eta .
\end{equation}
\begin{equation}\label{complex:local-squares}
 \sum_l t_l^2
 \le C M\left[
   \frac{\omega K/\eta+\omega^2}{d^2}\Tr T_\omega(E)
       +\frac{\omega}{\eta} r_*\right].
\end{equation}
For $d\le4\eta$ one may also use $d^2 k_E\le16\eta^2$ directly.
In either case the powers from the three terms in parentheses in the bound for
$K$, after absorption and up to $o(1)$, are
\[
 \begin{aligned}
 &\tfrac13-2\delta-19\xi-\tfrac{\delta}{1-\delta},\qquad
 \tfrac34-\tfrac32\delta-\tfrac{19}2\xi-\tfrac{\delta}{2(1-\delta)},\\
 &\tfrac5{12}-\tfrac12\delta-9\xi-\tfrac{\delta}{2(1-\delta)} .
 \end{aligned}
\]
Each exceeds $1/3-4\delta$.
\fi

\subsection{From spectral projections to arbitrary sets}\label{spectral:sets}
For a set $S$ of scalar coordinates write $P_S$ for its projection.
Set $t_j=\eta^2/((\lambda_j-E)^2+\eta^2)$ for the multiplier at
$\lambda_j$. If $|\lambda_j-E|\le\eta$, then
$A_E\psi_j=\sqrt{t_j}\psi_j$ and $t_j\ge1/2$. For \emph{any}
orthogonal projection $P$, put $K_E=A_E(I-P)A_E$ and
$\kappa=\max_i(K_E)_{ii}$. Then
\begin{equation}\label{complex:projection}
 \sqrt{t_j}\,\|P_S\psi_j\|
 \le\|P_S A_E(I-P)\|_{\HS}+\|P\psi_j\|
 =\sqrt{\Tr(P_S K_E)}+\|P\psi_j\|
 \le\sqrt{|S|\kappa}+\|P\psi_j\|.
\end{equation}

\subsubsection*{Widening the window without another comparison}
Fix $1\le R\le V^{1/6}$. Keep every $\lfloor R\rfloor$-th point
of the original grid starting with the left endpoint, and include
the right endpoint. There are $O((R\eta)^{-1})$ such points.
Assign each bulk eigenvalue to a nearest retained center $E$, so
$|\lambda_j-E|\le R\eta=o(1)$ uniformly. Thus \eqref{complex:small}
applies. For a minimizer $P$ at $E$ keep $F=A_E^{-1}\operatorname{ran}P$
fixed. Let $A'=T_{R\eta}(E)^{1/2}$ and let $P'$ project onto $A'F$,
so $\rank P'=\rank P\le r_*$. By scalar comparison
$T_{R\eta}(E)\preceq R^2T_\eta(E)$. The distance formula at the
start of Section~\ref{spectral:windows} therefore gives
\begin{equation}\label{complex:widen}
 \|(I-P')A'e_i\|^2=\min_{y\in F}\|A'(e_i-y)\|^2
 \le R^2\min_{y\in F}\|A_E(e_i-y)\|^2\le R^2 k_E .
\end{equation}
Now \eqref{complex:projection} at height $R\eta$ with $P'$ gives
$\|P_S\psi_j\|^2\le4R^2|S|k_E+4\|P'\psi_j\|^2$.
The sum of $\|P'\psi_j\|^2$ over all vectors assigned to $E$
is at most $\rank P'\le r_*$. Consequently
\begin{equation}\label{complex:budget}
 \begin{aligned}
 \|P_S\psi_j\|^2&\le4R^2|S|V^{-1/3+5\delta}+e_j(R),\\
 \frac1N\sum_{\lambda_j\in I}e_j(R)&\le\frac{C_I r_*}{NR\eta}
                       \le R^{-1}V^{-1/3+2\delta}.
 \end{aligned}
\end{equation}
At $R=1$ this uses the original grid and $P'=P$.
\ifAlternatives
Writing $e_j=e_j(1)$ gives the original estimate
\[
 \|P_S\psi_j\|^2\le4|S|V^{-1/3+5\delta}+e_j,\qquad
 \frac1N\sum_{\lambda_j\in I}e_j\le\frac{C_I r_*}{N\eta}
        \le V^{-1/3+2\delta}.
\]
\fi
Take $e_j(R)$ to be the maximum over $S$ of the positive part of the
excess over the first term. It is bounded by $4\|P'\psi_j\|^2$,
Borel by Lemma~\ref{both:borel} and continuous in $R$ for each
simple-spectrum matrix. Neither a measurable choice of minimizers
nor a union bound over sets or widths is needed.

\begin{proof}[Proof of Theorem~\ref{thm:complex}]
Choose $5\delta<\epsilon/3$ and $B>D+2$ in
\eqref{complex:data} and \eqref{complex:heights}. Since
$\eta^{-1}\le C V^{2/3}$, the grid error is at most $V^{-D}$
eventually. Absorbing the factor four in \eqref{complex:budget}
gives \eqref{complex:tradeoff} with $\epsilon/3$ in place of
$\epsilon$, including \eqref{complex:strong} at $R=1$.

A ball of radius $L^\alpha$, or any set of $O(V^\alpha)$ sites,
contains $O(M V^\alpha)$ coordinates. Take
\[
 R=V^{(1/3-\alpha-\epsilon)/2},\qquad
 R^2 |S|V^{-1/3+\epsilon/3}=O(M V^{-2\epsilon/3})=o(1).
\]
Thus every counted vector uses
$e_j(R)\ge1/4$ eventually, regardless of its set. Summing gives
\[
 \frac{n_{L^\alpha}(I)}N\le 4R^{-1}V^{-1/3+\epsilon/3}
   =4V^{-(1-\alpha)/2+5\epsilon/6}.
\]
Using $n_{L^\alpha}(I)\le N$ on failure proves \eqref{complex:count}.
\end{proof}

\ifAlternatives
\input{Gaussian-RBM-ver2-supplement/single-height.tex}
\fi

\section{Localization lengths in the two symmetry classes}\label{both:end}
\subsection{From spatial mass to length bounds}

The real proof uses \eqref{direct:uniform}--\eqref{direct:cell-input}
for every input on one event. In particular, \eqref{real:perturb}
preserves the linear half-mass radius when
$\sum_a\|U_a\|^2=O(V^{-1})$. The complex proof permits arbitrary
norm for the signed discrepancy. Its rank controls the total exceptional mass
in \eqref{complex:budget}. In particular, for any
$0<\alpha<1/3$ and $0<\epsilon<1/3-\alpha$, the argument applies
to all sets of $O(V^\alpha)$ sites, including disconnected sets
chosen separately for each eigenvector. Equation~\eqref{complex:widen}
trades a factor $R^2$ in the coordinate estimate for a factor
$R^{-1}$ in the number of centers. This gives the power
$(1-\alpha)/2$ in \eqref{complex:count}. At $R=1$, off a fraction
$O(V^{-1/3+\epsilon+\beta})$ of the full basis, $e_j\le V^{-\beta}$
for any $0<\beta<1/3-\epsilon$.

\subsection{Interpretation of the exponents}
For $0<\alpha<1/3$ fix $0<\epsilon<1/3-\alpha$ and $D>0$.
Take $\log V\sim c_0 W^4$ with $0<c_0<c$ from
Theorem~\ref{thm:complex}. Since $\log L^\alpha=(\alpha/2)\log V$,
for every $0<a<\alpha c_0/2$ equation \eqref{complex:count} gives
\[
 \frac1N\mathbf E_\mu\#\{j:\lambda_j\in I,\
            R_{1/2}(\psi_j)\le e^{aW^4}\}
 \le 4V^{-(1-\alpha)/2+\epsilon}+V^{-D}\longrightarrow0 .
\]
For $\alpha=1/10$ this allows $0<a<c_0/20$ and gives
$4V^{-9/20+\epsilon}+V^{-D}$ for $0<\epsilon<7/30$.

In the real case take $\log V\sim c_0W^2$ with $c_0$ small enough
for Theorem~\ref{thm:real}. With probability at least $1-N^{-D}$,
all bulk eigenvectors satisfy $R_{1/2}(\psi)\ge c_D L$.
As $\log(c_D L)\sim c_0W^2/2$, this implies
$R_{1/2}(\psi)>e^{aW^2}$ for every fixed $0<a<c_0/2$.

The word \emph{sharp} in the title refers to agreement of the
exponents with the scaling prediction below. Both implications are
finite-volume lower bounds. The complex estimate
\eqref{formula:C-J-21} contains $\sqrt{1+\log N}/n$ and $(1+T)/n^2$, with $n=W^2/k$
and $T\sim a\log V$ for fixed $.90\le a<1$. Both terms diverge for $\log V\gg W^4$ at
fixed $k$. This limits the argument. It gives no upper bound on the
localization length.

\subsection{Comparison with scaling theory}
In the perturbative two-dimensional
scaling theory, let $t$ be the inverse dimensionless conductance up to
a constant. The leading terms in $\mathrm dt/\mathrm d\log L$ are
$2t^2$ in the orthogonal class and $2t^3$ in the unitary class in the
normalization of Evers and Mirlin \cite[(2.17) and (2.21)]{evers2008anderson},
who write $\beta(t)=-\mathrm dt/\mathrm d\log L$.
Assuming $t_0\asymp M^{-1}$, integration up to a fixed small coupling
predicts logarithmic scales of orders $M$ and $M^2$, respectively.
Lerner and Imry give the corresponding two-dimensional
conductance comparison \cite[(2a), (2b) and the discussion of (9)]{LernerImry1995}.
The symmetry distinction matters here. The overview in
\cite[p.~2]{2D_Band} describes the heuristic $\log\ell_{\rm loc}\asymp W^2$ for
localization length $\ell_{\rm loc}$ without separating the two classes.
We do not derive $t_0$ for these ensembles or prove optimality of
either power.

\ifAlternatives
\input{Gaussian-RBM-ver2-supplement/real-moving-frames.tex}
\fi

\clearpage
\phantomsection\label{ref:list}
\addcontentsline{toc}{chapter}{References}
\begingroup
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}
\Urlmuskip=0mu plus 1mu\relax
% \AddToHookNext{cmd/thebibliography/after}{
%   \setlength{\itemsep}{.55em}
%   \setlength{\parsep}{0pt}
%   \item[]\hspace*{-\leftmargin}\textcolor{muted}{When an arXiv version is listed, references to numbered
%   results and pages use that version.}
% }
\bibliographystyle{abbrvurl}
\bibliography{ref}

@article{Wegner1,
  title = {Disordered system with $n$ orbitals per site: $n=\ensuremath{\infty}$ limit},
  author = {Wegner, Franz J.},
  journal = {Phys. Rev. B},
  volume = {19},
  issue = {2},
  pages = {783--792},
  numpages = {0},
  year = {1979},
  month = {Jan},
  publisher = {American Physical Society},
  doi = {10.1103/PhysRevB.19.783},
  url = {https://link.aps.org/doi/10.1103/PhysRevB.19.783}
}

@article{DYYY25,
  title={Delocalization of two-dimensional random band matrices},
  author={Dubova, Sofiia and Yang, Kevin and Yau, Horng-Tzer and Yin, Jun},
  journal={arXiv:2503.07606},
  url={https://arxiv.org/abs/2503.07606v1},
  year={2025}
}

@article{DYYY25_d3,
  title={Delocalization of Non-Mean-Field Random Matrices in Dimensions $d\ge 3$},
  author={Dubova, Sofiia and Yang, Fan and Yau, Horng-Tzer and Yin, Jun},
  journal={arXiv:2507.20274},
  year={2025}
}

@article{PRBM,
  title={Localization Lengths of Power-Law Random Band Matrices},
  author={Fan, Jiaqi and Yang, Fan and Yin, Jun},
  journal={arXiv:2604.12248},
  year={2026}
}

@article{YY_25,
	author = {Yau, H.-T. and Yin, J.},
	journal = {arXiv:2501.01718},
	title = {Delocalization of One-Dimensional Random Band Matrices},
	url = {https://arxiv.org/abs/2501.01718v5},
	note = {Version 5, 8 December 2026},
	year = {2025}}

@article{RBSO,
  title={Delocalization of a general class of random block {S}chr{\"o}dinger operators},
  author={Yang, Fan and Yin, Jun},
  journal={arXiv preprint arXiv:2501.08608},
  year={2025}
}

@article{RBSO1D,
    title={On the localization length of finite-volume random block {S}chr\"odinger operators}, 
    author={Steven Khang Truong and Fan Yang and Jun Yin},
    year={2025},
    journal={arXiv:2503.11382}, 
}

@article{Block_reduction,
    url={https://arxiv.org/abs/2507.11945v2},
    title={A block reduction method for random band matrices with general variance profiles}, 
    author={Jiaqi Fan and Fan Yang and Jun Yin},
    year={2025},
    journal={arXiv:2507.11945}, 
}

@article{Bandedge,
  title={Delocalization of random band matrices at the edge},
  author={Fan Yang and Jun Yin},
  journal={arXiv:2505.11993},
  year={2025}
}

@article{10.1214/19-ECP278,
author = {Per von Soosten and Simone Warzel},
title = {{Random characteristics for Wigner matrices}},
volume = {24},
number = {75},
eprint = {1906.10677v2},
archivePrefix = {arXiv},
journal = {Electron. Commun. Probab.},
publisher = {Institute of Mathematical Statistics and Bernoulli Society},
pages = {1--12},
year = {2019},
doi = {10.1214/19-ECP278},
URL = {https://doi.org/10.1214/19-ECP278}
}

@article{DY,
    author = {Sofiia Dubova and Kevin Yang},
    title = {{Quantum diffusion and delocalization in one-dimensional band matrices via the flow method}},
    year = {2024},
    journal={arXiv:2412.15207},
    URL={https://arXiv.org/abs/2412.15207v1}
}

@article{Cipolloni2024,
	author = {Cipolloni, Giorgio and Peled, Ron and Schenker, Jeffrey and Shapiro, Jacob},
	date = {2024/03/13},
	doi = {10.1007/s00220-024-04948-1},
	id = {Cipolloni2024},
	isbn = {1432-0916},
	journal = {Comm. Math. Phys.},
	number = {3},
	pages = {82},
	title = {Dynamical Localization for Random Band Matrices Up to {$W\ll N^{1/4}$}},
	url = {https://doi.org/10.1007/s00220-024-04948-1},
	volume = {405},
	year = {2024}}

@article{erdHos2025zigzag,
  title={The Zigzag Strategy for Random Band Matrices},
  author={Erd{\H{o}}s, L{\'a}szl{\'o} and Riabov, Volodymyr},
  journal={arXiv:2506.06441},
  url={https://arxiv.org/abs/2506.06441v1},
  year={2025}
}

@article{Xu:2024aa,
	author = {Changji Xu and Fan Yang and Horng-Tzer Yau and Jun Yin}, 
	doi = {10.1214/23-AOP1670},
	journal = {Ann. Probab.},
	number = {3},
	pages = {765--837 },
	title = {Bulk universality and quantum unique ergodicity for random band matrices in high dimensions},
	url = {https://doi.org/10.1214/23-AOP1670},
	volume = {52},
	year = {2024}}

@misc{stone2024randommatrixmodelquantum,
	archiveprefix = {arXiv},
	author = {Bertrand Stone and Fan Yang and Jun Yin},
	eprint = {2312.07297},
	primaryclass = {math.PR},
	title = {A random matrix model towards the quantum chaos transition conjecture},
	url = {https://arxiv.org/abs/2312.07297},
	year = {2024}}

@article{Localization1_2,
Author = {Reuben Drogin},
	Journal = {arXiv:2508.05802},
	Title = {Localization of One-Dimensional Random Band Matrices},
	year={2025}}

@article{Chen2022,
Author = {Nixia Chen and Charles K Smart},
	Journal = {arXiv:2206.06439},
	Title = {Random band matrix localization by scalar fluctuations},
	year={2022}}

@article{PhysRevLett.52.1,
	author = {Bohigas, O. and Giannoni, M. J. and Schmit, C.},
	doi = {10.1103/PhysRevLett.52.1},
	issue = {1},
	journal = {Phys. Rev. Lett.},
	month = {Jan},
	numpages = {0},
	pages = {1--4},
	publisher = {American Physical Society},
	title = {Characterization of Chaotic Quantum Spectra and Universality of Level Fluctuation Laws},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.52.1},
	volume = {52},
	year = {1984}}

@article{doi:10.1098/rspa.1977.0140,
	author = {Berry, Michael Victor and Tabor, M.},
	doi = {10.1098/rspa.1977.0140},
	eprint = {https://royalsocietypublishing.org/doi/pdf/10.1098/rspa.1977.0140},
	journal = {Proc. Roy. Soc. London Ser. A},
	number = {1686},
	pages = {375-394},
	title = {Level clustering in the regular spectrum},
	url = {https://royalsocietypublishing.org/doi/abs/10.1098/rspa.1977.0140},
	volume = {356},
	year = {1977},
	}

@article{Shcherbina:2021wz,
	author = {Shcherbina, Mariya and Shcherbina, Tatyana},
	doi = {10.1007/s00220-021-04135-6},
	id = {Shcherbina2021},
	isbn = {1432-0916},
	journal = {Comm. Math. Phys.},
	number = {2},
	pages = {667--716},
	title = {Universality for 1d Random Band Matrices},
	url = {https://doi.org/10.1007/s00220-021-04135-6},
	volume = {385},
	year = {2021}}

@article{Power-RBM,
	author = {Mirlin, Alexander D. and Fyodorov, Yan V. and Dittes, Frank-Michael and Quezada, Javier and Seligman, Thomas H.},
	journal = {Physical Review E},
	journal1 = {Phys. Rev. E},
	month = {10},
	number = {4},
	pages = {3221--3230},
	publisher = {American Physical Society},
	title = {Transition from localized to extended eigenstates in the ensemble of power-law random banded matrices},
	url = {https://link.aps.org/doi/10.1103/PhysRevE.54.3221},
	volume = {54},
	year = {1996}}

@article{PhysRevLett.67.2405,
	author = {Fyodorov, Yan V. and Mirlin, Alexander D.},
	doi = {10.1103/PhysRevLett.67.2405},
	issue = {18},
	journal = {Phys. Rev. Lett.},
	numpages = {0},
	pages = {2405--2409},
	publisher = {American Physical Society},
	title = {Scaling properties of localization in random band matrices: A \ensuremath{\sigma}-model approach},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.67.2405},
	volume = {67},
	year = {1991}}

@article{PhysRevLett.66.986,
	author = {Feingold, Mario and Leitner, David M. and Wilkinson, Michael},
	doi = {10.1103/PhysRevLett.66.986},
	issue = {8},
	journal = {Phys. Rev. Lett.},
	numpages = {0},
	pages = {986--989},
	publisher = {American Physical Society},
	title = {Spectral statistics in semiclassical random-matrix ensembles},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.66.986},
	volume = {66},
	year = {1991}}

@article{PhysRevLett.64.1851,
	author = {Casati, Giulio and Molinari, Luca and Izrailev, Felix},
	doi = {10.1103/PhysRevLett.64.1851},
	issue = {16},
	journal = {Phys. Rev. Lett.},
	numpages = {0},
	pages = {1851--1854},
	publisher = {American Physical Society},
	title = {Scaling properties of band random matrices},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.64.1851},
	volume = {64},
	year = {1990}}

@article{PhysRevLett.64.5,
	author = {Casati, G. and Guarneri, I. and Izrailev, F. and Scharf, R.},
	doi = {10.1103/PhysRevLett.64.5},
	issue = {1},
	journal = {Phys. Rev. Lett.},
	numpages = {0},
	pages = {5--8},
	publisher = {American Physical Society},
	title = {Scaling behavior of localization in quantum chaos},
	url = {https://link.aps.org/doi/10.1103/PhysRevLett.64.5},
	volume = {64},
	year = {1990}}

@article{erdHos2013local,
	author = {Erd{\H{o}}s, L{\'a}szl{\'o} and Knowles, Antti and Yau, Horng-Tzer and Yin, Jun},
	journal = {Electron. J. Probab.},
	pages = {1--58},
	publisher = {Institute of Mathematical Statistics and Bernoulli Society},
	title = {The local semicircle law for a general class of random matrices},
	volume = {18},
	year = {2013}}

@article{bourgade2017universality,
	author = {Bourgade, Paul and Erd{\H{o}}s, Laszlo and Yau, Horng-Tzer and Yin, Jun},
	journal = {Adv. Theor. Math. Phys.},
	number = {3},
	pages = {739--800},
	title = {Universality for a class of random band matrices},
	volume = {21},
	year = {2017}}

@article{yang2021random,
	author = {Yang, Fan and Yin, Jun},
	journal = {Probab. Theory Related Fields},
	number = {1},
	pages = {451--540},
	publisher = {Springer Berlin Heidelberg},
	title = {Random band matrices in the delocalized phase, {III}: Averaging fluctuations},
	volume = {179},
	year = {2021}}

@article{bourgade2019random,
	author = {Bourgade, Paul and Yang, Fan and Yau, H-T and Yin, Jun},
	journal = {J. Stat. Phys.},
	number = {6},
	pages = {1189--1221},
	publisher = {Springer US},
	title = {Random band matrices in the delocalized phase, {II}: Generalized resolvent estimates},
	volume = {174},
	year = {2019}}

@article{yang2021delocalization,
	author = {Yang, Fan and Yau, Horng-Tzer and Yin, Jun},
	doi = {10.1007/s00220-026-05682-6},
	isbn = {1432-0916},
	journal = {Comm. Math. Phys.},
	number = {7},
	pages = {151},
	title = {Delocalization and Quantum Diffusion of Random Band Matrices in High Dimensions {I}: Self-energy Renormalization},
	url = {https://doi.org/10.1007/s00220-026-05682-6},
	volume = {407},
	year = {2026}	
	}

@article{yang2022delocalization,
	author = {Yang, Fan and Yau, Horng-Tzer and Yin, Jun},
	doi = {10.1007/s00220-022-04474-y},
	isbn = {1432-0916},
	journal = {Comm. Math. Phys.},
	number = {2},
	pages = {527--622},
	title = {Delocalization and Quantum Diffusion of Random Band Matrices in High Dimensions {II}: T-expansion},
	url = {https://doi.org/10.1007/s00220-022-04474-y},
	volume = {396},
	year = {2022}}

@article{bourgade2020random,
	author = {Bourgade, Paul and Yau, Horng-Tzer and Yin, Jun},
	journal = {Comm. Pure Appl. Math.},
	number = {7},
	pages = {1526--1596},
	title = {Random band matrices in the delocalized phase, {I}: Quantum unique ergodicity and universality},
	volume = {73},
	year = {2020}}

@article{EK_band1,
	author = {Erd{\H{o}}s, L{\'a}szl{\'o} and Knowles, Antti},
	doi = {10.1007/s00023-011-0104-5},
	eprint = {1005.1838v4},
	archivePrefix = {arXiv},
	journal = {Ann. Henri Poincar{\'e}},
	number = {7},
	pages = {1227--1319},
	title = {Quantum Diffusion and Delocalization for Band Matrices with General Distribution},
	volume = {12},
	year = {2011}}

@inproceedings{PB_review,
  title={Random band matrices},
  author={Bourgade, Paul},
  booktitle={Proceedings of the International Congress of Mathematicians: Rio de Janeiro 2018},
  pages={2759--2783},
  year={2018},
  organization={World Scientific}
}

@article{evers2008anderson,
  title={{Anderson} transitions},
  author={Evers, Ferdinand and Mirlin, Alexander D},
  doi={10.1103/RevModPhys.80.1355},
  journal={Rev. Modern Phys.},
  volume={80},
  number={4},
  pages={1355--1417},
  year={2008},
  publisher={APS}
}

@incollection{Spencer1,
	address = {Berlin, Heidelberg},
	author = {T. Spencer},
	booktitle = {Quantum Many Body Systems},
	publisher = {Springer},
	series = {Lecture Notes in Mathematics, vol 2051},
	title = {{SUSY} statistical mechanics and random band matrices},
	year = 2012}

@incollection{Spencer2,
	address = {New York},
	author = {T. Spencer},
	booktitle = {Oxford Handbook of Random Matrix Theory},
	chapter = 23,
	editor = {G. Akemann and J. Baik and P. {Di Francesco}},
	publisher = {Oxford University Press},
	title = {Random banded and sparse matrices},
	year = 2011}

@article{Spencer3,
	author = {T. Spencer},
	journal = {Curr. Dev. Math.},
	pages = {229--260},
	title = {Duality, statistical mechanics and random matrices},
	volume = {2012},
	year = {2012}}

@article{HeMa2018,
	author = {He, Y. and Marcozzi, M.},
	doi = {10.1007/s10955-019-02385-2},
	journal = {J. Stat. Phys.},
	number = {4},
	pages = {666--716},
	title = {Diffusion Profile for Random Band Matrices: A Short Proof},
	url = {https://doi.org/10.1007/s10955-019-02385-2},
	volume = {177},
	year = {2019}}

@article{Anderson,
	author = {Anderson, P. W.},
	issue = {5},
	journal = {Phys. Rev.},
	numpages = {0},
	pages = {1492--1505},
	title = {Absence of Diffusion in Certain Random Lattices},
	volume = {109},
	year = {1958}}

@article{Wigner,
	author = {E. P. Wigner},
	journal = {Ann. of Math. (2)},
	number = {3},
	pages = {548--564},
	title = {Characteristic Vectors of Bordered Matrices With Infinite Dimensions},
	volume = {62},
	year = {1955}}

@article{BaoErd2015,
	author = {Bao, Z. and Erd{\H{o}}s, L.},
	doi = {10.1007/s00440-015-0692-y},
	eprint = {1503.07510v1},
	archivePrefix = {arXiv},
	journal = {Probab. Theory Related Fields},
	number = {3},
	pages = {673--776},
	title = {Delocalization for a class of random block band matrices},
	volume = {167},
	year = {2017}}

@article{DisPinSpe2002,
	author = {Disertori, M. and Pinson, L. and Spencer, T.},
	journal = {Comm. Math. Phys.},
	pages = {83--124},
	title = {Density of states for random band matrices},
	volume = {232},
	year = {2002}}

@article{ErdKno2011,
	author = {Erd{\H{o}}s, L. and Knowles, A.},
	doi = {10.1007/s00220-011-1204-2},
	eprint = {1002.1695v5},
	archivePrefix = {arXiv},
	journal = {Comm. Math. Phys.},
	number = {2},
	pages = {509--554},
	title = {Quantum Diffusion and Eigenfunction Delocalization in a Random Band Matrix Model},
	volume = {303},
	year = {2011}}

@article{Sch2009,
	author = {Schenker, J.}, 
	journal = {Comm. Math. Phys.},
	pages = {1065--1097},
	title = {Eigenvector localization for random band matrices with power law band width},
	volume = {290},
	year = {2009}}

@article{PelSchShaSod,
	author = {Peled, R. and Schenker, J. and Shamis, M. and Sodin, S.},
	journal = {Int. Math. Res. Not. IMRN},
	number = {4},
	pages = {1030-1058},
	title = {On the {Wegner} Orbital Model},
	volume = {2019},
	year = {2019}}

@article{Sch2014,
	author = {Shcherbina, T.},
	journal = {J. Stat. Phys.},
	pages = {466--499},
	title = {Universality of the local regime for the block band matrices with a finite number of blocks},
	volume = {155},
	year = {2014}}

@article{Sch1,
	author = {Shcherbina, T.},
	journal = {Comm. Math. Phys.},
	pages = {45--82},
	title = {On the Second Mixed Moment of the Characteristic Polynomials of 1D Band Matrices},
	volume = {328},
	year = {2014}}

@article{Sch2,
	author = {Shcherbina, T.},
	journal = {J. Math. Phys.},
	title = {Universality of the second mixed moment of the characteristic polynomials of the 1D band matrices: Real symmetric case},
	volume = {56},
	year = {2015}}

@article{SchMT,
	author = {Shcherbina, M. and Shcherbina, T.},
	journal = {Comm. Math. Phys.},
	number = {3},
	pages = {1009--1044},
	title = {Characteristic Polynomials for 1D Random Band Matrices from the Localization Side},
	volume = {351},
	year = {2017}}

@article{Sch3,
	author = {Shcherbina, M. and Shcherbina, T.},
	doi = {10.1007/s10955-018-1969-1},
	journal = {J. Stat. Phys.},
	number = {2},
	pages = {627--664},
	title = {Universality for 1d Random Band Matrices: Sigma-Model Approximation},
	url = {https://doi.org/10.1007/s10955-018-1969-1},
	volume = {172},
	year = {2018}}

@article{Sod2010,
	author = {Sodin, S.},
	journal = {Ann. of Math. (2)},
	number = {3},
	pages = {2223-2251},
	title = {The spectral edge of some random band matrices},
	volume = {173},
	year = {2010}}

@article{BGM18,
  author = {Bacry, Emmanuel and Ga{\"i}ffas, St{\'e}phane and Muzy, Jean-Fran{\c c}ois},
  title = {Concentration inequalities for matrix martingales in continuous time},
  journal = {Probab. Theory Related Fields},
  volume = {170},
  pages = {525--553},
  year = {2018},
  doi = {10.1007/s00440-017-0786-9},
  eprint = {1412.7705v2},
  archivePrefix = {arXiv}
}

@misc{OpenAI2026AbsolutelyContinuous,
  author = {{OpenAI}},
  title = {Absolutely Continuous Spectrum for Weak-Disorder {Anderson} Models in Dimensions at Least Three},
  year = {2026},
  month = {Oct.},
  date = {2026-09-23},
  howpublished = {OpenAI Math Release preprint},
  url = {https://github.com/openai/math/blob/main/preprints/Absolutely-Continuous-Spectrum-for-Weak-Disorder-Anderson-Models-in-Dimensions-at-Least-Three-September-23-2026/paper.pdf}
}

@article{Poisson_Anderson,
  title = {Poisson statistics of one-dimensional random band matrices},
  author = {Jiaqi Fan and Guangyi Zou},
  journal={arXiv:2609.23389},
  year={2026}
}

@article{BDH2025,
  title = {Self-consistent equations and quantum diffusion for the {Anderson} model},
  author = {Black, Adam and Drogin, Reuben and Hern{\'a}ndez, Felipe},
  journal={arXiv:2506.06468},
  year={2025}
}

@article{GhosalRemy2026,
  author = {Ghosal, Promit and Remy, Guillaume},
  title = {Quantum unique ergodicity and the critical crossover for {1-d} {Gaussian} band matrices},
  journal = {arXiv:2611.15085},
  year = {2026},
  doi = {10.48550/arXiv.2611.15085},
  url = {https://arxiv.org/html/2611.15085v1}
}

@article{2D_Band,
  author = {Lai, Xujie and Yang, Fan},
  title = {Localization Lengths for Two-Dimensional Random Band Matrices: Exponential Lower Bounds},
  journal = {arXiv:2609.24426},
  year = {2026},
  doi = {10.48550/arXiv.2609.24426},
  url = {https://arxiv.org/abs/2609.24426v5},
  note = {Version 5, 30 November 2026}
}

@article{Fu2026BlockAnderson,
  author = {Fu, Haoxuan},
  title = {Quantum diffusion and the block-size crossover in the block {Anderson} model},
  journal = {arXiv:2611.00598}, year = {2026},
  url = {https://arxiv.org/abs/2611.00598}
}

@article{Minami1996,
  author = {Minami, Nariyuki},
  title = {Local fluctuation of the spectrum of a multidimensional {Anderson} tight binding model},
  journal = {Comm. Math. Phys.},
  volume = {177},
  number = {3},
  pages = {709--725},
  year = {1996},
  doi = {10.1007/BF02099544}
}

@article{ShcherbinaShcherbina2016DOS,
  author = {Shcherbina, Mariya and Shcherbina, Tatyana},
  title = {Transfer matrix approach to {1d} random band matrices: Density of states},
  journal = {J. Stat. Phys.},
  volume = {164},
  pages = {1233--1260},
  year = {2016},
  doi = {10.1007/s10955-016-1593-x}
}

@article{Shcherbina2022RealTransfer,
  author = {Shcherbina, Tatyana},
  title = {{SUSY} transfer matrix approach for the real symmetric {1d} random band matrices},
  journal = {Electron. J. Probab.},
  volume = {27},
  year = {2022},
  pages = {1--29},
  doi = {10.1214/22-EJP747}
}

@article{Goldstein2022Band,
  author = {Goldstein, Michael},
  title = {Fluctuations and localization length for random band {GOE} matrix},
  journal = {arXiv:2210.04346},
  year = {2022}
}

@article{LiuZouEdge,
  author = {Liu, Dang-Zheng and Zou, Guangyi},
  title = {Edge statistics for random band matrices},
  journal = {arXiv:2401.00492},
  year = {2023}
}

@article{Yin2026BlockAnderson,
  author = {Yin, Jun},
  title = {The Localization Scale of the Block {Anderson} Model in One Dimension at Arbitrary Coupling and Volume},
  journal = {arXiv preprint arXiv:2611.09776},
  year = {2026},
  url = {https://arxiv.org/abs/2611.09776v1}
}

@misc{FanStoneYangYin2025Edge,
  author = {Fan, Jiaqi and Stone, Bertrand and Yang, Fan and Yin, Jun},
  title = {Localization-delocalization transition for a random block matrix model at the edge},
  howpublished = {\href{https://arxiv.org/abs/2504.00512}{arXiv:2504.00512}},
  year = {2025}
}

@article{BellissardHislopStolz2007,
  author = {Bellissard, J. V. and Hislop, P. D. and Stolz, G.},
  title = {Correlation estimates in the {Anderson} model},
  journal = {J. Stat. Phys.},
  volume = {129},
  pages = {649--662},
  year = {2007},
  doi = {10.1007/s10955-007-9409-7},
  eprint = {math-ph/0703058v1},
  archivePrefix = {arXiv}
}

@incollection{Follmer1986,
  author = {F{\"o}llmer, H.},
  title = {Time reversal on {Wiener} space},
  booktitle = {Stochastic Processes---Mathematics and Physics},
  series = {Lecture Notes in Math.},
  volume = {1158},
  publisher = {Springer},
  pages = {119--129},
  year = {1986},
  doi = {10.1007/BFb0080212}
}

@article{GrafVaghi2007,
  author = {Graf, G. M. and Vaghi, A.},
  title = {A remark on the estimate of a determinant by {Minami}},
  journal = {Lett. Math. Phys.},
  volume = {79},
  pages = {17--22},
  year = {2007},
  doi = {10.1007/s11005-006-0120-4},
  eprint = {math-ph/0604033v1},
  archivePrefix = {arXiv}
}

@article{HaagerupThorbjornsen2005,
  author = {Haagerup, U. and Thorbj{\o}rnsen, S.},
  title = {A new application of random matrices:
           {$\operatorname{Ext}(C^*_{\mathrm{red}}(F_2))$} is not a group},
  journal = {Ann. of Math. (2)},
  volume = {162},
  pages = {711--775},
  year = {2005},
  doi = {10.4007/annals.2005.162.711},
  eprint = {math/0212265v2},
  archivePrefix = {arXiv}
}

@article{Lehec2013,
  author = {Lehec, J.},
  title = {Representation formula for the entropy and functional inequalities},
  journal = {Ann. Inst. Henri Poincar{\'e} Probab. Stat.},
  volume = {49},
  pages = {885--899},
  year = {2013},
  doi = {10.1214/11-AIHP464},
  eprint = {1006.3028v2},
  archivePrefix = {arXiv}
}

@article{LernerImry1995,
  author = {Lerner, I. V. and Imry, Y.},
  title = {Magnetic-field dependence of the localization length in {Anderson} insulators},
  journal = {Europhys. Lett.},
  volume = {29},
  pages = {49--54},
  year = {1995},
  doi = {10.1209/0295-5075/29/1/009},
  eprint = {cond-mat/9411101v1},
  archivePrefix = {arXiv}
}

@article{Male2012,
  author = {Male, C.},
  title = {The norm of polynomials in large random and deterministic matrices},
  journal = {Probab. Theory Related Fields},
  volume = {154},
  pages = {477--532},
  year = {2012},
  note = {With an appendix by D. Shlyakhtenko},
  doi = {10.1007/s00440-011-0375-2},
  eprint = {1004.4155v5},
  archivePrefix = {arXiv}
}

@article{Schultz2005,
  author = {Schultz, H.},
  title = {Non-commutative polynomials of independent {Gaussian} random matrices.
           {The} real and symplectic cases},
  journal = {Probab. Theory Related Fields},
  volume = {131},
  pages = {261--309},
  year = {2005},
  doi = {10.1007/s00440-004-0366-7},
  eprint = {math/0308192v1},
  archivePrefix = {arXiv}
}

@misc{TehranchiStochasticCalculus,
  author = {Tehranchi, M. R.},
  title = {{Stochastic Calculus}},
  howpublished = {University of Cambridge lecture notes, 93 pp.},
  note = {Accessed 13 December 2026},
  url = {https://www.statslab.cam.ac.uk/~mrt31/StoCal/notes.pdf}
}

@incollection{Voiculescu1990,
  author = {Voiculescu, D.},
  title = {Circular and semicircular systems and free product factors},
  booktitle = {Operator Algebras, Unitary Representations, Enveloping Algebras},
  series = {Progr. Math.},
  volume = {92},
  publisher = {Birkh{\"a}user},
  pages = {45--60},
  year = {1990},
  url = {https://math.berkeley.edu/~dvv/CircularSemi.pdf}
}
\endgroup

\ifProofUnits
\input{Gaussian-RBM-ver2-supplement/proof-units.tex}
\fi
\end{document}